\documentclass[10pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[sort,nocompress]{cite}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx,longtable,enumitem,geometry,needspace}
\usepackage[hyphens]{url}
\usepackage{xcolor}
\definecolor{linkink}{HTML}{193E54}
\usepackage[hidelinks,hypertexnames=false,pdfencoding=auto,psdextra]{hyperref}
\hypersetup{
  pdftitle={The number of irreducible characters in a block is bounded by the order of its defect group},
  pdfsubject={Brauer's inequality and character counts for individual covering blocks},
  pdfauthor={Shengmin Zhang},
  pdfkeywords={Brauer's k(B)-conjecture, defect group, covering block, affine group, weight conjecture},
  pdfdisplaydoctitle=true,bookmarksnumbered=true}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\setlist[itemize]{topsep=2pt,itemsep=1pt,parsep=0pt,partopsep=0pt}
\newcommand*\setmathdisplayspacing{%
  \setlength{\abovedisplayskip}{4pt plus 1pt minus 1pt}%
  \setlength{\belowdisplayskip}{4pt plus 1pt minus 1pt}%
  \setlength{\abovedisplayshortskip}{0pt plus 1pt}%
  \setlength{\belowdisplayshortskip}{3pt plus 1pt minus 1pt}%
}
\ifdefined\AddToHook
  \AddToHook{cmd/normalsize/after}{\setmathdisplayspacing}
  \AddToHook{env/proof/before}{\Needspace{5\baselineskip}}
  \AddToHook{cmd/tableofcontents/before}{\begingroup\linespread{0.94}\selectfont}
  \AddToHook{cmd/tableofcontents/after}{\endgroup}
\else
  \let\manuscriptnormalsize\normalsize
  \renewcommand*\normalsize{\manuscriptnormalsize\setmathdisplayspacing}
  \let\manuscriptcontents\tableofcontents
  \renewcommand*\tableofcontents{{\linespread{0.94}\selectfont\manuscriptcontents}}
\fi
\newtheoremstyle{compactplain}{3pt}{3pt}{\itshape}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}}
\newtheoremstyle{compactdefinition}{3pt}{3pt}{\normalfont}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}}
\newtheoremstyle{compactconjecture}{3pt}{3pt}{\itshape}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\textnormal{ (#3)}}}
\theoremstyle{compactplain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{compactconjecture}

\theoremstyle{compactdefinition}

\newtheorem{criterion}[theorem]{Criterion}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Out}{Out}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\pp}{p'}

\makeatletter
\renewcommand*\tagform@[1]{\maketag@@@{}}
\renewcommand*\eqref[1]{\hyperref[#1]{the relation on page~\pageref*{#1}}}
\newcommand*\Eqref[1]{\hyperref[#1]{The relation on page~\pageref*{#1}}}
\makeatother
\makeatletter
\renewenvironment{proof}[1][\proofname]{\par
  \pushQED{\qed}%
  \normalfont\topsep6\p@\@plus6\p@\relax
  \trivlist
  \item[\hskip\labelsep\bfseries\upshape #1\@addpunct{.}]\ignorespaces
}{%
  \popQED\endtrivlist\@endpefalse
}
\makeatother
\title{\bfseries\boldmath The number of irreducible characters in a block is bounded by the order of its defect group}
\author{Shengmin Zhang\\[3pt]
\small School of Mathematical Sciences, Peking University, Beijing 100871, China\\
\small\href{mailto:zhangshengmin26@stu.pku.edu.cn}{{\it zhangshengmin26@stu.pku.edu.cn}}}
\date{}
\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\begin{NoHyper}
\end{NoHyper}
\endgroup
\begin{abstract}
Let $B$ be a block of a finite group with defect group $D$.
We study Brauer's inequality $k(B)\le |D|$ by separating a minimal
counterexample into an affine character-count problem and a problem
about individual blocks on central extensions of almost simple groups.
For abelian $D$ at $p\ge5$ we deduce the inequality by applying OpenAI's numerical
blockwise Alperin weight theorem to the subsection blocks of $B$.
When $B$ is a $p$-block for a prime $p\ge5$ and $D$ is
nonabelian, we may need the abelian case in the induction. The
proof for $p=2$ and $p=3$ does not use the weight theorem.
For a covering block at prime-to-$p$ index we relate the possible
increase in its character count to fixed characters, Clifford
pairings and the stabilizer of a maximal Brauer pair. The final deduction applies these comparisons to the covering block
arising from a minimal counterexample. It proves the inequality for every
block.
\end{abstract}
\tableofcontents

\section{Introduction}\label{sec:intro}
For a prime $p$, let $B$ be a $p$-block of a finite group $G$.
Write $k(B)=|\Irr(B)|$ for its number of ordinary irreducible characters
and $\delta(B)=|D|$ for the order of a defect group. Brauer's
$k(B)$-conjecture asserts that $k(B)\le\delta(B)$.
Early bounds in terms of the defect alone were obtained by
Brauer and Feit~\cite{ref-e6783441}.
Even when a normal subgroup and its overgroup have the same Sylow
$p$-subgroup, their corresponding character counts can differ.
For instance, at $p=5$ the principal blocks of
$\mathfrak A_5$ and $\mathfrak S_5$ have four and five ordinary
characters.

The outer involution fixes two characters in the lower
block. The two fixed characters each extend in two ways and the
remaining pair induces one character. Thus the group that acts on
the lower characters already matters at index two.

A related distinction occurs for a quasisimple group and an extension
by outer automorphisms. The minimal-counterexample results of Malle~\cite{ref-c80f2efd} concern quasisimple groups.
In the reduction below the group above the socle can have nontrivial
field, diagonal or graph automorphisms, and the character count must
refer to one block above the socle.

We order pairs $(G,B)$ lexicographically by
\begin{equation}\label{eq:minimum}
             \bigl(\delta(B),[G:Z(G)],|G|\bigr).
\end{equation}
The middle entry allows induction on a comparison group of larger
order when its central index decreases. Three statements at a fixed
prime govern the argument.
\begin{enumerate}[label=\textup{(\arabic*)},ref=\arabic*]
\item\label{item:reduction} A minimum violation yields either a
faithful irreducible linear action $H\le\mathrm{GL}(V)$ over
$\mathbb F_p$ with $k(V\rtimes H)>|V||H|_p$, or a violating
block $a$ of a cyclic central $p'$-extension $X$ of
$S\le J\le\Aut(S)$, where $S$ is nonabelian simple and
$p\nmid[J:S]$.

In the latter case
$\delta(a)=\delta(B)$ and $[X:Z(X)]\le [G:Z(G)]$.
\item\label{item:affine} Every such linear action satisfies
$k(V\rtimes H)\le |V||H|_p$.
\item\label{item:terminal} Let $X$ and $a$ be as in \textup{(\ref{item:reduction})}.
Suppose $p=3$ or $a$ has a nonabelian defect group. Then
$k(a)\le\delta(a)$ or there is a
$p$-block $c$ of a finite group $Y$ with
\begin{equation}\label{eq:descent}
 k(c)\ge k(a),\; \delta(c)=\delta(a),\;
 [Y:Z(Y)]<[X:Z(X)].
\end{equation}
Here one may assume the bound at smaller defect and at equal defect
with strictly smaller central index.
\end{enumerate}

\begin{theorem}\label{thm:global}
Let $G$ be a finite group, $p$ a prime, and $B$ a $p$-block of
$G$ with defect group $D$. Then $k(B)\le |D|$.
\end{theorem}
For $p\ge5$ we use \textup{Proposition~\ref{prop:abel}}, whose proof applies the
numerical blockwise Alperin weight theorem of OpenAI~\cite{ref-44c46a1f}.
We do not use the weight theorem for $p=2$ and $p=3$.

Section~\ref{sec:cartan} derives independent tests using ordinary degrees and the elementary divisors of a Cartan matrix. Sections~\ref{sec:reduction} and~\ref{sec:affine} give the
component and linear estimates underlying the first two statements.
Section~\ref{sec:cover} treats characters over an invariant block.
Section~\ref{sec:descent} constructs a comparison of the form
\eqref{eq:descent} for suitable Levi subgroups.
Sections~\ref{sec:other}--\ref{sec:exceptional} distinguish the
families in the third statement. The classification of finite simple groups determines the socle
families in the reduction.

The proof of \textup{Proposition~\ref{prop:abel}} applies OpenAI's numerical
blockwise Alperin weight theorem to the subsection blocks of a block
with abelian defect group, that is, the blocks $b_x$ of its subsections
$(x,b_x)$, among them that block itself. The induction in
Section~\ref{sec:reduction} can require the inequality for a block with
abelian defect even when $B$ has a nonabelian defect group. Hence the
proof for all $p$-blocks depends on the abelian case. For $p=2$ the argument for $2$-blocks in Section~\ref{sec:abel} proves the inequality
for blocks with abelian defect group.

All their characters have height
zero by Kessar--Malle, Theorem~1.1~\cite{ref-4d229e1d}, and we use
Ruhstorfer's Alperin--McKay theorem~\cite{ref-df62c549}. At $p=3$ we
show that statement~\textup{(\ref{item:terminal})} also holds when the
block $a$ has an abelian defect group. Neither argument uses the weight
theorem. In Section~\ref{sec:last}, Corollaries~\ref{cl:terminal}
and~\ref{exc:terminal} supply the classical and exceptional comparisons
for the particular covering block selected in the reduction.

We use a splitting $p$-modular system
$(\mathcal K,\mathcal O,k)$, with $\mathcal O$ complete and $k$
algebraically closed. We may take $k=\overline{\mathbb F}_p$.
We identify a block with its primitive central idempotent when it
appears in a group algebra. Write $\ell(B)$ for the number of
irreducible Brauer characters and $k_0(B)$ for the number of
ordinary characters of height zero. For a finite group $Y$,
$k(Y)$ denotes its class number and $|Y|_p$ its $p$-part.
For an action on a group or a set, subscripts denote stabilizers.

\section{The abelian-defect calculation}\label{sec:abel}
\subsection{Subsections and twisted group algebras}
For a maximal $B$-Brauer pair $(D,e)$ put
$E=N_G(D,e)/(D C_G(D))$. When $D$ is abelian, the group $E$
acts faithfully on $D$ and has order prime to $p$. For a block
of a centralizer we use the numerical weight equality in its ordinary
blockwise form, counting conjugacy classes of weights of that
centralizer belonging to the specified block.

\begin{proposition}\label{prop:abel}
Let $D$ be an abelian defect group of $B$ and $E$ the inertial quotient of $B$. Then
\[
 k(B)\le \sum_{x\in D/E} k(E_x)=k(D^\vee\rtimes E)\le |D|.
\]
Here $D^\vee=\Irr(D)$, $x$ ranges over orbit representatives,
and $E_x$ denotes the stabilizer of $x$.
\end{proposition}
\begin{proof}
Choose a maximal Brauer pair. Its saturated fusion system on the
abelian group $D$ is controlled by $E$. Indeed a fusion morphism
with fully centralized image extends to $D$ by the saturation
extension axiom, since all conjugations by elements of $D$ are
trivial. All subgroups are fully centralized.

In particular the
subsections may be indexed by the $E$-orbits on $D$, with a unique
block $b_x$ below the chosen maximal pair at each representative.
Brauer's subsection formula gives $k(B)=\sum_x\ell(b_x)$.
The block $b_x$ has defect group $D$ and fusion given by $E_x$.
By the blockwise Alperin weight theorem of
OpenAI, Theorem~1.1~\cite{ref-44c46a1f},
applied to $b_x$ in $C_G(x)$, the integer $\ell(b_x)$
equals the number of $C_G(x)$-conjugacy
classes of weights belonging to $b_x$.

For $x=1$, this is the
same assertion for $G$ and $B$.

Only $D$ is centric in that fusion system. The weight formula at its
maximal pair counts simple projective modules of a scalar-twisted
group algebra of the $\pp$-group $E_x$. This is the centric weight
formula of Kessar,
Linckelmann, Lynd and Semeraro, Propositions~4.4--4.5~\cite{ref-8ef215ae}.
The twisted algebra is split semisimple, and a central element is
determined by at most one coefficient per ordinary conjugacy class.
Thus $\ell(b_x)\le k(E_x)$. This use of weights includes $x=1$.
More precisely the local class is the restriction of the class
$\alpha\in H^2(E,k^\times)$ at the fixed maximal pair, by the same
Proposition~4.

4. Thus the difference between the first upper bound and
$k(B)$ is the sum over $x$ of the numbers of conjugacy classes of
$E_x$ that are nonregular for $\alpha|_{E_x}$. Indeed a class of
$g\in E_x$ contributes to the centre of the twisted group algebra
exactly when every lift of a commuting element commutes with a lift
of $g$ in the scalar extension. Consequently equality in this first
bound holds exactly when $\alpha$ restricts trivially to every abelian
subgroup of $E$.

To see the converse detection, any nontrivial
restriction to an abelian subgroup has a nontrivial commutator pairing,
since $k^\times$ is divisible. The offending pair already occurs in
the $x=1$ term.

The ordinary characters of the additive normal group $D^\vee$ in
$D^\vee\rtimes E$ are canonically indexed by $D$. Each extends
to its split inertia group by taking value one on its stabilizer.
Clifford theory now gives the displayed equality. Finally the action
of $E$ on $D^\vee/pD^\vee$ is faithful, by the Burnside basis
theorem and coprimeness. The class-number inequality for a normal
subgroup, followed by the coprime
$k(GV)$
theorem of Gluck, Magaard, Riese and Schmid~\cite{ref-7f11f0ae}, gives
\[
 k(D^\vee\rtimes E)\le |pD^\vee|\,
        k((D^\vee/pD^\vee)\rtimes E)\le |D^\vee|=|D|.
\]
\end{proof}

\subsection{A height-zero comparison}
For an abelian-defect block $B$, let $b$ be its Brauer
correspondent in $N_G(D)$. The inequality
$k_0(B)\le k_0(b)$ suffices for $k(B)\le |D|$.
Here $k_0$ counts ordinary characters of height zero.
All ordinary characters in both blocks have height zero by
Kessar--Malle,
Theorem 1.1~\cite{ref-4d229e1d}. The normal-defect description of $b$, after passage
to the stabilizer of its maximal Brauer pair, gives a Morita
equivalence over the splitting valuation ring with the twisted
algebra on $D\rtimes E$.

Its scalar cocycle inflates from $E$.
See Alperin--Linckelmann--Rouquier, \S10 and Theorem 13(iv)~\cite{ref-c03626b0}.
In characteristic zero a central coefficient of this algebra
determines all coefficients on its conjugacy class. Its centre
dimension is thus at most $k(D\rtimes E)$. Applying the preceding
coprime class bound to $D/pD$ gives
\[
 k(B)=k_0(B)\le k_0(b)=k(b)\le k(D\rtimes E)\le |D|.
\]
At $p=2$ the required height-zero equality is supplied by Ruhstorfer's Alperin--McKay theorem~\cite{ref-df62c549}.
This proves $k(B)\le |D|$ for every $2$-block with abelian defect group $D$.

\begin{proposition}[The upper inertial quotient]
\label{prop:upper-cyclic-index}
Let $N\lhd G$ have index prime to $p$. Let $b$ be a $G$-stable
block of $N$ with abelian defect group $D$ and inertial quotient
$E_b$. Suppose $G/N$ contains a cyclic subgroup of index $j$.
For each block $B$ of $G$ covering $b$, its inertial quotient
$E_B$ contains a cyclic subgroup of index at most $j|E_b|$.
Moreover $|E_B'|$ divides $|E_b|\,|(G/N)'|$.
Thus $k(B)\le |D|$ whenever
$|E_b|\min\{j,|(G/N)'|\}\le4$, by Sambale,
Lemmas~14.6--14.7~\cite{ref-b81a7ab0}.
It also suffices that $|E_b|\,|(G/N)'|$ is at most seven or is prime.

If $E_b$ is cyclic of order $m$, it also suffices that
$j\exp(\Aut(C_m))_{p'}\le4$, with exponent one for the trivial group.
If $E_b\simeq S_3$, either $j\le2$ or abelian $G/N$ suffices.
\end{proposition}
\begin{proof}
Choose a maximal $B$-pair $(D,f)$; the index assumption gives
the same defect group downstairs. Since $Bb=B$, applying the
Brauer map at $D$ gives $f\operatorname{Br}_D(b)=f$.
Choose a block $e$ of $C_N(D)$ covered by $f$ below
$\operatorname{Br}_D(b)$. Then $(D,e)$ is a maximal $b$-pair.

Write $J=N_G(D,f)$, and put $T=J\cap N_G(D,e)$.
For each $g\in J$, the blocks $e^g,e$ are covered by $f$
and are conjugate in $C_G(D)$, since $C_N(D)\lhd C_G(D)$.
Thus $J=C_G(D)T$, and $T$ induces all of $E_B$ on $D$.
The image of $T\cap N$ lies in $E_b$, since it preserves $e$.
This is the maximal-pair calculation underlying
Kessar--Stancu, Theorem~3.5~\cite{ref-cad97840}.

Let $G_0/N$ be the indicated cyclic subgroup and put $T_0=T\cap G_0$.
Then $[T:T_0]\le j$, and $T_0/(T\cap N)$ is cyclic.
If $x\in T_0$ lifts its generator, the image of $\langle x\rangle$
on $D$ has index at most $|E_b|$ in the image of $T_0$.
This proves the asserted index. Write $K$ for the image of
$T\cap N$ on $D$. Then $K\lhd E_B$ and $E_B/K$ is a
quotient of $TN/N\le G/N$. Its derived group has order dividing
$|(G/N)'|$, and $|E_B'\cap K|$ divides $|E_b|$.

These facts give the divisibility assertion. An abelian subgroup of
index at most four, or a derived group of order at most four, suffices by
Sambale, \emph{Blocks of Finite Groups and Their Invariants}, Lemmas~14.6--14.7~\cite{ref-b81a7ab0}.
If $|E_b|\,|(G/N)'|$ is at most seven or is prime, then its divisor
$|E_B'|$ is at most seven or is prime. The inequality $k(B)\le|D|$
holds for $|E_B'|\le7$ by \c{C}{\i}narc{\i}--Keller,
Corollary~D~\cite{ref-b0dc833e}, and for $|E_B'|$ prime by Sambale,
\emph{Cartan matrices and Brauer's $k(B)$-Conjecture IV},
Corollary~13~\cite{ref-351fefa3}.

Suppose $E_b$ is cyclic of order $m$. Then $K$ is cyclic of order
dividing $m$.
Write $y$ for the image of $x$, and $u$ for the order of its
conjugation action on $K$. Reduction from units modulo $m$ to
units modulo any divisor is surjective by the Chinese remainder
theorem. Thus $u\mid\exp(\Aut(C_m))$, and $p\nmid u$ since
$E_B$ has order prime to $p$. The image of $T_0$ is
$K\langle y\rangle$; its abelian subgroup $K\langle y^u\rangle$
has index at most $u$. Apply the same abelian-subgroup criterion.

For $E_b\simeq S_3$, a proper $K$ is cyclic of order at most
three, so the same argument gives index at most $2j$.
If $K=S_3$, every automorphism of $K$ is inner. Multiply
$y$ by an element of $K$ to obtain a lift $v$ centralizing
$K$. Then $A_3\langle v\rangle$ is abelian of index two in
$K\langle y\rangle$, as required.
If $G/N$ is abelian, $E_B'\le K$. This suffices when $K<S_3$.
When $K=S_3$, innerness of the action and $Z(K)=1$ give
$E_B=K\times C_{E_B}(K)$ with abelian second factor.

Thus
$|E_B'|=3$, and Lemma~14.7 applies.
\end{proof}

\subsection{Small stabilizers on the defect group}
There is a further test which applies directly to the inertial
quotient $E$ of the actual block of abelian defect $D$.
Suppose $E$ has odd order and is nonabelian. Let $r$ be the
least prime dividing $|E|$, and $c$ the least composite divisor
of $|E|$. The inequality $k(B)\le |D|$ follows without weights
under any of the following hypotheses:
\[
\begin{array}{ll}
 \text{all block primes }p & |E'|<rc,\\
 p\text{ odd} & E\text{ nilpotent or }3|E'|<13c,\\
 p\text{ odd and }r\ge5 & |E'|\le2rc .
\end{array}
\]
In particular $c\ge r^2$. If $E$ is abelian, the same
conclusion holds at every block prime.

To prove this, $V=\Omega_1(D)$ is a faithful completely
reducible $E$-module. Indeed for $g\in E$ the coprime
decomposition $D=C_D(g)\times[D,g]$ shows that every nonidentity
actor moves an element of order $p$. A faithful abelian actor
has a regular orbit, by taking a nonzero vector on each simple
summand. Put $s=\min_{v\in V}|E_v|$. If $s<c$, a stabilizer
of order $s$ is trivial or has prime order, since $s\mid |E|$.
In either case it acts freely on its commutator with $D$, so
Sambale, Proposition~11~\cite{ref-351fefa3} gives the block inequality.

By Keller, Theorem~A~\cite{ref-4bc7acad},
$s\le |E'|/r$ outside the two specified exceptional actions with
an abelian direct factor. In both exceptions the derived group has
order seven and the largest orbit has stabilizer of order three,
by the equality in that theorem. This proves the first test. If
$p$ is odd, Keller's Theorem~C gives $s=1$ for nilpotent $E$,
and $s\le3|E'|/13$ otherwise. It gives the strict bound
$s<|E'|/(2r)$ for nonnilpotent $E$ when $r\ge5$.
These give the two remaining tests.

For example, take
$E=(C_7\rtimes C_3)\times R$, where the first action is faithful
and $R$ is an extraspecial group of order $3^{1+2a}$, $a\ge1$.
Here $|E'|=21$, $r=3$, and $c=9$, so the first test applies
to every abelian-defect block with this quotient. Each abelian
subgroup has index at least $3^{a+1}$: its projection to $R/Z(R)$
is totally isotropic, and its projection to $C_7\rtimes C_3$
has index at least three. A regular orbit can genuinely fail at
two. Take the natural semilinear action of $C_7\rtimes C_3$
on $\mathbb F_8$ and the regular permutation module of $R$
over $\mathbb F_2$, in direct sum.

Every nonzero vector of
the first summand has stabilizer of order three. A basis vector
of the second has trivial stabilizer in $R$, so the smallest
stabilizer on the sum has order three. This is realized on the
principal block of the corresponding semidirect product.

The upper inertial quotient also gives examples in defect rank seven. Take $(p,q)=(3,229^2)$
or $(5,191^2)$, and a split maximal torus $\mathbf T$ in the
simply connected group $\mathbf G$ of type $E_7$ over
$\mathbb F_q$, with $T=\mathbf T^F$. In both cases
$(q-1)_p=p$ and $19\mid(q-1)$. Put $D=T_p\simeq C_p^7$.
No root is trivial on $D=\mathbf T[p]$, since every root is Weyl
conjugate to a simple root and each simple root has a Cartan entry
$-1$ at an adjacent node. Thus the connected algebraic centralizer
of $D$ is $\mathbf T$.

The Weyl group acts faithfully on $D$:
the kernel of integral matrix reduction modulo an odd prime is
torsion-free. Indeed the first nonzero term of $1+p^a M$ survives
raising to any power prime to $p$, and its $p$-th power has first
term $p^{a+1}M$. Consequently $C_{\mathbf G^F}(D)=T$ and
the rational normalizer induces the full Weyl group on $T$.

On the dual torus choose
$s=(\sum_{j\ne i}\omega_j^\vee)(\xi)$, where $\xi$ has order
19 and the $\omega_j^\vee$ are fundamental coweights of the adjoint
dual. The roots trivial on $s$ are exactly $\pm\alpha_i$, as
the highest root has height 17. The centralizer of $s$ is
connected: its unique odd-order lift through the simply connected
double cover has connected centralizer, whose image is the entire
centralizer of $s$. Thus the tame torus character corresponding
to $s$ has Weyl stabilizer $C_2$.

Its torus block specifies a
maximal pair, since its stabilizer in the torus normalizer has
Sylow $p$-group $D$. The resulting block has $E_b=C_2$.
The character of order 19 is trivial on the central involution,
so this pair passes to $S=\mathbf G^F/Z(\mathbf G^F)$ with the
same defect and inertial quotient. In each almost simple overgroup
of $S$ of outer index prime to $p$, the outer group has a
cyclic subgroup of index at most two: projection onto the cyclic
field group has diagonal kernel of order at most two.

\textup{Proposition~\ref{prop:upper-cyclic-index}} bounds every block over
this one by $3^7$ and $5^7$, respectively, after passing to
the inertia subgroup if necessary. Both examples follow directly from the upper inertial quotient. At $p=5$ one can instead omit
two adjacent nodes in the coweight sum. The roots vanishing on $s$
then form $A_2$. The new lower stabilizer $W(A_2)\simeq S_3$
still has order prime to five. This gives a second rank-seven block
whose individual upper bound $5^7$ follows from the last case
of \textup{Proposition~\ref{prop:upper-cyclic-index}}.

\section{Ordinary degrees and the Cartan matrix}\label{sec:cartan}
Let $B$ be a block of a finite group $G$ over a splitting modular system
at $p$. Write $k=k(B)$ and $l=\ell(B)$ for its numbers of ordinary
and irreducible Brauer characters, respectively, and $h$ for its defect
order. Its dimension over the residue field is
$\dim B=\sum_{\chi\in\Irr(B)}\chi(1)^2$.
Set
\[
 w=\gcd_{\chi\in\Irr(B)}\chi(1),\;
 \sigma=\frac{\dim B}{hw^2}.
\]
\begin{theorem}\label{crt:main}
One has $k(B)\le h$ if $\sigma\le4$ or $p\ge2\ell(B)$.
More generally, let $(u,b)$ be any major $B$-subsection, and put
$L=\ell(b)$. The bound holds if $L=1$, or if $L\ge2$ and the
second largest Cartan elementary divisor $e_b$ of $b$ satisfies
$h/e_b\ge2L$.
\end{theorem}
\textup{Theorem~\ref{crt:vector}} gives independent tests when $\sigma>4$.
The role of the ordinary degrees is to supply two vectors in the Cartan
lattice. They also give $l\le\sigma$.

Let $Q$ be the decomposition matrix, $C=Q^{\mathsf T} Q$ the Cartan matrix
and $A=hC^{-1}$. By Sambale, Introduction and
Proposition~2~\cite{ref-75cfc6ec}, $Q$ has nonnegative entries
and no zero row, and $Q$ is indecomposable. Thus $C$ is
indecomposable. By Navarro, \emph{Characters and Blocks of Finite Groups},
Lemma~3.16~\cite{ref-d269d4db}, the rows of $Q$ span $\mathbb Z^l$,
so all elementary divisors of $Q$ are one. By Brauer, formula~(12)
in the proof of Theorem~2~\cite{ref-3e044182}, the elementary
divisors of $C$ are powers of $p$, and the largest is $h$ with
multiplicity one. In particular $A$ is integral
and positive definite. Write the rows of $Q$ as columns $x_\chi$. Then
\begin{equation}\label{crt:traceid}
 \sum_\chi x_\chi x_\chi^{\mathsf T}=C,\;
 \sum_\chi x_\chi^{\mathsf T} A x_\chi=lh .
\end{equation}

\begin{proposition}\label{crt:positivity}
Let $f$ and $g=Cf$ be the columns of simple module degrees and of
the degrees of their projective covers. The columns $a=f/w$ and
$b=g/(hw)$ are positive, integral and primitive. They satisfy
\[
 Ab=a,\; a^{\mathsf T} b=\sigma,\;
 a^{\mathsf T} x_\chi=\chi(1)/w .
\]
In particular $\sigma$ is a positive integer prime to $p$ and
$l\le\sigma$.
\end{proposition}
\begin{proof}
Since $Qf$ is the column of ordinary degrees and the rows of $Q$ span
$\mathbb Z^l$, the entries of $f$ have gcd $w$. Thus $a$ is primitive
and $w$ divides each $g_i$. A height-zero ordinary character gives
$w_p=|G|_p/h$.

Projective modules restrict to free modules on a Sylow
$p$-subgroup, so $|G|_p\mid g_i$. Combining the two divisibilities gives
$hw\mid g_i$. Now $Ca=hb$, so $Ab=a$ implies primitivity of $b$.
Taking squared degrees gives
$\sigma=a^{\mathsf T}Ca/h=a^{\mathsf T}b\ge l$. Since $w$ is the
greatest common divisor of the entries of $f$, the integer
$\sigma=\dim B/(hw^2)$ is prime to $p$ by Brauer,
Theorem~2~\cite{ref-3e044182}.
\end{proof}

\subsection{A primitive vector and the elementary divisors}
The case $l=1$ already gives $k\le h$, since $C=(h)$ is the sum
of the squares of the entries of the single decomposition column. For
$l>1$, write $e$ for the second largest elementary divisor of $C$
and put $m=h/e$. Thus $m$ is a positive power of $p$.

\begin{theorem}\label{crt:vector}
Let $l>1$. More generally than in \textup{Proposition~\ref{crt:positivity}}, take a
positive integral column $b$ for which $a=Ab$ is positive, integral
and primitive. Set $\tau=a^{\mathsf T} b$ and $s=\min_\chi a^{\mathsf T} x_\chi$.
Each of the following conditions suffices for $k(B)\le h$:
\[
                  p\ge\tau(l-1),\;
                  m+s^2>\tau(l-1).
\]
For the degree vectors one has $\tau=\sigma$ and
$s=\min_\chi\chi(1)/w$. In particular $p\ge\sigma(\sigma-1)$
suffices using only the ordinary degrees and the defect order.
\end{theorem}
\begin{proof}
The column $b$ is primitive since $Ab=a$. The Smith invariants of $A$
are the quotients of $h$ by the elementary divisors of $C$, in reverse
order.

Modulo $m$ the matrix $A$ is therefore a column times a row.
All its $2$-minors vanish modulo $m$. Contracting this identity against
$b$ twice and using symmetry gives
\begin{equation}\label{crt:modrank}
             \tau A\equiv (Ab)(Ab)^{\mathsf T}=aa^{\mathsf T}\pmod m .
\end{equation}
In particular $\tau$ is prime to $p$, since $a$ is primitive and
some diagonal entry of $aa^{\mathsf T}$ is nonzero modulo $p$. For each
row $x=x_\chi$ the integer
\[
             \tau\,x^{\mathsf T} Ax-(a^{\mathsf T} x)^2
\]
is nonnegative by Cauchy--Schwarz with $b$, and is divisible by $m$.
In the equality case $x$ is a positive integer multiple of $b$,
giving $x^{\mathsf T} Ax\ge\tau\ge l$.

Otherwise
$\tau x^{\mathsf T} Ax\ge m+s^2\ge p+1$. Either hypothesis thus gives
$x^{\mathsf T} Ax>l-1$, hence $x^{\mathsf T} Ax\ge l$. Sum \eqref{crt:traceid}
over the rows. The last assertion follows from $l\le\sigma$.
\end{proof}

\subsection{A bound from a primitive sublattice}
For $1\le i\le l$, denote by $\Delta_i(A)$ the positive gcd of
all $i$-rowed minors of $A$. It equals the product of the $i$ smallest
Smith invariants, so in particular $p^{i-1}\mid\Delta_i(A)$.

\begin{theorem}\label{crt:lattice}
Let $1\le r<l$. Let the columns of the integral $l\times r$ matrix
$U$ be a basis of a primitive sublattice, so
$U\mathbb Z^r=\mathbb Z^l\cap U\mathbb R^r$, and put $G_U=U^{\mathsf T} A U$. Let $T$ be a real
symmetric positive definite $r\times r$ matrix with
$z^{\mathsf T} Tz\ge1$ for every $0\ne z\in\mathbb Z^r$. Then
\begin{equation}\label{crt:sublattice}
  \frac{k(B)}h\ \le\
  \operatorname{tr}(TG_U^{-1})+(l-r)\frac{\det G_U}{\Delta_{r+1}(A)}.
\end{equation}
\end{theorem}
\begin{proof}
For a row $x$ put $v_x=G_U^{-1}U^{\mathsf T} Ax$. Its projection onto
$U\mathbb R^r$, orthogonal with respect to $A$, is $Uv_x$.
Using $ACA=hA$ and \eqref{crt:traceid} gives
\[
 \sum_x v_xv_x^{\mathsf T}=hG_U^{-1},\;
 \sum_x (x-Uv_x)^{\mathsf T} A(x-Uv_x)=(l-r)h.
\]
For $x$ in the subspace, primitivity implies $v_x\in\mathbb Z^r\setminus\{0\}$.

The number of these rows is at most
$\sum_x v_x^{\mathsf T} T v_x=h\operatorname{tr}(TG_U^{-1})$.
For a row outside the subspace the Gram determinant of $[\,U\;x\,]$
is positive. By Cauchy--Binet applied to
$[\,U\;x\,]^{\mathsf T} A[\,U\;x\,]$, this determinant is an integral linear
combination of $(r+1)$-minors of $A$. By the Schur complement it
equals $\det(G_U)(x-Uv_x)^{\mathsf T} A(x-Uv_x)$. Each outside row therefore
uses at least $\Delta_{r+1}(A)/\det G_U$ of the total squared residual
length.

Adding the two counts proves \eqref{crt:sublattice}.
\end{proof}

\subsection{The four-column case}
Sambale's Proposition~10~\cite{ref-75cfc6ec} gives $k(B)\le h$
whenever $l\le3$, at every prime. In view of \textup{Proposition~\ref{crt:positivity}},
the remaining case of \textup{Theorem~\ref{crt:main}} has $\sigma=l=4$.
Then $p$ is odd and $a=b=\mathbf 1=(1,1,1,1)^{\mathsf T}$, since four
positive integer products sum to four. The argument actually proves the
following Cartan version.
\begin{proposition}\label{crt:four}
Suppose $l=4$ and the Cartan matrix in the irreducible Brauer basis
has row sums $h$. Then $k(B)\le h$.
\end{proposition}
\begin{proof}
Here $A\mathbf 1=\mathbf 1$. \Eqref{crt:modrank} with $a=b=\mathbf 1$
implies $p\nmid4$ and
\[
            4x^{\mathsf T} Ax\equiv(\mathbf 1^{\mathsf T} x)^2\pmod p .
\]
The nonnegative indecomposable symmetric matrix $C$ has Perron eigenvalue
$h$, simple, with eigenvector $\mathbf 1$.

Its spectrum is positive.
Thus $A-I$ is positive semidefinite with kernel exactly $\mathbb R\mathbf 1$.
If every row has $x^{\mathsf T} Ax\ge4$, \eqref{crt:traceid} proves
the result. Choose a shorter row and write $t=x^{\mathsf T} Ax<4$.
It is a nonzero nonnegative integral vector. It cannot be constant,
since $\mathbf 1^{\mathsf T} A\mathbf 1=4$. Its ordinary Euclidean squared length is
therefore strictly less than $t$. Thus it is some $e_i$, or the sum
of two distinct coordinate vectors. In the latter case $t=3$, and
the congruence gives $p\mid12-4=8$, impossible.

For $x=e_i$
one obtains
\[
        (t,p)=(2,7)\;\hbox{or}\;(3,11),
        \; p=4t-1 .
\]

Take $U=[\,e_i\;\mathbf 1\,]$, a primitive pair since it has a minor of
determinant $1$ up to sign. Its Gram matrix and a form of minimum
one on $\mathbb Z^2$ are
\[
       G_U=\begin{pmatrix}t&1\\1&4\end{pmatrix},
       \; T=\begin{pmatrix}1&1/2\\1/2&1\end{pmatrix}.
\]
Indeed the latter evaluates to $z_1^2+z_1z_2+z_2^2$.
Here $\det G_U=p$, while $p^2\mid\Delta_3(A)$. A row outside the plane
has squared residual length at least $p$, and the total squared residual
length is $2h$. The projected contribution is
$h\operatorname{tr}(TG_U^{-1})=h(t+3)/p$. \textup{Theorem~\ref{crt:lattice}} yields
\[
                 \frac{k(B)}h\le\frac{t+5}{p}\le1 .
\]
In fact this last comparison is strict for a block with such a short row.

Full column rank of $Q$ gives an outside row $y$, and its projection
is nonzero because $\mathbf 1^{\mathsf T} Ay=\mathbf 1^{\mathsf T} y>0$. Its positive
projected contribution was included in bounding the inside rows.
\end{proof}

\noindent \textup{Proposition~\ref{crt:four}} and the preceding $l\le3$ result
prove the dimension assertion of \textup{Theorem~\ref{crt:main}}. The same reasoning allows a Cartan test with
no input from the ordinary degrees: if the positive columns of
\textup{Theorem~\ref{crt:vector}} satisfy $a^{\mathsf T} b\le4$, then $k(B)\le h$.

\subsection{Successive minima at a major subsection}
Let $(u,b)$ be a major $B$-subsection. Thus $b$ is a block of
$C_G(u)$ with a defect group $D$ of $B$, and $u\in Z(D)$.
Write $L=\ell(b)$, $C_b$ for its Cartan matrix, $A_b=hC_b^{-1}$, and
\[
 q=|u|,\; n=|N_G(\langle u\rangle,b):C_G(u)|,\;
 \beta=\frac{n+(q-1)/n}{q}.
\]
At $u=1$ this factor is one. At every major subsection, Sambale's
weight-matrix theorem gives
\begin{equation}\label{crt:weightmatrix}
 k(B)\le \beta\,\operatorname{tr}(WC_b),\; \beta\le1,
\end{equation}
for every real symmetric $W$ with $x^{\mathsf T} W x\ge1$ on
$\mathbb Z^L\setminus\{0\}$. In Sambale, Theorem~A~\cite{ref-2bf25a1a}, the Cartan matrix is
that of the dominated block of $C_G(u)/\langle u\rangle$. Since
$\langle u\rangle$ is a central $p$-subgroup of order $q$ in $C_G(u)$,
Sambale, Theorem~1.23~\cite{ref-b81a7ab0}, shows that this block
is unique and has Cartan matrix $C_b/q$ in corresponding basic sets.
This gives the denominator in $\beta$.

\begin{theorem}\label{crt:minima}
Let $t_1\le\cdots\le t_L$ be the successive \emph{squared} minima of
$A_b^{1/2}\mathbb Z^L$. Then
\[
            \frac{k(B)}h\le\beta\sum_{i=1}^L\frac1{t_i}.
\]
If $L\ge2$, put $m=h/e_b$. For $2\le s\le t_1$ and $m\ge s^2$
one has the explicit estimate
\begin{equation}\label{crt:smin}
           \frac{k(B)}h\le
            \beta\left(\frac1s+\frac{L+s-2}{m}\right).
\end{equation}
\end{theorem}
\begin{proof}
Choose $y_i=A_b^{1/2}z_i$, $z_i\in\mathbb Z^L$, successively as a shortest
lattice vector outside the real span of its predecessors. Then
$\|y_i\|^2=t_i$. Take an orthonormal basis $v_i$ adapted to these
nested spans and define
\[
 W=A_b^{1/2}\left(\sum_{i=1}^L t_i^{-1}v_i v_i^{\mathsf T}\right)A_b^{1/2}.
\]
If $0\ne A_b^{1/2}x$ first belongs to the $j$-th span, its squared
length is at least $t_j$ and all its components have weights at least
$1/t_j$. Thus $W$ satisfies \eqref{crt:weightmatrix}. Since
$A_b^{1/2}C_b A_b^{1/2}=hI$, its trace bound is the asserted sum.

All but the first Smith invariant of $A_b$ are divisible by $m$.
Consequently the Gram determinant of $y_1,\ldots,y_j$ is a positive
multiple of $m^{j-1}$, by Cauchy--Binet on the integral columns $z_i$
as in \textup{Theorem~\ref{crt:lattice}}. Hadamard's inequality gives
$\prod_{i=1}^j t_i\ge m^{j-1}$ for every $j$. Put $x_i=m/t_i$.
This decreasing sequence satisfies $x_i\le m/s$, and the product of the
terms exceeding one is at most $m$ by the corresponding initial-product
bound. Raise any term below one to one.

The resulting logarithms are between $0$ and $\log(m/s)$, with sum
at most $\log m$. Since $L\ge2$ and $m\ge s^2$, we can increase
their sum to $\log m$ within these limits. Transferring mass from a
smaller positive logarithm to a larger one until one reaches an endpoint
can only increase the sum of their exponentials, by convexity. The
extremal logarithms are therefore $\log(m/s),\log s,0,\ldots,0$,
up to permutation. Hence $\sum_i x_i\le m/s+s+L-2$.
Dividing by $m$ proves \eqref{crt:smin}.
\end{proof}

If $t_1=1$, Robinson's theorem for a major subsection gives
$\sum_{i\ge0}p^{2i}k_i(B)\le h$, where $k_i(B)$ counts the ordinary
characters of height $i$. More generally, Robinson's theorem bounds the left side by $h$ times
the smallest integer prime to $p$ represented by $A_b$, as stated in
Sambale, Theorem~4.6~\cite{ref-b81a7ab0}. This handles $L=1$, when $A_b=(1)$.
Otherwise the $t_i$ are positive integers, so $t_1\ge2$ in the
remaining case. With $s=2$, the hypothesis $m\ge2L$ implies
$m\ge4$, and \eqref{crt:smin} gives $k(B)\le h$.

At $u=1$ one has $L=l$ and $m\ge p$ when $l\ge2$, completing
\textup{Theorem~\ref{crt:main}}. A violation thus requires
\[
                    \sigma\ge5,\; p<2l\le2\sigma .
\]
\subsection{Examples in almost simple groups}
The following four blocks illustrate the normalization. In the degree
column, $u^{[n]}$ denotes $n$ characters of degree $uw$. Block
numbers in the first two rows use the table \texttt{U3(11).S3} in
the GAP Character Table Library~\cite{ref-1fc4b375}.
\begin{center}
\small
\begin{tabular}{@{}lrrrrll@{}}
\toprule
Group and block & $p$ & $h$ & $k$ & $l$ & degrees divided by $w$&$\sigma$\\
\midrule
$\operatorname{Aut}(\mathrm{PSU}_3(11)),\,4$&3&9&9&2&$1^{[6]},2^{[3]}$&2\\
$\operatorname{Aut}(\mathrm{PSU}_3(11)),\,3$&2&32&14&1&$1^{[8]},2^{[6]}$&1\\
$\mathrm{PGL}_3(16)\rtimes C_2$&5&25&20&2&$1^{[10]},2^{[10]}$&2\\
$\mathrm{PGL}_3(16^5)\rtimes C_{10}$&5&3125&166&2&
 $1^{[50]},2^{[50]},5^{[8]},10^{[58]}$&2\\
\bottomrule
\end{tabular}
\end{center}
For the two unitary blocks $w=1110$. The first has Cartan matrix
$\left(\begin{smallmatrix}6&3\\3&6\end{smallmatrix}\right)$
and defect group $C_3^2$, since its group has no element of order
nine.

The second has Cartan matrix $(32)$ and an ordinary character of
positive height. By Kessar--Malle, Theorem~1.1~\cite{ref-4d229e1d},
its defect group is nonabelian.

Here is a family yielding the last two rows. Let
$q=16^{5^j}$, $j\ge0$, $M=(q-1)_5=5^{j+1}$, and $G=\mathrm{PGL}_3(q)$.
In the dual $\mathrm{SL}_3(q)$ choose $s=\operatorname{diag}(1,\omega,\omega^{-1})$,
with $\omega$ of order three. Its centralizer is the split diagonal torus
$T^*$. By the torus case of Bonnaf\'e--Rouquier,
Th\'eor\`eme~11.8~\cite{ref-d0b1d022}, the modular series for $s$
is one block with one simple module. Its ordinary characters are indexed
by $t=(x,y,z)\in T^*_5$, $xyz=1$. The entries of $st$ have distinct
$5'$-parts, so each label is regular and distinct tuples yield
distinct classes. Split principal-series induction gives common degree
$w=(q+1)(q^2+q+1)$, the index of a Borel, prime to five.

The inverse-transpose graph automorphism $\gamma$ acts on the tuples by
$(x,y,z)\mapsto(x^{-1},z^{-1},y^{-1})$, the coordinate switch returning
$s^{-1}$ to $s$. It fixes precisely $M$ tuples.
Take $H=G\rtimes E$ with either $E=\langle\gamma\rangle$, or
$E=\langle\gamma\rangle\times\langle F\rangle$, where $F$ is the
field automorphism of exponent $16$, of order $5^j$.
In both cases $E$ is cyclic and has a free orbit on tuples.
In additive exponents the tuple $(1,0,-1)$ has this property: $16$
has order $5^j$ modulo $M$, and every element involving the graph
gives a nonzero second coordinate.

There is a unique upper block. To see this for a cyclic quotient of
either order, its ordinary linear twists act transitively on covering
blocks: the sum of one orbit of integral block idempotents is fixed by
all twists, so has zero coefficients off $G$. It is a nonzero central
idempotent under the chosen lower block, hence equals it. Induction from
the free orbit gives an irreducible character fixed by all twists,
so its block is the unique cover. The fixed label $t=1$ extends since
$E$ is cyclic, giving upper gcd $w$.

The other orbits contribute
$|E_t|$ characters of degree $w[E:E_t]$ per orbit. Hence the block
dimension is $|E|M^2w^2$. Its defect is full since $5\nmid w$, so
$h=|E|_5M^2$. The unique lower simple also extends over the cyclic
quotient; the latter has two simple modules in characteristic five.
This proves $\sigma=l=2$ in both families.

With graph alone the defect group is $C_M^2$, and $k=(M^2+3M)/2$.
Including the field gives the Sylow subgroup $C_M^2\rtimes C_{5^j}$,
nonabelian for $j\ge1$ since $F$ acts on diagonal entries by the
sixteenth power. At $j=1$, the field fixes $25$ tuples, graph fixes
$25$, and their common fixed set has size $5$. The numbers of
tuples with stabilizers of orders $10,5,2,1$ are respectively
$5,20,20,580$, giving the last table row.

\section{Reduction to affine groups and almost simple groups}\label{sec:reduction}

Fix a prime $p$, and choose a counterexample minimal in
the lexicographic order \eqref{eq:minimum}. An induction at strictly smaller
defect may use a larger group. We work over a splitting modular system
with complete valuation ring $\mathcal O$, fraction field $F$, and
residue field $k=\overline{\mathbb F}_p$, enlarging $F$ when necessary.
For an invariant block $b$ of $N\lhd G$, write $G[b]$ for the
elements of $G$ acting by inner automorphisms of $\mathcal O N b$.
This is Dade's ramification group, by
Murai, Lemma~2.1~\cite{ref-a45fdb0f}.

The odd-prime estimate below concerns a single component. We give the
reduction from its orbit estimate to an individual block, including
when the group acts on several component orbits at once. If $A$
acts on a finite set $X$, put
\[
 \mathcal{T}(A,X)=\sum_{x\in X/A} k(A_x)
     =\frac{1}{|A|}\sum_{\substack{g,h\in A\\gh=hg}}|X^{g,h}|.
\]
Here $X^{g,h}$ denotes the common fixed set. For $K$ acting on
$Y$ and a return $y$ normalizing $K$, set
\[
 F(K,y;Y)=
 \bigl|\{(g,x):g\in Ky,\ x\in Y,\ gx=x\}/K\bigr|.
\]
The action on pairs is by conjugation on the degree and by the given
action on $Y$. In the finite groups considered here $yK$
can have order larger than its induced permutation on the positions.

\begin{proposition}[Odd-prime component orbit estimate]\label{red:odd-orbits}
Let $b$ be a positive-defect block of a quasisimple group with
$p'$-centre at an odd prime, $D$ a defect group, and $d=|D|$.
Assume Brauer's inequality at defect order $d$ for all finite groups.
Take any subgroup of the block-preserving group automorphisms and let
$U$ be its image modulo inner automorphisms of the block order.
For every $p'$-subgroup $H\le U$,
\[
                   3|H|\,|\Irr(b)/H|\le d^2,
\]
except that no assertion is required for $p=3$ and
$D\cong C_3$ or $C_3^2$.
\end{proposition}

\textup{Proposition~\ref{red:odd-orbits}}, proved below using the
canonical-character pairing, supplies the number of labels that
can be chosen at the start of a moving cycle. For a transposition
at defect $C_3^2$, \textup{Proposition~\ref{red:nine}} counts the returning
labels in the pair directly.

\begin{proposition}[The two alternatives]\label{prop:two}
If $(G,B)$ minimizes \eqref{eq:minimum} among the counterexamples
at $p$, then either a faithful irreducible affine action
violates $k(V\rtimes H)\le |V||H|_p$, or there is a violating
block $a$ of a cyclic central $p'$-extension $X$ of a group
\[
 S\le J\le\Aut(S),\; S\ \text{nonabelian simple},\; p\nmid[J:S],
\]
with $\delta(a)=\delta(B)$ and
$[X:Z(X)]=|J|\le [G:Z(G)]$.
\end{proposition}

\subsection{Normal subgroups at a minimum}

Every block covered on a normal subgroup is invariant. Otherwise
Fong--Reynolds gives a block with the same ordinary count and defect~\cite{ref-7ed84143}
in a proper inertia subgroup containing $Z(G)$, hence at strictly
smaller central index. We use the following other covering facts.
Defect groups of a covered block are intersections with appropriate
upper defect groups. An invariant block has a weakly regular cover,
whose defect group maps onto a Sylow $p$-subgroup of the quotient.

At $p$-power index the cover is unique. A lower block also has a
unique cover when the centralizer of its defect group lies in the
normal subgroup. See
McKernon,
Propositions~3.1--3.2~\cite{ref-da52700c}. If $U$ is a central
$p$-subgroup and $b$ dominates $\bar b$ modulo $U$, then
$\delta(b)=|U|\delta(\bar b)$ by Navarro,
Theorem~9.10~\cite{ref-d269d4db}.

Suppose $O_p(G)\ne1$. Choose a minimal nonzero $G$-submodule
$V$ of $\Omega_1(Z(O_p(G)))$, and put $C=C_G(V)$, $Q=G/C$.
Let $d$ be the covered block of $C$ and $\bar d$ its block
modulo $V$. Every covering block has nonzero Brauer image at $V$.
These images are orthogonal central idempotents of $kC$ below $d$,
since the Brauer map fixes $d$. Thus $B$ is the unique cover and
\[
       \delta(B)=|Q|_p\delta(d)=|Q|_p|V|\delta(\bar d).
\]
For $\lambda\in\Irr(V)$, specialize $\mathcal O Cd$ at $\lambda$.
The result is a free $\mathcal O$-summand of the twisted group order
on $C/V$ obtained from a section.

Its cocycle values reduce to one,
so its modular fibre is $k(C/V)\bar d$. Its centre is saturated:
if a uniformizer times an element is central, so is the element.
The ordinary fibre consequently has at most $k(\bar d)$ characters.
Here we used that the dimension of a modular block centre is its
ordinary character count, by reduction of class sums and multiplication
by the block idempotent.

For $\theta\in\Irr(d\mid\lambda)$, ordinary Clifford theory gives
at most $k(Q_\theta)\le[Q_\lambda:Q_\theta]k(Q_\lambda)$ characters
over its orbit. The subgroup class-number inequality follows by counting
the classes of a subgroup contained in each ambient class. Summing
the orbit sizes gives
\[
 k(B)\le k(\bar d)\sum_{\lambda\in\Irr(V)/Q}k(Q_\lambda)
       = k(\bar d)\, k(V\rtimes Q).
\]
The equality holds since each linear character of $V$ extends to
its split inertia group. The smaller-defect induction gives
$k(\bar d)\le\delta(\bar d)$, so the faithful irreducible affine
group violates the asserted bound.

It has a unique block since the
translations are normal and self-centralizing, and their modular
group algebra has only one nonzero central idempotent. Its defect
is $|V||Q|_p$, forcing $\delta(\bar d)=1$ by least defect.
In particular $O_p(G)=V$. Moreover the centre of the affine group
is $V^Q=V\cap Z(G)$, and
$[V:V\cap Z(G)]\le[C:Z(G)]$. Its central index is therefore at
most that of $G$, and its order is $|G|/[C:V]$.
The last entry of \eqref{eq:minimum} forces $C=V$. This argument
allows a nonsplit original extension.

We may now assume $O_p(G)=1$ and put $Z=Z(G)$, a $p'$-group.
If $N\lhd G$ contains $Z$ properly and its covered block has
defect zero, the second Fong reduction produces a block of the same
defect and ordinary count on a central $p'$-extension of $G/N$.
Its central index is at most $[G:N]<[G:Z]$. The relevant Morita
equivalence has diagonal defect vertex by
Kessar,
Koshitani and Linckelmann, Proposition~2.1~\cite{ref-1a3bde49}. In particular
$O_{p'}(G)=Z$. Quotienting by a kernel of the central character
preserves the block and its defect, and decreases the group order
if the central index stays equal. Hence $Z$ is cyclic.

Since $O_p(G)=1$ and $O_{p'}(G)=Z$, we have $F(G)=Z$ and
$F^*(G)=ZE(G)$. The generalized Fitting subgroup contains its
centralizer. If $E(G)=1$, this gives $G=C_G(Z)\le Z$. Then $G$ is a
$p'$-group and $k(B)=1=\delta(B)$, contrary to the choice of
$(G,B)$. So there is at least one component. The centre of $E(G)$ is a normal
abelian $p'$-group and lies in $Z$. Since $Z$ is central,
$C_G(E(G))=C_{ZE(G)}(E(G))=Z\,Z(E(G))=Z$.
Thus $ZE(G)/Z$ is a direct product of nonabelian
simple groups.

In the prescribed central character the block of a
central product of components is the tensor of their block orders:
the central amalgamating $p'$-subgroup acts trivially on this
tensor sector. Its defect order is the product of the component
defect orders. The product of an orbit of defect-zero components
together with $Z$ would give the Fong reduction just excluded.
All component blocks therefore have positive defect. With at least
two components each individual defect order is less than $\delta(B)$.

\begin{lemma}[Descent over a $p$-solvable quotient]\label{red:chief}
If $N\lhd G$, $G/N$ is $p$-solvable, and $B$ covers a
prescribed block of $N$, there is an intermediate $N\le J\le G$
of $p'$-index over $N$ and a block $a$ of $J$ over that
block such that
\[
 \delta(a)\le\delta(B),\; \frac{k(B)}{\delta(B)}
                              \le \frac{k(a)}{\delta(a)} .
\]
If $p\mid[G:N]$ then $J<G$, and if also $Z(G)\le N$ then
$[J:Z(J)]<[G:Z(G)]$.
\end{lemma}
\begin{proof}
Induct on $[G:N]$, taking $J=G$ when that index is prime to $p$.
Take the highest $p$-chief factor $V=U/R$ above $N$. It is
elementary abelian and $G/U$ has order prime to $p$.

Schur--Zassenhaus gives $G/R=V\rtimes T$. Factoring by
$C_T(V)$, normal in this group, gives a quotient $G/M=V\rtimes H$
with $N\le M<G$ and $H$ acting faithfully and coprimely on $V$.
Choose a covered $M$-block $c$ above the prescribed block, by
restricting in two stages. If its inertia is proper, apply induction
there to its Fong--Reynolds correspondent. Otherwise $c$ is
invariant, the cover over the normal $V$-step is unique and weakly
regular, and the remaining $p'$-index preserves defect.

Hence
$\delta(B)=|V|\delta(c)$. Clifford theory and the subgroup
class-number inequality used above give
\[
 k(B)\le k(G/M)k(c)\le |V|k(c)
\]
by the coprime $k(GV)$ theorem of Gluck, Magaard, Riese and Schmid~\cite{ref-7f11f0ae}.
Induction on $(M,N)$ finishes the ratio comparison. The strict
central-index assertion follows from $Z(G)\le N\le J$
and $Z(G)\le Z(J)$.
\end{proof}

\begin{corollary}\label{red:characteristic-p}
Let $M\lhd G$, let $c$ be a $G$-invariant block of $M$,
and put $H=G/M$. If $1\ne P\lhd H$ is a $p$-group with
$C_H(P)\le P$, there is a unique $G$-block $B$ above $c$, and
\[
       \delta(B)=|H|_p\delta(c),\; k(B)\le k(H)k(c).
\]
In a minimum $(G,B)$ this forces $M=1$. In particular a minimum
with a complemented abelian $p$-chief factor is itself a faithful
primitive affine group in characteristic $p$.
\end{corollary}
\begin{proof}
Over the inverse image $K$ of $P$ there is a unique block
above $c$. It is invariant and has a defect group $D$ mapping
onto $P$ by weak regularity.

Thus $C_G(D)\le K$ and the
centralizer criterion gives uniqueness upstairs, hence weak
regularity and the stated defect. Clifford theory gives
$k(B)\le\mathcal T(H,\Irr(c))\le k(H)k(c)$, the last inequality
following from the commuting-pair sum. Applied with trivial lower
group this also shows that $H$ has just one block, of defect
$|H|_p$. Since $\delta(c)<\delta(B)$, a violation forces
$k(H)>|H|_p$. The central index of a quotient is at most the
original central index, so \eqref{eq:minimum} gives $M=1$.

For a complemented chief factor write $G/R=(U/R)\rtimes T$.
Quotient by $C_T(U/R)$ to obtain a faithful irreducible affine
quotient to which the preceding argument applies.
\end{proof}

\subsection{Character fibres over a normal \texorpdfstring{$p$-subgroup}{p-subgroup}}
The reduction at a normal elementary abelian subgroup admits a refinement
for a prescribed block and an arbitrary normal $p$-subgroup.
The refinement records the loss on each central-character fibre.
Let $P\ne1$ be a normal $p$-subgroup of a finite group $G$.
Put $C=C_G(P)$. Choose a block $B$ of $G$, a covered block
$b$ of $C$, and its inertia group $I=I_G(b)$. Since $P$
centralizes $C$, we have $PC\le I$. Write $\bar b$ for the
block of $C/Z(P)$ dominated by $b$.

For a block $a$ let
$\delta(a)$ denote its defect order and $k(a)=|\Irr(a)|$.
Write
\[
        Q=I/PC,\; V=P/\Phi(P),\;
        s=\#\{\text{$P$-conjugacy classes contained in }\Phi(P)\}.
\]
Conjugation embeds $Q$ in $\Out(P)$. Each of its $p'$-subgroups
acts faithfully on $V$, since the kernel of $\Aut(P)\to\Aut(V)$
is a $p$-group.

\begin{theorem}\label{nps:thm}
For any $p'$-subgroup $H\le Q$ one has
\[
\begin{split}
\delta(B)&=|P|\,|Q|_p\,\delta(\bar b),\\
k(B)&\le k(\bar b)[Q:H]\!
\left(s\,k(V\rtimes H)-\frac{s|V|-k(P)}{|H|}\right).
\end{split}
\]
Here $k(P)$ and $k(V\rtimes H)$ are ordinary group class numbers.
In particular
\[
 \frac{k(B)}{\delta(B)}
 \le\frac{k(\bar b)}{\delta(\bar b)}
       [Q:H]_{p'}\,\frac{s}{|\Phi(P)|}.
\]
Consequently, if $[Q:H]_{p'}s\le|\Phi(P)|$, Brauer's inequality
for the smaller-defect block $\bar b$ implies it for $B$. If
$Q$ has a Hall $p'$-subgroup and $P$ is nonabelian, then
$k(B)/\delta(B)< k(\bar b)/\delta(\bar b)$.
\end{theorem}

\begin{lemma}\label{nps:linear}
Let a finite $p'$-group $H\le\Out(P)$ act on $X=\Irr(P)$.
Then
\[
      \sum_{\theta\in X/H} k(H_\theta)
      \le s\,k(V\rtimes H)-(s|V|-k(P))/|H|.
\]
\end{lemma}
\begin{proof}
The group $L=\Irr(V)$ of linear characters acts on $X$ by
tensoring. The number of $L$-orbits is the dimension of its
invariant subspace in the class functions of $P$, since it permutes
the irreducible-character basis. In the class-indicator basis its
invariant subspace consists exactly of functions supported on
$\Phi(P)$. This gives $s$ orbits.

For $A\le H$ the action of $A$ on $P$'s characters respects
twists, so the $A$-fixed members of $X$ lie in $A$-stable
$L$-orbits. On such an orbit the stabilizer $L_\theta$ is
$A$-invariant, because $L$ is abelian. If the orbit has a fixed
point, use it as origin to identify the fixed set with
$(L/L_\theta)^A$. The map $L^A\to(L/L_\theta)^A$ is surjective:
for a fixed coset with representative $v$, the average
$|A|^{-1}\sum_{a\in A}av$ in the additive $p$-group $L$
is an invariant lift. Thus $|X^A|\le s|L^A|$.

For any finite group $H$ acting on a finite set $X$, double
counting pairs of commuting elements fixing a point gives
\[
   \sum_{\theta\in X/H}k(H_\theta)
      = |H|^{-1}\sum_{\substack{u,v\in H\\uv=vu}}
                   |X^{\langle u,v\rangle}|.
\]
For $X=L$ the left side is $k(V\rtimes H)$, by extension of each
linear character across its split inertia subgroup. Apply the orbit
bound to each commuting pair and use the exact $k(P)$ for the
pair $(1,1)$.
\end{proof}

\begin{proof}[Proof of \textup{Theorem~\ref{nps:thm}}]
Fong--Reynolds induction preserves the ordinary count and defect
upon replacing $G$ by $I$, so suppose $G=I$.
The block $b$ is central as an idempotent of $kG$, with $k$
an algebraically closed field of characteristic $p$. Its Brauer
image at $P$ is $b$ itself in $kC$. Each block of $G$ above
$b$ has a defect group containing $P$ and thus has nonzero
Brauer image at $P$. These images are orthogonal central
idempotents summing to $b$ in $kC$, so $B$ is the unique cover.

In particular it is the weakly regular cover. The normal-block
defect formula gives $\delta(B)=|G:C|_p\delta(b)$, and the central
$p$-quotient gives $\delta(b)=|Z(P)|\delta(\bar b)$.
Since $PC/C\simeq P/Z(P)$, these prove the defect formula.
For the ordinary inertia correspondence see Navarro, Theorem~9.14(b)~\cite{ref-d269d4db}.
For the defect group of the correspondent and the normal-block defect formula see
McKernon, Theorem~3.5 and Proposition~3.1(2)--(3)~\cite{ref-da52700c}.
For the central $p$-quotient see Navarro, Theorem~9.10~\cite{ref-d269d4db}.

For every $\lambda\in\Irr(Z(P))$, at most $k(\bar b)$
ordinary characters in $b$ lie over $\lambda$.
Indeed choose a splitting complete modular system with valuation
ring $\mathcal O$. Impose the central action $\lambda$ on
$\mathcal OC$ and cut by $b$. This is a direct summand of the
free $\mathcal O$-module on the cosets of $Z(P)$. Its generic
fibre has centre dimension $|\Irr(b\mid\lambda)|$.
Its special fibre is $k[C/Z(P)]\bar b$, since every value of
$\lambda$ reduces to one. The integral centre is saturated,
being the kernel of commutators in a torsion-free module, so its
rank is at most the dimension of the special-fibre centre.

The latter equals $k(\bar b)$: group-algebra class sums lift
a basis of the modular centre, and cutting by the block idempotent
preserves this surjectivity.

Ordinary characters of $PC$ over $b$ are pairs
$(\theta,\psi)$ with $\theta\in\Irr(P)$, $\psi\in\Irr(b)$
and equal central characters on $P\cap C=Z(P)$. This is the
central-product description, valid also when $P$ is abelian.
Each $\theta$ therefore has at most $k(\bar b)$ possible
partners. The number of irreducibles of $B$ over an orbit of a
pair is at most $k(Q_{\theta,\psi})$, by projective Clifford
theory and the regular-class bound. For $T\le U$ one has
$k(T)\le [U:T]k(U)$, since each $U$-class meets $T$ in
at most $[U:T]$ classes.

Sum over the $Q_\theta$-orbits on
partners and then over the $Q$-orbits on $\theta$. This gives
\[
         k(B)\le k(\bar b)\sum_{\theta\in X/Q} k(Q_\theta).
\]
For the estimate in the opposite direction $k(U)\le[U:T]k(T)$,
sum $|C_T(u)|$ over $u\in U$ in two orders and use
$|C_U(u)|\le[U:T]|C_T(u)|$. Choose one $H$-orbit in each
$Q$-orbit. Then $k(Q_\theta)\le[Q_\theta:H_\theta]k(H_\theta)
\le[Q:H]k(H_\theta)$, and summing also over the other $H$-orbits
can only increase the result. \textup{Lemma~\ref{nps:linear}} now proves the first
inequality.

The coprime $k(GV)$ theorem~\cite{ref-7f11f0ae} gives $k(V\rtimes H)\le|V|$.
Since $s$ orbits of size at most $|V|$ partition $X$,
$s|V|\ge k(P)$. Divide by the defect formula for the claimed ratio.
For Hall $H$, $[Q:H]_{p'}=1$. If $s<|\Phi(P)|$ the ratio
drops strictly. If $s=|\Phi(P)|$ and $P$ is nonabelian, the
subtracted term is positive since $s|V|=|P|>k(P)$. Finally,
$\delta(\bar b)<\delta(B)$ because $P\ne1$.
\end{proof}

\subsubsection{The image of the centre for a normal abelian subgroup}

Suppose $P$ is abelian, so $P\le C$, $Q=I/C$ and $\bar b$
is a block of $C/P$. Put $n=k(\bar b)$. For $U\le P$, let
$b_U$ be the block of $C/U$ dominated by $b$, and define
\[
 r_U=\dim_k\operatorname{im}\!\left(
 Z\bigl(k[C/U]b_U\bigr)\longrightarrow Z\bigl(k[C/P]\bar b\bigr)
 \right).
\]
The map is induced by the group quotient. In particular $r_P=n$.

\begin{theorem}\label{nps:thm:abelian-centre-image}
For each $\lambda\in\Irr(P)$ one has
$\lvert\Irr(b\mid\lambda)\rvert=r_{\ker\lambda}$. Consequently
\[
 \begin{aligned}
 k(B)&\le n\,k(P\rtimes Q)-
 \sum_{\substack{\lambda\in\Irr(P)/Q\\\lambda\ne1}}
       (n-r_{\ker\lambda})\,k(Q_\lambda),\\
 \delta(B)&=|P|\,|Q|_p\,\delta(\bar b).
 \end{aligned}
\]
If $P\le Z(G)$, this gives the exact formula
\[
 k(B)=\sum_{\substack{U\le P\\P/U\ \mathrm{cyclic}}}
                   \varphi(|P/U|)\,r_U .
\]
\end{theorem}
\begin{proof}
Fix $\lambda$, and put $U=\ker\lambda$, $D=C/U$ and $A=P/U$.
By the central $p$-quotient block theorem (Navarro,
\emph{Characters and Blocks of Finite Groups}, Theorem~9.10~\cite{ref-d269d4db}),
inflation identifies $\Irr(b_U)$ with the characters of $b$
whose kernels contain $U$. The linear character
$\lambda$ is inflated from a faithful character of $A=P/U$, so $A$
is cyclic.

Take a complete splitting $p$-modular system $(K,\mathcal O,k)$
and let $e$ be the integral block idempotent of $b_U$.
Multiplication by $A$ permutes the conjugacy-class sums of $D$.
The projection given by multiplication by $e$ commutes with this
action, so $M=eZ(\mathcal OD)=Z(e\mathcal OD)$ is a direct summand
of the resulting permutation $\mathcal OA$-lattice. Its orbit
summands $\mathcal O[A/T]$ are indecomposable. Indeed their
endomorphism rings are $\mathcal O[A/T]$, which are local since
$A/T$ is a $p$-group and $\mathcal O$ is complete.
Krull--Schmidt for lattices over a complete discrete valuation ring
therefore expresses $M$ as a direct sum of such orbit lattices.

In $K\otimes_{\mathcal O}M$, the primitive central idempotents indexed by $\Irr(b_U)$
are eigenvectors for $A$, with eigenvalues given by the corresponding
central characters. The faithful character $\lambda$ of $A$
occurs once in $K[A/T]$ for $T=1$ and has multiplicity zero
otherwise. Thus its multiplicity on the generic fibre counts the regular
summands of $M$.

The class-sum basis of $Z(\mathcal OD)$ reduces to the class-sum
basis of $Z(kD)$. Cutting by $e$ commutes with reduction, so
$k\otimes_{\mathcal O}M=Z(kD b_U)$. On $k[A/T]$ the norm
$N_A=\sum_{a\in A}a$ has rank one for $T=1$ and vanishes for
$T\ne1$, since every coefficient in the orbit sum is then divisible
by $p$. On $kD$, multiplication by $N_A$ is the composite of
the quotient $kD\to k[D/A]$ with the injective linear map
$gA\mapsto\sum_{a\in A}ag$. Its rank on the block centre is
therefore precisely $r_U$.

This proves the fibre identity. For a
class-sum computation of $r_U$, observe that a conjugacy class of $D/A$
contributes its class sum to the image of $Z(kD)$ exactly when it
splits into $|A|$ classes in $D$. In every other case the fibre
size on each class upstairs is divisible by $p$. The image on the
selected block is the span of the resulting class sums multiplied by
$\bar b$.

As in \textup{Theorem~\ref{nps:thm}}, pass to $I$ by Fong--Reynolds, where the
cover of $b$ is unique. A $Q_\lambda$-orbit of length $j$ on
$\Irr(b\mid\lambda)$, with representative $\theta$, contributes
at most $k(Q_\theta)\le j\,k(Q_\lambda)$ by projective Clifford
theory and class splitting. Summing those orbits gives at most
$r_{\ker\lambda} k(Q_\lambda)$ per $Q$-orbit of $\lambda$.
Since $\lambda$ extends to $P\rtimes Q_\lambda$, one has
$\sum_{\lambda\in\Irr(P)/Q}k(Q_\lambda)=k(P\rtimes Q)$.
Subtraction gives the stated estimate. The defect formula is
\textup{Theorem~\ref{nps:thm}}. For central $P$ sum the fibre identities and
group characters by their kernels.
\end{proof}

If $P$ is elementary abelian and $H$ is a Hall $p'$-subgroup
of $Q$, the index bound for class numbers and the coprime $k(GV)$
theorem give $k(P\rtimes Q)\le |Q|_p\,k(P\rtimes H)\le |Q|_p|P|$.
Thus $k(B)/\delta(B)<n/\delta(\bar b)$ whenever some fibre has
$r_{\ker\lambda}<n$.

\begin{corollary}\label{nps:cor:normal-prime-order}
Suppose $|P|=p$. Put $h=|Q|$, $Y=\Irr(\bar b)$ and $r=r_1$.
Then $Q$ is cyclic of order dividing $p-1$ and
\[
   k(B)=\frac{\sum_{\theta\in Y}|Q_\theta|^2+(p-1)r}{h},
   \; \delta(B)=p\,\delta(\bar b).
\]
In particular,
\[
 \frac{k(B)}{\delta(B)}
 \le\frac{h+(p-1)/h}{p}\,\frac{n}{\delta(\bar b)}
 \le\frac{n}{\delta(\bar b)}.
\]
Equality between the first and last ratios holds exactly when
$h\in\{1,p-1\}$, $Q$ fixes $Y$ pointwise and $r=n$.
\end{corollary}
\begin{proof}
The inclusion $Q\le\Aut(P)$ gives the assertion about $h$.
Each $\theta\in Y$ extends to its inertia group since its inertia
quotient $Q_\theta$ is cyclic. Clifford theory thus gives
$|Q_\theta|$ irreducible characters per $Q$-orbit, all in the
unique covering block in $I$.

Summing over $Y$ gives
$h^{-1}\sum_\theta |Q_\theta|^2$. Every nonidentity element of
$Q$ acts without fixed points on $\Irr(P)\setminus\{1\}$.
Hence every character in the nontrivial fibres has inertia group
$C$ and induces irreducibly to $I$. There are $(p-1)r/h$
such orbits by \textup{Theorem~\ref{nps:thm:abelian-centre-image}}. This proves
the count, including for nonsplit extensions. The defect formula
uses $p\nmid h$. For the inequalities and the equality criterion
observe that
\[
 \begin{aligned}
 phn-hk(B)={}&(h-1)(p-1-h)n\\
 &+\sum_{\theta\in Y}(h^2-|Q_\theta|^2)+(p-1)(n-r).
 \end{aligned}
\]
Each term on the right is nonnegative.

The coefficient at fixed $h$
is attained by tensoring an arbitrary block with the unique block
of $C_p\rtimes C_h$, where $C_h$ acts faithfully.
\end{proof}

For central $P$ of order $p$, the formula becomes
$k(B)=n+(p-1)r$. In particular, for a central involution
\[
 k(B)-\delta(B)
    = 2\bigl(k(\bar b)-\delta(\bar b)\bigr)-(n-r).
\]
Thus the codimension of the centre image gives the exact correction
to the central quotient estimate. For $Q_8$ only the identity class
of $Q_8/Z(Q_8)$ splits, giving $n=4$, $r=1$ and $k(B)=5$.

For a noncentral example let $p$ be odd, take $C$ extraspecial
of order $p^3$ and exponent $p$, and write
$P=Z(C)=\langle[x,y]\rangle$ for generators $x,y$ of $C$.
An element $a\in\mathbb F_p^\times$ of order $h>1$ defines the
action $x\mapsto x^a,\ y\mapsto y$ of $C_h$. In
$G=C\rtimes C_h$ one has $C_G(P)=C$, so $G$ has a unique block.
Only the identity coset in $C/P$ splits, giving $n=p^2$ and $r=1$.
The action on $\Irr(C/P)$ fixes $p$ labels and is free on the
rest. Consequently $k(B)=ph+(p^2-1)/h$ and $\delta(B)=p^3$.
For $p=5$ and $h=2$ these numbers are $22$ and $125$.

\subsubsection{A family without a Hall subgroup}
Let $p=2$, $P=D_{16}^{\,5}\times C_2^n$ for $n\ge1$,
with $D_{16}$ dihedral of order sixteen. Let
$Q=\mathfrak A_5\times C_{2^n-1}$ act by permuting the five
dihedral factors and by the nonzero scalars on $\mathbb F_{2^n}$
respectively. Such an outer action is realized by the split
extension, and the theorem allows any $G$ with these $P,Q$.
A Hall odd-order subgroup would project to a subgroup
of $\mathfrak A_5$ of order fifteen. Such a subgroup would be
cyclic, whereas $\mathfrak A_5$ has no element of order fifteen.

Take $H=C_5\times C_{2^n-1}$; then $[Q:H]_{2'}=3$.
The Frattini subgroup of $D_{16}$ is cyclic of order four;
its elements form three classes under inversion. Consequently
\[
             \frac{k(B)}{\delta(B)}
          \le 3(3/4)^5\,\frac{k(\bar b)}{\delta(\bar b)}
          =\frac{729}{1024}\,\frac{k(\bar b)}{\delta(\bar b)} .
\]
The comparison is uniform even as the odd scalar group grows.
For a least counterexample $\bar b$ already satisfies the
conjecture, ruling out this entire normal-subgroup configuration.

\subsection{The relative block and a moving orbit}

\begin{lemma}\label{red:relative}
Let $b$ be an invariant block of $N\lhd L$, let $\beta$ cover
$b$, and put $M=L[b]$. Choose a block $c$ of $M$ below
$\beta$ and above $b$. Put $I=I_L(c)$, $K=I/M$.
There is a single block $c_0$ of a cyclic central $p'$-extension
of $M/N$ such that
\begin{equation}\label{red:fibres}
 |\Irr(c\mid\theta)|\le k(c_0)\;(\theta\in\Irr(b)),\;
 \delta(\beta)=|K|_p\delta(c_0)\delta(b).
\end{equation}
If a return $y$ normalizes $N,L$ and stabilizes $b,\beta,c$,
then
\begin{equation}\label{red:return}
 |\Irr(\beta)^y|\le k(c_0)F(K,y;\Irr(b)).
\end{equation}
\end{lemma}
\begin{proof}
Write $A=\mathcal O Nb$ and $Z_A=Z(A)$. Choosing, in each grade
of $\mathcal O Mb$, a unit centralizing $A$ identifies its
centralizer with $T=(Z_A)_\alpha[M/N]$, and
$\mathcal O Mb=A\otimes_{Z_A}T$.

Its centre is $Z(T)$. The
primitive idempotent for $c$ therefore selects a primitive central
idempotent of $T$. The ring $Z_A$ is complete local. Primitive
central idempotents correspond under reduction to $k$, since
idempotents lift and both off-diagonal corners of a lifted central idempotent
vanish by Nakayama's lemma. Lift the values of the reduced cocycle
by Teichm\"uller units. They generate a finite cyclic $p'$-group,
and the reduced selected summand is the modular block of a central
extension in its prescribed scalar character.

This defines $c_0$.

Over $\theta$ the $A$-factor is a matrix algebra. The ordinary
count over $\theta$ is the generic centre dimension of the
specialization of the selected summand of $T$ at the central
character of $\theta$. This order is free over $\mathcal O$
and has modular fibre $k c_0$, where $k c_0$ denotes the block
algebra in the central extension. Saturation of its integral centre
bounds the dimension by $\dim_k Z(k c_0)=k(c_0)$.
The relative defect calculation gives
$\delta(c)=\delta(b)\delta(c_0)$, by
K\"ulshammer, Proposition~6~\cite{ref-9602d088}. As $I[b]=M$,
Murai, Theorem~3.5(i)~\cite{ref-a45fdb0f}
gives a unique cover of $c$ in $I$. It is weakly regular, and
Fong--Reynolds gives the defect stated in \eqref{red:fibres}.

The passage to $I$ is $y$-equivariant. Extend scalars to the
splitting field, and let $C_M$ and $C_I$ be the resulting algebras of
$\mathcal OMc$ and $\mathcal OIc$. The unique cover in $I$
has idempotent $c$. In the returning bimodule $C_I y$, the
subspace commuting with $C_I$ has dimension
$|\Irr(\beta)^y|$. Indeed, on decomposing $C_I$ into matrix
summands, Schur's lemma gives one dimension for each summand fixed
by $y$. To compute this subspace, centralize $C_M$ first.

In each degree $g\in Ky$, the same argument gives one line for
each $\chi\in\Irr(c)$ fixed by $g$. It remains to take invariants
under conjugation by $I$, since $C_I$ is spanned by the elements
of $Ic$. On these lines this action
factors through $K=I/M$ and permutes them up to scalar. Each
$K$-orbit of pairs $(g,\chi)$ contributes at most one dimension. Each $\chi$
restricts homogeneously to $N$, since $M$ acts inner on $A$.
Project the pairs to $\Irr(b)$ and use Burnside's formula
on the conjugation action.

Each simultaneous fixed set in the
numerator grows at most by the factor $k(c_0)$ that bounds the
character fibres in \eqref{red:fibres}. This proves \eqref{red:return}, including
nonsplit Clifford algebras.
\end{proof}

\begin{lemma}\label{red:support}
Let a minimum permute a component orbit of size $t>1$. Write $d$
for its component defect order, $X$ for its ordinary labels, and
$U$ for the effective group on the integral component block order.
Identify conjugate copies by transport. If on every single moving
cycle of length $a\ge2$ and for every position-fixing subgroup
$J\le U^a$ and group-induced return $y$ normalizing $J$ one has
\begin{equation}\label{red:cycle}
                      F(J,y;X^a)\le |J|_p(d/\sqrt3)^a,
\end{equation}
then the chosen orbit excludes the minimum.
\end{lemma}
\begin{proof}
Let $L$ fix the positions of this orbit, $P=G/L$, and take its
invariant lower block $\beta$ in $L$.

For any subgroup $P'$
of the position group and $s(v)$ the support size, one has
\[
            k(P')\le |P'|^{-1}\sum_{v\in P'}3^{s(v)/2}.
\]
Delete fixed points. On deleting a two-point orbit, the kernel
on the complement is trivial or $C_2$. In the latter case the pair has
mean contribution two on each fibre. Each class of the quotient has
at most two classes above it, so the class number at most doubles.
For a trivial kernel the class number is unchanged, and deleting
the pair does not increase any support. With all remaining orbit lengths
$b_i\ge3$, successive projection and
Garonzi--Mar\'oti, Theorem~1.1~\cite{ref-1f419581} bound the class number by
$\prod_i3^{(b_i-1)/2}$, using the elementary bound three in
degree three and $5^{(b_i-1)/3}$ in degree at least four.

Burnside's lemma gives mean support $\sum_i(b_i-1)$. Convexity
gives the assertion. Apply it to the ordinary inertia groups on
$\Irr(\beta)$. The number of projective simples is bounded by
ordinary class number, by the regular conjugacy class formula.
Summation over the label orbits gives
\begin{equation}\label{red:average}
           k(B)\le |P|^{-1}\sum_{v\in P}3^{s(v)/2}|\Irr(\beta)^v|.
\end{equation}
The identity contribution is at most $\delta(\beta)$ by
\eqref{eq:minimum}, since $Z(G)\le L<G$.

For $v\ne1$ form the product $N$ of the $s=s(v)$ components
moved by $v$. It is normal in $L\langle y\rangle$ for a lift
$y$ of $v$. In the $G$-invariant block of $E(G)$ below $B$,
transport carries each component block to the block on its image.
Their tensor block $b$ on the moved components is therefore
$L\langle y\rangle$-invariant. To see that $\beta$ covers $b$, restrict a character of $B$
first to $E(G)$ and then to $N$. Its restriction contains a
constituent in $b$, while all its constituents on $L$ belong to
$\beta$.

In the selected central character, amalgamation preserves
$\Irr(b)=X^s$ and $\delta(b)=d^s$. Apply \textup{Lemma~\ref{red:relative}}.
The blocks of $M=L[b]$ below $\beta$ form one $L$-orbit,
so multiplication of $y$ by an element of $L$ makes $c$
stable without changing its action on $\Irr(\beta)$.
The group $K=I_L(c)/M$ embeds in the product of the effective
actors on these $s$ positions. To see the kernel assertion,
an inner tensor automorphism has regular twisted bimodule.
Restriction to a single factor gives isomorphic nonzero multiples
of its ordinary and twisted regular bimodules, since the other
orders are free over $\mathcal O$.

Krull--Schmidt cancellation
makes the two factor bimodules isomorphic. The converse follows by
multiplying inner implementers.

For several cycles, project the loops onto one cycle. Over a
representative projected loop with a lift the possible degrees
form one coset of the projection kernel $J_0$. Every original
orbit over that projected orbit meets the chosen fibre. Its number
of orbits is thus bounded by the number of $J_0$-orbits in the
fibre. The lifted return normalizes $J_0$, which embeds in the
remaining positions. Iteration of \eqref{red:cycle}, multiplying the
$p$-parts in each exact sequence, gives
$F(K,y;X^s)\le |K|_p(d/\sqrt3)^s$.

Since $\delta(b)=d^s>1$,
\eqref{red:fibres} gives $\delta(c_0)<\delta(B)$. Substituting
$k(c_0)\le\delta(c_0)$ by induction in \eqref{red:return} and using
the same defect identity gives
$3^{s/2}|\Irr(\beta)^v|\le\delta(\beta)$.
\Eqref{red:average} excludes $B$. Components outside
the support have remained in $L$ throughout.
\end{proof}

\subsection{Single cycles}

On one cycle the tuples fixed by $g\in Jy$ are determined by
their first entry. The same projection embeds $C_J(g)$ into $U$.
Burnside's formula for $F$ can be written
\[
 \frac{1}{|J|}\sum_{g\in Jy}|C_J(g)|\,
                |(X^a)^g/C_J(g)|.
\]
The position-fixing group $J$ embeds in a direct product of
sections of the outer automorphism group of the simple component, so
it is solvable by Schreier's theorem. The group generated by $J$
and the one return $y$ is solvable as well, since its quotient
by $J$ is cyclic. The full permutation group on the component
orbit can be arbitrary. Passing to a Hall
$p'$-subgroup of $C_J(g)$ gives
\begin{equation}\label{red:mass}
       F(J,y;X^a)\le |J|_p
          \max_{\substack{H\le U\\p\nmid |H|}}|H|\,|X/H|.
\end{equation}
Thus \textup{Proposition~\ref{red:odd-orbits}} gives \eqref{red:cycle} on
every moving length in its range.

There is a second estimate when $a$ is a power of $p$:
\begin{equation}\label{red:power}
       F(J,y;X^a)\le |J|_p
          \max_{\substack{H\le U\\p\nmid|H|}}\mathcal T(H,X).
\end{equation}
To prove it, let $\pi:J\langle y\rangle\to\langle yJ\rangle$
be the degree map and write $\pi(y)=uv$ as its commuting $p$-
and $p'$-parts. For a loop $g$ write $g=th$ similarly,
so $\pi(t)=u$, $\pi(h)=v$, and both parts fix its tuple.
The Sylow $p$-subgroups in $\pi^{-1}(\langle u\rangle)$
are conjugate under $J$, since any one supplements $J$.
In a fixed Sylow subgroup there are exactly $|J|_p$ elements
over $u$. Fix one representative $t$ and set $J_0=C_J(t)$.

The centralizer of $t$ above $\langle v\rangle$ is solvable.
When a loop occurs its Hall $p'$-subgroup $M_0$ maps onto
$\langle v\rangle$. By Hall conjugacy each $h$ is
$J_0$-conjugate into $M_0$. With $H=M_0\cap J_0$ and
$r\in M_0$ over $v$, the remaining orbit count is at most
$F(H,r;(X^a)^t)$. For any finite $H$-set $Y$ with return
$r$, one has $F(H,r;Y)\le\mathcal T(H,Y)$. Indeed, on an
$r$-stable orbit choose a point $x$ and a lift $r_0$ fixing it. Burnside's
formula on $H_xr_0$ counts the conjugacy classes of $H_x$
preserved by $r_0$, at most $k(H_x)$.

Here $t$ acts
transitively on positions since $h$ has $p'$-order. Evaluation
at one position embeds $H$ in $U$ and $(X^a)^t$ in $X$
as an $H$-set. Summing over $t$ proves \eqref{red:power}.
This argument permits every order of $\pi(y)$.

We need two consequences of the local canonical-character pairing.
For any effective group $H$ of group-induced automorphisms of a
block $b$ with defect $D$, take the semidirect product $Y$
of the component $N$ with an automorphism preimage of $H$.
Let $P=N_Y(D)_\eta$, where $\eta$ is the canonical character
of the chosen maximal pair. Set $P_0=P\cap N$,
$K=P\cap DC_Y(D)$, $W=P/K$, $E=P_0K/K$.
The group $E$ is the lower inertial quotient and
$W\le\Out(D)$.

Conjugacy of maximal pairs gives $Y=NP$.
Since $K$ and $P_0$ are normal in $P$, we have
$[K,P_0]\le P_0\cap K=DC_N(D)$, so the Dade--Isaacs pairing
$\langle\!\langle k,h\rangle\!\rangle_\eta$ is defined for $k\in K$ and
$h\in P_0$. It is trivial when $k$ or $h$ lies in $DC_N(D)$.
Let $P_0^\perp\cap K$ be the set of $k\in K$ with
$\langle\!\langle k,h\rangle\!\rangle_\eta=1$ for all $h\in P_0$.
By Malle--Navarro--Sp\"ath, Section~4 and Theorem~4.2(a)~\cite{ref-915c839c},
the pairing is multiplicative in each variable and
$Y[b]=N(P_0^\perp\cap K)$.

Thus $H\cong Y/Y[b]$
maps onto $Y/NK\cong W/E$ with kernel $C\cong K/(P_0^\perp\cap K)$.
Pairing with $P_0$ embeds $C$ in the group of linear characters of
$P_0/(P_0\cap K)\cong E$ and commutes with conjugation by $P$.
Hence
\[
  1\longrightarrow C\longrightarrow H\longrightarrow W/E
    \longrightarrow1,\; C\hookrightarrow\operatorname{Hom}(E,\mathbb C^\times).
\]
In particular $|H|\mid |W|$. For $H$ a $p'$-group, $W$
also has $p'$-order and acts faithfully on $D/\Phi(D)$.
Suppose $p=2$, $D\ne1$ and $H$ is abelian of odd order. Then
$H$ centralizes $C$. Since $P$ maps onto $H$ and the embedding
of $C$ commutes with conjugation by $P$, the characters in the
image of $C$ are $W$-invariant and trivial on $[E,W]$.

Hence
$|C|\le|E/[E,W]|$ and $|H|=|C|\,|W/E|\le|W/[E,W]|$. As $W/E$
is abelian, $\gamma_3(W)\le[E,W]$. The group $W$ has odd order,
so it is solvable by the Feit--Thompson theorem. It acts faithfully
and completely reducibly on the nonzero space $D/\Phi(D)$, so
Keller--Yang, Theorem~1.1~\cite{ref-c209b9cb} gives
\begin{equation}\label{red:abelian}
             |H|\le |W/[E,W]|\le |W/\gamma_3(W)|<|D/\Phi(D)|.
\end{equation}

At any prime and for every effective cyclic $p'$-group $C$,
smaller-defect induction implies
\begin{equation}\label{red:cyclic}
                   \mathcal T(C,X)\le d,\; |X|\le d .
\end{equation}
Indeed lift a generator to a group-induced automorphism of $p'$-order,
taking a suitable power of the $p'$-part of any lift, and call the
resulting cyclic group $\widehat C$, with inner kernel $R$.
In $N\rtimes\widehat C$ the inertia quotient of an ordinary lower
character is cyclic. Ordinary Clifford theory therefore counts
$|R|\mathcal T(C,X)$ characters above $b$. There are at most
$|R|$ blocks on its ramification group above $b$, by the
relative algebra of rank $|R|$ over the local centre. Each has
a unique cover in its inertia by Murai's theorem~\cite{ref-a45fdb0f}. Every resulting
block has defect $d<\delta(B)$, giving \eqref{red:cyclic}.

\subsection{Ordinary character orbits at an odd prime}\label{red:orb-sec}

We prove the estimate in \textup{Proposition~\ref{red:odd-orbits}}. Throughout
this subsection $X=\Irr(b)$, $d=|D|=p^u$, $z=|D/\Phi(D)|$,
$H$ is an effective group of order prime to $p$, and
$n_H=|X/H|$. We assume the inequality for blocks of defect order
$d$, as in that proposition. The two group-theoretic inputs from
the reduction are the canonical-character pairing preceding
\eqref{red:abelian} and the cyclic comparisons \eqref{red:cyclic}.
In particular these comparisons hold also for cyclic subgroups
having no fixed character of $b$.

\begin{lemma}\label{red:orb-budget}
Let $A\le H$ be abelian with invariant factors $s\mid t$
(allow $s=1$), and $j=[H:A]$. Set
\[
 \omega(s,t)=s\prod_{\ell^a\parallel t/s}
             \left(1+\frac{a(\ell-1)}{\ell+1}\right).
\]
Then $st<z$, $st\,n_H\le d\,\omega(s,t)\le d\sqrt{st}$.
Consequently $9j^2\le d|\Phi(D)|$ implies $3|H|n_H<d^2$.
For noncyclic $D$ one also has $p|H|\le(z-1)(z-p)$.
If $|H|\ge3$, then $2n_H\le d$.
\end{lemma}
\begin{proof}
Apply the canonical-character pairing to $A$. In its local group
$W$, with inertial quotient $E$, the kernel in $A$ over
$W/E$ embeds equivariantly in the linear characters of $E$.

Since $A$ is abelian those characters annihilate $[E,W]$;
hence $|A|\le|W/[E,W]|$. This quotient has class at most two.
A subgroup minimal among those surjecting onto it has Frattini
kernel and is nilpotent: its Frattini quotient is a quotient of
a nilpotent group. This subgroup still acts faithfully and
coprimely on $D/\Phi(D)$. Its largest quotient of class at most
two has order less than $z$, by
Keller--Yang, Theorem~1.1~\cite{ref-c209b9cb}.

Embed $A=C_t\times (t/s)C_t$ in $T=C_t^2$. Choose a cyclic
subgroup $C$ of order $t$ uniformly in $T$ and set
$b_C=|A\cap C|$. For every $T$-set $Y$,
$\mathbb E_C\mathcal T(C,Y)=t|Y/T|$. Indeed, group the commuting
pairs in $C^2$ by the order $a$ of the subgroup they generate.
There are $a^2\prod_{\ell\mid a}(1-\ell^{-2})$ such pairs,
the number of elements of order $a$ in $T$. The order-$a$
subgroup of $C$ is uniformly distributed among those cyclic
subgroups in $T$, by change of basis on primitive vectors.

Burnside's orbit formula now gives the identity. For $Y=T\times_A X$
the $C$-orbits on the coset space $T/A$ have number
$t b_C/|A|$, and on each the stabilizer contributes
$\mathcal T(A\cap C,X)$. Hence
\[
 |A||X/A|=\mathbb E_C b_C\mathcal T(A\cap C,X)
                \le d\,\mathbb E_C b_C .
\]
Taking the singleton in the equality gives $\mathbb E b_C^2=|A|$.
For the first moment write a generator of $C$ as a uniformly
chosen primitive pair $(x,y)$ modulo $t$. Then
$b_C=s\gcd(y,t/s)$; for $\ell^a\parallel t/s$,
$\Pr(\ell^i\mid y)=\ell^{1-i}/(\ell+1)$ for $1\le i\le a$.
Summation and the Chinese remainder theorem give $\mathbb E b_C
=\omega(s,t)$.

The two bounds follow from $n_H\le |X/A|$.

For the independent-pair bound take the local group $W$ for $H$
itself, so $|H|\mid|W|$. Its faithful coprime action has a base
of two vectors by Halasi--Podoski, Theorem~1.1~\cite{ref-d21d867e}. If a single vector is a base,
add an independent vector. On the $W$-orbits of independent
ordered bases for the action, a change-of-basis stabilizer in
$\operatorname{GL}_2(p)$ embeds in $W$: the change has a unique
compensating group element and the two vectors are independent.
Every such orbit of orbits has size divisible by $p$; the set of
these ordered pairs therefore has at least $p|W|$ elements.

Finally, if $H$ contains $C_t$, $t\ge3$, each orbit of length
$l$ contributes $l+t/l\ge4$ to the trivial and cyclic tests
together. Otherwise $|H|\ge3$ gives a four-group. On each of
its transitive sets, of size one, two or four, its three involution
tests contribute six in total. This proves the last assertion.
\end{proof}

\phantomsection The index supplied by the component. Outside the linear and unitary families there is an abelian subgroup
of $H$ on at most two generators of index $j\le2$, except for
split $D_4$ in odd characteristic, where $j\le6$ and $s\le4$.
At three one can take $j\le2$ there also. Indeed $H$ is a
section of a Hall $p'$-subgroup of the solvable outer stabilizer:
the quasisimple component is perfect, so its automorphisms inject
into the automorphisms of its simple quotient.

Use the diagonal,
diagram and field description
(Lucchini--Marion--Tracey, Table~2 and Proposition~3.11~\cite{ref-eb76b425};
Burness--Guralnick--Harper, Lemmas~3.10 and~3.12~\cite{ref-cf6ad6da}).
In split $D_n$ of even rank over a field of odd order, the field
automorphisms commute with the diagonal and diagram automorphisms.
The latter generate a dihedral group of order eight for $n>4$,
and $S_4$ for $n=4$. A cyclic subgroup of order four has index
two or six, respectively. At $p=3$ the projection in $S_4$ lies in
a Sylow two-subgroup, which has a cyclic subgroup of index two.

In even characteristic the diagonal group is trivial. The diagram
group is cyclic for $n>4$, and has a cyclic subgroup of index two
for $n=4$. These cyclic groups commute with the field automorphisms.
For split odd $D$ and split $E_6$,
the field acts on the cyclic diagonal of order at most four or
three by a sign, and the diagram acts by inversion. Adjust a field
generator by the diagram involution to centralize the diagonal.
The two twisted forms have cyclic field-diagram quotient and the
action on their cyclic diagonal has order at most two.

All other
types have diagonal of order at most two and a cyclic field-diagram
group, or no diagonal and at most an additional commuting diagram
involution. Subgroups and quotients inherit the asserted index and
generator bounds. This also covers the alternating and sporadic
outer groups.

For a natural special linear or unitary component in defining
characteristic $q=p^f$, positive defect is full, by Humphreys'
defining-characteristic block theorem. In degree two the outer
group is abelian of rank at most two. From degree three on a Sylow
subgroup contains the unipotent group on a split or unitary
three-space. Its commutator has order $q$ (in the unitary model
the commutators span the trace-zero line); thus $|\Phi(D)|\ge q$.
The intersection of $H$ with the effective diagonal group is
cyclic of index $j\le2f$, by the field and diagram orders.

Since $d\ge q^3$, $9j^2\le36f^2\le q^4\le d|\Phi(D)|$.
The exceptional-multiplier presentations of type $A$ in
\textup{Proposition~\ref{soc:multipliers}} have outer order at most twelve,
with prime divisors among two and three. For $d\ge36$ the
trivial bound $n_H\le d$ suffices. At $d=25,27$ use the
last assertion of \textup{Lemma~\ref{red:orb-budget}}, with $|H|\le12,8$,
respectively. The smaller cyclic defects are treated below.

\begin{lemma}\label{red:orb-matrix-index}
For a natural special linear or unitary component in cross
characteristic, let $T$ be the intersection of $H$ with the
image of the block-stabilizing diagonal automorphisms. Then there is
$y\in H$ such that $A=\langle T,y^k\rangle$ is abelian of
index $j=ak$ in $H$, where $a\in\{1,2\}$ and $k$ is the
order of the action of $y$ on the cyclic group $T$.
One may take $k\le u+1$. If some primary has weight at least
$p$, one may also take $k\le h$, the number of such primaries.

\end{lemma}
\begin{proof}
Write $N=\operatorname{SL}_n^\epsilon(q)$, $G_1=
\operatorname{GL}_n^\epsilon(q)$; lift a chosen component block
through its central quotient to $N$, and take a covering matrix
block $a_1$. Let $S_1$ be its group of determinant self-twists
of prime-to-$p$ order. We first justify $|T|\mid |S_1|$.
Take $M/N$ to be the Hall $p'$-subgroup of $G_1/N$ and let
$c$ be the $M$-block below $a_1$ covering the selected block
of $N$. The distinct determinant twists of $c$ are orthogonal,
and their sum is the orbit idempotent of the selected $N$-block:
the sum is supported on $N$, is $M$-central and covers exactly
this orbit.

If $v\in M/N$ annihilates the twist stabilizer of
$c$, weight this sum by $\chi(v)^{-1}$ on the $\chi$-translate.
The resulting homogeneous central element is a unit on the orbit
idempotent. Cutting by the selected $N$-block shows that $v$
stabilizes it and acts inner on its order. Thus the effective image of the diagonal
stabilizer in $M/N$ has order dividing that of the twist
stabilizer. As $M/N$ is the Hall $p'$-subgroup of $G_1/N$,
this divisibility also holds for $|T|$ after descent.

Each stabilizing twist extends uniquely as a prime-to-$p$
character of $G_1/N$; $a_1$ is the unique cover of $c$
at $p$-power index. All blocks of $G_1$ over the chosen
$N$-block are consequently one orbit of tame twists. Inner
automorphisms descend under the central quotient. The standard
matrix automorphisms lift every group-induced outer automorphism
here, after omitting the exceptional presentations already treated.

Since the diagonal subgroup is normal in the outer group, its
intersection with the block stabilizer has normal image in the
effective block stabilizer, and $T$ is normal in $H$.
Modulo diagonals the outer group has a cyclic subgroup of index at
most two. In split type one can take the field subgroup. The
quotient $H/T$ is a section of this outer quotient, so it has a
cyclic subgroup $H_0/T$ of index $a\le2$. Choose $y\in H_0$
whose image generates $H_0/T$, and take a matrix automorphism
lifting $y$.

The power action of this lift on $T$ has order
$k$ dividing the order of its power action on $S_1$.
By Denoncin, Proposition~3.5~\cite{ref-c23fbb6b}, the determinant
twist dual to a rational scalar $\zeta$ sends the ordinary label
$(\sigma,\mu)$ to $(\zeta\sigma,\zeta\mu)$. For $\zeta$ of
prime-to-$p$ order, the same translation of the decorated block
labels follows from Fong--Srinivasan, Theorems~(5D) and~(7A)~\cite{ref-7f75bdb7}.
Field powers and duality act on the eigenvalue labels by powers
and inversion (Denoncin, Definition~3.4 and Proposition~3.

5~\cite{ref-c23fbb6b}).
Thus the lift acts by $x\mapsto x^\alpha$ for a signed power
$\alpha$ of the defining prime, coprime to $q-\epsilon$.
The lift stabilizes the chosen $N$-block. Choose a determinant
twist of prime-to-$p$ order taking the image of $a_1$ under the
lift back to $a_1$, and let $\zeta_0$ be its dual rational scalar.
The composite acts on eigenvalues as $F(x)=\zeta_0 x^\alpha$, which
commutes with signed $q$-Frobenius. For a primary orbit
$\Gamma$, let $m=[S_1:(S_1)_\Gamma]$ and let $l$ be the
length of the $F$-orbit of $S_1\Gamma$.

A translate of
$F^l$ fixes $\Gamma$, and on that single Frobenius orbit all
maps commuting with Frobenius are rotations. Thus
$\alpha^l\equiv1\bmod |(S_1)_\Gamma|$. The group of units acting
trivially modulo this last order has at most $m$ elements,
so $k\le lm$. The $lm$ primaries have the same weight.
Taking one of the heavy primaries gives $k\le h$; taking any
positive one shows $k\le r$, where $r$ counts the positive
primaries. Since $y^{|H_0/T|}\in T$ centralizes $T$, the order
$k$ divides $|H_0/T|$.

Thus $\langle T,y^k\rangle$ is abelian
of index $k$ in $H_0$ and $ak$ in $H$.

The matrix defect groups are products of toral wreath groups on the
positive weights by Fong--Srinivasan's Theorem~(3C)~\cite{ref-7f75bdb7}
and Brou\'e's Proposition~(3.6)~\cite{ref-888ec0ce}.
One independent element of order $p$ per primary survives with
rank loss at most two on intersecting with determinant one and
factoring central scalars. Hence $r\le u+2$. Equality
$k=r=u+2$ would require both losses, so $p\mid(q-\epsilon,n)$.
Every primary then has order parameter one and empty core. Taking
one order-$p$ element on every torus axis forces every positive
weight to equal one.

There are no zero-weight primaries with
nonzero multiplicity in this case. Equality $lm=r$ forces
transitivity, so the primary degrees all equal $g$, and $n=rg$.
For $p^b=(q-\epsilon)_p$ the individual torus has order
$p^{b+v_p(g)}$ at $p$; each loss costs at most $p^b$.
Consequently $u\ge(r-2)b+rv_p(g)$, forcing $b=1$ and
$p\nmid g$. Since $r=k$ is prime to $p$ as an element
order in a quotient of $H$, this contradicts $p\mid n$.
\end{proof}

\phantomsection Nonabelian, cyclic and large defects. For nonabelian $D$, $d\ge p^3$ and $|\Phi(D)|\ge p$.
The index test of \textup{Lemma~\ref{red:orb-budget}} applies outside type $A$:
use $j\le2$ at three and $j\le6$ otherwise. In natural
cross-characteristic type $A$, at least one primary has weight
at least $p$, since otherwise the matrix defect is abelian.
If $h=1$, use $j\le2$. For $h\ge2$ the base of a wreath
factor on $p$ axes at each heavy primary gives
$d\ge p^{ph-2}$ after both cyclic losses. Now
\[
       9j^2\le36h^2\le p^{ph-1}\le d|\Phi(D)|:
\]
the middle inequality starts at $144<243$ for $h=2,p=3$
and persists on increasing either parameter. This finishes every
nonabelian defect.

For cyclic $D$ the local $W$ is cyclic, of order dividing
$p-1$; the pairing kernel is central cyclic, so $H$ is abelian
on at most two generators and $|H|\mid(p-1)$. For $d\ge p^2$
use $3(p-1)d\le d^2$; for $d=p\ge11$ use
$3\sqrt{p-1}\le p$ and \textup{Lemma~\ref{red:orb-budget}}. At $p=7$
the groups of order dividing six are cyclic here, with
$\omega(1,t)\le2$. At five the cyclic coefficient is at most
$5/3$, while $H=C_2^2$ gives $n_H\le\lfloor5/2\rfloor=2$.
Only $d=3$ requires its separate treatment in the reduction.

Let $D$ now be abelian and noncyclic. From the index bounds
we may use $j\le J(u)=\max\{6,2(u+2)\}$, apart from the finite
exceptional covers already settled. Thus $p^u\ge9J(u)^2$
suffices. At $p\ge11$ this holds for $u\ge3$; at $3,5,7$
it holds from $u=8,5,4$, respectively. Check the first value:
on increasing $u\ge2$ the ratio $J(u+1)/J(u)$ is at most $5/4$.

For $D=C_p^2$ the local $W$ embeds in $\operatorname{GL}_2(p)$.
Its projective image $P$ is cyclic or dihedral with rotation order
dividing $p-1$ or $p+1$, or $A_4,S_4,A_5$, by the
prime-to-characteristic subgroup theorem for the projective line
(Faber, Theorem~C~\cite{ref-bb7571c0}).
In the $A_5$ case the image of $E'$ contains the perfect
projective image, since $W/E$ is solvable. The pairing gives
$|H|\le|W|/|E'|\le p-1$. Hence in general
$|H|\le(p-1)\max\{24,2(p+1)\}$.
For $p\ge13$, $9j|H|\le144(p^2-1)<p^4$ since $j\le8$,
so $3|H|n_H\le3d\sqrt{j|H|}<d^2$.

At $p=11$ the remaining projective orders divide 20 or 24,
so $|H|\mid200$ or $|H|\mid240$. The same condition holds
unless $|H|=240$ and $j=8$. There $A$ is cyclic of order
30, and $3j\omega(1,30)=80<121$.

\phantomsection Three generators at the prime three. For $D/\Phi(D)=C_3^r$ with $r=2$ the tame order divides 16.
For $r=3$ it divides $32\cdot13$. If 13 divides $|W|$ its
Sylow 13-subgroup is normal by Sylow arithmetic. Its generator is
irreducible, with centralizer $\mathbb F_{27}^{\times}$. The
normalizer acts on this field by field automorphisms, a group of
order three. Hence $|H|\mid26$ or $|H|\mid32$. For $d\ge81$
these orders immediately suffice by the half bound in
\textup{Lemma~\ref{red:orb-budget}}; at $r=2$ they suffice from $d=27$.
At $d=27,r=3$ an order at most 16 also suffices; when 13 divides
the order, apply the cyclic test for $C_{13}$ in \textup{Lemma~\ref{red:orb-budget}}.
It gives at most three orbits. If $|H|=32$ and $C_8\le H$,
then $\omega(1,8)=2$ gives at most six.

For the remaining case $|H|=32$ and exponent at most four,
$H$ contains $C_4^2$. Here are the details for sections,
since the assertion would fail for arbitrary groups of this order.
Choose a Sylow two-subgroup of the inverse image of $H$ in the
outer stabilizer. This lift maps onto $H$.
A cyclic diagonal with cyclic quotient has image of order at most
16 at exponent four. A diagonal whose Sylow two-subgroup has
order at most two, with quotient in field times a diagram
involution, has image of order at most 16
as well.

The remaining possibilities are split $A,D$.
In the cyclic diagonal case, let $T$ be the image in $H$ of
the diagonal part of this lift. The exponent bound forces
$|T|=4$ and $H/T=C_4\times C_2$. The projection of the lift modulo
diagonals to field times diagram is noncyclic, hence contains the
pure diagram involution. Its lift has order two and inverts $T$.
The quotient of $H/T$ by its image is cyclic of order four.
Choose a generator above this last quotient and multiply by the
diagram lift if necessary to centralize $T$.

Its order is four
and its cyclic group is disjoint from $T$. For split even $D$
the outer two-group embeds in $D_8\times F$, with $F$ cyclic
and $|D_8|=8$. For a subgroup $V$ mapping onto $H$, the
image of $V\cap F$ has order at most four and index at most eight.
Both are maximal, so the kernel lies in $F$. In the product
modulo this kernel the cyclic projection has order at most four,
by exponent. Thus $H=D_8\times C_4$. In both cases the square
of cyclic groups of order four gives $n_H\le\lfloor27/4\rfloor$.

This completes $d=27$.

\phantomsection Finite numerical reductions. We supply the precise enumeration used below. If $h_0=jst$,
every candidate satisfies
\[
 st<z,\; h_0\mid\prod_{i=1}^u(p^i-1),\;
 p h_0\le(d-1)(d-p),\;
 n_H\le\left\lfloor\frac{d\,\omega(s,t)}{st}\right\rfloor .
\]
Use also $n_H\le\lfloor d/2\rfloor$ when $h_0\ge3$.
In \textup{Lemma~\ref{red:orb-matrix-index}} one has $s\mid |T|\mid t$,
since $A/T$ is cyclic. Here is pseudocode with exact rational
arithmetic; $\lambda(n)$ denotes the exponent of the unit group
modulo $n$, with $\lambda(1)=1$.
\begin{verbatim}
for j = 1,...,max(6,2*(u+2)):
 for s = 1,...,floor(sqrt(d-1)):
  for t = s,2*s,...,floor((d-1)/s):
   h = j*s*t
   if h does not divide product(p^i-1, i=1,...,u): continue
   if p*h > (d-1)*(d-p): continue
   n = floor(d*omega(s,t)/(s*t))
   if h >= 3: n = min(n,floor(d/2))
   if 3*h*n > d^2: retain (j,s,t)
\end{verbatim}
For $p=5,7$ in exponents $u>2$ still requiring comparison,
and for $p=3$ in exponents $4\le u\le7$ after the restrictions
on $j$ below, the lists are
\[
\begin{array}{c|l}
(p,u)&(j,s,t)\\ \hline
(5,3)&(6,8,8),(8,4,12)\\
(5,4)&(12,16,32)\\
(7,3)&(8,18,18),(9,12,24)\\
(3,4)&(4,8,8),(8,2,16),(8,2,20),(8,2,32),(8,2,40),
       (8,4,16),(8,4,20)\\
(3,5)&(8,8,16),(10,11,11),(10,11,22)\\
(3,6)&(16,8,64),(16,16,32)\\
(3,7)&\varnothing .
\end{array}
\]
In the ternary rows first discard $j\le2$ by $9j^2\le d$,
and keep only $j=ak$, $a=1,2$, $k\le u+2$ and
$k\mid\lambda(t)$, as required in natural type $A$.

The other
families have $j\le2$. At five and seven the displayed lists
were obtained before this filter. They allow neither $j\le2$
nor $j\le6,s\le4$; none meets the unit-order restriction in
type $A$. At three the $u=6$ entries contradict $k\le u+1$.
At $u=5$ the three entries have $st>81$, so $st<z$
forces $D$ elementary. At $u=4$ all smaller ranks have been
settled above. It remains in these two rows to consider an
elementary natural type-$A$ defect of rank $u=4,5$.

If two heavy primaries occur, a permutation 3-cycle on one
primary and an order-three torus element with opposite exponents
on two of its axes both have determinant one. Their commutator
is nonidentity and supported on that primary, so it survives the
scalar quotient in the presence of the other primary. As $D$
is abelian this is impossible. With one heavy primary $j\le2$.
The remaining matrix defect is a product of $m$ cyclic torus
groups, $m\le u+2$. Write $Q=\epsilon q$, and $K$ for its
intersection with the special group, which maps onto $D$.

If $3\nmid Q-1$ then $K=D$, $m=u$, and the weights on the
natural module give the $u$ independent lines dual to the
cyclic factors. Every actual local automorphism preserves this
set; hence $|W|\mid 2^u u!$.

If $3\mid Q-1$, the natural weights on one torus coordinate
are the $Q$-powers of one character, with possible repetitions.
Their restrictions to $K$ generate its character group and
form at most $m$ nontrivial $Q$-orbits. The lifts of the local
normalizer preserve $K$, the unique Sylow 3-subgroup of the
preimage of $D$ under the central quotient. A semilinear lift,
after one common field power and possible inversion, permutes
these weight orbits. In the kernel of the permutation each
generating weight is raised to a power $vQ^{i}$ with the same
$v$.

Their residues modulo three thus give one common sign;
its kernel on $K$ embeds in the product of the principal units
on the cyclic weight groups, a 3-group. This argument on the
actual lifts shows that their tame image on $D$ has order
dividing $2m!$, hence $|H|\mid2(u+2)!$. At $u=4$ the
candidate orders are $256,320,512,640$, dividing neither
$2^4\,4!$ nor $2\cdot6!$. At $u=5$ the orders
$1024,1210,2420$ divide neither $2^5\,5!$ nor $2\cdot7!$.

\phantomsection The elementary plane at five and seven. The same short enumeration with $u=2$ has no surviving row
with $j\le2$. Outside natural type $A$ and odd-characteristic
split $D_4$, this finishes the proof. In natural type $A$
keep a row only if some $s\mid m\mid t$ and $a=1,2$ satisfy
$a\mid j,\ j/a\le4$, and $j/a\mid\lambda(m)$; an abelian
unit group has elements of every order dividing its exponent.
The remaining triples are
\[
\begin{array}{c|l}
 5&(4,1,12),(4,1,24),(4,2,4),(4,2,6),(4,2,12)\\
 7&(4,3,12),(4,6,6).
\end{array}
\]
Every section of the natural type-$A$ outer group has cyclic
derived group, since the diagonal is cyclic and its quotient is
abelian.

Write $P$ for the projective image of the actual local
group $W\le\operatorname{GL}_2(p)$. At $p=7,\ |H|=144$, or
at $p=5,\ |H|=96$, the projective subgroup list gives
$|W|=|H|$ and $P=S_4$. Equality in the pairing bound
$|H|\le |W|/|E'|$ forces $E$ abelian. Its projective image
is cyclic by simultaneous diagonalization, and normal in $S_4$,
so is trivial. Thus $H$ surjects onto $S_4$, a contradiction.

At five with $|H|=32$ the residual has $t=4$, so $T$
admits only identity and inversion. If the tame lift modulo the
diagonal is cyclic, centralizing $T$ gives index at most two.
Otherwise in split type the projection into field times diagram
contains the pure diagram. Its lift inverts $T$; modify a lift
of a generator of the field projection by it to centralize
$T$. The resulting abelian subgroup on two generators again
has index at most two.

For $|H|=48$, $|W|$ is 48 or 96. At order 48, $E$ is
abelian. If $P=A_4,S_4$, its normal cyclic image is trivial
and $H$ would have a quotient with noncyclic derived group.
Otherwise $W$ is the nonsplit torus normalizer
$C_{24}\rtimes C_2$, with fifth-power involution: the split
torus normalizer has order 32, and the order-12 projective
dihedral group has a nonsplit rotation of order six.
An abelian normal $E$ lies in the torus, since an element
outside centralizes only $C_4$ in it but has commutators
generating $C_6$.

Above the cyclic torus quotient the pairing
kernel is central cyclic, giving $j\le2$. At order 96 one has
$P=S_4$, $|E'|\le2$; the normal projective image of $E$
is trivial or $V_4$. The trivial image gives an $S_4$-quotient.
In the second case $E$ cannot be abelian, so $|E'|=2$.
Equality now identifies the pairing kernel with the entire
dual of $E/E'$, which contains the dual of its projective $V_4$.
The order-three conjugations act fixed-point freely on that
four-group.

It lies in $H'$, again contradicting cyclicity.

It remains to check triality, where we cannot impose cyclicity
of $H'$. The simple group in odd characteristic has the vector
model $\Omega_8^+(q)$ modulo its centre; all covering kernels
at $p=5,7$ have order prime to $p$. If $p\mid q$, a block of positive
defect has full defect by \cite[Section~8.5]{ref-3982b635}.
A Sylow $p$-subgroup then has order $q^{12}>p^2$, whereas
$|D|=p^2$. Thus $p\nmid q$. A $p$-subgroup has a unique lift
through such a central kernel, and an element
centralizing its image centralizes the lift.

For our abelian
defect $D$, $Z(C_{\Omega}(D))_p=D$: the centralizer block
in a maximal pair has defect $D$ and contains every central
$p$-subgroup in its defect. Distinct nonzero weights of $D$
on the natural eight-space occur in orbits under
$\langle q,-1\rangle$ of length $v=|\langle q,-1\rangle|
$ in $\mathbb F_p^\times$. For every orbit, multiplication
by a primitive $p$-th root on a weight space extends by field
powers and inverses on that orbit to a rational isometry of order
$p$, identity elsewhere.

It belongs to $\Omega$, centralizes
the full centralizer, and is independent of the choices on other
orbits. The weights span $D^\vee$, so there are precisely two
orbits, with independent representatives, and $2v\le8$.

At seven this forces $v=2$. Inside the stabilizer of the vector
node, the actual local automorphisms are semilinear similitudes.
They permute the two weight pairs and act by a single common
field scalar and independent signs. This bounds their image by
$6\cdot8/2=24$; the node has at most three images, so $|W|\le72$.
At five, if $16\mid |H|$, then the field degree $f$ is even
since $H$ is a section of $S_4\times C_f$. Thus
$q\equiv\pm1\bmod5$, $v=2$, and $|W|\le3\cdot4\cdot8/2=48$.

Let $Z_0$ be the image of the pure field subgroup of the tame
lift. It is central cyclic and $H/Z_0$ is a quotient of a
subgroup of $S_4$. Unless that quotient is $A_4$ or $S_4$,
it has a cyclic subgroup of index at most two. In the exceptional
quotients use the inverse image of a cyclic subgroup of order
three or four, giving $j=4$ or 6, respectively. At seven
the numerical test at $j=4, |H|\le72$ passes. For an $S_4$
quotient the orders to check are 24, 48 and 72. The first two
pass at $j=6$. At 72 the inverse image of $C_4$ is cyclic
of order twelve, and the $\omega(1,12)$ bound applies.

At five the surviving numerical orders with $j\le6,s\le4$ are
24, 32, 48 and 96. Order 32 has $j\le2$ and order 96 was
excluded. At 24 the $A_4$ quotient passes with $j=4$,
leaving $H=S_4$. At 48 the bound on $W$ is attained.
Then $E$ is abelian and the vector-node subgroup has order 16:
it fills the scalar times signed monomial group and contains all
four scalars. Hence $|P|=12$. The dihedral case gives $j\le2$
by the nonsplit torus argument above. For $P=A_4$ the image of
$E$ is trivial by normal cyclicity, so $H$ surjects onto
$A_4$.

This factors through $H/Z_0$ because $A_4$ has
trivial centre. Since $S_4$ has no $A_4$-quotient, the
original projection to $S_4$ and $H/Z_0$ are both $A_4$.
The derived group of the lift in $A_4\times C_f$ is contained
in $V_4\times1$, so $H'=V_4$, disjoint from $Z_0=C_4$.
A Sylow three-subgroup splits $H'Z_0$ and centralizes $Z_0$.
Thus $H=A_4\times C_4$.

For these last two groups one can check the cyclic tests without
any block tables. For each conjugacy representative $V$ of
subgroups of $H$ form the column
\[
 a_V(C)=\frac1{|C|}\sum_{gV\in H/V}|C\cap{}^g V|^2
\]
indexed by conjugacy representatives of cyclic subgroups. This
is the contribution of $H/V$ to each cyclic test, including the
trivial-subgroup test. To rule out $b$ orbits retain only
$[H:V]\le26-b$. Start with the zero vector and repeat $b$
times the operation $S\mapsto\{x+a_V:x\in S,\ x+a_V\le
(25,\ldots,25)\}$.

Here is the complete finite check in GAP
syntax; all comparisons in the last line are coordinatewise.
\begin{verbatim}
test := function(G,b)
 local L,C,V,A,v,r;
 L := List(ConjugacyClassesSubgroups(G),Representative);
 C := Filtered(L,IsCyclic);
 V := Filtered(L,x->Index(G,x)<=26-b);
 A := Set(List(V,x->List(C,c->Sum(RightTransversal(G,x),
        g->Size(Intersection(c,x^g))^2)/Size(c))));
 r := [List(C,c->0)];
 for v in [1..b] do
   r := Set(Filtered(Concatenation(List(r,y->List(A,a->y+a))),
                     y->Maximum(y)<=25));
 od;
 return [Length(C),Length(A),Length(r)];
end;
test(SymmetricGroup(4),9);                      # [5,10,0]
test(DirectProduct(AlternatingGroup(4),
                   CyclicGroup(IsPermGroup,4)),5); # [9,15,0]
\end{verbatim}
Consequently $3|H|n_H$ is at most $3\cdot24\cdot8=576$
or $3\cdot48\cdot4=576$, both below $625$.
This exhausts the elementary planes at five and seven, and proves
\textup{Proposition~\ref{red:odd-orbits}}.\par

\subsection{Small defect orders and the prime two}

\begin{proposition}[Transposition at defect nine]\label{red:nine}
Let $b_1,b_2$ be two transported quasisimple component blocks at
$p=3$, with defect group $C_3^2$, and put $X_i=\Irr(b_i)$.
Let $K\le U_1\times U_2$ fix the two positions, where $U_i$
consists of group-induced automorphisms of the integral block
algebra modulo inner automorphisms. Suppose a return $y$ normalizes
$K$ and exchanges the two positions and their actions. Then
\[
             F(K,y;X_1\times X_2)\le 24|K|_3 .
\]
The square of $y$ can act on both positions. The same bound holds
for the number of fixed simple summands with any associative scalar
multiplier on the returning action groupoid.
\end{proposition}

\begin{proof}
We first establish a restriction on a single coordinate. Write
$A=\mathcal O Nb$ for its block algebra and $X=\Irr(b)$.
Let $H$ be a $3'$-subgroup of the effective coordinate group.
Choose a subgroup of $\Aut(N)_b$ minimal among those mapping
onto $H$. Its kernel lies in its Frattini subgroup, since a
maximal subgroup supplementing the kernel would also map onto $H$.
The kernel is therefore nilpotent. Its Sylow $3$-subgroup is a
normal Sylow subgroup of the lift.

A Schur--Zassenhaus complement
still maps onto $H$, so minimality makes the lift a $3'$-group.
Applying the canonical-pair divisibility above \eqref{red:abelian}
to its semidirect product with $N$ shows that
\[
                  |H|\mid |\mathrm{GL}_2(3)|_{3'}=16 .
\]
Every block with this defect has at most nine ordinary characters
by \cite[(7D)]{ref-e745226b}
(see also Sambale, \emph{On blocks with abelian defect groups of small rank}~\cite{ref-cab53b01}).

For a finite group $V$ put $d(V)=|V|$ if $V$ is cyclic,
$d(V)=2$ if $V$ is noncyclic abelian of order eight, and
$d(V)=1$ otherwise. We claim that
\begin{equation}\label{red:nine-test}
   k(S)-d(S)+\sum_{v\in X/S}d(S_v)\le9
           \;(S\le H,\ X^S\ne\varnothing).
\end{equation}
Choose $\theta\in X^S$ and a $3'$-lift $T$ of $S$ as above.
The intertwining operators for $\theta$ give a projective
extension to $N\rtimes T$. Its scalar multiplier can be chosen
with values in the $|T|$-th roots of unity, since $|T|$ kills
$H^2(T,\mathbb C^\times)$. Thus $\theta$ extends to an ordinary
character of $G=N\rtimes\widehat T$ for a finite central
$3'$-extension $\widehat T$ of $T$. Put
$T_0=\ker(\widehat T\to S)$ and $M=N\rtimes T_0$.
The restriction of the extension to $M$ is irreducible and its
block $c$ is $G$-stable.

Each $T_0$-grade in $\mathcal O Mb$ has a unit centralizing
$A$, since its conjugation action on $A$ is inner. Their
factor set takes values in $Z(A)^\times$. The $|T_0|$-power
map on $1+\operatorname{rad}Z(A)$ is an isomorphism by Hensel's
lemma, so the positive-degree cohomology of $T_0$ on this group
vanishes. The residue multiplier can be represented in the
$|T_0|$-th roots of unity, since its class is killed by $|T_0|$.
Taking Teichm\"uller lifts and rescaling the units gives an $A$-algebra isomorphism
$\mathcal O Mb\simeq A\otimes_{\mathcal O}\mathcal O_\gamma T_0$.

The tame twisted group order is a product of full matrix orders
over the splitting ring $\mathcal O$, by passage to its finite
central $3'$-cover. In a factor $A\otimes\operatorname{Mat}_j(\mathcal O)$
every ordinary simple restricts with multiplicity $j$.
Our chosen extension restricts irreducibly to $N$, so $j=1$
for $c$. In particular $a\mapsto ac$ identifies
$A$ with $\mathcal O Mc$ equivariantly. Consequently $G[c]=M$.
By Murai, Theorem~3.5(i)~\cite{ref-a45fdb0f},
there is a unique block above $c$ in $G$, and it has the same
defect since both indices are prime to three.

Its ordinary characters
are counted by Clifford theory on $X/S$. The orbit of $\theta$
contributes $k(S)$. Each other orbit contributes the number of
simple modules of a complex twisted group algebra of $S_v$, which
is at least $d(S_v)$: a cyclic multiplier splits, and a semisimple
algebra of dimension eight cannot be a single matrix algebra.
The defect-nine bound proves \eqref{red:nine-test}. This test passes
to invariant subsets by taking subsums.

Write $Y=X_1\times X_2$. The ordinary transformation algebra on
$Y\rtimes K$ is split semisimple. In the $Ky$-bimodule its
centralizer has one dimension for every simple summand preserved by
$y$, by Schur's lemma. Commuting with the point idempotents selects
the loops and commuting with the group units identifies their
coefficients on each $K$-orbit. A scalar multiplier allows at most
one dimension per orbit. Thus the ordinary number is $F(K,y;Y)$,
and it bounds the twisted number. Replacing $y$ by its $3'$-part,
a power still exchanging the two factors, can only increase the
ordinary fixed-simple count.

For this $3'$-return partition the loops of degree $t\in Ky$
by the $K$-class of $u=t_3\in K$. In each occurring section
choose $z=t_{3'}$ and put $L=C_K(u)$. Dividing loop degrees by
$u$ gives exactly the $L$-orbits of loops on $Y^u$ of
$3'$-degree in $Lz$. The effective coordinate groups are sections
of the soluble outer automorphism groups of their quasisimple
components, so $L\langle z\rangle$ is soluble. Take a Hall
$3'$-subgroup containing $z$ and let $J$ be its intersection
with $L$.

Every $3'$-element $s\in Lz$ can be conjugated into
$Jz$ by an element of $L$: Hall conjugacy gives a conjugator in
$L\langle z\rangle=L\langle s\rangle$, from which a power of $s$
can be removed. The $J$-orbits on the resulting loops map onto
the section. There are at most $|K|_3$ sections, by Sylow
conjugacy. It suffices to bound $F(J,z;Y^u)$ by $24$.

Identify the two coordinate groups and the two restricted label sets
by the transport of $z$ from the first position to the second.
Thus $J\le H\times H$ is subdirect, $Y^u=X^2$, and $z$ acts as
$(\tau,1)$ times the flip, where $\tau$ is the closing transport.
Both axis kernels are the same normal subgroup
$V=\{a:(a,1)\in J\}$ of $H$. Burnside's orbit formula gives
\[
 F(J,z;X^2)=|J|^{-1}\sum_{t\in Jz}\sum_{r\in C_J(t)}|(X^2)^{t,r}|.
\]
For $t=(a,b)z$, a commuting pair $r=(h,h')$ has
$h'=bhb^{-1}$. Each common fixed point has the form $(v,bv)$
with $hv=v$ and $a\tau bv=v$.

For fixed $a$, the possible
$b$ are uniform on a coset of $V$, so the last equality holds
with probability at most $1/|Vv|$. Summing by $H$-orbits gives
\begin{equation}\label{red:nine-axis}
                 F(J,z;X^2)\le |H|\sum_{v\in X/H}|Vv|^{-1}.
\end{equation}
If $V=1$, then $J$ is the graph of an automorphism $\phi$
of $H$. For fixed $h$, the condition $\phi(h)=bhb^{-1}$ has
probability at most $|C_H(h)|/|H|$. Discarding the closing condition
now gives a second estimate
\begin{equation}\label{red:nine-graph}
 F(J,z;X^2)\le\sum_{v\in X/H}|H:H_v|
                      \sum_{h\in H_v}|C_H(h)|/|H|.
\end{equation}

Write $n=|X|\le9$ and $m=|X/H|$. By \eqref{red:nine-test} an
involution with $f>0$ fixed points satisfies $3f+n\le18$.
Thus $n\ge5$ implies faithfulness. If $|H|\le2$ then
$|H|m\le18$. At order four, $m\ge7$ would give $2m-n\ge5$
singletons, violating the involution bound.

Suppose $|H|=8$ and $X$ has at least four $H$-orbits. To reach a
contradiction, replace $X$ by the union of four of them and write
$n=|X|$. \Eqref{red:nine-test} holds on this union.
Since $n\le9$, at most one orbit has size four and the others have
size at most two. If $H$ has an element of order at least four, the
involution in its subgroup of squares fixes all orbits of size at
most two pointwise. Without a four-point orbit this gives $n\le4$.
With one, the other three have total size $b$ with
$3b+(b+4)\le18$.

In both cases at least three orbits are
singletons, contradicting \eqref{red:nine-test} on a cyclic subgroup
of order four. If $H=C_2^3$, a singleton would contribute eight
with three more orbits still to count. Otherwise all four orbits
have size two. Two of the stabilizing hyperplanes share an involution
fixing at least four points at $n=8$. This proves $m\le3$.
\Eqref{red:nine-axis} suffices throughout orders at most eight.

Let $|H|=16$. If $m\ge3$ and an orbit has length greater than
one, restriction to a maximal subgroup containing its point
stabilizer yields at least four orbits for a group of order eight.
If all are singletons, a cyclic subgroup of order four costs at least twelve,
and in its absence $k(H)=16$. Hence $m\le2$. The case $m\le1$
follows from \eqref{red:nine-axis}.

For $m=2$ we claim $n\ge5$. The shorter orbit pairs are
$(1,1),(1,2),(2,2)$. In either singleton case an order-eight
cyclic subgroup costs at least $8+4$. A group of order sixteen
and exponent at most four has at least ten classes. Indeed, if
its centre $Z$ has order two and $H/Z$ is abelian, commutation
gives a nondegenerate alternating form on a three-space. If $H/Z$
is nonabelian it has a normal cyclic subgroup of order four.
For a lift $x$ of its generator all conjugates lie in
$x^{\pm1}Z$ and have square $x^2$, contradicting $x^2\notin Z$.

Thus $|Z|\ge4$, and all noncentral classes have size at most two.
This excludes a singleton by \eqref{red:nine-test}. In case $(2,2)$
the stabilizer of a point in the first pair has order eight and
fixes that pair pointwise. If it is abelian, those two points already
cost at least $8+2$. Otherwise a cyclic subgroup of order four
costs eight on the first pair and at least two on the second.

The action is now faithful. If $V\ne1$, it moves a point on at
least one orbit, on which all $V$-orbits have length at least
two by normality. \Eqref{red:nine-axis} gives
$F(J,z;X^2)\le16(1+1/2)=24$.
Suppose $V=1$. The two orbit lengths are a singleton and an orbit
of size at most eight, or $(2,4)$, or $(4,4)$. In the last
case an involution in the kernel on four points violates the bound
at $n=8$, since $16\nmid4!$. In the other cases $H$ is
nonabelian: faithfulness for an abelian group with a singleton
requires the other orbit to be regular, and stabilizers of orders
eight and four cannot intersect trivially in an abelian group of
order sixteen.

Write $b_i=|H:H_{v_i}|$ and
$z_i=|Z(H)\cap H_{v_i}|$ for the two orbits. Noncentral elements
have centralizer of order at most eight, so \eqref{red:nine-graph}
gives $F(J,z;X^2)\le16+(b_1z_1+b_2z_2)/2$. The two central
stabilizers intersect trivially and $|Z(H)|\le4$. With a singleton
this gives $b_1z_1+b_2z_2\le4+8$. For $(2,4)$ the index-two
stabilizer meets $Z(H)$ nontrivially, so $z_2\le2$, and if
$z_1=4$ then $z_2=1$. The same sum is at most twelve. This
gives $F(J,z;X^2)\le22$ in the final case and proves the bound.
\end{proof}

At $p=3$, $D=C_3^2$, the order of any tame $H$ divides 16 by
the local calculation in $\operatorname{GL}_2(3)$. If $|H|=16$
and $|X/H|=9$, an involution fixes all nine labels, contrary to
\eqref{red:cyclic}. Thus $|H||X/H|\le128<81\sqrt3$.
Use \eqref{red:mass} for $a\ge3$, and \textup{Proposition~\ref{red:nine}}
for $a=2$, where $24<9^2/3$.

At two, for $d\ge4$ it suffices to find in each odd $H\le U$
a cyclic group $C$ of index at most $d/3$. Indeed
$\mathcal T(H,X)\le[H:C]\mathcal T(C,X)$. For each orbit
representative use $k(H_x)\le[H_x:C_x]k(C_x)$, by induction
of characters, and distinct $H$-orbits give distinct $C$-orbits.
Equations~\eqref{red:cyclic} and \eqref{red:power} give
\eqref{red:cycle} for $a=2$. For $a\ge3$, Cauchy--Schwarz and
\eqref{red:abelian} give
\[
 (|C|\,|X/C|)^2=\Big(\sum_{x\in X}|C_x|\Big)^2
       \le |X||C|\mathcal T(C,X)\le d^3 .
\]
Hence $|H||X/H|\le d^{5/2}/3\le(d/\sqrt3)^3$, as needed in
\eqref{red:mass}. For abelian $H\ne1$ take any nontrivial cyclic
subgroup and use \eqref{red:abelian}. At $d=4$ all odd $H$
have order dividing three by the maximal-pair calculation.

For $d\ge8$, an odd effective group lifts to an odd subgroup
of the solvable outer block stabilizer. Outside linear and unitary
type every such subgroup is abelian. In split $D_4$ its image
modulo the diagonal two-group lies in the product of the cyclic
field group with a group of order three. In either $E_6$ form
the odd field subgroup acts trivially on the diagonal group of
order dividing three. The other families follow from
Lucchini--Marion--Tracey,
Proposition~3.11 and Table~2~\cite{ref-eb76b425}. Automorphisms of a perfect group
inducing the identity on its central quotient are trivial.

For a natural central quotient of $V=\operatorname{SL}_n^\epsilon(q)$
in odd characteristic, use $\epsilon=1$ for the linear group and
$\epsilon=-1$ for the unitary group. Lift $b$ to its $V$-block
$b_V$ by inflation on the odd central kernel and by the central
two-subgroup block correspondence on the remaining kernel. Choose a covering
block $\beta$ of $G_1=\operatorname{GL}_n^\epsilon(q)$.
The odd semisimple label of $\beta$ has $t$ distinct primary
orbits, with their multiplicities. Let $S$ be the cyclic group
of odd rational scalars preserving the weighted list and $S_0$
the subgroup fixing each primary.

By Brou\'e, (3.4) and the remark following Theorem~(3.9)~\cite{ref-888ec0ce},
the weighted lists of odd semisimple elements label the blocks of $G_1$
bijectively. \textup{Lemma~\ref{taf:count}}, whose proof in Section~\ref{sec:type-a}
uses no result of Sections~\ref{sec:reduction}--\ref{sec:other}, applies
at $p=2$ with $V$ and $\beta$ in place of the group $U$ and the block
$\widetilde b$ there, and its subgroup $S_0$ is the one just defined. Hence exactly $|S_0|$ blocks of $V$ lie below
$\beta$, and they are conjugate by Navarro, Corollary~9.3~\cite{ref-d269d4db}. A determinant twist
dual to an odd scalar $z$ sends an ordinary semisimple label $s$ to
$zs$ by Denoncin, Proposition~3.

5~\cite{ref-c23fbb6b}. The odd part of $zs$
is therefore $z$ times the odd part of $s$. The twist fixes $\beta$ precisely when
$z$ preserves the weighted list. Thus the odd determinant twists
fixing $\beta$ form $S$. Write $I$ for the inertia of the
selected $V$-block and $R/V$ for the odd Hall subgroup of
$I/V$. If $M=R[b_V]$, the characters of $R/M$ fix a block
of $R$ over $b_V$ below $\beta$, by uniqueness over its
ramification cut. Extend such a character to an odd determinant
twist of $G_1$.

The new block and $\beta$ cover the same
$R$-block. Take the sum of the distinct twists of the integral
idempotent of $\beta$ by all linear characters of $G_1/R$.
This sum is invariant under these twists. Since the characters of
the abelian group $G_1/R$ separate its elements, each group
coefficient outside $R$ vanishes. The sum is thus an integral
central idempotent supported on $R$. Its product with the selected
primitive $R$-idempotent is nonzero, since $\beta$ covers that block,
so the sum contains this idempotent.

Every block over this $R$-block
belongs to the twist orbit. Twists of two-power order reduce
trivially, so they fix each integral block, whose idempotent is
determined by its reduction.
It follows that $\Irr(R/M)\le\operatorname{res}_R S$.
The kernel of restriction on the entire cyclic odd determinant
character group has order $|S_0|$, so is precisely $S_0$.
Every odd diagonal automorphism fixing $b_V$ has a representative
in $R$, and integral innerness descends to the central quotient.

Thus the effective odd diagonal group is cyclic of order dividing
$|S/S_0|$, an odd permutation order on $t$ positions. Its
intersection $A$ with $H$ is normal in $H$. The quotient
$H/A$ is cyclic, since it is an odd-order section of the field
and diagram group. The matrix block has defect a Sylow two-subgroup of
the centralizer of its odd semisimple label, by
Brou\'e, Propositions~3.6 and~3.8~\cite{ref-888ec0ce}. Each primary contributes
a torus of order divisible by $\kappa=(q-\epsilon)_2$.

Passing to determinant one and then dividing by the central
two-subgroup costs at most $\kappa$ at each step, giving
$d\ge 2^{t-2}$ for $t\ge2$.

For $t\le6$, $|A|$ divides $1,3$, or $5$, so $H$ is
abelian. For $t=7$, $|A|\le7<2^5/3$. For $t\ge8$,
$3|A|\le3\cdot3^{t/3}<2^{t-2}$, by multiplying the cycle
lengths of a permutation and using $j\le3^{j/3}$ for $j\ge2$.
Lifting a generator of $H/A$ gives cyclic index at most
$|A|$. The exceptional odd multiplier sectors for
$\operatorname{PSL}_2(9)$ and $\operatorname{PSU}_4(3)$ have
two-group outer action. In characteristic two take $A$ again to
be the intersection of $H$ with the effective odd diagonal group.

As above, $H/A$ is cyclic. The order of $A$ divides the odd
diagonal outer order $\gcd(n,q-\epsilon)$ of the simple quotient.
For $n\le6$, $|A|$ is $1$, $3$ or $5$, so $H$ is abelian.
For $n\ge7$
the natural group covers the central sectors, the positive defect
is full by Humphreys, Section~8.5~\cite{ref-3982b635}, and $d=q^{n(n-1)/2}>3n$, while
$|A|\le n$. This proves the required cyclic-index assertion.

It remains to treat $D=C_p$ for $p=2,3$. The maximal-pair
calculation, now applied to the whole effective group, gives
$|U|\mid p-1$. A block with defect group $C_p$ and inertial
index $e$ has $e+(p-1)/e$ ordinary labels, by Dade, Theorem~1,
Part~1~\cite{ref-dade-cyclic-1966}. Since $e\mid p-1$ and
$p\le3$, there are $p$ ordinary labels.
At three a nontrivial effective involution cannot fix all
of them by \eqref{red:cyclic}. The resulting label sets are
equivariantly identifiable with $\mathbb F_p$, with the scalar
action.

Use the product $N$ of the \emph{whole} component orbit
in \textup{Lemma~\ref{red:relative}}, taking $L=G$, $\beta=B$.
Write $Q=I_G(c)/G[b]$. Transport along coset representatives for
the positions identifies its action on the product with a linear
action on $V=\mathbb F_p^t$. A nonidentity permutation of
positions moves a tensor label. The position kernel embeds in
the product of effective coordinate actors by the bimodule
cancellation above, and these act faithfully on the individual
labels. Hence $Q$ acts faithfully on $V$.

Taking the identity return in \eqref{red:return} yields
\[
 k(B)\le k(c_0)\mathcal T(Q,V)=k(c_0)k(V^\vee\rtimes Q).
\]
Every defect group of the affine group contains its normal $p$-subgroup $V^\vee$.
Faithfulness gives $C_{V^\vee\rtimes Q}(V^\vee)=V^\vee$.
The block idempotents thus have nonzero orthogonal Brauer images
in the local algebra $kV^\vee$, so there is just one block. Its defect order is
$p^t|Q|_p\le\delta(B)$ by \eqref{red:fibres}. Its order is
strictly less than $[G:Z(G)]$, since $G[b]$ contains $Z(G)N$,
and each component modulo its centre has order strictly larger than
$p$.

Thus \eqref{eq:minimum} bounds its class number even at
equal defect. Since also $\delta(c_0)<\delta(B)$, the displayed
inequality excludes this last moving orbit.

\subsection{Individually normal components}

When every component is normal, the quotient by $ZE(G)$ embeds
in the product of their solvable outer groups. Therefore
\textup{Lemma~\ref{red:chief}} forces $[G:ZE(G)]$ prime to $p$:
otherwise its witness violates the inequality at smaller defect
or at equal defect and strictly smaller central index. We will
use the following comparison for two normal factors. It is a
comparison for the specified block and allows both factors to
have nontrivial Clifford multipliers.

\begin{lemma}\label{red:stationary}
Let $N_1,N_2$ be commuting normal subgroups of $G$, with
$|N_1\cap N_2|$ and $[G:N_1N_2]$ prime to $p$. Let $B$ be a
block of $G$ and choose a block of $N_1N_2$ covered by $B$.
It covers a unique block $b_i$ of each $N_i$, since $N_1N_2$
acts on $N_i$ by inner automorphisms. Write $d_i=\delta(b_i)$.
There is a block $c$ of a finite $p'$-extension
of $N_2$, a group $S$ acting on its ordinary labels, and, for
each $\theta\in\Irr(c)/S$, a block $f_\theta$ of a finite
$p'$-extension of $N_1$, such that
\[
 \delta(c)=d_2,\;\delta(f_\theta)=d_1,\;
 k(B)\le\sum_{\theta\in\Irr(c)/S} k(f_\theta),\;
 \delta(B)=d_1d_2 .
\]
\end{lemma}
\begin{proof}
Take a $p'$-subgroup $T\le G$ supplementing $N_1N_2$.

Indeed, a minimal supplement has Frattini kernel, which is
nilpotent. Its Sylow $p$-subgroup is characteristic there and is
a normal Sylow subgroup of the supplement. Schur--Zassenhaus and
minimality make it trivial. Pull the block back along
$(N_1\times N_2)\rtimes T\to G$. Averaging over its normal
$p'$-kernel identifies the quotient algebra with its trivial
kernel summand. Thus the selected block is preserved, and its
defect is $d_1d_2$ by the tensor product and tame index.

By
Fong--Reynolds we can use the stabilizer in $T$ of the chosen
tensor block. Write $A_i=\mathcal O N_i b_i$ for its factors,
and $T_0$ for the kernel of $T\to\Out(A_1)$.

There is a finite, $T$-stable $p'$-group $U$ of implementing
pairs $(t_u,a_u)$, where $a_u\in A_1^\times$,
$t_u|_{A_1}=\operatorname{Int}(a_u)$, mapping onto $T_0$
with scalar kernel $W$. For a construction take all implementing
pairs, with multiplication $(s,a)(t,b)=(st,ab)$. The kernel
is $Z(A_1)^\times$. Modulo the principal units of this complete
local centre, choose representatives over $T_0$ and their finitely
many $T$-conjugates. Their products involve only finitely many
scalars in $\overline{\mathbb F}_p^\times$, so the group they
generate there is a finite $p'$-group.

Its extension by the
principal units splits uniquely, since raising to its order is bijective
by Hensel's lemma, so the first two positive-degree cohomology
groups vanish. Uniqueness makes the resulting lift $T$-stable
and identifies $W$ with scalar Teichm\"uller roots.

Put $D_2=N_2\rtimes U$, with $U$ acting through $T_0$, and
write $\nu(w)=a_w^{-1}$. In the graded order on
$X_0=(N_1\times N_2)\rtimes T_0$ above $b=b_1\otimes b_2$,
the units $r_u=a_u^{-1}(t_u b)$ commute with $A_1$, act by
$t_u$ on $A_2$, and satisfy $r_u r_v=r_{uv}$ and
$r_w=\nu(w)b$. Comparing homogeneous pieces gives a
$T$-equivariant isomorphism
\begin{equation}\label{red:complement}
      \mathcal O X_0 b \simeq A_1\otimes_{\mathcal O}
                  (\mathcal O D_2 e_\nu b_2).
\end{equation}
Consequently the selected primitive summand has the form
$b_1\otimes c$ for a single primitive $c$ of the second
order.

Indeed, the product of two split local block centres is local
under tensor product, as seen on reduction. Here $\delta(c)=d_2$.
Take its inertia $S=T_c$. It contains $T_0$, whose elements
act on $D_2$ by the corresponding inner automorphisms.
Replace the selected upper block by its Fong--Reynolds correspondent
in $(N_1\times N_2)\rtimes S$ over $b_1\otimes c$.
This preserves its ordinary count and defect order.

For $\theta\in\Irr(c)$ take a representation $\rho:D_2\to
\operatorname{GL}(V_\theta)$ affording it, and put $R=S_\theta$.
In the group of pairs $(r,P)$ intertwining $\rho$ with $r(\rho)$,
with $P\rho(g)P^{-1}=\rho(r(g))$, choose a finite $p'$-subgroup
$\widehat R$ mapping onto $R$ and containing all
$(t_u,\rho(u))$. To see existence, divide the full scalar kernel
by its $p'$-roots of unity. In the algebraic closure of the
fraction field the remaining kernel is uniquely $|R|$-divisible,
so this quotient extension splits uniquely.

The image of $U$
lies in that complement. In its inverse image adjoin $U$ to
finitely many representatives for $R$. Rewriting over $R$
involves only finitely many scalar $p'$-roots. Enlarge the
splitting field if necessary. To see that $T_0$ is preserved, fix
$t\in T$. The lattice of $a\in A_1$ with $ax=t(x)a$ for
all $x\in A_1$ is the kernel of finitely many linear equations.
Its formation therefore commutes with flat extension of the valuation ring.
The residue field stays the same, so every extended implementing
unit has the same image in $A_1\otimes_{\mathcal O}k$ as some
element of the original lattice.

This element is itself a unit,
so $t$ already acts on $A_1$ by an inner automorphism.
Let $R_0$ be the inverse image of $T_0$ in $\widehat R$.
For $s=(t_u,\lambda\rho(u))\in R_0$,
put $v_s=\lambda^{-1}a_u$. Replacing $u$ by $wu$ multiplies
$\rho(u)$ by $a_w^{-1}$ and $\lambda$ by $a_w$, leaving
$v_s$ unchanged. The resulting homomorphism implements the
$R_0$-action on $A_1$ and is equivariant under $\widehat R$.

In the group $N_1\rtimes\widehat R$ put
\[
            f_\theta=\frac{1}{|R_0|}
                         \sum_{s\in R_0}v_s^{-1}(s b_1).
\]
The corrected homogeneous units in this sum centralize $A_1$
and multiply by the group law. Its average cuts out $A_1$ itself
over $L_0=N_1\rtimes R_0$, so $f_\theta$ is a block idempotent of $L_0$
covering $b_1$. Let $L=N_1\rtimes\widehat R$. Since $R_0$ is the
kernel of $\widehat R\to\Out(A_1)$, we have $L[b_1]=L_0$ by Murai,
Lemma~2.1~\cite{ref-a45fdb0f}. By Murai, Theorem~3.5(i)~\cite{ref-a45fdb0f},
a unique block of $L$ covers $f_\theta$. By equivariance of $s\mapsto v_s$,
$f_\theta$ is $L$-invariant and is therefore the idempotent of this
block. Its defect order is $d_1$ since $[L:N_1]$ is prime to $p$.

On the $\theta$-isotypic part $M_\theta$ of an upper module,
the action of $s=(r,P)$ on the multiplicity space is
$F\mapsto r_{M_\theta}FP^{-1}$ for
$F\in\operatorname{Hom}_{D_2}(V_\theta,M_\theta)$.
In particular $s\in R_0$ acts by $v_s$, since
$t_u b=a_u r_u$. This puts the multiplicity space in $f_\theta$.
Conversely, tensor an $f_\theta$-module with $V_\theta$ and
let $r$ act by $P$ on $V_\theta$ and by $s$ on the module.
The inverse scalar actions make this independent of the lift.
Evaluation recovers the isotypic module, and induction to $S$
recovers the ordinary irreducible over its orbit. This gives the
stated upper bound for $B$.
\end{proof}

\begin{proof}[Completion of \textup{Proposition~\ref{prop:two}}]
The estimates for single cycles and \textup{Lemma~\ref{red:support}}
exclude every orbit of components of length greater than one
except when the component defect order is $p$ at $p=2,3$.
For these, minimality applies to the affine group $V^\vee\rtimes Q$
as proved above. Thus every component is normal in $G$,
and \textup{Lemma~\ref{red:chief}} gives $p\nmid[G:ZE(G)]$.
If at least two components remain, take $N_1$ to be one of
them and $N_2$ the product of the others with $Z(G)$.
They satisfy \textup{Lemma~\ref{red:stationary}}, and $d_1,d_2>1$.

Both comparison orders $d_i$ are strictly smaller than
$\delta(B)=d_1d_2$. Thus
\[
        k(B)\le d_1|\Irr(c)/S|\le d_1k(c)\le d_1d_2,
\]
a contradiction. There is exactly one component $L$. Since
$C_G(L)=Z(G)$, conjugation embeds $G/Z(G)$ into
$\Aut(L/Z(L))$, since an automorphism of $L$ acting trivially on
the central quotient defines a homomorphism $L\to Z(L)$,
which is trivial by perfectness. The image contains the simple
socle $L/Z(L)$, whose index is prime to $p$ by
\textup{Lemma~\ref{red:chief}}. Since $Z(G)$ is cyclic of $p'$-order,
we can now take $X=G$ and $a=B$.

The normal $p$-core case
already gave the affine alternative.
\end{proof}

\section{Affine class numbers}\label{sec:affine}

Write $k(G)$ for the number of ordinary conjugacy classes of a finite group
$G$, and $M^\vee=\Irr(M)$ for the dual of a finite abelian group.
The local estimates used below concern a transposition, the small-dimensional
groups with no components, and the linear action of a single component.
We state them at the points where they enter.

\begin{theorem}[Affine bound]\label{thm:unified-affine}
Fix a prime $p$. If a finite group $H$
acts faithfully on a finite abelian $p$-group $P$, then
\[
                         k(P\rtimes H)\le |P|\,|H|_p .
\]
\end{theorem}

\subsection{Class counts and reduction of the module}

If $D\lhd G$, let $F_D(x)$ count the $D$-conjugacy classes in
$Dx$. Burnside's lemma gives
$F_D(x)=|\operatorname{Cl}(D)^x|=|\Irr(D)^x|$. Indeed the
elements $h\in D$ with $C_{Dx}(h)\ne\varnothing$ are exactly those
whose class is fixed, and then $|C_{Dx}(h)|=|C_D(h)|$.
The character equality follows by taking the trace on class functions.
Thus $k(G)\le k(D)k(G/D)$. Also $k(G)\le[G:J]k(J)$ for
$J\le G$, by counting the $J$-orbits on $G$ and using
$|C_G(j)|\le[G:J]|C_J(j)|$.

Each $G$-class is a transitive $G$-set and
has at most $[G:J]$ orbits under $J$, so $k(J)\le [G:J]k(G)$.
If $H$ is $p$-solvable on a faithful
$\mathbb F_p$-space, take its Hall $p'$-subgroup and apply the
coprime $k(GV)$
theorem of Gluck, Magaard, Riese and Schmid~\cite{ref-7f11f0ae}. The index costs exactly
$|H|_p$, also on a reducible module.

For a linear transformation $x$ normalizing $J\le\mathrm{GL}(V)$,
put $D=V\rtimes J$. Counting commuting lifts in $D\times Dx$ gives
\begin{equation}\label{aff:commuting}
 F_D(x)=\frac{1}{|J|}\sum_{g\in Jx}\sum_{h\in C_J(g)}
                         |(V^\vee)^{\langle g,h\rangle}|.
\end{equation}
The equation $(1-h)v=(1-g)w$ has $|V|$ times the indicated number
of solutions in $V^2$, by taking the annihilator of
$(1-h)V+(1-g)V$. In particular the identity coset gives $k(D)$.
Equivalently $k(D)=\sum_{\theta\in V^\vee/J} k(J_\theta)$, since
$\theta$ extends to its split inertia group.

Suppose $0<U<P$ is invariant. Let $K$ be the kernel on $P/U$,
and $Q$ the kernel of $K$ on $U$. Sending $g$ to
$a+U\mapsto g(a)-a$ embeds $Q$ in the additive
$\operatorname{Hom}(P/U,U)$, so $Q$ is a $p$-group. Projecting the
affine group onto $(P/U)\rtimes(H/K)$, then its kernel modulo $Q$,
gives
\[
 k(P\rtimes H)\le |Q|\,k(U\rtimes(K/Q))\,
                            k((P/U)\rtimes(H/K)).
\]
Both actions on the right are faithful, and
$|Q|\,|K/Q|_p|H/K|_p=|H|_p$. Taking $U=pP$ whenever $P$ is
not elementary abelian reduces the theorem to elementary abelian $P=V$.

Induct on $n=\dim_{\mathbb F_p} V$, for all faithful linear groups in
each dimension. Thus the inequality in smaller dimension is available
also for reducible modules and for actors of arbitrarily large order.
The preceding argument treats reducible $V$ in dimension $n$.

\subsection{Imprimitive actions}

\begin{lemma}\label{aff:average}
If $D\lhd G$ and $T=G/D$ acts faithfully on a finite set, put
$s(t)=|\operatorname{supp}(t)|$. Then
\[
 k(G)\le |T|^{-1}\sum_{t\in T}3^{s(t)/2}F_D(t).
\]
\end{lemma}
\begin{proof}
Every subgroup $B$ of this permutation group satisfies
$k(B)\le |B|^{-1}\sum_{b\in B}3^{s(b)/2}$.
Delete its singleton orbits. On deleting a two-point orbit the kernel
is trivial or has order two. In the latter case the two lifts of each
permutation have mean weight twice its old weight and the class number
at most doubles, since the kernel has two classes. In the former each lift has at least its old
weight.

With remaining orbit lengths $n_i\ge3$, project onto the
orbits successively. Every subgroup of $S_{n_i}$ has at most
$3^{(n_i-1)/2}$ classes, by inspection at three and by
Garonzi--Mar\'oti, Theorem~1.1~\cite{ref-1f419581}
at $n_i\ge4$. Multiply along the successive kernels. The mean
support of $B$ is $\sum_i(n_i-1)$ by Burnside, so convexity proves
the asserted bound. Over an orbit on $\Irr(D)$ the count is at most
$k(T_\theta)$, since the number of simple modules of a twisted
complex group algebra is bounded by the number of conjugacy classes.

Apply the permutation bound to $T_\theta$, sum over orbits, and
interchange the sums.
\end{proof}

Let $V=\bigoplus_{i=1}^t W_i$, $t\ge2$, with transitively permuted
summands of size $d=p^a$, position kernel $I$ and position group
$T$. On a cycle of length $l$ of a member of $T$, write
$D_l=(\bigoplus_{i=1}^lW_i)\rtimes J$, where $J$ is coordinatewise.
Every return $x$ below normalizes the particular $J$ in question.
For summands of size $d\ge4$, the bound for $l\ge2$ is
\begin{equation}\label{aff:cycle}
                  F_{D_l}(x)\le |J|_p(d/\sqrt3)^l .
\end{equation}
For a fixed position use $d|J|_p$ by dimension induction.
Project successively onto whole cycles.

Above a projected coset
representative choose an actual lift $y$. Every class in its fibre
meets the coset of $y$ by the remaining kernel, whose conjugacy
orbits refine the required classes. Its translations on remaining
positions absorb the translation part there; translations on discarded
positions centralize the remaining kernel. The group at the next
cycle is the image of this kernel, and estimates uniform in $y$
multiply. Hence their Sylow orders telescope to $|I|_p$, even for a
subdirect $I$.

With \eqref{aff:cycle},
$F_{V\rtimes I}(t_0)\le |V||I|_p\,3^{-s(t_0)/2}$.
For $d\ge4$, \textup{Lemma~\ref{aff:average}} gives $k(V\rtimes H)\le|V||I|_p$.

\begin{proposition}[Two summands]\label{aff:two-cycle}
Let $l=2$, $x$ interchange the summands and
$J\le\mathrm{GL}(W_1)\times\mathrm{GL}(W_2)$ be normalized by $x$.
For $d\ge4$ at two, $d\ge9$ at three and $d\ge p$ at $p\ge5$,
inequality~\eqref{aff:cycle} holds whenever every subgroup of the first coordinate
image $L_1$ has the affine bound on $W_1$.
\end{proposition}

The numerical target in this proposition is $d^2|J|_p/3$.
To see how the subdirect group enters it, let $L_i$ be the two images,
$K_i$ their supported subgroups and $Y_i=W_i\rtimes K_i$. Then
$B=J/(K_1\times K_2)$ is identified with both $L_i/K_i$.
One always has
\[
 F_{D_2}(x)\le\sum_{[h]\subseteq B}|\operatorname{Cl}(Y_1)^h|.
\]
Indeed, for commuting quotient entries $h\in B,z\in Bx$, the number
of commuting lifts divided by $|Y_1\times Y_2|$ is the number of
kernel-classes in the fibre of $h$ fixed by $z$. The two coordinate
coset class sets form a Cartesian product there.

A fixed pair under
the interchange is determined by its first coordinate. For each $h$
there are at most $|C_B(h)|$ choices of $z$, giving the inequality.
The common quotient can be nonsplit and $x$ can act nontrivially on it.

\begin{proof}[Proof of \textup{Proposition~\ref{aff:two-cycle}}]
Put $c=|K_1|_p=|K_2|_p$, $e=|B|_p$ and $A=cd$, so that
$|J|_pd^2=A^2e$. Write $Y=Y_1$, $b=k(Y)$,
$b_h=|\Irr(Y)^h|$ and $k=k(B)$. The affine hypothesis gives
$b\le A$ and $k\le k(L_1)\le k(W_1\rtimes L_1)\le Ae$.
The preceding inequality bounds $F_{D_2}(x)$ by $\sum_{[h]}b_h$.
For the inverse image $U\le L_1$ of $\langle h\rangle$, every
$h$-invariant irreducible of $Y$ extends to $W_1\rtimes U$
in $|h|$ ways, by Clifford theory for a cyclic quotient. Hence
\[
                     b_h\le A/|h|_{p'}.
\]

If $d=p\ge5$, both coordinate groups act by scalars. For
$g\in Jx$ its centralizer in $J$ embeds in the first coordinate,
and a $g$-fixed dual vector is determined by that coordinate.
In the inner sum of \eqref{aff:commuting} the identity contributes
at most $p$ and each other term is $1$. Thus
$F_{D_2}(x)\le 2p-2\le p^2/3$.

Suppose first that $p$ is odd and $d\ge p^2$.
If $e=1$, let $r$ count the $B$-orbits on $\Irr(Y_1)$.
The switch gives the same number on $\Irr(Y_2)$. Arrange
$\Irr(D_2)$ in $r$ rows and $r$ columns indexed by these
two orbit sets, using restriction. Above a row representative
$\theta$, the inertia quotient $(D_2)_\theta/Y_1$ identifies
by projection with $W_2\rtimes U_\theta$, where $U_\theta$ is
the preimage of $B_\theta$ in $L_2$. It has at most $A$
characters by the transported affine hypothesis.

Projective
Clifford theory therefore gives at most $A$ characters in the
row. Every cell is occupied, by inducing a tensor of its two
representatives from $Y_1\times Y_2$. A fixed character in a
given row has its column prescribed by $x$. Consequently
\[
 F_{D_2}(x)\le r(A-r+1)\le(A+1)^2/4\le A^2/3 ,
\]
where the last inequality holds for $A\ge7$.

Let $e>1$ and $c>1$. There are at most $e$ conjugacy classes
of $p$-elements in $B$. For a representative $u$, its
$p$-section is parametrized by the $p'$-classes of $C_B(u)$.
For each prime $\ell\ne p$, at most $d-1$ of these consist
of nonidentity $\ell$-elements. Their classes meet a fixed
Sylow $\ell$-subgroup, which is the image of a Sylow
$\ell$-subgroup $R$ of its preimage in $L_1$, and
$k(R)\le k(W_1\rtimes R)\le d$.
For $p\ge5$, charge $A/4$ for each of the $k$ classes.

In each section add $3A/4$ for the identity $p'$-part, at
most $A/4$ for each part of order two and $A/12$ for each
part of order three. This gives
\[
 \frac{\sum b_h}{A^2e}\le \frac14+\frac1{3c}+\frac3{4cd}
 \le\frac{121}{375}<\frac13 \;(c\ge5,\ d\ge25).
\]
For $p=3$, charge $A/5$ per class, adding $4A/5$ for the
identity part and at most $3A/10$ for each part of order two
or four. These last two orders together account for at most
$d-1$ classes per section. This gives
\[
 \frac{\sum b_h}{A^2e}\le
 \frac15+\frac1c\left(\frac3{10}+\frac1{2d}\right)<\frac13
 \;(c\ge3,\ d\ge9).
\]

Now let $c=1<e$. We claim $b_h\le d/|h|$.
Take a lift of $h$ in $L_1$ and write it as $uv=vu$
with $u$ a $p$-element and $v$ a $p'$-element. Put
$R=K_1$, $C=C_R(u)$ and $W=C_{W_1}(u)$.
The $u$-fixed classes of $Y$ identify $v$-equivariantly
with the classes of $W\rtimes C$. Indeed a stable conjugacy
class of the $p'$-group $R$ has a fixed member $a$, and
any two fixed members conjugate in $R$ are conjugate in $C$:
the stable transporter has order prime to $p$.

Above $a$, affine classes are the $C_R(a)$-orbits on
$C_{W_1}(a)$, using the averaging projection along
$(a-1)W_1$. The same argument on each stable orbit and its
transporters identifies fixed orbits with $C_C(a)$-orbits on
$C_W(a)$. All these identifications commute with $v$.

The $p'$-group $\langle C,v\rangle$ acts faithfully on $W$:
for any nonidentity element $g$, the nonzero $u$-stable
space $(g-1)W_1$ contains a nonzero $u$-fixed vector, and
has no nonzero $g$-fixed vector. Moreover,
$|\langle C,v\rangle:C|=|h|_{p'}$.
Applying cyclic extension to $W\rtimes C$ and the coprime
$k(GV)$ theorem to $W\rtimes\langle C,v\rangle$ gives
$b_h|h|_{p'}\le |W|$. If $|u|=|h|_p=p^j>1$, a Jordan
block of $u$ has size greater than $p^{j-1}$, so
$\operatorname{codim}W\ge p^{j-1}\ge j$. This proves the claim.

Charge $d/5$ per class. The identity costs an additional $4d/5$.
As in the Sylow argument above for $B$ itself, the orders two
and four together contribute at most $d-1$ classes, each
requiring at most $3d/10$ extra. Each class of order three
requires $2d/15$ extra. There are at most $d-1$ such classes
if $p\ge5$, and at most $e-1$ if $p=3$. Thus
\[
 \frac{\sum b_h}{d^2}\le
 \begin{cases}
 e/5+13/30+11/(30d),&p\ge5,\\
 e/5+3/10+\bigl(1/2+2(e-1)/15\bigr)/d,&p=3.
 \end{cases}
\]
Each expression is at most $e/3$, using respectively $e\ge5$
or $e\ge3$, and $d\ge9$.

It remains to take $p=2$. At most $e$ classes of $B$ consist
of 2-elements. Otherwise the odd part of $h$ has order $j\ge3$.
Let $U\le L_1$ be the inverse image of this odd subgroup.
In $W_1\rtimes U$ the $f$ characters of $Y$ fixed by the cyclic
quotient $U/K_1$ contribute $jf$ characters, and the other
orbits contribute at least $(b-f)/j$. The affine hypothesis
bounds their sum by $A$. Consequently
\[
 b_h\le\min\{b,(jA-b)/(j^2-1)\}\le\min\{b,(3A-b)/8\}.
\]
If $k<e$, the bound $kb\le eA$ suffices. Otherwise the maximum
of $eb+(k-e)\min\{b,(3A-b)/8\}$ for $0\le b\le A$
is attained at $A/3$ or $A$. Hence
\[
 F_{D_2}(x)\le\max\{kA/3,(k+3e)A/4\}\le eA^2/3
 \;(A\ge9),
\]
using $k\le Ae$.

For $A<9$ one has $d=4$ or $8$. Replacing $x$ by its
2-part can only increase its fixed character count and it still
interchanges the summands. Write $E=J\langle x_2\rangle$.
\Eqref{aff:commuting} counts the $J$-orbits of pairs
$(g,\lambda)$ with $g\in Jx_2$ and $\lambda$ a
$g$-fixed dual vector. Partition by the $J$-class of
$t=g_2\in Jx_2$. Each such class meets a fixed Sylow
2-subgroup of $E$, since $E=J\langle t\rangle$. Its
intersection with $Jx_2$ has size $|J|_2$, so there are
at most $|J|_2$ choices of class.

For each $t$, the remaining
part $g_{2'}$ is an odd element of $C_J(t)$. The latter
embeds on the first summand as $U\le\mathrm{GL}(W_1)$.
The $t$-fixed dual tuples project injectively and
$U$-equivariantly into $W_1^\vee$. The number of pairs
up to $C_J(t)$ is therefore at most
\[
 \sum_{\substack{[a]\subseteq U\\ |a|\ {\rm odd}}}
                     |C_U(a)\backslash (W_1^\vee)^a|.
\]
At $d=4$ the only possible nonidentity odd order is three.
If it occurs there are two vector orbits and at most two
classes of order three, fixing only zero. Otherwise the sum is
at most four.

At $d=8$ the odd orders are $1,3,7$, by the
irreducible factors of the characteristic polynomial. Elements
of orders three and seven fix respectively two vectors and one.
Each of these orders divides $|\mathrm{GL}_3(2)|=168$ just
once, giving at most two and six classes respectively by Sylow
conjugacy. In the presence of seven there are two vector orbits,
and in its absence at most eight. In either case the sum is at
most twelve. The bounds $4\le4^2/3$ and $12\le8^2/3$
finish the proof.
\end{proof}

For $l\ge3$, put $s=|J|_p$ and $t_x=|\operatorname{Cl}(J)^x|$.
Every $g\in Jx$ determines its fixed vectors from the first
coordinate; $C_J(g)$ embeds on this coordinate. Thus
$F_{D_l}(x)\le d+(d/p)t_x$. At $p=3$,
Tracey, Theorem~1~\cite{ref-66b9292e} gives
$|C|\le 640^{a/4}20^{a/16-1/4}|C_{(3)}|$ for
$C\le\mathrm{GL}_a(3)$, where $C_{(3)}$ is the set of
$3$-elements. Average the numbers of $3$-elements of $C_J(g)$
over $Jx$. Each $x$-stable $3$-element class of $J$
contributes one; there are at most $s$.

The displayed constant is
less than $27$ at $a=2$ and its successive ratio is less than nine.
Thus $t_x\le s d^2/3$ for $a\ge2$, and
$d+sd^3/9\le s(d/\sqrt3)^3$.
At $p=2$ the corresponding constant is
$B(a)=21^{a/3}3^{a/6-1/2}$, with $B(2)$ replaceable by three from
$\mathrm{GL}_2(2)=S_3$. Sum \eqref{aff:commuting} by stable classes
of $h\in J$. If $h_1-1$ has rank one then $h_1$ is a transvection
and every coordinate of $h$ is conjugate by transport to $h_1$.
There are at most $s-1$ such involution classes.

All nonidentity
classes of larger rank cost at most $d/4$ apiece. Hence
$F_{D_l}(x)\le d(t_x+s+2)/4\le s d^3/8$:
$B(a)+3\le 2^{2a-1}$ at $a=2,3$ and its successive growth is
less than four. This implies \eqref{aff:cycle}. Binary lines cannot
occur here, since their nonzero vectors sum to an invariant vector.

For $p\ge5$ we bound $t_x$ by averaging the numbers of $p$-elements
in the centralizers $C_J(g)$, $g\in Jx$. Each centralizer acts
faithfully on the first coordinate. Recall that $d=p^a$. We claim that
for every $C\le\mathrm{GL}_a(p)$,
\[
       |C|\le p^{2a-1}|C_{(p)}|,
\]
where $C_{(p)}$ denotes its set of $p$-elements.
For $a=1$ this follows from $|C|\le p-1$. For $a\ge2$ set
$\beta=((p-1)!)^{1/(p-2)}\le p-1$.
At $p=5,7,11$, Tracey, Theorem~1~\cite{ref-66b9292e}
bounds $|C|/|C_{(p)}|$ by $\alpha^{a/2}\beta^{a/2-1}$, with
$\alpha=96,144,600$, respectively.

At $a=2$ this is at most
$p^3$, and each increment of $a$ multiplies it by
$\sqrt{\alpha\beta}<p^2$. At $p\ge13$ the same theorem gives
the bound $(p-1)^a\beta^{a-1}$, which is at most
$(p-1)^{2a-1}<p^{2a-1}$.
Burnside's lemma gives
$t_x=|J|^{-1}\sum_{g\in Jx}|C_J(g)|$. Restricting the count to $p$-elements of $J$, as in the proof of
$F_D(x)=|\operatorname{Cl}(D)^x|$, shows that
$|J|^{-1}\sum_{g\in Jx}|C_J(g)_{(p)}|$ is the number of $x$-stable
classes of $p$-elements of $J$.

Each such class meets a fixed Sylow
$p$-subgroup of $J$, so there are at most $s$ of them.
Thus $t_x\le sd^2/p$, and
$F_{D_l}(x)\le d+sd^3/p^2\le s(d/\sqrt3)^3\le s(d/\sqrt3)^l$, since
$d\ge p\ge5$. This proves~\eqref{aff:cycle} for $p\ge5$ and $l\ge3$.

\phantomsection Ternary lines. If the position group is imprimitive, group its lines into its larger
blocks and use the cycle estimates above. For a primitive position
group $T$ we show $k(V\rtimes H)\le2\cdot3^n$, writing $n$
for the number of lines. If $3\nmid |T|$ the coprime theorem
already suffices. Otherwise this factor two is paid by $|T|_3$.

Let $A=C_3$, $d=3$, $K=\ker(H\to T)\le\mathbb F_2^n$
and $D=A^n\rtimes K$. Choose a signed representative $\gamma t$ of $t$,
writing $1$ for a minus sign. Let $\pi_t$ sum the entries of a
sign vector on each cycle of $t$, and let $\Pi=\pi_t(K)$.
The signs in $K$ commuting with any such representative form $C=K^t$.
For $h\in C$ let $h_i$ be its constant value on cycle $i$. In \eqref{aff:commuting} the
simultaneous fixed vectors have one free ternary coordinate on that
cycle precisely when $h_i$ and the cycle sign $a_i$ are both zero.

All sign sums in $\pi_t(\gamma)+\Pi$ occur equally often, so
\[
 F_D(t)=\frac1{|\Pi|}\sum_{a\in\pi_t(\gamma)+\Pi}\sum_{h\in C}
                  d^{|\{i:a_i=h_i=0\}|}.
\]
Write $O,E$ for the odd and even cycles and $B$ for the projection
of $C$ on $O$. Then $B\times0\le\Pi$, since summing a constant
sign gives that sign on odd cycles and zero on even cycles.
For fixed $a$ and $h_O$, the sum of the even-cycle factors over
all extensions of $h_O$ to $C$ is at most $(d+1)^{|E|}$,
by allowing both signs on each even cycle.
Partition the outer average into cosets of $B\times0$.

On each
coset the remaining sum is $|B|$ times the expectation of
$d^{|\{i\in O:a_i=b_i=0\}|}$, for independent uniform
$a\in\beta+B$ and $b\in B$ with the indicated odd offset $\beta$.
Choose $\dim B$ coordinates for which the projection
$B\to\mathbb F_2^{\dim B}$ is an isomorphism. On these coordinates the pairs of signs are
independent and uniform, giving mean $(d+3)/4$ per coordinate.
Bounding each other factor by $d$ gives
\[
 |B|\bigl((d+3)/4\bigr)^{\dim B}d^{|O|-\dim B}=d^{|O|}\;(d=3).
\]
Hence $F_D(t)\le d^{|O|}(d+1)^{|E|}$.

If $u(t)$ is the
support size of the odd part of $t$, each cycle of length $l$
in that support has factor at most $d^{l/3}$. Indeed an odd such cycle
has $l\ge3$ and an even one has $l\ge6$. Every other cycle has
factor at most $d^l$. Thus $F_D(t)\le d^{n-2u(t)/3}$.
Classes over $2$-elements meet the preimage of a Sylow $2$-subgroup
of $T$, whose signed linear part acts coprimely on $V$. If
$\delta$ is a lower bound for the support of elements of odd prime
order, and $k_2(T)$ counts its $2$-element classes, we obtain
\begin{equation}\label{aff:signed-charge}
                 k(V\rtimes H)/d^n\le1+(k(T)-k_2(T))d^{-2\delta/3}.
\end{equation}
The cases $n\le2$ are coprime.

Write $P(n)$ for the partition number. For every primitive $T\le S_n$, Garonzi--Mar\'oti (Corollary~3.2)~\cite{ref-1f419581} give $k(T)\le P(n)$. Burness--Guralnick (Corollary~2~\cite{ref-0a0fd6db}) give a fixed-point proportion at most $1/\sqrt{r+1}$ for an element of prime order $r$, except possibly in the alternating subset actions and their product actions considered below.

Groups satisfying the fixed-point bound. Here $\delta\ge n/2$. We use $P(n)\le3^{n/3}$ for $n\ge12$. Indeed, logarithmic differentiation of the partition generating function gives $nP(n)=\sum_{j=1}^n\sigma(j)P(n-j)$, where $\sigma(j)$ sums the divisors of $j$. For $x=3^{-1/3}<7/10$,
\[
 \sum_{j\ge1}\sigma(j)x^j=\sum_{j\ge1}\frac{jx^j}{1-x^j}
 \le\frac{x}{1-x}+\frac{x/(1-x)^2-x}{1-x^2}<17.
\]
First $P(n)x^n\le11/9$, by direct calculation through $n=16$ and then induction with the recurrence. A second application gives $P(n)x^n<17\cdot11/(9n)<1$ for $n\ge21$. The values for $12\le n\le20$ suffice to finish. Thus \eqref{aff:signed-charge} gives the theorem for $n\ge12$.

For $3\le n\le11$ use the following bounds. The last row uses $P(n)-1$, reduced by one at $n=6$, as transitivity in even degree forces an involution. At $n=8$ an odd-prime-order element cannot move exactly four points. At $n=10$ one moving exactly five points would have order five and fixed proportion $1/2>1/\sqrt6$.
\[
\begin{array}{c|rrrrrrrrr}
 n&3&4&5&6&7&8&9&10&11\\ \hline
 \delta\ \text{at least}&3&3&3&3&4&5&5&6&6\\
 k(T)-k_2(T)\ \text{at most}&2&4&6&9&14&21&29&41&55
\end{array}
\]
In each column the cube of the last entry is at most $3^{2\delta}$, which suffices in \eqref{aff:signed-charge}.

Alternating actions on subsets and their products. Write $A_m^a\le T\le S_m\wr S_a$, on $a$ copies of the $k$-subsets of an $m$-set, with $1\le k\le m/2$, $b=\binom mk$, and $n=b^a$. An odd-prime-order base element moves at least $3\binom{m-2}{k-1}$ subsets in one factor. Indeed, three letters on its nontrivial cycle must have identical membership in a fixed subset, and exactly that many subsets violate the condition. A nontrivial top element of odd prime order fixes at most $b^{a-2}$ tuples, since a top cycle determines at least two entries from another one, even with arbitrary base maps.

For $m\le4$, a nonidentity odd base permutation is a three-cycle on three or four letters, and fixes at most $b/4$ subsets. A nontrivial odd top element fixes a proportion at most $b^{-2}\le1/4$. These estimates give the required support bounds for these degrees. For $m\ge5,\ a=1,\ k\ge2$, we have $\delta\ge3(m-2)$ and $k(T)\le2P(m)\le2^m\le9^{m-2}$, using the subgroup inequality at index two and counting compositions of $m$.

For $m\ge5,\ a\ge2$, take $\delta=3b^{a-1}$, since $b^2-1\ge3b$. The quotient by $A_m^a$ has a normal subgroup of size at most $2^a$ and quotient of size at most $a!$. Hence
\[
 k(T)\le 2^{(m+1)a}a!\le 2^{3m^{a-1}}\le 9^{b^{a-1}} .
\]
For the middle inequality use $a!\le2^{a(a-1)/2}$. The exponent $(m+1)a+a(a-1)/2$ is at most $3m$ at $a=2$, and increases by a factor at most two at each step. These bounds suffice in \eqref{aff:signed-charge}.

The natural actions. For $a=k=1$, $T=A_n$ or $S_n$. The sign kernel $K$ is a $T$-invariant binary code. When $n\ge3$, a nonconstant word differs from a suitable three-cycle translate in exactly two positions. Its translates generate the even-weight code since $A_n$ is transitive on unordered pairs, also at $n=3$. Hence either $|K|\le2$ or $[C_2^n:K]\le2$.

Let $c(t)$ count all cycles of $t$, including fixed points. Conjugating a fixed signed lift by translations alone gives at most $d^{c(t)}$ classes, by its coinvariants. Therefore $F_D(t)\le |K|d^{c(t)}$. Since $c(t)+s(t)/2\le n$ and $d\ge3$, \textup{Lemma~\ref{aff:average}} bounds $k(A^n\rtimes H)$ by $|K|d^n$. For the other estimate embed in $(A\rtimes C_2)\wr T$ at index $[C_2^n:K]$. The generalized dihedral group $A\rtimes C_2$ has $(d+3)/2\le d$ classes because inversion pairs the nonzero elements of $A$, and its outer coset is one class by invertibility of doubling.

A permutation $t$ fixes exactly $((d+3)/2)^{c(t)}$ class tuples in the wreath base. Now \textup{Lemma~\ref{aff:average}} bounds the ambient class number by $d^n$. The subgroup inequality now gives the factor two.
\subsection{Primitive groups with no components}

Write $F=F(H)$, and $E(H)$ for the layer, the product of the
subnormal quasisimple subgroups of $H$. Suppose $H$ is primitive
and irreducible with $E(H)=1$, and is not $p$-solvable. Put
$R=C_F(F')$, $U=Z(R)$, $A=C_H(U)$. Every abelian normal
subgroup of $H$ is cyclic and $p'$: $O_p(H)=1$ by irreducibility,
and the primitive idempotents of its semisimple image algebra would
otherwise give an imprimitivity system. In particular
$\mathbb F_p[U]=\mathbb F_q$, $q=p^f$, and $[H:A]\mid f$.

Hall's structure theorem for $r$-groups of symplectic type
(D.~Gorenstein, \emph{On a theorem of Philip Hall}, Pacific J. Math.~19 (1966),
pp.~79--80~\cite{ref-937a685a}) writes each Sylow factor of $F$ as an extraspecial
factor times a cyclic factor in central product, with the additional
dihedral, quaternion and semidihedral possibilities at two.
Centralizing $F'$ retains the rotations in a noncyclic latter factor
of order at least 16, and a factor of order eight is extraspecial.
Consequently $C_F(U)=R$, and there are integers $a_r\ge1$ at
distinct primes $r\ne p$ such that, on putting
$e=\prod r^{a_r}$, $z=\prod_{r\mid e}r$, $c=|U|$,
\[
 R/U=\prod_{r\mid e}\mathbb F_r^{\,2a_r},\; |R|=ce^2,
 \; z\mid c\mid q-1,\; X=A/R\le T=\prod_{r\mid e}
                                  \mathrm{Sp}_{2a_r}(r).
\]
Indeed $F^*(A)=F(A)=R$, so $C_A(R)=U$; an element fixing $R/U$
acts by a discrepancy pairing into $U$, which is inner by the
nondegenerate commutator forms.

In the given faithful scalar character
of $U$, the algebra of $R$ has a basis indexed by $R/U$ whose
lines have pairwise distinct conjugation characters. Its centre is
$\mathbb F_q$, and it is a full matrix algebra of degree $e$.
Thus $n=feb$ for some $b\ge1$; also $e>1$, $X$ is not
$p$-solvable and $p\mid|X|$. Write $M=|T|$, $v=p^n$.

\begin{proposition}[Bounded symplectic groups]\label{aff:nilpotent}
For the primitive groups just described with $n<1024$ at $p=2,3$,
or $n<512$ at $p\ge5$, one has
\[
       \sum_{\lambda\in V^\vee/H} k(H_\lambda)\le v|H|_p
\]
whenever their parameters satisfy
\[
              fMe^2(q-1)/v+1/(ze)+fMe/v^{1/4}>p .
\]
\end{proposition}

These parameters give finitely many representations. For given $n$ there
are finitely many $e,f,b$; the primes $p$ must divide the explicit
integer $M=\prod_r r^{a_r^2}\prod_{r}\prod_{i=1}^{a_r}(r^{2i}-1)$.
Here is the reduction to this family. For $0\ne\lambda\in V^\vee$,
$R_\lambda$ meets $U$ trivially and its image in $R/U$ is
isotropic, so $|R_\lambda|\le e$. Every $1\ne g\in H$ fixes at
most $v^{3/4}$ dual vectors. Outside $A$ a semilinear map fixes
at most $v^{1/2}$, by independence over its fixed field.

For $g\in A\setminus U$ take $t\in R$ with $[g,t]\ne1$.
A nonscalar member of $R$ is conjugate to itself multiplied by
a nontrivial scalar, so each eigenspace has dimension at most half.
A nontrivial scalar has zero fixed space and
$\operatorname{rank}([g,t]-1)\le2\operatorname{rank}(g-1)$.
This proves the claim. The number of dual orbits is at most
$v/|H|+v^{3/4}$. Bound the term for the trivial character by $|H|$ and
the terms for nonzero vectors by $e[H:R]$; division by $v$
gives the left side of the strict test in \textup{Proposition~\ref{aff:nilpotent}}
as an upper bound for $k(V\rtimes H)/v$.

The symplectic orders give $M\le e^{1+2\log_2e}$. Hence
$\log_2(fe^2M)\le2(\log_2 n)^2+3\log_2 n$.
The right side divided by $n$ decreases for $n\ge512$; its
numerator is $189,230$ at $512,1024$, respectively.
For $n\ge1024$ we have $fe^2M\le2^{n/4}$, $f\le n/2$.
The three terms in the test are at most $2^{-n/4},1/4,1$.
For $p\ge5$, $n\ge512$, use $fe^2M\le2^{3n/8}$ to obtain
$2^{-5n/8},1/4,2^{-n/8}$. This proves the affine bound for every
primitive empty-layer group outside the bounded parameter range.

The parameters in \textup{Proposition~\ref{aff:nilpotent}} can be enumerated
without constructing groups. Factor each $2\le e\le1023$; for each
$r^{a_r}\mathbin\Vert e$, take the primes dividing $r^i\pm1$
for $1\le i\le a_r$, discarding primes dividing $e$.
For each remaining $p$, run through positive $f,b$ in the
stated dimension range with $z\mid p^f-1$. To test the strict
inequality in integers put
\[
 t=ze,\; \Delta=(pt-1)v-tfMe^2(q-1).
\]
Count the tuple exactly when $\Delta<0$ or
$\Delta^4<(tfMe)^4v^3$. The counts are
\[
\begin{array}{c|rrrrrrrr}
p&2&3&5&7&11&13&17&31\\ \hline
\#(e,f,b)&29&69&37&21&4&2&5&1 .
\end{array}
\]
All other primes give zero. In particular the bounded parameter range
is empty at every prime at least 37.

\subsubsection{Scalar lifts over the symplectic quotient}\label{anf:bounded}

\begin{proposition}\label{anf:theorem}
Let $H$ act faithfully, irreducibly and primitively on $V$ in
characteristic $p$, and suppose $F^*(H)=F(H)$. With the notation
above, every bounded tuple specified at~\ref{aff:nilpotent} satisfies
\[
                 \sum_{\lambda\in V^\vee/H}k(H_\lambda)
                       =k(V\rtimes H)\le |V|\,|H|_p .
\]
\end{proposition}

We can assume $H$ is not $p$-solvable, since a Hall $p'$-subgroup
gives the bound by the coprime $k(GV)$ theorem and the subgroup-index
inequality. We retain $F=F(H)$, $R=C_F(F')$, $U=Z(R)$ and
$A=C_H(U)$. Write $P=R/U=\prod_r P_r$, $K=\mathbb F_p[U]$,
$q=|K|=p^f$, $h=[H:A]$, and $d=\dim_K V=eb$, so the
prime-field dimension is $n=fd$ and $v=q^d$. As above
$c=|U|$, $z=\prod_{r\mid e}r$, and $X=A/R$ is a subgroup
of $T=\prod_r\mathrm{Sp}_{2a_r}(r)$, whose order is $M$.

The commutator form determines the possible conjugacy classes of lifts.
Indeed, the abelian characteristic subgroups of each Sylow factor of
$F$ are cyclic by primitivity.
Hall's theorem in Gorenstein, pp.~79--80~\cite{ref-937a685a},
gives its extraspecial central factor. In a dihedral, semidihedral
or quaternion second factor of order at least 16, the commutator
subgroup contains the squares of the rotations and every element
outside the rotations inverts these squares of order at least four.

This gives $C_F(U)=R$; the remaining commutator pairing on each
$P_r$ is nondegenerate, with image the order-$r$ subgroup of $U$.
Because $A\lhd H$, $F(A)=F(H)\cap A=R$ and $E(A)=1$.
Thus $F^*(A)=R$, and Aschbacher, (31.13)~\cite{ref-440c108c}, gives
$C_A(R)\le R$, so $C_A(R)=Z(R)=U$.
An element of $A$ acting trivially on $P$ induces a discrepancy
homomorphism $P\to U$, hence pairing with some element of $P$.
Removing the corresponding inner automorphism puts it in $U$,
proving faithfulness of the image in $T$.

In the faithful scalar action of $U$ on $V$, representatives of the cosets of $U$
in $R$ give eigenvectors for conjugation by $R$ with pairwise
distinct characters. Their nonzero images in $\operatorname{End}_K(V)$
are independent. They span a semisimple algebra of dimension
$|P|=e^2$ by Maschke's theorem. The trivial conjugation weight occurs
only on the scalars, so this algebra has centre $K$, and is a full
matrix algebra by the finite division-ring theorem.

Thus $d=eb$
with arbitrary multiplicity $b$. Finally $h\mid f$ since
$H/A$ acts faithfully on $K$. The groups $R$ and $H/A$ are
solvable, so $X$ is not $p$-solvable and $p\mid|X|$.

For a linear element $y\in A$, affine conjugacy classes above its
$A$-class are the $C_A(y)$-orbits on $V/(1-y)V$. If
$a=\dim_K C_V(y)$, the scalar subgroup $U\le C_A(y)$ bounds their
number by $1+(q^a-1)/c$. We will sum this over ordinary linear
classes above a fixed nonidentity class $\alpha^X$ of $X=A/R$.

\begin{lemma}[Scalar lifts]\label{anf:packet}
For $1\ne\alpha\in X$ let $r$ be the smallest prime dividing $e$, and put
$a_0=\lfloor d(r+1)/(2r)\rfloor$. The number of affine classes of
$V\rtimes A$ above $\alpha^X$ is at most $B$, where
\begin{align}
 B_0&=q-1+(q^{a_0}+q^{d-a_0}-2)/z,\notag\\
 B_1&=(q-1)/r+(q^{\lfloor d/r\rfloor}-1)/z,\notag\\
 B&=B_0+(e^2/r-1)B_1.                              \label{anf:mixed}
\end{align}
Here $B_0,B_1$ give upper bounds for two kinds of orbits distinguished
in the proof. This applies also when $\alpha$ fixes some $P_r$ pointwise.
\end{lemma}

\begin{proof}
Fix a lift $y$ of $\alpha$. Conjugating the $U$-cosets in $Ry$
by $R$ gives orbits indexed by $P/(1-\alpha)P$. Write
$W=P^\alpha$; there are $|W|$ such orbits. For $tU\in W$,
$[y,t]\in U$, giving a character $W\to U$. Changing $y$ to
$sy$ changes this character by the pairing with $sU$.
On each primary factor the annihilator of $P_r^\alpha$ is
$(1-\alpha)P_r$. The orbits thus correspond bijectively to
$\operatorname{Hom}(W,U)$. Exactly one has trivial character.

The faithful element $\alpha\ne1$ acts nontrivially on some primary factor $P_{r'}$, with $r'\ge r$. Choose $t$ in the
corresponding primary subgroup with nonzero component of $[y,t]$
in $P_{r'}$. That commutator is conjugate to itself times an
order-$r'$ scalar. Its $1$-eigenspace has dimension at most
$d/r'$, so $\operatorname{rank}([y,t]-1)\le2\operatorname{rank}(y-1)$ bounds the fixed dimension
by $a_0$. This holds for each scalar lift. Also $|W|\le e^2/r$.

In the orbit with trivial character we may count all $c$ scalar
lifts. Their fixed dimensions sum to at most $d$, since they are
eigenspace dimensions of one operator at distinct scalars. Each
dimension is at most $a_0$, and $a_0\ge d/2$ as $r\mid d$.
By convexity the sum of $q^a-1$ is at most
$q^{a_0}+q^{d-a_0}-2$. In an orbit with nontrivial character its
image has order $l\ge r$. Scalars differing by an image element
give conjugate lifts. Take at most $c/l$ representatives; their fixed
dimensions total at most $\lfloor d/l\rfloor$, since every such
dimension occurs $l$ times among all scalar lifts.

Use
$\sum(q^{a_i}-1)\le q^{\sum a_i}-1$.
The scalar class estimate and $z\le c\le q-1$ give $B_0,B_1$.
An $A$-class above $\alpha^X$ meets $Ry$, so counting first
under $R$ suffices.
\end{proof}

\begin{lemma}[One extraspecial two-group]\label{anf:binary}
Suppose $e$ is a power of two, $4\mid d$, and $\alpha$ has
nontrivial odd part. In place of \eqref{anf:mixed} one may take
\begin{equation}
 B=q-1+\frac{q^{d/2}-1}{2}
    +\left(\frac{e^2}{4}-1\right)
        \frac{q-1+q^{d/4}-1}{2}.                         \label{anf:B}
\end{equation}
All $V\rtimes A$-classes projecting to $2$-elements of $X$, taken together,
number at most $v$.
\end{lemma}

\begin{proof}
First let $y$ be a lift, also allowing a scalar factor over
$\overline K$, whose fixed space has dimension $>d/2$. For every
$t\in R$ this fixed space meets the fixed space of $tyt^{-1}$
nontrivially. Thus $s=[y,t]\in R$ has eigenvalue $1$. As $s^2$
is scalar, $s^2=1$. Moreover $(st)^2=yt^2y^{-1}=t^2$.
These identities give $[s,t]=1$. For $N=\alpha-1$ on $P$
this says $\langle Nx,x\rangle=0$ for every $x=tU$.
Polarization makes $N$ self-adjoint, and symplecticity of $1+N$
then implies $\langle Nx,Ny\rangle=0$ for all $x,y$.
It follows that $N^2=0$ and $\alpha^2=1$.

Since $\alpha^2$ still has nontrivial odd part, the preceding argument
applied to scalar multiples of $y^2$ bounds every eigenspace of
$y^2$ by $d/2$. Hence the fixed dimensions of $uy$ and $-uy$
sum to at most $d/2$ for $u\in U$. In the distinguished orbit of
\textup{Lemma~\ref{anf:packet}}, pair the $c$ scalars by sign. The $c/2$ pairs
contribute at most $c+(q^{d/2}-1)/2$. In every other orbit $uy$
and $-uy$ are conjugate; each fixed dimension is then at most $d/4$.
At most $c/2$ representatives contribute
$c/2+(q^{d/4}-1)/2$.

Finally $\operatorname{rank}(1-\alpha)\ge2$: a rank-one
discrepancy $x\mapsto\phi(x)a$ over $\mathbb F_2$ in an invertible
$1+N$ has $\phi(a)=0$, so $N^2=0$. This leaves at most
$e^2/4$ projective orbits and proves the stated estimate.

For the last assertion choose one Sylow $2$-subgroup of $X$.
Every affine class under consideration meets the affine group over its
preimage $A_0$ in $A$. This subgroup $A_0$ is $p'$, since $R$
is $p'$. The coprime $k(GV)$ theorem bounds $k(V\rtimes A_0)$
by $v$.
\end{proof}

\phantomsection Subgroups of the symplectic quotient. \begin{lemma}\label{anf:class}
If $X\le T$ is nonsolvable, then
$k(X)\le\lfloor\sqrt{|T|k(T)/5}\rfloor$.
\end{lemma}
\begin{proof}
For $N\lhd G$ we have $k(G)\le k(G/N)k(N)$.
Over a fixed quotient class it suffices to count $N$-orbits on one
coset $Ng$. By Burnside these are as numerous as the $N$-classes
fixed by $g$: an element $n\in N$ has either no centralizer in
the coset or precisely $|C_N(n)|$ elements there.

Every nonidentity class of a nonabelian simple group $S$ has size
at least six. Otherwise the class action embeds $S$ in a symmetric
group of degree at most five. Up to degree four these are solvable.
In degree five the image lies in $A_5$, all of whose proper
subgroups are solvable, whereas its nontrivial class sizes are
$12,12,15,20$. Also $|S|\ge25$. Indeed every non-prime-power order
below $25$ has a normal Sylow subgroup or is $12$ or $24$
with four Sylow $3$-subgroups, whose conjugation action excludes
a simple group of that order.

Hence
$k(S)/|S|\le 1/6+5/(6|S|)\le1/5$. Applying the normal-subgroup
inequality along a composition series gives $k(X)\le |X|/5$.
Each $T$-class has at most $[T:X]$ orbits under $X$, so
$k(X)\le[T:X]k(T)$. Multiplying the inequalities proves the lemma.
\end{proof}

Write $L=\lfloor\sqrt{M k(T)/5}\rfloor$. When using
\textup{Lemma~\ref{anf:packet}}, the affine classes projecting to $1\in X$
meet $V\rtimes R$, which has at most $v$ classes by the coprime
theorem. When $e$ is a power of two with $4\mid d$ we use the
allowance $v$ from \textup{Lemma~\ref{anf:binary}}.
In both cases the remaining quotient classes contribute at most $LB$,
where $B$ is the applicable bound above. Since
$|H|_p=h_p|X|_p$, $h\mid f$, and $|X|_p\ge p$, we obtain
\begin{equation}\label{anf:res}
 \frac{k(V\rtimes H)}{v|H|_p}
   \le \frac{f_{p'}}p\left(1+\frac{LB}{v}\right).
\end{equation}
Here $f_{p'}=f/f_p$. The cancellation of $h_p$ applies even when
the field automorphisms move the affine classes. For example the
remaining tuple $(p,e,f,b)=(5,8,5,1)$ has $f_{p'}=1$.

\phantomsection The nonidentity field cosets. An element $\sigma\in H/A$ of order $j>1$ acts on $K$ with fixed
field $K_0$ of order $q^{1/j}$. Its linear coset has at most
$k(A)\le k(X)k(R)$ classes under $A$, by the coset argument
of \textup{Lemma~\ref{anf:class}}. Over each such class the affine cost is at most
$v^{1/j}$, since fixed vectors independent over the fixed field remain independent over $K$: subtract the field transform of a shortest normalized dependence. The dimension of the translation quotient and the nullity agree over $K_0$.

For $xU\in P$, conjugating $x$ by $R$ sweeps out a scalar
subgroup of order $\prod_{r:\,(xU)_r\ne0}r$, by the perfect
pairings. Counting the classes in each $U$-coset gives
\[
 k(R)=c\prod_{r\mid e}\frac{r^{2a_r}+r-1}{r}
 \le k_0:=(q-1)\prod_{r\mid e}\frac{r^{2a_r}+r-1}{r}.
\]
There are at most $\varphi(j)$ field cosets of order $j$, and
$h\mid f$. Counting the affine classes over $A$ first, then
over each other coset by conjugation under the kernel, before any further fusion, gives an additional upper bound
\begin{equation}\label{anf:field}
 \frac{k(V\rtimes H)}{v|H|_p}
 \le\frac1p\left(1+\frac{L}{v}
 \left[B+k_0\sum_{\substack{j\mid f\\j>1}}\varphi(j)v^{1/j}\right]\right).
\end{equation}

There is a sharper bound for a single field coset. Modulo $R$ there
are at most $k(X)$ orbits under $X$. Over each representative
choose at most $e^2$ lifts modulo $U$. Conjugation by $U$
identifies lifts differing by $(1-\sigma)U$; at most
$c_\sigma=|C_U(\sigma)|$ scalars remain. For such a lift $g$,
the space $V/(1-g)V$ is a $K_0$-space of size at most $v^{1/j}$.
The group $C_U(\sigma)$ acts by scalars and acts freely on its
nonzero vectors. Thus the total contribution of the field coset is at most
\begin{equation}\label{anf:strongfield}
 k(X)e^2(c_\sigma+v^{1/j}-1),\; c_\sigma\le q^{1/j}-1 .
\end{equation}
Both arguments apply to the actual coset, irrespective of the order
of its lifts.

\phantomsection Finite arithmetic. For each primary factor the symplectic order gives
$r^{a_r^2}\prod_{i=1}^{a_r}(r^{2i}-1)$. In the range $n\le1023$
at $p=2,3$, or $n\le511$ at $p\ge5$, enumerate $e,f,b$
as in the coarse estimate. After factoring $e$, possible $p$
are the primes dividing some $r^i\pm1$ for $1\le i\le a_r$
and not dividing $e$. Keep $z\mid p^f-1$ and $feb$ in range.
If $t=ze$ and $\Delta=(pt-1)v-tfMe^2(q-1)$, that estimate is at most
$p$ if and only if $\Delta\ge0$ and $\Delta^4\ge(tfMe)^4v^3$.

There are 8512 admissible tuples at the first two primes and 2766
at larger primes. For those requiring the sharper estimates, the
successive counts are
\[
\begin{array}{l|rrrrrrrr}
p&2&3&5&7&11&13&17&31\\ \hline
\text{after the coarse estimate}&29&69&37&21&4&2&5&1\\
\text{settled by \eqref{anf:res}}&21&52&37&21&4&2&5&1\\
\text{further tuples settled by \eqref{anf:field}}&5&11&0&0&0&0&0&0\\
\text{left}&3&6&0&0&0&0&0&0
\end{array}
\]
The entries use the following generating functions for the full symplectic groups. In odd characteristic
the formula is Wall's, as used by
Fulman--Guralnick,
proof of Theorem~3.12~\cite{ref-bc39ae29}; in even characteristic use their Theorem~3.13(1).
\[
 k(\mathrm{Sp}_{2a}(r))=[x^a]\prod_{i\ge1}
 \begin{cases}
 (1+x^i)^4/(1-rx^i),&r\text{ odd},\\[2pt]
 (1-x^{4i})/\big((1-x^{4i-2})(1-x^i)(1-rx^i)\big),&r=2.
 \end{cases}
\]
Thus $k(T)$ is the product of the extracted coefficients.
For $p\ge5$ the largest right side of \eqref{anf:res} is $1942851/1953125<1$,
at $(5,8,1,1)$.

In that row $M=1451520$, $k(T)=30$,
$L=\lfloor\sqrt{1451520\cdot30/5}\rfloor=2951$, and
\[
 B=4+(5^4-1)/2+15(4+5^2-1)/2=526,\; v=5^8=390625.
\]
Thus \eqref{anf:res} gives
$(390625+2951\cdot526)/(5\cdot390625)=1942851/1953125$.
For $p=2,3$, taking the smaller of \eqref{anf:res} and \eqref{anf:field}
leaves the following nine tuples $(p,e,f,b)$:
\[
\begin{array}{c|l}
p &(e,f,b)\\\hline
2 &(3,2,1),\ (3,6,1),\ (9,2,1)\\
3 &(2,4,1),\ (4,1,1),\ (4,4,1),\ (8,1,1),\ (16,1,1),\ (32,1,1).
\end{array}
\]
\phantomsection The nine remaining tuples. For $e=3,p=2$ and $e=2,p=3$, the quotient $X$ embeds in
$\mathrm{Sp}_2(3)$ or $\mathrm{Sp}_2(2)$, both solvable. The first has normal
quaternion subgroup of order eight and cyclic quotient of order three;
the second is $S_3$.

The Hall argument proves these three cases.

For $(p,e,f,b)=(2,9,2,1)$, put $s=|X|_2$.
We have $s\ge4$. If $s=2$, an involution induces an odd
permutation in the regular action of $X$, and the kernel of the
sign then has odd order and index two. This would make $X$
$2$-solvable. By \textup{Lemma~\ref{anf:class}} and its proof,
$k(X)/s\le |X|_{2'}/5\le|\mathrm{Sp}_4(3)|_{2'}/5=81$.
Here $f_{2'}=1$; retaining $s$ and $k(X)$ in \eqref{anf:res}
with $B=1961$ gives
\[
 \frac{k(V\rtimes H)}{v|H|_2}\le\frac14+
 \frac{81\cdot1961}{262144}=\frac{224377}{262144}<1 .
\]

For $(3,4,4,1)$, $q=81$, $v=3^{16}$, $B=3600$ and
$k(X)\le\lfloor\sqrt{720\cdot11/5}\rfloor=39$.
The sum in \eqref{anf:strongfield}, after factoring out $k(X)$, is at most
\[
 16\left[(9-1+3^8-1)+2(3-1+3^4-1)\right]=107712.
\]
The normalized bound is $(1+39(3600+107712)/v)/3<0.367$.

On the four remaining tuples $p=q=3,\ f=b=1$,
$U=\{\pm1\}$, the group $R$ is extraspecial, and $H=A$.
The map $xU\mapsto x^2$ defines a quadratic form on $P$
with nondegenerate polar form given by commutation. Hence
$X\le O_{2a}^{\pm}(2)$, the full isometry group, where $e=2^a$.
\textup{Lemma~\ref{anf:binary}} gives $k(V\rtimes H)\le v+k(X) B$.
At $e=4$ the split group is $(S_3\times S_3)\rtimes C_2$:
the determinant form on $2$-by-$2$ matrices gives the two
left and right $\mathrm{GL}_2(2)$ actions and transposition, of full order
$72$.

The minus group is $S_5$, acting on the even-weight
subspace of $\mathbb F_2^5$ with quadratic form $\mathrm{wt}(x)/2\bmod2$.
There are five nonzero singular vectors, and the faithful action
has the full order $120$. For nonsolvable $X\le S_5$ the subgroup $X\cap A_5$ is nonsolvable because it has index at most two. Every proper subgroup of $A_5$ is solvable, so $X=A_5$ or $S_5$.
Consequently $k(X)\le7$. Now $B=12$ and $81+7\cdot12<3\cdot81$.

At $e=32$ put $J=O_{10}^{\pm}(2)$. The standard order formula gives
\[
 |J|=2^{21}(2^5\mp1)\prod_{i=1}^4(2^{2i}-1)
 \le 50030759116800.
\]
By Fulman--Guralnick, Theorem~3.21(2)~\cite{ref-bc39ae29}, $k(J)\le15\cdot2^5=480$.
Combining $k(X)\le|X|$ with $k(X)\le[J:X]k(J)$ yields
$k(X)\le\lfloor\sqrt{|J|k(J)}\rfloor\le154966978$.
With $B=22360017$ this gives
$1+k(X)B/3^{32}<2.870<3$.

\begin{lemma}[Subgroups of the orthogonal groups of dimensions six and eight]\label{anf:small-orthogonal}
Let $X\leq G=\mathrm O_m^\epsilon(2)$ and let $s=|X|_3$.
If $m=6$, then $k(X)\leq42$ for $\epsilon=+$ and
$k(X)\leq80+8s$ for $\epsilon=-$.
If $m=8$, then $k(X)\leq8080+332s$ for either sign.
\end{lemma}
\begin{proof}
For a prime $r$ and an $r$-element $a\in X$, the classes
whose $r$-part is conjugate to $a$ correspond to the
$r'$-classes of $C_X(a)$, by multiplication by $a$.
Every class of $r$-elements meets a fixed Sylow $r$-subgroup
$Q$ of $X$, so there are at most $k(Q)\leq |Q|$ such classes.

We use the primary decomposition for an odd-order isometry.
A nontrivial self-reciprocal irreducible of degree $2j$ and
multiplicity $h$ contributes $\mathrm{GU}_h(2^j)$ to its
centralizer and $(-1)^h$ to the sign of the space.
A pair of distinct reciprocal irreducibles of degree $j$
contributes $\mathrm{GL}_h(2^j)$ and positive sign.
The remaining factor is the full orthogonal group on the
fixed space. These are
Vinroot's formulas (4.4)--(4.5), with their even-characteristic convention~\cite{ref-ad185ba9}.

In dimension six, $\mathrm O_6^+(2)\cong S_8$, so
Garonzi--Mar\'oti, Theorem~1.1~\cite{ref-1f419581} gives $k(X)\leq5^{7/3}<43$.
For the minus sign, $|G|=2^7 3^4 5$. A Sylow $2$-subgroup
of $G$ is nonabelian: $G$ contains the group
$\mathrm O_4^+(2)\cong (S_3\times S_3)\rtimes C_2$, whose
Sylow $2$-subgroup is dihedral of order eight.
If $Q$ is Sylow in $X$ at two and $|Q|<128$, then
$k(Q)\leq64$. If $|Q|=128$, then $|Z(Q)|\leq32$ and
$k(Q)\leq |Z(Q)|+(128-|Z(Q)|)/2\leq80$.
Thus the pure $2$-elements, including the identity, contribute
at most $80$ classes.

For an element of order three the moved space has dimension
$2h$, and its centralizer is
$\mathrm{GU}_h(2)\times\mathrm O_{6-2h}^{\delta}(2)$,
with the zero-dimensional factor omitted. For $h=1,2,3$
the $2$-parts are $8,4,8$. Every nonidentity $3$-element
centralizes its own power of order three, so the same upper
bound $8$ applies to its centralizer. An element of order
five has one irreducible four-dimensional constituent of minus
type and a fixed plus plane. Its centralizer is
$C_5\times\mathrm O_2^+(2)$ of order $10$.
Thus at most four nonidentity $5$-classes cost at most
$2$ each. Among elements with trivial $5$-part the
nonidentity $3$-parts cost at most $8(s-1)$. The sum is
$80+8+8(s-1)=80+8s$.

In dimension eight the group orders for the two signs are
$2^{13}3^5 5^2 7$ and $2^{13}3^4 5\cdot7\cdot17$.
There are at most $8192$ pure $2$-classes. For an order-three
element of moved dimension $2h$, the same unitary and orthogonal
factorization gives centralizer $2$-parts
$128,16,16,64$ for $h=1,2,3,4$, respectively.
Hence the sections with nontrivial $3$-part and no odd prime
other than three contribute at most $128(s-1)$.

There is no element of order $25$, since $2$ has order $20$
modulo $25$. A nonidentity $5$-element has centralizer
$C_5\times\mathrm O_4^\delta(2)$ or $\mathrm{GU}_2(4)$.
The two orthogonal groups have orders $72,120$, and
$|\mathrm{GU}_2(4)|=300$. In all cases only the primes
$2,3,5$ occur and the $2$-part is at most $8$.
For each of at most $24$ nonidentity $5$-classes of $X$,
separate its commuting $5'$-part by the $3$-part in the
centralizer. There are at most $s$ such $3$-classes, each
with at most $8$ commuting $2$-classes.

This costs $192s$.
For seven, the reciprocal irreducible cubics give a centralizer
$\mathrm{GL}_1(8)\times\mathrm O_2^\delta(2)$, of order $14$
or $42$. Its $2$-part is $2$, giving at most $6\cdot2s$
classes with nontrivial $7$-part. For seventeen every
nontrivial irreducible constituent has degree eight and is
self-reciprocal. Its centralizer is the norm-one torus
$\mathrm{GU}_1(16)$ of order $17$, giving at most $16$
classes. These sections exhaust $X$, yielding
\[
 k(X)\leq8192+128(s-1)+192s+12s+16=8080+332s .
\]
\end{proof}

Finally let $e=8$ or $16$ and let $s=|X|_3\ge3$.
Here $X\le\mathrm O_m^{\pm}(2)$ with $m=2\log_2 e$, so $m=6$ for $e=8$ and $m=8$ for $e=16$.
In dimension six the minus-sign estimate also dominates the
plus-sign estimate. The two class bounds of \textup{Lemma~\ref{anf:small-orthogonal}} and the
corresponding values of $B$ give
\[
\begin{array}{c|r|r|l}
 e& B & v & k(V\rtimes H)/(v|H|_3)\text{ at most}\\\hline
 8 &117&6561& 1/s+(80/s+8)\,117/6561\\
16 &5865&43046721&1/s+(8080/s+332)\,5865/43046721 .
\end{array}
\]
The right sides decrease with $s$; at $s=3$ they are respectively
less than $0.952$ and $0.746$.
This proves \textup{Proposition~\ref{anf:theorem}}. The dimension estimate and the bounds just proved exhaust the primitive empty-layer case at every prime.

\phantomsection Verification with integers. The following Python 3 calculation uses integers and rational numbers.
The two coefficient updates multiply a polynomial by $1+cx^i$, or
divide it by $1-cx^i$, with truncation at the required degree.
\begingroup\footnotesize
\begin{verbatim}
from collections import Counter
from fractions import Fraction as Q
from math import gcd, isqrt, prod

def factors(n):
    result = {}
    r = 2
    while r*r <= n:
        while n % r == 0:
            result[r] = result.get(r, 0) + 1
            n //= r
        r += 1
    if n > 1:
        result[n] = 1
    return result

def symplectic_classes(r, a):
    coeff = [1] + [0]*a
    def multiply(i, c):
        for j in range(a, i-1, -1):
            coeff[j] += c*coeff[j-i]
    def divide(i, c):
        for j in range(i, a+1):
            coeff[j] += c*coeff[j-i]
    for i in range(1, a+1):
        divide(i, r)
        if r == 2:
            divide(4*i-2, 1)
            divide(i, 1)
            multiply(4*i, -1)
        else:
            for _ in range(4):
                multiply(i, 1)
    return coeff[a]

def coset_bound(q, e, d, fac):
    if set(fac) == {2} and d % 4 == 0:
        first = q-1 + Q(q**(d//2)-1, 2)
        other = Q(q-1 + q**(d//4)-1, 2)
        return first + (e*e//4-1)*other
    r, z = min(fac), prod(fac)
    a = d*(r+1)//(2*r)
    first = q-1 + Q(q**a + q**(d-a)-2, z)
    other = Q(q-1, r) + Q(q**(d//r)-1, z)
    return first + (e*e//r-1)*other

tested, rows, worst = Counter(), Counter(), (Q(0), ())
packet_pass, field_pass, exceptions = Counter(), Counter(), set()
for e in range(2, 1024):
    fac = factors(e)
    z, M, primes = prod(fac), 1, set()
    for r, a in fac.items():
        M *= r**(a*a)
        primes.add(r)
        for i in range(1, a+1):
            u = r**i
            M *= (u-1)*(u+1)
            primes.update(factors(u-1))
            primes.update(factors(u+1))
    for p in sorted(primes - set(fac)):
        limit = 1023 if p < 5 else 511
        for f in range(1, limit//e+1):
            q = p**f
            if (q-1) % z:
                continue
            tame = f
            while tame % p == 0:
                tame //= p
            for b in range(1, limit//(f*e)+1):
                tested[p < 5] += 1
                d, t = e*b, z*e
                v = q**d
                s = (p*t-1)*v - t*f*M*e*e*(q-1)
                if s >= 0 and s**4 >= (t*f*M*e)**4 * v**3:
                    continue
                rows[p] += 1
                kT = prod(symplectic_classes(r, a)
                          for r, a in fac.items())
                L = isqrt(M*kT//5)
                B = coset_bound(q, e, d, fac)
                bound = Q(tame, p) * (1 + L*B/v)
                if bound <= 1:
                    packet_pass[p] += 1
                if p >= 5:
                    assert bound < 1
                    worst = max(worst, (bound, (p,e,f,b)))
                elif bound > 1:
                    k0 = (q-1) * prod(Q(r**(2*a)+r-1, r)
                                      for r, a in fac.items())
                    charge = sum(p**(f*d//j)
                        * sum(gcd(i,j)==1 for i in range(1,j+1))
                        for j in range(2,f+1) if f%j==0)
                    bound = (1 + L*(B+k0*charge)/v) / p
                    if bound <= 1:
                        field_pass[p] += 1
                    else:
                        exceptions.add((p,e,f,b))
assert tested == {False:2766, True:8512}
assert rows == {2:29, 3:69, 5:37, 7:21, 11:4, 13:2, 17:5, 31:1}
assert worst == (Q(1942851,1953125), (5,8,1,1))
assert packet_pass == {2:21,3:52,5:37,7:21,11:4,13:2,17:5,31:1}
assert field_pass == {2:5,3:11}
assert exceptions == {(2,3,2,1), (2,3,6,1), (2,9,2,1),
    (3,2,4,1), (3,4,1,1), (3,4,4,1), (3,8,1,1),
    (3,16,1,1), (3,32,1,1)}
# The Hall argument removes three tuples.

Check the other six.
assert Q(1,4)+Q(81*1961,4**9) == Q(224377,262144) < 1
charge = 16*((9-1+3**8-1)+2*(3-1+3**4-1))
assert charge == 107712
assert (1+Q(39*(3600+charge),3**16))/3 < Q(367,1000)
for e, cap, B in [(4,7,12), (8,80+8*3,117),
        (16,8080+332*3,5865),
        (32,isqrt(50030759116800*480),22360017)]:
    assert B == coset_bound(3,e,e,factors(e))
    assert 3**e + cap*B < 3*3**e
\end{verbatim}
\endgroup

\subsection{Field extensions of a linear action}

Let $H\le\Gamma\mathrm L_m(q)$, $q=p^f$, let $H_0$ be its
linear kernel, and let $A\le\mathbb F_q^\times$ be an $H$-normal
scalar subgroup of $H_0$. Let $V=\mathbb F_q^m$ with its natural
semilinear $H$-action. Write $e=[H:H_0]\mid f$, $G=V\rtimes H$,
$G_0=V\rtimes H_0$, $K=H_0/A$ and $v=q^m$.

\begin{lemma}\label{aff:field}
For $e>1$ and $b=2$, or $b=3$ if $e$ is odd, one has
\[
 k(G)\le \frac{k(G_0)}{e}
   +\frac{e-1}{e}(b+1)k(K)\bigl(v^{1/b}+q^{1/b}-2\bigr).
\]
\end{lemma}
\begin{proof}
Write $F_d$ for the number of characters of $G_0$ fixed by the
subgroup of order $d\mid e$. An invariant irreducible extends
across a cyclic inertia quotient: rescale an intertwiner for a lift
of its generator so its power equals the prescribed group operator.
An orbit with inertia quotient of order $i$ therefore contributes
$i$ irreducibles. Counting generating pairs of a cyclic group gives
\[
 e k(G)=\sum_{d\mid e}J_2(d)F_d,\;
 J_2(d)=d^2\prod_{\ell\mid d,\;\ell\ {\rm prime}}(1-\ell^{-2}).
\]
For $d>1$ choose $t\in H$ whose image in $G/G_0$ generates the
subgroup of order $d$.

Let $r=q^{1/d}$ and $D=V\rtimes A$.
By the coset count before \eqref{aff:commuting}, $F_d$ counts the
$G_0$-classes in $G_0t$. Their images in $H/A$ form at most $k(K)$
$K$-classes in $K\bar t$, by the same count. For each such class
choose a lift $T\in H$ of one representative. Each $G_0$-class
above it meets $DT$. The number of these $G_0$-classes is at most
the number of $D$-classes in $DT$, which is the number of classes
of $D$ fixed by $T$.
The nonidentity scalar classes of $V\rtimes A$ are indexed by
$A\setminus\{1\}$, and the translations by the $A$-orbits on $V$.

Thus the fixed-class count in this fibre is at most
\[
 |A\cap\mathbb F_r^\times|+|A|^{-1}\sum_{a\in A}(|C_V(aT)|-1).
\]
If $z$ is the field norm of $a$, then $C_V(aT)$ lies in
$\ker(T^d-z^{-1})$, of $\mathbb F_q$-dimension $m_z$.
Fixed vectors independent over $\mathbb F_r$ remain independent
over $\mathbb F_q$, by subtracting the field transform of a shortest
normalized dependence. Thus the summand is at most $r^{m_z}-1$.
The norm fibres have equal size and the distinct eigenspaces have
total dimension at most $m$. This gives $F_d\le k(K)(r^m+r-2)$
including when $T^d\ne1$.

For $x\ge2^e$,
\[
 \sum_{1<d\mid e}J_2(d)(x^{1/d}-1)
       \le(e-1)(b+1)(x^{1/b}-1).
\]
Indeed the quotient of the two parenthesized terms decreases in $x$
and is at most $x^{1/d-1/b}$. For $b=2$, give order two weight
three and bound the remaining ratios by $2^{-e/6}$; this suffices
if $e+2\le3\cdot2^{e/6}$, valid for $e\ge16$.
For $b=3$ the corresponding test is
$e+3\le4\cdot2^{2e/15}$, valid for odd $e\ge19$.
For the remaining values put $T_0=(e-1)(b+1)$ and
$L=\sum_{1<d\mid e}J_2(d)(2^{e/d}-1)$.
The test $(L+T_0)^b\le2^eT_0^b$ uses the following integer values:
\[
\begin{array}{c|l|l}
 b&e&L\\ \hline
 2&2,\ldots,8&3,8,21,24,69,48,129\\
 2&9,\ldots,15&128,237,120,561,168,669,608\\
 3&3,5,7,9,11,13,15,17&8,24,48,128,120,168,608,288
\end{array}
\]
Apply the inequality at $x=q,v$ in the cyclic formula.
\end{proof}

Consider a normal quasisimple $L\lhd H$ with $C_H(L)=A$ scalar
and $H$ as above. Put $S=L/Z(L)$. Perfection puts $L$ in $H_0$
and makes every automorphism inducing the identity on $S$ trivial.
Thus $Z(H_0)=A$, $S\le K\le\Aut(S)$ and $O_p(H_0)=1$.
Passing to the preimage of the $p'$-part of the cyclic field image
discards an index equal to its $p$-part, which the subgroup
inequality restores. We henceforth take $p\nmid e$ and
$s=|H|_p=|K|_p$. If $p\nmid|S|$, Schreier's theorem makes $H$
$p$-solvable. Assume $p\mid |S|$.

\begin{proposition}[Linear and numerical estimates for a component]\label{aff:stationary}
Write $c=|A|$, $k_0=k(K)$. Put $D=q^{m-1}$ if $c=1$,
and $D=c+(q^{m-1}+q-2)/c$ otherwise. Let $\mathcal E$ consist of
$\mathfrak A_5,\ldots,\mathfrak A_{16}$ and
\[
 \mathrm{PSL}_2(7),\;\mathrm{PSL}_3(4),\;
 \mathrm{PSU}_3(3),\;\mathrm{PSU}_4(2),\;
 \mathrm{PSU}_4(3),\;\mathrm{Sp}_6(2),\;
 \mathrm P\Omega_8^+(2).
\]
For defining-characteristic $S$ and for $S\in\mathcal E$ one has
the linear estimate $k(G_0)\le vs$ in the range
\[
 \min\{k_0(c+(v-1)/c),\ c+(v-1)/c+(k_0-1)D\}>vs.
\]
At $p=2,3$ one has the
ordinary bound $k(K)\le ps$ in these cases; at $p\ge5$ one has
$k(K)\le5s$ in defining characteristic. For the seven displayed
socles the intermediate-group class maxima
$9,28,16,25,61,30,68$, respectively, are upper bounds. For alternating
socles of degrees at most 16 one has $k(K)\le231$, improved to 30
in degrees at most nine, and to $7,13$ in degrees five and six.
\end{proposition}
\begin{proof}
The assertions follow from \textup{Corollary~\ref{afl:application}} below.
\end{proof}

\subsubsection{Linear groups with almost simple central quotient}
A group $H$ is almost quasisimple here if $H/Z(H)$ lies between
a nonabelian simple group and its automorphism group. We first bound
the affine class count for this linear group, allowing reducible
actions. The ordinary class bounds for the field extension will be
recorded at the end.

\begin{theorem}\label{afl:main}
Let $p$ be a prime. If a finite almost-quasisimple group $H$ acts
faithfully on a finite abelian $p$-group $A$, then
\[
                    k(A\rtimes H)\le |A|\,|H|_p .
\]
\end{theorem}

\begin{lemma}\label{afl:reduction}
Put $J=H/Z(H)$ and $S=\operatorname{soc}(J)$ in
\textup{Theorem~\ref{afl:main}}. If $p\nmid |S|$, the assertion holds.
Otherwise the proof reduces to a faithful irreducible action on an
$\mathbb F_p$-space $W$ with central quotient $J$ and centre
of order prime to $p$. In passing to that image the $p$-part of
the actor decreases by the factor $|O_p(H)|$.
\end{lemma}

\begin{proof}
We use $k(X)\le [X:Y]k(Y)$ for $Y\le X$ and
$k(X)\le k(D)k(X/D)$ for $D\unlhd X$.
For the first bound count $Y$-orbits on $X$ by conjugation and use
$|C_X(y)|\le[X:Y]|C_Y(y)|$. For the second, the $D$-classes in a
coset are counted by the conjugacy classes of $D$ fixed by that coset,
by Burnside's lemma. If $H$ is $p$-solvable, a Hall $p'$-subgroup
$T$ acts faithfully on $A/pA$ by the Frattini kernel theorem.
The coprime
$k(GV)$ theorem of Gluck, Magaard, Riese and Schmid~\cite{ref-7f11f0ae} gives
\[
 k(A\rtimes H)\le [H:T]|pA|\,k((A/pA)\rtimes T)\le |A||H|_p .
\]
This applies when $p\nmid |S|$, since $\operatorname{Out}(S)$
is solvable by Schreier's theorem.

Write $A^\vee=\operatorname{Irr}(A)$. Each linear character of
$A$ extends to its split inertia group. Clifford theory and
Burnside's lemma for the stabilizers yield
\begin{equation}\label{afl:pairs}
 k(A\rtimes H)=\frac{1}{|H|}
       \sum_{\substack{x,y\in H\\xy=yx}} |(A^\vee)^{\langle x,y\rangle}|.
\end{equation}
Refine the $p$-power filtration of $A^\vee$ to one with simple
$\mathbb F_pH$-sections. For each pair $x,y$, the fixed subgroup
in an extension has order at most the product of the fixed orders on
the kernel and the quotient. If $V$ is the dual of the sum of the
sections, then $|V|=|A|$ and $k(A\rtimes H)\le k(V\rtimes H)$.

The action kernel on $V$ is a $p$-group by the unitriangular action
on the flag modulo $p$ and the Frattini kernel theorem. Conversely,
a normal $p$-subgroup fixes every simple section pointwise.
Thus the kernel is $P=O_p(H)$. Since $O_p(J)=1$, we have
$P\le Z(H)$; factoring out $P$ costs at most $|P|$ in the
class count and divides the $p$-part of the actor by exactly $|P|$.
The centre of $H/P$ is $Z(H)/P$, since $J$ is centreless.

We may now take $V$ faithful semisimple and $Z(H)$ a $p'$-group.
The last derived subgroup $L$ of the preimage of $S$ is perfect and
maps onto $S$ with central kernel. Its centralizer in $H$ is $Z(H)$
because $C_J(S)=1$. Choose a simple summand $W$ on which $L$
acts nontrivially, write $V=W\oplus T$, and let $B$ be the kernel
on $W$. Since $L$ acts nontrivially on $W$, the subgroup $B\cap L$
is proper and normal in the quasisimple group $L$. Hence
$[B,L]\le B\cap L\le Z(L)$.

For each $b\in B$
the resulting central discrepancies give a homomorphism from the
perfect group $L$, so $B$ centralizes $L$. Hence $B\le Z(H)$
is a $p'$-group and acts faithfully on $T$.
The kernel $T\rtimes B$ of $V\rtimes H\to W\rtimes(H/B)$
has at most $|T|$ classes by coprime $k(GV)$.
The new actor $H/B$ has the same $p$-part and central quotient $J$.
This proves the reduction. More precisely, if its affine class count is
bounded by $\kappa|W|$, the original count is at most
$\kappa|A||P|$, with strictness preserved.
\end{proof}

\begin{lemma}\label{afl:scalar}
Let $H$ act faithfully and irreducibly on an $\mathbb F_p$-space
$W$, with $J=H/Z(H)$ almost simple. Set
\[
 Q=|\operatorname{End}_{\mathbb F_pH}(W)|,\;
 n=\dim_{\mathbb F_Q}W,\; c=|Z(H)|,\; v=Q^n .
\]
Then $c\mid Q-1$, $n\ge2$, and
\begin{align}
 \frac{k(W\rtimes H)}{v}
 &\le k(J)\left(\frac1c+\frac{c-1/c}{v}\right),
                                  \label{afl:central-product}\\
 \frac{k(W\rtimes H)}{v}
 &\le
 \begin{cases}
  1+(k(J)-1)/Q, & n\ge3,\\
  1+(k(J)-1)(Q+1)/Q^2, & n=2 .
 \end{cases}                       \label{afl:global-scalar}
\end{align}
In particular $k(J)\le1+p(|J|_p-1)$ suffices when $n\ge3$
or $Q>p$. When $n=2$ and $Q=p$, the second line
of~\eqref{afl:global-scalar} applies; if $c=1$, one may use
$1+(k(J)-1)/p$ also in this degree.
\end{lemma}

\begin{proof}
Schur's lemma makes the endomorphism ring a finite division ring,
and Wedderburn's theorem makes it a field.
The action is $\mathbb F_Q$-linear and its scalars in $H$ form
exactly $Z(H)$; $n=1$ would make $H$ abelian.
The class number of $W\rtimes Z(H)$ is $c+(v-1)/c$, since all
nonidentity scalars are fixed-point-free. The normal subgroup class
bound gives~\eqref{afl:central-product}.

Over the identity class of $J$ the cost is at most $c+(v-1)/c\le v$.
Over a nonidentity class choose a lift $g$. Any linear class above
it meets $Z(H)g$. For $a\in Z(H)$, the lifts of $ag$ up to affine
conjugacy are the $C_H(ag)$-orbits on $W/(ag-1)W$.
Writing $d_a=\dim\ker(ag-1)$, the scalar orbits alone bound their
number by $1+(Q^{d_a}-1)/c$. If $c=1$ the resulting cost is
at most $Q^{n-1}$ in all dimensions. Otherwise the distinct
eigenspaces give $\sum_a d_a\le n$, and nonscalarity gives
$d_a\le n-1$.

Moving dimension to the largest eigenspace increases
the sum of powers, giving a maximum at $n-1,1,0,\ldots,0$.
The cost is therefore at most $c+(Q^{n-1}+Q-2)/c$.
For $n\ge3$ this is at most $Q^{n-1}$: indeed
\[
 \frac{c^2+Q-2}{c-1}
   \le c+1+\frac{1}{c-1}+Q-2\le 2Q-1\le Q^2 .
\]
For $n=2$, the cost is bounded by $c+2(Q-1)/c$, whose maximum
on $2\le c\le Q-1$ is $Q+1$ by convexity. Finally $Q>p$
implies $Q\ge p^2$, hence $Q+1\le Q^2/p$. This proves the tests.
\end{proof}

The generic estimate and the projective line. Let $X$ be a finite group with a normal elementary abelian $p$-subgroup
$V$ such that $C_X(V)=V$, and set $H=X/V$.
Suppose $J=H/Z(H)$ is almost simple, with socle $S$.
Guralnick and
Tiep, Theorem~1.4~\cite{ref-6883e402}, prove that if $O_p(H)=1$, then
$k(X)<|V|/2$ unless $S$ is of Lie type in characteristic $p$ or
\[
 S\in\{A_5,\ldots,A_{16},\ \mathrm{L}_2(7),\ \mathrm{L}_3(4),\
       \mathrm{U}_3(3),\ \mathrm{U}_4(2),\ \mathrm{U}_4(3),\
       \mathrm{Sp}_6(2),\ \mathrm{P}\Omega_8^+(2)\}.
\]
Here $\mathrm{L}_2(7)\cong\mathrm{L}_3(2)$ and
$\mathrm{U}_4(2)\cong\mathrm{PSp}_4(3)$.
This result applies to reducible actions and arbitrary extensions $X$.

\begin{proposition}\label{afl:defining-rank-one}
Let $S=\mathrm{PSL}_2(q)$ be simple, where $q=p^f$.
Suppose $H$ is a central $p'$-extension of a group
$S\le J\le\operatorname{Aut}(S)$, and $H$ acts faithfully on a
finite elementary abelian $p$-group $V$.
Then $k(V\rtimes H)\le |V|\,|H|_p$.
\end{proposition}

\begin{proof}
Write $J_0=J\cap\mathrm{PGL}_2(q)$, let $H_0$ be its inverse
image, and put $m=[J:J_0]$.
Since $\operatorname{Aut}(S)=\mathrm{P}\Gamma\mathrm{L}_2(q)$,
$m\mid f$. This also holds for $q=4,9$.
The subgroup class-number bound gives
$k(V\rtimes H)\le m\,k(V\rtimes H_0)$. Since $|H_0|_p=q$,
it suffices to bound $k(V\rtimes H_0)/|V|$ by $c$ with $m_{p'}c\le q$.

For subgroups $K\le J_0$, let $\widehat K$ denote the inverse
image in $H_0$. Give the coset sets $J_0/K$ nonnegative weights
$a_K$ such that every commuting pair in $J_0$ fixes points of
total weight at least one, counting each fixed point with its weight.
Then
\[
 \frac{k(V\rtimes H_0)}{|V|}
       \le \sum_K a_K\,\frac{k(V\rtimes\widehat K)}{|V|}.
\]
Indeed the normalized class number is
$\lvert H_0\rvert^{-1}\sum_{gh=hg}|C_{V^*}(g,h)|/|V|$, with
$g,h\in H_0$. Insert the weighted fixed-point counts in this sum
and sum first over the cosets. This gives the displayed inequality
since $J_0/K=H_0/\widehat K$ as $H_0$-sets.

All the $K$ below
are solvable. Each $\widehat K$ is therefore solvable and its Hall
$p'$-subgroup acts faithfully on $V$. The coprime $k(GV)$
theorem and the subgroup class-number bound give
$k(V\rtimes\widehat K)/|V|\le |\widehat K|_p=|K|_p$.

Let $U$ be a root subgroup of order $q$. The projective
centralizer of a nonidentity unipotent is $U$, up to conjugacy.
Give $J_0/U$ weight $1/[N_{J_0}(U):U]$.
Any pair contained in $U$ fixes at least $[N_{J_0}(U):U]$ such cosets.
For the other pairs, use the unordered eigenline pair of a nonidentity
semisimple element. Its two lines are rational or are conjugate over
$\mathbb F_{q^2}$. For each type, the eigenline pairs form one
$J_0$-orbit. Indeed $\mathrm{PGL}_2(q)$ is transitive and the
stabilizer contains a torus with representatives of every determinant
class, using diagonal matrices or the norm from $\mathbb F_{q^2}$.

For odd $p$, give each eigenline-pair orbit weight one. Any element
commuting projectively with the chosen semisimple element preserves
its unordered eigenline pair, including when it interchanges the
lines of an involution. Both stabilizers are torus normalizers of
$p'$-order. Since $[N_{J_0}(U):U]\ge(q-1)/2$, the cost is
\[
                    c\le 2+\frac{2q}{q-1}.
\]
For $f=1$, simplicity forces $q=p\ge5$ and $c<p$.
For $f\ge2$, $q\ge9$ and
$m_{p'}c\le 17f/4\le3^f\le q$. The middle inequality starts at
$f=2$ with $17/2<9$ and follows by induction. In particular
the full diagonal--field group at $q=9$ is included.

For $p=2$, $J_0=S=\mathrm{PGL}_2(q)$. Every nonidentity
semisimple element has odd order, so its projective centralizer is
the torus $T$ fixing both eigenlines. Take $S/T$ with weight
$1/2$ for each torus type. A pair in $T$ fixes at least
$[N_S(T):T]=2$ cosets. Both tori have odd order and
$[N_S(U):U]=q-1$, giving $c\le1+q/(q-1)$.
For $f\ge3$ we obtain $m_{2'}c\le 15f/7\le 2^f=q$.
For $q=4$, $m\mid2$, whence $m_{2'}=1$ and $c\le7/3<4$.
\end{proof}

The primes two and three. \begin{proposition}\label{afl:small}
Let $p=2$ or $3$, let $H$ act faithfully on a finite
$\mathbb F_p$-space $V$, and suppose that $J=H/Z(H)$ is almost
simple with socle $S$. Suppose that $Z(H)$ acts by prime-field
scalars, or that $V$ is irreducible. If $S$ is of Lie type in
characteristic $p$, or belongs to the finite exceptional list in
Guralnick--Tiep, Theorem~1.4, then $k(V\rtimes H)\le |V||H|_p$.
\end{proposition}

\begin{proof}
Put $v=|V|$, $z=|Z(H)|$ and $P=|J|_p=|H|_p$. For prime-field
scalars the sufficient test is
\begin{equation}\label{afl:small-test}
                    k(J)\le 1+p(P-1).
\end{equation}
Indeed, for $z=1$ the identity costs at most $v$ affine classes
and each other class costs at most $v/p$. The only further case is
$p=3$, $z=2$. The lifts of $1$ cost at most $(v+3)/2$ in
total. Over another $J$-class, sum over the two lifts $g,-g$,
allowing possible fusion. On each translation quotient the central
involution negates. If $d=\dim V$ and $d_\pm=\dim\ker(g\mp1)$,
then $d_\pm\le d-1$, $d_++d_-\le d$. The total cost is at most
\begin{equation}\label{afl:small-paired}
 1+\frac{3^{d_+}+3^{d_-}}2\le\frac{v/3+5}{2}\le\frac v3 .
\end{equation}
The middle bound uses the extreme dimensions $d-1,1$; the last
uses $d\ge3$, since $\operatorname{GL}_2(3)$ is solvable.

If $V$ is irreducible, $Z(H)$ embeds in its endomorphism field.
The space has dimension at least two over $\mathbb F_p[Z(H)]$,
so $v\ge(z+1)^2$. The central scalar inequality gives
\[
 \frac{k(V\rtimes H)}{v}
  \le \left(\frac1z+\frac{z-1/z}{v}\right)k(J)
  \le \frac{2k(J)}{z+1}.
\]
At two this is at most $k(J)/2$ for $z\ge3$; at three it is at
most $k(J)/3$ for $z\ge5$. If $p=3$ and $z=4$, then
$\mathbb F_9\subseteq\mathbb F_3[Z(H)]$, so the first coefficient
is at most $1/4+15/(4\cdot81)<1/3$. Thus $k(J)\le pP$ suffices
in all the additional irreducible cases.

The finite list. For $S=A_n$, $5\le n\le16$, the maxima of $k(J)$, in increasing
degree, are
\[
 7,\ 13,\ 15,\ 22,\ 30,\ 42,\ 56,\ 77,\ 101,\ 135,\ 176,\ 231.
\]
For $n\ne6$ compare the partition number of $n$ with the class
count in $A_n$, where the even cycle types with distinct odd parts
split in two. The five groups over $A_6$ have $7,11,11,8,13$
classes. Each maximum above is at most both $2|A_n|_2-1$ and
$3|A_n|_3-2$.

The other seven socles have the following ordinary class numbers.
Entries in the last two columns are paired in order; the indices are
those of $S$ in the intermediate groups, one per conjugacy class
of subgroups of $\operatorname{Out}(S)$.
\begingroup
\setlength{\arraycolsep}{3.5pt}
\[
\begin{array}{lrrll}
 S & |S|_2 & |S|_3 & [J:S] & k(J)\\ \hline
 \operatorname{PSL}_2(7)&8&3&1,2&6,9\\
 \operatorname{PSL}_3(4)&64&9&1,2,2,2,3,4,6,6,6,12&
     10,14,14,14,22,22,26,20,20,28\\
 \operatorname{PSU}_3(3)&32&27&1,2&14,16\\
 \operatorname{PSU}_4(2)&64&81&1,2&20,25\\
 \operatorname{PSU}_4(3)&128&729&1,2,2,2,4,4,4,8&
     20,34,34,25,53,59,44,61\\
 \operatorname{Sp}_6(2)&512&81&1&30\\
 \operatorname{P}\Omega_8^+(2)&4096&243&1,2,3,6&53,67,55,68
\end{array}
\]
\endgroup
These entries are the column counts in the
GAP Character Table Library~\cite{ref-1fc4b375} (GAP~4.16.0, CTblLib~1.3.11). One can check completeness by
projecting the stored subgroup fusions to the outer group and comparing
the distinct subgroup images with its subgroup conjugacy classes.

For $\operatorname{PSL}_3(4)$ the indices prime to three give at
most $22$ classes; all other groups in that row have $P\ge27$
at three. The only failure of \eqref{afl:small-test} is
$J=\operatorname{PGL}_2(7)$ at three, where $k(J)=9=3P$.
Its class representative orders are
$1,2,3,4,7,2,6,8,8$. When $z=1$, a map with rank-one
displacement has order two or three, according as its remaining
eigenvalue is $-1$ or it is unipotent. Thus at most three
nonidentity classes cost $v/3$, and the other five cost at most
$v/9$.

The result is at most $23v/9<3v$.
When $z=2$, \eqref{afl:small-paired} gives
\[
 \frac{v+3}{2}+8\,\frac{v/3+5}{2}
       =\frac{11v}{6}+\frac{43}{2}\le\frac{71v}{27}<3v.
\]

Defining characteristic in rank at least two. Write $q=p^f$. For ordinary types and diagram twists, let $r$
be the absolute rank and $N$ the number of positive roots, so
$|S|_p=q^N$. Fulman--Guralnick,
Corollary~1.2(3)~\cite{ref-bc39ae29}, gives
$k(J)\le100q^r$ for every intermediate $J$. Thus
\eqref{afl:small-test} holds when $q^{N-r}\ge51$ at two or
$q^{N-r}\ge34$ at three.

For $A_2$ and ${}^2A_2$ put $\delta=(3,q\mp1)$, respectively.
Fulman--Guralnick, Corollaries~3.7(2) and~3.11(2)~\cite{ref-bc39ae29}, give
$\delta k(S)\le q(q+8)$, and $|\operatorname{Out}(S)|$ divides
$2f\delta$. At two this yields
\[
 k(J)/[J:S]_2\le [J:S]_{2'}k(S)\le f_{2'}q(q+8)\le q^3
\]
for $q\ge8$, using $f\le q/2$. It also holds at $q=4$
since $f_{2'}=1$ and $4+8\le4^2$. The simple socle at $q=2$
is $\operatorname{PSL}_3(2)\cong\operatorname{PSL}_2(7)$.
At three, $k(J)\le2fq(q+8)$, which at $q=3$ gives $66\le79$.
For $q\ge9$ use $f\le q/3$ and $q+8\le2q$ to obtain
$k(J)\le4q^3/3\le3q^3-2$.

For the other root systems $N=r(r+1)/2,r^2,r(r-1)$ in the
classical families $A,B/C,D$, and $N=6,24,36,63,120$ in
$G_2,F_4,E_6,E_7,E_8$. At two the remaining small parameters give
$\operatorname{Sp}_4(2)'\cong A_6$,
$\operatorname{Sp}_4(4)$, $\operatorname{PSL}_4(2)\cong A_8$,
$\operatorname{PSU}_4(2)$, and $G_2(2)'\cong\operatorname{PSU}_3(3)$.
Only $\operatorname{Sp}_4(4)$ is new; its three intermediate class
counts are $27,30,30$ and $|S|_2=256$. At three the remaining
parameters are $\operatorname{PSp}_4(3)\cong\operatorname{PSU}_4(2)$
and $\operatorname{PSL}_4(3),\operatorname{PSU}_4(3)$.
For the latter two the maxima are $56,61$, respectively, and
$|S|_3=729$.

For Suzuki and Ree groups, Table~1 of Fulman--Guralnick bounds
$k(S)$ by $q+3,\ q+8,\ q^2+4q+17$ in types
${}^2B_2,{}^2G_2,{}^2F_4$, respectively. At their simple
parameters the outer group consists of field automorphisms. Thus
\[
 \begin{array}{lll}
  f(q+3)\le q^2 &(q\ge8),&{}^2B_2,\\
  f(q+8)\le q^3 &(q\ge27),&{}^2G_2,\\
  f(q^2+4q+17)\le 2fq^2\le q^{12} &(q\ge8),&{}^2F_4 .
 \end{array}
\]
The right-hand powers are precisely $|S|_p$. The simple derived
groups at the smallest Ree parameters are $\operatorname{PSL}_2(8)$
at three with counts $9,11$ and $|S|_3=9$, and the Tits group
at two with counts $22,29$ and $|S|_2=2048$.

Defining characteristic in type $A_1$. Let $S=\operatorname{PSL}_2(q)$ be simple. Put
$L=J\cap\operatorname{PGL}_2(q)$ and $e=[J:L]\mid f$.
The quotient $J/L$ is cyclic. A subgroup of order $a$ fixes
at most $q^{1/a}+c$ conjugacy classes of $L$, where $c=1$
at two and $c=2$ at three. At two use the trace on
$\operatorname{SL}_2(q)$: each nonzero trace gives one semisimple
class, and trace zero gives the identity and one unipotent class.
At three the projective invariant $t=(\operatorname{tr}g)^2/\det g$
is unchanged by diagonals and raised to the field power by a
semilinear lift.

On $\operatorname{PGL}_2(q)$ there is at most
one class at each $t\ne0,4$, by normalizing the trace to one.
At zero there are at most two involution classes and at four there
are the identity and the unipotent class. On $\operatorname{PSL}_2(q)$
the determinant-one trace is determined up to sign, and the determinant
on the ambient regular semisimple centralizer is onto (the norm in
the nonsplit case). Thus there is at most one class for each $t\ne4$,
also at zero. At four the identity and at most two unipotent classes
occur.

A fixed $t$ belongs to the field of size $q^{1/a}$.
This proves the bound for both choices of $L$ and every lift.

By Brauer's permutation lemma the same count applies to fixed
ordinary characters of $L$. Each character extends to its inertia
group since the quotient is cyclic. Clifford theory then gives
$e\,k(J)=\sum_{x,y\in J/L}|\operatorname{Irr}(L)^{\langle x,y\rangle}|$:
an orbit with stabilizer of order $b$ contributes $b$ characters
and $eb$ to the sum. The identity pair contributes at most $q+c$;
all other pairs contribute at most $\sqrt q+c$. Hence
\[
 k(J)\le q/e+(e-1/e)\sqrt q+ce .
\]
For $e=1$, $q+c\le1+p(q-1)$. At three and $e\ge2$,
\[
 \frac{k(J)+2}{q}\le\frac12+\frac f{\sqrt q}+\frac{2f+2}{q}
 \le\frac12+\frac23+\frac23<3,
\]
since both field-degree terms decrease from $f=2$.

At two,
$f=e=2$ gives $k(J)=7$. For $f\ge3$ and $e\ge2$ the
decreasing bounds give $k(J)/q\le 1/2+3/\sqrt8+3/8<2$.
Now $P\ge q$, so integrality gives \eqref{afl:small-test}
also in type $A_1$. The same trace argument gives an ordinary
bound for defining $p\ge5$: the parameter $t$ has at most
$q^{1/a}+2$ classes fixed by a subgroup of field order $a$,
by the odd-characteristic proof above. At $e=1$ this gives
$k(J)\le q+2<3q$. At $e\ge2$ it gives
\[
 k(J)/q\le 1/2+f/\sqrt q+2f/q
       \le 1/2+2/5+4/25<3 .
\]
Both field terms decrease from $f=2$ on replacing $q$ by $5^f$.

In particular $k(J)\le3|J|_p$ in defining rank one at these primes.
\end{proof}

Alternating socles at larger primes. \begin{theorem}\label{afl:alternating}
Let $p\ge5$ and let $H$ act faithfully on a finite abelian $p$-group
$A$. If $J=H/Z(H)$ is almost simple with socle $A_n$, $n\ge5$,
then $k(A\rtimes H)\le |A||H|_p$.
\end{theorem}

\begin{proof}
Apply \textup{Lemma~\ref{afl:reduction}}. We may assume $p\le n$
and take $V$ faithful and irreducible for its almost-quasisimple
linear group with centre of $p'$-order.

For $n\ge17$,
Guralnick--Tiep,
Corollary~6.11~\cite{ref-6883e402} gives $k(V\rtimes H)<|V|/2$ for every such
almost-quasisimple actor. The alternating exceptions in their
Theorem~1.4 have $5\le n\le16$.

Orders in the projective quotient. Let $\mathbb F_q=\operatorname{End}_{\mathbb F_pH}(V)$,
$d=\dim_{\mathbb F_q}V\ge2$ and $v=q^d$. Then
$Z=Z(H)=H\cap\mathbb F_q^\times$, $c=|Z|\mid q-1$, and
$J\le\operatorname{PGL}_d(q)$. Above the identity class of $J$ there
are at most $k(V\rtimes Z)=c+(v-1)/c\le v$ classes. Above a
nonidentity class $[x]$, fix a lift $g\in H$. Every linear class
has a representative $zg$ for some $z\in Z$. Above that linear
class, the affine classes are the $C_H(zg)$-orbits on $V/(zg-1)V$.
If $e_z=\dim\ker(zg-1)$, the scalars alone have
$1+(q^{e_z}-1)/c$ orbits there. Summing over $z$ gives at most
$q^{d-j}+c-1$ classes over $[x]$ whenever all $e_z\le d-j$.

We can always take $j=1$. If $zg-1$ has rank one, then $zg$
fixes a hyperplane pointwise and its remaining eigenvalue
is its determinant in $\mathbb F_q^\times$. If that
eigenvalue is one, $zg$ is unipotent with a single block of size two.
Otherwise $zg$ is diagonalizable. Thus $j=2$ is valid unless
$|x|=p$ or $|x|\mid q-1$. Write $k=k(J)$ and let $h$ count
the nonidentity classes meeting this order condition. We obtain
\begin{equation}\label{afl:alternating-orders}
 \frac{k(V\rtimes H)}{v}\le
 1+\frac{h}{q}+\frac{k-1-h}{q^2}+\frac{(k-1)(q-2)}{q^d}.
\end{equation}
The argument works with the actual central extension defining $H$.

The finite degree range. For $5\le n\le16$ and $J=A_n,S_n$, the $p$-part is
$s=(n!)_p$. Enumerate partitions of $n$, assigning each the least
common multiple of its parts as its order. For $A_n$ retain types
with $n$ minus the number of parts even, and count a type twice
exactly when its parts are distinct and odd. For $q=p$ use in
\eqref{afl:alternating-orders} the lower dimension $2$ at $n=5$,
$3$ at $6\le n\le11$, and $4$ at $12\le n\le16$.
Indeed $|A_6|>|\operatorname{PGL}_2(5)|$, and for $n\ge7$ we have
$n!/2>n(n^2-1)\ge|\operatorname{PGL}_2(p)|$.

Also $|\operatorname{PGL}_3(p)|<p^8$, while
$12!/2>11^8$ and $13!/2>13^8$.
The maxima of the right side divided by $s$, over both groups and
all $p\le n\le16$, are as follows.
\begin{center}
\begin{tabular}{cccrr}
\toprule
$p$&Maximum&Attaining group&$k$&$h$\\
\midrule
5&$537/625$&$S_9$&30&9\\
7&$16621/16807$&$S_{13}$&101&30\\
11&$74791/161051$&$S_{16}$&231&25\\
13&$266677/371293$&$S_{16}$&231&97\\
\bottomrule
\end{tabular}
\end{center}
For $q>p$, the $j=1$ estimate gives $k(V\rtimes H)/v\le
1+2(k-1)/q$ and $q\ge p^2$. The same partitions give $k\le30$
through degree $9$, $k\le101$ through degree $13$, and
$k\le231$ through degree $16$. At $p=5$ use $s\ge25$ from
degree $10$, and at $p=7$ use $s\ge49$ from degree $14$.

At $p=11,13$, the uniform bound of $231$ suffices.
For an explicit recurrence for the finite table, start with the empty
partition of zero. To enumerate the partitions of $n$ with parts
at least $t$, prepend $i=t,\ldots,n$ in turn to the partitions
of $n-i$ with parts at least $i$. Retain the class orders with
the parity and splitting rule just given. For each of $A_n,S_n$
let $h$ be the number of recorded orders equal to $p$ or
divisors $>1$ of $p-1$, $k$ the total number recorded, and
$s=p^{\sum_{j\ge1}\lfloor n/p^j\rfloor}$.

Substituting $q=p$
and the displayed minimum dimension into
\eqref{afl:alternating-orders}, then dividing by $s$, gives the
four maxima from $2(12+10+6+4)=64$ rows.

For $n=6$, the three further groups are
$\operatorname{PGL}_2(9),M_{10},\operatorname{Aut}(A_6)$, with
respectively $11,8,13$ classes. Their only active prime
$p\ge5$ is five. The $j=1$ estimate and $d\ge2$ give
$k(V\rtimes H)/v\le1+12(1/q+(q-2)/q^2)\le121/25<5$
for every $q\ge5$. This includes their central covers and all
extension fields. The intermediate groups and their ordinary tables
are recorded in the
GAP
Character Table Library~\cite{ref-1fc4b375}.
\end{proof}

The six remaining finite socles. \begin{proposition}\label{afl:six}
Let $H$ act faithfully on a finite abelian $p$-group $A$, where
$p\ge5$. Suppose $J=H/Z(H)$ is almost simple with socle $S$ of
order divisible by $p$. If $S$ is one of
\[
 \mathrm{L}_3(4),\; \mathrm{U}_3(3),\; \mathrm{U}_4(2),\;
 \mathrm{U}_4(3),\; \mathrm{Sp}_6(2),\; \mathrm{P}\Omega_8^+(2),
\]
then $k(A\rtimes H)<p|A|\,|O_p(H)|$.
In particular $k(A\rtimes H)<|A||H|_p$. For
$\mathrm{P}\Omega_8^+(2)$ at five, $|J|_5=25$.
\end{proposition}

\begin{proof}
By \textup{Lemma~\ref{afl:reduction}} it suffices to prove
$k(W\rtimes H)<p|W|$ for the faithful irreducible image with the
same central quotient $J$. The cost of passing to the graded
action is at most $|O_p(H)|$.

Put $Q=|\operatorname{End}_H(W)|$, $w=\dim_{\mathbb F_Q}W$,
$c=|Z(H)|$, $k=k(J)$ and $R=k(W\rtimes H)/|W|$. Schur's lemma
identifies $Z(H)$ with the subgroup of scalar matrices in $H$, so
$c\mid Q-1$. Every class of $H$ with representative $h$ lifts
to at most $|W/(h-1)W|$ affine classes, by translation conjugacy.

The determinant test. Suppose $Q=p$ and $c=1$, so $H=J$. If
$\operatorname{rank}(h-1)=1$, then either $h$ is a transvection of
order $p$, or it is semisimple with a single eigenvalue different
from $1$. In the latter case $|h|=\operatorname{ord}(\det h)\mid p-1$.
Choose an embedding $\mathbb F_p^\times\hookrightarrow\mathbb C^\times$.
The determinant gives one linear character of $J$ on all its classes.
For each linear character $\chi$ with $\chi^{p-1}=1$, count the
classes of order $p$ and the classes with
$1<|h|\mid p-1$ and $\operatorname{ord}(\chi(h))=|h|$.

Let $b_{\det}$ be the maximum of these counts. Then
\begin{equation}\label{afl:six-det}
 R\le 1+\frac{b_{\det}}p+\frac{k-1-b_{\det}}{p^2}.
\end{equation}
The table gives the maxima of the entire right side over
$S\le J\le\operatorname{Aut}(S)$, up to conjugacy in
$\operatorname{Aut}(S)$. The active primes at least five are exactly
the ones with entries.
\[
 \begin{array}{l|r|r|cc}
 S&\#\,J&\max k(J)&p=5&p=7\\ \hline
 \mathrm{L}_3(4)        &10&28&64/25&134/49\\
 \mathrm{U}_3(3)        & 2&16&--&76/49\\
 \mathrm{U}_4(2)        & 2&25&61/25&--\\
 \mathrm{U}_4(3)        & 8&61&113/25&137/49\\
 \mathrm{Sp}_6(2)       & 1&30&58/25&12/7\\
 \mathrm{P}\Omega_8^+(2)& 4&68&107/25&134/49
 \end{array}
\]
For example the maximum $113/25$ is attained at
$\mathrm{PGU}_4(3)$, an extension of the socle by $C_4$.
The full automorphism group gives $101/25$.

The scalar fibres. Suppose $c\ge2$. Fix a lift $g$ of a projective class. Each linear
class above it has a representative $ag$, $a\in Z(H)$.
For $d_a=\dim\ker(ag-1)$, the scalars have exactly
$1+(Q^{d_a}-1)/c$ orbits on $W/(ag-1)W$.
Over the identity projective class the resulting cost is at most
$c+(Q^w-1)/c$. At every other class $\sum_a d_a\le w$, since
the eigenspaces correspond to distinct eigenvalues. Each $d_a\le w-1$.
Concentrating the dimensions at $w-1,1$ gives cost at most
$c+(Q^{w-1}+Q-2)/c$. Adding these bounds yields
\begin{equation}\label{afl:six-scalars}
 R\le \frac{kc}{Q^w}+
       \frac{1+(k-1)/Q+(k-1)/Q^{w-1}}{c}.
\end{equation}
This also allows fusion among the representatives $ag$.

If $Q\ge p^2$, then $Q\ge25$ and $w\ge2$.
For $c=1$ the bound $R\le1+67/Q<5$ follows from nonscalarity.
For $c\ge2$, \eqref{afl:six-scalars} gives
$R\le68c/Q^2+(1+134/Q)/c$, a convex function of $c$.
At $c=2$ it is at most $136/625+(1+134/25)/2<5$.
At $c=Q-1$ it is at most $68/25+(1+134/25)/24<5$.

Now let $Q=p$ and $c\ge2$. All six socles have order at least
$6048>|\mathrm{GL}_2(7)|$, so $w\ge3$.
At $p=7$, use $k\le68$ in~\eqref{afl:six-scalars}.
The upper bounds at $c=2,6$ are, respectively,
$136/343+(1+67/7+67/49)/2<7$ and
$408/343+(1+67/7+67/49)/6<7$.
Convexity gives the result throughout. At $p=5$, the same argument
with $k\le30$ gives at most $60/125+(1+29/5+29/25)/2<5$ at
$c=2$ and $120/125+(1+29/5+29/25)/4<5$ at $c=4$.

It remains to consider $\mathrm U_4(3)$ and
$\mathrm{P}\Omega_8^+(2)$ at five. Both orders are divisible by seven.
Since $5$ has multiplicative order six modulo seven,
any faithful representation over $\mathbb F_5$ has $w\ge6$.
Write $b$ for the number of projective classes of orders $2,4,5$.
A rank-one difference $ag-1$ forces the projective order of $g$
to be one of these: a transvection retains its order projectively,
and the eigenvalue ratio of a semisimple reflection has the same
order as its determinant.

Hence on the remaining nonidentity classes
every $d_a\le w-2$. Concentration at $w-2,2$ bounds the cost by
$c+(5^{w-2}+23)/c$. With $c=2,4$ this gives
\begin{equation}\label{afl:six-five}
 R\le\frac{kc}{5^6}+
 \frac{5^6-1+b(5^5+3)+(k-1-b)(5^4+23)}{c\,5^6}.
\end{equation}
Indeed the bound before substituting $w=6$ is a constant plus
$5^{-w}\bigl(kc+(-1+3b+23(k-1-b))/c\bigr)$, whose coefficient
is positive.

The data for $\mathrm U_4(3)$ are as follows, with outer subgroups
in ATLAS notation.
\[
 \begin{array}{c|rrrrrrrr}
 J/S&1&2_1&2_2&2_3&4&(2^2)_{122}&(2^2)_{133}&D_8\\ \hline
 k&20&34&34&25&53&59&44&61\\
 b& 4& 8& 8& 6&14&16&12&17
 \end{array}
\]
For $\mathrm{P}\Omega_8^+(2)$ the pairs $(k,b)$ are
$(53,14)$, $(67,18)$, $(55,8)$ and $(68,15)$ for the outer
subgroups $1$, $C_2$, $C_3$ and $\mathfrak S_3$, respectively.
The respective maxima in~\eqref{afl:six-five} are
$48454/15625$ and $2066/625$, both less than five.
This completes the proof.
\end{proof}

Reproducing the exceptional table. Use the ordinary tables in the
GAP Character Table Library~\cite{ref-1fc4b375} (CTblLib~1.3.11). For each
socle take the quotient of the top character table by its unique
minimal normal subgroup. Composing the stored class fusions identifies
the images of each listed intermediate subgroup in that quotient.
More explicitly, the six outer groups in the order used above are
$D_{12},C_2,C_2,D_8,1,S_3$, with dihedral subscripts denoting
group orders. Their numbers of subgroup conjugacy classes are
$10,2,2,8,1,4$, respectively.

For $D_{12}$, the three
order-two rows represent the central involution and the two
reflection classes. The three order-six rows represent the rotation
group and the two dihedral subgroups of index two. For $D_8$ the
three order-two rows have the same description, and its order-four
rows represent the rotation group and the two four-groups.
In each row the order and the set of occupied outer conjugacy
classes distinguish all these subgroup classes. The library names
of the three order-six tables over $\mathrm L_3(4)$ have suffixes
\texttt{.6}, \texttt{.3.2\_2}, \texttt{.3.2\_3}; the two four-group
tables over $\mathrm U_4(3)$ have suffixes
\texttt{.(2\^{}2)\_\{122\}}, \texttt{.(2\^{}2)\_\{133\}}.

For each intermediate table $T$, the following GAP expressions
read the class orders, the eligible number $b$ and its refinement
$b_{\det}$ used in \eqref{afl:six-det} and \eqref{afl:six-five}.
\begin{verbatim}
o := OrdersClassRepresentatives(T);;
b := Number(o,r->r=p or (r>1 and (p-1) mod r=0));;
linear := Filtered(Irr(T),chi->chi[1]=1 and
                  ForAll(chi,x->x^(p-1)=1));;
detbound := Maximum(List(linear,chi->Number([1..Length(o)],
    i->o[i]=p or (o[i]>1 and (p-1) mod o[i]=0 and
                   Order(chi[i])=o[i]))));;
\end{verbatim}
Taking the maxima of the displayed rational expressions over these
tables gives exactly the tabulated bounds.

Defining characteristic in higher rank. \begin{proposition}\label{afl:higher-defining}
Let $S$ be a simple group of Lie type over $\mathbb F_q$, with
$q=p^f$, $p\ge5$, and absolute rank $r\ge2$. Then
\[
                    k(J)<|S|_p
       \;(S\le J\le\operatorname{Aut}(S)).
\]
Consequently, if $H$ acts faithfully on a finite abelian $p$-group
$A$ and $J=H/K$ for a normal $p$-solvable subgroup $K$,
then $k(A\rtimes H)<|A||H|_p$.
\end{proposition}

\begin{proof}
Write $N$ for the number of positive roots of the absolute root
system, so $|S|_p=q^N$.
Fulman--Guralnick,
Corollary~1.2(2),(3)~\cite{ref-bc39ae29}, give
\[
       k(S)\le q^r+30q^{r-1},\; k(J)\le100q^r .
\]
For $r\ge3$, $N-r\ge3$ and $q^3\ge125$.
This includes ${}^3D_4(q)$, with $r=4,N=12$.
For $G_2$ we have $N=6,r=2$; for $B_2=C_2$ we have
$N=4,r=2$, so the same comparison works when $q>10$.
For $C_2(5)$ and $C_2(7)$ the outer group has order two, and
\[
            k(J)\le 2k(S)\le 2(q^2+30q)<q^4 .
\]
The integral prime powers $q=p^f$ with $p\ge5$ in this rank
which are at most ten are precisely five and seven.

For $S=\mathrm{PSL}_3^\epsilon(q)$, with $\epsilon=1$ for the
linear and $\epsilon=-1$ for the unitary group, put
$d=\gcd(3,q-\epsilon)$. The class parametrization of Simpson and Frame~\cite{ref-b565b523} gives
\begin{equation}\label{afl:three-class}
                 d\,k(S)=q^2+q-\epsilon+d^2+d-1 .
\end{equation}
Here is the count. In the determinant-one group before quotienting
by its centre, there are $q^2$ semisimple classes. Equivalently,
the two nonconstant coefficients below the leading term in a monic
determinant-one cubic are arbitrary in $\mathbb F_q$ in the linear
case. In the unitary case the trace is arbitrary in $\mathbb F_{q^2}$
and determines the other coefficient by conjugation.

A noncentral
semisimple class with a repeated root has spectrum
$(\lambda,\lambda,\lambda^{-2})$, with $\lambda$ in the cyclic
group of order $q-\epsilon$ and $\lambda^3\ne1$.
Each of these $q-\epsilon-d$ classes gives one additional class with
a nontrivial Jordan block. At each of the $d$ central scalars the
partition $(2,1)$ gives one additional class and the partition
$(3)$ gives $d$, by the determinant image of the regular
unipotent centralizer. Thus the determinant-one group has
$q^2+q-\epsilon+d^2$ classes.

If $d=3$, multiplication by
either nontrivial central scalar fixes exactly the regular semisimple
class with eigenvalues the three cube roots of unity: invariance
forces such a triple by the determinant. Burnside's formula for the
central action now gives~\eqref{afl:three-class}.

The outer group has order $2fd$. Since $d\le3$, every $J$
satisfies
\[
 k(J)\le 2fd\,k(S)\le 2f(q^2+q+12)<q^3 .
\]
For the strict inequality use $q\ge5f$ and
$(2/5)(1+1/5+12/25)<1$. This exhausts the root systems in the
stated characteristic.

Finally a Hall $p'$-subgroup $D$ of $K$ acts faithfully on
$A/pA$, since the kernel of reduction in $\operatorname{Aut}(A)$
is a $p$-group. The coprime $k(GV)$ theorem and the subgroup-index
class bound give $k(A\rtimes K)\le |A||K|_p$, first factoring
the normal subgroup $pA$ in $A\rtimes D$.
Now $k(A\rtimes H)\le k(A\rtimes K)k(J)<|A||K|_p|S|_p
\le |A||H|_p$.
\end{proof}

\begin{proof}[Proof of \textup{Theorem~\ref{afl:main}}]
Apply \textup{Lemma~\ref{afl:reduction}}. We may assume $p\mid |S|$
and take $V$ faithful irreducible for an almost-quasisimple group
with $O_p(H)=1$. The affine group $X=V\rtimes H$ has
$C_X(V)=V$ by faithfulness. Guralnick--Tiep's Theorem~1.4 above
therefore suffices unless $S$ lies
in defining characteristic or on their finite list.
At two and three \textup{Proposition~\ref{afl:small}} covers both alternatives.
At $p\ge5$, defining rank one is \textup{Proposition~\ref{afl:defining-rank-one}},
and higher rank is \textup{Proposition~\ref{afl:higher-defining}}.
The alternating socles are covered by \textup{Theorem~\ref{afl:alternating}}.
For $\mathrm L_2(7)$ the only active prime at least five is seven,
its defining prime. \textup{Proposition~\ref{afl:six}} covers the six
other socles. All estimates apply to the actual irreducible image,
so the transfer in \textup{Lemma~\ref{afl:reduction}} completes the proof.
\end{proof}

\begin{corollary}\label{afl:application}
In the notation of the field extension, $k(G_0)\le v s$.
For defining-characteristic $S$, or for $S$ on the finite list
in the linear and numerical estimates above, $k(K)\le ps$ at
$p=2,3$. In defining characteristic one has $k(K)\le 3s$
at $p\ge5$. The seven nonalternating maxima and the alternating
bounds in those estimates hold for every intermediate $K$.
\end{corollary}
\begin{proof}
The action of $H_0$ on $V$ is faithful and its centre is $A$.
Apply \textup{Theorem~\ref{afl:main}} to $H_0$: its central quotient
is $K$ and $|H_0|_p=s$.

The ordinary bounds at two and three
are established in the proof of \textup{Proposition~\ref{afl:small}},
including $k(\mathrm{PGL}_2(7))=9$ at three. At $p\ge5$
the trace argument there gives $3s$ in defining rank one;
\textup{Proposition~\ref{afl:higher-defining}} gives $s$ in higher rank.
The finite class maxima are the column counts and partition counts
in the proof of \textup{Proposition~\ref{afl:small}}.
\end{proof}

Application to the field extension. To verify the linear estimate outside the indicated range, observe
first that $k(V\rtimes A)=c+(v-1)/c$. For a nontrivial class of
$K$ choose a linear lift $g$. For $a\in A$ put
$d_a=\dim_{\mathbb F_q}\ker(ag-1)$. Translations and $A$
give at most $1+(q^{d_a}-1)/c$ classes above $ag$.
Each $d_a\le m-1$ because $g$ is nonscalar, and the distinct
eigenspaces have total dimension at most $m$. For $c\ge2$ the
sum is largest when the dimensions are $m-1,1,0,\ldots,0$; for
$c=1$ its single term is at most $q^{m-1}$.

Thus every nonidentity
quotient class costs at most $D$, while the normal-subgroup
inequality gives the other term of the displayed minimum.
The field quotient requires no further affine hypothesis on $V$.
By \textup{Lemma~\ref{aff:field}} and the bound $k(G_0)\le vs$ of
\textup{Corollary~\ref{afl:application}}, in the exceptional or defining cases
it suffices, for $e>1$, that
\[
           (b+1)k(K)(v^{1/b}+q^{1/b}-2)\le vs.
\]
At two take $b=3$; $q\ge8$, $m\ge2$, and the ratio to $vs$
is at most $8(q^{-4/3}+q^{-5/3})\le3/4$.
At three take $b=2$. The ratio is at most $9(q^{-1}+q^{-3/2})<1$
for $q\ge27$, and at most $9(9^{-3/2}+9^{-5/2})<1$ for
$q=9,m\ge3$.

In $\mathrm{PGL}_2(9)$ the two possible active
simple socles are $A_5,A_6$. Their tests are
$3\cdot7\cdot10\le81\cdot3$ and $3\cdot13\cdot10\le81\cdot9$.
At $p\ge5$ in defining characteristic use
$15(q^{-1}+q^{-3/2})<1$, since $q\ge25$. For the exceptional
socles with $m\ge3$ it suffices that $6k(K)\le s\sqrt v$.
Here $s\ge p$ and $\sqrt v\ge q^{3/2}\ge p^3$ since $1<e\mid f$.
For $p\ge7$ use $6\cdot231<7^4$. At $p=5$ the nonalternating
socles satisfy $6k(K)\le6\cdot68<5^4$. For alternating socles
of degree at most nine use $6\cdot30<5^4$.

In degree at least ten
two disjoint five-cycles give $s\ge|S|_5\ge25$, so
$6\cdot231<25\cdot5^3\le s\sqrt v$. In degree two at $p\ge5$,
$S\le K=H_0/A\le\mathrm{PGL}_2(q)$ since $A$ consists of all the
scalars in $H_0$. As $p\mid |S|$, the Dickson--Faber
classification~\cite{ref-bb7571c0} gives $S\simeq\mathrm{PSL}_2(p^a)$
or $S\simeq A_5$. In the latter case $p=5$ and
$A_5\simeq\mathrm{PSL}_2(5)$. The defining-characteristic estimate
therefore applies in both cases.

For all other socles
Guralnick--Tiep, \emph{The non-coprime $k(GV)$ problem},
Theorem~1.4~\cite{ref-6883e402} gives $k(G_0)<v/2$: $V$ is self-centralizing,
$O_p(H_0)=1$ and $H_0/Z(H_0)$ is almost simple.
The subgroup inequality suffices for $e\le2s$.
Since $LA\le H_0$, $e\mid|\Out(S)|$; thus $e>2s$ outside the
exceptions leaves cross-characteristic Lie type, $m\ge3$.
Fulman--Guralnick, Corollary~1.2(3)~\cite{ref-bc39ae29}, gives $k(K)\le100u^h$.
Here $u$ is the integral defining field parameter and $h$ is
the absolute rank; in unitary type the natural matrices are over
$\mathbb F_{u^2}$.

We have
\[
                         u^h\le(2m^2)^{\min(h,8)} .
\]
Indeed $S$ acts faithfully on the $m^2$-dimensional endomorphism
space of the projective representation; the kernel on endomorphisms
consists precisely of scalar matrices upstairs. Outside the Suzuki
family, take a subgroup $(\mathrm P)\mathrm{SL}_2(u)$ by
Liebeck--Nikolov--Shalev, Theorem~1.1~\cite{ref-8a3c756f}. Its additive root group
has a nontrivial weight in cross characteristic. The diagonal torus
acts on such a weight with orbit size $(u-1)/(2,u-1)$; the identity
endomorphism supplies a trivial weight.

This gives $u\le2m^2$.
In a Suzuki group the torus of order $u-1$ acts freely on the
nontrivial characters of the elementary abelian centre of a Sylow
two-subgroup; the same weight argument applies
(Offer--Thas--Van Maldeghem, p.~378~\cite{ref-bf7b2a3a}).
At $h\ge9$ use a special linear subgroup $\mathrm{SL}_j(b_0)$
in a classical Levi, with $(j,b_0)=(h+1,u)$ in split type $A$,
$(\lfloor(h+1)/2\rfloor,u^2)$ in unitary type, and $(h-1,u)$
on hyperbolic pairs in the other classical families.
In its projective image the affine last-column subgroup
$\mathbb F_{b_0}^{j-1}\rtimes\mathrm{SL}_{j-1}(b_0)$ embeds:
a scalar in its kernel has last diagonal entry one.

Nonzero translation
weights form a single orbit. Thus $m^2\ge b_0^{j-1}\ge u^{h-2}$,
which implies the displayed inequality also in high rank.

For use at two and three we record the small Sylow estimates.
At two, $u$ is odd and $s\ge4$ in rank one. For
$(\mathrm P)\mathrm{SL}_{j}^{\pm}(u)$ the factors with degrees
$2,\ldots,j$ are even and the even degrees each contribute at
least eight. Division by the centre costs at most $j_2$, giving
$s\ge2^{j-1}4^{\lfloor j/2\rfloor}/j_2\ge2^j$.
In types $B_h,C_h$ use $h$ factors $u^{2i}-1$ and central
divisor at most two. Types $D_h,{}^2D_h$ have $h-1$ such factors,
one more even factor, and central divisor at most four.

The
exceptional groups in odd characteristic have separate order
factors divisible by $u^2-1,u^6-1$, allowing a central two;
for ${}^2G_2(u)$ instead use $(u-1)(u^3+1)$, of two-part eight.
This gives $s\ge8$ in ranks two and three, $s\ge16$ in higher rank.
At three in rank at least three, $3\mid u^2-1$. In type $A$ the
degrees two and four both contribute; a nontrivial central three-part
requires $3\mid j$, hence $j\ge6$, and is absorbed in the distinct
degree-$j$ factor.

All other classical groups have two even degrees
and centre prime to three. In exceptional type use separate factors
divisible by $u^2-1,u^6-1$, with the degree-eight factor absorbing
the central three in $E_6,{}^2E_6$; in ${}^2F_4(u)$ use
$(u^4-1)(u^3+1)$ with $u=2^{2i+1}$. Thus $s\ge9$.
With $a=\min(h,8)$, the remaining field test follows from
\[
                 200(b+1)(2m^2)^a\le s p^{fm(1-1/b)}.
\]
Here are the endpoints $(s_0,f_0,a_0,b)$, with $e\mid f$:
\[
\begin{array}{c|c|rrrr}
p&h&s_0&f_0&a_0&b\\ \hline
2&1&4&9&1&3\\
2&2,3&8&17&3&3\\
2&\ge4&16&33&8&3\\
3&1,2&3&7&2&2\\
3&\ge3&9&19&8&2\\
\ge5,\ e\ {\rm even}&\text{all}&5&12&8&2\\
\ge5,\ e\ {\rm odd}&\text{all}&5&11&8&3
\end{array}
\]
At $m=3$ direct substitution suffices in every row, taking $p=5$
in the last two.

As $m$ increases by one the left side grows by at
most $(4/3)^{2a_0}$, less in each row than $p^{f_0(1-1/b)}$.
This proves the contribution of a component with scalar centralizer.

\subsection{Ordered tensor factors and component orbits}

For a primitive irreducible $H$ take the product $E$ of one
$H$-orbit of $d$ components. The $E$-socle of $V$ is nonzero
and $H$-invariant, and its rational isotypic summands form a
permuted decomposition. Hence $V|_E$ is semisimple homogeneous
and $A=\operatorname{im}(\mathbb F_p E)$ is a matrix algebra
with centre $F=\mathbb F_q$, $q=p^f$. The algebras
$A_i=\operatorname{im}(\mathbb F_p E_i)$ for the individual
components commute and generate $A$. The radical of $A_i$
therefore generates a nilpotent ideal of $A$ and vanishes.

Each $Z(A_i)$ centralises every $A_j$, so it lies in $F$
and is a subfield. The components
are conjugate under $H$, so these subfields have the same order
and coincide with one subfield $F_0$. Each $A_i$ is central
simple over $F_0$. Multiplication maps the central simple algebra
$\bigotimes_{F_0}A_i$ onto $A$ and hence is an isomorphism.
Comparing centres gives $F_0=F$. The $A_i$ are thus matrix
algebras over $F$, of equal degree since they are conjugate under
$H$.

Consequently
\[
                 V=(F^a)^{\otimes d}\otimes_F F^b,\; a\ge2,\ b\ge1 .
\]
The multiplicity algebra is its commutant. Removing the permutation
and the common field automorphism from a normalizing operator leaves
inner automorphisms of the matrix factors. Thus each element has
semilinear tensor representatives with the same field companion. In a
subgroup preserving an ordered factor $U$, the kernel of its
projective semilinear action has trivial field companion and acts
faithfully and linearly on the complementary factor: its scalar on $U$
can be absorbed there.

This assertion needs no homomorphic choice
of representatives of the projective image.

\begin{lemma}\label{aff:fusion}
Let a finite group $N$ act on a finite group $V$, and let $K\lhd N$.
Write $M=N/K$ and $j=|M|$. Let $p$ be a prime and let $v$ and $X$
be positive real numbers.
If $k(V\rtimes K)\le v|K|_p$ and $F_{V\rtimes K}(x)\le v|K|_p/X$
for every $1\ne x\in M$, then
\[
 \frac{k(V\rtimes N)}{v|K|_p}\le j^{-1}+
                              \bigl(k(M)-j^{-1}\bigr)/X .
\]
\end{lemma}
\begin{proof}
The number of full-group classes within the kernel is the mean
of its $j$ fixed-class counts. Each other quotient class contributes
at most its individual fixed-class count.
\end{proof}
\begin{proposition}[Ordered factors of degree at least three]\label{aff:ordered}
Let $W,U$ be spaces over $\mathbb F_q$ of characteristic $p$, with
$3\le w=\dim W\le t=\dim U$.

On the prime-field space
$V=W\otimes_{\mathbb F_q}U$, suppose every element of $H\le
\mathrm{GL}_{\mathbb F_p}(V)$ is a tensor of two semilinear maps with the same
companion field automorphism, preserving the two indicated factors.
Assume the affine bound on every strictly smaller prime-field space. Then
\[
                         k(V\rtimes H)\le |V||H|_p .
\]

\end{proposition}
\begin{proof}
Use the projective semilinear action on $W$ to form $J\le
\mathrm P\Gamma\mathrm L(W)$, with kernel $K$. A lift of an
element of $K$ is exactly $1\otimes b$ for a unique
$b\in\mathrm{GL}(U)$, since the scalar on $W$ can be absorbed into $U$.
Put $N=V\rtimes K$, $j=|J|$, $X=q^t$, $v=X^w$, and $s=|J|_p$.
The $K$-module $V$ is a sum of $w$ copies of $U$.
Quotienting out $w-1$ copies and applying the normal subgroup
inequality $k(G)\le k(M)k(G/M)$ gives
\[
 k(N)\le X^{w-1} k(U\rtimes K)\le v|K|_p,\; k(K)\le X|K|_p.
\]
This settles $J=1$.

Put $M=\operatorname{Hom}_{\mathbb F_q}(U,\mathbb F_q)$.
The field trace identifies $D=V^\vee$ with
$\operatorname{Hom}_{\mathbb F_q}(W,M)$: the functional for $\phi$
sends $w_0\otimes u$ to
$\operatorname{Tr}_{\mathbb F_q/\mathbb F_p}(\phi(w_0)(u))$.
The trace pairing is nondegenerate, and the dimensions agree.
Fix $1\ne x\in J$ and a lift $g\in H$, with first factor $T$
and field companion $\sigma$. Since every element of $K$ acts
as $1\otimes b$, all $y\in Kg$ have representatives with the
same first factor $T$. If the second factor of $y$ is $S_y$, put
$B_y(\lambda)=\sigma\circ\lambda\circ S_y^{-1}$ on $M$.

Invariance of the trace under $\sigma$ gives
\[
              y\phi=B_y\phi T^{-1}.
\]
An $\mathbb F_q$-linear map satisfying $\phi T=B_y\phi$ is determined
by its values on any vectors whose $T$-orbits span its domain:
the value on $T^i v$ is $B_y^i\phi(v)$.

We claim that either $W$ or a $T$-invariant hyperplane
$P\le W$ is spanned by the orbits of at most $w-2$ vectors.
Since $x\ne1$, some $v,Tv$ are independent. Indeed, a
semilinear map fixing all lines is scalar: testing sums of two
basis vectors first makes the diagonal entries equal, and testing
$ae_i+e_j$ then shows that its companion fixes every $a\in\mathbb F_q$.
Let $P_0$ be the span of the orbit of $v$. If
$\dim P_0\ge3$, adjoining a basis modulo $P_0$ proves the claim
for $W$.

Otherwise $P_0$ is a plane. If a vector in $W/P_0$
and its image are independent, lift it to $v'$. The orbits of
$v,v'$ span at least four dimensions, and adjoining vectors to
span $W$ again suffices. In the remaining case every line of
$W/P_0$ is invariant. Take the inverse image $P$ of a
hyperplane there, using the zero space when $w=3$.
The orbit of $v$ and a basis of $P/P_0$ give the required
$1+(w-3)$ generators.

In the first case set $Z=0$. In the hyperplane case restrict
$\phi$ to $P$, with kernel
$Z=\operatorname{Hom}_{\mathbb F_q}(W/P,M)$.
Restriction is surjective and equivariant under $\langle K,g\rangle$.
The orbit generators bound the number of fixed maps, irrespective
of the second factor:
\begin{equation}\label{aff:quot}
                   |C_{D/Z}(y)|\le |M|^{w-2}=X^{w-2}
                   \; (y\in Kg).
\end{equation}
For $a\in C_K(y)$, projection bounds $|C_D(a,y)|$ by
$X^{w-2}|C_Z(a,y)|$. The remaining sum in \eqref{aff:commuting} is
\[
 \frac1{|K|}\sum_{y\in Kg}\sum_{a\in C_K(y)} |C_Z(a,y)|.
\]
Let $g$ act on $Z^\vee\rtimes K$ by the dual action on $Z^\vee$
and conjugation on $K$. The commuting-pair count in
\eqref{aff:commuting} gives this sum for the number of classes of
$Z^\vee\rtimes K$ fixed by $g$.

The sum runs over all $y=kg$ with
$k\in K$, even when two such elements induce the same map on
$Z^\vee$. It is therefore at most $k(Z^\vee\rtimes K)$. For $Z=0$ use the bound on $k(K)$
above. Otherwise $K$ is faithful on $Z$ since it acts
trivially on $W/P$ and faithfully by its contragredient action
on $M$. Its dual is faithful as well, and
$\dim_{\mathbb F_p} Z^\vee=t[\mathbb F_q:\mathbb F_p]<\dim_{\mathbb F_p}V$.
In both cases dimension induction and the preceding estimates give
$F_x:=F_N(x)\le X^{w-1}|K|_p$.

The full inverse image $\widehat J\le\Gamma\mathrm L(W)$ of $J$
has scalar kernel of order $q-1$, and acts faithfully on a
strictly smaller prime-field space. In its affine group the
nonzero translations give at least one class in addition to a
class over each ordinary class of $\widehat J$. Hence
\[
 k(J)\le k(\widehat J)\le k(W\rtimes\widehat J)-1
       \le q^w s-1\le Xs-1.
\]
If $j\ge X-1$, \textup{Lemma~\ref{aff:fusion}} for
$V\rtimes K\lhd V\rtimes H$ with quotient $J$ bounds
$k(V\rtimes H)/(v|K|_p)$ by
$s-1/X+(1-1/X)/j\le s$. If $j\le X-1$, insert
$k(J)\le j$ in the same lemma. The resulting expression is at
most one since $(j-1)(j+1-X)\le0$.

This proves the assertion.
\end{proof}
\phantomsection Ordered factors of degree two. Now let $N$ preserve $U\otimes_F W$, where $\dim_F U=2$,
$\dim_F W\ge2$. Put $M\le{\rm P}\Gamma{\rm L}_2(q)$ for the
projective action on $U$, $K$ for its kernel,
$X=|W|$, $v=X^2$, $g=|K|$, $s=|K|_p$, $t=|M|_p$.
We prove the same ordered bound in this case and retain its estimates
when $N$ is a point stabilizer on components.
Let $A=k(V\rtimes K)/v$. For $1\ne x\in M$
write $F_x$ for the number of $V\rtimes K$-classes above $x$.

If $R_1$ denotes the number of rank-one classes in $K$
(rank of $h-1$ on $W^*$), then
\[
 A\le \frac{s}{q}+\frac{1-q^{-1}}{g},\;
 \frac{F_x}{v}\le\frac{1-q^{-2}}{X}+\frac{s}{q^2}
                    +\frac{(q-1)R_1}{q^2X},\;
 R_1\le\nu(s+q-3),
\]
where $\nu$ counts the $K$-orbits of lines on $W^*$.
Indeed for a commuting pair in $K$ put
$r=|(W^*)^{h,z}|/X$; its contribution to $A$ is $r^2/g$.
Outside the identity pair $r\le1/q$ and the smaller affine
inequality gives $\sum r/g\le s$. For a nonidentity coset the
exact count is
\[
 F_x=g^{-1}\sum_{y\mapsto x}\ \sum_{h\in C_K(y)}
            |(V^\vee)^{h,y}|.
\]
This follows by averaging the affine commuting equation over
translations. Identify $V^\vee$ with $\operatorname{Hom}_F(U,W^*)$
by field trace.

A nonidentity projective semilinear transformation
on $U$ has a representative $T$ with $e,Te$ independent for
some $e$; testing the lines through $(1,a)$ proves this even for
a pure field map. A $y$-fixed map is determined by its value at $e$,
which must lie in $(W^*)^h$. Each $K$-class of $h$ has either
zero or $g$ commuting pairs in the sum. Charge the identity, rank
one, and higher ranks separately, using $k(K)\le Xs$. At a given
image line the group inducing the identity modulo that line has a
shear kernel of size at most $s$.

Any nonidentity multiplier scales
the shear kernel freely, so its coset is one kernel class. This yields
at most $(s-1)+(q-2)$ nonidentity classes per line orbit.
Finally
\[
 \frac{k(V\rtimes N)}{v}\le A+(k(M)-1)\max_{x\ne1} F_x/v .
\]
An empty sum is understood if $M=1$.

For numerical use put $M_0=M\cap\operatorname{PGL}_2(q)$. We claim $k(M)\le2qt$ for
$q\ge4$, and
$k(M)\le5,3$ at $q=3,2$.  For a tame $M$ the linear group is cyclic, dihedral,
$V_4,A_4,S_4,A_5$ or trivial, by
Beauville, \S1~\cite{ref-3601d4f0}.
The last five cases cost at most $5f\le2q$ in odd characteristic,
and only the trivial one occurs at two. On a cyclic rotation subgroup
of order dividing $q\pm1$, the field coset of exponent $0<i<f$
induces powering by $\pm p^i$. Its twisted classes number at most
$p^{(i,f)}+1$: modulo the common divisor in question, both $p^i$
and $p^f$ are signs, so the same holds for $p^{(i,f)}$.

The
bounds at $q=2,3$ hold since $M\le{\rm P}\Gamma{\rm L}_2(q)=\operatorname{PGL}_2(q)$
for prime $q$. This group is isomorphic to $S_3$ for $q=2$ and to
$S_4$ for $q=3$. Every subgroup of $S_3$ has at most three classes,
and every subgroup of $S_4$ has at most five. For $q\ge4$ the
identity field costs at most $q+1$. If $M_0$ is dihedral with
rotation subgroup $C$ of order at least three, each field coset
has two $C$-cosets. Representatives of these act on $C$ by
$p^i$ and $-p^i$, so each has at most $p^{(i,f)}+1$ classes
under $C$.

For cyclic $M_0$ there is one such coset for each
field automorphism. At odd $p$ each nonidentity field coset thus
costs at most $2(\sqrt q+1)$, and $2(f-1)\le\sqrt q-1$ for
$f\ge2$. In characteristic two $M_0$ is cyclic. The total is at
most $q+1+(f-1)(\sqrt q+1)\le2q$ when $f\le\sqrt q$. The
only exception for $f\ge2$ is $q=8$, where the total is at most
$9+2\cdot3<16$. For $p$-solvable $M$ take a Hall $p'$-subgroup and use
$k(G)\le[G:J]k(J)$. This subgroup bound follows by counting the
conjugation orbits of $J$ on $G$.

If $M$ is not $p$-solvable then neither is $M_0$;
Faber, Theorem~B~\cite{ref-bb7571c0},
gives $M_0=\operatorname{PSL}_2(u),\operatorname{PGL}_2(u)$
for $u$ a power of $p$, or $A_5$ with $p\mid60$.
For these groups $k(M_0)\le2|M_0|_p$, from the two tori and the
unipotent classes; thus $k(M)\le2ft$.

Counting all lines gives
$F_x/v\le(2s+q-2)/q^2$, since $X\ge q^2$.
If $M$ is not $p$-solvable, $q\ge4$ and $t\ge3$.
For $s\ge2,\ q\ge5$ the total ratio is at most
\[
 \frac{1}{qt}+\frac{1}{gst}
   +\frac{2f}{q}\left(\frac{2}{q}+\frac{1}{s}\right)
 \le \frac{1}{15}+\frac{1}{12}+\frac{3}{4}
                    \left(\frac{2}{5}+\frac{1}{2}\right)<1 .
\]
Here $f/q\le3/8$ for prime powers $q\ge5$. For $s=1$ use
$A\le1$ by the coprime $k(GV)$ theorem and $F_x/v\le1/q$;
the ratio is at most $1/t+2f/q\le1$. At two $q\ge8,\ t\ge4$;
at three $q\ge9,\ f/q\le2/9$; at larger primes $f/q\le1/5$.
For $q=4$, $A_5\le M\le S_5$ and $(k(M)-1)/t\le1$;
the total divided by $vt$ is at most
$s/16+1/(4s)+(s+1)/8<s$.

If $M$ is $p$-solvable, replace $N$ by the inverse image of
a Hall $p'$-subgroup of $M$, charging its index to $|N|_p$.
Now $t=1$. If $K$ is $p$-solvable, apply the same subgroup
bound and the coprime $k(GV)$ theorem~\cite{ref-7f11f0ae} to a Hall $p'$-subgroup acting on $V$.
Otherwise $g\ge60$, $s\ge3$, and $s\ge4$ at two (a group with
two-part two has a normal odd-order subgroup by its regular sign).
The last derived subgroup $L$ of $K$ is nontrivial perfect. It
fixes all lines in orbits of length at most four pointwise, since
$S_4$ and the scalar group are solvable.

Its common fixed space
$W_0$ on $W^*$ has codimension at least two: otherwise its image
on the quotient is trivial and it acts by shears. Thus for $q\ge4$,
$(q-1)\nu\le(1+4/q^2)X/5-1\le X/4-1$. This gives
\[
  F_x/v\le X^{-1}+(5s+q-3)/(4q^2).
\]
For all $q\ge5$, using $k(M)\le2q$, the total divided by $v$
is at most $(7s+q+1)/(2q)+1/60<s$. At $q=4$ a tame subgroup
of $S_5$ is cyclic of order at most five, and the corresponding
bound is $s/4+1/60+4(1/16+(5s+1)/64)<s$.

At $q=3,2$, $\operatorname{GL}_2(q)$ is solvable, so $W_0$
has codimension at least three. At $q=3$,
$(q-1)\nu\le(31/135)X$, $F_x/v\le1/X+5s/36$, and the total
divided by $v$ is at most $8s/9+4/X+1/g<s$, since $X\ge27$.
At $q=2$ one has $\nu\le X/4-1$. In codimension at least four
this follows by charging $1/5$ off $W_0$; in codimension three
the quotient image of $L$ is a nontrivial perfect subgroup of
$\operatorname{GL}_3(2)$, hence the full group (order $168$,
perfect, with no possible proper perfect subgroup of order at
least $60$).

Each orbit off $W_0$ then has at least seven elements.
It follows that $F_x/v\le(5s-1)/16$. For the only nontrivial
tame quotient, $M=C_3$, both outer cosets have $F_{\rm out}$ classes under
$V\rtimes K$; these are already whole-group classes as a representative
generates the quotient. Burnside on the identity coset gives
\[
       k(V\rtimes N)/v=(A+8F_{\rm out}/v)/3
                 \le s-1/6+1/(6g)<s .
\]
The case $M=1$ follows from $A\le s$. This proves the ordered
estimate in every characteristic.
\phantomsection Permuted components of degree two. Take $N$ to be a point stabilizer on an orbit of $d\ge2$ planes.

In the preceding notation $W=(F^2)^{\otimes(d-1)}\otimes_F F^b$;
write $M_0=M\cap\mathrm{PGL}_2(q)$.
First let $d=2,3$.
Write $S$ for a component modulo its centre. Then $S$ lies
normally in $M_0$, $t\ge |S|_p$, $s\ge |S|_p^{d-1}$ and
$g\ge60^{d-1}$, since the other components lie in $K$ and
their central product maps onto $S^{d-1}$. The scalar central
intersections are prime to $p$. Projective simplicity gives
$q\ge4$. The stabiliser $N$ normalises the component $E_i$
on the chosen plane, so $M$ normalises $S$.

Let
$T\in\Gamma{\rm L}_2(q)$ represent an element of $C_M(S)$.
Its scalar commutators with $E_i$ define a linear character of
this perfect group and hence are trivial. Thus $T$ commutes with
the algebra $A_i$ generated by $E_i$ over $\mathbb F_p$.
Since $F\subseteq A_i$, the map $T$ is $F$-linear. It commutes
with the full matrix algebra on the plane and is therefore scalar.
Consequently $M$ embeds in $\operatorname{Aut}(S)$.

Write $\rho=k(V\rtimes N)/(vst)$. Since $[H:N]=d$, it suffices
that $d\rho\le d_p$, also when $N$ is not normal. For $d=p$
the ordered estimate already gives this. When $p\mid|S|$, one has
$k(M)/t\le2f$, and the ordered bound before its numerical
simplification reads
\[
 \rho\le \frac{1}{qt}+\frac{1}{gst}
             +\frac{2f}{q}\left(\frac{2}{q}+\frac{1}{s}\right).
\]
At $p\ge5$, $s,t\ge5$ gives $\rho\le36/125<1/3$.
At $p=3,d=2$, $q\ge9,\ s,t\ge3,\ f/q\le2/9$, giving
$\rho\le2/27+(4/9)(2/9+1/3)<1/2$. At $p=2,d=3$, one has
$s\ge16,\ t\ge4$; for $q\ge8$ the result is at most
$1/32+1/1024+(3/4)(2/8+1/16)<1/3$. At $q=4$ the sharper
ordered estimate gives
$\rho\le1/16+1/(4s^2)+(1+1/s)/8<1/3$.

When $p\nmid|S|$, Beauville gives $S=A_5,\ p\ge7$.
In fact $q\ge11$, since $5\nmid|\operatorname{PGL}_2(7)|$.
Then $A_5\le M_0\le S_5$ and $M_0=A_5$: $S_5$ is absent
from the tame list in this characteristic. Hence $k(M)\le5f$.
For $s\ge p$ the same ordered calculation gives
\[
 \rho\le\frac{1}{11}+\frac{1}{420}
               +\frac{5}{7}\left(\frac{2}{11}+\frac{1}{7}\right)<1/3 .
\]
For $s=1$, $N$ is $p$-solvable since $K,M_0$ have $p'$-order
and $M/M_0$ is cyclic. The core of $N$ in $H$ is $p$-solvable
and the quotient embeds in $S_d$ for $d\le3$; Hall and coprime
$k(GV)$ give the result.

Now suppose $d\ge4$.
Put $c=2^{d-3}$. Every nonidentity $h\in K$ has fixed codimension
at least $c$ on $W^*$. If all planes are preserved and some
plane action is nonscalar, triangularizing the other tensor maps
gives codimension at least $2^{d-2}b$. If all are scalar, the
nonidentity multiplicity action costs at least $2^{d-1}$.
For a nontrivial permutation of the $d-1$ planes, transport a basis
around each cycle and triangularize its return, over the algebraic
closure.

Triangularize the multiplicity map and filter by total
basis index. The graded map permutes binary words with nonzero
coefficients, with at most $2^{d-2}$ singleton words among
$2^{d-1}$. Each other orbit contributes at most one fixed dimension
per multiplicity index, also in characteristic two. This gives
codimension at least $b2^{d-3}$ on the original space.
In the commuting-pair estimates replace $1/q$ by $1/q^c$
away from the identity. Thus $A\le1/g+s/q^c$ and
$F_x/v\le1/X+s/q^c$.

In particular
\[
 \frac{k(V\rtimes H)}{v|H|_p}\le d\left(
 60^{1-d}+\frac{k(M)}{t}
       \left(q^{-2^{d-3}}+q^{-2^{d-1}}\right)\right).
\]
In the active case $k(M)/t\le2f\le q$; in the inactive case
$k(M)/t\le5f\le q$ by $p\ge7$. At $q=4$ there is the sharper
bound $5f/4=5/2$ since $M_0=A_5$.
For $d=4,q=4$ the right side is at most
$4/60^3+10(4^{-2}+4^{-8})<1$. For $d=4,q\ge5$ it is at most
$4/60^3+4(5^{-1}+5^{-7})<1$. For $d\ge5,q\ge4$ its maximum
under $k(M)/t\le q$ is at most
$5/60^4+5(4^{-3}+4^{-15})<1$. Indeed the negative exponents in
the parentheses double before multiplication by $q$, and the
factor $(d+1)/d$ is at most $6/5$.

This proves the moved-plane assertion using smaller dimension alone.
\phantomsection Permuted components of degree at least three. Take $a\ge3$, $d\ge2$; write $N_1$ for a position stabilizer
of index $d$, $U=F^a$, $W=(F^a)^{\otimes(d-1)}\otimes F^b$,
and $X=|W|$, $v=X^a$. Let $M$ be the projective semilinear image
on $U$, $K$ its kernel, $g=|K|$, $s=|K|_p$, $t=|M|_p$.
The other components give $g\ge60^{d-1}$. Dimension induction on
the full scalar inverse image of $M$ on $U$, and on $K$ on $W$,
gives $k(M)\le q^a t$, $k(K)\le Xs$.

For $d\ge3$, every nonidentity member of $K$ has fixed
codimension at least $c=a^{d-2}$ on $W^*$. Members of $K$
are linear after absorbing the scalar on $U$.
A nonscalar operator on a preserved factor of degree $a$
has largest eigenspace of dimension at most $a-1$;
triangularizing the other, position-preserving operators gives
codimension at least $a^{d-2}b$. If the component operators
are all scalar, a nonidentity action from the multiplicity
factor has codimension at least $a^{d-1}$.

For a nonidentity permutation of the remaining positions,
transport bases around its cycles and triangularize each
return and the multiplicity operator. Filter by the sum of
the basis indices. On the graded module at most $a^{d-2}$
of the $a^{d-1}$ words are fixed. Each other orbit contributes
at most one fixed dimension per multiplicity index. Thus
the fixed codimension is at least
$b(a^{d-1}-a^{d-2})/2\ge c$, also on the original module.

The identity quotient coset contributes at most
$v(1/g+s q^{-(a-1)c})$: in the commuting-pair formula
the fixed fractions on $W^*$ are raised to the $a$-th
power, and every pair other than the identity has fraction
at most $q^{-c}$. For another quotient class use the
additive dual $\operatorname{Hom}(U,W^*)$.
Choose a projective representative $T$ and $e\in U$
with $e,Te$ independent. Complete these to a basis.
A fixed map for a lift is determined by its values at
$e$ and at the last $a-2$ basis vectors, hence by
$a-1$ values.

In the affine coset sum, the term commuting
with $h\in K$ has all values in $(W^*)^h$.
The term $h=1$ costs at most $X^{a-1}$. Each other
$K$-class costs at most $(X/q^c)^{a-1}$, by \eqref{aff:commuting}.
The class contribution divided by $v$ is therefore
at most $X^{-1}+s q^{-(a-1)c}$.

The subgroup class inequality for $N_1$ now bounds the
ratio for the entire affine group by
\[
 d\left(60^{1-d}+q^{\,a-(a-1)a^{d-2}}
                     +q^{\,a-a^{d-1}}\right).
\]
At $a=d=3,\ q=2$ this is $3/3600+27/64<1$.
Increasing $a$ or $q$ decreases the two power terms.
On increasing $d$ each power term falls by a factor of
at least two, whereas $(d+1)/d\le4/3$.
This proves the assertion for all $d\ge3,a\ge3,b\ge1$.

For $d=2,a\ge3,b\ge2$ no other positions can move in $K$.
The two linear cases above give $c=\min(a,b)\ge2$.
The same ratio is at most
$2(1/60+q^{2-a}+q^{-a})<1$ for odd $q$, already
at $a=q=3$. At $p=2,d=2$ take the bound for the ordered
subgroup and absorb its index in $|H|_2$, including $b=1$.

In the binary case of two positions, \textup{Proposition~\ref{aff:ordered}} on $N_1$
gives $k(V\rtimes H)\le2v|N_1|_2=v|H|_2$.
It remains to treat $d=2$, $b=1$ at an odd prime. Set $E=E_1E_2$
for these two components, $N=N_H(E_1)$, and $w=|N|_p=|H|_p$.
The ordered estimate gives $k(V\rtimes N)\le vw$. For this paragraph
we write $s=|S|_p$ and $g=|Z(E_1)|$, where $S=E_1/Z(E_1)$.
Put $C=C_H(E)\le F^\times$ and $o=|\Out(S)|$. The component embeds in $\mathrm{SL}_a(q)$, so $g\mid\gcd(a,q-1)$ and $C$ contains these $g$ scalars.

Conjugation embeds $H/C$ in $\operatorname{Aut}(S)\wr C_2$ with independent socle $S^2$, since an automorphism of a perfect group trivial on its central quotient is trivial. Thus $w\ge s^2$. If $s=1$, then $CE$ has $p'$-order and $H/(CE)$ is solvable by Schreier's theorem. Take a Hall $p'$-subgroup of the $p$-solvable $H$, apply the coprime $k(GV)$ theorem~\cite{ref-7f11f0ae}, and use the subgroup inequality. Assume $s\ge p$ henceforth. We have
\[
  o\le4af,\; k(S)\le g s q^a/(q-1).
\]
The first follows from Guralnick--Mar\'oti--Pyber, Lemma~7.8~\cite{ref-8d4281bf}, applied by restriction of scalars to the simple section of $\mathrm{SL}_{af}(p)$.

For the second apply affine induction to $F^\times E_1$ on its factor $F^a$ and pass to the quotient by $Z(E_1)$, which is a direct product of $S$ and a cyclic group of order $(q-1)/g$.

Let $F_{\rm out}$ be the number of $(V\rtimes N)$-classes in
the other coset. By the coset count before \eqref{aff:commuting},
an element of that coset fixes $F_{\rm out}$ classes of $V\rtimes N$.
Each class in the coset is a $(V\rtimes H)$-class, since its
representative generates the quotient. Thus
\[
 k(V\rtimes H)=\tfrac12\{k(V\rtimes N)+3F_{\rm out}\}.
\]
It suffices to prove $F_{\rm out}/(vw)\le1/3$.
Under $J=N/C$, the outer coset of $H/C$ contains at most $o\,k(S)$ classes. Modulo $S^2$, its centralizer in $J/S^2\le\Out(S)^2$ injects into the first coordinate, so its number of classes is at most $o$.

Above each such class the number of coset classes under $S^2$ is at most $k(S)$, by the fixed-class formula on the two switched factors. At most $o$ projected classes have identity square on both simple quotients. In a given fibre representatives with identity square have the form $(\alpha,\alpha^{-1})\tau$; changing $\alpha$ by an inner automorphism gives conjugacy by an element on the first axis of $S^2$.

\phantomsection One eigenspace estimate in every degree. Put $r=a(a-1)/2,\ l=a(a+1)/2$. A field-linear switch acts after identification as $(R\otimes1)\tau$. If $R$ is nonscalar, each eigenspace has dimension at most $r$. For two or more eigenvalues, triangularize $R$ with diagonal entries $t_i$ and filter tensor words by total index. At eigenvalue $\lambda$ the dimension is at most
\[
 \#\{i:t_i=\lambda\}+\#\{i<j:t_i t_j=\lambda^2\}.
\]
If $j>0$ entries equal $\lambda$, the $j(a-j)\ge j$ crossing pairs fail the product condition. For a single eigenvalue write $R=tD^2$ with $D$ nonscalar unipotent, possible since $p$ is odd.

Conjugating gives $t(D\otimes D)\tau$, with opposite eigenvalues on the symmetric and alternating squares. The alternating square has dimension $r$. In a Jordan basis filter $D$ so all steps along its chains increase weight away from the head, except one adjacent pair with equal weights. The associated graded operator is $J_2\oplus 1^{a-2}$. Its symmetric-square invariants have dimension $1+(a-2)+(a-2)(a-1)/2=r$: on $\operatorname{Sym}^2 J_2$ substitution $y\mapsto y+x$ fixes only the span of $x^2$ since $2\ne0$.

Passing to the graded module bounds the original fixed dimension. When $R$ is scalar the two eigenspace dimensions are $l,r$, and the automorphism induced by the square on $S$ is the identity.

Over a single projected class with a representative $y$, every linear class has a representative in $Cy$. For field-linear $y$ the translations over $cy$ give orbits on $V/(cy-1)V$, and $C$ acts freely off zero. The contributing fixed spaces for different $c$ are distinct eigenspaces. For nonscalar $R$ the sum of their dimensions is at most $a^2=2r+a\le3r$. Concentrating their dimensions into parts of size $r$ maximizes the sum of $q^d-1$. Thus this entire fibre costs at most $L=q+3q^r/g$.

For scalar $R$ use $A=q+(q^l+q^r)/g$. For a field companion $\sigma$ of order $e>1$, conjugation by $C$ leaves precisely $|C^\sigma|$ classes in $Cy$. Each translation quotient is a vector space over $F^\sigma$ of size at most $q^{a^2/e}$: fixed vectors independent over $F^\sigma$ remain independent over $F$, by the shortest normalized dependence argument. The fixed scalars act freely off zero on the quotient. Thus the field fibre costs at most $E_{\rm fld}=q^{a^2/2}+\sqrt q$; set $E_{\rm fld}=0$ for $f=1$.

Summing gives the uniform switch estimate
\[
 \frac{F_{\rm out}}{vw}\le \frac{4af}{s^2q^{a^2}}A+
           \frac{4afg}{s(q-1)}q^{\,a-a^2}\max(L,E_{\rm fld}).
\]
The first summand need only count field-linear scalar returns. The second overcounts by allowing all projected classes. This does not assume that an outer class splits in the actual stabilizer.

\smallskip
In the first summand use $g\ge1$. Its exponents of $q$ become $1-a^2,-r,-l$. In the second write the linear contribution with exponents $1+a-a^2,a-l$, and the field contribution with exponents $a-a^2/2,a-a^2+1/2$. In each term use $g\le q-1$ for $f=1$, or $g\le a$ for $f\ge2$. All resulting terms decrease with $a\ge3$: the polynomial factor grows by at most $((a+1)/a)^2\le16/9$ and each exponent drops by at least one, with $q\ge3$. Evaluate at $a=3$.

At $f=1$, use $s\ge q$. This gives
\[
 \frac{12}{q^2}(q^{-8}+q^{-3}+q^{-6})
 +\frac{12}{q}\left(q^{-5}+\frac{3q^{-3}}{q-1}\right)
 \le \frac{5710}{19683}<\frac3{10}.
\]
At $f\ge2$ use $s\ge3,\ f\le q/3,\ q\ge9$. After substituting $g\le3$ at $a=3$, the field bound dominates the linear bound because $q^{-5}+q^{-3}\le q^{-3/2}+q^{-11/2}$. The result is
\[
 \frac49(q^{-7}+q^{-2}+q^{-5})
 +\frac{4q}{q-1}(q^{-3/2}+q^{-11/2})
 \le\frac{7412071}{43046721}<\frac15.
\]
Both displays decrease with $q$. This proves the required $1/3$ bound.
\begin{proof}[Proof of \textup{Theorem~\ref{thm:unified-affine}}]
The reduction by invariant subgroups treats arbitrary abelian
$p$-groups once the elementary abelian assertion is proved.
In a fixed elementary abelian dimension the reducible case has
already been settled from smaller dimensions.

For imprimitive
irreducible actions the successive-cycle estimate, with
\textup{Proposition~\ref{aff:two-cycle}}, treats all summand sizes except ternary
lines, for which the signed-permutation argument gives the result.

Now suppose $H$ is primitive and irreducible. The Hall
$p'$-subgroup argument proves the result when $H$ is $p$-solvable.
For the remaining groups with $E(H)=1$, the fixed-point estimate
reduces the assertion to the tuples in \textup{Proposition~\ref{aff:nilpotent}},
which \textup{Proposition~\ref{anf:theorem}} treats. Otherwise choose one
orbit of components and its decomposition
$(F^a)^{\otimes d}\otimes F^b$. If $d\ge2$, the preceding
point-stabilizer and interchanging-coset arguments cover every prime
and every multiplicity.

They used the ordered bound at the original
dimension only after proving it by smaller dimensions.
If $d=1,\ b\ge2$, the group preserves the two factors in their
given order. Use \textup{Proposition~\ref{aff:ordered}} when both degrees
are at least three, and the ordered-plane argument otherwise.
If $d=b=1$, the centralizer of the component consists of members of
its commutant $F^\times$. With this field $F$,
\textup{Corollary~\ref{afl:application}} gives the bound for the linear kernel.
The field-extension argument following that corollary gives the
bound for $H$.

Each use of dimension induction was on
a faithful prime-field space of strictly smaller dimension.
\end{proof}

\begin{corollary}\label{aff:nonsplit}
Let $p$ be a prime and $Y$ a finite group. If $P\lhd Y$ is an
abelian $p$-subgroup
with $C_Y(P)=P$, then $Y$ has a unique $p$-block and
$k(Y)\le |Y|_p$.
\end{corollary}
\begin{proof}
Set $H=Y/P$. Above $\theta\in\Irr(P)$ the ordinary Clifford
correspondence uses a twisted group algebra of $H_\theta$;
its centre has dimension at most $k(H_\theta)$ since a central
coefficient at a class representative determines all coefficients
on the class. Thus $k(Y)\le k(P\rtimes H)$, and the action on
$P$ is faithful. Every defect group contains $P$, so the block
idempotents have nonzero, pairwise orthogonal Brauer images at $P$.
These sum to one in the group algebra of $C_Y(P)=P$ in
characteristic $p$, which is local.
\end{proof}

\section{Characters over an invariant block}\label{sec:cover}
Let $N\lhd G$, let $b$ be a $G$-invariant block of $N$,
and let $B$ be a block of $G$ covering $b$. Throughout this section
$[G:N]$ is prime to $p$. The defect groups of $B$ and $b$
can then be chosen equal. The question is how the action of $G/N$
on the characters of $b$ changes the number belonging to the
chosen block $B$.

\subsection{A prime outer index}
\begin{proposition}[Fixed characters at a prime outer index]
\label{prop:prime-index-test}
In the almost simple alternative of \textup{Proposition~\ref{prop:two}}, take a violating block $a$ at
minimum defect and minimum central index, with $S<J$.
For every normal subgroup $H$ of prime index $r$ in $X$
containing the inverse image of $S$, let $c$ be a covered
block of $H$. Write $xH$ for a generator of $X/H$,
$f=|\Irr(c)^x|$, and $\delta=\delta(a)$. Then $c$ is
invariant, $a$ is its unique covering block, and
\[
  r k(a)= k(c)+(r^2-1)f,\;
  (r^2-1)f>r\delta-k(c)\ge(r-1)\delta .
\]
Such an $H$ exists. Moreover $f$ is at most the number of
$H/Z(X)$-conjugacy classes in the coset $(H/Z(X))\bar x$
of $X/Z(X)$.

Thus a bound on conjugacy classes in the
ordinary quotient can exclude the entire central sector.
\end{proposition}
\begin{proof}
The nontrivial solvable group $J/S$ has a cyclic prime quotient
by Schreier's theorem. At each indicated $H$, the index is
prime to $p$, so $\delta(c)=\delta$. Since $Z(X)\le Z(H)$
and $H<X$, minimality gives $k(c)\le\delta$. Proper inertia
would give the same count as $a$ on $H$ by Fong--Reynolds.

The $r$ linear characters of $X/H$ permute the blocks
above $c$ transitively. Indeed the sum of an orbit of covering
idempotents is invariant under these twists and is supported in
$H$, by separation of cosets in the splitting residue field.
It is a nonzero central idempotent below the primitive $c$ in
$kH$, hence is $c$. An orbit of length $r$ on $\Irr(c)$
induces one irreducible fixed by every twist. Its block is then
the unique cover. If there are $r$ covers, every lower
character is therefore fixed, and its $r$ extensions distribute
one per block.

This would give $k(a)=k(c)$.
In the unique cover, cyclic Clifford theory gives
$r f+(k(c)-f)/r$ irreducibles. The strict inequality follows.

Put $Z=Z(X)$ and let $\lambda$ be the prescribed character of
$Z$. On the space of ordinary class functions of $H$ with
central character $\lambda$, the trace of $x$ counts the
fixed irreducibles in the whole sector and is at least $f$.
The $Z$-orbits on conjugacy classes of $H$ are exactly the
fibres over conjugacy classes of $H/Z$. Each orbit supports
at most one dimension of this space, since the value at one class
determines the rest by $\lambda$. On a fixed one-dimensional
summand the trace has absolute value one.

The trace is therefore
at most the number of $x$-fixed classes in $H/Z$.
Burnside's lemma on the coset $(H/Z)\bar x$ gives the same
number: a member $h$ of $H/Z$ fixes $|C_{H/Z}(h)|$
coset elements if $h$ and $\bar x h\bar x^{-1}$ are
conjugate, and zero otherwise.
\end{proof}

The fixed-character threshold is sharp even for a principal
block. At five the principal blocks of $\mathfrak A_5$ and
$\mathfrak S_5$ have four and five characters, respectively
(cyclic defect with inertial indices two and four).
The outer involution fixes two of the four, giving
$2\cdot5=4+3\cdot2$ and equality at the threshold.
For any prime-index extension in the proposition, the same proof
gives a sufficient test independent of minimality: if
$k(c)\le\delta$ and the quotient coset has at most
$(r\delta-k(c))/(r^2-1)$ classes under $H/Z$, then every
covering block satisfies Brauer's inequality. In the case of a
moving lower block Fong--Reynolds already gives the bound.

\subsection{An abelian outer quotient}
\begin{proposition}[Positive heights above an abelian quotient]
\label{prop:positive-heights}
Let $N\lhd G$ with $A=G/N$ abelian of order prime to $p$.
Let $b$ be a $G$-stable block of $N$ with defect group $D$,
and let $B$ be one of its $h$ covering blocks. Write $X_+$
for the ordinary characters of positive height in $b$. For
$\theta\in X_+$, let $A_\theta$ be its stabilizer in $A$
and $R_\theta$ the radical of the commutator pairing of its
Clifford factor set on $A_\theta$. Then
\[
     k_{>0}(B)=\frac{1}{h|A|}
              \sum_{\theta\in X_+}|A_\theta|\,|R_\theta|.
\]
Assume $D$ is nonabelian and $k_0(B)\le |D:D'|$.
If $|A|=r$ is prime, $n=|X_+|$, and $f_+$ counts its
$A$-fixed members, a sufficient condition for $k(B)\le |D|$ is
\[
                  n+(r^2-1)f_+\le rh\bigl(|D|-|D:D'|\bigr).
\]
If $D$ is nonabelian and $k_0(B)\le |D:D'|$, then for any abelian $A\ne1$ a free action on $X_+$ and $k(b)\le |D|$
give $k(B)<(1/p+1/|A|)|D|\le5|D|/6$.

\end{proposition}
\begin{proof}
The defect order is the same in every covering block by the
prime-to-$p$ index. A character above $\theta$ has degree
$[A:A_\theta]\theta(1)$ times the degree of an irreducible
projective representation of $A_\theta$. The factor set can
be realized on a central extension of $p'$-order, since its
cohomology class has order dividing $|A_\theta|$. All these
projective degrees are prime to $p$. Thus the heights above
$\theta$ equal its height. The twisted algebra of $A_\theta$
has exactly $|R_\theta|$ ordinary simple modules, by its
regular-class formula for an abelian group.

The linear characters of $A$ act transitively on coverings
by the idempotent argument of \textup{Proposition~\ref{prop:prime-index-test}}:
they separate the cosets also for abelian $A$ of composite order.
Twists preserve the set above each lower orbit, so each covering
receives $|R_\theta|/h$ of its characters. Writing the orbit sum
as a sum over the individual lower characters gives the formula.
For cyclic $A$, all stabilizers are cyclic, so $R_\theta=A_\theta$.
At prime index this gives
$rh k_{>0}(B)=n+(r^2-1)f_+$.

Adding the bound for $k_0(B)$
proves the criterion. Still assuming $k_0(B)\le |D:D'|$, in the free case $k_{>0}(B)=n/(h|A|)$.
Every block has a height-zero character, so $k(b)\le|D|$ gives
$n<|D|$. Now $|D:D'|\le |D|/p$, and the coprime integers
$p,|A|\ge2$ have reciprocals summing to at most $5/6$.
\end{proof}

\subsection{Counting upper characters on lower subsections}
Keep $A=G/N,b,B,h$ as in \textup{Proposition~\ref{prop:positive-heights}}.
Let $\Omega_b$ be the set of $N$-conjugacy classes of pairs
$(u,\varphi)$, where $u$ is a $p$-element of $N$ and $\varphi$
is a simple Brauer character of $C_N(u)$ in the idempotent
$\operatorname{Br}_u(e_b)$. We include $u=1$. For a representative
of $\omega\in\Omega_b$ put
\[
 I_\omega=C_G(u)_\varphi,\;
 A_\omega=I_\omega/C_N(u)\le A .
\]
Let $R_\omega\le A_\omega$ be the radical of the alternating
pairing of the Clifford multiplier of $\varphi$ on $I_\omega/C_N(u)$.
Then every covering block receives exactly $|R_\omega|/h$
generalized decomposition columns over the orbit $A\omega$. In particular
\begin{equation}
                   k(B)=\frac1h
                 \sum_{\omega\in A\backslash\Omega_b}|R_\omega| .
\label{eq:local-upper-orbits}
\end{equation}
Here the subgroup $A_\omega$ really is the stabilizer of the
$N$-class: correct an element returning the class by an element
of $N$ to fix both entries.

To prove the assertion, all $p$-elements of $G$ lie in $N$,
and the Brauer maps for $N$ and $G$ retain the same terms of
$e_b$ at $u$. The orthogonal idempotents
$\operatorname{Br}_u(e_{B'})$, over all covers $B'$, sum to
$\operatorname{Br}_u(e_b)$. Brauer's subsection formula counts
the simple $kC_G(u)$-modules in these idempotents, with $u$
running through the $G$-classes. See
Sambale, Theorem~1.37~\cite{ref-b81a7ab0}. Above a single $C_G(u)$-orbit of
$\varphi$, modular Clifford theory gives the simple modules of
the twisted group algebra of $A_\omega$ with the inverse
intertwiner factor set.

Indeed extend the module for $\varphi$
projectively to $I_\omega$; the action on its multiplicity space
has the inverse factor set and induction recovers each simple module
above the orbit. The twisted algebra is split semisimple, with centre
basis supported on the radical, giving $|R_\omega|$ local simples.
Twists by $\widehat A=\Irr(A)$ act transitively on the global
covers. They preserve the orbit of $(u,\varphi)$ and commute with
the Brauer map, so the allocation over this orbit has equal nonempty
fibres.

This proves \eqref{eq:local-upper-orbits}.

There is also a subgroup constraint. The simple modules of the
local twisted algebra are distinguished by their central characters.
Their ratios on the homogeneous central units run over
$\widehat{R_\omega}$; every such ratio extends to a character of
$A$. Thus the stabilizer in $\widehat A$ of any one of these
local columns is $R_\omega^\perp$. If $K$ is the twist stabilizer
of $B$, equivariance of allocation gives
\[
                         K^\perp\ \le\ R_\omega
                         \;\text{for every }\omega .
\]
In particular a single nondegenerate local multiplier forces a
unique cover when its radical is trivial.

At prime index $r$, write $f_{\rm loc}$ for the number of
fixed $N$-classes $(u,\varphi)$. Since all stabilizers are cyclic
their multipliers have trivial commutator. \Eqref{eq:local-upper-orbits} gives
\[
                 rh\,k(B)= k(b)+(r^2-1)f_{\rm loc}.
\]
The count includes the fixed Brauer characters inside each returning
subsection. It therefore gives the exact test
$(r^2-1)f_{\rm loc}\le rh\,|D|-k(b)$ using only lower local data
once $h$ is known.

\subsection{A change of central character at rank two}
Suppose $A=C_r^2$, $r\ne p$ prime. Fix a central extension
$1\to Z_r\to H_r\to A\to1$ with $Z_r=C_r$ and nondegenerate
commutator pairing. For each character $j$ of $Z_r$, form the
sector over $b\otimes j$ in $G\times_A H_r$; the normal
subgroup here is $N\times Z_r$. Let $n_j$ be the number of
$A$-fixed $\theta\in\Irr(b)$ whose multiplier after this change
has trivial commutator, and $m_j$ the corresponding number of
$A$-fixed lower columns $\omega\in\Omega_b$. Then
$n_j-m_j$ is independent of $j$.

Indeed let $M_j$ be the sum of $k(B')$ over the covers in this
sector. Lower orbit sets are identified for every $j$; the lifts
of the $p$-elements used for the columns are $(u,1)$.
On every proper stabilizer the alternating pairing is trivial, as
that group is cyclic. On the full stabilizer, the radical has size
one or $r^2$ according as the resulting pairing is nontrivial
or trivial. Ordinary Clifford theory gives
$M_j-M_i=(r^2-1)(n_j-n_i)$. The local count above gives
$M_j-M_i=(r^2-1)(m_j-m_i)$.

This proves the assertion.
In particular, if some $n_i=0$ and some $m_j=0$, the two lists
agree term by term. One can recover the common difference from
free orbits as well. The generalized decomposition matrix of $b$
is invertible and intertwines the conjugation permutations of the
ordinary labels and the columns. Thus their numbers of fixed points
agree for each line $L\le A$ and for the identity. If the common
difference is $c$, the difference in the total numbers of
$A$-fixed labels is $rc$: the $r$ sectors exhaust the possible
alternating pairings and every fixed label has exactly one cancelling
sector.

Comparing fixed points of $L$ shows that the difference
of the numbers of orbits with stabilizer $L$ is $-c$.
Comparing the sizes of the two sets, using the $r+1$ lines, then
gives $c$ for the difference of the numbers of free orbits.
The sector equations compare total counts; division by each
sector's own number of covers gives its individual block count.

For example, at $p=3$ take $G=\mathbb F_3^2\rtimes Q_8$
with $Q_8/Z(Q_8)$ acting by the two coordinate sign changes,
and $N=\mathbb F_3^2\times Z(Q_8)$. In the faithful central
sector the only simple $kG$-module is inflated from the
two-dimensional simple of $Q_8$, since the normal $3$-group
acts trivially. Thus there is one block in that sector. Its lower
columns are indexed by the vectors, with a single Brauer character
over each. At zero the twisted algebra of $C_2^2$ is
$\operatorname{Mat}_2(k)$.

The two punctured axes have cyclic
stabilizers of order two and the orbit off the axes has trivial
stabilizer. The count is $1+2+2+1=6$ at defect order nine.
In the trivial sector the quotient by $Z(Q_8)$ is
$\mathfrak S_3\times\mathfrak S_3$; each factor has one
three-block. Its count is $4+2+2+1=9$.

\subsection{Recovering an intermediate block}
In the notation of \textup{Proposition~\ref{prop:positive-heights}} put
$\widehat A=\Irr(A)$, and let $K\le\widehat A$ stabilize the
idempotent of $B$ under twisting. Set $T=K^\perp\le A$ and
let $L$ be the inverse image of $T$ in $G$. Then
\[
 |T|=h,\; e_B\in\mathcal OL,\;
 \mathcal ONb\xrightarrow{\ \sim\ }\mathcal OL e_B,\; x\longmapsto xe_B .
\]
Here $\mathcal O$ is a complete splitting integral $p$-modular
ring. In particular the displayed order is a single block of $L$;
restriction from this block to $N$ is bijective on ordinary
irreducibles and preserves degrees. This holds for an arbitrary
abelian $p'$-quotient, including a nonsplit extension.

Indeed the twists act transitively on the covering idempotents:
the sum on any orbit is invariant under $\widehat A$, hence is a
central idempotent in the neutral algebra $\mathcal ONb$.
All stabilizers equal $K$. A sum in $\mathcal OGb$ is fixed
by $K$ precisely when its homogeneous support lies over $T$.
Consequently each covering idempotent lies in $\mathcal OLb$,
where they are permuted freely and transitively by
$\widehat A/K=\widehat T$. Projection onto one summand of this
direct product identifies the fixed algebra
$(\mathcal OLb)^{\widehat T}=\mathcal ONb$ with that summand:
the inverse sends $y\in\mathcal OL e_B$ to the sum of its distinct
translates indexed by $\widehat T$.

This proves the isomorphism
and primitivity. The exterior quotient $G/L$ has order
$|A|/h$ and the selected block over $\mathcal OL e_B$ is unique.

This gives a useful height-zero test. Suppose every covering block
has at most $M$ height-zero characters and that $f>0$ distinct
height-zero characters of $b$ extend to $G$. Then
\[
                   [G:L]\le M/f .
\]
In fact their extensions and all $\widehat A$-twists give
$f|A|$ distinct height-zero characters distributed among $h$
blocks. If $A\ne1$ and $f>M/r$, where $r$ is the least
prime divisor of $|A|$, this forces $G=L$. In that case the
natural map above identifies \emph{each} covering block algebra
with $\mathcal ONb$.

For a cyclic quotient it suffices to count
the invariant height-zero characters, since each extends to its
inertia. A smaller subgroup can be used first. When the full
quotient is cyclic, a single lower character invariant under it
extends to the whole group; its extensions distinguish and fix
all the blocks at any intermediate stage on which the test gives
full splitting.

\subsection{Inner automorphisms of the block order}
Write $R=\mathcal OGb$, with neutral component
$R_1=\mathcal ONb$. Let $I\le A$ consist of the grades whose
conjugation action on $R_1$ is inner, equivalently those containing a
unit centralizing $R_1$. For any $G$-invariant
$\theta\in\Irr(b)$ one has
\[
                 T=I\cap R_\theta,\; h=|I\cap R_\theta|.
\]
In particular one genuinely extending character, of any height, gives
$T=I$. 

First, the grades containing a unit central in $R$ are exactly $T$.
For $a\in T$ the Fourier sum
\[
     z_a=\sum_{\chi\in\widehat A/K}\chi(a)^{-1}\chi(e_B)
\]
is central, homogeneous of degree $a$, and has inverse $z_{a^{-1}}$
in $R$. Conversely, if $z$ is a central unit of grade $a$, then
$\chi\in K$ acts on $z e_B$ by $\chi(a)$. It acts trivially on the
residue field of the local centre $Z(Re_B)$, which equals the
splitting residue field of $\mathcal O$. Hence the $p'$-root
$\chi(a)$ reduces to one, so equals one. This proves the assertion.

For $a\in I$ choose a unit $v_a$ of degree $a$ centralizing
$R_1$. If $t=|a|$, then $v_a^t\in Z(R_1)^\times$.
After enlarging the splitting system if necessary, Hensel's lemma in
the complete local centre gives a $t$-th root of this unit. Dividing
by it normalizes $v_a^t=b$. Conjugation by a representative $g$ of
$c\in A$ sends $v_a$ to $\gamma_a(c)v_a$. The ratio belongs to
$Z(R_1)^\times$ and has $t$-th power one. Uniqueness of lifting
these residue roots makes it a scalar root of unity.

Thus
$\gamma_a$ is a linear character, independent of the normalized
choice, and $a\mapsto\gamma_a$ has kernel $T$.
Indeed products of centralizing units differ from the chosen unit in
their grade by a central neutral unit; for the normalized choices
their conjugation characters multiply. To see the latter assertion
directly, their commutator is scalar because conjugation of a
centralizing unit by any other one agrees with conjugation by a group
representative of its grade.

The product therefore has finite
$p'$-order and can be normalized by a scalar root of unity.
For $a\in T$, the orthogonal covering idempotents in the Fourier sum give
$z_a^{|a|}=z_1=b$. Thus $z_a$ is a central normalized choice of $v_a$,
and $\gamma_a=1$. Conversely, if $\gamma_a=1$, then $v_a$ commutes with
the neutral order and the grade representatives. It is a central unit of
grade $a$, so $a\in T$.

Take a projective extension $P$ of $\theta$, with
$P_gP_x=\alpha(\bar g,\bar x)P_{gx}$, and extend it linearly on
each homogeneous component. The matrix $P(v_a)$ is scalar by
Schur's lemma and invertible by the homogeneous multiplication
rule. Comparing $P_gP(v_a)$ with $P(gv_ag^{-1})P_g$ gives
\[
                 \gamma_a(c)=\alpha(a,c)/\alpha(c,a).
\]
Its vanishing as a character of $c$ is exactly $a\in R_\theta$.
More generally $I$ fixes every lower character, so the same
calculation for any $\theta$ gives
$I\cap R_\theta=\{a\in I:\gamma_a|_{A_\theta}=1\}$.

Since $\widehat{A/A_\theta}$ has order $[A:A_\theta]$, it follows
that $|I\cap R_\theta|/h\le[A:A_\theta]$. Each lower orbit therefore
contributes at most $[A:I]$ characters to the selected upper block:
\[
   \frac{|R_\theta|}{h}
       \le [A_\theta:I]\frac{|I\cap R_\theta|}{h}
       \le[A:I].
\]
This estimate may be summed separately at each height.

\subsection{Restriction to the radical of the scalar pairing}
We next compare two actual covering blocks when a central extension
of the outer quotient changes the commutators of the intertwiners.
Fix a prime $p$, a normal subgroup $N$ of $G$, and an abelian
$p'$-group $A=G/N$. Let $1\to Z\to\widehat A\to A\to1$ be a finite
central extension with $Z$ a $p'$-group. Form
$X=G\times_A\widehat A$, the group of pairs with the same image in $A$.
The inverse image of $N$ is $N\times Z$. Choose $\lambda\in\Irr(Z)$
and an $A$-invariant $p$-block $c$ of $N$.

We work in the block
$c_\lambda=c\otimes\lambda$ of $N\times Z$, using a splitting
modular system. Define
\[
 \beta(a,b)=\lambda([\hat a,\hat b]),\; R=\operatorname{rad}(\beta),
 \; Y=X\times_A R\ \cong\ \{x\in X:x(N\times Z)\in R\}.
\]
Here $\hat a,\hat b\in\widehat A$ lift $a,b$. Their commutator belongs
to the central subgroup $Z$, so $\beta$ is well-defined and alternating.
In a formula $k(b)$ counts ordinary irreducible characters in a block.
All blocks covering $c_\lambda$ at either level have its defect order,
by the normal-subgroup defect theorem at $p'$-index.

\begin{theorem}\label{rpc:main}
Suppose every $\theta\in\Irr(c)$ extends to its inertia group in $G$.
Let $B$ be an individual block of $X$ covering $c_\lambda$ and let $d$
be a block of $Y$ covered by $B$.
If $d$ is $X$-invariant, then $k(B)\le k(d)$.
If $d$ moves, there is a block of $I_X(d)<X$ with the same count
and defect as $B$.
In particular, if $R<A$ and $Z(X)\le N\times Z$, each alternative
gives a comparison at equal defect on a group of smaller central index.
\end{theorem}

\begin{proof}
For an $A$-orbit on $\Irr(c)$ choose $\theta$ with stabilizer $T$.
An extension of $\theta$ to $G_\theta$ trivializes its original
Clifford obstruction. In the pullback, Gallagher's correspondence
and induction give one upper irreducible per irreducible projective
representation of $T$ with prescribed scalar factor. The latter
factor has commutator $\beta|_T$, up to inversion according to the
choice of convention. Its twisted complex algebra is semisimple and
has centre dimension $|\operatorname{rad}(\beta|_T)|$. Indeed conjugation by
a basis unit multiplies every basis element by the corresponding
commutator scalar. Exactly the basis elements indexed by the
radical can occur in a central element.

Write $V=A/R$, $U=TR/R\le V$, $s=|T\cap R|$, and take
orthogonals in the perfect pairing on $V$. Then the total contribution
of this orbit to the upper count is $s|U\cap U^\perp|$.
Over $Y$, the same orbit divides into $[A:RT]$ orbits under $R$.
Each has stabilizer $R\cap T$, with trivial commutator, and hence
contributes $s$ irreducibles in the prescribed sector. Since
$[A:RT]=|U^\perp|$, the contributions satisfy
\[
   K_X(\theta)=s|U\cap U^\perp|\ \le\ s|U^\perp|=K_Y(\theta).
\]
All characters counted belong to blocks above $c_\lambda$.
Summing yields $K_X\le K_Y$.

Linear twists by $A^\vee=\Irr(A)$ permute the blocks above
$c_\lambda$ in $X$ transitively. In the splitting residue field
the sum of the block idempotents in an orbit is fixed by all twists.
Separation of degrees in the $A$-grading puts this sum in the
identity component, where it is a nonzero central idempotent under
$c_\lambda$ and hence equals $c_\lambda$. The same proof applies
at $Y$ with $R^\vee$. In particular all the upper counts are
equal at each level. Each twist by $R^\vee$ is the restriction of
one by $A^\vee$, and commutes with conjugation by $X$.

Thus if
$d$ is invariant, every lower block over $c_\lambda$ is invariant.
A block covers one conjugacy orbit of blocks, and every lower block
has a cover. Therefore the numbers $m_X,m_Y$ of covering blocks
satisfy $m_X\ge m_Y$. Now
$k(B)=K_X/m_X\le K_Y/m_Y=k(d)$.
For moving $d$, Fong--Reynolds correspondence gives the asserted
comparison. In the last assertion the comparison subgroup is proper
and contains $Z(X)$, so its central index is strictly smaller.
\end{proof}

The extension $\widehat A$ need not split. If $R=1$, then
$Y=N\times Z$ and the unique $d=c_\lambda$ is invariant. If every
$\theta\in\Irr(c)$ extends to its inertia group in $G$ as in
\textup{Theorem~\ref{rpc:main}}, then $k(B)\le k(c)$. Even the sum of the
upper counts is at most $k(c)$ in this case.

\begin{theorem}\label{rpc:residual}
Keep $A,\beta,R,V=A/R$ as above. For an $A$-orbit of characters
of $c$, choose $\theta$ with stabilizer $T$. Let $\kappa$
denote the alternating commutator of the multiplicity-space factor set
of $\theta$ for $G_\theta$, with the convention that the pullback
changes it to $F=\kappa\,\beta|_T$. Put $W=T\cap R$, and write
\[
 W_0=\operatorname{rad}(\kappa|_W),\; H=W^{\perp_\kappa}\le T,\;
 P=WH,\; U_0=P/W\le V,\; h=[T:P].
\]
The isomorphism $H/W_0\simeq U_0$ endows $U_0$ with the
alternating form $\kappa_0$ induced by $\kappa|_H$.
With $U_0^\perp$ taken in $V$ for $\beta$, the contributions
of this orbit to the two totals are
\[
 K_X(\theta)=\frac{|W_0|}{h}
    |\operatorname{rad}(\kappa_0\,\beta|_{U_0})|,\;
 K_Y(\theta)=\frac{|W_0|}{h}|U_0^\perp|.
\]
In particular $k(B)\le k(d)$ for invariant $d$ as in
\textup{Theorem~\ref{rpc:main}} if every orbit satisfies either
$\kappa_0=1$ or $|U_0|^2\le|V|$.

\end{theorem}
\begin{proof}
In the pullback the two multiplier factors multiply: take an
intertwiner for the original action and use the chosen lift in
$\widehat A$ on the scalar factor. Clifford induction and the
twisted class-sum computation give $K_X(\theta)=|\operatorname{rad} F|$.
There are $[A:RT]$ orbits at $Y$, each contributing $|W_0|$,
since $\beta|_W=1$. Their product is $K_Y(\theta)$.

Consider the pairing of $T$ with $W_0$ under $\kappa$.
Its left kernel is $P$. Indeed, if $t$ annihilates $W_0$,
the character $\kappa(t,-)|_W$ of $W$ belongs to the image
of $W\to W^\vee$ defined by $\kappa|_W$. This image is the
annihilator of $W_0$, by cardinality. Dividing $t$ by a suitable
element of $W$ therefore puts it in $H$. This also proves the
converse. The induced map $W_0\to(T/P)^\vee$ is onto by finite
abelian duality. Each fibre has size $|W_0|/h$.

An element of $\operatorname{rad} F$ lies in $H$ since $F(-,W)=\kappa(-,W)$.
Its image in $H/W_0$ annihilates $U_0$ under the indicated product
form. Conversely, a lift $t\in H$ of any element of the radical of
that product annihilates $H$ and $W$ under $F$. Thus $F(t,-)$
defines a character of $T/P$. Among its lifts $tw$ with
$w\in W_0$ exactly $|W_0|/h$ annihilate all of $T$, by the
preceding surjectivity. This proves the first formula. For the second,
$|U_0^\perp|=[V:U_0]=h[A:RT]$.

If $\kappa_0=1$ the upper radical is contained in $U_0^\perp$.
If $|U_0|^2\le|V|$, its size is at most
$|U_0|\le|U_0^\perp|$. Sum over the orbits and apply the
covering-block argument of \textup{Theorem~\ref{rpc:main}}.
\end{proof}

There is an exact test using isotropic subgroups. For an alternating
form $a$ on a finite abelian group $L$, let $i(L,a)$ denote
the largest order of a subgroup on which $a$ is trivial. Then
$i(L,a)^2=|L||\operatorname{rad} a|$: a maximal isotropic subgroup contains
the radical, and its image in the perfect quotient equals its own
orthogonal, since otherwise one more generator could be adjoined.
The orbit ratio in \textup{Theorem~\ref{rpc:residual}} is consequently
\[
     \frac{K_X(\theta)}{K_Y(\theta)}
        =\left(\frac{i(U_0,\kappa_0\beta|_{U_0})}{i(V,\beta)}\right)^2 .
\]
The size condition $|U_0|^2\le |V|$ is sharp for a test that uses
only $U_0\le V$.

For any chosen $U\le V$ let $T$ be its
inverse image in $A$. Let $A$ permute the coordinates of
$L=(C_p)^{A/T}$, and use $G=L\rtimes\widehat A$ with
$N=L\times Z$. Take one nontrivial coordinate character of $L$
and the scalar character $\lambda^{-1}$ on $Z$. Its inertia
quotient is $T$. On the pullback with the second scalar $\lambda$
the two commutators cancel, as the coordinate character extends
to its split inertia in $L\rtimes A$. Here $U_0=U$, and the
ratio is $|U|^2/|V|$.

This establishes sharpness for an individual
orbit; the block counts also involve the other orbits.

For $V=C_r^2$ with $r$ prime this calculation leaves only two
ways for an orbit to change the count. Give it weight $|W_0|/h$.
If $U_0=1$, it loses $r^2-1$ times its weight on passing from
$Y$ to $X$. If $U_0=V$ and $\kappa_0=\beta^{-1}$, it gains
the same multiple. Every other orbit contributes equally at both
levels: a line is its own orthogonal, and a nontrivial alternating
form on a plane has trivial radical. Thus $K_X\le K_Y$ if the total
weight of the orbits with $U_0=V$ and $\kappa_0=\beta^{-1}$ is at most
that of the orbits with $U_0=1$.

If moreover $d$ is $X$-invariant, the covering-block
argument in the proof of
\textup{Theorem~\ref{rpc:main}} gives $k(B)\le k(d)$. If $d$ moves,
the Fong--Reynolds correspondent of $B$ in $I_X(d)$ has the same ordinary
count and defect order as $B$.

\begin{lemma}\label{rpc:ranktwo}
Let $M\triangleleft X$ have quotient $A=C_r\times C_r$ for a prime
$r\ne p$, and let $b$ be an invariant $p$-block of $M$.
Write $m$ for its number of covering blocks, $u$ for the number of
free $A$-orbits in $\Irr(b)$, and $e$ for the number of invariant
members of $\Irr(b)$ that extend to $X$. For each covering block $B$,
\[
                    m k(B)=k(b)+(r^2-1)(e-u).
\]
\end{lemma}
\begin{proof}
A free orbit has $r^2$ lower characters and one induction.
An orbit of length $r$ has $r$ inductions from the $r$
extensions at its cyclic inertia quotient.

A fixed character has
$r^2$ extensions if it extends. Otherwise its alternating
Clifford pairing on $C_r^2$ is nontrivial and has trivial radical,
so it contributes one upper character. Here trivial commutator is
equivalent to extendibility: in a commutative twisted algebra all
irreducibles have degree one, giving a scalar trivialization of
the factor. Adding the contributions and using transitivity of
linear twists gives the formula.
\end{proof}

In particular suppose that $B$ violates Brauer's inequality
at minimum defect order and minimum central index and $Z(X)\le M$.
A moving block at any intervening normal subgroup already gives
strict descent. For each nonidentity linear character of $A$, its
kernel lifts to a normal subgroup of index $r$. The prime-index
argument (recalled below) shows the twist fixes $B$. Hence $m=1$
and a necessary condition for violation is
\[
        e>u+\frac{|D_B|-k(b)}{r^2-1}.
\]
At a normal prime-index subgroup $H$ above $M$ each covered block
is invariant in this minimum and has $k\le |D_B|$.

If its upper
blocks were permuted nontrivially, there would be $r$ covers.
The $r$ twists permute them transitively. A free orbit of characters
on $H$ induces a twist-fixed character upstairs, forcing a single
cover. Thus all lower characters would be fixed with their $r$
extensions distributed one per block, giving $k(B)\le |D_B|$.
This proves the asserted twist invariance.

\subsubsection{Field and diagram automorphisms}

First take $S=\mathrm{PSL}_n(q)$, $n\ge3$,
$q=v^2$ and $\gcd(n,q-1)=1$.
The involutory field automorphism and transpose-inverse generate
$A=C_2^2$ above $S$; put $G=S\rtimes A$. Here
$\mathrm{SL}_n(q)=S$ and $\mathrm{GL}_n(q)=\mathrm{SL}_n(q)Z$
with $Z$ the scalar subgroup. The transversal in
Sp\"ath, Proposition~2.19(b)~\cite{ref-f16d50cc}
therefore contains every ordinary character of $S$, and each extends
to its field--diagram inertia. For any odd block prime and nontrivial
scalar pairing on $A$, \textup{Theorem~\ref{rpc:main}} gives $k(B)\le k(c)$
on every invariant lower block, with no restriction on its
defect or ordinary label.

One can relax the hypothesis on the diagonal index. Suppose that
$S$ is centreless, $S\triangleleft L\le\operatorname{Aut}(S)$,
$L/S=\Delta$, and $A$ is a complement to $L$ in $L\rtimes A$
acting on $S$. Suppose an $A$-stable transversal of the
$L$-orbits in $\Irr(S)$ consists of characters extending in
$S\rtimes A$ to their stabilizers, and
$\gcd(|\Delta|,|A|)=1$. Then every character of $S$ has this
extendibility property. To see this, write $\theta={}^l\theta_0$
for a transversal representative and set $T=A_\theta$.

The $L$-orbit is $T$-stable, so $T$ fixes its unique
representative $\theta_0$. Both $T$ and $l^{-1}Tl$ act on
$\theta_0$ trivially. Modulo $S$, they are complements to
$L_{\theta_0}/S$ in the stabilizer of $\theta_0$ inside
$(L\rtimes T)/S$. Schur--Zassenhaus conjugates these complements
by an element of $L_{\theta_0}/S$ (in this application $T$
is abelian). Pulling back to groups containing $S$ transfers an
extension of $\theta_0$ from $S\rtimes T$ to its conjugate.
Conjugation by $l$ gives an extension of $\theta$ to $S\rtimes T$.

For split type A the transversal above descends from
$\mathrm{SL}_n(q)$ on the characters trivial on its centre.
Here $L=\mathrm{PGL}_n(q)$. Thus for the field--graph four-group
the same conclusion holds whenever $\gcd(n,q-1)$ is odd, for
every upper extension pulled back from the field--graph quotient.

A second application has nontrivial diagonal automorphisms. Let
$S=\mathrm{P}\Omega_8^+(q)$ with $q=v^3$ odd, and take triality
and the field automorphism of order three, generating $A=C_3^2$.
Each character of the simply connected group extends to its stabilizer
under a graph--field Sylow three-subgroup by
Sp\"ath, Lemma~6.2~\cite{ref-92e97f68}.
Choose this subgroup to contain $A$. Inflation from $S$, restriction
to the required inertia, and deflation give the assertion on $S$.
In either example choose a nontrivial scalar pairing on $A=C_r^2$.

An invariant lower character then has nontrivial obstruction on $X$
in that central sector, since its original obstruction was trivial.
For invariant $c$, \textup{Lemma~\ref{rpc:ranktwo}} gives the more precise identity
\[
         \sum_{B\ {\rm above}\ c_\lambda} k(B)
                  = k(c)-(r^2-1)u .
\]
For triality the loss is eight per free orbit in each sector whose
central character induces a nontrivial pairing on $A$.
Every central $p'$-extension of $S\rtimes A$ is a pullback from $A$.
The universal central cover for odd $q=v^3\ge27$
is the natural one. Its kernel $C_2^2$ has no nontrivial quotient
on which triality acts trivially, since triality cycles its three
nonidentity elements.

The canonical map of that kernel into any
central extension of $S\rtimes A$ is equivariant and must vanish.
There is thus a unique perfect lift of $S$, and it is normal.
Quotienting by it gives $\widehat A$. The maps to $G$ and
$\widehat A$ identify the original group with the pullback.
If $c$ moves, its proper inertia gives the smaller group directly.

More generally take any odd-order outer subgroup of split $D_4(q)$
for the same odd $q$, with a nontrivial scalar pairing. The
diagonal subgroup has order four. In its preimage of the projection
to diagram and field automorphisms, Schur--Zassenhaus conjugates the
given complement to the standard projected subgroup. Its diagram
projection lies in a triality subgroup; the outer group under
consideration is consequently an abelian subgroup
$A\le C_3\times C_f$, where $f$ is the field degree.

A nontrivial pairing forces the triality projection to be nontrivial,
so the preceding argument with the multiplier still applies.
For any inertia quotient $T\le A$, the original Clifford obstruction
vanishes on its Sylow three-subgroup by the extension theorem just used.
Its restrictions to the other Sylow subgroups vanish because they are
cyclic. Restriction followed by corestriction multiplies cohomology by
the subgroup index. The Sylow indices have greatest common divisor one,
so the original obstruction on $T$ is zero.

\textup{Theorem~\ref{rpc:main}} applies.
The structure theorem for finite abelian groups gives
$A\simeq C_3\times C_{3e}$, and every nontrivial pairing has radical
$A^3$, cyclic of index nine. Its elements are pure field automorphisms
in the conjugated model. This gives descent to a cyclic field subgroup
or to proper inertia for every such sector and every $p\nmid|A|$.

The extendibility hypothesis can be tested on an elementary example.
Take $G=Q_8$, $N=Z(G)$, $\widehat A=Q_8$ over $A=C_2^2$,
and $p=3$. Prescribe the nontrivial sign on each of the two
central factors. The lower character is fixed and fails to extend
to $G$. On the pullback the two sign obstructions cancel, since the
diagonal commutator receives value $+1$. The prescribed sector
has four upper characters over one lower character. This accounts for
the extendible-character term in \textup{Lemma~\ref{rpc:ranktwo}}.

\subsection{Descent by restriction}
Let $N\lhd G$ with abelian $p'$-quotient $A=G/N$, and let $b$ be a
$G$-invariant block of $N$ with defect group $D$. Choose one of its
$h$ covering blocks $B$ with primitive central idempotent $e_B$. The
idempotents of all the covering blocks sum to $b$ in $\mathcal OG$. Let
$K=\operatorname{Stab}_{\Irr(A)}(e_B)$ under twisting and $T=K^\perp$.
The intermediate-block calculation gives $|T|=h$. Use $R_1=\mathcal ONb$,
$I$, $v_a$ and $\gamma_a$ as in the subsection on inner automorphisms
of the block order.

For $U\le A$ with $UT=A$, let $G_U$ be its inverse image in $G$.
The twists in $U^\perp$ move $e_B$
freely since $U^\perp\cap K=(UT)^\perp=1$. Their sum
$c=\sum_{\chi\in U^\perp}\chi(e_B)$ lies in $\mathcal OG_U$.
Taking fixed points on the product of these distinct summands
gives an isomorphism
\[
             \mathcal OG_U c\ \xrightarrow{\ \sim\ }\ \mathcal OG e_B,
             \; x\longmapsto xe_B .
\]
In particular $c$ is primitive, restriction gives equal ordinary
counts, and the Cartan matrices give equal defect orders. If
$T\nleq\Phi(A)$, choose a maximal subgroup $U$ of $A$ missing an
element of $T$.

Then $UT=A$, $G_U<G$ and
\[
 [G_U:Z(G_U)]\le [G_U:G_U\cap Z(G)]\le [G:Z(G)] .
\]
The block $c$ has the same defect order and ordinary count as $B$.
Since $|G_U|<|G|$, the pair $(G_U,c)$ is smaller in \eqref{eq:minimum}.
Thus $T\le\Phi(A)$ at the minimum in \textup{Proposition~\ref{prop:two}}.
It follows that $h=|T|$ divides $|\Phi(A)|$. At this minimum the block $b$ has one
covering block if $A$ has squarefree exponent, in particular if $A$
is elementary abelian.

There is a version without a given abelian quotient: if a linear
character $\chi$ of prime order $r\ne p$ trivial on $Z(G)$
moves $B$, take $G_U=\ker\chi$. The same orbit-sum projection
carries an individual block of this subgroup isomorphically onto
$B$. Consequently every such character fixes every counterexample
of least defect and then least central index.

There is a further descent even when $A$ has nontrivial Frattini
subgroup. If $a\in I\setminus T$, let $U=\langle a\rangle$.
The normalized unit $v_a$ above gives
$\mathcal OG_U b=R_1\otimes_{\mathcal O}\mathcal O\langle v_a\rangle$
by multiplication: each of its distinct grades is $R_1v_a^j$.
The $|a|$ primitive blocks are the Fourier idempotents of this
cyclic factor. Since $\gamma_a\ne1$, conjugation moves each of them.
Their common inertia is the inverse image of $\ker\gamma_a<A$.
Choose one covered by the specified $B$.

The Fong--Reynolds
correspondent in this proper inertia has the same count and defect.
The inertia contains $Z(G)$, so its central index is strictly smaller.
Consequently any least counterexample in the above sense satisfies
$I=T$ for every invariant lower block with abelian $p'$-quotient.
If also $Z(G)\le N$, then $I=T\le\Phi(A)$. Under this hypothesis,
when $A$ is elementary abelian all nonidentity grades act outerly
on the integral lower block algebra at such a minimum.

The Frattini condition can matter even with $Z(G)=1$.
Take $p=3$, $N=C_3\times C_5$, and let a generator of $C_4$
invert $C_3$ and square the elements of $C_5$. In
$G=N\rtimes C_4$ the action is faithful and $Z(G)=1$.
On the principal block of $N$, projection to the trivial
$C_5$-character gives the algebra of $C_3\rtimes C_4$.
Its central subgroup of order two gives two sectors, interchanged
by a quartic twist. The trivial sector is the single 3-block of
$\mathfrak S_3$ and twisting identifies the other with it.
Here $T=\Phi(C_4)=C_2$, the quadratic twist fixes both blocks,
and the only $U$ satisfying $UT=C_4$ is $U=C_4$.

Ordinary Alperin--McKay for $B$ implies the height-zero inequality
used here. It also holds unconditionally for $p\ge5$ and $D$
of $p$-rank two by
H\'ethelyi--K\"ulshammer--Sambale, \emph{A note on Olsson's
conjecture}, introduction and Theorem~6.2~\cite{ref-0670e7a4}. Thus in these cases
the large stabilizers that matter to this test are those of
positive-height characters.

For a cyclic quotient of arbitrary $p'$-order the test needs only fixed
point counts. For the preimage $L$ of $T$, restriction from the block
$\mathcal OL e_B$ to $N$ is bijective onto $\Irr(b)$ and preserves
degrees. Each $\theta\in\Irr(b)$ therefore extends to $L$, so
$T\le A_\theta$. Let $m=|A/T|=|A|/h$. For $d\mid m$ let $f_d$
count the positive-height labels fixed by the subgroup of $A/T$ of
order $d$. Then
\[
        m k_{>0}(B)=\sum_{d\mid m}J_2(d)f_d,\;
        J_2(d)=d^2\prod_{\ell\mid d,\ \ell\ {\rm prime}}(1-\ell^{-2}).
\]
In fact $J_2(d)$ counts ordered pairs generating a cyclic group
of order $d$. Thus summing it over the subgroups of a stabilizer
counts the square of its order. Since $R_\theta=A_\theta$ and
$|A_\theta|^2/(h|A|)=|A_\theta/T|^2/m$, the formula follows from
\textup{Proposition~\ref{prop:positive-heights}}.

For a noncyclic quotient both factors $h$ and $R_\theta$ can
be seen on the same group. For odd $p$ take $G=P\times D_8$ and
$N=P\times Z(D_8)$, with $P$ a nonabelian $p$-group and $D_8$
dihedral of order eight. Both choices of central character on $Z(D_8)$
give $A_\theta=C_2^2$ at every label. The trivial choice has
$R_\theta=A_\theta$ and four covering blocks, indexed by the
linear characters of $D_8$. The faithful choice has $R_\theta=1$
and one covering block, indexed by its degree-two character.
In either case each covering block has exactly the number of nonlinear
irreducibles of $P$ at positive heights, as the formula predicts.

\section{Ramification and descent to a proper Levi subgroup}\label{sec:descent}

Let $N\lhd X$ and let $B$ cover a block $b$ of $N$. At
$\pp$-index the two blocks have isomorphic defect groups, after
conjugating the lower block if necessary. There are two ways to use
this fact. The action on a maximal Brauer pair of $b$ bounds the
increase in $k(B)$. For blocks of finite reductive groups, a
comparison with a Levi subgroup can instead preserve $k(B)$ and
decrease the central index in \eqref{eq:descent}.

\subsection{The ramification index of an individual block}

\begin{proposition}\label{lv:ramification}
Suppose $b$ is $X$-stable and $p\nmid[X:N]$. Let $D$ be a
defect group of $b$, and identify its inertial quotient $E$ with
a subgroup of $\Out(D)$ by choosing a maximal Brauer pair.
Let $X[b]$ consist of the elements inducing inner automorphisms
of the modular block algebra $kNb$. Put $t=[X:X[b]]$. Then
\[
 t\mid \gcd\left([X:N],
             \frac{|N_{\Out(D)}(E)|}{|[E,E]|}\right),
 \; k(B)\le t\,k(b).
\]
If $t=1$, every block above $b$ has a modular block algebra
isomorphic to a matrix algebra over $kNb$, and $k(B)=k(b)$.
\end{proposition}

\begin{proof}
Murai's Lemma~2.1~\cite{ref-a45fdb0f} characterizes Dade's ramification
group by innerness on $\mathcal ONb$. Reduction preserves innerness.
Conversely, suppose $x\in X$ acts on $kNb$ by conjugation by
$u\in(kNb)^\times$. Then $u^{-1}x$ centralizes $kN$. Indeed it centralizes
$kNb$, and all other block summands annihilate it on both sides because
$x$ fixes $b$. Reduction from $(\mathcal ONx)^N$ onto $(kNx)^N$ is
surjective by the conjugation orbit sums. Cut a lift of $u^{-1}x$ by
the integral block idempotent to obtain $ax$, where $a\in\mathcal ONb$
reduces to $u^{-1}$. Then $a$ is a unit and $xvx^{-1}=a^{-1}va$
for all $v\in\mathcal ONb$. Thus the two groups coincide.

Let $M=D C_N(D)$. Let $\eta$ be the canonical character of the
chosen maximal pair on $M$, with $D$ in its kernel. Write
\[
 T=N_X(D)_\eta,\; T_N=T\cap N,\; C=T\cap D C_X(D),
 \; F=T/C.
\]
Conjugacy of the canonical pairs gives $X=NT$. Conjugation on $D$
embeds $F$ in $\Out(D)$, with $E=T_N/M$ normal in $F$.
Here $T_N\cap C=M$. The Dade--Isaacs pairing associated to $\eta$
on $C\times T_N$ is multiplicative in each variable and is trivial
on $M$ in either variable. Denote its left kernel by $C_0$.
The ramification formula gives $X[b]=NC_0$
(Murai, Theorem~3.13~\cite{ref-a45fdb0f};
Malle--Navarro--Sp\"ath, Theorem~4.2(a)~\cite{ref-915c839c}). Thus the exact index is
\[
           t=[F:E]\,[C:C_0],\;
 C/C_0\ \lhook\joinrel\longrightarrow\
        \operatorname{Hom}(E/[E,E],\mathbb C^\times).
\]
This gives both divisibilities, including when $X/N$ is nonabelian.

Set $A=kNb$ and $U=X[b]$. In each component of the
$U/N$-graded algebra $kUb$, multiply a homogeneous group unit
by a unit of $A$ so that the result centralizes $A$. Their
products determine a cocycle in $Z(A)^\times$. The centre of
a primitive block is local with residue $k$. The group
$1+\operatorname{rad}Z(A)$ is abelian of bounded $p$-power
exponent, so its positive-degree cohomology for $U/N$ vanishes
by transfer. The constants split the residue map. Rescaling the
units therefore identifies $kUb$ with
$A\otimes_k k_\alpha[U/N]$ for a scalar cocycle $\alpha$.

The twisted group algebra is split semisimple, and every primitive
summand has centre of dimension $k(b)$. Here one uses the
class-sum basis of the group centre in characteristic zero and
after reduction, cut by the lifted block idempotent.

Choose a block $c$ of $U$ below $B$ and pass to its inertia
$I_X(c)$ by Fong--Reynolds. Projective Clifford theory gives at
most $|I_X(c)_\chi/U|$ upper characters above the orbit of
$\chi\in\Irr(c)$. Consequently
$k(B)\le[I_X(c):U]k(c)\le t\,k(b)$. When the originally chosen
$b$ moves, the proposition applies on its own inertia to the
Fong--Reynolds correspondent.
\end{proof}

\subsection{An abelian enlargement and its character group}

The following construction allows an auxiliary group with an abelian
quotient to be used without replacing the multiplication in $X$.
All Morita equivalences in the lemma are over
$k=\overline{\mathbb F}_p$.

\begin{lemma}\label{lv:fourier}
Let $Z=Z(X)\le N\lhd X$. Suppose $N\lhd T$ and $D=T/N$
is abelian of order $d$, with $d[X:N]|Z|$ prime to $p$.
Assume $X$ acts on $T$, extending its conjugation on $N$,
with $n\in N$ acting by conjugation by $n$ on all of $T$.
Assume $Z\le Z(T)$ and $Z$ acts trivially on $T$.
There is a finite group $\mathcal H$, with normal subgroup
$T^\sharp=\mu\times T$, where $\mu=\mu_{\exp D}(k)$, whose
tautological $\mu$-sector is $\operatorname{Mat}_d(kX)$.

Fix a primitive block $B$ of $X$, a block $c$ of $T^\sharp$
below its matrix summand, and $I=I_{\mathcal H}(c)$. Suppose
$I=T^\sharp J$ with $L^\sharp=J\cap T^\sharp=\mu\times T_L$,
where $Z\le T_L\le T$. Suppose a Morita bimodule $M$ from a
block of $L^\sharp$ to $c$ is invariant up to isomorphism under
simultaneous conjugation by each $j\in J$, and $\mu\times Z$
acts equally on both sides. There is a block $B'$ of a finite
central $\pp$-extension $Y$ of $J$, in the prescribed
$Z$-character, such that $kYB'$ is Morita equivalent to $kXB$
and
\[
 [Y:Z(Y)]\le [T_L:Z]\,|J/L^\sharp|
       \le [X:Z]\,d^2/[T:T_L].
\]
Write $A=\ker(Y\to J)$ and let $b_L$ be the block of $L^\sharp$
on the right of $M$.

The kernel $A$ is cyclic, and the inverse
image of $L^\sharp$ is $A\times L^\sharp$. Conjugation by $Y$ on the
second factor is induced by $J$. The block $B'$ covers
$\zeta\otimes b_L$ for some faithful linear character $\zeta$
of $A$.
\end{lemma}

\begin{proof}
Form $H=(T\rtimes X)/\{(n^{-1},n):n\in N\}$. The cosets $H/X$
are indexed by $D$. On the free right $kX$-module $kH$ take
left translations $L_h$ and the operators $P_\chi$ multiplying
the $v$-coset by $\chi(v)$ for $\chi\in D^\vee=\Irr(D)$.
The affine action of $H$ on $D$ shows that the group of operators
is $\mathcal H=\{zP_\chi L_h:z\in\mu,\chi\in D^\vee,h\in H\}$.
The scalar phases occur as translation commutators. The three
coordinates are unique by their effect on the group basis.

Fourier
inversion supplies the projection to each coset. Between cosets
with representatives $t_v,t_w$, the translations
$L_{t_vxt_w^{-1}}$, $x\in X$, yield all matrix entries. Dimension
then identifies the tautological sector with
$\operatorname{End}_{kX}(kH)=\operatorname{Mat}_d(kX)$.
The subgroup $T^\sharp$ is normal and has index $d[X:N]$.
Fong--Reynolds takes the chosen matrix block to one block on $I$.

Write $E_0=J/L^\sharp$. The pairs $(j,S)$, with $S$ a
simultaneous intertwiner on $M$ above $j$, form a group.
The kernel above $1$ is $Z(kT^\sharp c)^\times$, by invertibility
of the bimodule. For $l\in L^\sharp$ prescribe
$S_l(m)=lml^{-1}$. These pairs form a normal copy of $L^\sharp$,
since conjugating by $(j,S)$ replaces $l$ by $jlj^{-1}$.
The quotient is an extension of $E_0$ by the units of the local
commutative algebra $R=Z(kT^\sharp c)$, on which $E_0$ acts by
conjugation through $J$.

Its units are the
$E_0$-equivariant product of $k^\times$ and $1+\operatorname{rad}R$.
The latter is abelian of bounded $p$-power exponent. The order of
$E_0\cong I/T^\sharp$ divides $[\mathcal H:T^\sharp]=d[X:N]$, so it
is prime to $p$. Therefore the $|E_0|$-th power map is bijective on
$1+\operatorname{rad}R$, and the positive-degree $E_0$-cohomology of
this group vanishes by transfer. Thus the obstruction is represented
by a normalised scalar factor set $\alpha$. It takes only finitely many values in
$k^\times=\overline{\mathbb F}_p^\times$, so those values lie in one
finite cyclic group of order prime to $p$.

Choose representatives $j_e$
of $E_0$ and intertwiners $S_{j_e}$ whose images in the quotient
have factor set $\alpha$. If $j_ej_f=l j_{ef}$ in $J$, then
$S_{j_e}S_{j_f}=\alpha(e,f)S_l S_{j_{ef}}$. Here the operator
$S_l$ comes from the original multiplication in $J$.

Let $A\le k^\times$ be the group generated by the values of the
normalised cocycle. The inverse scalar extension of $J$ is the group
$Y=A\times J$ with multiplication
$(u,j)(v,h)=(uv\alpha(\bar j,\bar h)^{-1},jh)$, where bars
denote images in $E_0$. The cocycle identity gives associativity
and $l\mapsto(1,l)$ splits the preimage of $L^\sharp$.
For $j=l j_e$ take $S_j=S_l S_{j_e}$. Normality of the given
pairs then gives $S_j S_h=\alpha(\bar j,\bar h)S_{jh}$ for all
$j,h\in J$. For a module $W$ in the tautological $A$-sector and in the
block of $L^\sharp$ corresponding to $c$, the operators
$S_j\otimes(1,j)$ on
$M\otimes_{kL^\sharp}W$ multiply genuinely.

At $l\in L^\sharp$
they agree with left multiplication by $l$, so they and the left
$T^\sharp$-action define an $I$-module. The inverse functor
on an $I$-module $V$ over $c$ is
$\operatorname{Hom}_{kT^\sharp}(M,V)$, with
$((1,j)f)(m)=j f(S_j^{-1}m)$ and tautological scalar action.
The tensor and Hom evaluation maps respect these actions.
The equivalence sends primitive central idempotents to primitive central idempotents, so the
summand selected from $B$ corresponds to a single block $B'$.

Each $j\in J$ preserves $M$ up to isomorphism, so $J$ fixes the
unique right mate $b_L$. Since $Mb_L=M$, the idempotent $b_L$ acts as
the identity on each $\operatorname{Hom}_{kT^\sharp}(M,V)$. Hence this block covers the tautological
character of the scalar kernel $A$ times $b_L$.
Conjugation on $1\times L^\sharp$ induces the given action of $J$
by inflation of the cocycle. In $J$, every element of $\mu$ is
scalar. Each $z\in Z$ is central in $H$, since $Z\le Z(T)$ and
$Z=Z(X)$, and lies in $N$.

So $L_z$ fixes every coset and commutes
with every $L_h$ and every $P_\chi$. Thus $\mu\times Z\le L^\sharp$
is central in $J$, and its full preimage $A\times(\mu\times Z)$ is
central in $Y$. The two actions of $Z$ on $M$ agree, so $B'$ has
the given central character. Since $A\times(\mu\times Z)\le Z(Y)$, we have
$[Y:Z(Y)]\le[J:\mu\times Z]=[T_L:Z]\,|J/L^\sharp|$. For the second
inequality use
$|J/L^\sharp|=[I:T^\sharp]=d[X:N]/[\mathcal H:I]$ and
$[T_L:Z]=d[N:Z]/[T:T_L]$.
The modular equivalence preserves $k(B)$ by centre
dimension and $\delta(B)$ by the largest Cartan elementary divisor.
\end{proof}

\subsection{The marked Levi and the selected upper block}

\begin{theorem}\label{lv:proper}
Let $\mathbf G$ be simple and simply connected, $F=\tau F_q$
with $\tau$ an ordinary pinned diagram symmetry, and
$U=\mathbf G^F$ perfect with $S=U/Z(U)$ nonabelian simple.
Let $p\nmid q$, $Z=Z(X)$ of $\pp$-order, and
$S\le X/Z\le\Aut(S)$ with $p\nmid[X/Z:S]$. Suppose the perfect
component above $S$ is $Q=U/K$ by the natural map, and use the
standard inner-diagonal, field and diagram actions. For $S=B_2(2^f)$,
$G_2(3^f)$ or $F_4(2^f)$, the group $X/Z$ may also contain elements
outside the subgroup generated by the inner and field automorphisms
of $S$.

In that case the assertion below is proved in
\textup{Corollary~\ref{lv:special}}, directly on $U$. Let $B$ be
a block of $X$ and fix a covered component block $b$. Let $s$
be the rational semisimple $\pp$-label of its dominating block
in the trivial $K_{p'}$-sector of $U$.

If $C^\circ(s)$ lies in a proper algebraic Levi of the dual
group, let $L$ be the rational primal Levi dual to the least
such Levi and put $h=|Z(U)|_{p'}$. There is a finite group $Y$
with a block $B'$ in the prescribed central character such that
\[
       kYB'\ \text{is Morita equivalent to }kXB,\;
       \frac{[Y:Z(Y)]}{[X:Z]}\le\frac{h^2}{[U:L]}<1 .
\]
In particular $B'$ gives \eqref{eq:descent} with $k(B')=k(B)$.
\end{theorem}

\begin{proof}
Choose a pinned maximal torus $\mathbf T$. In the regular embedding
\[
 \mathbf R=(\mathbf G\times\mathbf T)/
             \{(z,z^{-1}):z\in Z(\mathbf G)\},\;
 \pi:\mathbf R\longrightarrow\mathbf A=\mathbf T/Z(\mathbf G),
\]
the centre is the external $\mathbf T$. The standard field and
pinned diagram maps in the given action commute with $F$, act on
both factors and preserve the antidiagonal copy of $Z(\mathbf G)$.
Rational adjoints act by conjugation on the first factor and fix
the second. Conjugating the action of a rational adjoint by a
field or diagram map gives the action of its image under the map.
The field maps commute with the pinned diagram maps.

Since
$F=\tau F_q$ fixes $\mathbf R^F$ pointwise, $F_q=\tau^{-1}$ there.
By Steinberg's decomposition in Broto--M{\o}ller--Oliver,
Definition~3.3 and Theorem~3.4~\cite{ref-b846b46d}, these relations extend the
specified inner-diagonal, field and pinned diagram action on $U$
to $\mathbf R^F$. These operators also act on the $F$-stable Levi subgroups
with their rational series idempotents, since $F$ fixes these pairs.
For transport on a parabolic or its variety choose a geometric
representative of each operator.

Such a representative may move the
radical even when a power induces the identity on rational points.
The lift on $U$ agrees modulo $K$ with conjugation by $X$:
the two maps from $U$ to $Q$ differ by a central homomorphism,
trivial by perfection. Thus the actual subgroup preserves $K$.
Put
\[
 R=\mathbf R^F,\; D_0=(\mathbf A^F)_{p'},\;
 T_0=R\cap\pi^{-1}(D_0),\; N=QZ,\; T=(T_0/K)Z ,
\]
with the last central product taken along $Z(Q)$.
Lang's theorem gives $R/U=\mathbf A^F$, so $T/N=D_0$.
The isogenous tori $\mathbf T,\mathbf A$ have equal rational
orders, whence
\begin{equation}\label{lv:torus-index}
          [D_0:\pi((\mathbf T^F)_{p'})]=h.
\end{equation}

Apply the first part of \textup{Lemma~\ref{lv:fourier}} to $N,T,X$.
Choose the covered block $c$ over the \emph{named} $b$.
Indeed $bB$ is a nonzero idempotent, so some simple $B$-module
$V$ meets $b$. Its matrix module $kH\otimes_{kX}V$ contains
$V$ on the identity coset on restriction to $Q$. Some block of
$T^\sharp$ on that module therefore meets $b$. Undoing the central
amalgamation gives a primitive block $a$ on $T_0$; a central
$p$-kernel uses the central-quotient block bijection. The
$p$-group quotient $R/T_0$ gives one $R$-block above the
orbit of $a$. Denote its rational $\pp$-label by $t$.

To separate the determinant $p$-part, let $\mathbf C$ be the
prime-to-$p$ factor of the finite diagonalizable group scheme
$Z(\mathbf G)$. Form $\mathbf H=(\mathbf G\times\mathbf T)/
\{(z,z^{-1}):z\in\mathbf C\}$ and put
$\mathbf A_H=\mathbf T/\mathbf C$. The map $v:\mathbf H\to
\mathbf R$ is a central $p$-isogeny, identical on $\mathbf G$.
On the quotient tori the induced map is an isomorphism on rational
$\pp$-parts, since its rational kernel and the first Frobenius
cohomology of its kernel are $p$-groups. Define
$H_0=\{g\in\mathbf H^F:\pi_H(g)\in(\mathbf A_H^F)_{p'}\}$, where
$\pi_H:\mathbf H\to\mathbf A_H$ is the quotient.

Lang's theorem
makes $H_0,T_0$ extensions of the two rational $\pp$-parts by $U$.
Since $v^F$ maps the quotient of $H_0$ isomorphically onto that of
$T_0$ and is the identity on $U$, $v^F:H_0\to T_0$ is an
isomorphism. The full inverse image of $T_0$ is the direct product of $H_0$
and the central $p$-group $\ker(v^F)$. Through $v^F$ we regard
$T_0$ as the subgroup $H_0$ of $\mathbf H^F$. The map
$\mathbf T\to\mathbf A_H$ has $\pp$-degree, so the external
$P_c=(\mathbf T^F)_p$ maps isomorphically onto
$(\mathbf A_H^F)_p$.

In particular $\mathbf H^F=P_c\times T_0$.

The mark of $1\otimes a$ in this direct product is $t_H=v^*(t)$.
Indeed an ordinary character in the chosen $R$-block over a
character of $a$ pulls back to a character with a constituent
over the same $T_0$-character. Restriction under an isotypy puts
each constituent in the rational Lusztig series of the dual image;
take the $\pp$-part of its semisimple parameter. Applying the same
fact to $\mathbf G\to\mathbf H$ gives $s$
(Schaeffer Fry--Taylor--Vinroot, Proposition~4.6~\cite{ref-a34a387e}).
Under the central $p$-isogeny $v^*$, a $\pp$-element has a
unique geometric $\pp$-lift, obtained by taking the $\pp$-part
of a torus lift.

Every element centralizing $t_H$ lifts to an
element centralizing $t$. The latter centralizer is connected by
Steinberg's theorem since $\mathbf R^*$ has simply connected
derived group. Thus $C_{\mathbf H^*}(t_H)$ is connected.
Central projection preserves root values. The least Levi containing
this centralizer is the centralizer of its connected centre: the
connected centre of any containing Levi is in that torus. Denote this
least Levi by $\mathbf H_L^*$. Its
primal dual $\mathbf H_L$ is rational and corresponds to the
least Levi for $C^\circ(s)$.

Lang on the connected group
$\mathbf H_L\cap\mathbf G$ gives
\[
 \mathbf H_L^F=P_c\times L_0,\;
 \mathbf H^F=U\mathbf H_L^F,\; [T_0:L_0]=[U:L].
\]

For a unipotent radical $\mathbf V$ with Levi $\mathbf H_L$,
use the cohomology of $Y_{\mathbf V}$ in degree $\dim Y_{\mathbf V}$,
cut by the $t_H$-series. The Morita theorem requires the dual Levi
to contain both the connected centralizer and its full rational
centralizer. Here it contains the entire geometric centralizer.
The resulting bimodule is independent, up to isomorphism, of the
parabolic, each variety being taken in its own degree
(Bonnaf\'e--Rouquier, Th\'eor\`eme~$\mathrm{B}'$~\cite{ref-d0b1d022}, and
Ruhstorfer, Theorem~2.28~\cite{ref-3b9d172f}, for the Morita equivalence,
and Bonnaf\'e--Dat--Rouquier, Theorem~7.2~\cite{ref-8af432a8}, for
parabolic independence).

The cut by $1\otimes a$ has a unique primitive mate
$1\otimes a_L$, since $kP_c$ is local. On the variety left and
right multiplication by any $z\in P_c$ coincide. Taking
$P_c$-coinvariants of this module and its inverse therefore
preserves the two Morita tensor identities: balanced tensor products
commute with this common central base change. For $z\in Z(U)$ the
two actions coincide because $zg\mathbf V=gz\mathbf V$. First cut by
the trivial $K_{p'}$-idempotent and then impose $z-1$ for $z\in K_p$
on both sides.

The image of a primitive modular block stays primitive.
Indeed the kernel in the block algebra $\Lambda$ is generated by the
nilpotent central augmentation ideal $J_0$ of $kK_p$. Given a central
quotient idempotent, choose an idempotent $\iota\in\Lambda$ with that
image, using nilpotence of the kernel. Then
$\iota\Lambda(1-\iota)=J_0\iota\Lambda(1-\iota)=0$, and likewise
$(1-\iota)\Lambda\iota=0$, so $\iota$ is central. Integral block idempotents have the same primitivity on
reduction. The surviving centre $Z(U)/K$ acts equally on the two sides, so its
specified character can be amalgamated with $Z$.

Let $I=I_{\mathcal H}(c)$. Write $i\in I$, up to scalar, as
$P_\chi L_{h_0}$, with geometric action $\sigma$ from $h_0$,
and extend $\chi\in D_0^\vee$ trivially on $P_c$.
On pairs consisting of an $F$-stable Levi and a rational series
idempotent set
\[
 i(\mathbf M,e)=(\sigma\mathbf M,\theta_\chi(\sigma(e))),
 \; \theta_\chi(g)=\chi(\pi_H(g))g .
\]
We call this the combined action of $i$. Writing $h_0=yx$ and $y=\bar t_0 z\in (T_0/K)Z$ gives the geometric
action $\operatorname{Int}(t_0)\sigma_x$, with $\sigma_x$ the
standard action of $x$. The two copies
of $N$, in $T$ and in $X$, give the same conjugations, $t_0$ is unique up to central
factors for fixed $y$, and $F$ fixes every such pair.

This is a group action since $\sigma\theta_\psi\sigma^{-1}$
corresponds to the transported character and scalar multiples of the identity act trivially.
Let $J$ be the stabiliser in $I$ of
$(\mathbf H_L,e_{t_H}^{\mathbf H_L^F})$.
Conjugation by $P_\chi$ multiplies a translation of degree $v$
by $\chi(v)$. On $kD_0$ the corresponding map
$v\mapsto\chi(v)v$ sends
$e_\lambda=|D_0|^{-1}\sum_{v\in D_0}\lambda(v)^{-1}v$
to $e_{\lambda\chi^{-1}}$. Over a splitting field of characteristic zero,
$\theta_\chi$ likewise sends the central idempotent of a character
$\varphi$ of $\mathbf H^F$ to that of $\varphi\chi^{-1}$.

Summing over the
ordinary characters of a modular series gives the integral series
idempotent, and its reduction is the idempotent used over $k$.
Thus the image series idempotent has
parameter $t'=z_\chi^{-1}(\sigma^*)^{-1}(t_H)$, where $z_\chi$
is the dual central element for tensoring by $\chi$
(Schaeffer Fry--Taylor, Proposition~2.7(ii)~\cite{ref-270fde52}).
Restriction to a Levi uses the same element by duality of its
restricted quotient-torus map. The combined
action fixes the primitive block and hence its rational series.

Choose $w\in\mathbf H^{*F^*}$ with
${}^wt'=t_H$. For $m\in\{t',t_H\}$ let
$\mathbf M^*(m)=C_{\mathbf H^*}(Z^\circ(C^\circ_{\mathbf H^*}(m)))$.
Central translation preserves this Levi and conjugation transports it.
Thus the same $w$ carries the pair $(\mathbf M^*(t'),t')$ to
$(\mathbf M^*(t_H),t_H)$. To find the rational primal conjugator,
work in the connected-centre group $\mathbf R$. Let $\hat t'$
be the unique geometric $\pp$-element above $t'$ under $v^*$.
It is rational by uniqueness, as is the element $t$ above $t_H$.

The geometric operators commute with $v$, and the character
$\chi$ pulls back from the character of $R$ obtained by
extending it trivially across $(\mathbf A^F)_p$. Thus the
two marks upstairs are related by the same combined action. Any geometric
preimage $\tilde w$ of $w$ conjugates $\hat t'$ to $t$.
Its Lang element $\tilde w^{-1}F^*(\tilde w)$ centralises
$\hat t'$. Lang's theorem on this connected centraliser
gives a rational conjugator $w_0$ from $\hat t'$ to $t$.

It carries the least
Levi containing the centraliser of $\hat t'$ to that of $t$. These
Levis are the inverse images of the marked Levis under the central
isogeny, hence dual to $v(\sigma\mathbf H_L)$ and $v(\mathbf H_L)$.

The corresponding primal Levis are rationally conjugate by
Ruhstorfer, Lemma~2.10
and Corollary~2.13~\cite{ref-3b9d172f}. Apply the rational transporter statement of
Kessar--Malle,
\S2.2, $(\dagger)$~\cite{ref-ba9d4530} in $\mathbf R$, taking
$g^*=w_0^{-1}$ from the target dual Levi to the source. It gives $r\in R$
carrying the image primal Levi and its rational series to
$\mathbf R_L=v(\mathbf H_L)$ and the series of $t$.
The map $\mathbf R_L\to\mathbf A$ is onto, since $\mathbf R_L$
contains the central torus, and has connected kernel
$\mathbf R_L\cap\mathbf G$.

Hence $R=\mathbf R_L^F U$.
Writing $r=l u$ in this product, we can use $u\in U$ for
the same transport, since $l$ preserves the target series.
The map $v$ is the identity on $U$. Since Levi subgroups of
$\mathbf H$ are the inverse images under $v$ of those of $\mathbf R$,
$u$ carries $\sigma\mathbf H_L$ to $\mathbf H_L$. Pullback along $v$
on the two Levis commutes with conjugation by $u$ and takes
constituents into the rational series of the projected mark by
Schaeffer
Fry--Taylor--Vinroot, Proposition~4.

6~\cite{ref-a34a387e}. Pulling back one character
of the image series gives a common constituent of its transported
series and the series of $t_H$ in $\mathbf H_L^F$.
Disjointness of rational series gives conjugacy of the marks in the
rational dual Levi. The correcting element $u$ preserves the left
block. For geometric transport by an adjoint diagonal operator choose
a representative $g\in\mathbf G$ with $g^{-1}F(g)\in Z(\mathbf G)$. This Lang element lies in the
connected Levi $\mathbf H_L\cap\mathbf G$, so Lang's theorem there
gives $l_1\in\mathbf H_L\cap\mathbf G$ with
$l_1^{-1}F(l_1)=g^{-1}F(g)$.

Then $g l_1^{-1}\in U$ and
$g=(g l_1^{-1})l_1$, so conjugation by $g$ is conjugation by
$l_1\in\mathbf H_L\cap\mathbf G$ followed by conjugation by
$g l_1^{-1}\in U$.

Conversely, the marked inner stabiliser in $\mathbf H^F$ is
exactly $\mathbf H_L^F$. Indeed the criterion preceding
Ruhstorfer,
Theorem~2.28~\cite{ref-3b9d172f} gives this equality if
$C^\circ_{\mathbf H^*}(t_H) C_{\mathbf H^{*F^*}}(t_H)
\subseteq \mathbf H_L^*$. The entire geometric centraliser
already lies in $\mathbf H_L^*$. A translation $(a,\bar t_0 z)$
in $T^\sharp$ acts by conjugation by $t_0\in T_0$.
It fixes the pair precisely when $t_0\in L_0$. For every
$i\in I$ the correcting element above gives $L_u i\in J$. Hence
\[
 I=T^\sharp J,\; J\cap T^\sharp=L^\sharp=\mu\times T_L,
 \; T_L=(L_0/K)Z .
\]
In fact conjugation by $P_\chi L_{h_0}$ sends
$(a,y)\in\mu\times T$ to
$(a\chi({}^{h_0}yN),{}^{h_0}y)$. For $j\in J$ this preserves
$\mu\times T_L$, as required by \textup{Lemma~\ref{lv:fourier}}.

On $Y_{\mathbf V}$ the quotient-torus map $g\mathbf V\mapsto
\pi_H(g)$ has values in $\mathbf A_H^F$, since
$g^{-1}F(g)\in\mathbf V F(\mathbf V)$. Multiply cohomology on
each open-and-closed fibre by the value of $\chi$ there. Translation
by $(x,y^{-1})$ changes the fibre by $\pi_H(x)\pi_H(y)^{-1}$;
thus conjugation by the fibre multiplier scales this translation by
$\chi(\pi_H(x))\chi(\pi_H(y))^{-1}$, implementing the Fourier
shear on both actions. The scalar group $\mu$ acts on each side by
its tautological character.

The external centre acts on both sides
by the given character.
For forward geometric transport take the inverse of the pullback in
Ruhstorfer, Lemma~2.23~\cite{ref-3b9d172f}. Then apply the fibre multiplier and the
parabolic comparison on the image series. On the series bimodule
the composite fixes the left primitive idempotent and therefore
fixes its unique right mate. For each $j\in J$ this gives an
isomorphism of the cut module. It respects the common $P_c$-augmentation and
the $K$-relations, since $j$ preserves these subgroups.

Restoring
the original central character and the Fourier phase gives the
bimodule for $c$ required by \textup{Lemma~\ref{lv:fourier}}. That lemma
constructs the coherent action after the inverse scalar extension.

For the sharper index estimate put
$C=Z\,\operatorname{im}((\mathbf T^F)_{p'})\le T_L$. It is central
in $T$ and $C\cap N=Z$. The subgroup $\mu\times C$ is normal
in $J$; a Fourier operator can multiply $C$-elements by phases.
The primitive lower mate has a unique character there, invariant
under $J$. In the scalar extension its preimage splits over the
new kernel by inflation. Quotient by the kernel of the combined
character. Its image is central, and the block algebra in that
character descends isomorphically.

If this quotient has killed a
subgroup of the original $Z$, call the resulting group $Y_0$
and use $Y_0\times Z$ with $z\mapsto(\bar z,z)$. Tensor with
the trivial-character block of the second factor. This retains the
original $Z$ with its prescribed action and the same central index.

A pure Fourier return fixes the character on $C$, so by
\eqref{lv:torus-index}
there are at most $h$ such returns. More precisely their order is
bounded by $a_t$, the order of the subgroup of
$(D_0/\pi((\mathbf T^F)_{p'}))^\vee$ whose central translations
return the rational regular mark $t$. Indeed stabilization below
$v^*$ gives geometric conjugacy of the unique $\pp$-lifts;
connectedness of the upper centralizer then gives rational conjugacy.
Thus $|J/L^\sharp|\le a_t[X:N]$, with $a_t\mid h$.
Also $[T_L:C]=h[N:Z]/[U:L]$ by \eqref{lv:torus-index}.
The central index ratio is at most $ha_t/[U:L]$.

Finally $[U:L]$ has defining-characteristic part
$q^{|\Phi^+|-|\Phi_L^+|}$. In types $B_n,C_n,D_n,E_6,E_7$ the
least possible positive-root losses are $2n-1,2n-1,2n-2,16,27$;
the centre orders are at most $2,2,4,3,2$. In $E_8,F_4,G_2$
the centre is trivial. In type $A_{n-1}$ the loss is at least
$n-1$ and $h\le\gcd(n,q-\epsilon)$, with signs $+,-$ for
the linear and unitary groups. For $n\ge7$, $2^{n-1}>n^2$;
for $q\ge3,\ n\ge4$, $3^{n-1}>n^2$. At $q=2,\ 3\le n\le6$
use $h\le\gcd(n,3)$, excluding the nonsimple $\mathrm{SU}_3(2)$;
the split degree-three case has $h=1$.

At $n=3,q\ge3$ use
$h=1$ if $q=3$ and $q^2>9$ otherwise. In degree two simplicity
gives $q\ge4$; at $q=4$ one has $h=1$, and otherwise $q>4$.
This proves strictness.
\end{proof}

\begin{corollary}\label{lv:rational}
In \textup{Theorem~\ref{lv:proper}}, let $Z^*$ be the geometric kernel
of the simply connected cover of the adjoint dual. If
$\gcd(|s|,|(Z^*)^{F^*}|)=1$, the central-index ratio is at most
$1/[U:L]$.
\end{corollary}

\begin{proof}
For $x\in C(s)$, the commutator of lifts of $x,s$ is a
well-defined element of $Z^*[|s|]$. This homomorphism is
$F^*$-equivariant. Its kernel is the image of the connected
centralizer of the lift of $s$, hence equals $C^\circ(s)$.
The component group has trivial $F^*$-fixed subgroup.
Consequently $C(s)^{F^*}\subseteq C^\circ(s)$, which is the
full rational containment needed for the Morita theorem on $U$.
For the inertia condition use the regular embedding $\mathbf R$ of
the proof of \textup{Theorem~\ref{lv:proper}}, to which the operators extend.

Let $t$ be a rational $\pp$-element above $s$ as in that proof.
An inertia element with geometric action $\sigma$ fixes the block
of $U$, and hence the rational conjugacy class of its $\pp$-label.
Thus
${}^w(\sigma^*)^{-1}(s)=s$ for some $w\in\mathbf G^{*F^*}$
by Ruhstorfer, the paragraph after Lemma~2.23~\cite{ref-3b9d172f}.
The dual map $\mathbf R^*\to\mathbf G^*$ has connected central
kernel, so Lang's theorem gives a rational preimage $\widetilde w$
of $w$. Then ${}^{\widetilde w}(\sigma^*)^{-1}(t)=zt$ for some
$z\in Z(\mathbf R^*)^{F^*}$ of order prime to $p$.

Central translation preserves the least
Levi, so the image primal Levi is rationally conjugate to $\mathbf R_L$
by Ruhstorfer, Lemma~2.10 and Corollary~2.13~\cite{ref-3b9d172f}.
Kessar--Malle, \S2.2, $(\dagger)$~\cite{ref-ba9d4530}, in $\mathbf R$
then gives $r\in R$ carrying the image primal Levi and its series to
$\mathbf R_L$ and the series of $zt$. Write $r=lu$ with
$l\in\mathbf R_L^F$ and $u\in U$, using $R=\mathbf R_L^FU$. Since
$l$ preserves the target series, $u$ gives the same transport. Let
$\mathbf L=\mathbf R_L\cap\mathbf G$, so that $L=\mathbf L^F$.
Restriction from $\mathbf R_L^F$ to $L$ takes the series of $zt$ into
that of its image $s$ (Schaeffer Fry--Taylor--Vinroot,
Proposition~4.

6~\cite{ref-a34a387e}). By disjointness of series, $u$
carries the image pair on $U$ to $(\mathbf L,e_s^{L})$. The stabiliser
of this pair in $U$ is $L$ by (7.1) of
Bonnaf\'e--Dat--Rouquier~\cite{ref-8af432a8}, recalled in Ruhstorfer,
\S2.10~\cite{ref-3b9d172f}, since $C(s)^{F^*}\le C^\circ(s)$. The
bimodule argument of \textup{Theorem~\ref{lv:proper}} then applies without a
Fourier twist. The Morita equivalence is on $U$, so in
\textup{Lemma~\ref{lv:fourier}} take $d=1$ and $[T:T_L]=[U:L]$.
\end{proof}

\begin{corollary}\label{lv:scope}
For natural special linear and unitary components with the
automorphisms of \textup{Theorem~\ref{lv:proper}}, every nonidentity
projective semisimple $\pp$-parameter gives \eqref{eq:descent}.
For natural classical components at odd nondefining primes the
same conclusion holds whenever the connected dual centralizer is
contained in a proper Levi, including when field or diagram
automorphisms permute its factors.
\end{corollary}

\begin{proof}
In type $A$ take a semisimple matrix lift of the projective
parameter, with geometric eigenspaces $V_\lambda$. An element
of its projective centralizer can translate its finite set of
eigenvalues by a scalar. The identity component centralizes the
lift and is $(\prod_\lambda\mathrm{GL}(V_\lambda))/\mathbb G_m$.
This is a proper Levi whenever there is more than one eigenvalue,
even if Frobenius permutes the eigenspaces. \textup{Theorem~\ref{lv:proper}}
therefore applies independently of the weights or cores of the
primary positions.

It gives descent at the original defect order;
a sharper factorial bound on the original block requires an
additional character count. The second assertion follows from the
same theorem on the indicated natural components. For example,
two nonzero orthogonal or symplectic sign spaces can give a
connected centralizer of full semisimple rank. A parameter of
that kind is isolated and its covering block requires its own
estimate, as does the identity series in type $A$.
\end{proof}

\begin{corollary}\label{lv:special}
For the natural perfect components of types $B_2(2^f)$,
$G_2(3^f)$ and $F_4(2^f)$, the conclusion of \textup{Theorem~\ref{lv:proper}} holds
for exceptional graph returns, with central-index ratio at most
$1/[U:L]$. The same conclusion holds for the simple Suzuki and
Ree groups. In each case retain the hypothesis $p\nmid q$, the natural perfect
component, the $\pp$-outer index, the central $\pp$-kernel and
the proper-Levi condition.
\end{corollary}

\begin{proof}
The dual covering kernel is trivial on geometric points, so the
semisimple centraliser is connected. Use the comparison on $U$
as in \textup{Corollary~\ref{lv:rational}}, with $\mathbf R=\mathbf G$, since
$Z(\mathbf G)$ is trivial on geometric points. For the Suzuki and Ree groups the
defining endomorphism is not a Frobenius map. There choose a rational
maximal torus in the connected dual centraliser and transport it together
with the mark. Duality of rational pairs of tori and characters gives a
rational primal conjugator with the corresponding Weyl group action.

It
carries the canonical Levi, since the dual roots of that Levi are the
roots in the rational span of those taking value one on the mark. The
transported torus character on the Levi lies in the target rational series
(Deligne--Lusztig, (5.21.4)--(5.21.5) and Section~11~\cite{ref-45300459}).
The exceptional isogeny
$\gamma$ commutes with the defining endomorphism and
$\gamma^2$ is a field Frobenius. It transports a parabolic and
its variety to their images. The induced map from $Y_{\mathbf V}$ to $Y_{\gamma(\mathbf V)}$ is
compatible with the actions twisted by $\gamma$.

It is finite and
bijective, and its composite with the map induced by $\gamma$ on
$Y_{\gamma(\mathbf V)}$ is a Frobenius map, so it is a universal
homeomorphism. Hence Ruhstorfer, Lemma~2.23~\cite{ref-3b9d172f}, gives
the twisted equivariant isomorphism of the compactly supported \'etale
cohomology complexes. On the dual side $\gamma$ has a dual isogeny
$\gamma^*$ commuting with the dual endomorphism. It matches the
classes of rational Levi subgroups and sends the series of $s$ to
that of $(\gamma^*)^{-1}(s)$ (Ruhstorfer, Remark~2.

12, Corollary~2.13 and the paragraph following
Lemma~2.23~\cite{ref-3b9d172f}). These proofs of Ruhstorfer do not
use that the defining endomorphism is a Frobenius. The parabolic and
Morita theorems of Bonnaf\'e--Dat--Rouquier allow a defining
endomorphism with a power equal to a Frobenius. In the simple
Suzuki and Ree groups the outer automorphisms are field powers.
For strictness there, write $F^2=F_Q$. The defining-prime parts
of $|U|$ in types $B_2,G_2,F_4$ are $Q^2,Q^3,Q^{12}$.
An $F$-stable Levi has equally many long and short roots.

The
only such proper Levi in the first two types is a torus. In
$F_4$ a maximal proper Levi of rank three has type $B_3,C_3$
or $A_2A_1$, with unequal root counts of the two lengths.
Hence the stable proper Levi has at most four positive roots;
its defining-prime part is at most $Q^4$ by inclusion in the
$F^2$-fixed points. Thus $[U:L]>1$ in all three cases.
\end{proof}

\subsection{The regular embedding for the three rational forms of type \texorpdfstring{$D$}{D}}
\label{forms:sec:udef-orthogonal}

Let $q=r^f$, let $\mathbf G=\operatorname{Spin}_{2n}$ over
$\overline{\mathbb F}_r$, with $n\geq4$, and fix a pinning.
Write $F=\tau F_q$, where $\tau$ is a diagram automorphism of
order $e\in\{1,2,3\}$. Order three occurs only in rank four.
Put $G=\mathbf G^F$ and $S=G/Z(G)$.
For a block $B$, write $k(B)$ for its number of ordinary
irreducible characters and $\delta(B)$ for its defect group order.

\begin{theorem}\label{forms:thm:udef-orthogonal}
Let $p$ be an odd prime different from $r$.
Let $X$ be a central $p'$-extension of
$S\leq\overline X\leq\operatorname{Aut}(S)$, with
$p\nmid[\overline X:S]$, and write $Z$ for its kernel.
Suppose the perfect component above $S$ is the natural quotient
$Q=G/K$, with $K\leq Z(G)$. Let a block $B$ of $X$
cover a block $b$ of $Q$. Let $s$ be the rational semisimple
$p'$-parameter of the block of $G$ dominating $b$ in the trivial
$K$-sector. Suppose that $C^\circ_{\mathbf G^*}(s)$ lies in a proper
algebraic Levi subgroup of $\mathbf G^*$.

There is a finite group $Y$ with a block $B'$ satisfying
\[
 k(B')=k(B),\; \delta(B')=\delta(B),\;
 [Y:Z(Y)]<[X:Z(X)] .
\]
Moreover, $Y$ contains $Z$ as a central subgroup, $B'$ lies
over the same irreducible character of $Z$ as $B$, and $kYB'$
is Morita equivalent to $kXB$. The assertion includes $D_n(q)$,
${}^2D_n(q)$ and ${}^3D_4(q)$ without a congruence condition on $p$.
\end{theorem}

\begin{lemma}\label{forms:lem:udef-orthogonal-torus}
One two-dimensional torus $\mathbf C$ gives a diagram-equivariant
regular embedding in all three families. For its determinant torus
$\mathbf A=\widetilde{\mathbf G}/\mathbf G$,
\[
 |\mathbf A^F|=|\mathbf C^F|=
 \begin{cases}
 (q-1)^2 & e=1,\\
 q^2-1 & e=2,\\
 q^2+q+1 & e=3 .
 \end{cases}
\]
For every odd prime $p$, the map $\mathbf C^F\to\mathbf A^F$ induces an isomorphism on
Sylow $p$-subgroups.
\end{lemma}

\begin{proof}
Put $\mathbf C=\{(x,y,z)\in\mathbb G_m^3:xyz=1\}$.
If $n$ is even, the vector and two half-spin weights give the three
nonzero characters of $Z(\mathbf G)$, with sum zero.
Evaluation identifies $Z(\mathbf G)$ with $\mathbf C[2]$.
Diagram maps permute these coordinates, including all six
permutations in rank four. The quotient map on the centre is squaring
after identifying $\mathbf C/\mathbf C[2]$ with $\mathbf C$.

If $n$ is odd, a half-spin weight identifies $Z(\mathbf G)$ with
$\mu_4$, and the other half-spin weight restricts to its inverse.
Embed $a\mapsto(1,a,a^{-1})$ and let the diagram involution
exchange $y,z$. In the independent coordinates $y,z$ the map
\[
 (y,z)\longmapsto (u,v)=\bigl(yz,(y/z)^2\bigr)
\]
has kernel this $\mu_4$. Its pullback character lattice is generated
by $(1,1)$ and $(2,-2)$, an index-four sublattice.
The diagram involution acts on the quotient by
$(u,v)\mapsto(u,v^{-1})$. These descriptions hold for group
schemes in characteristic two as well.

In both cases set
\[
 \widetilde{\mathbf G}=(\mathbf G\times\mathbf C)/
     \{(a,a^{-1}):a\in Z(\mathbf G)\},
 \; \pi:\widetilde{\mathbf G}\longrightarrow
     \mathbf A=\mathbf C/Z(\mathbf G).
\]
This group has derived subgroup $\mathbf G$ and connected centre
$\mathbf C$. The isogeny $\mathbf C\to\mathbf A$ commutes with
$F$. On the rational character lattice the eigenvalues of
$\tau$ are $1,1$, or $1,-1$, or the two primitive cube roots.
Taking the absolute determinant of $q\tau-1$ gives the table for
both tori. Their map on finite points has a $2$-group kernel.
The equal orders now give the assertion at every odd prime.
In odd rank with $e=2$, the domain on rational points is cyclic
of order $q^2-1$, whereas the target is the product of cyclic
groups of orders $q-1,q+1$.
\end{proof}

\begin{proof}[Proof of \textup{Theorem~\ref{forms:thm:udef-orthogonal}}]
Write $R=\widetilde{\mathbf G}^F$.
Lang's theorem for $\mathbf G$ and $\mathbf C$ gives
$R/G=\mathbf A^F$ and $R/\mathbf C^F=\mathbf G_{\rm ad}^F$.
Put
\[
 C_p=(\mathbf C^F)_p,\;
 T_0=\pi^{-1}((\mathbf A^F)_{p'})\cap R,\;
 D=(\mathbf A^F)_{p'},\; d=|D|.
\]
\textup{Lemma~\ref{forms:lem:udef-orthogonal-torus}} gives $R=C_p\times T_0$
and $T_0/G=D$. For every rational Levi $\widetilde{\mathbf L}$
in the envelope, $\mathbf L=\widetilde{\mathbf L}\cap\mathbf G$
is connected. Lang on $\mathbf L$ gives the same determinant
quotient on the Levi. With $L=\mathbf L^F$ and
$T_{0,L}=T_0\cap\widetilde{\mathbf L}^F$, we have
$\widetilde{\mathbf L}^F=C_p\times T_{0,L}$ and
$[T_{0,L}:L]=d$.

The actual action and its relations. The rational adjoint group acts by conjugation through $R$;
the lifts differ by central elements. The field map $\phi=F_r$
and the pinned diagram maps centralizing $\tau$ act on the
embedding and normalize both rational direct factors. For an
inner-diagonal conjugation $c_a$, their relation is
$\sigma c_a\sigma^{-1}=c_{\sigma(a)}$.
In the split case the diagram group commutes with the order-$f$
field group; its permutation of the simple root groups detects its
action.

In the twisted cases $\phi^f=\tau^{-1}$ on every rational
point of the envelope, since $F$ fixes it. Thus $\phi^{ef}=1$.
Its order on $S$ is exactly $ef$. Indeed take a length-$e$
orbit of pairwise orthogonal terminal simple roots. Their commuting
root subgroups contain the rational subgroup
\[
 a\longmapsto \prod_{j=0}^{e-1}
       x_{\tau^j\alpha}\bigl(a^{q^j}\bigr),
 \; a\in\mathbb F_{q^e}.
\]
It injects into $S$, and $\phi$ acts by $a\mapsto a^r$.
In rank four the centralizer of a nonidentity diagram
transposition or three-cycle is its own cyclic subgroup.
Thus its commuting diagram maps in the twisted case are already
powers of $\phi$.

Steinberg's automorphism theorem identifies the
full group on $S$ as inner-diagonal times the field and diagram
group with trivial intersection. The relations just verified give
a homomorphism from this actual group to $\operatorname{Aut}(T_0)$.
See Steinberg,
\emph{Automorphisms of finite linear groups}, \S3~\cite{ref-1d372176} and
Broto--M{\o}ller--Oliver,
Definition 3.3 and Theorem 3.4~\cite{ref-b846b46d}.

Compose with $X\to\operatorname{Aut}(S)$. For an element of $X$,
its action on $G$ followed by $G\to Q$, and its conjugation on
$Q$ preceded by $G\to Q$, agree on projection to $S$. Their
difference is a homomorphism $G\to Z(Q)$; perfectness makes it
trivial. Thus $K$ is preserved. Since $Q\cap Z=Z(Q)$, the
action extends to the central product $T=(T_0/K)Z$ by fixing
$Z$, and agrees with the given action on $U=QZ$.
In particular $u\in U$ acts on $T$ by its own conjugation.
For $T_L=(T_{0,L}/K)Z$ the numerical identities are
\[
 T/U\simeq D,\; [T_L:Z]=d[L:Z(G)],\;
 [X:Z]=[G:Z(G)] [X:U].
\]

\smallskip\noindent
Use \textup{Lemma~\ref{lv:fourier}} for this actual action. In its notation, choose a block $c$ of $T^\sharp=\mu\times T$ below the matrix mate of $B$ over the specified covered component block $b$ (take a simple $B$-module meeting $b$; its matrix mate contains it on the identity coset on restriction, so some such $c$ meets $b$), let $I$ be its inertia, and set $E=I/T^\sharp$.

The return on the primitive bimodule. In the given $Z$-sector, the underlying $T$-block of $c$
determines a unique block of $R$: undo the central amalgamation,
inflate in the trivial $K$-sector and use the unique block of
$C_p$. On $U$ the Fourier module is the sum of the
$T$-conjugates of the original restriction. Thus the parameter
$t$ of this regular block lies over a rational conjugate of the
specified component parameter, by
Bonnaf\'e--Dat--Rouquier, Lemma 7.

4~\cite{ref-8af432a8}.
The kernel of the dual map is a central torus, and root values are
unchanged. The dual centralizer of $t$ is connected, since the
regular group has connected centre. Its least containing Levi is
the centralizer of the connected centre of that centralizer.
The dual map sends the dual centralizer of $t$ onto the connected
centralizer in $\mathbf G^*$ of the image of $t$. Indeed, each of
these groups is generated by a maximal torus containing the element and
the root subgroups whose roots take value one at it.

The dual map sends
a maximal torus containing $t$ onto a maximal torus containing the
image of $t$, and each root subgroup onto the root subgroup of the
corresponding root. Since its kernel is central, Levi subgroups
correspond by full inverse image under the dual map. Thus the least
Levi containing the dual centralizer of $t$ is the full inverse image
of a rational conjugate of the least Levi containing
$C^\circ_{\mathbf G^*}(s)$. It is rational because $t$ is rational,
and it is proper by hypothesis.

Use its rational dual
$\widetilde{\mathbf L}$ for the groups above. The full-centralizer
Bonnaf\'e--Rouquier equivalence supplies a Morita bimodule between
the regular series and its Levi series. The left and right actions of
central elements agree on the variety. Taking the quotient by all
$z-1$, for $z\in C_pK$, gives the corresponding equivalence on
the quotients: the original functor and its inverse both preserve
the modules annihilated by this ideal. Adjoin the matching
characters of $Z$ and $\mu$.

Represent an element of $E$ by $P_\chi L_h$, let $\sigma$
be its geometric operator, and extend $\chi$ trivially on $C_p$.
Write $z_\chi$ for the rational dual central element for tensoring
ordinary characters by $\chi$. On each rational maximal torus of
the regular group or its Levi, tensoring multiplies the torus character
by the restriction of $\chi$. In either group it therefore multiplies
the parameter by $z_\chi$
(Digne--Michel, Proposition~13.30(i) and the proof of
Proposition~14.41 at 14.

50~\cite{ref-digne-michel-1991}).
Conjugation by $P_\chi$ on the algebra sends a translation $g$
to $\chi(\pi(g))g$. Over a splitting field of characteristic zero, as in
the proof of \textup{Theorem~\ref{lv:proper}}, it therefore takes the central
idempotent of a character $\psi$ to that of $\psi\chi^{-1}$. It takes
the series of a parameter $t$ to that of $z_\chi^{-1}t$. The geometric map
on idempotents sends $t$ to $(\sigma^*)^{-1}(t)$. Thus the
combined map on series idempotents sends $t$ to
\[
                     t'=z_\chi^{-1}(\sigma^*)^{-1}(t).
\]
The character is trivial on $C_p\times G$, and
$R/(C_p\times G)\simeq D$ has order prime to $p$.

Since
$\chi\mapsto z_\chi$ is multiplicative, the orders of $\chi$ and
$z_\chi$ are prime to $p$. Multiplication by the central element
$z_\chi^{-1}$ takes the modular series of $(\sigma^*)^{-1}(t)$ to that of
$t'$, since each is the union over rational $p$-elements commuting with
its mark. Since the block of the regular group is fixed,
$t'$ is rationally conjugate to $t$. Central translation preserves
the least Levi. The rational conjugator of marks therefore transports
their least dual Levis at the same time.

Apply the rational
transporter step in the proof of \textup{Theorem~\ref{lv:proper}} directly in
this connected-centre regular group. It gives an inner correction carrying
the image of the primal Levi and its series to the original pair.
Its inner stabilizer is exactly the Levi, since the full centralizer
of $t$ is contained there. A central $C_p$-factor can be
removed from each returning representative. These arguments use
Ruhstorfer, Lemma~2.10, Corollary~2.13 and Lemma~2.23~\cite{ref-3b9d172f},
and Kessar--Malle, \S2.2, $(\dagger)$~\cite{ref-ba9d4530}, which is
stated for every connected reductive group with connected centre.

Ruhstorfer excludes type $D_4$ in Section~4.2~\cite{ref-3b9d172f}.
The exclusion enters
through Ruhstorfer, Corollary~4.2~\cite{ref-3b9d172f}, whose proof uses
that the diagram automorphisms form a cyclic group. The calculation
above treats each element of $E$ separately and does not use that
corollary. Let $\sigma$ be the geometric automorphism of such an element.
By Ruhstorfer, Remark~2.12 and Corollary~2.13~\cite{ref-3b9d172f}, there is
a dual morphism $\sigma^*$ commuting with $F^*$, and $\sigma$
fixes the rational class of the primal Levi exactly when $\sigma^*$
fixes that of the dual Levi.

These statements hold in every type, as do
the other results cited here from Ruhstorfer, Section~2~\cite{ref-3b9d172f}. The argument
therefore includes $D_4(q)$, ${}^2D_4(q)$ and ${}^3D_4(q)$.

On the associated Deligne--Lusztig variety $gV\mapsto\pi(g)$
takes values in $\mathbf A^F$, with open and closed fibres.
Act by $\chi(v)$ on the summand indexed by $v$. Translation by
$(a,b^{-1})$ sends $v$ to $\pi(a)v\pi(b)^{-1}$, so conjugating
this translation gives the factor $\chi(\pi(a))\chi(\pi(b))^{-1}$.
First apply geometric transport by $\sigma$, then this multiplier,
then parabolic comparison on the image series. This gives an isomorphism for the simultaneous
action, by
Bonnaf\'e--Dat--Rouquier, Theorem 7.2~\cite{ref-8af432a8} and
Ruhstorfer, Theorems 2.

27--2.28~\cite{ref-3b9d172f}.
Cut by the fixed left block $c$. Invertibility of the series
bimodule selects a unique right primitive block $c'$; the
simultaneous isomorphism restricts to the resulting bimodule $M$.
Thus the group $J$ of all marked returns in $I$ satisfies
$I=T^\sharp J$, $J\cap T^\sharp=L^\sharp=\mu\times T_L$
and $J/L^\sharp=E$. Every $j\in J$ preserves the isomorphism
class of $M$.

\smallskip\noindent
The original $Z$ has the same action on both sides of $M$. \textup{Lemma~\ref{lv:fourier}} now gives a single block at central-index ratio at most $d^2/[G:L]$, with the same count, defect order and prescribed original central character.
For any rational Levi the defining-characteristic part of its order
is $q^{|\Phi_L^+|}$, by the order formula for rational points of
a connected reductive group. Equivalently, its rational Borel
unipotent radical is a Sylow $r$-subgroup of this order.

Deleting a terminal spin node of $D_n$ gives $A_{n-1}$.
The other maximal Levi subsystems have positive-root counts
$i(i-1)/2+(n-i)(n-i-1)$, $1\le i\le n-2$.
Their maximum, including the spin-node case, is $(n-1)(n-2)$
for $n\ge4$. Since $D_n$ has $n(n-1)$ positive roots,
\[
 d^2\le(q^2+q+1)^2<q^6\le q^{2n-2}\le [G:L]_r\le [G:L].
\]
At $q=2,n=4$ the three torus orders are $1,3,7$, so even
the largest squared cost is $49<64$. This proves strictness
for every stated form and field.
\end{proof}

The natural-component hypothesis specifies where the rational
semisimple parameter is defined. In rank at least four the exceptional
Schur multiplier outside the natural type-$D$ cover occurs at
$\Omega_8^+(2)$; its nonnatural sectors require a separate finite
block calculation, given in \textup{Proposition~\ref{soc:multipliers}}.
At $q=2$, $n=4$, $e=1$, the natural group $G=\Omega_8^+(2)$ is simple
and is included in \textup{Theorem~\ref{forms:thm:udef-orthogonal}}.
See Steinberg, \emph{Generators, relations and coverings of algebraic
groups, II}, pp.~527--528~\cite{ref-34ba27ac}.
\subsection{The two rational forms of \texorpdfstring{$E_6$}{E6}}

Let $\mathbf G$ be simply connected of type $E_6$ in characteristic $r$,
$q=r^f$, and $F=\operatorname{Fr}_q$ or
$F=\gamma\operatorname{Fr}_q$, where $\gamma$ is the pinned diagram
involution. Write $\epsilon=1,-1$, respectively, $U=\mathbf G^F$,
and $S=U/Z(U)$. Let $p\ne r$ be odd. Suppose $X/Z$ lies between
$S$ and $\operatorname{Aut}(S)$, $Z=Z(X)$ is a $p'$-group, and
the inverse image of $S$ is $N=QZ$ with natural perfect component
$Q=U/K$. Assume $p\nmid[X:N]$. Fix a block $B$ of $X$, including
its character on $Z$. Let $s$ be the rational semisimple $p'$-label
of a dominating $U$-block for a component block covered by $B$.

\begin{theorem}
If $C^\circ_{\mathbf G^*}(s)$ lies in a proper algebraic Levi, there
exist a finite group $Y$ and an individual block $b_Y$ with
\[
 k(b_Y)=k(B),\; |D_{b_Y}|=|D_B|,\;
 [Y:Z(Y)]<[X:Z].
\]
Both rational forms are included, even when the full dual centralizer
has a component returning to the chosen Levi.
\end{theorem}
\begin{proof}
We can pass to the inertia of the component block by Fong--Reynolds.
If the inertia is proper, its centre contains $Z$ and this already
gives the strict decrease. Assume henceforth that the block is stable.

\phantomsection Rational return and the individual block. We record the relative-one argument used below. For a semisimple
element $t$ with connected centralizer $C=C_{\mathbf H^*}(t)$ in a
reductive group, $\mathbf L^*=C_{\mathbf H^*}(Z^\circ(C))$ is the least Levi
containing $C$. Indeed $C$ contains a maximal torus, so its connected
centralizer is $Z^\circ(C)$, which contains the connected centre of
every such Levi. This construction commutes with rational conjugation,
automorphisms and central translation of $t$.

Rational Levi duality
first returns the primal Levi to its rational conjugacy class. A
rational conjugator from the transported parameter to $t$ then
normalizes the matched dual Levi. The corresponding rational relative
Weyl coset on the primal side corrects the return to the prescribed
Levi series. These steps use Ruhstorfer, Lemma~2.10, Corollary~2.13
and the rational normalizer argument in the proof of
Proposition~4.8~\cite{ref-3b9d172f}. For a determinant twist, the torus
calculation in the proof of \textup{Theorem~\ref{forms:thm:udef-orthogonal}},
applied to the regular embedding at $p\ge5$ below, gives the translated
series on the regular group and on its Levi.

Lang's theorem gives rational Levi-normalizer representatives. The
inner stabilizer of the labelled pair is the rational Levi itself:
a returning dual normalizer element can be corrected by a rational
Levi element into $C_{\mathbf H^*}(t)^{F^*}$, which lies in the Levi.

For this pair the top cohomology of the Deligne--Lusztig variety
gives a Morita equivalence on the whole series. The simultaneous
geometric action takes its parabolic to the transported parabolic.
Parabolic independence identifies the resulting bimodules even when
the parabolic is not rational. A primitive cut on the left has a unique
primitive mate on the right, and every return fixing the left block
preserves this cut bimodule up to isomorphism. These statements follow
from Ruhstorfer,
Lemma~2.23 and Theorems~2.27--2.28~\cite{ref-3b9d172f}. Here the hypothesis for the
Morita conclusion is the containment of both the connected and the
rational full centralizer in $\mathbf L^*$.

\phantomsection The prime three. The kernel of the simply connected cover of the adjoint dual has
order dividing three on geometric points. Above a $3'$-element $s$
there is exactly one $3'$-lift $\hat s$: take the prime-to-three
part of any lift. Uniqueness gives $F^*(\hat s)=\hat s$, including
for the twisted Frobenius. Every lift of an element commuting with $s$
therefore commutes with $\hat s$. Thus $C(s)$ is the image of
$C(\hat s)$, which is connected by Steinberg's centralizer theorem.
Use the preceding proper Levi directly on $U$.

Here $K=Z(U)$ since $Z(Q)\le Z$ has $3'$-order. Its order is
$(3,q-\epsilon)$. Each element $a\in K$ acts equally on the left
and right of the geometric bimodule and its inverse. Over
$k=\overline{\mathbb F}_3$ these inverse equivalences restrict to
the subcategories annihilated by every $a-1$. Equivalently, quotient
both bimodules by the common augmentation ideal. The selected
quotient block has a unique dominating block for a central
$3$-subgroup; the quotient equivalence therefore compares the
individual blocks on $U/K$ and $L/K$, where $L=\mathbf L^F$.
This argument is stable under inversion of $K$ by the graph map.
See also Eaton--Kessar--K\"ulshammer--Sambale, Lemma~2.7 and Proposition~4.1~\cite{ref-3b3bfbd0}.

Write $E=X/N$ as a subgroup of $\operatorname{Out}(S)$.
Steinberg's description gives $\operatorname{Out}(S)=\Delta\rtimes \Gamma$,
where $|\Delta|=(3,q-\epsilon)$, and the pinned field and diagram
group $\Gamma$ embeds in $\operatorname{Aut}(S)$ with trivial
intersection with the inner-diagonal group. In split type
$\Gamma=C_f\times C_2$, and in twisted type $\Gamma=C_{2f}$, with the $f$-th
power of prime-field Frobenius equal to the diagram involution.
See Broto--M{\o}ller--Oliver, Definition~3.3 and Theorem~3.4~\cite{ref-b846b46d}.
Since $E$ has $3'$-order, its projection onto $\Gamma$ identifies it
with the graph of a cocycle $c:E_0\to\Delta$, $E_0\le \Gamma$.

In additive notation set $v=|E_0|^{-1}\sum_{x\in E_0}c(x)$ in
$\Delta$. The cocycle law gives $c(x)=v-xv$. Choose a rational
adjoint element representing $v$ and conjugate the pinned copy of
$E_0$ by it. This gives a genuine $3'$-subgroup of automorphisms
inducing precisely $E$, also in its standard action on $U$.
On $F$-stable labelled Levis the defining Frobenius acts trivially,
so the finite field and diagram relations hold there as well.
The inverse image of $E$ in $\operatorname{Aut}(S)$ is exactly
$X/Z$, with inner kernel $N/Z=S$.

Thus all actual actions differ
from the displayed representatives by rational inner conjugations.
Products of lifts in the central extension $X$ enter the
transporter construction.

Perfection shows that the standard lift of each actual actor agrees
on $U/K$ with its action in $X$: their difference after projection
to $S$ is a homomorphism from $U$ to the central kernel. Stability of
the quotient block lifts to stability of its unique dominating block,
hence of its unique rational $p'$-series; for the action on series
see Taylor, Proposition~7.2~\cite{ref-8413fa14}. Adjoin
$Z$ with its given character to both sides. The rational returns
form a transporter $J$ with $X=NJ$ and $J\cap N=(L/K)Z$.

The individual bimodule is stable under simultaneous transport.
Apply \textup{Lemma~\ref{lv:fourier}} with $T=N$ and $d=1$. Then $\mu=1$
and $\mathcal H=X$. The component block is $X$-stable and $X$ fixes
the prescribed character of $Z$, so the block of $N$ covered by $B$
has inertia group $X$. Here $L^\sharp=T_L=J\cap N$, which contains $Z$.
The invariant bimodule gives a central $3'$-extension $Y$ of $J$,
defined by an extra scalar cocycle, and a block $b_Y$ of $Y$ in the
prescribed $Z$-character.

The algebras $kYb_Y$ and $kXB$ are Morita
equivalent, so $k(b_Y)=k(B)$ and $|D_{b_Y}|=|D_B|$. The
extra cocycle is inflated from $J/(J\cap N)$, so the lift of $Z$
is central and the new central index is at most $[J:Z]$.
Finally $[X:J]=[U:L]>1$.

\phantomsection The regular embedding at $p\ge5$. Take $\mathbf C=\mathbf G_m$, embed
$Z(\mathbf G)=\mu_3$ in $\mathbf C$, and set
\[
 \widetilde{\mathbf G}=(\mathbf G\times\mathbf C)/
       \{(z,z^{-1}):z\in \mu_3\}.
\]
This central product of group schemes is a regular embedding,
including when $r=3$. Its centre is $\mathbf C$. Identify its
quotient by $\mathbf G$ with $\mathbf C$ by cubing, and write
$\pi$ for the quotient map. The graph involution interchanges the
two minuscule central weights of $E_6$, hence inverts $\mu_3$.
Extend it by $c\mapsto c^{-1}$, and extend $\operatorname{Fr}_r$
by $c\mapsto c^r$. Both preserve the defining central subgroup and
commute.

In twisted type $(\operatorname{Fr}_r)^f=\gamma$ holds
on $\widetilde{\mathbf G}^F$ itself since
$\gamma\operatorname{Fr}_q=F$; in split type
$(\operatorname{Fr}_r)^f=1$. Every rational adjoint conjugation
lifts by Lang's theorem on $\mathbf C$, and different lifts induce
the same conjugation. Covariance of conjugation under the graph
and field maps gives their semidirect product relations. These are
the standard field, diagram and inner-diagonal generators and
relations on $S$, so restriction to $X/Z$ defines a group action
on the full finite envelope.

For the automorphism description see
Harper, \S2.1 and Lemma~2.1~\cite{ref-34791b51}.

On rational points $\pi$ maps onto $D=\mathbf C^F$ with
kernel $U$ by Lang's theorem. Its restriction to the centre is
cubing. Thus $D$ is cyclic of order $q-\epsilon$, and cubing
on its $p$-part is an automorphism. With $C_p=(\mathbf C^F)_p$
and $T_0=\pi^{-1}(D_{p'})$, this gives the equivariant splitting
$\widetilde{\mathbf G}^F=C_p\times T_0$. The same splitting holds
on every rational Levi that occurs here. As above, perfection verifies
the action on $U/K$; it also shows that $K$ is preserved.

Form
$T=(T_0/K)Z$ by identifying $Z(Q)=Q\cap Z$ as in $N$.
The actors fix this overlap as elements of $Z$. The resulting action
$X\to\operatorname{Aut}(T)$ extends conjugation on $N$ and is
inner conjugation by its own elements there. Put
\[
                   d=[T:N]=(q-\epsilon)_{p'}.
\]

Apply \textup{Lemma~\ref{lv:fourier}} to this action and the specified
block $B$. Choose a block $c$ of $T^\sharp=\mu\times T$ below the
matrix summand of $B$ and above the given component block, as in
the proof of \textup{Theorem~\ref{lv:proper}}. Since this summand lies in the
tautological $\mu$-sector, $c=e\otimes c_T$, where $e$ is the
idempotent of $k\mu$ for that sector and $c_T$ is a block of $T$.
To pass from a bimodule for $c_T$ and its Levi block to the blocks on
the products with $\mu$, let $\mu$ act on both sides through its
inclusion in $k^\times$.

Conjugation by a Fourier operator then twists
the two actions by the same character of $T/N$, pulled back to each of the two acting groups.
For $c_T$, remove the external character, inflate across $K$, and
restore the direct central $p$-factor, which has one block.
The resulting regular block has a rational $p'$-parameter
$\tilde s$ mapping to the original parameter up to rational
conjugacy by Bonnaf\'e--Dat--Rouquier, Lemma~7.4~\cite{ref-8af432a8}. The regular dual centralizer
is connected.

Its image is $C^\circ(s)$, as is seen on maximal tori
and on the root groups whose roots take value one. Consequently its
least Levi is proper.

Represent an element of the Fourier inertia by $P_\chi L_h$ with
$\chi\in(T/N)^\vee$ and geometric operator $\sigma$. Take the extension
of $\chi$ trivial on $C_p$. Write $z_\chi$ for the dual rational
central element for tensoring characters by $\chi$. Since $\chi$ has
order prime to $p$, so has $z_\chi$. As in the proof of
\textup{Theorem~\ref{lv:proper}}, conjugation by $P_\chi$ multiplies a translation
of degree $v$ by $\chi(v)$. Over a splitting field of characteristic
zero it therefore sends the central idempotent of a character $\psi$ to
that of $\psi\chi^{-1}$.

The operator $\sigma$ sends the mark
$\tilde s$ to $(\sigma^*)^{-1}(\tilde s)$. Hence the image series
idempotent has mark $z_\chi^{-1}(\sigma^*)^{-1}(\tilde s)$. The same formula
holds on the Levi by restriction of its quotient-torus map.
Stability of $c$ gives rational conjugacy to $\tilde s$. The
rational transporter step in the proof of \textup{Theorem~\ref{lv:proper}},
applied directly in the connected-centre group $\widetilde{\mathbf G}$,
therefore carries the image Levi and its rational series to the
original pair, as does the relative-one argument above.

A representative
of this element can be moved into $T_0$ by removing the central
$C_p$-factor.
On the Deligne--Lusztig variety the map $gV\mapsto\pi(g)$ has values in $D$.
After geometric transport, multiply the summand indexed by $v$
by $\chi(v)$. Translation by $(t,l^{-1})$ moves the fibre to
$\pi(t)v\pi(l)^{-1}$, hence acquires the factor
$\chi(\pi(t))\chi(\pi(l))^{-1}$ under conjugation. This gives
both shears before parabolic comparison on the image series.
Removing $C_p$ by its common augmentation,
cutting the trivial $K$-sector, and restoring the external character
preserve this simultaneous intertwiner.

Each return therefore fixes
the selected primitive mate. The actual multiplication in $X$ is
used by \textup{Lemma~\ref{lv:fourier}}, including the products of
section representatives in $N$.

For the index bound it suffices to keep only the external $Z$.
The Fourier inertia quotient has order at most $d[X:N]$. If
$\mathbf L=\widetilde{\mathbf L}\cap\mathbf G$, Lang's theorem
gives the full quotient $D$ on $\widetilde{\mathbf L}^F$ since
$\mathbf L$ is connected. Thus
$[T_L:Z]=d\,|L|/|Z(U)|$. The external $Z$ is central in the
Fourier group because all Fourier characters are trivial on $N$,
and it remains central after the tame scalar correction. The lemma
now gives a block $b_Y$ with the required equalities and
\[
 \frac{[Y:Z(Y)]}{[X:Z]}
 \ \le\ \frac{d^2}{[U:L]}
 \ \le\ \frac{(q+1)^2}{q^{16}}<1 .
\]
Indeed $E_6$ has $36$ positive roots and every proper Levi has
at most $20$, attained in type $D_5$, so the $r$-part of
$[U:L]$ is at least $q^{16}$ in both forms.
\end{proof}

\subsection{Character counts for regular torus parameters in type \texorpdfstring{$A$}{A}}
Put $R=\mathrm{GL}_n(q)$ or $\mathrm{GU}_n(q)$ and
$U=\mathrm{SL}_n(q)$ or $\mathrm{SU}_n(q)$, with sign
$\epsilon=1$ or $-1$ respectively. Assume the natural component
and the central extension hypotheses of \textup{Theorem~\ref{lv:proper}}.
The determinant of $R$ takes values in $C_{q-\epsilon}$.

\begin{corollary}\label{tor:direct}
At a regular semisimple parameter the covering block satisfies the
bound. If the eigenvalue orbits of the lift under
$\lambda\mapsto\lambda^{\epsilon q}$ have lengths $a_i$, its defect
order on a component with prime-to-$p$ centre, and on a tame cover, is
\[
       \frac{\prod_i (q^{a_i}-\epsilon^{a_i})_p}
            {(q-\epsilon)_p\gcd(n,q-\epsilon)_p}.
\]
\end{corollary}
\begin{proof}
The rational regular Levi in $R$ is a torus with one cyclic
factor of order $q^{a_i}-\epsilon^{a_i}$ per orbit. Its determinant
is onto. The determinant kernel removes $(q-\epsilon)_p$ and passing
to the named component removes the scalar subgroup of order
$\gcd(n,q-\epsilon)_p$.

In the comparison group of
\textup{Theorem~\ref{lv:proper}} the toral part is enlarged only by groups
of order prime to $p$ and by the prescribed central factors.
In the construction of \textup{Lemma~\ref{lv:fourier}},
$L^\sharp=J\cap T^\sharp=\mu\times T_L$ is abelian and normal in $J$.
Its index is prime to $p$, since $J/L^\sharp$ embeds in
$\mathcal H/T^\sharp$ of order $d[X:N]$. In the central scalar
extension of $J$ the inverse image of $L^\sharp$ is nilpotent,
as its commutator subgroup is central. Its unique Sylow $p$-subgroup
maps isomorphically onto $(T_L)_p$ since both $\mu$ and the scalar
kernel have order prime to $p$.

This subgroup is characteristic in
that inverse image and is therefore normal and Sylow in the extension.
The quotient used for the index bound in \textup{Theorem~\ref{lv:proper}}
removes a normal $p'$-subgroup. If an external copy of $Z$ is then
adjoined, it also has order prime to $p$. The resulting group has
a normal Sylow $p$-subgroup of the order computed above, contained
in every defect group.
The comparison group is $p$-solvable, so its individual block
satisfies the bound by the coprime $k(GV)$ theorem and the
$p$-solvable block reduction.

The comparison preserves both the
ordinary count and the defect order.
\end{proof}
We first give the count for a diagonal rational torus in the component itself. Let $C_{q-\epsilon}$ be the scalar group of $R$. Choose $n$ distinct $p'$-order linear characters of this cyclic group and write $\Lambda$ for their set. Their external product, restricted to
\[
 T_U=\{(x_1,\ldots,x_n)\in C_{q-\epsilon}^{\,n}:\ \prod_i x_i=1\},
\]
is a torus character $\theta$. For the unitary group choose an orthonormal basis by rescaling each
orthogonal basis vector, using surjectivity of the norm $\mathbb F_{q^2}^\times\to\mathbb F_q^\times$.

The dual diagonal torus then has the same rational type. Let $s$ be the projective semisimple class specified by $\theta$, and set
\[
 m=(q-\epsilon)_p,\;
 A=\{\lambda\in\Irr(C_{q-\epsilon}):\lambda\Lambda=\Lambda\},
 \; a=|A|.
\]

\begin{theorem}\label{reg:thm:count}
Suppose $m>1$ and $K\le Z(U)$, with $\theta|_K=1$. The modular series idempotent $e_s^U$ is a single block. Its block on $U/K$ has
\[
 |D|=\frac{m^{n-1}}{c},\;
 k(B)=\frac{1}{a c}\sum_{h\mid a}J_2(h)\,m^{\,n/h-1},
 \]
where $c=|K_p|$ and
\[
             J_2(h)=h^2\prod_{\substack{\ell\mid h\\ \ell\ {\rm prime}}}
                                      (1-\ell^{-2}).
\]
This statement allows every central quotient satisfying the indicated character condition.
\end{theorem}
\begin{proof}
The connected centralizer of $s$ is the diagonal torus. A rational permutation fixes $\theta$ exactly when it carries all the ordered characters to their common translate. Distinctness makes the permutation unique for each translation.

All permutations in question have rational representatives in $U$: correct a permutation matrix by a diagonal scalar on one coordinate to make its determinant one. These representatives are unitary in the chosen basis in the unitary case. Hence the marked normalizer $N_s=N_U(T_U,\theta)$, understood as the stabilizer of the labelled algebraic torus, satisfies $N_s/T_U=A$. Here and below this definition uses the algebraic torus if distinct rational tori have the same point group.

The translator is cyclic, of $p'$-order because all character ratios have $p'$-order, and acts freely on $\Lambda$. In particular $a\mid n$.

Let $\mathbf T$ be the labelled algebraic torus with
$\mathbf T^F=T_U$. Its dual is $C^\circ(s)$, so $C(s)$ normalizes
$\mathbf T^*$. Write $e_\theta$ for the torus block idempotent of
$\theta$. The characters in this block are the products of $\theta$
with the $p$-power order characters of $T_U$. Thus $\theta$ is its
unique character of order prime to $p$, and the stabilizer of
$e_\theta$ in $N_U(\mathbf T)$ is exactly $N_s$.
The quotient $N_s/T_U=A$ is cyclic of order prime to $p$.
Let $\mathbf V$ be the unipotent radical of a Borel subgroup with
torus $\mathbf T$.

By Ruhstorfer, \S1.5, before Theorem~1.1~\cite{ref-dbc95cd1},
for this cyclic quotient the bimodule
$H_c^{\dim Y_{\mathbf V}}(Y_{\mathbf V},k)e_\theta$ extends as required in
Ruhstorfer, Assumption~2.25~\cite{ref-3b9d172f}. By Ruhstorfer,
Theorem~2.26~\cite{ref-3b9d172f}, the bimodule
$H_c^{\dim Y_{\mathbf V}}(Y_{\mathbf V},\mathcal O)e_\theta$ extends on the
right to $N_s$, and the extension gives a Morita equivalence between
the series algebra on $U$ and $\mathcal O N_s e_\theta$.
On the variety the left and right translations by each
$z\in Z(U)\le T_U$ agree. The extension restricts on the right to the
original action of $T_U$, so they also agree on the extended bimodule,
and the two Morita tensor identities pass to the common quotient by
$K$ as in the proof of \textup{Theorem~\ref{lv:proper}}.

The invariant linear character $\theta$ of $T_U$ extends to $N_s$ because its quotient is cyclic. One may choose a value on a generator lift whose $a$-th power is the value of $\theta$ on the $a$-th power of that lift. Twisting by this extension takes the marked sector on $(T_U)_{p'}$ to the trivial sector and preserves the trivial action on $K$. Factoring out $(T_U)_{p'}K$ leaves
\[
 D\rtimes A,\; D=\ker\big((C_m)^n\xrightarrow{\ \prod\ } C_m\big)/K_p
\]
by Schur--Zassenhaus. This gives the modular block algebra comparison for the entire sector.

For $H\le A$ of order $h$, the $H$-fixed tuples are constant on their $n/h$ coordinate orbits. Their product map is onto, since raising to the $h$-th power is invertible on $C_m$. Taking $H$-invariants is exact on the abelian $p$-groups here by coprimeness, and $K_p$ is pointwise fixed. Consequently $|D^H|=m^{n/h-1}/c$. Every nonidentity subgroup has strictly fewer fixed elements than $|D|$, so $D$ is self-centralizing in $D\rtimes A$. Every block has full defect since $D$ is normal Sylow.

The images of its primitive block idempotents under the Brauer map at $D$ are orthogonal nonzero idempotents in the local algebra $kD$. Hence there is just one block. The same argument with $K=1$ gives uniqueness upstairs.

Each $\eta\in\Irr(D)$ extends to its split inertia group. Ordinary Clifford theory counts $k(D\rtimes A)$ by summing $|A_\eta|$ over its orbits. Counting the commuting pairs of elements of the abelian group $A$ in the stabilizers rewrites this as $a^{-1}\sum_{u,v\in A}|\Irr(D)^{\langle u,v\rangle}|$. For $H=\langle u,v\rangle$ the number in the sum equals $|D^H|$, by $D=C_D(H)\times[D,H]$. The cyclic subgroup of order $h$ has $J_2(h)$ ordered generating pairs. This proves both formulas.
\end{proof}

\begin{theorem}[Arbitrary rational torus]\label{reg:thm:torus}
Let $\Lambda$ be the distinct eigenvalues of a regular rational semisimple $p'$-element in the dual of $R$. Put $u=\epsilon q$, let $F$ permute $\Lambda$ by $\lambda\mapsto\lambda^u$, and let $A$ be the group of rational scalar translations preserving $\Lambda$. Let $\theta$ be the corresponding $p'$-character of the special torus and assume $\theta|_K=1$. For each $H\le A$ set
\[
 f(H)=\frac{\displaystyle\prod_{\mathcal O\in F\backslash(\Lambda/H)}
                    |u^{|\mathcal O|}-1|_p}
                 {(q-\epsilon)_p\,|K_p|}.
\]
Here $\mathcal O$ runs over the orbits of the induced permutation on the set of $H$-orbits, and $|x|_p$ denotes the $p$-part of the absolute value of the integer $x$.

Let $C$ be the largest subgroup with $f(C)=f(1)$, and $\pi:A\to A/C$. The modular series on $U/K$ has $|C|$ blocks. Each has defect order $f(1)$ and ordinary count
\[
 k(B)=\frac{1}{|A/C|}\sum_{H'\le A/C} J_2(|H'|)\,f\bigl(\pi^{-1}H'\bigr).
\]
\end{theorem}
\begin{proof}
On the geometric eigenlines the regular rational torus has $p$-part given by the functions $x:\Lambda\to\mu_{p^\infty}$ with $x_{F\lambda}=x_\lambda^{u}$. A scalar translation arising from the rational projective centralizer is rational itself. Indeed the return of a rational lift is its product by a scalar, which must then be fixed by the dual Frobenius.

Conversely a rational scalar preserving the multiset permutes the lines compatibly with Frobenius, and rational Levi duality gives the returning permutation on the primal torus. Lang's theorem lifts its rational Weyl coset; the surjectivity of the determinant on the regular torus permits a representative in the special group. Thus the marked normalizer quotient is exactly $A$. It is cyclic of $p'$-order as before.

An $H$-invariant torus element is a function on $\Lambda/H$. On a Frobenius orbit of length $j$, its value is determined by one root of unity satisfying $x^{u^j-1}=1$. This gives the numerator of $f(H)$. The determinant of the rational torus maps onto $C_{q-\epsilon}$, and $H$ acts trivially on this target. Taking the determinant kernel on $p$-parts therefore divides the fixed order by $(q-\epsilon)_p$, since taking $H$-invariants is exact. Quotienting by the fixed central $K_p$ divides it by $|K_p|$ for the same reason. Thus $f(H)=|D^H|$ for the Sylow $p$-subgroup $D$ of the quotient special torus.

For the rational algebraic special torus $\mathbf T$, the distinct
eigenvalues of the matrix parameter give $C^\circ(s)=\mathbf T^*$
for its projective image $s$. The full centralizer normalizes this
torus. The marked normalizer quotient computed above is cyclic of
$p'$-order, so the equivalence used in \textup{Theorem~\ref{reg:thm:count}}
applies. The common quotient by $K$ and the extension of $\theta$
give a Morita equivalence of the whole quotient series algebra
with $k[D\rtimes A]$. The subgroup $C$ is the kernel of the action on $D$, hence is central in this semidirect product.

Each linear character of $C$ extends to the cyclic $A$ and inflates to $D\rtimes A$. Twisting and factoring by $C$ therefore identify every $C$-sector with the group algebra of $D\rtimes(A/C)$, including when $A\to A/C$ is nonsplit. This group has a unique block by the normal Sylow argument above. Its commuting-pair count gives the displayed formula. The argument also allows $D=1$.
\end{proof}

\phantomsection Two blocks from a nonsplit torus. In $\mathrm{PSL}_4(13)$ at $p=3$, take $\Lambda=\mu_8\setminus\mu_4$. Its product is one and the associated mark is trivial on the centre. The two Frobenius orbits have length two, and $\lambda^{13}=-\lambda$ on this set. Thus $A=\mu_4$ and the subgroup of order two acts as Frobenius on both orbits. The fixed orders at subgroups of orders $1,2,4$ are $3,3,1$, respectively. There are two blocks, each with three ordinary characters and defect order three. The order-four group of scalar translations has an effective quotient of order two in this example.

\phantomsection A block of $\mathrm{PSL}_{12}(49)$. Take $p=3$ and $\Lambda=\mu_{16}\setminus\mu_4$ in the character group of $C_{48}$. Its product is trivial, since both even-order cyclic subgroups have the same product of their elements. Thus $\theta$ kills the whole centre of $U$. Its translation stabilizer is $\mu_4$, acting by three cycles of length four on the twelve labels. Here $c=m=3$. On $D$, the fixed orders for the subgroups of orders $1,2,4$ are $3^{10},3^4,3$. The single projective block has
\[
 |D|=59\,049,\; k(B)=(59\,049+3\cdot81+12\cdot3)/4=14\,832.
\]
The field and graph maps also preserve the set of labels. \textup{Corollary~\ref{tor:direct}} bounds each block in the allowed outer extensions by $59\,049$.

\phantomsection A determinant of order divisible by the block characteristic. Take $p=3$, $U=\mathrm{SL}_6(49)$, and the projective image of $\operatorname{diag}(I_3,-I_3)$ as semisimple parameter. Multiplication by $-1$ interchanges its two eigenspaces up to conjugacy, giving a genuine disconnected projective centralizer. The regular determinant has order $48$; its subgroup of order three is killed by the sixth power map. In particular the scalar subgroup does not provide a section for the determinant $3$-part.

The two three-dimensional eigenspaces give a regular Levi of type $\mathrm{GL}_3(49)^2$, whose index has defining-characteristic part $49^9$. Here the determinant group has $3'$-part $d=(48)_{3'}=16$ and $h=|Z(U)|_{3'}=2$. \textup{Theorem~\ref{lv:proper}} gives central-index ratio at most $4/49^9$ for each specified block in this family, including prime-to-three field and graph returns.
\subsection{Exact field-extension counts for a family in dimension six}
Let $r$ be an odd prime power prime to three and $q=r^h$, where
$3\nmid h$ and $q\equiv1\bmod12$.

Let $e$ be the order
of $r$ modulo three, so $e\in\{1,2\}$ divides $h$, and
let $U=\mathrm{SL}_6(q)$, $S=U/Z(U)$. Write $F_r$ for the
field map of order $h$ and $X=S\rtimes\langle F_r\rangle$. Take
$p=3$ and $m=(q-1)_3$. In the regular dual
group take $t=\operatorname{diag}(I_5,-1)$, and let $s$ be its
projective image. The unequal eigenspace dimensions force the
centralizer of $s$ in the algebraic projective group to be the
connected Levi of type $(5,1)$: a scalar preserving the labelled
spectrum must fix the eigenvalue of multiplicity five.

On the primal side take the standard rational parabolic, with Levi
\[
  L=S(\mathrm{GL}_5(q)\times\mathrm{GL}_1(q))
     =\{(A,\det(A)^{-1}):A\in\mathrm{GL}_5(q)\}.
\]
The central dual label restricts on $L$ to the quadratic determinant
character $\eta$. Take the block $\eta B_0(L)$. This is a specific
primitive block. Its Bonnaf\'e--Rouquier mate on $U$ and its image
on $S$ are also specific blocks. To justify passage to $S$,
write $Z(U)=\langle \zeta^{(q-1)/6} I_6\rangle$ for a generator
$\zeta$ of $\mathbb F_q^{\times}$. Since $q\equiv1\bmod12$,
its image in the last coordinate is a square, so $\eta$ kills
$Z(U)$.

The central
involution acts trivially in this sector, and quotienting by the
central subgroup of order three gives the unique dominated block.

Here the standard parabolic and its unipotent radical are themselves
$F_r$-stable. The Deligne--Lusztig comparison for this rational
parabolic is the Harish--Chandra bimodule, a summand of the permutation
module on cosets of the rational unipotent radical. On both groups
the selected summands are stable, and the field group acts on
this bimodule by its permutation action. The two central scalar actions agree
on it. The inverse equivalence therefore descends with it modulo
$Z(U)$, and the two functors extend to the semidirect products by
applying each field map on both tensor factors.

This identifies the
individual covering blocks, with their ordinary counts and defect
orders. This step uses the connected full centralizer above and the
proper-Levi Morita theorem
of Bonnaf\'e--Dat--Rouquier~\cite{ref-8af432a8}.
The index of the Levi is $[U:L]=q^5(q^6-1)/(q-1)$.

Here are the counts on the Levi. Write
$\mathcal P(x)=\prod_{i\ge1}(1-x^i)^{-1}$. By the
Fong--Srinivasan
parametrization~\cite{ref-7f75bdb7} of the principal block for $q\equiv1\bmod3$,
its labels on $\mathrm{GL}_5(q)$ are partitions on the
$q$-orbits of eigenvalues of $3$-power order, of total
weighted size five. The $m$-th roots are rational. The roots
of order $3m$ give $2m/3$ orbits of length three, and larger
orders have degree at least nine. The ordinary count is
\[
 K(m)=[x^5]\mathcal P(x)^m\mathcal P(x^3)^{2m/3}.
\]
Twisting by a determinant character of order $m$ cycles the three
central $C_3$-characters, since the scalar determinant is a fifth
power on $\mathrm{GL}_5$.

All principal-block labels are trivial
on the central involution. The quotient block consequently has
$K(m)/3$ characters; twisting by $\eta$ gives the selected
block on $L/Z(U)$ with the same count.

It is enough to treat the principal block before twisting by
$\eta$, since this $F_r$-invariant character extends with value
one on the field group. Put $N=L/Z(U)$, $J=\langle F_r^e\rangle$,
$H_0=N\rtimes J$, $H=N\rtimes\langle F_r\rangle$.
Since $q=(r^e)^{h/e}$ with $3\nmid h/e$, one has
$(r^e-1)_3=m$. The subgroup $J$ centralizes the image $P$
of the monomial Sylow $3$-subgroup of $L$, and $P$ is a
Sylow subgroup of $H$. It also fixes every lower ordinary label.
Indeed $r^e$ has $3$-power order modulo $3m$, and raising it to
the power $h/e$ gives $q$. Since $3\nmid h/e$, the two residues
generate the same cyclic subgroup.

There are exactly $|J|$ blocks of $H_0$ over the lower principal
block, the twists of the principal block by the characters of $J$.
Indeed the restrictions of these linear twists to $C_{H_0}(P)$
are all distinct because $J\le C_{H_0}(P)$. The quotient
$C_{H_0}(P)/Z(P)$ has order prime to three, so these characters
give distinct local blocks there, invariant under $N_{H_0}(P)$.
Their global blocks are distinct by Brauer's first main theorem.
They exhaust the covers: a sum of covering idempotents over a twist
orbit is fixed by the quotient twists, hence is a central idempotent
of the lower group algebra.

Every lower label extends across the
cyclic quotient $J$; twisting cycles all its extensions and all
these covering blocks regularly. Each covering block therefore
contains exactly one extension per lower label. Each block is
$H$-stable since its twist extends to the full cyclic field group.
The bijection by restriction is equivariant for the remaining action.
When $e=1$ this proves that each of the $h$ individual covers
has $k(B)=K(m)/3$.

Now suppose $e=2$. The map $F_r$ acts by inversion
on the rational $m$-th roots. It pairs off the degree-three orbits
as well since $r\notin\langle q\rangle\bmod 3m$, already modulo
three. An invariant label has no degree-three part since two equal
nonempty partitions there would have weight at least six.
Its count is therefore
\[
 F(m)=[x^5]\mathcal P(x)\mathcal P(x^2)^{(m-1)/2}
       =(m^2+16m+39)/8 .
\]
Every invariant label has trivial
central $C_3$-character, and $\eta$ itself is invariant.
There is a moved label in the quotient block: the semisimple label
with eigenvalues $1$ twice and a primitive cube root $\omega$
three times, with trivial unipotent character, has determinant one and
is exchanged with its inverse.

In each intermediate block the unique
extension of this character is therefore moved. Its induction to $H$
is irreducible and fixed by the sign character of the index-two
quotient. That character's block is therefore fixed by this twist.
The quotient twists are transitive on the covering blocks: the
sum of the idempotents of one twist orbit would otherwise be a
nontrivial idempotent of that intermediate block. Hence it has one
cover in $H$.
Each fixed label has two extensions across the cyclic quotient and
the remaining labels occur in pairs.

There are $h/2$ covering
blocks in $X$, one per intermediate block. Each has
\[
       k(B)=K(m)/6+3F(m)/2 .
\]

In both cases a Sylow $3$-subgroup of $L$ is $C_m^5\rtimes C_3$,
where a three-cycle acts on the first three coordinates. The scalar
quotient by $C_3$ leaves defect order $m^5$ and a nontrivial
commutator supported on the first three coordinates. The outer
index prime to three preserves that defect order. The polynomials $K(m)$
and $F(m)$ have nonnegative coefficients and degree at most five.
For $K$, expand the product using
$[x^j](1-x)^{-m}=\binom{m+j-1}{j}$; also
$K=[x^5]\mathcal P(x)^m+(2m/3)[x^2]\mathcal P(x)^m$.

The ratios of both count formulas to $m^5$ therefore decrease
for $m\ge3$. At $m=3$, $K=108+2\cdot9=126$, $F=12$.
The resulting bounds are $39/243$ for the inversion case and
$42/243$ in the other case. The counts $39$ and $42$ are
attained at $r=5$ and $r=7$, respectively, with $h=2$.
\subsection{A projective parameter with no field-stable scalar lift}
There are also field-stable projective parameters for which multiplying
the regular parameter by any rational scalar still leaves its rational
class moved. We give a direct bound for the actual covering blocks
in one such family.

Take $p=3$. Let $r\equiv29\bmod60$ be a prime power,
$q=r^2$, $m=(q-1)_3$, $R=\mathrm{GL}_{12}(q)$, $U=\mathrm{SL}_{12}(q)$
and $X=(U/Z(U))\rtimes\langle F_r\rangle$. Take $i,a$ of
orders four and five in $\mathbb F_q^\times$, respectively, and put
$b=i^{-1}a^{-1}$. In the dual of $R$, take the semisimple $3'$-element $t$ with
eigenvalues $a,-a,b,-b$, each with multiplicity three. Take the
block $c$ for which all four factors of the connected centralizer
$\mathrm{GL}_3(q)^4$ carry their principal unipotent blocks.

The scalar stabilizer of the multiset is $\{1,-1\}$. Indeed the
two sign pairs have ratio $b/a$ of order twenty, so multiplying
by this ratio cannot exchange them both. The field map returns
the multiset multiplied by $i$: $a^r=a^{-1}=ib$ and
$b^r=i^{-1}a=-ia$. If $xt$ for $x\in\mathbb F_q^\times$
had stable rational class, then $x^{r-1}i\in\{1,-1\}$.
Taking norm to $\mathbb F_r$ gives $-1=1$, since $i$ is
rational over $\mathbb F_r$. Thus the return really involves a
scalar twist.

The determinant of $t$ is $(a^2b^2)^3=-1$.
The resulting quadratic central character is trivial on the
central subgroup of order four of $U$, since $8\mid q-1$.
All blocks of $U$ under $c$ therefore admit projection to
$U/Z(U)$: the remaining central subgroup has order three.

There is exactly one block $d$ of $U$ below $c$. To see this,
decorate just the $a$-eigenspace by Steinberg and the other three
by the trivial unipotent character, with no further $3$-part in
the semisimple label. This gives a character in $c$. Every nontrivial
$3$-power determinant twist changes its full semisimple series,
and the only possible nontrivial $3'$-selftwist swaps the
distinguished slot with the $-a$-slot. Hence this character has
no nontrivial determinant selftwist and restricts irreducibly to
$U$.

Its $U$-block is $R$-invariant. The blocks below $c$
form a single $R$-orbit, proving uniqueness. Since $F_r(c)$
is a determinant twist of $c$, this individual block and its
dominated block on $U/Z(U)$ are field-stable.

The primary parametrization from the preceding section gives
\[
 T(m)=[x^3]\mathcal P(x)^m+2m/3,\;
 k(c)=T(m)^4,\; \delta(c)=(3m^3)^4 .
\]
The defect formula follows either from the type-$A$ block defect
groups or from the proper-Levi equivalence and the Sylow subgroups
on the four principal factors. Every $\theta\in\Irr(d)$ lies
below a member of $\Irr(c)$.
In fact one may first take any ordinary character above $\theta$.
On the preimage of the Sylow $3$-subgroup of $R/U$, the
underlying orbit of $U$-blocks has a unique covering block, by
the normal-block theorem for $3$-group quotients and passage to
inertia.

Its $R$-orbit is fixed by specifying the orbit of $d$.
Over this orbit the remaining quotient is cyclic of order prime
to three. Its linear twists are transitive on the covering blocks:
their orbit sum is an invariant idempotent in the intermediate
group algebra whose nonzero primitive summands form the whole
chosen orbit. Twisting to $c$ does not change restriction to $U$.

For each $\chi\in\Irr(c)$, cyclic Clifford theory gives
multiplicity-free restriction to $U$, with as many constituents
as there are determinant characters fixing $\chi$. Indeed a
constituent extends to its cyclic inertia quotient, and
$\langle\chi|_U,\chi|_U\rangle$ counts the fixing twists.
A fixing twist is trivial on scalar matrices, hence its order
divides twelve. Its prime-to-three part must stabilize the
semisimple $3'$-label and has order at most two. Thus there are
at most six constituents.

The $m$ determinant twists of
$3$-power order fix the integral block idempotent by reduction,
and partition its ordinary characters into orbits of size at
least $m/3$. Each orbit gives just one restriction. Consequently
\[
       k(d)\le(18/m)\,T(m)^4,\;
       \delta(d)\ge (3m^3)^4/m .
\]
The defect inequality uses intersection with $U$, whose index
has $3$-part $m$. Passing to the central quotient keeps at
most this many characters and divides the defect order by three.
Passing to $X$ preserves the defect order and costs at most a
factor two in the count, including when the lower block is moved.

For every individual upper block above any of these dominated
blocks it follows that
\[
 \frac{k(B)}{\delta(B)}
 \ \le\ 108\left(\frac{T(m)}{3m^3}\right)^4
 \ \le\ 108\left(\frac{24}{81}\right)^4 <1 .
\]
For the second inequality expand
$T(m)=m+m^2+\binom{m+2}{3}+2m/3$; its ratio to $m^3$
decreases for $m\ge3$. This comparison needs no choice of a
field-stable regular lift or of a labelwise extension to the
disconnected projective centralizer.

One can count the unique projective lower block $\bar d$ exactly.
Write $T=T(m)$. The determinant twists preserving $c$ form
$C_{2m}$: all $3$-power twists preserve it, the order-two twist
exchanges the two entries in each sign pair, preserving their four principal blocks,
and the scalar stabilizer excludes all other $3'$-twists.
An orbit of labels under this group with stabilizer of order $j$
has $2m/j$ members and gives $j$ distinct constituents of the
restriction.

Distinct orbits give disjoint sets: by Frobenius
reciprocity a shared constituent forces a determinant twist,
which must then stabilize $c$. To count after removing the
central $C_3$ of $U$, retain the labels trivial there.
Thus $k(\bar d)$ is the sum of the squared stabilizer orders
over these labels divided by $2m$.

Here is the central-character calculation on a single $\mathrm{GL}_3$
factor. Let $\xi$ be a complex primitive cube root of unity.
Index the $3m$-th roots by exponents relative to a generator.
The scalar character on the central $C_3$ is the residue modulo
three of the exponent of the dual determinant in $\mu_m$.
The $m$ rational roots have equally many of each residue, giving
the trace of this central element on rational decorations as
\[
 [x^3]\left(\prod_{j=0}^2\mathcal P(\xi^j x)\right)^{m/3}
  =4m/3.
\]
Indeed the inner product of the three series has constant term
one, vanishing coefficients in degrees one and two, and coefficient
four in degree three.

For an orbit of degree three represented by
a primitive $3m$-th root of exponent $v$, the determinant in
$\mu_m$ has exponent $v(1+q+q^2)/3\equiv v\bmod3$.
There are $m/3$ such orbits in each nonzero residue. Their trace
is $-m/3$, giving total trace $m$ on the $T$ labels. The
inverse central element has the same trace. The other, $3'$-part
of the semisimple parameter contributes no character on $C_3$.

Among these labels, multiplication by a primitive cube root fixes
exactly $m$. There are $m/3$ rational triples forming cosets
of $\mu_3$, all with determinant a cube, and the $2m/3$
degree-three orbits, each of which is already a coset of $\mu_3$.
All partitions in these decorations have size one. Thus the fixed
labels have $m/3$ of each residue. The order-two twist exchanges
the two entries in each sign pair without changing their $3$-parts.
Filtering four independent entries to total residue zero shows
that the full neutral set has size $(T^4+2m^4)/3$.

Its subsets
fixed by the order-two subgroup, by the order-three subgroup, or
by both have sizes $(T^2+2m^2)/3$, $m^4/3$, and $m^2/3$,
respectively. For the first of these the two repeated pairs
have total residue $2(w_1+w_2)$.
The squared stabilizer weight is
$(1+3\mathbf1_{C_2})(1+8\mathbf1_{C_3})$, where each indicator
records fixation by the given subgroup. It follows that
\[
 k(\bar d)=\frac{T^4+3T^2+10m^4+30m^2}{6m}.
\]
The defect order of each covering block is exactly
$(3m^3)^4/(3m)$. The full dual centralizer of $t$ is the split Levi $\mathrm{GL}_3^4$.

Thus Ruhstorfer, Theorem~2.28~\cite{ref-3b9d172f}, gives the splendid
Levi equivalence. By Bonnaf\'e--Dat--Rouquier, Theorem~7.7~\cite{ref-8af432a8},
the four monomial Sylow factors in $R$ form a defect group of $c$. Its determinant surjects onto
$\mu_m$ by one diagonal entry; intersection with $U$ and
projection give the stated order. At $r=29$ this gives
$k(\bar d)=18{,}588$ and $\delta(B)=4{,}782{,}969$.
For the exact field count let $y$ be the field action corrected by
the scalar $i^{-1}$ to return $t$.

Correcting a determinant twist
does not change its action on restrictions to $U$. On the four slots
$y$ induces a four-cycle, whose square exchanges the two entries in each sign pair.
It acts on the primary decorations by $F_r$. For $g\in C_{2m}$,
the action of $gy$ on the slots is this cycle or its inverse;
on each entry it is the same transformation
$T_w:\theta\mapsto w F_r(\theta)$, where $w\in\mu_m$ twists
the eigenvalues. Its square is the identity on decorations:
$m\mid r+1$ and $F_r^2=F_q$ acts trivially on the orbit labels.

Hence a fixed tuple is determined by one arbitrary label and has
alternating entries $\theta,T_w\theta,\theta,T_w\theta$ around
the cycle. It always lies in the neutral sector: the two different
entries have opposite central residues, as a determinant twist in
dimension three adds zero to this residue. Every such tuple is fixed
by the sign twist. Averaging the number $T$ of fixed tuples over
the coset $C_{2m}y$ gives precisely $T$ field-stable determinant
orbits. Indeed each stable orbit contributes its size times its
stabilizer order to the numerator.

An orbit with twist stabilizer $j$ yields a transitive set of $j$
constituents under the cyclic diagonal action $R/U$. For a field-stable
orbit at least one of these constituents is fixed by the field.
This follows from
Cabanes--Sp\"ath, Theorem~4.1~\cite{ref-d21d3351}:
choose the constituent whose stabilizer in the diagonal and field group
is the product of its diagonal and field stabilizers. A diagonal element
times the field return fixes that constituent, so the field return
itself fixes it.

All these constituents are trivial on $Z(U)$ in
the selected sector. Taking a fixed constituent as origin, the field
acts on the cyclic transitive quotient by the $r$-power map.
There are $\gcd(j,r-1)=2$ fixed constituents, since $j$ is even,
$j\mid6$, and $r\equiv-1\bmod3$. The number of fixed labels of
$\bar d$ is therefore $2T$. Since $k(\bar d)>2T$ for $m\ge3$
(already $T^4/(6m)>2T$), the same moved-label argument as for
dimension six proves that the upper cover is unique and gives
\[
                 k(B)=\frac{k(\bar d)+6T}{2}.
\]
At $r=29$ this specified block of the almost simple group has
exactly $9{,}366$ ordinary characters.

\section{Alternating, sporadic and defining-characteristic socles}\label{sec:other}

Let $S$ be nonabelian simple, $S\leq J\leq\Aut(S)$, and
$p\nmid[J:S]$. Let $X$ be a finite central extension of $J$
with kernel $Z$ of order prime to $p$. Write $B$ for the chosen
$p$-block of $X$, $D$ for one of its defect groups, and
$k(B)=|\Irr(B)|$. A splitting $p$-modular system is understood,
with complete valuation ring and algebraically closed residue field.

\begin{lemma}\label{soc:sector}
Let $N$ be the inverse image of $S$, and put $L=N'$. Then
$N=LZ$, $L$ is perfect, and $L/Z(L)=S$. In the central
character $\lambda\in\Irr(Z)$ of $B$, the blocks of $N$
correspond to the blocks of $L$ above $\lambda|_{L\cap Z}$,
with the same ordinary degrees and defect groups. A covered block of
$L$ has defect group $D$, up to conjugacy. In addition,
\[
                         k(B)\leq k(J)\leq[J:S]k(S).
\]
\end{lemma}
\begin{proof}
Since $S$ is perfect, $N=N'Z$, whence $L=L'$; the image of
$Z(L)$ is central in $S$, giving $Z(L)=Z\cap L$.
The central idempotent $e_\lambda$ is integral.

Multiplication by
$e_\lambda$ takes the indicated summand of the group algebra of
$L$ isomorphically to that of $N$: it is surjective and both
orders have rank $|L:Z(L)|$. This is also the ordinary bijection
obtained by prescribing the scalar action of $Z$. The
normal-subgroup defect intersection theorem identifies the lower
defect with $D\cap L=D$, since $p\nmid[X:L]$.

A section over $J$ identifies the ordinary $\lambda$-algebra of
$X$ with a twisted group algebra of $J$. Conjugation by its
homogeneous units determines the coefficients of a central element
on each conjugacy class from one coefficient. Its centre therefore
has dimension at most $k(J)$. For the second inequality, Clifford
theory bounds the number above an orbit on $\Irr(S)$ by the order
of its inertia quotient, at most $[J:S]$.
\end{proof}

If $B$ covers a block $b$ of a normal subgroup of $X$, its
Fong--Reynolds correspondent in $I_X(b)$ has the same ordinary count
and defect groups up to $X$-conjugacy
(Navarro, Theorem~9.14~\cite{ref-d269d4db}). These facts
concern the given group $X$, so they apply to mixed or nonsplit
lifts of outer automorphisms.

\begin{lemma}\label{soc:cutoff}
The following upper bounds on $k(J)$ suffice to give $k(B)\leq|D|$:
\[
 \begin{array}{c|ccc}
 p&2&3&p\geq5\\ \hline
 \text{upper bound on }k(J)&64&243&p^4 .
 \end{array}
\]
\end{lemma}
\begin{proof}
For $p=2$, defect orders at most $32$ are covered by Sambale,
\emph{Further evidence for conjectures in block theory},
Theorem~4.4~\cite{ref-bb0e8ec6}. For $p=3$, the bound holds through defect order
$81$ by Ardito--Sambale, \emph{Cartan matrices and Brauer's
$k(B)$-conjecture V}, Theorem~19~\cite{ref-a9ab98e4}.
For $|D|=p^3$, Sambale, Theorem~B~\cite{ref-cab53b01}, gives
$k(B)\le p^3$. For $|D|\le p^2$, $D$ is abelian of rank at most two
and Corollary~3 of the same paper gives $k(B)\le |D|$.
In each column the next
possible defect order is the entry in the table, and
\textup{Lemma~\ref{soc:sector}} applies from that order onwards.
\end{proof}

\begin{proposition}\label{soc:alternating}
If $S=\mathfrak A_n$, $n\geq5$, then $k(B)\leq|D|$.
\end{proposition}
\begin{proof}
If $J=S$, \textup{Lemma~\ref{soc:sector}} permits us to use Olsson's
bound for blocks of perfect covers of $\mathfrak A_n$, including
the exceptional covers in degrees six and seven (Malle,
\emph{On a minimal counterexample to Brauer's $k(B)$-conjecture},
Proposition~2.3 and Theorem~2.4~\cite{ref-c80f2efd}). The outer group is a $2$-group,
so this includes every tame case at two. At odd $p$ and $n=6$
the only noncyclic Sylow group is $C_3^2$, inherited by $X$;
the rank-two abelian-defect bound applies to $B$.

It remains that $p$ is odd and $J=\mathfrak S_n$, $n\ne6$.
In a section over $J$, the cocycle of the integral $\lambda$-algebra
has values in the finite group $\lambda(Z)$. Its class belongs
to the $p'$-part of $H^2(J,\mathcal O^\times)$. Reduction
identifies this part with $H^2(J,k^\times)$: Teichm\"uller lifting
splits reduction, and all prime-to-$p$ powers act invertibly on
the principal units. Since $k^\times$ is divisible, the latter
cohomology is the character group of the Schur multiplier over $k$.

Schur's multiplier of $\mathfrak S_n$~\cite{ref-c6df957c} is $C_2$ for $n\geq5$.
Accordingly the given summand is integrally isomorphic either to
$\mathcal O\mathfrak S_n$ or to the negative central-character
summand of a Schur double cover. Each primitive block is preserved
under this isomorphism, as are its ordinary count and the largest
elementary divisor of its Cartan matrix, namely $|D|$. Olsson's
ordinary and spin block bounds apply in both cases
(\emph{On the $p$-blocks of symmetric and alternating groups and
their covering groups}, J.

~Algebra 128 (1990), 188--213~\cite{ref-dfa7fd36}).
\end{proof}

\begin{proposition}\label{soc:sporadic}
If $S$ is sporadic, then $k(B)\leq |D|$.
\end{proposition}
\begin{proof}
At two all sporadic outer groups have odd part one, and the
assertion follows on the perfect component from Malle,
Proposition~2.3(1)~\cite{ref-c80f2efd}, and \textup{Lemma~\ref{soc:sector}}. At odd $p$ one
can work entirely on the quotient $J$. The maxima of $k(S)$
over the 26 sporadic groups and of $k(\Aut(S))$ over the twelve
nontrivial outer extensions are $194$ (the Monster) and $183$
($\mathrm{Fi}_{24}'\!:\!2$), respectively. Indeed, in the order
\[\begin{gathered}
 \mathrm M_{11},\mathrm M_{12},\mathrm M_{22},\mathrm M_{23},\mathrm M_{24},
 \mathrm J_1,\mathrm J_2,\mathrm J_3,\mathrm J_4,
 \mathrm {Co}_1,\mathrm {Co}_2,\mathrm {Co}_3,\mathrm {Fi}_{22},\\
 \mathrm {Fi}_{23},\mathrm {Fi}_{24}',
 \mathrm {HS},\mathrm {McL},\mathrm {He},\mathrm {Ru},\mathrm {Suz},
 \mathrm {O'N},\mathrm {HN},\mathrm {Ly},\mathrm {Th},\mathbb B,\mathbb M
 \end{gathered}\]
the ordinary class numbers are respectively
\[
 \begin{gathered}
 10,15,12,17,26,15,21,21,62,101,60,42,65,\\
 98,108,24,24,33,36,43,30,54,53,48,184,194 .
 \end{gathered}
\]
The nonsimple extensions of $\mathrm M_{12}$, $\mathrm M_{22}$,
$\mathrm J_2$, $\mathrm J_3$, $\mathrm{HS}$, $\mathrm{McL}$,
$\mathrm{He}$, $\mathrm{Suz}$, $\mathrm{O'N}$,
$\mathrm{Fi}_{22}$, $\mathrm{Fi}_{24}'$, and $\mathrm{HN}$
have respectively $21,21,27,30,39,33,45,68,45,112,183,78$
classes.

These are the numbers of columns of the ordinary character
tables in the \emph{ATLAS of Finite Groups}~\cite{ref-bc7ddda0} and the GAP Character
Table Library~\cite{ref-1fc4b375}. The outer groups have order one or two
(Lyons, \emph{Automorphism groups of sporadic groups}, Table~1~\cite{ref-c427ce89}),
so the two lists exhaust the intermediate groups. \textup{Lemma~\ref{soc:cutoff}}
gives the result for every scalar multiplier.
\end{proof}

\begin{proposition}\label{soc:multipliers}
The bound holds on all finite exceptional Schur-multiplier
presentations of simple groups of Lie type, with any compatible
central character and tame intermediate $J$.
\end{proposition}
\begin{proof}
The following ordinary-table bounds include the small alternating
isomorphisms and $\mathfrak A_7$. The two numbers at each socle
are the maxima of $k(J)$ over odd $[J:S]$ and over unrestricted
$[J:S]$, respectively. Here $L,U,O$ denote the simple projective
groups in ATLAS notation.
\[
\begin{array}{l|rr@{\;}l|rr}
 S&\text{odd index}&\text{all}&S&\text{odd index}&\text{all}\\ \hline
 \mathfrak A_5=L_2(4)&5&7 &\mathrm{Sz}(8)&17&17\\
 \mathfrak A_6=L_2(9)&7&13&\mathrm{Sp}_6(2)&30&30\\
 \mathfrak A_7&9&15&O_7(3)&58&98\\
 L_3(2)&6&9&O_8^+(2)&55&68\\
 L_3(4)&22&28&G_2(3)&23&28\\
 \mathfrak A_8=L_4(2)&14&22&G_2(4)&32&40\\
 U_4(2)&20&25&F_4(2)&95&95\\
 U_4(3)&20&61&{}^2E_6(2)&266&266\\
 U_6(2)&114&114&&&
\end{array}
\]
The multiplier list is that of Suleiman--Wilson,
\emph{Construction of exceptional covers of generic groups}, \S1~\cite{ref-1a7d6b25},
together with the indicated small isomorphisms.

The class entries are obtained by counting columns
in the ordinary tables of the GAP Character Table Library~\cite{ref-1fc4b375}.
For clarity, the three groups with outer group $\mathfrak S_3$
in this table have class numbers at outer subgroups
$1,C_2,C_3,\mathfrak S_3$ equal to
$(46,65,114,99)$ for $U_6(2)$,
$(53,67,55,68)$ for $O_8^+(2)$, and
$(126,189,266,259)$ for ${}^2E_6(2)$.
For $L_3(4)$ the values at $1$, the three involution classes,
$C_2^2,C_3,C_6$, the two $\mathfrak S_3$ classes, and the full
outer group are $10;\ 14,14,14;\ 22,22,26;\ 20,20;\ 28$.

For $U_4(3)$ the values at $1$, the three involution classes,
$C_4$, the two four-groups, and the full outer group are
$20;\ 34,34,25;\ 53;\ 59,44;\ 61$.

At $p\geq5$ all entries are below $p^4$. At three the only
entries exceeding $243$ occur for ${}^2E_6(2).3$ and
${}^2E_6(2).3.2$, each with outer index divisible by three.
\textup{Lemma~\ref{soc:cutoff}} applies. At two only $U_6(2).3,F_4(2),
{}^2E_6(2),{}^2E_6(2).3$ exceed $64$. Their perfect odd
covers are natural: the exceptional multiplier is a $2$-group
in each of the three defining-characteristic presentations.
On the simply connected group the positive-defect blocks in
defining characteristic have Sylow defect (Humphreys,
\emph{Modular Representations of Finite Groups of Lie Type},
\S8.

5~\cite{ref-3982b635}). A central odd quotient retains whole blocks with unchanged
defect. Thus the possible positive defect orders on $X$, by
\textup{Lemma~\ref{soc:sector}}, are respectively $2^{15},2^{24},2^{36},
2^{36}$. Each exceeds its class-number bound. This argument
treats natural sectors and all extra multipliers on the list.
\end{proof}

\begin{lemma}\label{soc:ti}
Suppose distinct Sylow $p$-subgroups of $S$ have trivial
intersection. Then every $B$ satisfies $k(B)\leq |D|$.
\end{lemma}
\begin{proof}
The Sylow $p$-subgroups of $J$ are those of $S$. The preimage
in $X$ of a Sylow $p$-subgroup is its direct product with the
central kernel, so it has a unique Sylow $p$-subgroup. This lifts
the trivial-intersection property to $X$. If $1<D\le P\in
\operatorname{Syl}_p(X)$, then $P$ is the unique Sylow containing
$D$. Consequently $N_X(D)\le N_X(P)$, and $N_P(D)$ is a
normal $p$-subgroup of $N_X(D)$.

It is contained in the defect
group $D$ of the Brauer correspondent there, forcing $D=P$
by the normalizer condition in $P$. Blau--Michler,
\emph{Modular representation theory of finite groups with T.I. Sylow
$p$-subgroups}, Theorem~9.2(a)~\cite{ref-fc328b77}, give $k(B)=k(b)$ for the
correspondent in $N_X(P)$. The latter group is $p$-solvable
since its Sylow $p$-subgroup is normal. The reduction theorem of Nagao~\cite{ref-nagao-1962} and the coprime
$k(GV)$ theorem of Gluck, Magaard, Riese and Schmid~\cite{ref-7f11f0ae}
give $k(b)\le |P|$.

The central idempotent
$e_\lambda$ survives the Brauer map, so this comparison respects
the prescribed scalar. A block of defect zero has one character.
\end{proof}

\begin{proposition}\label{soc:defining}
If $S$ is of Lie type in characteristic $p$, then
$k(B)\leq |D|$. This includes type $A$, both rational forms,
and tame outer groups containing field or diagram automorphisms.
\end{proposition}
\begin{proof}
The groups in \textup{Proposition~\ref{soc:multipliers}} have been treated.
For a simple quotient of a perfect simply connected group of fixed
points, the exceptional part of its Schur multiplier in defining
characteristic is a $p$-group (Suleiman--Wilson, \S1~\cite{ref-1a7d6b25}). Hence
the perfect group $L$ in \textup{Lemma~\ref{soc:sector}} is a central
$p'$-quotient of the simply connected group.

By the
defining-characteristic block theorem of Humphreys, \S8.5~\cite{ref-3982b635}, its
blocks have full defect or defect zero. Inflation across a central
$p'$-quotient preserves the corresponding blocks and their defect.
Thus it suffices to bound $k(B)$ by $|S|_p$ in the positive
case. The following estimates are on the actual intermediate $J$.

In relative rank one the Bruhat decomposition gives
$S=B_0\cup B_0 n B_0$ with $U$ the unipotent Sylow subgroup of
$B_0$ and $U\cap{}^nU=1$. Its distinct conjugates consequently
have trivial intersection. \textup{Lemma~\ref{soc:ti}} applies to
$\mathrm{PSL}_2(q),\mathrm{PSU}_3(q),{}^2B_2(q),{}^2G_2(q)$
at the simple parameters. The small derived group
${}^2G_2(3)'\simeq\mathrm{PSL}_2(8)$ has cyclic Sylow
three-subgroups. At two the small derived groups
$\mathrm{Sp}_4(2)'\simeq\mathfrak A_6$,
$G_2(2)'\simeq\mathrm{PSU}_3(3)$, and ${}^2F_4(2)'$
have outer groups of orders $4,2,2$, respectively.

Thus $J=S$.
The first is alternating. The second has Sylow order $32$. Since
$Z$ has odd order, $|D|\le|X|_2=32$ and $k(B)\le|D|$ by Sambale,
Theorem~4.4~\cite{ref-bb0e8ec6}. Malle, Proposition~2.3(4)~\cite{ref-c80f2efd}, covers the perfect covers of the
last. For the large Ree groups with $q=2^f\geq8$, the outer group
has order $f$ and the class number is $q^2+4q+17$ by Shinoda,
Theorem~3.3~\cite{ref-shinoda-1975}, stated there with the parameter $\sqrt q$. Thus
$k(J)\leq f(q^2+4q+17)<q^{12}=|S|_2$.

For an ordinary or diagram-twisted group of absolute rank $r$
put $q=p^f$ and let $N_+$ be the number of positive roots.
Then $|S|_p=q^{N_+}$, including in triality type.
Fulman--Guralnick, \emph{Bounds on the number and sizes of
conjugacy classes in finite Chevalley groups with applications to
derangements}, Corollary~1.2(3)~\cite{ref-bc39ae29}, gives
$k(J)\leq100q^r$ for every almost simple intermediate group.
It suffices that $q^{N_+-r}\geq100$. We give the smaller cases
explicitly. In type $A_{n-1}$, $N_+-r=(n-1)(n-2)/2$.

For $n\ge4$ the test misses only $n=4,\ q=2,3,4$ and
$n=5,\ q=2$. For types $B_r,C_r,D_r$ the differences are
$r(r-1),r(r-1),r(r-2)$. Apart from rank two this leaves only
$\mathrm{Sp}_6(2)$, already in \textup{Proposition~\ref{soc:multipliers}}.
In $G_2$ the difference is four, leaving only $q=2,3$, treated
above or in \textup{Proposition~\ref{soc:multipliers}}. The remaining
exceptional root systems satisfy the test at $q=2$ already.

For $S=\mathrm{PSL}^{\epsilon}_n(q)$, $n\ge3$, write
$d=(n,q-\epsilon)$, where $\epsilon=-1$ denotes unitary type.
Fulman--Guralnick, Corollaries~3.7(2) and~3.11(2)~\cite{ref-bc39ae29}, give
\[
             d\,k(S)\le q^{n-2}(q+8),
 \; (n,q-1)\,k(\mathrm{PSL}_n(q))\le q^{n-2}(q+5).
\]
The standard diagonal, field and graph automorphisms give
$[J:S]\le2fd$; at two the odd index is at most $f_{2'}d$,
where $f_{2'}$ is the odd part of $f$. In particular the
$n=4,\ q=2,3,4$ bounds are $40,198,192$, respectively,
all below $q^6$, and at $n=5,\ q=2$ the bound is $80<2^{10}$.
For split $n=3$, it suffices at odd $q\ge7$ that
$2f(q+8)\le q^2$.

This holds for $f=1$, and for $f\ge2$
use $4f\le3^f\le q$ and $q\ge9$. At $q=5$ the sharper
linear bound gives $100<125$; at $q=3$ the simple group
has twelve classes and outer order two, so $k(J)\le24<27$.
For even $q\ge8$, $f_{2'}\le q/2$ and $q+8\le2q$.
The remaining $L_3(2),L_3(4)$ occur in
\textup{Proposition~\ref{soc:multipliers}}. The unitary group at $n=3$
was included in the trivial-intersection argument.

For $\mathrm{PSp}_4(q)$ with $q$ odd, the outer order is
$2f$, and Fulman--Guralnick, Theorem~3.12~\cite{ref-bc39ae29}, gives
$k(S)\le k(\mathrm{Sp}_4(q))\le10.8q^2$.
For $q\ge5$, $21.6f\le q^2$ (if $f\ge2$, use
$4f\le q$ and $q\ge9$). Thus $k(J)\le q^4$;
$\mathrm{PSp}_4(3)\simeq U_4(2)$ was treated above.
For $q=2^f\ge4$ the odd outer index is at most $f_{2'}$.
The bound $k(S)\le15.2q^2<16q^2$ of Fulman--Guralnick, Corollary~1.2(1)~\cite{ref-bc39ae29},
therefore suffices: $16f_{2'}\le q^2$ at four and
$16f_{2'}\le8q\le q^2$ from eight. This exhausts the types.
\end{proof}

\begin{corollary}\label{soc:rank-one}
For $S=\mathrm{PSL}_2(q),{}^2B_2(q)$ or ${}^2G_2(q)$ at
the simple parameters, the bound holds at every prime. For simple
${}^2F_4(q)$ the same conclusion holds at every $p\ne3$.
For $S={}^2F_4(2)'$ it holds at every odd prime.
\end{corollary}
\begin{proof}
\textup{Proposition~\ref{soc:defining}} covers defining characteristic.
In cross characteristic a Sylow group of $\mathrm{PSL}_2(q)$
at an odd prime lies in a cyclic torus, and at two is dihedral
(including the four-group). In the latter case every subgroup
is metacyclic.

The defect group of $B$ embeds in this Sylow
group by \textup{Lemma~\ref{soc:sector}}. The cyclic-defect theorem or
Sambale's \emph{Cartan matrices and Brauer's $k(B)$-conjecture}~\cite{ref-c999fb84}
for metacyclic two-groups gives the assertion. For the Suzuki and
Ree groups, Malle, Lemma~4.1 and its proof~\cite{ref-c80f2efd}, gives the precise
Sylow input: in cross characteristic these groups have abelian
Sylow $p$-subgroups of rank at most three, with the sole
exception of ${}^2F_4(q)$ at three. Subgroups of such a Sylow
group have the same rank bound.

Corollary~3 of~\cite{ref-cab53b01}
therefore applies directly to the block of $X$.
For $S={}^2F_4(2)'$, the odd part of $|S|$ is $3^3\cdot5^2\cdot13$
by the \emph{ATLAS of Finite Groups}, p.~74~\cite{ref-bc7ddda0}. For each odd prime $p$,
the central kernel has order prime to $p$ and $p\nmid[J:S]$, so
$|D|\le|X|_p=|S|_p\le p^3$. If $D$ is abelian, it has rank at most
three, and $k(B)\le|D|$ by Sambale, Corollary~3~\cite{ref-cab53b01}.
Otherwise $|D|=p^3$, and the same inequality follows from
Sambale, Theorem~B~\cite{ref-cab53b01}.
\end{proof}

\begin{theorem}\label{soc:other}
Let $B$ be a block of a central $p'$-extension of an almost
simple group $J$ with socle $S$ and $p\nmid[J:S]$.
If $S$ is alternating, sporadic, of Lie type in defining
characteristic $p$, or one of the presentations in
\textup{Proposition~\ref{soc:multipliers}}, then $k(B)\le |D_B|$.
The same holds in the cross-characteristic cases of
\textup{Corollary~\ref{soc:rank-one}}.
\end{theorem}
\begin{proof}
Apply Propositions~\ref{soc:alternating}, \ref{soc:sporadic},
\ref{soc:multipliers} and~\ref{soc:defining}, and
\textup{Corollary~\ref{soc:rank-one}}, to the central character of $B$.
\end{proof}

The same bounds pass through a subsequent normal extension of
$p$-power index. It suffices to take a normal step $H\lhd Y$
of index $p$ and a block $c$ of $H$ under a prescribed
block $C$ of $Y$. If $c$ moves, its inertia is $H$ and
Fong--Reynolds preserves both numbers. If it is invariant it has a
unique covering block, of defect order $p|D_c|$ by the
normal-subgroup block theorem (Navarro, \emph{Characters and Blocks
of Finite Groups}, Corollary~9.6 and Theorems~9.

14, 9.17~\cite{ref-d269d4db}).
Clifford theory gives $k(C)\le p k(c)$, also when the individual
ordinary labels move. Thus \textup{Theorem~\ref{soc:other}} also applies
if $J/S$ has a normal Hall $p'$-subgroup, by applying it
first to the inverse image of that subgroup and then along a
subnormal series of the remaining $p$-group. In particular it
covers every intermediate outer index for alternating and sporadic
socles. The tame conclusion in defining characteristic already
includes all nondiagonal outer elements of the actual tame group.

\section{Special linear and special unitary components}\label{sec:type-a}

Write $U=\mathrm{SL}_n^\epsilon(q)$, where the signs $+,-$ denote
the special linear and special unitary groups, respectively. Assume
that $U$ is perfect and $S=U/Z(U)$ is simple and nonabelian.
Let $X\to J$ be a central extension with kernel $Z$ of order
prime to $p$, where $S\le J\le\Aut(S)$ and $p\nmid[J:S]$.
Write $L$ for the derived group of the inverse image of $S$.
That inverse image is $LZ$, and $L$ is perfect.
Call the component natural if $U$ maps onto $L$ over $S$.

\begin{theorem}\label{typ:terminal}
For every $p$-block $B$ of $X$, $k(B)\le\delta(B)$.
In nondefining characteristic the assertion for the natural
component allows arbitrary intermediate diagonal groups and combined
field and diagram automorphisms. It holds in each prescribed
character of $Z$.
\end{theorem}

The central character and the determinant impose different conditions
on the ordinary matrix labels. We first realize both conditions on
one block in a product of matrix groups. We then count its characters
fixed by the actual inertia, allowing permutations of the factors.

\subsection{The selected block and its normal subgroup}

Take $p\nmid q$, $L=U/K$, and $Q=\epsilon q$. Since $Z(L)$
embeds in $Z$, $K$ contains $Z(U)_p$. Set
\[
                 c=|Q-1|_p,\; z=|Z(U)|_p=|K|_p.
\]
Choose one component block under $B$, passing to its inertia by
Fong--Reynolds. Lift its projective semisimple mark to a semisimple
$p'$-element of the full dual matrix group. The primary positions
$i\in I$ are the orbits of its eigenvalues under $\alpha\mapsto
\alpha^Q$. Write $d_i$ for the length and $m_i$ for the
multiplicity, so that $\sum d_i m_i=n$. In the primal matrix
group choose an $F$-stable Levi $\mathbf R$ dual to the full
algebraic centralizer $\mathbf R^*$ of the lift.

The signed primary decomposition gives
\[
 R=\mathbf R^F\cong\prod_i\mathrm{GL}_{m_i}^{\epsilon^{d_i}}(q^{d_i}),\;
 v_i=Q^{d_i},\;
 T=\ker(\det_p:R\longrightarrow C_c).
\]
Here $\det_p$ uses the original determinant, a product of signed
norms. On a local cyclic torus the norm exponent is
$(Q^{d_i}-1)/(Q-1)$; it maps onto the ambient $p$-part.
A scalar matrix with diagonal entry $x$ belongs to $T$ exactly when
$x^n$ has $p'$-order.
The scalar $p$-subgroup of $T$ is therefore $Z(U)_p$, of order
$z=\gcd(n,c)$. Thus $|T/Z(U)|_p=|T|_p/z$.

\begin{lemma}[Primary factors of a selected block]\label{typ:primary}
Suppose $n\ge3$ and the component is natural. Let $N=T/Z(U)$.
There is a finite group $\widehat Y$ with a normal subgroup
$C\times N$ of $p'$-index, where $C$ is central cyclic of $p'$-order.
The group $\widehat Y$ has a block $\widehat B$ with
\[
             k(\widehat B)=k(B),\;
             \delta(\widehat B)=\delta(B).
\]
This block covers a $\widehat Y$-invariant block $\zeta\otimes b_N$ of $C\times N$,
where $\zeta$ is a faithful character of $C$.
If $p=2$ or $p\mid Q-1$, then $b_N=B_0(N)$. Otherwise $T=R$ and
$b_N$ inflates to a product of the specified unipotent blocks of
the primary factors.

Conjugation on $N$ comes from matrix
conjugations and field or diagram automorphisms preserving $R$.
They permute the primary factors and preserve $(d_i,m_i)$.
\end{lemma}
\begin{proof}
Write $G_1=\mathrm{GL}_n^\epsilon(q)$, $\Delta=\det G_1$ and
$G_{\mathrm n}=\ker(\det_p:G_1\to\Delta_p)$. Let $\omega$ be the
prescribed character of $Z$. Let $N_1=LZ$ and $T_1=(G_{\mathrm n}/K)Z$,
amalgamating $Z(U)/K$ with $L\cap Z$. By Broto--M{\o}ller--Oliver, Definition~3.3 and
Theorem~3.4~\cite{ref-b846b46d}, the automorphism group of $S$ is
generated by the inner-diagonal, field and diagram automorphisms.

On $G_1$ the field maps act entrywise. In split type inverse transpose
represents the diagram class modulo inner-diagonal automorphisms.
In unitary type the diagram factor is trivial. On the orthonormal
model inverse transpose equals the entrywise $q$-power. Thus the
matrix representatives of $J$ act on $G_1$ by conjugation and these
field and transpose maps.
They preserve $G_{\mathrm n}$ and $K$. On $L$ they agree with
conjugation in $X$, since two lifts of the same automorphism of $S$
differ on the perfect group $U$ by a central homomorphism.

Extending the action trivially on $Z$ gives the action on $T_1$
in \textup{Lemma~\ref{lv:fourier}}, with $Z=Z(X)$ and $T_1/N_1\cong\Delta_{p'}$.

Use the group $\mathcal H$ and $T_1^\sharp=\mu\times T_1$ of that
lemma. Choose a simple $B$-module meeting the selected component
block. Its matrix correspondent contains that restriction on the
identity coset. Some block $b^\sharp$ of $T_1^\sharp$ below the matrix
block therefore lies over the chosen component block. In the
tautological $\mu$-character and the character $\omega$ of $Z$,
$b^\sharp$ selects a block of $G_{\mathrm n}/K$. Its inflation belongs
to a block $a$ of $G_{\mathrm n}$, with a unique covering block
$\widetilde a$ of $G_1$ since $G_1/G_{\mathrm n}$ is a $p$-group.

Its semisimple $p'$-label differs from the original lift of the
projective label by a rational $p'$-scalar up to rational conjugacy
(Schaeffer Fry--Taylor--Vinroot, Proposition~4.6~\cite{ref-a34a387e}).
Indeed, restriction to the dominating block of $U$ and passage to
the $p'$-parts of the parameters give rationally conjugate adjoint
images. Lang's theorem for the connected scalar kernel lifts the
rational adjoint conjugator to the full dual matrix group. After
this conjugation the two rational lifts differ by a rational scalar.

They commute and have $p'$-order, so their quotient has $p'$-order.
Use this lift $t$. Scalar multiplication preserves $R$, $T$ and
the pairs $(d_i,m_i)$.

Let $\vartheta$ be the linear $p'$-character of $R$ dual to $t$
in the centre of the dual Levi. On $Z(G_1)_{p'}$ it agrees with
the central character of $\widetilde a$, by preservation of central
characters under Lusztig induction. The commuting $p$-part of a
series label does not affect this restriction. Hence $\vartheta$
is trivial on $K_{p'}$, and its order makes it trivial on $K_p$.
It agrees with $\omega$ on $Z(U)/K$, since this quotient has
$p'$-order and $a$ lies over the selected block.
Write $T_L=(T/K)Z$ and $L^\sharp=\mu\times T_L$. These characters
and the tautological character of $\mu$ define one character
$\vartheta^\sharp$ of $L^\sharp$.

Let $\mathcal I=I_{\mathcal H}(b^\sharp)$. By the operator construction in
\textup{Lemma~\ref{lv:fourier}}, a return $y\in\mathcal I$ has a geometric action
$\sigma_y$ and a quotient twist. Let $\eta_y$ be the character
of $\Delta_{p'}$ multiplying the transported ordinary character,
extended trivially on $\Delta_p$. Thus the transport sends $\chi$
to $(\eta_y\circ\det)\,{}^{\sigma_y}\chi$, where ${}^{\sigma_y}\chi=\chi\circ\sigma_y^{-1}$. This fixes
$\widetilde a$, the unique cover of $a$, and therefore returns
the conjugacy class of $t$. If $\sigma_y^*$ is a dual map,
inverse pullback transports the dual label to $(\sigma_y^*)^{-1}(t)$
(Ruhstorfer, following Lemma~2.23~\cite{ref-3b9d172f}). The
determinant twist multiplies this label by the dual scalar $\eta_y^*$.

Let $\mathbf G=\mathrm{GL}_n$ with the Frobenius map $F$ such that
$G_1=\mathbf G^F$, and let $(\mathbf G^*,F^*)$ be dual to $(\mathbf G,F)$,
with $G_1^*=\mathbf G^{*F^*}$. The centralizer
$\mathbf R^*=C_{\mathbf G^*}(t)$ is the Levi subgroup dual to the
primal Levi $\mathbf R$ fixed above. By (8.19) of
Cabanes--Enguehard~\cite{ref-b90d1328}, the linear characters $\theta$
of $R$ trivial on $[\mathbf R,\mathbf R]^F$ correspond bijectively to
elements $t_\theta$ of $Z(\mathbf R^*)^{F^*}$, with $t_\vartheta=t$.
For every $F$-stable maximal torus $\mathbf S'$ of $\mathbf R$ with a
dual torus $\mathbf S'^*\le\mathbf R^*$, the pair
$(\mathbf S',\theta|_{\mathbf S'^F})$ corresponds to $(\mathbf S'^*,t_\theta)$
as in Proposition~8.21 there.

This follows from (8.20) and
Proposition~8.26 there. Fix such a torus $\mathbf S$ with dual torus
$\mathbf S^*$. Let $J_*$ be the subgroup of elements of $\mathcal I$
whose geometric action stabilizes $\mathbf R$ and which fix
$\vartheta^\sharp$.

Write $\mathcal E_p(R,1)$ for the union of the series $\mathcal E(R,u)$
with $u$ a $p$-element of $\mathbf R^{*F^*}$. Every bijective morphism of
$\mathbf R$ commuting with $F$ preserves $\mathcal E_p(R,1)$ (Taylor,
Proposition~7.2~\cite{ref-8413fa14}, applied to $\mathbf R$). Since $t$
is central in $\mathbf R^*=C_{\mathbf G^*}(t)$, we have
$\mathcal E_p(R,t)=\vartheta\,\mathcal E_p(R,1)$ by Proposition~8.26 of
Cabanes--Enguehard.
The stabilizer of $\vartheta$ in $N_{G_1}(\mathbf R)$ is $R$. Indeed, an
element $g$ of this stabilizer fixes $\vartheta$ and preserves
$\mathcal E_p(R,1)$.

So it fixes $\mathcal E_p(R,t)$, and hence the sum
$e_t^R$ of the block idempotents of $R$ in $\mathcal E_p(R,t)$. As
$C_{\mathbf G^*}(t)$ is the Levi subgroup $\mathbf R^*$, the group $R$ is
the stabilizer of $e_t^R$ in $N_{G_1}(\mathbf R)$, by (7.1) of
Bonnaf\'e--Dat--Rouquier~\cite{ref-8af432a8}. So $g\in R$.

Let $\mathcal X$ be the set of characters $\theta$ as above such that
$t_\theta$ is $G_1^*$-conjugate to $t$. If $hth^{-1}\in Z(\mathbf R^*)$
with $h\in G_1^*$, then $h\mathbf R^*h^{-1}=C_{\mathbf G^*}(hth^{-1})$
contains $\mathbf R^*$, so $h$ normalizes $\mathbf R^*$. Thus the
elements $t_\theta$ with $\theta\in\mathcal X$ form the
$N_{G_1^*}(\mathbf R^*)$-orbit of $t$, in which $t$ has stabilizer
$\mathbf R^{*F^*}$. Hence
$|\mathcal X|=[N_{G_1^*}(\mathbf R^*):\mathbf R^{*F^*}]$, which equals
$[N_{G_1}(\mathbf R):R]$ by the duality of relative Weyl groups
(Cabanes--Enguehard, Section~8.2) and Lang's theorem.

For
$x\in N_{G_1}(\mathbf R)$ the pair formed by $x\mathbf Sx^{-1}$ and the
restriction of ${}^x\vartheta$ is $G_1$-conjugate to
$(\mathbf S,\vartheta|_{\mathbf S^F})$. So ${}^x\vartheta\in\mathcal X$ by
Proposition~8.21 there. As the stabilizer of $\vartheta$ is $R$, the set
$\mathcal X$ is the $N_{G_1}(\mathbf R)$-orbit of $\vartheta$.

Let $y\in\mathcal I$, and choose a dual $\sigma_y^*$ commuting with
$F^*$ (Ruhstorfer, Remark~2.12~\cite{ref-3b9d172f}). Since $\eta_y^*$ is
central, $\eta_y^*(\sigma_y^*)^{-1}(t)$ has centralizer
$(\sigma_y^*)^{-1}(\mathbf R^*)$. As shown above, this element is
$G_1^*$-conjugate to $t$. So the $G_1^*$-class of $\mathbf R^*$ is
$\sigma_y^*$-stable, and the $G_1$-class of $\mathbf R$ is
$\sigma_y$-stable (Ruhstorfer, Corollary~2.13~\cite{ref-3b9d172f}).
Choose $g_1\in G_1$ such that $\sigma'=\operatorname{Int}(g_1)\sigma_y$
stabilizes $\mathbf R$. Then
$\vartheta_1=(\eta_y\circ\det)\,{}^{\sigma'}\vartheta$ is a linear
character of $R$ trivial on $[\mathbf R,\mathbf R]^F$.

As $\sigma'$
differs from $\sigma_y$ by an inner automorphism, $\sigma_y^*$ is also
dual to $\sigma'$ (Definition~2.11 there). By the proof of Taylor,
Proposition~7.2, the pair formed by $\sigma'(\mathbf S)$ and the
restriction of ${}^{\sigma'}\vartheta$ corresponds to
$((\sigma_y^*)^{-1}(\mathbf S^*),(\sigma_y^*)^{-1}(t))$. The restriction
of $\eta_y\circ\det$ to each maximal torus corresponds to $\eta_y^*$, by
the statement above for $\mathbf G$ in place of $\mathbf R$. As (8.14)
of Cabanes--Enguehard is multiplicative, the pair formed by
$\sigma'(\mathbf S)$ and the restriction of $\vartheta_1$ corresponds to
$((\sigma_y^*)^{-1}(\mathbf S^*),\eta_y^*(\sigma_y^*)^{-1}(t))$.

Since
$\sigma'(\mathbf S)$ is a maximal torus of $\mathbf R$, we get
$\vartheta_1\in\mathcal X$ by Proposition~8.21 there. So
$\vartheta_1={}^x\vartheta$ for some $x\in N_{G_1}(\mathbf R)$. Let
$g=x^{-1}g_1$. As $\eta_y\circ\det$ is invariant under $G_1$,
\[
 g\sigma_y(\mathbf R)g^{-1}=\mathbf R,\;
 (\eta_y\circ\det)\,{}^{\operatorname{Int}(g)\sigma_y}\vartheta=\vartheta .
\]
Every element of $R$ stabilizes $\mathbf R$ and fixes $\vartheta$.
On the cycle at position $i$ the norm
$x\mapsto x^{(Q^{d_i}-1)/(Q-1)}$ is surjective, so $\det R=\Delta$.
Multiplying $g$ on the left by an element of $R$, we may take
$g\in G_{\mathrm n}$. Its image $\bar g$ in $T_1$ lies in
$T_1^\sharp\le\mathcal I$ and carries no determinant twist.

So $\bar gy$
has geometric action $\operatorname{Int}(g)\sigma_y$ and determinant
twist $\eta_y$. It fixes $\vartheta^\sharp$ on $T/K$ by the last identity,
and on $\mu$ and $Z$, which are central. Hence $\bar gy\in J_*$, and
$\mathcal I=T_1^\sharp J_*$.

For $y\in J_*$ the characters $(\eta_y\circ\det)\,{}^{\sigma_y}\vartheta$
and $\vartheta$ agree on $T$. They agree on $R$, since their ratio is a
$p'$-character of the $p$-group $R/T$. Thus
\[
           (\eta_y\circ\det)\,{}^{\sigma_y}\vartheta=\vartheta
           \;(y\in J_*).
\]
An element of $T_1^\sharp$ acts by conjugation with some
$g\in G_{\mathrm n}$, without determinant twist. It lies in $J_*$
exactly when $g$ normalizes $\mathbf R$ and fixes $\vartheta$, that is,
when $g\in R\cap G_{\mathrm n}=T$. Thus $T_1^\sharp\cap J_*=L^\sharp$.

In $(\mathrm{SL}_n\times\mathbb G_m)/\mu_n=\mathrm{GL}_n$
replace the antidiagonal kernel by its $p'$-part to obtain
$\mathbf H$. The map to the matrix group is a central $p$-isogeny
and is the identity on $\mathrm{SL}_n$. On rational quotient tori
it induces an isomorphism on the $p'$-parts. The new scalar torus maps to the
quotient torus by a $p'$-isogeny, so its rational $p$-part $P_c$
splits off centrally. Hence $\mathbf H^F=P_c\times G_{\mathrm n}$,
and the rational primary Levi has points $P_c\times T$.

Let $t_H$ be
the image of $t$ through the dual $p$-isogeny. A character of
$\widetilde a$ pulls back to a character of $\mathbf H^F$ with a
constituent in $1\otimes a$. Thus $1\otimes a$ lies in the
$t_H$-series (Schaeffer Fry--Taylor--Vinroot,
Proposition~4.6~\cite{ref-a34a387e}, and Brou\'e--Michel,
Theorem~2.2~\cite{ref-c23c4fb7}). The element $t_H$ has the unique
geometric $p'$-lift $t$. Every lift of an element centralizing $t_H$
centralizes $t$, so the full dual centralizer of $t_H$ is the dual
primary Levi.

For nonscalar $t$, the top Deligne--Lusztig cohomology gives the
Morita bimodule for the $t_H$-series, independent of the parabolic
(Bonnaf\'e--Dat--Rouquier, Theorems~7.2 and~7.7~\cite{ref-8af432a8},
and Ruhstorfer, Theorems~2.27--2.28~\cite{ref-3b9d172f}).
The left block $1\otimes a$ selects one right block $1\otimes a_L$
since $kP_c$ is local. Left and right multiplication by $P_c$ and
by $Z(U)$ agree on the variety. Taking common $P_c$-coinvariants
and common $K$-coinvariants preserves the two Morita tensor
identities by central base change. Adjoin the prescribed characters
on $Z$ and $\mu$ to obtain a bimodule $M$ between $b^\sharp$ and the
corresponding block $b_L$ of $L^\sharp$.

The geometric map for $y\in J_*$ lifts to $\mathbf H$.
Matrix conjugation fixes its scalar torus, fields act by powers
and inverse transpose acts by inversion. These operations preserve
the antidiagonal kernel. Transport the variety by this map
(Ruhstorfer, Lemma~2.23~\cite{ref-3b9d172f}). The coordinate of
$g\mathbf V$ on the quotient torus is rational, since
$g^{-1}F(g)\in\mathbf V F(\mathbf V)$. On the transported variety
multiply a determinant fibre by the inverse of $\eta_y$ at its
$p'$-coordinate. Left and right translation give the same return
on the two algebra actions.

The return fixes
$\vartheta$, and $\sigma_y$ preserves $\mathcal E_p(R,1)$. So the return
fixes $\mathcal E_p(R,t)=\vartheta\,\mathcal E_p(R,1)$, and the Levi label
returns to $t$. Hence
the transported bimodule is isomorphic to the original one by
parabolic independence. The return fixes the left block and hence its
unique right mate. It preserves the common central relations, giving
${}^yM\cong M$ on the chosen blocks. If $t$ is scalar, $T_L=T_1$,
$J_*=\mathcal I$, and the identity bimodule has these properties.

\textup{Lemma~\ref{lv:fourier}} gives a block $B'$ of a central $p'$-extension
$Y$ of $J_*$ with the count and defect order of $B$. Its factor set
inflates from $J_*/L^\sharp$. Thus the preimage of $L^\sharp$ is
$P_0=A\times L^\sharp$, where $A$ is the central kernel, and $B'$
covers $\zeta_A\otimes b_L$ for the faithful character $\zeta_A$.
Let $b_R$ be the unique block of $R$ covering $a_L$, since $R/T$
is a $p$-group. Take $\chi\in\Irr(a_L)$ and an ordinary irreducible
character of $R$ above $\chi$.

Its pullback to $P_c\times T$ has a
constituent $\kappa\otimes\chi$ in the block $1\otimes a_L$, whose
mark is $t_H$. By Schaeffer Fry--Taylor--Vinroot,
Proposition~4.6~\cite{ref-a34a387e}, the dual $p$-isogeny sends the
$\pp$-mark of $b_R$ to $t_H$, which is central in the dual Levi.
As $t$ is the unique geometric $\pp$-preimage of $t_H$, the
$\pp$-mark of $b_R$ is $t$. Thus $b_R$ lies in
$\mathcal E_p(R,t)=\vartheta\,\mathcal E_p(R,1)$, and
$\vartheta^{-1}b_R$ is one of the unipotent blocks of $R$.
At odd $p$ they are indexed by their cores
(Fong--Srinivasan, Theorems~(5D) and~(7A)~\cite{ref-7f75bdb7}).

If
$p\mid Q-1$ all cores are empty. For $p=2$ there is one unipotent
block (Brou\'e, (3.4) and Theorem~(3.9), with the remark on the
prime~$2$ after it~\cite{ref-888ec0ce}).
In these two cases $\vartheta B_0(R)$ covers only
$\vartheta|_T B_0(T)$ since $B_0(T)$ is invariant. Otherwise
$T=R$ and each unipotent block has its specified core.

The character $\lambda=\zeta_A\otimes\vartheta^\sharp$ of $P_0$
is $Y$-invariant. Choose a normalized section $s$ of $Y/P_0$
and define $\nu(e,f)=\lambda(s(e)s(f)s(ef)^{-1})$.
Let $C$ be the cyclic $p'$-group generated by its values.
In the central extension of $Y$ by $C$ with inverse cocycle
$\nu^{-1}$, the map $(d,us(e))\mapsto d\lambda(u)$ for $u\in P_0$
is a linear character. Inflate $B'$ and tensor with its inverse.
This preserves counts and defect groups. The central subgroups
$A$, $\mu$ and $Z$ now act trivially.

Factoring them out gives
$\widehat B$ on $\widehat Y$. Its normal base is $C\times T_L/Z
\cong C\times N$, and $C$ has the inverse tautological character $\zeta$.
The covered block $\zeta\otimes b_N$ is $\widehat Y$-invariant, since
$J_*$ fixes $b_L$ and $\lambda$.
The index $[\widehat Y:C\times N]=[J_*:L^\sharp]=[\mathcal I:T_1^\sharp]$
divides $[\mathcal H:T_1^\sharp]$,
which is prime to $p$. The action on $N$ is the geometric action
on primary subspaces, preserving their coefficient fields and
multiplicities.
\end{proof}

\begin{lemma}\label{typ:inertia}
Let $b$ be an invariant block of a normal subgroup of
$p'$-index. Suppose a normal subgroup of the quotient acts by
inner automorphisms on the integral block algebra. Above each
selected primitive summand for this subgroup, let $J_0$ be the
remaining inertia quotient, acting on $Y=\Irr(b)$. Then any
specified upper block $B'$ above it satisfies
\begin{equation}\label{typ:pairs}
 k(B')\le\sum_{y\in Y/J_0} k((J_0)_y)
 =\frac1{|J_0|}\sum_{\substack{g,h\in J_0\\gh=hg}}
                    |Y^{\langle g,h\rangle}|.
\end{equation}
\end{lemma}
\begin{proof}
Use a complete splitting modular system. In each inner grade choose
a homogeneous unit centralizing the block algebra.

Their factor set
lies in the units of its local centre. The subgroup congruent to one
modulo the radical is uniquely divisible by the order of the finite
inner quotient, by Hensel lifting. The factor set can consequently
be taken scalar, by lifting its residue-field values multiplicatively
and using the vanishing of second cohomology on the radical units.
The resulting twisted group algebra of the $p'$-quotient splits
into full matrix algebras over the splitting ring.

In a fixed matrix
summand each ordinary character restricts to a constant positive
multiple of one $y\in Y$; this gives an inertia-equivariant
bijection. Projective Clifford theory bounds the characters above
one orbit by the ordinary class number of its stabilizer, since
the centre of a twisted group algebra has at most one independent
coefficient per conjugacy class. Counting commuting pairs in the
stabilizers gives the equality.
\end{proof}

\subsection{The determinant extension of a specified matrix block}
\label{taf:matrix-section}

We describe the algebra over an intermediate diagonal group in
\textup{Lemma~\ref{typ:primary}}. This also identifies its defect group
inside the determinant kernel. Throughout this subsection $n\ge3$,
$p\nmid q$, the component is natural, and $[J:S]$ is prime to
$p$. Write $G_1=\mathrm{GL}_n^\epsilon(q)$, $U=\mathrm{SL}_n^\epsilon(q)$,
$Z_1=Z(G_1)$, $\Delta=\det G_1$, and $P=G_1/Z_1$.
For $\epsilon=-1$ we use the full unitary isometry group.
Set $J_D=J\cap P$, and let $M$ be the inverse image of
$J_D$ in $G_1$. In particular $UZ_1\le M$.

There is a
unique $M\le G_0\le G_1$ with $[G_0:M]=[G_1:M]_{p'}$
and $[G_1:G_0]=[G_1:M]_p$. Write
\[
    A=J/J_D,\; l=[G_0:M],\; j=[G_1:G_0],
    \; G_{\mathrm n}=\ker(\det_p:G_1\to\Delta_p).
\]
The group $J_D/S=M/UZ_1$ has $p'$-order. Since a scalar matrix
has determinant its $n$-th power,
\begin{equation}\label{taf:omitted}
  (\det M)_p=\Delta_p^n,\; j=|\Delta_p:\Delta_p^n|
  =\gcd(n,q-\epsilon)_p=z,\; G_0=G_{\mathrm n}(Z_1)_p .
\end{equation}
It follows that $G_0/(Z_1)_p=G_{\mathrm n}/Z(U)_p$. In
particular the omitted diagonal $p$-index and the remaining
common scalar in the determinant kernel have the same order.
The former enlarges the matrix group, whereas the latter is a
subgroup of its neutral degree.

\begin{proposition}[The actual mixed extension as a corner]\label{taf:corner}
Fix a character of the central kernel of $X\to J$. In this
sector the integral order of $X$ is a full corner of a scalar
crossed product by a finite $\pp$-group with base
$\mathcal O_\mu G_0=\mathcal O(G_0/(Z_1)_p)e_{\mu|_{(Z_1)_{p'}}}$,
where $\mu$ is a $\pp$-order character of $Z_1$ whose restriction
to $Z(U)$ is the fixed character composed with $Z(U)\to Z(L)$.
The full corner carries the prescribed individual block. A block
of $G_0/(Z_1)_p$ under its crossed-product correspondent has
the same defect group as the prescribed block, up to the natural
identification on a common normal subgroup.

\end{proposition}
\begin{proof}
Use standard field and diagram representatives $\sigma_a$ of
$A$ on $G_1$, with entrywise field powers on the orthonormal
unitary model. Modulo inner-diagonal automorphisms the class of $\sigma_a$ is
$a$ in the field and diagram quotient of Broto--M{\o}ller--Oliver,
Definition~3.3 and Theorem~3.4~\cite{ref-b846b46d}. The unitary
diagram factor is trivial. In this
type the $q$-power agrees with inverse transpose on the rational
group. The image of $J/J_D$ in $(G_1/G_0)\rtimes A$ is the
graph of a $1$-cocycle.

Since $G_1/G_0$ is an abelian
$p$-group, averaging over $A$ makes the cocycle a coboundary.
One diagonal conjugation of the data thus gives representatives
$g_a\sigma_a$ with every $g_a\in G_0$. Choose $g_1=1$
and put $r_{ab}=g_a\sigma_a(g_b)g_{ab}^{-1}\in M$.

Write $\mathcal U$ for the group of all $p'$-roots of unity.
Evaluate the kernel of $X\to J$ in its chosen character and
push out into $\mathcal U$. On $J_D$ the resulting extension
is the pushout of $M\to J_D$ at a character $\mu:Z_1\to\mathcal U$.
Indeed naturality gives its restriction on $Z(U)$, which extends
to $Z_1$ since $\mathcal U$ is divisible. The two extension
classes then agree on $S$. Restriction
$H^2(J_D,\mathcal U)\to H^2(S,\mathcal U)$ is injective:
$S$ is perfect, $J_D/S$ is cyclic and
$H^2(J_D/S,\mathcal U)=0$.

Equivalently, an extension that
splits on $S$ has a unique splitting there, stable under the
overgroup, and its remaining cyclic central extension splits.
The prescription thus yields multiplicative symbols $[m]$ with
$[z_1]=\mu(z_1)$, for $m\in M$, $z_1\in Z_1$. All
values actually used generate a finite cyclic $p'$-subgroup.
On each group $D=M,G_0,G_1$ write
$\mathcal O_\mu D=\mathcal O(D/(Z_1)_p)e_{\mu|_{(Z_1)_{p'}}}$.

Take the actual outer lifts $l_a$, normalized by $l_1=1$.
For a character $\xi_a$ of $\det M$ and a scalar
$\lambda(a,b)\in\mathcal U$ their multiplication is
\[
 l_a[m]l_a^{-1}=\xi_a(\det m)
              [g_a\sigma_a(m)g_a^{-1}],\;
 l_a l_b=\lambda(a,b)[r_{ab}]l_{ab}.
\]
For the first equation the discrepancy on $M$ is a homomorphism
into $\mathcal U$, trivial on $U$ by perfection. Let
$\Gamma$ consist of all $s=(a,\eta_s)$ with $\eta_s$
extending $\xi_a$ to a $\mathcal U$-valued character of
$\Delta$. Its multiplication is
$\eta_{st}(d)=\eta_t(d)\eta_s(\sigma_b d)$ for $t$ above
$b$. Indeed composition on $M$ has the indicated character
after cancelling conjugation by $r_{ab}$.

This finite group
is an extension of $A$ by $V=\Irr(G_1/M)_{p'}$.
Restriction identifies $V$ with the whole dual of $G_0/M$.
The map $\phi_s([x])=\eta_s(\det x)[\sigma_a(x)]$ acts on
$\mathcal O_\mu G_0$, since the scalar relation holds in $M$.
On ordinary characters the action is inverse pullback. Thus the
determinant character multiplying ${}^{\sigma_a}\chi$ is
$(\eta_s\circ\sigma_a^{-1})^{-1}$, where $\sigma_a$ acts on
$\Delta$ by its determinant action.

Form the crossed order with generators $v_s$ for that action
and product $v_sv_t=\gamma(s,t)v_{st}$, where
\[
           \gamma(s,t)=\lambda(a,b)\eta_s(\det g_b)^{-1}.
\]
Associativity of the $l_a$'s says
$\lambda(a,b)\lambda(ab,c)=
\lambda(b,c)\lambda(a,bc)\xi_a(\det r_{bc})$.
The last factor cancels $\eta_s(\det r_{bc})^{-1}$ in the
cocycle identity for $\gamma$. In particular $\gamma|_{V^2}=1$.
The idempotent $e=l^{-1}\sum_{x\in V}v_x$ is full. Its
conjugates by the $G_0/M$ representatives are all the Fourier
idempotents of $\mathcal O V$, mutually orthogonal and summing
to one.

Fourier orthogonality also gives
\[
        e(\mathcal O_\mu G_0\rtimes V)e=(\mathcal O_\mu M)e .
\]
For $s$ above $a$, put $y_s=[g_a]v_s$. Then
$v_x y_s=y_s v_{s^{-1}xs}$ for $x\in V$: evaluation of the
character $x$ on $g_a$ cancels the factor $\gamma(x,s)$.
Consequently $y_s e$ depends only on $a$. It acts on
$(\mathcal O_\mu M)e$ as $l_a$, and
$y_s y_t=\lambda(a,b)[r_{ab}]y_{st}$. These units and the
neutral algebra give the required isomorphism of the full corner
with the prescribed order, grade by grade. The scalar attached
to $\det g_b$ is needed also when the image of the field group
alone has the same order as $A$.

Realize this crossed order as a scalar sector of a finite extension.
Adjoin a cyclic group of $p'$-roots containing all character and
cocycle values, act on $(u,x)$ by
$(u\eta_s(\det x),\sigma_a(x))$, and multiply the lifts using
$\gamma$. Quotient the scalar $p$-group in the normal matrix
base, where it is central and is preserved by the returns.
Let $E$ be the primitive central idempotent of the crossed order
corresponding to the given block. Choose a primitive matrix-base
block $c_0$ with $Ec_0\ne0$, choose an $M/(Z_1)_p$-block
$d_0$ under $c_0$, and let $h_0$ be the sum of the
distinct $G_0$-conjugates of $d_0$.

Then $h_0c_0=c_0$.
Both $E$ and $h_0$ commute with $e$ and $G_0$. If
$eEh_0=0$, conjugating by $G_0$ and summing the Fourier
idempotents would give $Eh_0=0$, contrary to $Ec_0\ne0$.
Thus the original block in the corner covers a conjugate of
$d_0$ also covered by $c_0$. The groups above this common
normal subgroup have indices prime to $p$ on both sides.
Normal-block defect intersection identifies its defect groups
with theirs. The scalar pushout identifies the projected
defect groups on this lower group: any two $p$-lifts of a
given $p$-subgroup across its central $p'$-kernel are
conjugate, and the averaged scalar idempotent selects precisely
the prescribed block on the lower algebra.

This proves the
defect assertion for the specified block.
\end{proof}

\subsubsection{The exact diagonal kernel on a component block}

There is a useful distinction between a diagonal element stabilizing
a component block and one acting inner on its integral order.
Write $D_0=G_{\mathrm n}/U=\Delta_{p'}$. Let $\widetilde b$
be a block of $G_1$ with primary symbol
$\{([\alpha_i],m_i,\kappa_i)\}$, where brackets denote
$Q=\epsilon q$-power orbits and $\kappa_i$ is the core at
odd $p$. Let $S_1\le\widehat D_0=\Irr(D_0)$ be the group of
rational $p'$-scalars preserving the weighted symbol with its
cores. At two let $S_0\le S_1$ fix each primary orbit as a set.

At odd $p$, with $e_0=\operatorname{ord}_p(Q)$, require
instead that a member of $S_0$ preserve the $Q^{e_0}$-orbit
of $\alpha_i$ at each positive-weight position. This imposes
no extra condition at a position of weight zero.

\begin{lemma}\label{taf:count}
For every $n\ge2$, the block $\widetilde b$ covers exactly $|S_0|$ blocks of $U$.
\end{lemma}

\begin{proof}
Let $\mathbf G=\mathrm{GL}_n$ and $\mathbf U=\mathrm{SL}_n$ with the
Frobenius map $F$ such that $G_1=\mathbf G^F$ and $U=\mathbf U^F$, and
use $(\mathbf G,F)$ as its own dual. Write $\mathrm{GL}_m(Q^d)$ for
$\mathrm{GL}^{\epsilon^d}_m(q^d)$. The $p'$-mark of $\widetilde b$ is then
an element $s\in G_1$ whose primaries $[\alpha_i]$ have lengths $d_i$ and
multiplicities $m_i$. The centralizer $\mathbf R=C_{\mathbf G}(s)$ is a
Levi subgroup with $R=\mathbf R^F\cong\prod_i\mathrm{GL}_{m_i}(Q^{d_i})$,
and $s$ defines a linear character $\hat s$ of $R$.

Let $e_i$ be the
order of $Q^{d_i}$ modulo $p$. By Brou\'e, (3.4), Theorem~(3.9) and
Theorem~(4.10)~\cite{ref-888ec0ce}, a character
$\pm R^{\mathbf G}_{\mathbf R}(\hat s\chi_\nu)$ of $\mathcal E(G_1,s)$,
with $\chi_\nu=\bigotimes_i\chi_{\nu_i}$ unipotent, lies in $\widetilde b$
exactly when each $\nu_i$ has $e_i$-core $\kappa_i$, with every
$\kappa_i$ empty if $p=2$. For a rational
scalar $\zeta$ let $\hat\zeta$ be the linear character of $G_1/U$
attached to $\zeta$ by determinant duality. By Cabanes--Enguehard,
Proposition~8.26~\cite{ref-b90d1328}, we have
$\hat\zeta\,\mathcal E(G_1,t)=\mathcal E(G_1,\zeta t)$ for every
semisimple $t\in G_1$.

Suppose first that $p=2$. Then $q$ is odd, and $\Irr(\widetilde b)=\mathcal E_2(G_1,s)$
by Brou\'e, Theorem~(3.9) and the remark following it. Let $\bar s$ be
the image of $s$ in the dual group $\mathbf G/Z(\mathbf G)$ of
$\mathbf U$. By Brou\'e--Michel, Theorem~2.2~\cite{ref-c23c4fb7}, the
characters in $\mathcal E_2(U,\bar s)$ are those of a central idempotent
$e^U_{\bar s}$ of $\mathcal OU$. By Bonnaf\'e--Dat--Rouquier, Lemma~7.4~\cite{ref-8af432a8}, $e^U_{\bar s}$
is the sum of the idempotents of the sets $\mathcal E_2(G_1,t)$, where $t$
runs over representatives of the $G_1$-classes of rational elements of
odd order whose images are rationally conjugate to $\bar s$.

Lang's
theorem on the connected scalar kernel gives a rational preimage in
$G_1$ of each conjugator in $(\mathbf G/Z(\mathbf G))^F$. After
conjugation we may therefore take $t$ with image $\bar s$. Then
$t=\zeta s$ for a rational scalar $\zeta$ of odd order, and
$\mathcal E_2(G_1,\zeta s)=\hat\zeta\Irr(\widetilde b)$ is the character
set of a block of $G_1$. The idempotent equality shows that an
irreducible character of $G_1$ lies in one of these blocks exactly when its restriction has a constituent in
$\mathcal E_2(U,\bar s)$.

Every irreducible character of $U$ occurs on
restriction by Frobenius reciprocity, and each $\hat\zeta$ is trivial
on $U$. Hence $\widetilde b$ covers precisely the blocks of $U$ in
$\mathcal E_2(U,\bar s)$ by Navarro, Theorem~9.2~\cite{ref-d269d4db}. Let
$R_0=R\cap U$ and let $N$ be the set of $g\in N_U(\mathbf R)$ with
$gsg^{-1}\in Z(\mathbf G)s$. Since $\det R=\Delta$ and the semisimple
classes of $G_1$ are determined by eigenvalues,
$g\mapsto gsg^{-1}s^{-1}$ maps $N$ onto $S_1$ with kernel $R_0$. By
Bonnaf\'e--Dat--Rouquier, (7.

1), $N$ is the stabilizer in
$N_U(\mathbf R\cap\mathbf U)$ of the idempotent of
$\mathcal E_2(R_0,\bar s)$. As $N/R_0$ is cyclic, by Ruhstorfer,
Theorem~2~\cite{ref-669e1a1f}, and Bonnaf\'e--Dat--Rouquier, Examples~7.9
and~7.10, the blocks of $U$ in $\mathcal E_2(U,\bar s)$ correspond
bijectively to the blocks of $N$ covering blocks in
$\mathcal E_2(R_0,1)$. Since the components of $\mathbf R\cap\mathbf U$
have type $A$, the set $\mathcal E_2(R_0,1)$ consists of the characters
of the principal block of $R_0$ by Cabanes--Enguehard,
Theorem~13~\cite{ref-c6ad3313}.

Therefore, by Ruhstorfer,
Lemma~2.4~\cite{ref-df62c549}, $\widetilde b$ covers exactly
$|C_N(D)R_0:R_0|$ blocks of $U$, where $D$ is a Sylow $2$-subgroup of
$R_0$.

It remains to show that $C_N(D)$ maps onto $S_0$. Let $g\in N$ map to
$\zeta\in S_1\setminus S_0$. Then $g$ sends the eigenspace of $s$ for
$\beta$ to that for $\zeta^{-1}\beta$. Some $\langle\zeta\rangle$-orbit
of primaries has odd length at least three, and its primaries have the
same $m_id_i$. The element of $Z(R)$ that is $-1$ on the eigenspaces of
$s$ for the eigenvalues in two primaries of the orbit and $1$ elsewhere
has determinant $1$. So it is a central involution of $R_0$, and it lies
in $D$.

It is not centralized by
$g$, since a cycle of odd length at least three preserves no set of two
points. Hence $C_N(D)$ maps into $S_0$. Conversely let $\zeta\in S_0$
have order $r$. Choose a basis diagonalizing $s$, with coordinates $(\beta,k)$ for
$\beta\in[\alpha_i]$ and $1\le k\le m_i$, and eigenvalue $\beta$ at
$(\beta,k)$. Let $\dot w$ be the permutation matrix sending $(\beta,k)$
to $(\beta^Q,k)$. Let $F_0$ raise the entries to the $q$-th power,
followed by inverse transpose if $\epsilon=-1$, and write
$F_1=\operatorname{Int}(\dot w)F_0$.

In the chosen basis $F$ differs
from $F_1$ by an inner automorphism. Since $F$ and $F_1$ fix $s$, we
have $F=\operatorname{Int}(h)F_1$ for some $h\in\mathbf R$.
Lang's theorem for $F_1$ on the connected group $\mathbf R$ gives a
change of basis in $\mathbf R$ after which $F=F_1$. As $\zeta^Q=\zeta$, the permutation matrix
$\pi$ of $(\beta,k)\mapsto(\zeta^{-1}\beta,k)$ commutes with $\dot w$.
It is fixed by $F_0$, so $\pi\in G_1$, and $\pi s\pi^{-1}=\zeta s$. Its
cycles have the odd length $r$, so $\det\pi=1$ and $\pi\in N$.

On each
factor $\mathrm{GL}_{m_i}(Q^{d_i})$ of $R$, the matrix $\pi$ centralizes
the subgroup $\mathrm{GL}_{m_i}(Q^{d_i/r})$ of elements constant on the
$\langle\zeta\rangle$-orbits of eigenvalue blocks. Its index is odd,
since $(x^r-1)/(x-1)$ is odd for every odd integer $x$. Therefore $\pi$
centralizes a Sylow $2$-subgroup of $R$, and some $R_0$-conjugate of
$\pi$ lies in $C_N(D)$ and maps to $\zeta$.

Suppose now that $p$ is odd. Let $e$ be the order of $q$ modulo $p$, and set
$w_i=(m_i-|\kappa_i|)/e_i$ and $n_0=\sum_id_i|\kappa_i|$. By
Brou\'e--Malle--Michel, Theorem~3.2 and its proof in type
$A$~\cite{ref-ca5435fa}, the characters $\chi_\nu$ with each $\nu_i$ of
$e_i$-core $\kappa_i$ are the constituents of
$R^{\mathbf R}_{\mathbf R_1}(\varphi)$ for a unipotent $e$-cuspidal pair
$(\mathbf R_1,\varphi)$ of $\mathbf R$. In this pair
$\mathbf R_1^F\cong\prod_i\mathrm{GL}_{|\kappa_i|}(Q^{d_i})\times
\mathrm{GL}_1(Q^{d_ie_i})^{w_i}$, and $\varphi$ is given by the cores.

As $s$
is central in $\mathbf R$, the pair $(\mathbf R_1,\hat s\varphi)$ is
$e$-Jordan-cuspidal. By Kessar--Malle,
Proposition~2.4~\cite{km-lusztig-blocks}, so is the pair
$(\mathbf H,\psi)$ of $\mathbf G$ with
$\mathbf H=C_{\mathbf G}(Z^\circ(\mathbf R_1)_{\Phi_e})$ and
$\psi=\pm R^{\mathbf H}_{\mathbf R_1}(\hat s\varphi)$. The $\Phi_e$-part
of a torus $\mathrm{GL}_1(Q^k)$ is nontrivial exactly when $e_0\mid k$,
and then its centralizer on the $k$ coordinates of the torus is
$\mathrm{GL}_{k/e_0}(Q^{e_0})$. Moreover $e_0\nmid d_i$ when
$\kappa_i\ne\varnothing$, since then $e_i>1$.

Hence
$H=\mathbf H^F\cong\mathrm{GL}_{n_0}(Q)\times
\prod_i\mathrm{GL}_{d_ie_i/e_0}(Q^{e_0})^{w_i}$. By Denoncin,
Section~3.1~\cite{ref-c23fbb6b}, Jordan decomposition on such groups is
given by $\pm R(\hat s\,\cdot)$. Thus on the first factor $\psi$ is
labelled by the element $s_0$ with the primaries $[\alpha_i]$ of
multiplicities $|\kappa_i|$ and by the cores $\kappa_i$. On each other
factor its label has the $Q^{e_0}$-power conjugates of one element of
$[\alpha_i]$ as simple eigenvalues. By Enguehard,
Proposition~5.3~\cite{ref-96b07456}, Jordan decomposition commutes with
Lusztig induction from $\mathbf H$ to $\mathbf G$, since by
Bonnaf\'e--Michel, Theorem~3.8(4)~\cite{ref-92238cf1}, the Mackey formula
holds in type $A$ for every $q$, including $q=2$.

As
$C_{\mathbf H}(s)=\mathbf R_1$, the constituents of
$R^{\mathbf G}_{\mathbf H}(\psi)$ are the characters
$\pm R^{\mathbf G}_{\mathbf R}(\hat s\chi_\nu)$ with $\chi_\nu$ a
constituent of $R^{\mathbf R}_{\mathbf R_1}(\varphi)$, so they lie in
$\widetilde b$.

Let $H_0=H\cap U$ and let $\psi_0$ be a constituent of
$\psi|_{H_0}$. By Kessar--Malle,
Lemma~2.3~\cite{km-lusztig-blocks}, the pair
$(\mathbf H\cap\mathbf U,\psi_0)$ of $\mathbf U$ is $e$-Jordan-cuspidal,
and $\psi_0$ lies in the series of a $p'$-element by Cabanes--Enguehard,
Proposition~15.6(i)~\cite{ref-b90d1328}. By Kessar--Malle, Lemma~3.8 and
Theorem~3.14(a)~\cite{km-lusztig-blocks}, $\widetilde b$ covers the block
$b(\psi_0)$ of $U$ containing the constituents of
$R^{\mathbf U}_{\mathbf H\cap\mathbf U}(\psi_0)$. As $\det H=\Delta$, we
have $G_1=UH$. By Navarro, Corollary~9.3~\cite{ref-d269d4db}, every block of $U$ covered by
$\widetilde b$ is therefore $b({}^x\psi_0)$ for some $x\in H$. Suppose
that $b({}^x\psi_0)=b(\psi_0)$. Since $p$ is odd and good for
$\mathbf U$, we have ${}^x\psi_0={}^y\psi_0$ for some
$y\in N_U(\mathbf H\cap\mathbf U)$ by Kessar--Malle,
Theorem~3.14(e)~\cite{km-lusztig-blocks}.

Write the natural module as the direct sum of the subspaces on which
the factors of the Levi subgroup $\mathbf H$ act, and choose bases of
these subspaces. A factor $\mathrm{GL}_f(Q^{e_0})$ of $H$ comes from
$e_0$ subspaces of dimension $f$ permuted cyclically by $F$.
When $n_0>0$, the factor $\mathrm{GL}_{n_0}(Q)$ comes from one
$F$-stable subspace of dimension $n_0$.
For $e_0=1$ every $e_i=1$, so the cores are empty and $n_0=0$.
Let $\dot\tau$ permute the subspaces along these cycles, preserving the
chosen bases.

In unitary type let $\Omega$ act on each
subspace of dimension $f$ by the antidiagonal matrix $\Omega_f$ with
entry $(-1)^{k+1}$ in row $k$.
With $F_0$ as in the case $p=2$, in these bases we may take
$F=\operatorname{Int}(\dot\tau)F_0$ in linear type and
$F=\operatorname{Int}(\dot\tau\Omega)F_0$ in unitary type. The original $F$ is the indicated
endomorphism followed by conjugation by an element of $\mathbf H$,
since both have the same type and induce the same permutation of
the subspaces.
Lang's theorem on the connected group $\mathbf H$ gives the required
change of bases.

Write $y=h\pi$ with $h\in H$, where $\pi$ permutes these
subspaces as $y$ does and preserves the chosen bases. Indeed $y$ normalizes $\mathbf H$
since $\mathbf H=Z(\mathbf G)(\mathbf H\cap\mathbf U)$.
Its permutation commutes with that of $\dot\tau$ and preserves dimensions, so $\pi$
commutes with $\dot\tau$ and, in unitary type, with $\Omega$. Thus $F(\pi)=\pi$.
On the factors of $H$, $\pi$ permutes equal cycles and rotates
them. On a factor $\mathrm{GL}_f(Q^{e_0})$ a rotation acts by a power of
$\phi_f=F_0$ in linear type and of
$\phi_f=\operatorname{Int}(\Omega_f)F_0$ in unitary type.

The factor is the fixed group of $\phi_f^{e_0}$. In unitary type it
is therefore linear for even $e_0$ and unitary for odd $e_0$.
When $e_0>1$ the subspace of dimension $n_0$, if present, is fixed pointwise
by $\pi$.

Write $H=\prod_j H_j$ for the factors of $H$ and
$\psi=\bigotimes_j\psi_j$. Let $K_j$ be the special linear or
special unitary subgroup of $H_j$ and let $K=\prod_j K_j$.
Each $H_j/K_j$ is cyclic, so $\psi_j|_{K_j}$ is multiplicity-free
and hence so is $\psi|_K$. For the factors $\mathrm{GL}_f(Q^{e_0})$ with a given $f$, choose one representative of each
$H_j$-orbit on $\Irr(K_j)$ equivariantly under $\phi_f$, using
the same choices on equal cycles. Such choices exist by
Cabanes--Sp\"ath, Theorem~4.1~\cite{ref-d21d3351}, since $\phi_f$ lies in
their group of field and graph automorphisms.

Indeed their
stabilizer equality gives a representative fixed by the stabilizer
of its orbit in $\langle\phi_f\rangle$, and its translates give
the choices on the other orbits. For $f=1$ the special group is
trivial. Choose any representatives for the factor $\mathrm{GL}_{n_0}(Q)$.
In each factor take the representative occurring in
$\psi_j|_{K_j}$. Their tensor product $\xi$ lies under exactly
one constituent $\eta$ of $\psi|_{H_0}$ by multiplicity-freeness
on $K$.

The constituents of $\psi|_{H_0}$ form one $H$-orbit. Since $y$
normalizes $H$ and sends $\psi_0$ to ${}^x\psi_0$, it preserves
this orbit, as does $\pi$. Hence $\pi$ preserves the constituents
of $\psi|_K$. Projecting these constituents to the factors and
using the equivariant choices shows that $\pi$ fixes $\xi$ and thus
$\eta$. Since $[\pi,H]\subseteq H_0$ by the determinant, $\pi$
commutes with the $H$-action on the constituents of $\psi|_{H_0}$
and fixes them all.

Finally $\det h=(\det\pi)^{-1}$. If $\det\pi\ne1$, then $\det\pi=-1$ and $\pi$
moves a subspace of odd dimension $f$, since an exchange of two
subspaces of dimension $f$ has determinant $(-1)^f$. On the
corresponding factor of $H$ a scalar $z$ has determinant
$(z^{1+Q+\cdots+Q^{e_0-1}})^f$ in $G_1$. The power inside parentheses maps
the cyclic group of order $|Q^{e_0}-1|$ onto $\Delta$ of order
$|Q-1|$. Choose $z$ with image $-1$. Its scalar on this factor
and the identity elsewhere give a central element of $H$ with
determinant $-1$. Thus $h\in Z(H)H_0$ for either sign of $\det\pi$,
so $h$ fixes each constituent as well. We obtain
${}^x\psi_0={}^y\psi_0=\psi_0$.

Consequently
$\widetilde b$ covers as many blocks of $U$ as
$\psi|_{H_0}$ has constituents. As $H/H_0\cong\Delta$
is cyclic, their number is the number of rational scalars $\zeta$ with
$\hat\zeta\psi=\psi$. On each factor of $H$ the restriction of
$\hat\zeta$ is attached to $\zeta$ by determinant duality, since the norm
is dual to the inclusion of scalars. By Denoncin, Proposition~3.5~\cite{ref-c23fbb6b}, and
since $\zeta^Q=\zeta$, we have $\hat\zeta\psi=\psi$ exactly when $\zeta$
permutes the primaries of $s_0$ preserving their cores and fixes the
$Q^{e_0}$-orbit of $\alpha_i$ whenever $w_i>0$.

Such $\zeta$ has order
prime to $p$, since the labels have order prime to $p$, and it fixes the
primaries of positive weight. It therefore permutes those of weight zero,
preserving their cores and multiplicities, so it lies in $S_0$.
Conversely every element of $S_0$ satisfies both conditions.
\end{proof}

\begin{proposition}\label{taf:ramification}
If $b$ is one of the $U$-blocks covered by $\widetilde b$
and $I=(G_{\mathrm n})_b$, then, under determinant duality,
\[
         I/U=S_0^\perp,\; I[b]/U=S_1^\perp .
\]
In particular the effective cyclic order on $b$ is
$|S_1:S_0|$ and is attained on its ordinary characters.
\end{proposition}
\begin{proof}
By \textup{Lemma~\ref{taf:count}}, exactly $|S_0|$ blocks of $U$ are covered by
$\widetilde b$. They form one $G_1$-orbit.
Since $G_1/U$ is cyclic and this orbit has $p'$-length,
$G_{\mathrm n}$ is transitive on it too. This proves the first
formula. Choose a character $\widetilde\chi$ in the ordinary
series of the $p'$-mark with identical partition choices on
each $S_1$-orbit of primaries and with the prescribed core
on each.

Such a partition exists by adding the required hooks
to the core. Its full determinant-twist stabilizer is $S_1$:
a $p'$-twist outside $S_1$ changes the block and a nontrivial
$p$-twist leaves the $p'$-series. This uses the ordinary
parametrization and determinant action of
Denoncin, Section~3.1 and Proposition~3.5~\cite{ref-c23fbb6b}, with the
block distribution of Fong--Srinivasan, Theorems~(5D)
and~(7A)~\cite{ref-7f75bdb7}, for odd $p$, and of
Brou\'e, (3.4) and Theorem~(3.9)~\cite{ref-888ec0ce}, for $p=2$.

Multiplicity-free restriction at cyclic index, with constituent
count the twist stabilizer order, gives an irreducible
$\widetilde\chi|_{G_{\mathrm n}}$. Its block $c_0$ is the
only block under $\widetilde b$, since all covered blocks are
conjugate. Conversely $G_1/G_{\mathrm n}$ is a $p$-group,
so $\widetilde b$ is the only cover of $c_0$.
Thus $S_1$ is the determinant stabilizer of $c_0$. Let $f$
be its Fong--Reynolds correspondent in $\mathcal O Ib$.
Induction commutes with the determinant twists, and every
character of $I/U$ extends to $D_0$.

The stabilizer of
$f$ in $\widehat{I/U}$ is therefore the restriction $S_1|_I$,
with kernel $S_0$. Put $I_1/U=S_1^\perp$. Invariance under
$S_1|_I$ puts $f$ in $\mathcal O I_1b$ by homogeneous
degree separation. Its distinct twists there run over the dual
of $I_1/U$; their idempotents are orthogonal and their sum is
$b$, since the sum is fixed by the dual and lies in the neutral
primitive block. Hence
\[
  \mathcal O Ub\xrightarrow{\ \sim\ }(\mathcal O I_1 b)f,\;
  x\longmapsto xf,\; y\longmapsto
                    \sum_{\eta\in\widehat{I_1/U}}\eta(y)
\]
are inverse maps. The unit $gf$ implements $g\in I_1$ on
the right, and hence conjugation by $g$ is inner on the left.

Finally $\widetilde\chi|_U$ has $|S_1|$ constituents.
They form one $G_{\mathrm n}$-orbit and meet all $|S_0|$
lower blocks. The $|S_1:S_0|$ constituents in $b$ form one
$I$-orbit, on which an integral inner automorphism acts
trivially. This gives the reverse index bound.
\end{proof}

On a central quotient $U/K$, all the preceding implementing
units descend with their inverses. The effective order can be
used as an upper bound after quotienting. For instance take
an individual compatible block $C$ above a block $b'$ of
$U/K$ in an intermediate tame diagonal group. If the
diagonal inertia maps to a subgroup of order $j_0$ in
$(S_1/S_0)^\vee$, then $k(C)\le j_0 k(b')$ at common
defect. Indeed on the inverse image of the indicated kernel
the quotient over the component and its prescribed centre is
cyclic of $p'$-order $r$.

An inner correction gives a
centralizing unit $v$ in the generating degree. Its $r$-th
power is a unit of the complete local centre, and has an
$r$-th root by Hensel's lemma. Thus the corrected extension
order is $\mathcal O(U/K)b'\otimes\mathcal O C_r$.
Above the selected primitive factor in this product the remaining
inertia has order at most $j_0$, giving the assertion by
Clifford theory. If $j_0=1$ the block equivalence is integral.

\subsubsection{A simultaneous return on the determinant kernel}

We give a second description of the determinant step in
\textup{Lemma~\ref{typ:primary}}. Its advantage is that one starts with
the ordinary matrix Frobenius in either sign and retains all the
marked returns at once. For a semisimple $p'$-mark $s$ let $R$
be the rational points of a primal $F$-stable Levi dual to the
full centralizer of $s$, as in that lemma, and put
$C=\Delta_p$, written additively in gradings. For the identity
projective mark we may use the scalar lift and $R=G_1$.

The determinant on $R$ is onto $\Delta$: on a rational
cycle of length $d$ this follows from the surjective norm
$x\mapsto x^{(Q^d-1)/(Q-1)}$. Thus $G_1=G_{\mathrm n}R$.
Hence a representative carrying $R$ and the linear character of $R$ dual to $s$
to another such pair can be chosen in $G_{\mathrm n}$. The stabiliser
of the first pair in $G_{\mathrm n}$ is $T=G_{\mathrm n}\cap R$, as in the proof
of \textup{Lemma~\ref{typ:primary}}.
For $e\in E$ in \textup{Lemma~\ref{taf:grade}} the determinant character $\eta_e$
also multiplies the transported character.

\begin{lemma}\label{taf:grade}
Let $s$ be a semisimple $p'$-element whose full dual centralizer
is the dual Levi of $R$. Let $\widetilde b$ be a block of $G_1$ in
$\mathcal E_p(G_1,s)$ and $\widetilde b_R$ its
Bonnaf\'e--Dat--Rouquier correspondent. For a parabolic with
unipotent radical $\mathbf V$ and $F$-stable Levi with rational
points $R$, write
\[
 \mathcal M=\widetilde b\,H_c^{\dim Y_{\mathbf V}}
       (Y_{\mathbf V},\mathcal O)\,\widetilde b_R .
\]
Write $\mathcal M_v$ for its part on the fibre of
$g\mathbf V\mapsto(\det g)_p$ over $v\in C$.
Fix a block $c_0$ of $G_{\mathrm n}$ covered by $\widetilde b$.

Let $E$ be a finite $p'$-group of marked returns stabilizing $c_0$.
In their given extension by $T$ choose representatives $j_e$, with
$j_1=1$ and $j_ej_d=l_{e,d}j_{ed}$, $l_{e,d}\in T$.
Write $\sigma_e$ for the geometric action, including its
determinant-neutral conjugation returning the Levi, and $\eta_e$
for the determinant character multiplying the transported character.
It is trivial on $C$ and satisfies $\eta_e^*\,{}^{\sigma_e}s=s$,
where ${}^{\sigma_e}s$ denotes the transported dual label and
$\eta_e^*$ the central element of the dual group corresponding to
the linear character $\eta_e\circ\det$.

On the group algebra the return acts by
\[
       \phi_e(x)=\eta_e(\det\sigma_e(x))^{-1}\sigma_e(x).
\]
Thus $\phi_e(c_0)=c_0$ and
$\phi_e\phi_d=\operatorname{Int}(l_{e,d})\phi_{ed}$.

There exist $v\in C$ and a block $f$ of $T$ such that
$c_0\mathcal M_v f$ gives a Morita equivalence between
$\mathcal O G_{\mathrm n}c_0$ and $\mathcal O Tf$.
The group $(Z_1\cap G_{\mathrm n})_p$ acts equally on its two sides.
There are invertible maps $F_e$ on this bimodule with
$F_e(xmy)=\phi_e(x)F_e(m)\phi_e(y)$ and
\[
 F_eF_d=\beta(e,d)F_{l_{e,d}}F_{ed},\;
 F_l(m)=lml^{-1}\;(l\in T),
\]
where $\beta$ is a $2$-cocycle on $E$ with values in a finite
cyclic $p'$-subgroup of $\mathcal O^\times$.
\end{lemma}
\begin{proof}
Take the top Deligne--Lusztig bimodule $\mathcal M$ in the
relative centralizer case, cutting by the full matrix block and
its unique full Levi mate.

The two ungraded inputs here are the
Morita equivalence in the full-centralizer case and the individual
isomorphism after changing the parabolic at the returned series.
They follow from
Bonnaf\'e--Dat--Rouquier, Theorems~7.2 and~7.7~\cite{ref-8af432a8} and
Ruhstorfer, Theorems~2.27--2.28~\cite{ref-3b9d172f}. On a variety with unipotent
radical $\mathbf V$ the condition
$g^{-1}F(g)\in\mathbf V F(\mathbf V)$ implies that $\det g$
is rational. The open and closed fibres of $(\det g)_p$ grade
$\mathcal M$ by $C$ on both sides. Both full block
idempotents have degree zero: all determinant twists from
$\widehat C$ fix them on reduction, hence on integral lifting,
and distinguish the full determinant degrees in characteristic
zero.

Both block orders are strongly graded, each determinant
degree being represented by a group unit times the block idempotent.

The marked geometric map returns the primary Levi after a rational
conjugation, which can be chosen in $G_{\mathrm n}$ by surjectivity
of the determinant on $R$. Transport by $\sigma_e$ sends the variety
to the one for $\sigma_e(\mathbf V)$ (Ruhstorfer,
Lemma~2.23~\cite{ref-3b9d172f}). On the transported variety
multiply the cohomology of the fibre $\det g=u$ by $\eta_e(u)^{-1}$.
If $m$ lies over $u$, then $\sigma_e(x)\,m\,\sigma_e(y)$ lies over
$\det\sigma_e(x)\,u\,\det\sigma_e(y)$, so its scalar changes by
$\eta_e(\det\sigma_e(x))^{-1}\eta_e(\det\sigma_e(y))^{-1}$.

The resulting
map intertwines $\phi_e$ on both sides, including on unitary factors.
The dual Levi label returns to $s$, so the two cohomology modules
in this series are isomorphic by parabolic independence (Ruhstorfer,
Theorem~2.27~\cite{ref-3b9d172f}). Since $G_1/G_{\mathrm n}$
is a $p$-group, $\widetilde b$ is the unique cover of $c_0$ and is
fixed. The centre correspondence fixes its right mate. We obtain
an ungraded simultaneous intertwiner $F_e$ of $\mathcal M$ for each
$e\in E$.

Here is an explicit descent argument that permits the right
neutral mate to be chosen. Let $\Lambda\le C$ be the degrees
of homogeneous invertible ordinary bimodule endomorphisms of
$\mathcal M$. Both transported gradings are changed by the
same automorphism $\alpha_e$ of $C$. Project $F_e$ into
summands $F_{e,i}$ taking degree $x$ to $\alpha_e(x)+i$.
They all intertwine the same automorphisms. Since
$\sum_i F_e^{-1}F_{e,i}=1$ in the local endomorphism ring
of the primitive bimodule, namely the block centre, one summand
is invertible.

Its shift is unique modulo $\Lambda$, since
postcomposing with a homogeneous bimodule unit accounts for every
other invertible choice. In particular $\Lambda$ is
$\alpha_e$-invariant. When composing two representatives of
returns, their discrepancy in the base acts on both sides by
the same Levi element $l$. Its prescribed operator
$v\mapsto lvl^{-1}$ has degree zero. The determinant character
in this discrepancy is trivial on the prime-to-$p$ part by the
marking law and on $C$ by the chosen inflation.

This is where
the use of the common matrix section, with its actual multiplication,
enters. The class $\bar i_e\in C/\Lambda$ consequently satisfies
\[
                  \bar i_{ed}=\bar i_e+\alpha_e(\bar i_d).
\]
The coset $\bar v=|E|^{-1}\sum_e\bar i_e$ is fixed by the
affine action $x\mapsto\bar i_e+\alpha_e(x)$, since $|E|$
is invertible on $C/\Lambda$. Fix a lift $v$. Composing each
intertwiner with an ordinary homogeneous unit of the appropriate
degree in $\Lambda$ now makes it preserve $\mathcal M_v$.
Every $\mathcal M_v$ implements a Morita equivalence in neutral
degree.

Indeed one applies the graded equivalence to the induced
graded module over the strong grading and takes its degree $v$;
the inverse construction takes degree $-v$ of the dual bimodule.
Equivalently their two neutral tensor identities follow by
transporting the homogeneous factors by degree units. Cutting by
the prescribed left idempotent selects one right idempotent, stable
under all the returns. Let $\vartheta$ be the linear $p'$-character of $R$ dual to $s$.

If $p=2$ or $p\mid Q-1$, then $\widetilde b_R=\vartheta B_0(R)$
and $f=\vartheta|_T B_0(T)$, as in the proof of \textup{Lemma~\ref{typ:primary}}.
For odd $p\nmid Q-1$ we have $C=1$ and $T=R$, so $f=\widetilde b_R$.

On this bimodule common central scalars act identically on both
sides. Quotient by their relations on the module and its inverse.
The balanced tensor identities descend, so the result is again
a primitive Morita equivalence over the quotient orders. In
particular restriction to the neutral scalar character for the
central $p$-subgroup uses this common quotient on both sides.
The finitely many simultaneous intertwiners need not themselves
multiply as $E$. Take the group of all such pairs (return,
intertwiner), and divide by the prescribed diagonal operators of
the normal Levi base.

These form a normal subgroup by
semilinearity. The kernel over $E$ is the unit group of the
local block centre, split as scalar residue units and principal
units by Teichm\"uller lifting. Raising to $|E|$ is invertible
on the principal units by Hensel, so their positive-degree
cohomology vanishes. The factor set may thus be chosen scalar,
with values in a finite cyclic $p'$-group. The proof of \textup{Lemma~\ref{typ:primary}}
constructs a separate bimodule and with it verifies all hypotheses
of \textup{Lemma~\ref{lv:fourier}}.

\textup{Lemma~\ref{lv:fourier}} then gives a block
Morita equivalent over the residue field to the block $B$ of $X$.
\end{proof}

For later use, there is a related integral observation which is
sometimes convenient before making the central quotient. Suppose
that $\mathcal B$ is a block order strongly graded by a finite
abelian $p$-group $C'$, that $\mathcal B_0$ is a primitive
block order, and that a unit $u$ of $\mathcal B$ induces an
automorphism $\sigma$ on $\mathcal B_0$. If the class of
$\sigma$ in $\Out(\mathcal B_0)$ has $p'$-order, then it
is trivial. To see this, write $u=\sum u_g,\ u^{-1}=\sum v_g$.
For $x\in\mathcal B_0$, one has $u_gx=\sigma(x)u_g$
and $v_gx=\sigma^{-1}(x)v_g$.

Thus the terms in
$1=\sum_g u_gv_{g^{-1}}$ belong to $Z(\mathcal B_0)$.
Its locality gives an invertible product. The corresponding
$u_g$ has a right inverse and, by finite dimensionality over
the fraction field, a two-sided inverse. Therefore
$u_g^{|C'|}\in\mathcal B_0^\times$ implements
$\sigma^{|C'|}$. Its outer class has both $p$-power and
$p'$-order. This proof allows a power of the actual lift to
be an inner operator from the neutral group.

\subsubsection{Fourier projection of the ordinary labels}

For use with \eqref{typ:fourier}, we give the signed normalization
which simultaneously tracks determinant twists and the character
of the common scalar. Assume $p=2$ or $p\mid Q-1$.
For a rational primary of degree $a$, put $v=Q^a$,
$A_v=|v-1|_p$, $c=|Q-1|_p$ and
\[
     s_a=\frac{Q^a-1}{Q-1},\;
     u_a=\frac{s_a}{A_v/c}.
\]
The integer $u_a$ is a signed $p$-adic unit. Choose
generators $\gamma_c=\gamma_{A_v}^{A_v/c}$. With basic
pairing $(r,j)\mapsto\exp(2\pi\mathrm i rj/c)$ on
the ambient torus, pair the local label $\gamma_{A_v}^r$
with the local group element $\gamma_{A_v}^j$ by
$\exp(2\pi\mathrm i u_a rj/A_v)$.

Restriction to a physical
scalar $\gamma_c^j$ now pairs against
$\gamma_c^{u_a r}=(\gamma_{A_v}^r)^{s_a}$. Conversely the
dual of the physical determinant norm is ordinary diagonal
inclusion of rational twists in the local label group. In
particular a scalar twist of order $t$ is a translation
through the full subgroup of order $t$ in every primary,
including nonsplit primaries in unitary type. Norms for
successive extensions compose since their signed exponents
multiply.

Let $J_0$ be the inertia in \textup{Lemma~\ref{typ:fixed}}. If
$H\le J_0$, the order $d$ of any test character on the
common scalar is unchanged at an orbit of $H$. Indeed the local
character at its representative is $(\xi\circ N_a)^{|O|}$
where $N_a(x)=x^{s_a}$ is onto and $(p,|O|)=1$.
Here the signed global power fixes $\mu_c$: it is trivial
modulo $p$, and the image on $\mu_c$ has $p'$-order.
At two the entire group of units on $\mu_c$ is a two-group.

For clarity, if $\xi_0$ is a character of the $p$-part
of the local torus of order $d$, consider the orbit product
for decorations weighted by their determinant character. For
a fixed partition part of size $j$, its contribution to
the logarithm at degree $jr$ is
\[
  \frac1r \sum_{x^{v^r-1}=1,\ |x|\text{ a }p\text{-power}}
                    \xi_0^j\bigl(x^{(v^r-1)/(v-1)}\bigr).
\]
In fact an orbit of length $a\mid r$ contributes its $a$
points, and the norm in this sum is the product around that
orbit raised to $r/a$. The cyclic norm is onto, so this
sum vanishes unless $d\mid j$, when it is the unsigned
coefficient.

Exponentiation leaves exactly the unweighted
series with its variable raised to $d$. In the preceding
translation quotient $x\mapsto x^t$, the product over the
roots of $x^t=y$ is $(-1)^{t-1}y$. For odd $p$ the
sign is one. At two it gives a constant sign with exponent
divisible by $m_i/t$, and any surviving nontrivial test
requires the even number $d$ to divide $m_i/t$.
These identities give exactly the local factor
$K_v(m_i/(td))$ in \eqref{typ:fourier}.

\subsubsection{The marked stabilizer in a core block}

When $p$ is odd and $p\nmid Q-1$, there is no determinant
$p$-group, but a stationary geometric operator can act
nontrivially on the torus colors inside a positive primary. We
spell out how its kernel on colors enters the bound for a single
upper block. Set $v_i=Q^{d_i}$,
$e_i=\operatorname{ord}_p(v_i)$, $a_i=|v_i^{e_i}-1|_p$,
and $w_i=(m_i-|\kappa_i|)/e_i$. Opposite signs and $e_i=1$
are both allowed. We remove the central $p'$-mark as in
\textup{Lemma~\ref{typ:primary}}, retaining the new character on the
correcting central kernel.

In the $i$-th primary take a fixed space $V_{i,0}$ of dimension
$|\kappa_i|$ and $w_i$ identical basic torus spaces of
dimension $e_i$, orthogonal in unitary type. A defect group is
\[
 D_i=C_{a_i}^{\,w_i}\rtimes T_i,\;
                    T_i\in\operatorname{Syl}_p(\mathfrak S_{w_i}).
\]
This acts trivially on $V_{i,0}$. On each basic space it
contains a torus generator without fixed vectors, so the fixed
space of $D_i$ is precisely $V_{i,0}$. The normalizer
preserves that space. The canonical character on $D_i C_{R_i}(D_i)$
is the defect-zero unipotent character $\chi_{\kappa_i}$ on
the fixed space and is trivial on the moving part: the basic
torus mark is one, and its powers in the wreath construction
retain the trivial character, by
Fong--Srinivasan,
Lemma~(5C) and Theorem~(5D), pp.

~135--139~\cite{ref-7f75bdb7}.
Restriction of normalizing matrices to the fixed spaces consequently
gives the following ordinary extension for the product $D=\prod D_i$:
\[
       \widehat\eta(h)=\prod_i\chi_{\kappa_i}
                  \bigl(h_i|_{V_{i,0}}\bigr),\; h\in N_R(D).
\]
The factors absent from the fixed space are omitted. For $w_i=0$
the factor is simply the sole ordinary character of the local
defect-zero block.

Let $K_1$ be the kernel of the action of the true tame return
group on positive positions together with their
$\langle v_i\rangle$-orbits on the order-$p$ roots. For
one of its elements the signed power at each positive position
is already a power of $v_i$ modulo $a_i$. Indeed the map
\[
  (\mathbb Z/a_i)^\times/\langle v_i\rangle
          \longrightarrow\mathbb F_p^\times/\langle v_i\bmod p\rangle
\]
has $p$-group kernel, whereas the class of the return has
$p'$-order. On one basic space the rational cyclic torus
normalizer realizes the required $v_i$-rotation. One can
also compare the eigenvalues of its generator, precisely its
signed rational orbit, and conjugate the transported generator
back to it.

The same correcting matrix on all $w_i$ copies
commutes with their permutation matrices, which are also fixed
by standard field maps and inverse transpose. Thus there is a
representative $y$ centralizing $D$. The action on unipotent
partition labels under these field and diagram operators is trivial
after the positions are matched
(Denoncin,
Definition~3.4 and Proposition~3.5~\cite{ref-c23fbb6b}). It follows by restriction
to the fixed spaces that $y$ preserves $\widehat\eta$;
this remains true for permutations of the weight-zero factors.

Under the central $p'$-quotient the normalizer calculation
descends. Indeed $D$ is the unique Sylow $p$-subgroup of
the inverse image of its image there. A preimage centralizing
that image centralizes $D$, as projection is injective on $D$.
Unipotent characters on the fixed spaces are trivial on the common
scalar, so both $\widehat\eta$ and its restriction descend.

For each $h\in N_R(D)$ restrict $\widehat\eta$ to
$DC_R(D)\langle h\rangle$. This extends the canonical character,
and is fixed by $y$: the commutator with $h$ centralizes
$D$. The canonical-character pairing with every $h$ is
therefore one. The formula for the ramification group in
Malle--Navarro--Sp\"ath,
Theorem~4.2(a)~\cite{ref-915c839c} and the integral criterion of
Murai, Lemma~2.1~\cite{ref-a45fdb0f} put this
representative in the integral ramification group. In particular
all of $K_1$ acts inner on the neutral block algebra.

For its inverse image the corrected order is the tensor of the
block with a scalar-twisted $p'$-group algebra, because
the principal units of the block centre have vanishing positive
$K_1$-cohomology. The second factor is a product of split
matrix orders. The primitive intermediate factor actually covered
by $B$ selects one such matrix algebra. The unique constituent
on restriction identifies its ordinary characters equivariantly
with the lower ordinary labels.

Only the inertia of this
factor is used in \eqref{typ:pairs}.

For the residual group $H$, it is useful to verify the
ordinary characterization of the comparison at weight one.
Put $C_1=\prod_{w_i>0} C_{a_i}$,
$W_1=\prod_{w_i>0}\langle v_i\bmod a_i\rangle$.
Their semidirect product has exactly the weight-one labels.
On one position the $e_i$ characters inflated from the
cyclic group of order $e_i$ correspond to the $e_i$
quotient partitions at the trivial color. Each of the other
characters is induced from a nontrivial torus character with
trivial inertia in that cyclic group.

Every return acts by a
permutation and a unit modulo the corresponding rational return
powers. These classes compose under monomial multiplication:
changing primary representatives inserts just a power of $v_i$.
Thus $H$ embeds in the full monomial normalizer modulo $W_1$,
with injectivity already detected on the order-$p$ root orbits.
Let $E_1$ be its inverse image in that normalizer. It acts
faithfully on $C_1$ and has order $|W_1||H|$, prime to $p$.

One can use the prime-to-$p$ units on every numbered axis
simultaneously. Indeed the product $P_u$ of the principal unit
groups on the axes is a normal $p$-group, and reduction of
units modulo $p$ has a monomial section by Teichm\"uller units.
In the inverse image of the image of $E_1$ under this reduction,
$E_1$ and the image of the section are complements to $P_u$.
Schur--Zassenhaus conjugates them by an element of $P_u$,
which centralizes $W_1$. Such conjugation merely relabels the
torus characters.

This also handles a lift whose individual
coordinate powers contain a $p$-part before it returns to the
same position.

Every irreducible character of $C_1\rtimes W_1$ extends to
its inertia in $C_1\rtimes E_1$. On one position an inflated
character extends to the cyclic group of prime-to-$p$ units.
For a nontrivial color a unit stabilizing its rational orbit
has the same residue as a power of $v_i$ modulo $p$, so
among the tame units it belongs to $\langle v_i\rangle$.
Thus the induced character already lives on its full local
stabilizer. Choose one representation for each orbit of these
single-position characters and transport to the other members.

For a product label take the tensor product of equal models
on each subset of equal labels. A permutation within such a
subset acts by permuting its tensor factors, compatibly with
the chosen local representations. Conjugating back by coordinate
units handles positions with conjugate labels. These operators
multiply in the full local wreath product; restriction gives the
extension in $E_1$, including for subgroups with coupled
permutations. Hence the stabilizer class sum for this comparison
is exactly $k(C_1\rtimes E_1)$.

The action on $C_1/pC_1$
is faithful by coprimeness. The coprime $k(GV)$ theorem and
the class-number inequality for $pC_1$ give
\[
     k(C_1\rtimes E_1)\le |pC_1|\,|C_1/pC_1|=|C_1|.
\]
The weight comparison of \textup{Lemma~\ref{typ:weight-one}}, applied
to each common fixed set for a commuting pair, now gives the
individual bound
\[
      k(B)\le\prod_{w_i>0}a_i^{w_i-1}\,|C_1|
           =\prod_i a_i^{w_i}\le\prod_i a_i^{w_i}(w_i!)_p .
\]

\begin{example}[An intermediate block whose inertia drops]\label{taf:544}
At $p=2$ take $q=13^3,\ S=\mathrm{PSL}_6(q),\
P=\mathrm{PGL}_6(q)$. For $u$ generating the field's
multiplicative group let $h$ be the image of
$\operatorname{diag}(u,1,\ldots,1)$, put $\delta=h^2$, and
let $\sigma$ act by thirteenth powers. Write
$P_1=\langle S,\delta\rangle$ and
$X=\langle S,\delta\sigma\rangle$, so that
$|P:P_1|=2,\ |P_1:S|=|X:S|=3$.
Choose the mark with $1,\omega,\omega^2$ each of multiplicity
two, for $\omega$ of order three. Its determinant is one.
All three primary planes have Sylow order $32$. Here
$c=4,\ z=2$, so the actual block defect order is $4096$.

On a plane there are $16$ decorations. In the exponent group
$\mathbb Z/4$, their determinant histogram is $(5,3,5,3)$.
Indeed two partitions at any one of the four rational colors
and one at each pair of distinct rational colors account for
fourteen choices. The two length-two orbits on primitive eighth
roots give the remaining two. Translation by the determinant
involution fixes the two antipodal pairs and both length-two
orbits, with histogram $(1,1,1,1)$. On the scalar-neutral
triples, the counts fixed by the identity, the determinant
involution, the order-three rotation $v$ of the positions,
and both generators are $1040,16,5,1$, respectively.

The first
equals $(16^3+4^3)/4$ by the Fourier sum for the common scalar
of order four. For $v$ the three plane decorations coincide
and the determinant exponent must be zero. Cyclic restriction
from $P$ to $P_1$ at index two gives one matrix-base block
$b_1$ with
\[
   k(b_1)=(1040+3\cdot16)/2=544,\;
   |\Irr(b_1)^v|=(5+3\cdot1)/2=4 .
\]
Here $v$ is also the generator of the determinant-character
group of $P_1/S$, acting by twists. Its free orbits give
$(544-4)/3=180$ distinct irreducible restrictions to $S$.
The four fixed characters each give three constituents cycled by
$\delta$.

All these constituents lie in the same $S$-block:
an irreducible restriction gives a $P_1$-stable block, and
all covered blocks are conjugate.

The field fixes the rational colors and acts by the $q$-power
on eighth roots. It therefore fixes all $b_1$-characters,
including the split restrictions at index two by its odd order.
For each $v$-fixed $b_1$-character its matrix lifts are fixed
by $v$, again by the index-two torsor. Each such lift has three
equal plane decorations of exponent zero: these are the two
partitions at $1$ or $-1$, and the pair of inverse fourth
roots. They are fixed by inverse transpose $\tau$.

One of $\tau,h\tau$ thus fixes the chosen $P_1$-constituent.
It reverses the $\delta$-cycle on the three $S$-constituents
and commutes with $\sigma$ there, since $h^{13}h^{-1}\in S$.
The field both commutes with that cycle and with its reversing
involution, hence fixes the three constituents. It follows that
$\delta\sigma$ fixes the 180 single restrictions and acts
regularly on each of the four triples. Each of the 180 characters
has three extensions to $X$. The common $S$-block $b_S$ is
$X$-invariant since $\delta\sigma$ fixes a single restriction.

The sum of an orbit of covering block idempotents under quotient
twists is fixed by every character of $X/S$, hence belongs to $kS$.
It is a nonzero central idempotent under $b_S$, so it equals $b_S$.
Thus the twists are transitive on the covering blocks. The irreducible
induced from a triple is fixed by all twists, so its block is the
unique cover and has $544=3\cdot180+4$
ordinary characters. The commuting-pair sum formed with the
entire cyclic permutation image would have given
$(544+8\cdot4)/3=192$.

This difference is the reason for
the primitive selection before taking the inertia in
\textup{Lemma~\ref{typ:inertia}}.
\end{example}

\subsection{Determinant twists and the common scalar}

Consider $p=2$ or odd $p\mid Q-1$, and put $Y=\Irr(B_0(N))$.
Write $K_v(j)$ for the number of partition decorations on the
orbits of the signed power $v$ on roots of $p$-power order,
with total size $j$, a box on an orbit of length $s$ costing
$s$. Set $K_v(j)=0$ for nonintegral $j$. In both cases put
$D_v(j)=\prod_{l=1}^j |v^l-1|_p$.
The defect order is
\begin{equation}\label{typ:defect}
        \delta(B)=\frac{1}{cz}\prod_i D_{v_i}(m_i).
\end{equation}
Indeed the regular block is a linear twist of a principal block.
The determinant is onto $C_c$ on a Sylow group; intersect with $T$
and quotient by the central $p$-kernel. The actual covering index
is prime to $p$.

\begin{lemma}[Stationary returns]\label{typ:stationary}
At two, every return fixing the primary positions acts by an
integral inner automorphism on $B_0(N)$. At odd $p\mid Q-1$
this holds for a return fixing those positions whose global signed
field power is one modulo $p$. The signed field power is trivial
on inner-diagonal operators; it respects the unitary field and
diagram relation since $Q\equiv1\pmod p$.
\end{lemma}
\begin{proof}
At odd $p$ a tame representative with trivial signed
power modulo $p$ acts trivially on each cyclic torus $p$-part
after taking a power preserving its coset and removing the
$p$-parts of the orders of its matrix automorphism and its
standard field--diagram part.

The latter fixes the permutation
matrices, hence the monomial Sylow group. It acts trivially on
$R/T$, by surjectivity of the norm on this torus. To remove
the remaining inner matrix factor $r$, take a common
$p'$-multiple $s$ of the two adjusted automorphism orders.
The product of the $s$ successive images of $r$ is central
in $R$; taking determinants yields
$(\det_p r)^s\in\det_p Z(R)$. This implies $r\in TZ(R)$.

At two write the size of the field of each rational factor as
$q_i=q_{i,0}^{h_i}$, where $h_i$ is the odd part of its
field degree. Each group over $q_{i,0}$ contains a Sylow
two-subgroup of its factor, since
$|q_i^j-\epsilon_i^j|_2=|q_{i,0}^j-\epsilon_i^j|_2$;
the unitary forms restrict correctly since $h_i$ is odd.
On a split factor the standard odd field subgroup fixes this
subgroup pointwise, and so does the $q_{i,0}^2$-power on a
unitary factor. Take a power of two congruent to one modulo the
odd order of the return coset and divisible by the two-parts of
all the standard field--diagram orders.

The return on $N$ now
has the form $\operatorname{Int}(r)\phi$ with $\phi$ of odd
order fixing the chosen product of subfield Sylow groups.
The image of $R$-conjugation in $\Out(N)$ is a quotient of
the cyclic two-group $R/T$; its automorphism group is a
two-group, so $\phi$ centralizes this image. The class of
$\operatorname{Int}(r)\phi$ has odd order and therefore its
inner-matrix factor is already inner from $N$.

In either case a representative centralizes a Sylow group of $N$.
Its normalized $N$-class sum on the principal block is a
homogeneous centralizing unit: its augmentation is one, as is
that of the corresponding sum for its inverse, and the product
is a unit of the local block centre.
\end{proof}

At two let $J_0$ be the effective inertia after removing returns
fixing each primary position. At odd $p\mid Q-1$, first pass to
the kernel of the signed field power on the roots of order $p$;
write $h\mid p-1$ for the index and then remove the stationary
returns. Set $h=1$ at two. Lemmas~\ref{typ:stationary}
and~\ref{typ:inertia} realize $J_0$ as a faithful
$p'$-group of permutations of $I$ after selection of the
intermediate primitive summand. A position stabilizer fixes its
decoration: the induced group of powers on the available
$p$-root orbits has $p$-power order when the power is trivial
modulo $p$, and the induced permutation also has $p'$-order.

The character action by signed powers and determinant translations
on rational positions follows from
Denoncin,
Definition~3.4 and Proposition~3.5~\cite{ref-c23fbb6b}.

\begin{lemma}[Fixed characters in the determinant kernel]\label{typ:fixed}
For $H\le J_0$, let $v_O,m_O$ be the data at one representative
of each $H$-orbit $O$ on $I$. Then
\begin{equation}\label{typ:fourier}
 |Y^H|=\frac1{cz}\sum_{\substack{t\mid c\\d\mid z}}
       J_2(t)\varphi(d)\prod_{O\in I/H}K_{v_O}(m_O/(td)),
 \; J_2(t)=t^2\prod_{\ell\mid t,\ \ell\ {\rm prime}}(1-\ell^{-2}).
\end{equation}
Every block selected above this kernel satisfies $k(B)\le h|Y|$.
\end{lemma}
\begin{proof}
The group of determinant
twists of $R/T$ is cyclic of order $c$. Its orbit on a matrix
character of stabilizer order $s$ has size $c/s$; restriction
has precisely $s$ distinct constituents and multiplicity one.
These exhaust the neutral block, by uniqueness of the cover of
the invariant principal block at $p$-power index.

A stable
packet has its matrix lifts and its restriction constituents all
fixed by the subgroup being counted: its action on the two
cyclic torsors is by translations of $p$-power order and the
subgroup has $p'$-order. Thus every fixed matrix lift contributes
$s^2/c$. Expanding $s^2$ counts ordered twist pairs, of which
$J_2(t)$ generate the order-$t$ subgroup. Invariance makes the
decoration a pullback under $x\mapsto x^t$. Projecting onto the
trivial character of the common scalar $p$-group then gives
$\varphi(d)$ tests of order $d$.

Its pullback at an orbit is
through the signed norm raised to $|O|$; the norm is surjective
and $p\nmid |O|$, so the order is still $d$. For a partition
part of size $j$, the norm-character sum in the logarithm of
the Euler product vanishes unless $d\mid j$, by character
orthogonality on the cyclic torus. The surviving parts give
$K_{v_O}(m_O/(td))$. At two the product of all roots of $x^t=y$
is $(-1)^{t-1}y$; in a nontrivial surviving test $d\mid m_O/t$
is even, so this sign contributes one.

This proves
\eqref{typ:fourier}, including the unitary norm convention.

For each nonzero term at $H=1$, its alphabet at position $i$
has size at least $p$: a single partition part can be placed at
each rational $p$-root (at two use $1,-1$). Its fixed fraction
for $H\le J_0$ is at most $p^{|I/H|-|I|}$. This is precisely
the fixed fraction on the faithful permutation module
$\mathbb F_p^I$. The commuting-pair average of this fraction is
$k(\mathbb F_p^I\rtimes J_0)/p^{|I|}\le1$ by the
coprime
$k(GV)$ theorem~\cite{ref-7f11f0ae}. Applying \textup{Lemma~\ref{typ:inertia}} termwise in
\eqref{typ:fourier}, and then cyclic Clifford theory at index $h$,
gives
\begin{equation}\label{typ:upper}
       k(B)\le h\,|Y|.
\end{equation}
\end{proof}
In particular at the identity projective mark at two, take a
single rational position of multiplicity $n$ in
\textup{Lemma~\ref{typ:primary}}.

There is no position permutation or
signed-power quotient, so all returns act integrally inner by
\textup{Lemma~\ref{typ:stationary}}. The matrix-summand bijection in the
proof of \textup{Lemma~\ref{typ:inertia}} gives each primitive cover the
same count as the neutral principal block.

\subsection{The coefficient bounds when \texorpdfstring{$p\mid Q-1$}{p divides Q-1}}

\begin{lemma}[Binary determinant sum]\label{typ:binary-moment}
For $p=2$,
every signed odd prime power $v$, $j\ge1$, and
$z'\mid\gcd(j,|v-1|_2)$,
\[
 \sum_{t\mid |v-1|_2,\ d\mid z'}J_2(t)\varphi(d)K_v(j/(td))
 \ \le\ D_v(j).
\]
\end{lemma}
\begin{proof}
Write $a_i=|v^i-1|_2,\ a=a_1,\ b=|v+1|_2,\ D(n)=D_v(n)$
and $K(n)=K_v(n)$. The orbit product for partitions gives
\[
 nK(n)=\sum_{j=1}^n c_j K(n-j),\; c_j=\sum_{r\mid j}r a_{j/r}.
\]
Indeed $a_j$ counts roots fixed by the $j$-th power of the
orbit operator. For odd $i$, $a_i=a$; for even $i$,
$a_i=ab(i)_2/2$. We have $ab\ge8$, and
$D(n-j)D(j)\le D(n)$ by the Gaussian binomial polynomial.
The first three ratios $c_j/D(j)$ are bounded by
$1,3/4,1/4$, respectively.

For $j\ge2$,
$c_j\le ab\,j\tau(j)/2$, with $\tau$ the divisor-counting
function. After omitting $a_2=ab$ in $D(j)$, each remaining
factor is at least two and each remaining even index contributes
at least eight. This gives bounds $3/16,5/64$ at $j=4,5$
and $j^2/(16\cdot2^j)$ for $j\ge6$. The latter tail sums to
$51/512$, so $\sum c_j/D(j)<5/2$.
We have $K(1)=a,\ K(2)=a(a+b+2)/2\le D(2)$.
The recurrence now gives $K(n)\le D(n)$ for all $n$, and
$K(n)/D(n)\le5/(2n)$ for $n\ge3$.

For $h=2^s>1$ the coefficient at $K(n/h)$ is at most
$\sum_{td=h}J_2(t)\varphi(d)=(9h^2-2h)/8$.
Odd $n$ has only the identity term. At $n=2$,
$K(2)+4a\le a^2b$ since $a+b+10\le2ab$. At four the
sum divided by $D(4)$ is at most $5/8+4/32+17/256<1$:
$D(4)/D(2)=2a^2b$ and $D(4)/D(1)=2a^3b^2$.
For even $n$, $D(n)/D(n/2)\ge2^{n/2}4^{\lceil n/4\rceil}
\ge2^n$. This gives $5/12+4/64<1$ at six. For even
$n\ge8$ all the nonidentity coefficients sum to at most
$(9/8)\sum_{2^s\mid n,\ s\ge1}4^s\le3n^2/2$.
The normalized total is at most $5/(2n)+3n^2/2^{n+1}<1$,
since both terms decrease from eight.
\end{proof}

Apply \textup{Lemma~\ref{typ:binary-moment}} at any one original position
with $z'=\gcd(z,m_i)$.
The omitted divisors give zero and enlarging the $t$-sum only
increases it. Each other factor $K_{v_j}(m_j/(td))$ vanishes
unless $td$ divides $m_j$. If $td$ divides $m_j$, the proof of
\textup{Lemma~\ref{typ:binary-moment}} bounds it by
$D_{v_j}(m_j/(td))\le D_{v_j}(m_j)$.
Equations \eqref{typ:defect} through \eqref{typ:upper} prove the binary
inequality.

For instance, let $q=343$ and take the three eigenvalues
$\zeta,\zeta^7,\zeta^{49}$ of multiplicity two for
$\mathrm{PSL}_6(q)$, with $\zeta$ of order $19$.
Their product is one and the only scalar preserving their set
is one: its order would divide both $3$ and $19$.
Thus there is a single component block, and the seventh-power
field map cycles its positions. Here $c=z=2$, $K_q(2)=12$,
$K_q(1)=2$, and $D_q(2)=32$. \Eqref{typ:fourier}
gives $440=(12^3+4\cdot2^3)/4$ lower labels and
$5=(12+4\cdot2)/4$ fixed by the field group of order three.

Some orbit is free, hence its induced character is fixed by all
quotient twists. These twists act transitively on covering
blocks at cyclic index, so the cover in the field semidirect
product is unique. Its count is $3\cdot5+(440-5)/3=160$
and its defect order is $32^3/4=8192$.

For odd $p\mid Q-1$, put $A_i=|Q^{d_i}-1|_p=c(d_i)_p$.
Then $D_{v_i}(m_i)=A_i^{m_i}(m_i!)_p$.
\begin{lemma}[Multiplicities below $p$]\label{typ:light}
If $p$ is odd, $p\mid Q-1$ and all $m_i<p$, then
$k(B)\le\prod_i A_i^{m_i}/(cz)=\delta(B)$.
\end{lemma}
\begin{proof}
On
\[
 T_1=\ker\left(\prod_i(C_{A_i})^{m_i}\xrightarrow{\det_p} C_c\right),
 \; D=T_1/Z(U)_p,\; W=\prod_i\mathfrak S_{m_i},
\]
the model $D\rtimes W$ has the neutral ordinary labels, with
their signed-power and permutation action. Indeed only rational
$p$-colors occur. An order-$p$ simultaneous translation fixing
a tuple would force $p\mid m_i$ at every position. Hence all
restrictions in cyclic determinant Clifford theory are irreducible,
and one selects exactly the lifts killing the common scalars.

Number the axes at each primary factor. A return induces a
permutation of positions and a uniform signed unit power on each
factor, modulo its within-factor coordinate permutations. The
number-preserving representatives of the position permutations
compose exactly; powers of $v_i$ fix the cyclic coordinates
of order $A_i$. Hence the numbered images form a $p'$-group,
and adjoining $W$ gives a faithful monomial group on the full
torus before the determinant intersection.

Its kernel of returns
on the numbered positions and powers acts integrally inner by
\textup{Lemma~\ref{typ:stationary}}. After removing it, the stabilizer of a
neutral character has a fixed regular lift: its lift torsor has
structure group $C_c^\vee$ of coprime order, so its first
cohomology vanishes. Tensoring the Specht modules on the colored
coordinate sets, and relabelling their coordinates, extends this
lift to its inertia in the monomial model. Thus the orbit bound
is its ordinary semidirect-product class number.

The combined
monomial group is faithful on $D$ unless $D$ has rank at most
three. Choose on every axis a generator with norm a fixed generator
of $C_c$. Each pairwise difference lies in $T_1$, and applying
a monomial operator changes it on at most four axes. A nonidentity
common scalar has full support. With at least five axes an operator
trivial on $D$ must therefore fix every difference. It preserves
every unordered coordinate pair and hence fixes each axis and
its generator.

With four axes a moved pair that meets its image
would also have to be fixed. For disjoint pairs the difference on
all four axes has generators as entries. If it is scalar, all
four cyclic orders divide $z\le c$, so all equal $c$ and
the determinant kernel has rank three. With at most three axes
the rank bound is immediate. The coprime $k(GV)$
theorem on $D/pD$, and the class-number inequality for the
normal subgroup $pD$, give $k(B)\le |D|$ in the faithful
case.

In the remaining case $D$ is abelian of rank at most three.
It is a Sylow $p$-subgroup of $N$ since every $m_i<p$. It is
therefore a defect group of the block covering $B_0(N)$ at
$p'$-index in \textup{Lemma~\ref{typ:primary}}. That block has count
$k(B)$, so Sambale, Corollary~3~\cite{ref-cab53b01}, gives
$k(B)\le|D|$.
\end{proof}

Suppose next $m=m_i\ge p$ at some position, and write $A=A_i$.
With $P(x)=\prod_{j\ge1}(1-x^j)^{-1}$, the relevant coefficient is
\[
 K_v(j)=[x^j]P(x)^A\prod_{\nu\ge1}P(x^{p^\nu})^{A-A/p}
            \le A^j.
\]
For the inequality the logarithmic derivative at degree $l$
has numerator $\sum_{u\mid l}u(A+(A-A/p)v_p(u))\le A3^{l-1}$:
use $u(1+v_p(u))\le 2\cdot3^{u-2}$ for $u\ge2$.
Induction in the coefficient recurrence gives the assertion.
On bounding the other positions by $A_j^{m_j}$, the numerator
of \eqref{typ:fourier} at this position is at most
\[
            A^m+(g^3-1)A^{m/p},\; g=\gcd(m,c).
\]
Indeed every contributing $t,d$ divides $g$, their full sums
have product $g^3$, and every nonidentity term requires $td\ge p$.

For $p\ge5$, $(p-1)m^3\le p^{m(1-1/p)}$ for $m\ge p$:
it holds at $p$ and the left side grows by at most $(6/5)^3$
per step. Hence $h\le p-1$ is absorbed by $(m!)_p$.
At $p=3$ the same estimate starts at $m=12$. For $3\nmid m$
one has $g=1$; at $m=6$, $2(g^3-1)\le52<3^4$; at $m=9$,
$2(1+728/3^6)<4\le(9!)_3$. For $m=3,A\ge9$ use $52<A^2$.
Finally if $m=A=p=3$, then $K_v(3)=24,\ K_v(1)=3$.
The only possible terms have $(t,d)=(1,1),(3,1),(1,3)$, of
coefficients $1,8,2$.

Their sum is at most $54$, against the
local defect $81$. A second position of multiplicity prime to
three leaves only the identity term, while a second multiplicity
divisible by three supplies a further factorial factor of three.
If there is just one position, $3\nmid d_i,\ n=3d_i,\ c=z=3$;
the selected block has defect order $81/9=9$; it has abelian
defect of rank at most two. Thus $k(B)\le9=\delta(B)$ by
Sambale, Corollary~3~\cite{ref-cab53b01}. This finishes
all multiplicities.

\subsection{Odd primes away from the determinant}

Now $p\nmid q(Q-1)$, so that $c=z=1$. For each primary position put
\[
    e_i=\operatorname{ord}_p(v_i),\; A_i=|v_i^{e_i}-1|_p,\;
    w_i=(m_i-|\kappa_i|)/e_i,
\]
where $\kappa_i$ is the chosen $e_i$-core. The local order formula
for the defect group gives
$\delta(B)=\prod_i A_i^{w_i}(w_i!)_p$.
The local order $e_i$ can equal one, even though
$\operatorname{ord}_p(Q)>1$.
\textup{Lemma~\ref{typ:primary}} also applies to the identity projective
mark, where $R$ has just the original matrix factor. In
particular the same argument covers every unipotent core.
If every weight is zero, the defect is trivial. In the other
cases let $Y$ be the product of the ordinary character sets
of the specified core blocks.

\begin{lemma}[The unipotent core and its stabilizer]\label{typ:core}
The kernel of the action on the positive-weight positions and
their $\langle v_i\rangle$-orbits on order-$p$ roots acts
integrally inner on the selected product block.
\end{lemma}
\begin{proof}
On the fixed core space the canonical character is the
defect-zero unipotent character $\chi_{\kappa_i}$; on the moving
$e_iw_i$-space it is trivial. This is the root character in
Fong--Srinivasan,
Lemma~(5C) and Theorem~(5D)~\cite{ref-7f75bdb7}. The product of the
core characters extends to the matrix normalizer of the defect
group by restriction of its matrices to the fixed spaces.

A
stationary tame power on the local torus agrees with a power of
$v_i$ modulo $A_i$, since the kernel of reduction of the unit
quotient to order $p$ is a $p$-group. The same torus-normalizer
rotation on each of the $w_i$ copies corrects the return and
commutes with the Sylow permutation matrices. The corrected
operator centralizes the defect group and preserves the displayed
extension of its canonical character. On weight-zero positions it
may permute the factors, transporting their unique characters.

For each normalizing matrix, restriction of the displayed
extension to its cyclic extension of the local centralizer
is still invariant. Thus the canonical-character pairing with
the corrected return is one. This calculation descends through
the central $p'$-subgroup, since a defect group is the unique
Sylow subgroup of its inverse image there. Apply
Malle--Navarro--Sp\"ath, Theorem~4.2(a)~\cite{ref-915c839c} and
Murai, Lemma~2.1(i)--(iii)~\cite{ref-a45fdb0f}
to obtain integral innerness.
\end{proof}

For the remaining effective group $J_0$, let $H\le J_0$.
One decoration may be chosen on each orbit of positive positions,
subject to its stabilizer. If its local image on the
$\langle v_i\rangle$-orbits of order-$p$ roots has order $g$,
then $e_i g\mid p-1$. This cyclic group acts freely on the
nonidentity root orbits at each fixed order; reduction to order
$p$ has $p$-group kernel at all higher levels. Suppressing the
index $i$, the resulting number of choices is
\[
 F_g(w)=[x^w]P(x)^e P(x^g)^{(A-1)/(eg)}
          \prod_{\nu\ge1}P(x^{gp^\nu})^{(A-A/p)/(eg)}.
\]
The $e$ factors at the identity are the quotient partitions of
the specified core.

Put $b=F_g(1)$, so $b=e+(A-1)/e$ for
$g=1$, and $b=e$ for $g>1$.
\begin{lemma}[Comparison with weight one]\label{typ:weight-one}
For all positive weights, $F_g(w)\le F_g(1)A^{w-1}$, including
$e=1$.
\end{lemma}
\begin{proof}
The logarithmic coefficients, multiplied by their
indices $k$, are bounded by $b3^{k-1}$ when $g=1$ or
$g\nmid k$. This follows from
$\sum_{p^\nu\mid j,\ \nu\ge0}p^\nu\sigma_1(j/p^\nu)\le3^{j-1}$,
by checking $j\le3$ and using $3j^2/2\le3^{j-1}$ thereafter.
When $g>1$ divides $k$, their bound is
\[
 e3^{k-1}+\frac{A-1}{e}\,3^{k/g-1}
        \le e A^{k-1}+e(A-e)A^{k-2}\le A^k-(A-e)^k.
\]
Here $e(A-e)\ge A-1$. The other cases satisfy the corresponding
bound $A^k-(A-b)^k$.

Exponentiating the coefficientwise
comparison with $\log((1-(A-b)x)/(1-Ax))$ proves the estimate.
\end{proof}

Take the product $D_1=\prod_{w_i>0}C_{A_i}$ and
$W_1=\prod_{w_i>0}\langle v_i\bmod A_i\rangle$. The weight-one
alphabets form the character set of $D_1\rtimes W_1$: on one
position there are $e_i$ inflations and one induction for every
orbit of nontrivial torus characters. Consequently
\[
 |Y^H|\le
 \left(\prod_{w_i>0} A_i^{w_i-1}\right)
        |\Irr(D_1\rtimes W_1)^H|.
\]
The signed powers and permutations embed $J_0$ in the quotient
of the monomial normalizer by $W_1$. Its full inverse image
$E$ acts faithfully on $D_1$ and has $p'$-order. Every
character of $D_1\rtimes W_1$ extends to its inertia in
$D_1\rtimes E$: on a single position the group of units
modulo $\langle v_i\rangle$ is cyclic; choose one extension for
each orbit of local characters and tensor identical extensions
on equal factors, letting permutations permute the tensor factors.

Restriction gives the extensions in the inverse image $E$.
The commuting-pair sum for the weight-one set thus equals
$k(D_1\rtimes E)$. The coprime $k(GV)$ theorem on $D_1/pD_1$
and the class-number inequality through $pD_1$ give
$k(D_1\rtimes E)\le |D_1|$. Inserting this in
\eqref{typ:pairs} proves
\[
                         k(B)\le\prod_i A_i^{w_i}\le\delta(B).
\]
For the identity mark with $w>0$, the inertia image is cyclic
of order $j\mid(p-1)/e$. Its inverse image on the one
coordinate has order $ej$; the comparison group has
$ej+(A-1)/(ej)$ ordinary irreducibles by cyclic Clifford
theory.

This gives the more precise bound
$k(B)\le A^{w-1}(ej+(A-1)/(ej))$.

When $n=2$, the Sylow subgroups at odd nondefining $p$ are
cyclic and at two in odd characteristic they are dihedral,
including the four-group. The tame indices preserve these
Sylow isomorphism types. The cyclic-defect formula and
Sambale's metacyclic two-block theorem, Theorem~2~\cite{ref-c999fb84} apply directly.

\begin{proof}[Completion of the proof of \textup{Theorem~\ref{typ:terminal}}]
At $p\mid q$ apply \textup{Proposition~\ref{soc:defining}} to the given
central extension. At $p\nmid q$ a nonnatural component has
an exceptional multiplier and is covered by
\textup{Proposition~\ref{soc:multipliers}}. In the natural case with $n=2$,
the preceding Sylow argument gives the bound. For $n\ge3$ the
natural map $U\to L$ is compatible with the matrix outer action.
Two lifts agreeing modulo $Z(L)$ differ on $U$ by a central
homomorphism, which vanishes by perfection. \textup{Lemma~\ref{typ:primary}}
therefore applies in dimension at least three. At two use
Lemmas~\ref{typ:fixed} and~\ref{typ:binary-moment}; at an odd
prime dividing the determinant use \textup{Lemma~\ref{typ:light}} or
the factorial estimate following it. At the other odd primes
Lemmas~\ref{typ:core} and~\ref{typ:weight-one} give the result.
\end{proof}

\section{Natural symplectic and orthogonal groups}\label{sec:classical}

Let $S$ have type $B_n,C_n,D_n,{}^2D_n$, or ${}^3D_4$, over
$\mathbb F_q$. We use the natural simply connected cover and its
central quotients. Section~\ref{sec:other} treats defining characteristic
and the exceptional multipliers. Let $X$ be a central $\pp$-extension
of $S\le J\le\Aut(S)$ with $p\nmid[J:S]$; fix one block $B$ of
$X$, and put $\delta(B)=|D|$ for its defect group $D$.
If $Q$ is the perfect component and $Z$ is the external central
kernel, an individual block of $N=QZ$ in the central character
$\lambda$ of $B$ comes from $b\otimes\lambda$ with $b$ a block
of $Q$ and the two characters agreeing on $Q\cap Z$.

Its character
count and defect order are $k(b)$ and $\delta(b)$. We pass whenever
necessary to the inertia of this block. Fong--Reynolds preserves both
quantities for its upper correspondent, including on nonsplit extensions.

\subsection{Residual labels and marked pairs}

For a semisimple $\pp$-label $s$ in the dual group, a noncentral
torus in $Z(C^\circ(s))^\circ$ gives a proper Levi by centralizing
the entire connected centre. This construction is rational even if
individual eigenlines are permuted by Frobenius. Under the hypotheses
of \textup{Theorem~\ref{lv:proper}} and \textup{Corollary~\ref{lv:rational}} one obtains
an individual block with the same count and defect order at smaller
central index. A reciprocal pair $\{\alpha,\alpha^{-1}\}$ with
$\alpha\ne\alpha^{-1}$ gives such a torus by inverse scaling on the
two spaces.

For a projective label this test uses a geometric lift
to the natural isometry group; the connected centralizers are related
by central isogeny. In types $B_n,C_n,D_n,{}^2D_n$, the remaining
nonidentity labels in odd characteristic have two sign spaces.
Separately rational spaces give two natural factors and
Frobenius-interchanged spaces give one rational factor over $q^2$.
In even characteristic the two signs coincide. The signed-weight
calculation below is for these four types.

In ${}^3D_4$ the defining
triality permutes the three outer nodes. For example, when $q$ is odd,
the element of the maximal torus of the chosen pinning of the dual adjoint group taking value $-1$ on the
central simple root and $+1$ on the outer simple roots is rational. The roots
of its connected centraliser are the three outer simple roots and the
highest root, with their negatives. Triality cycles three of these four
$A_1$ factors and fixes the fourth, giving rational factors over
$q^3$ and $q$.

The group ${}^3D_4(q)$ is treated instead by the
calculation before
\textup{Corollary~\ref{cl:terminal}} at $p=2$, by Propositions~\ref{clt:triality}
and~\ref{cl:triality} at $p=3$, and through its toral Sylow subgroups at
$p\ge5$.

At odd $p$ the defect contributed by a signed weight $v$ is
\begin{equation}\label{cl:defect}
 P_v=C_m^{\,v}\rtimes U_v,\; U_v\in{\rm Syl}_p(\mathfrak S_v),
 \; D_v=|P_v|=m^v(v!)_p .
\end{equation}
Write $d_H=\operatorname{ord}_p(q)$ for the cyclotomic index of the
Frobenius over $\mathbb F_q$.
Let $Q_0$ be $q$ for a separately rational signed factor and $q^2$
for the factor of an exchanged pair, and let $d=\operatorname{ord}_p(Q_0)$,
$e=2d/(2,d)$ and $m=(Q_0^{d}-1)_p$.
Thus $e=|\langle Q_0,-1\rangle|$ on a cyclic axis of order
$m$. For an exchanged pair $d=d_H/(2,d_H)$ and
$m=(q^{d_H}-1)_p$, since $p$ is odd.

Set $P_0=1$.
The toral coordinates give the base and the rational Weyl group
permutes the $v$ equal slots. The even-sign constraint has index at
most two. A central $2$-isogeny preserves these odd-order local
groups. Consider the residual labels in types $B_n,C_n,D_n,{}^2D_n$.
If $q>2$, the Mackey formula holds in every connected reductive group
that occurs in Enguehard's proof, by Bonnaf\'e--Michel,
Theorem~3.8(3)~\cite{ref-92238cf1}. This includes the groups used for
generalized $d_H$-Harish-Chandra theory after a regular embedding.

The
passage from the identity component to the full Jordan group uses
Clifford theory (Enguehard,
Proposition~3.4.1~\cite{ref-96b07456}). For $p\ge5$ a block in the
series of $s$ and its unipotent Jordan correspondent have isomorphic
defect groups by Enguehard, Theorem~1.4(B.4)~\cite{ref-96b07456}.
At three take a connected-centre regular embedding and a regular
block above the component block. By Cabanes--Enguehard,
Proposition~5.1 and \S5.2~\cite{ce-twisted}, its defect group is
isomorphic to that of the corresponding unipotent block on the group
dual to the connected centralizer of its parameter.

The regular scalar Sylow
three-group splits off, and the index over the component times the
rational scalars is a power of two. The product of the scalar torus and the signed factors has a common
cover with that dual group by central isogenies of $2$-power degree,
as in the proof of \textup{Theorem~\ref{cll:comparison}}. Krull--Remak--Schmidt
cancellation of the isomorphic scalar factors from the two finite
defect groups therefore gives the signed defect group. For the ordinary
defect-preserving bijection on the connected-centre classical
groups see Kessar--Malle, proof of Theorem~2.

20~\cite{km-bhz-quasi}.
When $q=2$ the only remaining label is the identity, and one
uses the unipotent block itself. For $p\ge5$ the correspondent
in the possibly disconnected Jordan construction is a unipotent block
of $\mathbf G(s)^F$, where the Jordan group $\mathbf G(s)$ is the group
attached to $s$ in Enguehard, Theorem~1.4(A) and
Proposition~3.1.1(A)~\cite{ref-96b07456}.
The identity component $\mathbf G(s)^\circ$ is in duality with
$C^\circ(s)$, and $\mathbf G(s)/\mathbf G(s)^\circ\cong C(s)/C^\circ(s)$
for the centralizer $C(s)$ of $s$ in the dual group.

By Lang's theorem
the index of $\mathbf G(s)^{\circ F}$ in $\mathbf G(s)^F$ divides
$|C(s):C^\circ(s)|$. Since $s$ is a $p'$-element, this number is
prime to $p$ by Cabanes--Enguehard,
Proposition~13.16(i)~\cite{ref-b90d1328}. Thus the correspondent
shares a defect group with each block of $\mathbf G(s)^{\circ F}$ that
it covers, as in the proof of Enguehard,
Theorem~1.4~\cite{ref-96b07456}. For a connected natural factor
$\mathbf K$ over $\mathbb F_{Q_0}$, write $F_0$ for its defining
Frobenius. For exchanged signs it is the restriction of $F^2$.

Let $\mathbf L$ be the Levi subgroup of a unipotent
$d$-cuspidal pair labelling a block of $\mathbf K^{F_0}$.
By Cabanes--Enguehard, Theorem~4.4(ii)~\cite{ref-9cb424ec},
any Sylow $p$-subgroup of $C^\circ_{\mathbf K}([\mathbf L,\mathbf L])^{F_0}$
is a defect group of this block. The $v$ toral slots lie on the
space moved by the $\Phi_d$-subtorus of the centre of
$\mathbf L$. For the classical
Sylow calculation see Malle, \S\S5.2--5.3 and the proof of
Theorem~5.8~\cite{ref-c80f2efd}. For two rational factors the
orders multiply.
With $w$ the larger weight the defect is nonabelian precisely when
$w\ge p$.

This holds also for a tame upper block. Thus at $p\ge5$
ambient rank four contributes no nonabelian signed case. For
${}^3D_4$ at these primes the Sylow subgroups are toral by
Enguehard--Michel, Theorem~3.2(2)~\cite{ref-3678335d}, since the relative
Weyl group of a Sylow cyclotomic torus is a subquotient of $W(D_4)$,
whose order $192$ is prime to $p$.

For ordinary counts a central isogeny can have a rational image of
proper index. For example suppose $G_0\lhd G_1$ has abelian
$\pp$-quotient and the block idempotent $c$ has trivial stabilizer
under its full group of quotient-character twists. The sum of the
twists belongs to $kG_0$: averaging the grading characters projects
onto degree one. Projection onto $c$ identifies the invariant algebra
in their direct sum with $kG_1c$; the inverse sums the translates.
To identify inertial quotients one needs the corresponding comparison
for the chosen maximal pair and its canonical character.

\begin{lemma}[A cyclic return]\label{cl:cyclic}
Let $N_0\lhd Y$ have cyclic $\pp$-quotient, and let $c$ be a
$Y$-stable block of $N_0$ with nontrivial defect $P$.
Let $E\lhd A\le\Out(P)$ be the images of the stabilizers in
$N_0,Y$ of the same maximal pair of $c$. Every block $C$ of
$Y$ above $c$ satisfies
\[
 k(C)\le gk(c),\; g=[Y:Y[c]]\mid |A:A'|,\;
 g<p^{\dim_{\Fp}(P/\Phi(P))}.
\]
\end{lemma}
\begin{proof}
Take the canonical character $\eta$ on $M=P C_{N_0}(P)$.
Put $L=N_Y(P)_\eta,\ H=L\cap N_0,\ U=L\cap P C_Y(P)$.
Then $A=L/U,\ E=HU/U$ and $U/M$ embeds in $Y/N_0$.
Extend $\eta$ to $U$ by cyclic Clifford theory.

Changes in the
extension under conjugation define a homomorphism
$\xi:A\to\widehat{U/M}$, since $L$ acts trivially on $U/M$.
Its values on $E$ give the canonical-character pairing.
By Malle--Navarro--Sp\"ath,
Theorem~4.2(a)~\cite{ref-915c839c}, $g=[A:E]|\xi(E)|$, the order of the image of
$A\longrightarrow A/E\times\widehat{U/M}$. The $\pp$-group $A$
acts faithfully on $V=P/\Phi(P)$ by the Burnside basis theorem.
The coprime $k(GV)$-theorem gives
$|A:A'|\le k(A)<k(V\rtimes A)\le|V|$. The strict inequality counts
also the nonzero $V$-classes.

\textup{Proposition~\ref{lv:ramification}}
gives the individual upper bound.
\end{proof}

Here the upper group's stabilizer of the lower pair matters. Take
$P=C_{11},\ D_8=\langle e,u\rangle$ with generating involutions
and $z=[e,u]$. Let $e$ invert $P$ and $u$ centralize it.
Set $Y=P\rtimes D_8,\ N_0=P\rtimes\langle e,z\rangle$ and choose
the sector $z=-1$. The lower block has $2+10/2=7$ characters.
The two extensions of the local central character to
$P\times\langle u,z\rangle$, trivial on $P$, are interchanged
by $e$. There is one upper block; it has trivial inertial quotient
and eleven characters by cyclic defect theory. Here $A=E=C_2$ and
$|\xi(E)|=2$.

\subsection{Signed weights at primes at least five}

Write $\mathcal P(x)=\prod_{j\ge1}(1-x^j)^{-1}$, and put
\begin{equation}\label{cl:H}
 H_{m,e}(v)=[x^v]\mathcal P(x)^{e+(m-1)/e}
             \prod_{i\ge1}\mathcal P(x^{p^i})^{(m-m/p)/e}.
\end{equation}
By Malle, Proposition~5.4~\cite{ref-c80f2efd}, this is the count in
a symplectic or odd special orthogonal unipotent block. In even special
orthogonal type the connected count in the proof of
\textup{Proposition~\ref{clt:even-coefficient}} is at most $2H_{m,e}(v)$,
since $J_m(v)\le2H_m(v)$ there and $H_m(v)=H_{m,e}(v)$. In natural
rank at least four each block of the full even orthogonal group above
the chosen unipotent block has $H_{m,e}(v)$ characters. This formula
is stated in Malle, Proposition~5.5~\cite{ref-c80f2efd}, and the proof
of \textup{Proposition~\ref{clt:even-coefficient}} verifies it for each
covering block.

The nontrivial character of the quotient of order two
permutes the covering blocks transitively, and multiplication by it
does not change restrictions. Therefore every character of the chosen
unipotent block is a constituent of the restriction of a character of
any one covering block, and each restriction has at most two
constituents. Thus the connected count $\kappa_v$ satisfies
$\kappa_v\le2H_{m,e}(v)$ for $v\ge4$. For $v\le3$ the defect
is abelian of rank at most three and $\kappa_v\le m^v$ by
Sambale,
\emph{On blocks with abelian defect groups of small rank}, Theorem~A~\cite{ref-cab53b01}.

Set
$r_v=\kappa_v/D_v,\ r_0=1$.

\begin{criterion}[Signed maximal-pair comparison]\label{cl:marked}
For the chosen primitive upper block at an identity or isolated signed
label of nonabelian defect, put $c=(p-1)^2/e$. Assume the following
bounds in its prescribed central sector:
\begin{equation}\label{cl:marked-ratios}
 \frac{k(B)}{\delta(B)}\le
 \begin{cases}
  8c r_w&\text{one rational factor},\\
  8c r_w r_u&\text{two rational factors of weights }w>u,\\
  32c\max(r_w,r'_w)^2&\text{two rational factors of weight }w.
 \end{cases}
\end{equation}
For two rational factors of the same weight $w$, $r_w$ and
$r'_w$ denote the ratios $\kappa_w/D_w$ for the first and second
factor, respectively.
For the identity label, a single full signed factor, or distinct
weights with every positive factor full signed, use $4$ in place of
$8$.

A full signed factor permits arbitrary signs on the moving
torus. If $p=5,e=4$, assume the cyclic field part of ramification
has $2$-power order and that removing this part gives bounds
$4r_w$ for unequal weights or a single return and
$8\max(r_w,r'_w)^2$ for equal weights.
\end{criterion}

This input concerns the transport of the individual maximal pair
through the regular lift, the compatible central character and the
actual outer stabilizer. The factors in the index come from the
slope on a cyclic axis modulo $\langle Q_0,-1\rangle$, the
normalizer of the Sylow permutations, and possible exchange of the
two sign factors. At short weights the transport must preserve the
actual toral characters. For instance an abstract normalizer on four
axes can contain triality even when the ambient semilinear isometry
does not induce it. An ordinary lower Jordan bijection alone does not
establish \eqref{cl:marked-ratios}.

\subsubsection{The individual signed comparison for \texorpdfstring{$p\ge5$}{p at least 5}}

\begin{theorem}\label{cll:comparison}
The bounds in Criterion~\ref{cl:marked} hold for a natural component
of type $B_n,C_n,D_n,{}^2D_n$, a tame outer subgroup and an
individual upper block, with the identity or two-sign parameter and
nonabelian defect specified there. The two-sign condition means that
a vector or symplectic lift has eigenvalues $1,-1$; weights attached
to two spaces exchanged by Frobenius form one rational factor.
\end{theorem}

We prove the theorem in the following paragraphs. Put $q=r^f$,
where $r$ is prime, and retain the notation of \eqref{cl:defect}.
Write $s=d/(2,d)$ for the length of a signed slot and $t=(p-1)/e$,
so $e=2s$. The letter $c$ in the proof denotes a regular
\emph{block}; the numerical constant $(p-1)^2/e$ in
Criterion~\ref{cl:marked} will be denoted $c_0$.

The regular envelope and the specified block. For a general finite abelian external $\pp$-kernel first select its
given linear character $\lambda$. The subgroup $\ker\lambda$ is
central of $\pp$-order. Inflation from the quotient identifies each
block in its trivial sector as an interior algebra and preserves
defect groups and ordinary counts. Equivalently one can make the
following construction with the entire central kernel. In particular,
using a cyclic kernel after this step retains the original choice of
sector.

Use a splitting $p$-modular system $(K,\mathcal O,k)$, with complete
valuation ring and algebraically closed residue field. Pass to the inertia
of $b$ by Fong--Reynolds. Adjoin the external centre $Z$ to $Q$,
using the specified character on $Z$. The block algebra on $QZ$ in
this sector is the given one on $Q$.

Suppose first that $q=2$. Of the parameters in \textup{Theorem~\ref{cll:comparison}}
only the identity occurs. The
natural centre and the diagonal outer group are trivial, since the
central isogenies have $2$-primary kernel in characteristic two.
The field automorphisms of the split forms over $\mathbb F_2$ are trivial.
For the nonsplit even form over $\mathbb F_2$, write the defining
Frobenius in the split pinning as $F=\gamma F_2$, with $\gamma$
the fork involution. On $F$-fixed points $F_2=\gamma$.
In the ranks under consideration the field and diagram maps together
therefore have order at most two.

Thus the actual inertia has index at most two over $QZ$.
Ordinary Clifford theory in the prescribed sector gives
$k(B)\le2k(b)$, and the prime-to-$p$ index preserves defect.
Here $b$ is itself the unipotent block of the connected natural
finite group, of weight $w\ge p$ and defect order $D_w$, by
Malle, Sections 5.2--5.3 and the proof of Theorem 5.8~\cite{ref-c80f2efd}.
In types $B,C$, $k(b)=H_m(w)$ by
Malle, Proposition 5.4~\cite{ref-c80f2efd}, with $H_m(v)=H_{m,e}(v)$ as in \eqref{cl:H}.
For either even orthogonal form, $k(b)\le2H_m(w)$ by the connected
count in the proof of \textup{Proposition~\ref{clt:even-coefficient}} and
$J_m(w)\le2H_m(w)$.

This also follows by restriction from one
covering block of the full isometry group, which has $H_m(w)$
characters by the proof of that proposition. The quotient character
permutes the covering blocks transitively, and each irreducible
restricts with at most two constituents. By \textup{Lemma~\ref{cl:coeff}}
we obtain
\[
 k(B)\le4H_m(w)<8m^w/w<m^w(w!)_p=\delta(B).
\]
Here $\kappa_w=k(b)$, so $k(B)\le2\kappa_w$ also gives the
asserted ratio, including the last assertion at $p=5,e=4$.
This proves the theorem at $q=2$ for every subgroup of the diagram
group and every central lift, without a Mackey hypothesis.

For the remainder assume $q>2$. Take a connected-centre regular
embedding $\mathbf G\hookrightarrow\mathbf H$ of the simply connected
cover. In type $D$ use the diagram-compatible two-dimensional
scalar torus of \textup{Lemma~\ref{forms:lem:udef-orthogonal-torus}}.
In types $B,C$ embed the centre $\mu_2$ of $\mathbf G$ in $\mathbb G_m$
and use this one-dimensional scalar torus.
The scalar torus maps to the quotient torus by a $2$-primary isogeny.
Its rational Sylow $p$-subgroup maps isomorphically onto the Sylow
$p$-subgroup of the quotient and splits off from the regular finite group.

Write $P_c$ for this central Sylow subgroup and $H_1$ for the
preimage in $\mathbf H^F$ of the $p'$-part of the quotient torus, so
that $\mathbf H^F=P_c\times H_1$. On $H_1$, inner-diagonal
maps act by conjugation, and the pinned field
and diagram maps act on both the derived group and the scalar torus.
A rational representative of a diagonal automorphism can be chosen
in $H_1$ by dividing out its central Sylow $p$-coordinate.
We construct the action on $H_1$ before dividing by the kernel of
the map from $\mathbf G^F$ onto $Q$.

Write $\operatorname{Aut}(S)=\operatorname{Inndiag}(S)\rtimes E$
in the present ranks, where $E$ is the pinned field--diagram group
(Broto--M{\o}ller--Oliver, Theorem 3.4)~\cite{ref-b846b46d}.
Lang's theorem on the connected scalar torus identifies
$\operatorname{Inndiag}(S)$ with the rational regular group
modulo that torus, so conjugation gives a homomorphism on this
whole subgroup. The pinned maps act on the scalar torus as well
as on the derived group and conjugate this action by the prescribed
automorphisms. In $D_n$ with even $n$ the three scalar
coordinates of product one restrict to the three nontrivial
characters of the centre.

In odd rank embed $\mu_4$ by
$a\mapsto(1,a,a^{-1})$. The fork involution swaps the last
two coordinates in both cases. For twisted $D_n$ the field
generator to its $f$-th power equals the fork swap on the
entire fixed-point group, since their product is its defining
Frobenius. Hence the field--diagram relations hold on the
envelope, giving the semidirect-product action.
The scalar-removed subgroup is invariant: it is the preimage
of the $p'$-part of the quotient torus.

Compose with $X\to\operatorname{Aut}(S)$. The map from the simply
connected group to $Q$ after applying the resulting automorphism,
and the map obtained by actual conjugation after projection to
$Q$, induce the same map to $S$. Their pointwise difference
is a homomorphism from the perfect simply connected group to
$Z(Q)$, hence trivial. This proves preservation of the kernel
and agreement on $Q$. In particular $Q\cap Z$ is fixed pointwise.
After restriction to this image of $X$, divide $H_1$ by the kernel
of the map from $\mathbf G^F$ onto $Q$, and form the central product
$T$ of this quotient with $Z$ over $Q\cap Z$.

The action extends by the identity on $Z$, and $T/QZ$ is
abelian of order prime to $p$. The finite comparison uses the
multiplication in $X$ and allows a nonsplit central covering group.

To realize the finite comparison from \textup{Lemma~\ref{lv:fourier}}, put
$N_0=QZ,\ D=T/N_0$, and
$\mathcal H_0=(T\rtimes X)/\{(n^{-1},n):n\in N_0\}$.
On the free right $kX$-module $k\mathcal H_0$ take the operators
of left translation $L_h$ and the diagonal operators $P_\chi$
which multiply the $tX$-coset by $\chi(tN_0)$,
$\chi\in\widehat D$. Under a translation a diagonal operator is
conjugated to another diagonal operator times a scalar in
$\mu=\mu_{\exp D}(k)$, because the coset action is affine on $D$.

The finite group $\mathcal H=\{zP_\chi L_h\}$ has a normal subgroup
$\mu\times T$; the quotient has order $|D|[X:N_0]$, prime to $p$.
Averaging the $P_\chi$ gives the projections onto individual cosets.
For coset representatives $t_v,t_w$, the corner of
$L_{t_v x t_w^{-1}}$, $x\in X$, realizes the matrix entry
$(v,w)$ with coefficient $x$. Thus the tautological scalar sector
maps onto ${\rm Mat}_{|D|}(kX)$; both dimensions are $|D|^2|X|$,
since the scalar, character and translation coordinates are unique.

The image of $B$ is a single primitive matrix summand with centre
dimension $k(B)$; its largest Cartan elementary divisor is
$\delta(B)$.
Write $N=\mu\times T$. Choose a primitive
$N$-block $c$ under the matrix block, and write $I$ for its inertia.
On an $X$-module in $B$, the restriction of the corresponding
matrix module to $N_0$ is the sum of the $|D|$ conjugates of
its restriction, one from each $tX$. Consequently the component
block under $c$ is one of those covered by a $T$-conjugate of
$b$; this conjugacy is an inner-diagonal change of representative.

We keep this same $c$ in the ensuing calculations. The central
characters on $Z$ and $\mu$ have not changed.
Then
\begin{equation}\label{cll:regular-count}
 k(B)\le|\Gamma|k(c),\;
 \delta(B)=\delta(c),\;
 \Gamma=\operatorname{im}\bigl(I\longrightarrow\Out_{k\text{-alg}}(k Nc)\bigr).
\end{equation}
Indeed let $R=I[c]$. In each $R/N$-degree choose a unit
which centralizes $kNc$, by multiplying a group unit by its inner
implementer inverse. Products of these units have factor set in
$Z(kNc)^\times$. This centre is local with residue field $k$.
The units congruent to one modulo its radical form an abelian group
of $p$-power exponent. Their positive-degree cohomology for the
$\pp$-group $R/N$ vanishes by transfer.

Rescaling the homogeneous
units therefore leaves a scalar factor set, and
$kRc\simeq kNc\otimes_k k_\alpha[R/N]$.
Each primitive factor is a matrix algebra over $kNc$, so its block
has $k(c)$ ordinary characters by centre dimension. Choose the
factor $d_0$ covered by the actual block and pass to
$I_0=I_I(d_0)$. For each $\theta\in\Irr(d_0)$ the projective
characters of its stabilizer give at most $|(I_0)_\theta:R|$
extensions above the orbit of $\theta$. Summing over orbits yields
at most $[I:R]k(c)=|\Gamma|k(c)$.

Fong--Reynolds and the
$\pp$-indices preserve defect, as does the initial matrix
equivalence. This proves \eqref{cll:regular-count} for the selected
block. The matrix size on the inner kernel need not be one.

In even characteristic the parameter under consideration is the identity.
Multiplication
from the simply connected group times the ambient scalar torus onto the
regular group has $2$-primary central kernel, hence is bijective on
geometric points and on Frobenius fixed points. Consequently a regular
block above $b$ is $b$ times a scalar-torus block. Removing the scalar
Sylow $p$-group and choosing the scalar characters leaves $k(b)$, its
defect and its fusion system. A nontrivial pure quotient-character twist
changes the chosen remaining scalar character.

We first determine the block on the regular group to which Jordan
decomposition applies. Recall that $\mathbf H^F=P_c\times H_1$, with
the scalar-removed subgroup $H_1$. Let $\bar H_1$ be the quotient of
$H_1$ by the kernel of the map from $\mathbf G^F$ onto $Q$, so that
$T=\bar H_1Z$, and let $Z_1=\bar H_1\cap Z$.
In the sector of $\lambda\in\Irr(Z)$ the map
\[
 \mathcal OT e_\lambda\longrightarrow
 \mathcal O\bar H_1 e_{\lambda|_{Z_1}},\;
 (v z)e_\lambda\longmapsto\lambda(z)v e_{\lambda|_{Z_1}}
\]
is an isomorphism with inverse $v e_{\lambda|_{Z_1}}\mapsto v e_\lambda$.
Indeed the two
expressions for an element of the central product differ by an
element $a$ of $Z_1$, which acts by the scalar
$\lambda(a)$.

The same map on each
centralizer algebra commutes with the Brauer homomorphism. Removing
the tautological $\mu$-character and inflating from $\bar H_1$ to $H_1$
therefore takes $c$ to a particular block $c_{\rm reg}$ of $H_1$.
The regular block is $\widehat b=B_0(P_c)\otimes c_{\rm reg}$.
Its $p'$-parameter $s'$ projects to the given adjoint parameter up to
rational conjugacy. Indeed restriction of its rational Lusztig series
in the regular embedding and uniqueness of the modular series of a
covered block give this by Schaeffer Fry--Taylor--Vinroot,
Proposition~4.6~\cite{ref-a34a387e}, and Brou\'e--Michel,
Theorem~2.

2~\cite{ref-c23c4fb7}.
The dual regular map has connected central kernel. By Lang's
theorem a rational conjugator has a rational preimage. After
conjugation by it, the possible choices of $s'$ differ by rational
central scalars and have the same algebraic centralizer.

In odd characteristic apply Enguehard's Jordan decomposition to this
$\widehat b$, using the published Theorem~1.6~\cite{ref-85a24d30}
and the expanded Theorem~1.4(B)~\cite{ref-96b07456}. We cite
Enguehard's local statements below by their English numbering.
The prime
$p\ge5$ is good and $q>2$ ensures the Mackey hypothesis by
Bonnaf\'e--Michel, Theorem~3.8(3)~\cite{ref-92238cf1}. The dual
centralizer is connected. The theorem gives a height-preserving
bijection on ordinary characters of the selected blocks and an
isomorphism of their defect groups.

Enguehard's Assumption~2.1.2 uses the order of the base field
modulo $p$ and an odd prime. Its additional restrictions for
exceptional components or triality at three are absent in these
types and ranks. For rational
signs the factors are two odd special orthogonal groups
in $B$, a symplectic and an even special orthogonal group in $C$, or
two even special orthogonal groups in $D$. For an exchanged pair,
projection to one factor identifies the rational group with the fixed
points of the composite Frobenius on that factor, over $q^2$ with its
induced form.

A two-dimensional rotation torus is retained. The product
of the ambient scalar torus and the natural factors, and the connected
Jordan group, have a common cover by central $2$-primary isogenies:
use the simply connected covers of the derived factors and the signed
torus coordinates. To check the isogeny, choose the vector torus
with weights $e_i,-e_i$ on its natural coordinate pairs.
The roots in each signed space are differences and signed sums, with
the appropriate axial roots in types $C,B$.

In the common rational
root datum of the Jordan group and the product displayed above, the
vector, adjoint and simply connected choices differ only by lattice
indices which are powers of two. The regular scalar isogeny has the
same property. Thus, with $2$ inverted, the datum is the direct
product of the sign root data and the regular scalar torus, including
a residual rotation plane in its sign factor. Frobenius preserves
the lattices and acts by signed permutations, allowing an interchange
of the two geometric sign sets.

The intersection of the two integral
cocharacter lattices contains their common coroots, and has
$2$-power index in each. It gives a common root datum mapping
to both by central isogenies.

To see the effect on an individual block, write $J$ for the rational
target of either isogeny and $M$ for its rational image. The central
kernel and the abelian quotient $J/M$ are $2$-groups. The rational
kernel acts trivially on a unipotent character and hence on its entire
block, so projection identifies the corresponding central summand with
the image algebra. Let $d_0$ be a unipotent block idempotent of $J$,
and let $\Lambda=\Irr(J/M)$. Each $\chi\in\Lambda$ is trivial on
the subgroup generated by the $r$-elements, since $r$ is odd.

Under
the central twist rule it therefore corresponds to a rational central
dual element $z_\chi$ of $2$-power order
(Schaeffer Fry--Taylor,
Proposition 2.7(i),(ii)~\cite{ref-270fde52}). By Brou\'e--Michel,
Theorem~2.2~\cite{ref-c23c4fb7}, the idempotents $d_0^\chi$
lie in disjoint modular series at the distinct $z_\chi$.
Put $d_M=\sum_{\chi\in\Lambda}d_0^\chi$. For
$R=\mathcal O$ or $k$ one has
\[
 RJd_M=\bigoplus_{\chi\in\Lambda}RJd_0^\chi,\;
 (RJd_M)^\Lambda=RMd_M\xrightarrow[\ a\mapsto a d_0\ ]{\ \sim\ }RJd_0 .
\]
Indeed twists detect the nonidentity cosets of $M$, and the inverse
of projection sums the translates of the chosen summand. Thus $d_M$
is a single primitive, $J$-invariant block of $M$.

Projection sends
$x d_M$ to $x d_0$ for $x\in M$, so ordinary restriction is a
degree-preserving bijection. We record the local identification explicitly.
For a $p$-subgroup $A\le M$, taking the Brauer construction of this
interior algebra isomorphism gives
\[
 k C_M(A)\operatorname{Br}_A(d_M)
 \ \xrightarrow{\ \sim\ }\
 k C_J(A)\operatorname{Br}_A(d_0),\;
                 x\longmapsto x\operatorname{Br}_A(d_0).
\]
Indeed projection commutes with conjugation and relative traces, and
the Brauer map on each group algebra keeps its $A$-fixed group
elements. Local primitive idempotents correspond. For $A\lhd A'$
the further Brauer map sends $\operatorname{Br}_A(d_0)$ to
$\operatorname{Br}_{A'}(d_0)$, preserving the normal-subpair
test and hence all inclusions of subpairs.

Whenever $\operatorname{Br}_A(d_0)\ne0$, one has $J=M C_J(A)$.
Otherwise a nontrivial $\chi\in\Lambda$ trivial on $C_J(A)$
would give $\operatorname{Br}_A(d_0^\chi)=\operatorname{Br}_A(d_0)$,
contradicting orthogonality. For matched local idempotents $f_A,e_A$
in $M,J$, respectively, it follows that
\[
                 N_J(A,e_A)=N_M(A,f_A)\,C_J(A).
\]
In fact the local isomorphism commutes with $N_J(A)$-conjugation, and
any conjugator in $J$ agrees on the pair and on the elements of $A$
with one in $M$ after removing a factor in $C_J(A)$.

Thus the two
automizers have the same image in $\operatorname{Aut}(A)$. Across
the central kernel the preimage of a $p$-subgroup is its direct
product with the kernel. Each element of that subgroup has a unique
$p$-element lift, and its centralizer lifts as well. For either
isogeny the dual map sends the identity to the identity, whose
algebraic centralizer is the connected dual group. By
Schaeffer Fry--Taylor--Vinroot, Lemma~4.9~\cite{ref-a34a387e},
pullback therefore gives a bijection from the unipotent characters
of $J$ to those of the common rational cover.

It factors through
restriction to $M$ and inflation.
The projection above identifies the block $d_0$ of $J$ with the
block $d_M$ of $M$, including each degenerate associate
separately. The rational
scalar Sylow groups on the regular and Jordan sides are isomorphic:
duality gives dual abelian $p$-groups, and the central isogenies have
invertible degree at $p$. Dividing the ordinary counts and defect
orders by the common scalar order gives
\[
\begin{array}{c|c|c}
 &k(c)&\delta(c)\\\hline
\text{separate signs}&\kappa_w\kappa_u&D_wD_u\\
\text{identity or exchanged signs}&\kappa_w&D_w .
\end{array}
\]
The same calculation at each height gives the convolution of the
two height counts in the first row and the individual height count
in the second.

Indeed Enguehard's Theorem~1.4(B.3)~\cite{ref-96b07456} preserves heights,
and the direct scalar Sylow factor has degree-one characters.

We need the action of the marked normalizer on the abelian base of
the defect group. Write $(\mathbf M,\lambda_M)$ for the regular
$d_H$-cuspidal datum of $\widehat b$ and let
$A_0=Z(\mathbf M)^F_p$. We describe its torus in coordinates,
in a form valid at every odd prime. For a separately rational
factor $d=d_H$. For a pair exchanged by $F$, the normalized
square of Frobenius on one signed factor uses $d$.
On the two conjugate copies of a $\Phi_d$-constituent the
normalized Frobenius has characteristic polynomial
$\Phi_d(X^2)$.

This follows by writing its action as
$(v,w)\mapsto(\tau w,v)$, where $\tau$ is the normalized square on
one copy. For even $d$ this polynomial is $\Phi_{2d}$.
For odd $d$ it is $\Phi_d\Phi_{2d}$.
Exactly the factor $\Phi_{d_H}$ has value divisible by $p$
at $q$. Its rational subspace projects onto the constituent
in each sign factor.
An individual residual rotation plane has normalized Frobenius
of order at most two under its defining field. For an exchanged
pair the normalized Frobenius over $\mathbb F_q$ therefore has order
at most four.

On the moving signed cycles its order divides $2e$.
These orders are prime to $p$. Thus the full cyclotomic centre with
indices $d_Hp^j$, $j\ge0$, used by Enguehard,
(4.1.1.2)--(4.1.1.3)~\cite{ref-96b07456}, has the same centralizer as its
$\Phi_{d_H}$-part here.

Recall that $s=d/(2,d)$. An exchanged signed slot
is a cycle of length $2s$ with polynomial $X^{2s}-\delta$,
where $\delta=1$ for odd $d$ and $-1$ for even $d$.
On its $\Phi_{d_H}$-torus in the regular group the restrictions of the
natural weights are represented by
$\pm\zeta^{\,j}$, $0\le j<2s$, in $\mathbb Q(\zeta)$,
where $\zeta$ has order $d_H$. On the subgroup of order
$p$ these weights are represented by $\pm q^j\bmod p$,
up to a common choice of generator. Reduction at
$\zeta\mapsto q\bmod p$ is injective on the root-of-unity
group generated by $\zeta$ and $-1$.

Thus the same pairs of
weights coincide or are negatives of each other in the two
calculations. Different slots are independent. The classical roots
are differences or signed sums of coordinate weights, or a weight
or its double. Since $p$ is odd, precisely the same roots vanish
on the cyclotomic torus of the regular group and on the finite toral base.
A residual plane whose rational rotation torus has order divisible
by $p$ gives a slot. Every other residual plane has trivial rational
$p$-part.

When $d_H$ is odd or twice an odd integer, the repeated weights
from the two signs can give a two-dimensional isotypic space in
the regular group. Its general linear or unitary centralizer acts
trivially on the base. When $4\mid d_H$ the weights on one
exchanged slot are distinct. Inside the group centralizing the
chosen dual parameter, the two geometric signs are preserved.
Projection of the torus of the regular group onto each sign gives
exactly the factor torus for this centralizer calculation.

Consequently $\mathbf M$ is the Levi subgroup of Enguehard, (4.1.1.2),
split for the set of indices $d_Hp^j$ with $j\ge0$, and the local
character that Cabanes--Enguehard, Definition~4.6~\cite{ce-twisted},
attach to this datum is $\lambda_M$ itself. By (4.1.1.2)--(4.1.1.3) and
the paragraph following them in Enguehard's proof of
Proposition~4.1.1~\cite{ref-96b07456}, there is a defect group of
$\widehat b$ whose intersection with the maximal torus chosen in that
proposition is $A_0$, and $C^\circ_{\mathbf H}(A_0)=\mathbf M$.
The derived group of $\mathbf H$ is simply connected.

Kessar--Malle's proof
of Proposition~3.10~\cite{km-lusztig-blocks} gives
$C_{\mathbf H}(A_0)=\mathbf M$ and the local block containing
$\lambda_M$. The local block in this subpair
has central defect $A_0$. Its $p'$-series character $\lambda_M$
is trivial on $A_0$, so it is the unique character inflated from the
dominated defect-zero block. The toral automizer is consequently
the action of $N_{\mathbf H^F}(\mathbf M,\lambda_M)/\mathbf M^F$.
Choose dual rational tori as in Enguehard,
Proposition~2.2.6~\cite{ref-96b07456}.
On the dual side let $\alpha$ be the local unipotent Jordan label.

By Proposition~2.4.3(b) the stabilizer corresponds to the relative
Weyl stabilizer of $\alpha$ for
$C_{\mathbf M^*}(s')$ in $C_{\mathbf H^*}(s')$.
In the proof of Proposition~2.4.3(a), just before (2.4.3.2), the
rational representatives induce dual automorphisms of the Levi and
its dual. Their torus actions are contragredient. Dualizing back
gives the same matrices on the common cocharacter lattice, and the
torus isomorphism in the proof of Proposition~4.1.2 transfers them
to the toral subgroup. With $2$ inverted, the same isomorphism maps
scalar summand to scalar summand.

On $A_0/P_c$ the marked
action on elements of order $p$ is therefore the signed relative
Weyl action of the individual unipotent core. It is the product
$W_w\times W_u$ described below for rational signs. For exchanged
factors the stabilizer fixing the dual mark preserves its two
geometric sign spaces. Frobenius interchanges their Weyl
stabilizers, so its fixed points are $(x,Fx)$ with $F^2x=x$.
Projection also preserves the cuspidal character test. For a
parabolic on one sign with unipotent radical $V_0$, use the
radical $(V_0,FV_0)$ on the product.

The second coordinate
of a Deligne--Lusztig point satisfies $yFV_0=FxFV_0$.
Its first condition becomes $x^{-1}F^2x\in V_0 F^2(V_0)$.
Projection to $xV_0$ has inverse $xV_0\mapsto(xV_0,FxFV_0)$,
respecting the left and right fixed-point group actions. Thus the
corresponding inductions agree. The marked group is one $W_w$
over $q^2$, with coordinate multipliers in $\langle q^2,-1\rangle$
and the indicated sign constraint in even type. A return exchanging the
two signs within the normalizer in the regular group has to be
accounted for in the upper group.

By Lang's theorem on the connected
local Levi, every rational relative Weyl element has a rational
representative. The subgroup $U$ induced on the base by that defect
group is a Sylow $p$-subgroup of this marked group. The actions of
the upper returning elements will be taken on the actual algebra of $c$.

For an example where separation fails, take the isogeny
$\mathrm{SL}_2\to\mathrm{PGL}_2$ over $\mathbb F_{41}$ at
$p=5$. Its rational image is $M=\mathrm{PSL}_2(41)$. The
regular dual parameter $\operatorname{diag}(i,-i)$, $i^2=-1$,
corresponds to an order-four character $\theta$ of the split
torus $T=C_{40}$. A Sylow $5$-subgroup has order five and
centralizer $T$ in the projective linear group. Weyl inversion
changes the order-four $5'$-mark, so its block has inertial index
one. On $T\cap M=C_{20}$ the mark has order two, so the
whole normalizer, generated modulo the torus by inversion, fixes
the restricted mark.

Its $M$-block is stable since
$J=M N_J(P)$ for $J=\mathrm{PGL}_2(41)$
and $P\in\operatorname{Syl}_5(J)$. It is covered because its local
idempotent times the one at $\theta$ equals the latter in $k T$.
The cyclic-defect formula gives
counts five and four, respectively. Here the quotient sign returns
the upper block because the parameter and its negative are conjugate.

For completeness, suppose two products of finite fusion systems are
isomorphic by a fusion-preserving group isomorphism and have a
common direct scalar factor. Here is a direct proof of cancellation
under this hypothesis. Encode a finite fusion system on a group
$P$ by the multiplication graph of
$P$ and, for each $1\le j\le n$, by the relation on pairs of
$j$-tuples recording that a single fusion morphism sends one tuple
to the other. Take $n$ at least the orders of the groups being
compared, so tuples recover every morphism by listing generators.

All these relations are coordinatewise in a direct product of fusion
systems: the two coordinate morphisms restrict from their product
to the subgroup generated by the given tuple. For any finite test
structure with this signature, the number of relation-preserving
maps into a product therefore multiplies. Every test has at least
one map to the scalar factor, the constant identity map. Cancelling
the common factor gives equal test counts for the two residual systems.

To see that these determine an isomorphism, partition maps according
to their kernel equivalence relation, giving each quotient test the
images of its original relations. Induction on test size recovers
the number of injective maps. Testing by each residual structure
gives injections both ways; since the sets are finite, they have
equal sizes and their corresponding relations have equal cardinalities.
Either injection is consequently an isomorphism, including for the
group multiplication.

This proves cancellation for such products.

\begin{lemma}\label{cll:twists}
Let $h$ be the order of the effective subgroup of $\Gamma$ coming
from stabilizing pure quotient-character twists. For separately rational
signs, $h\le2$ when $w\ne u$, and $h\le4$ in general. For identity
$h=1$. For exchanged signs $h\le4$, and the graph-field image of
the inertia is cyclic.
\end{lemma}
\begin{proof}
In even characteristic $h=1$ by the direct product calculation above.
Assume now that $q$ is odd.
Inflate a stabilizing twist to the original regular group. It is trivial
on the removed scalar Sylow.

For the rational regular lift $s'$ of
the adjoint parameter $s_0$, the embedding in
Enguehard, (1.3.5.1), Propositions 2.4.3(a), 2.4.4(a)~\cite{ref-96b07456} identifies the
stabilizing twists with the stabilizer in $A_{\mathbf G^*}(s_0)^F$ of
the connected-centralizer conjugacy class of the unipotent
$d_H$-cuspidal datum. On projection to one factor of an exchanged
pair the datum is $d$-cuspidal.
Exchanging unequal rational weights would exchange two block data
of different defect orders, since $D_v$ increases strictly.

The ordered
geometric stabilizer modulo its connected part is trivial for two
symplectic spaces, and of order at most two for two orthogonal spaces:
the latter quotient records the common value of two determinants.
Odd special orthogonal duals already have component group of order at
most two. Allowing an exchange of two symplectic or two even orthogonal
spaces of equal dimension adds at most two.
A central lift of the identity parameter has trivial such stabilizer.

For a Frobenius exchange the bound is four in split even type, two
in twisted even type and odd Spin. Indeed the commutator with a
preimage of $s_0$ in the simply connected cover of $\mathbf G^*$
embeds the geometric component group $F$-equivariantly in the
centre of that cover. In even rank
the twisted Frobenius interchanges the two nonvector central
involutions, leaving at most two fixed elements.
An exchange in even orthogonal dimension $2n$ requires $n$ even since
the two eigenspaces have the same dimension $n$, and determinant
one requires the negative dimension to be even.

In split even type the two vector
lifts of the adjoint parameter are interchanged by Frobenius. By
finite-torus duality the prescribed component character is nontrivial
on the kernel of the vector isogeny: triviality there would give a
rational lift. More explicitly, the vector lattice $\mathbb Z^n$
is self-dual, so the dual of ${\rm Spin}\to{\rm SO}$ is
${\rm SO}\to{\rm PSO}$. In corresponding rational maximal tori
the annihilator of the kernel of the former map is the image of
the latter by finite-torus duality.

The restriction of the
Lusztig-series central character is that of the dual torus
character, by Schaeffer Fry--Taylor, Proposition~2.7(i).
Both vector lifts are taken to their negatives by Frobenius, so
neither is rational. Multiplication of the label by a $p$-element
leaves this obstruction unchanged, since that element has a unique
$p$-element lift through the order-two kernel. The kernel of the
central character on the four-group centre is therefore one half-spin
line.

The vector diagram interchanges these two lines, while field and
diagonal maps fix them. Thus the stabilizer has pure field projection.
The graph-field group in twisted even type is cyclic; odd Spin has
only the field group here.
\end{proof}

The ramification index inside the labelled inertia. For rational signs or identity choose, in the graph-field image of $I$,
a cyclic subgroup of index $g\le2$ and order dividing $f$.
In the twisted cyclic group of order $2f$ intersect with its squares.
For a Frobenius exchange use its whole cyclic image, $g=1$.
Let $y$ lift a generator of the subgroup; take its $p'$-part since
$I/N$ is a $p'$-group. The correction by a quotient twist is an
actual automorphism $(z,x)\mapsto(z\chi(x),x)$ on $\mu\times T$.

It kills no information on the block and fixes every $p$-element.
Set $Y=N\langle y\rangle$. The elements over the identity of the
graph-field projection act by inner automorphisms times pure quotient
twists. Modulo the image of the stabilizing pure twists, the
effective inertia is thus a quotient of its graph-field projection.
If $a$ is the order of the image of the chosen cyclic subgroup
in this quotient, then
\begin{equation}\label{cll:cost}
 |\Gamma|\le gha,\; a\mid[Y:Y[c]],
\end{equation}
and $a$ also divides the order of the chosen cyclic projection.

Here $Y[c]$ is Dade's inner-action kernel on $k Nc$.

Take a maximal pair $(P,b_P)$ of $c$ and its canonical character
$\eta$ on $M_0=P C_N(P)$. Put
\[
 L=N_Y(P)_\eta,\; H_0=L\cap N,\; K_0=L\cap PC_Y(P),\;
 E=H_0/M_0,\; A=L/K_0\le\Out(P).
\]
We have $Y=NL$; $A/E$ is a cyclic $p'$-group. By
Malle--Navarro--Sp\"ath, Theorem 4.2(a)~\cite{ref-915c839c}, from Murai, Theorem 3.13~\cite{ref-a45fdb0f},
$Y[c]=N(K_0\cap H_0^\perp)$. The commutator pairing embeds the kernel
of $Y/Y[c]\to A/E$ into $\operatorname{Hom}(E,\mathbb C^\times)$: $H_0$ and
$K_0$ commute modulo $M_0$, so commutation in the projective
character extension gives a linear character on $H_0/M_0$ for each
element of $K_0$. Its annihilator is precisely $K_0\cap H_0^\perp$.
The kernel is cyclic because $Y/N$ is cyclic. Hence
\begin{equation}\label{cll:pair}
             [Y:Y[c]]\mid |A/E|\,\exp(E/[E,E]).
\end{equation}
This uses the canonical character on the lower pair; an extension of
$\eta$ to the entire upper normalizer is unnecessary.

Let $V$ be the abelian base of the defect group and $U=P/V$ its
permutation subgroup. An abelian subgroup projecting onto
$1\ne J\le U$ has order at most $|J||V^J|$. The transitive image
on each $J$-orbit $O$ of axes is regular, whence
$|J|\le\prod_O|O|<[V:V^J]$. Thus $V$ is the unique abelian
subgroup of its order in $P$. It is characteristic and fully
centralized in the lower fusion system. On one factor its marked
automizer is $W_v=G(e,\epsilon_v,v)$, the monomial group with
cyclic entries of order $e$ and sum of exponents zero modulo
$\epsilon_v$.

Here $\epsilon_v=1$ for full signed type and
$\epsilon_v=2$ for an empty or degenerate even orthogonal core.
For a product put $W=W_w\times W_u$, omitting weight zero.

Since $C_P(V)=V$, the automizer induced by $P$ is $U$.
The uniqueness of the abelian base makes $V$ fully normalized,
so $U$ is a Sylow $p$-subgroup of its fusion automizer. The
kernel of reduction to $V[p]$ is a normal $p$-group and lies
in $U$, which acts faithfully by permutations on $V[p]$.
Thus restriction to $V[p]$ is injective on the fusion automizer of
$V$, with image $W$.
The extension axiom for the saturated block fusion system extends
every element of $N_W(U)$ to $P$.

Restriction of outer
automorphisms to $V[p]$, modulo $U$, has $p$-group kernel:
the congruence kernel on $V$ is a $p$-group, fixing $V$
pointwise forces the identity on $P/V$ by faithfulness, and the
remaining ambiguity embeds in the $p$-group of derivations $U\to V$.
It follows that $E=N_W(U)/U$. Also $A$ is a $p'$-group. Its
representatives normalize the unique pair on $V$ below $(P,b_P)$;
on $V[p]$ they normalize both $W$ and $U$. A restriction lying in
$W$ is already represented by $N_W(U)$.

Thus
\begin{equation}\label{cll:linear}
                    A/E\ \lhook\joinrel\longrightarrow\
                    N_{\mathrm{GL}(V[p])}(W)/W .
\end{equation}
For each $v$, write a monomial as a diagonal times a permutation.
It normalizes a pure permutation group $U_v$ if and only if its
permutation normalizes $U_v$ and its diagonal is constant on each
$U_v$-orbit. The quotient has this diagonal of exponent dividing
$e$, with split permutation part $N_{\mathfrak S_v}(U_v)/U_v$;
the parity constraint on the diagonal is preserved by permutation.
On $p^j$ letters take the usual iterated wreath Sylow $U_j$.
Its central diagonal $C_p$ has the bottom $p$-sets as its
orbits.

A normalizer preserves this system and has the same
multiplicative slope on every bottom set because it normalizes the
central diagonal. The independent translations belong to the Sylow,
and the common-slope representatives commute with the lifts of the
upper permutations. Induction from $j=1$ gives
$N_{\mathfrak S_{p^j}}(U_j)/U_j=C_{p-1}^j$. In a general
degree $v=\sum a_jp^j$, the $a_j$ orbits of size $p^j$ can
also be permuted, with their permutation representatives split.

Abelianizing leaves coinvariants of the cyclic-slope factors and
a permutation sign of exponent two. In a split semidirect product
the images of the abelianized kernel and complement generate
the abelianization; $e$ and $2$ divide $p-1$. Consequently
\begin{equation}\label{cll:exponent}
                          \exp(E/[E,E])\mid p-1 .
\end{equation}

Which signed actions occur inside the upper group. For a single returning factor $v=w\ge5$, the diagonal of $W_w$ is
its Fitting subgroup, since the quotient $S_w$ has trivial Fitting
subgroup. Its coordinate characters are distinct: entries $\zeta$
and $\zeta^{-1}$ on a chosen and a third axis separate it from a
second axis also for the even group. Thus a linear normalizer is
monomial. Conjugating transpositions shows that ratios of its
coefficients belong to $\mu_e\subseteq\mathbb F_p^\times$.

Modulo $W_w$ its order divides $\epsilon_w t$. For equal heavy
factors their two coordinate modules are irreducible and inequivalent
as modules for the product $W$. A linear normalizer may interchange
them; its square preserves them. Its order modulo $W$ divides $4t$.

\begin{lemma}\label{cll:geometry}
For two separately rational signs, an actual element of $L$ on $V[p]$
is a common scalar times a signed $q$-power monomial in the natural
slot basis. An ordered return has order modulo $W$ dividing $2t$,
or $t$ if all positive factors are full signed. An exchange of equal
weights has order modulo $W$ dividing $4t$.
\end{lemma}
\begin{proof}
In this lemma the signs are separately rational, so $d=d_H$.
Write $(\mathbf M,\lambda)$ for the original regular $d$-cuspidal
datum at $s'$, so that $\lambda=\lambda_M$.

Enguehard constructs $\mathbf M^*$ as the centralizer
of the $\Phi_d$-subtorus of the centre of the connected factor Levi
(Proposition 2.1.4~\cite{ref-96b07456}). In the usual coordinate tori its moving
axes are $w+u$ disjoint signed cycles of length $s$, positive for
odd $d$ and negative for even $d$. In the natural module a cycle
is a hyperbolic pair of $\mathbb F_{q^s}$-lines in the first case
and a norm-one $\mathbb F_{q^{2s}}$-line in the second. The
$p$-part of its rotations is $C_m$; its weights on that space are
$\beta,\beta^q,\ldots,\beta^{q^{s-1}}$ and their inverses for a
generator $\beta$ of the character group.

At order $p$ the
nonzero characters of each slot form a set of $e$ distinct signed
powers. Characters from different slots have disjoint support.
The residual is the zero-weight space.

Indeed the $\Phi_d$-constituent of a signed cycle has nonzero projection
to every coordinate of that cycle, and weights on it are the distinct
signed powers just described. Different cycles give independent
constituents. Hence the algebraic centralizer in the original group
has a coordinate torus on the moving spaces and a possibly larger
classical group on the combined residual. Dualizing the relative Weyl
action takes inverse transposes of signed permutation matrices on the
same coordinates.

Spin, vector and regular lattice indices here are
$2$-primary, and the factor of two in interchanging root lengths
of $B,C$ is invertible at $p$. A matched residual group
$\mathrm{SO}_2$ contributes its toral axis; an unmatched one has trivial
$p$-part. Thus $Z(\mathbf M)^F_p$, after removal of the ambient
scalar, is the displayed rank-$(w+u)$ base in the actual natural
group. Its centralizer before removal is $\mathbf M^F$, by the
nonzero and zero weights. Projectively the $p$-subgroup lifts
uniquely to isometries through the vector central kernel of order
at most two.

An element centralizing it projectively centralizes
that lift. These facts also give the algebraic centralizer from the
weights on the order-$p$ layer.

By Enguehard, Proposition 2.1.6~\cite{ref-96b07456} the block of $\lambda$ defines a
subordinate pair on this torus. Passage through the central factors
above gives the pair on $V$; its order identifies it in a maximal
pair by uniqueness of the abelian base. To identify its stabilizer
before taking the scalar quotient, apply Enguehard, Proposition 2.1.7~\cite{ref-96b07456}
with ambient group $\mathbf M$ itself. The block of the pair is
$b_{\mathbf M^F}(\mathbf M,\lambda)$. An element $g$ normalizing
$\mathbf M$ sends it to the block with datum
$(\mathbf M,{}^g\lambda)$. If $g$ stabilizes this local block,
injectivity on $\mathbf M^F$-conjugacy classes gives
${}^g\lambda=\lambda$, since inner conjugation fixes every
ordinary character of $\mathbf M^F$.

One can also distinguish this character inside the block. Recall
that $A_0=Z(\mathbf M)^F_p$ is the full toral base before removal
of the regular scalar. It is fully centralized, and its centralizer in
the full defect group is $A_0$, by the faithful permutation action
on the moving axes. Hence the local block has central defect $A_0$.
The character $\lambda$ kills $A_0$, because the central
character in its $p'$-series is the restriction of the torus
character dual to its $p'$-parameter
(Schaeffer
Fry--Taylor, Proposition~2.7(i)~\cite{ref-270fde52}).

Thus $\lambda$ is the inflation
of the unique ordinary character of the dominated defect-zero block
of $\mathbf M^F/A_0$. In the unipotent Jordan factors the same
description follows directly from
Cabanes--Enguehard, Theorem~22.9, Proposition~22.16 and Lemmas~22.17--22.18~\cite{ref-b90d1328}.
These statements concern the individual toral pair, including its
chosen residual character.

Choose the dual
maximal tori maximally split in the residual connected centralizer
as in Enguehard, Proposition 2.2.6~\cite{ref-96b07456}. The common Weyl-group
embedding of Enguehard, (2.2.5.1)--(2.2.5.2) and Proposition 2.4.3(b)~\cite{ref-96b07456},
identifies this lower marked
group with the stabilizer of the unipotent datum in the two-factor
centralizer. The explicit relative groups in
Brou\'e--Malle--Michel, proof of Theorem 3.2, pp.~50--52~\cite{ref-ca5435fa} give $W_w\times W_u$
in these very coordinates. In particular the even group is genuine:
when the residual label is positive degenerate, an improper residual
correction changes its chosen defect-zero label. This determines the
basis also for a short orthogonal satellite.

Now take an upper return $\ell=(\xi,\sigma)\in L=N_Y(P)_\eta$,
with quotient twist $\xi$ and geometric part $\sigma$. It fixes
the subordinate marked pair, so it normalizes its lower automizer
$W$ by normality of $N$ in $Y$. On the cuspidal datum the
return condition is $\xi|_{\mathbf M^F}\lambda^\sigma=\lambda$
after returning the Levi, with the inverse twist for the opposite
convention. Indeed tensoring a $d$-cuspidal datum by a quotient
character tensors its block by the same character, as noted in
Enguehard, comment (b) following Proposition 2.

1.7~\cite{ref-96b07456}. The restricted
twist has $p'$-order, so the translated character still kills
$A_0$. The uniqueness just proved applies to this combined return.
The twist acts trivially on $V[p]$. Since $w\ge p\ge5$, the
ambient rank exceeds four. Its field, diagonal and diagram actions
are projective semilinear similitudes on the natural space, also
in twisted type $D$. By Gorenstein--Lyons--Solomon, Theorem~2.5.12
and \S2.7~\cite{ref-838a2072}, field automorphisms act semilinearly,
diagonal automorphisms act by similitudes and the type $D$ diagram
automorphism is induced by an improper isometry.

This applies through a half-spin quotient by passing to the simple
group and taking the unique isometric $p$-lift above. Thus
$\sigma$ preserves $V[p]$ and its zero-weight space. On the
sum of the nonzero weight spaces the isometries centralizing $V[p]$
form the rotation torus computed above, so $\sigma$ normalizes it. It sends
a nonzero weight space for $\chi$ to one for $\psi$ with
$\psi(\sigma v)=\chi(v)^{r^j}$ for $v\in V[p]$. Every slot
therefore has the same field multiplier $r^j$ (inverted in the
dual convention).

After this scalar is removed, each chosen coordinate weight goes
to another one times an element of $\langle-1,q\rangle=\mu_e$.
Hence the action belongs to $\mathbb F_p^\times G(e,1,w+u)$.
In particular triality on a short $D_4$ factor cannot introduce
an extra transformation of its coordinate lines. The permutation
part normalizes the image $S_w\times S_u$ of the lower $W$, and
therefore preserves its position orbits or interchanges equal ones.
In the ordered case the $t$-th power of the common scalar is in
$\mu_e$, leaving at most two parity characters, together of exponent
two.

If all groups are full there is no parity factor. Squaring a
return interchanging the two orbits gives the last assertion.
\end{proof}

For an example of the combined return take $p=5$ and
$J=\mathrm{GSpin}_{21}(11)$. In the dual $\mathrm{GSp}_{20}(11)$
take the involution acting as $I_{10}$ and $-I_{10}$ on two
symplectic summands. Choose the regular block whose two $B_5$
Jordan factors are principal. Each factor has nonabelian defect,
as a five-cycle moves an element of the split toral base.
The quadratic character $\xi$ of
$J/\mathrm{Spin}_{21}(11)=\mathbb F_{11}^{\times}$ is trivial
on the whole regular centre, since the spinor similitude of a
central scalar is its square.

Its dual central element is $-I$.
Exchanging the two summands returns the resulting parameter, so
the block is stable and the ordinary Jordan labels
$(1,\mathrm{St})$ and $(\mathrm{St},1)$ are interchanged, by
Enguehard, (1.3.5.1)--(1.3.5.4)~\cite{ref-96b07456}.

Take the split maximal torus $T$ dual to the torus containing
this involution and put $A_0=T_5$. Its centralizer is $T$
since no root vanishes on $A_0$ and the signed Weyl action is faithful
on the order-five coordinates. The pair at $A_0$ carries the
torus character $\theta$ on $T_{5'}$ from this parameter, by
Enguehard, Propositions~2.1.6 and 2.1.10~\cite{ref-96b07456}. The torus maps onto
$J/\mathrm{Spin}_{21}(11)$ by Lang's theorem on the connected
kernel of the algebraic torus map. Hence $\xi|_{T_{5'}}\ne1$.

The pure twist sends the Brauer label to
$\theta\,\xi|_{T_{5'}}$, and the Weyl exchange returns it.
Thus the marked transporter acts in the specified central sector
even when a constituent operation changes the toral label.

The lemma shows that every actual element of $L$ permutes the
natural coordinate lines of the marked toral automizer. On four
coordinates the abstract linear normalizer can contain triality. For a single return or two heavy factors the
preceding abstract argument already suffices.

Combining \eqref{cll:cost} through \eqref{cll:exponent} with Lemmas \ref{cll:twists}
and \ref{cll:geometry}, put $c_0=(p-1)^2/e$. We get
\begin{equation}\label{cll:ratios}
\frac{k(B)}{\delta(B)}\ \le\
\begin{cases}
8c_0 r_w &\text{one Frobenius return},\\
8c_0 r_w r_u &\text{separate unequal weights},\\
32c_0 r_w^2 &\text{equal weights, taking the larger } r_w .
\end{cases}
\end{equation}
More explicitly the cyclic index after removal of twists has bound
$a\le\epsilon_w t(p-1)$ on one factor and $a\le2t(p-1)$
on ordered pairs, improved to $t(p-1)$ for full factors. A return
interchanging equal heavy factors costs at most $4t(p-1)$.
For the one exchanged return $g=1,\ h\le4$; for separate unequal
weights $g\le2,\ h\le2$; for equal weights $g\le2,\ h\le4$.
For the identity $g\le2,\ h=1$. Multiplication gives the displayed
constants, since $c_0=t(p-1)$.
The first bound improves to $4c_0r_w$ for full signed type.
The second has prefix $4$ if all positive factors are full.
An identity label has bound $4c_0r_w$.

At $p=5,e=4$ a Frobenius exchange is impossible:
${\rm ord}_5(q^2)\le2$. Since ${\rm ord}_5(q)=4$, the field
degree $f$ is odd. The cyclic projection in \eqref{cll:cost} has order
dividing $f$. For a single factor the monomial normaliser bound preceding
\textup{Lemma~\ref{cll:geometry}} gives order modulo $W_w$ dividing $\epsilon_w t$.
For two separate factors use that lemma. Since $t=1$ and $p-1=4$,
\eqref{cll:pair} and \eqref{cll:exponent} give an effective quotient
of two-power order in either case. Thus $a=1$. For two unequal weights
$gh\le4$, and for equal weights
$gh\le8$. The identity costs at most two. This completes the proof
of \textup{Theorem~\ref{cll:comparison}}.

A bound from the lower toral automizer. \textup{Lemma~\ref{cll:geometry}} shows that every actual element of $L$
permutes the natural coordinate lines, also on short factors. The
bounds $2t$ and $4t$ of that lemma do not need its common scalar.
Consider an ordered return that permutes these lines, with possibly
different scalar multipliers on the two factors. The ratios
of its coefficients within each factor lie in $\mu_e$, and the
$t$-th powers of the two multipliers also lie in $\mu_e$.

Thus its
$t$-th power lies in $G(e,1,w)\times G(e,1,u)$, and its order
modulo $W$ divides $2t$. Squaring an exchange gives
an ordered return, so its order modulo $W$ divides $4t$.
The following calculation allows the full linear normalizer of
the lower toral automizer, including triality on a short factor.

\begin{proposition}\label{cll:abstract}
Suppose that the two signs are separately rational and that $B$
has nonabelian defect. If $p\ge7$, or if $p=5$ and $e=4$,
then $k(B)<\delta(B)$ holds without the upper coordinate
calculation of \textup{Lemma~\ref{cll:geometry}}.
\end{proposition}
\begin{proof}
Use the characteristic base and the abstract linear normalizer of
$W$ in \eqref{cll:linear}. Changing basis on $V[p]$ does not
change the bound from that normalizer. For $v\ge5$ the normalizer
of $W_v=G(e,\epsilon_v,v)$ is monomial, as proved above.
Conjugating coordinate transpositions forces the coefficient ratios
of a monomial normalizer to lie in $\mu_e$.

Thus its order modulo
$W_v$ divides $\epsilon_v t$. For $v=1$ this follows by
division in $\mathbb F_p^\times$. The heavy $W$-module is
irreducible: its diagonal characters separate the axes and its
permutations are transitive. If $1\le u\le4$, the heavy summand
is the unique simple constituent of dimension $w$; the short
space is semisimple since $p>u$. Consequently both spaces are
preserved. If $5\le u<w$, the coordinate module of $W_u$ is irreducible as well. Then $V[p]$ has a unique simple submodule of dimension $w$ and a unique simple submodule of dimension $u$, and the normalizer of $W$ leaves each invariant.

For two heavy summands an exchange of equal factors is
already allowed.

It remains to consider $2\le v\le4$. If $e/\epsilon_v>2$, the
reflections of order greater than two recover all the axes. Indeed
a nondiagonal monomial reflection has one two-cycle with coefficient
product one, and has order two. For $e=4,\epsilon_v=2,v\ge3$,
distinguish the $v$ diagonal reflections from the single class of
$4\binom v2$ off-diagonal reflections by class size. Conjugation
by a diagonal using a third coordinate adjusts parity and realizes
all four off-diagonal coefficients. For $e=2,\epsilon_v=1,v\ge3$
the respective class sizes are $v$ and $2\binom v2$.

There are four other possibilities.
\begin{enumerate}
\item For $v=e=\epsilon_v=2$, in the eigenbasis of the coordinate
switch the group is the two independent signs. The quotient of its
normalizer by this group is $C_t\wr C_2$, of exponent $2t$.
\item For $v=e=2,\epsilon_v=1$, the dihedral group of order
eight has scalar centralizer, scalar subgroup of order two and
outer group of order two. Its normalizer quotient has order dividing
$2t$.
\item For $v=2,e=4,\epsilon_v=2$, the group is generated by the
scalar $iI,\ i^2=-1$, a coordinate switch and the diagonal sign
${\rm diag}(1,-1)$.

The projective Klein four is self-centralizing:
commuting projectively with the diagonal sign makes a matrix
diagonal or antidiagonal, and commuting also with the switch forces
its ratio to be $1$ or $-1$. The normalizer on this projective
group permutes its three involutions, giving a quotient of order
dividing $6t$.
\item For $e=\epsilon_v=2,\ v=3,4$, the sign group separates
coordinates, so the invariant forms are scalar multiples of the
coordinate form. A normalizer is a similitude permuting the lines
of the reflections.

Since each has a root of norm two, its multiplier
is square. After scaling it permutes the roots $\pm e_i\pm e_j$.
The integral pairings between roots lie in $[-2,2]$ and remain
distinct in $\mathbb F_p$. Thus the permutation lifts, by its Gram
matrix, to an integral root isometry. The scalars commute with the
diagram action. The quotient exponent divides $2t$ for
$D_3=A_3$, and ${\rm lcm}(t,6)$ for $D_4$, since
$-I\in W(D_4)$. The latter bound genuinely permits triality.

\end{enumerate}
If $p\ge7$ and the weights are equal, both factors are heavy. An
element preserving both factors has order modulo $W$ dividing $2t$,
and the square of an exchange preserves both factors. Since $A/E$ is
cyclic, $|A/E|$ divides $4t$. With \eqref{cll:cost} through \eqref{cll:exponent}
and $gh\le8$, the ratio is at most $32c_0r_w^2$, taking the larger factor ratio.
The proof of \textup{Proposition~\ref{cl:odd-count}} gives $8c_0r_w<1$
in this range, so $32c_0r_w^2\le(8c_0r_w)^2<1$.
For unequal weights, an ordered return has order dividing the least common multiple
of the two quotient exponents.

The finite upper cost for unequal
weights is therefore at most $8c_0$, except that one may have to
allow $24c_0$ for $G(4,2,2)$ or $W(D_4)$. The first bound
also covers the full short $B_2$ exception. For $p\ge13$,
\textup{Lemma~\ref{cl:coeff}} gives the strict majorant $24p(8/p)^p<1$.
At eleven the degree-eleven entries in \eqref{cl:rec} suffice even
after tripling; at $w=12$ the two coefficients are $1006180$
and $22259248$, and $48c_0 H_{11,e}(12)<D_{12}$ at $m=11$.
For $w\ge13$ the tripled bound of \textup{Lemma~\ref{cl:coeff}} is below
$0.22$.

At seven, $e=2$ gives $t=3$ and the $D_4$ exponent
already divides $2t$. At $e=6$ there is no exceptional short
normalizer. The exact two comparisons in \textup{Proposition~\ref{cl:odd-count}}
apply unchanged.

Finally, at five with $e=4$ the field degree is odd, and the
cyclic index $a$ in \eqref{cll:cost} divides both the field degree
and $24$, even on the exceptional two-slot space. Thus $a\le3$
and the total effective cost at unequal weights is at most $12$.
At weights $5,\ldots,9$, the coefficients $H_{5,4}(w)$ are
$507,1270,3010,6830,14915$; each gives $24H_{5,4}(w)<D_w$.
For $w\ge10$, the evaluation at $1/2$ in \textup{Lemma~\ref{cl:coeff}}
gives $24\cdot4^5(2/5)^w/5<1$. Monotonicity covers every $m$.

For equal weights $w$, nonabelian defect gives $w\ge5$.
Since $t=1$, the heavy normalizer and a possible exchange give
$|A/E|\mid4$ by \eqref{cll:linear}. With \eqref{cll:pair} and
\eqref{cll:exponent}, $[Y:Y[c]]$ is a power of two. As $a$
divides $[Y:Y[c]]$ and the odd field degree, $a=1$. Thus
\eqref{cll:cost} and \textup{Lemma~\ref{cll:twists}} give
$|\Gamma|\le gh\le8$.
For each factor, $\kappa_w\le2H_{m,4}(w)$ and
\textup{Lemma~\ref{cl:coeff}} give
\[
 \frac{\kappa_w}{D_w}<\frac{4}{w(w!)_5}\le\frac{4}{25}.
\]
By \eqref{cll:regular-count} and the table of $k(c)$ and
$\delta(c)$ for separate signs that follows it, we obtain
$k(B)/\delta(B)\le8r_wr'_w<128/625<1$.
\end{proof}

\begin{lemma}\label{cl:coeff}
Assume $p\ge5$. Then $H_{m,e}(v)/m^v$ is nonincreasing in the
powers $m$ of $p$. For $v\ge2$, $H_{m,e}(v)<2m^v/v$;
in particular $r_v\le1$. For $v\ge p$,
\[
  16c\,H_{m,e}(v)/D_v\le \frac{8(p-1)^2}{p}4^p(2/p)^v .
\]
\end{lemma}
\begin{proof}
The exponents in \eqref{cl:H} are affine in $m$ with nonnegative
constant terms. Binomial expansion gives a polynomial of degree at
most $v$ with nonnegative coefficients. Majorize the generating
function by $F=\prod_{i\ge0}\mathcal P(x^{p^i})^m$. At $x=1/m$,
\[
 xF'/F\le(1-1/5)^{-3}+(1-5^{-5})^{-3}5/624<2,
\]
using $\sigma_1(j)\le j(j+1)/2$ and
$p^i m^{1-p^i}\le5\cdot5^{-4i}$ for $i\ge1$.

The recurrence
from $xF'=F(xF'/F)$, starting with $1,m$, gives
$[x^v]F<2m^v/v\le m^v$ by induction. Use the bounds on
$\kappa_v$ to obtain $r_v\le1$. At $m=p,\ x=1/2$ the product
$\prod_{j\ge1}(1-2^{-j})$ is at least $9/32$, and the product
over higher levels is at least $1-32/961$, by summing $2^{-p^i j}$.
Their product exceeds $1/4$; hence $H_{p,e}(v)<2^v4^p$.
Now $e\ge2,\ (v!)_p\ge p$ and the first monotonicity applies.
\end{proof}

\begin{proposition}\label{cl:odd-count}
Under Criterion~\ref{cl:marked}, the nonabelian comparisons
\eqref{cl:marked-ratios} at $p\ge7$ satisfy $k(B)<\delta(B)$.
At five the same conclusion holds with a proper-Levi alternative
when the short even signed factor is a rotation plane.
\end{proposition}
\begin{proof}
It suffices that $8cr_w<1$, since $32c\le(8c)^2$. For $p\ge13$
\textup{Lemma~\ref{cl:coeff}} gives the decreasing majorant $8p(8/p)^p<1$.
For small primes the finite computations use $H_0=1,\ m=p$ and
\begin{equation}\label{cl:rec}
 nH_n=\sum_{j=1}^n H_{n-j}\sum_{a\mid j}
       a\left(e+\frac{p-1}{e}(1+v_p(a))\right).
\end{equation}
At seven the values of $e$ are $2,6$. At weights $7,8,9,10$
the coefficients are respectively $2993,6780,14785,31222$ and
$12406,32312,80500,193039$.

Over $7\le w\le12$ the exact maxima
of $16cH_w/D_w$ are $861984/7^8$ and $1190976/7^8$, both at
$w=7$. For $w\ge13$ the lemma gives an upper bound below $0.057$.
At eleven $H_{11,2}(11)=447151,\ H_{11,10}(11)=8207564$;
in either case $16cH_{11}/11^{12}<0.001$. Use the analytic bound
from weight twelve.

At five and $e=4$, necessarily ${\rm ord}_5(q)=4$, so the field
degree is odd and the $2$-power cyclic field index in the hypothesis
is one. We have $4r_w<16/(w(w!)_5)<1$, and $8r_w^2<1$.
For $e=2,\ w=6,\ldots,11$ the coefficients are
$582,1268,2660,5390,10617,20376$, yielding a maximum below
$0.954$; the lemma applies from weight twelve. At $w=5,\ m\ge25$,
$H_{25,2}(5)=19764$ and $128\cdot19764<5\cdot25^5$.

It remains that $p=m=w=5,\ e=2$, with $D_5=15625$.
A full signed factor has $\kappa_5=H_{5,2}(5)=254$. For
symplectic and odd special orthogonal groups this is Malle,
Proposition~5.4~\cite{ref-c80f2efd}. In even type a full signed
factor has nondegenerate core, so its two covering blocks are
interchanged by the quotient character and the connected count equals the full count by the proof
of \textup{Proposition~\ref{clt:even-coefficient}}. An even signed factor has
empty $1$-core or $1$-cocore, since equal rows with no removable
hook or cohook are initial segments.

In its group
${\rm SO}_{10}^{\pm}$ the two nontrivial inverse pairs of fifth
roots have partition labels. A residual identity space of positive
half-dimension $j$ permits an improper centralizer, whereas at
$j=0$ a full-group class may split in two. The maximum unipotent
counts at $j=1,\ldots,5$ are $1,4,5,14,20$, by Carter,
\emph{Finite Groups of Lie Type}, \S13.8~\cite{ref-4389097b}. The two signed orbits of
order $25$ each use all five slots. Hence
\[
 \kappa_5\le2\cdot36+20+10\cdot4+5\cdot5+2\cdot14+20+4=209 .
\]
Thus $64\cdot209<15625,\ 32\cdot254<15625$ and
$256(254/15625)^2<1$.

For a short even signed factor at weight
$2,3,4$ the same count or $2H_{5,2}(4)$ gives $16,38,210$,
respectively. Each ratio is at most $16/25$ and
$64\cdot254\cdot16/25<15625$. At short weight one an even signed
factor has empty core and is ${\rm SO}_2$. Its rotation torus in
the connected centre is noncentral in the ambient group. Its
centralizer is a rational proper Levi even when an improper isometry
inverts the torus, so \textup{Theorem~\ref{lv:proper}} applies.
\end{proof}

\subsection{The field part at eleven}

We record a refinement explaining which ramification index can be
used in the preceding comparison, independently of any parity
assumption on a field degree. Write $q=t^f$ with $t$ prime.
In nonabelian defect the rank is at least eleven. In these ranks the
outer group has a central cyclic subgroup of order dividing $2f$ and
index at most eight, by Lucchini--Marion--Tracey, Proposition~3.11,
Table~2~\cite{ref-eb76b425}. In the case $D_8\times C_f$ take the
central direct factor $C_f$. In the abelian cases take the cyclic
field or graph--field factor.

Intersect with the actual inertia and
take the full inverse image $Y$ in $X$. This gives a cyclic step
above $QZ$ and a final step of index at most eight, including in
a nonsplit extension. At $e=10$ one has $5\nmid f$, since
${\rm ord}_{11}(Q_0^2)=5$, with $Q_0=t^f$ or $t^{2f}$.
Even values of $f$ are allowed.

\begin{proposition}\label{cl:eleven}
Suppose $p=11$ and $e=10$. Write $w=11h_1+a,\ u=11h_2+b$, with
$0\le a,b<11$, taking $u=0$ for a single rational factor. Set
$h=h_1+h_2,\ s=a+b,\ M_s=\max(1,\lfloor11^s/5\rfloor)$.
For the inverse image $Y$ chosen above, $Y/QZ$ is cyclic.
The ramification index $g=[Y:Y[c]]$ of the block $c$ of $QZ$ is at
most $4M_s$ if $h=1$ and at most $16M_s$ if $h=2$.
\end{proposition}
\begin{proof}
In \textup{Lemma~\ref{cl:cyclic}} the abelian image of order $g$ is a
$5'$-group, since $g$ divides the cyclic index.

A minimal
supplement to the kernel has its kernel in its Frattini subgroup and
is nilpotent. Its Hall $5'$-subgroup $J_0$ still surjects, and
lifts across inner automorphisms of the defect group $P$ by
Schur--Zassenhaus. In these two ranges $P=T\rtimes C_{11}^h$, with
$T=C_m^{11h+s}$. The base is characteristic: an abelian subgroup
whose image moves $k>0$ tuples has image order at most $11^k$
and meets the base in index at least $m^{10k}$.

Write $U=P/T$, and take the image of $(T/11T)^U$ in the
coinvariants $W=(T/11T)_U$. It is the $s$-dimensional subspace
of singletons, since the constant vector of a moving tuple has zero
coinvariant. Each moving summand is the regular module of a distinct
quotient $U/H_i=C_{11}$. It is indecomposable, so its kernel
hyperplanes are permuted by $J_0$. The $H_i$-fixed space in
$T/11T$ maps modulo the singletons onto the corresponding moving
line in $W$.

Thus the image on the moving lines and on $U$ is in
$(C_{10}\times C_{10})\wr\mathfrak S_h$, with the same permutation
on both sets of lines. Its $5'$-subgroup has abelianization of
order at most $4$ or $16$, respectively. At $h=2$ the Sylow
two-group has order $32$ and is nonabelian. The kernel on these two
layers acts faithfully on the singletons, since the kernel on all
layers acts unipotently on $P/\Phi(P)$ and has order prime to eleven.
For $s>0$ adjoining the scalar $C_5$ therefore bounds its
abelianization by $11^s/5$ by the coprime $k(GV)$-theorem; for
$s=0$ it is trivial.

Multiplying the two bounds proves the result.
\end{proof}

For instance, for two moving cycles the ceiling of $10^9$ times
the maximum of
\[
 647 g_e(s) H_{11,e}(w) H^*_{11,e}(u)/11^{w+u+2}
\]
over $0\le a,b\le10$ is given below. Here
$H^*_{11,e}(u)=11^u$ for $u\le3$ and $H_{11,e}(u)$ otherwise;
$g_2(s)=11^{s+4}$ is the raw Frattini bound and
$g_{10}(s)=16M_s$ is \textup{Proposition~\ref{cl:eleven}}.
The denominator uses two factors of eleven from the factorials.
\[
 \begin{array}{c|rr|c}
 (h_1,h_2)&e=2&e=10& (w,u)\text{ at the maximum}\\ \hline
 (2,0)&60301316&85675434&(32,10)\\
 (1,1)&317622134&650844831&(21,21)
 \end{array}
\]
These are integer evaluations of \eqref{cl:rec} through degree $32$.
The table is a numerical margin for any lower and residual
multiplicity product at most $647$; the local cyclic bound itself
requires only \eqref{cl:defect} and the outer group just specified.
In particular it requires no assertion that the canonical character
extends to the entire maximal-pair normalizer.

\subsection{Three and the triality group}

At $p=3$ every residual abelian defect in \eqref{cl:defect} has rank
at most four: each rational sign has at most two positive slots.
For ${}^3D_4$ the signed Sylow structure below gives rank at most
three for its abelian subgroups. These claims carry through a tame
upper quotient. The abelian case therefore follows from
Ardito--Sambale,
Theorem~17~\cite{ref-a9ab98e4}. Their Theorem~19~\cite{ref-a9ab98e4} also applies to every defect of order
at most $81$.

For the remaining classical calculations write $H_m(v)=H_{m,2}(v)$.
For all $v$, $H_m(v)\le m^v$. Indeed the exponent of
$(1-x^j)^{-1}$ is at most $m(1+v_3(j))$, and at $j=1$ is
at most $m$. For $j\ge2$ there are at least
$\binom m2(j-1)$ primitive circular words on $m$ letters: put
two distinct letters in two nonempty runs. This dominates the
exponent since $v_3(j)\le j-2$. If $L_j$ counts primitive
circular words, counting length-$n$ words by least period gives
$m^n=\sum_{j\mid n}j L_j$. Taking formal logarithms yields
$(1-mx)^{-1}=\prod_{j\ge1}(1-x^j)^{-L_j}$.
Comparing coefficients gives $H_m(v)\le m^v$.

\begin{criterion}[Ternary signed returns]\label{cl:three}
For individual primitive upper blocks with nonabelian defect assume
the following ordinary and maximal-pair comparisons, always in the
selected central character.
\begin{enumerate}
\item For unipotent labels in $B,C,D,{}^2D$ the effective return
costs at most two on the individual connected block. In even type
use its determinant restriction, with the actual degenerate core
allowed. For the signed rows in symplectic type assume that the
two connected Jordan counts, with the full negative isometry factor
when required, cost in total at most twice their product upstairs;
a factor of positive weight $v\ge3$ costs at most $H_m(v)$
before this outer factor two.

\item In odd spin type assume $k(B)=H_m(w)H_m(u)$ for distinct
rational weights, $k(B)\le4H_m(w)^2$ for equal rational weights,
and $k(B)\le4H_m(w)$ for the single exchanged return, except that
$m=w=3$ may be treated by the defect-order theorem.
\item In even spin type with two sign spaces assume
$k(B)\le8m^{w+u}$ when $(w!u!)_3\ge9$, with $u=0$ for one
exchanged factor. For $3\le w\le5,\ 0\le u\le2$ and separate
signs assume $k(B)\le 2m^{w+u}$ if the residual space is nonzero,
and $k(B)\le4J_m(w)m^u$ if it is zero.

Here
\[
 J_m(w)=[x^w]\,\frac{H(x)}2
       \left(1+3\,\frac{\mathcal P(x^2)}{\mathcal P(x)^2}\right),
 \; H(x)=\sum_{v\ge0}H_m(v)x^v.
\]
For one exchanged factor use $16\max(H_m(w),J_m(w))$
in these weights. For $m=3,\ w=4,5$ assume the respective
individual upper caps $219,513$, including an even field degree.
\end{enumerate}
\end{criterion}

The two-space distinction in this criterion is geometric. For
example in ${\rm Sp}_{12}(5)$ let the negative space in its odd
orthogonal dual consist of three anisotropic planes and let both
weights be three. The planes exhaust the negative space, although
${\rm ord}_3(5)=2$ does not divide its half-dimension $3$.
In the dual Levi there exists an improper correction on the negative
residual space precisely when that space has positive dimension:
a reflection on each of the two residual signs then has total
determinant one.

The positive residual space in this odd orthogonal
dual has odd dimension. If the negative residual space is zero,
an isometry centralizing the independent moving torus on that space
already has determinant one. This criterion uses the actual residual
space, including a residual plane.

\subsubsection{The marked scalar factor and ordinary labels at three}\label{clt:scope}
Throughout these comparisons the nondefining prime is three. The upper block is one primitive block in a specified central $3'$-character above a natural component, and its outer quotient has order prime to three. For the natural unipotent blocks the field may have even or odd characteristic. The nonidentity two-sign calculations below concern odd $q$. One must compare the canonical character of the actual maximal pair when removing a scalar or a returning field.

The next subsubsection proves a separate cancellation result for fusion systems. The block comparisons below use ordinary Jordan decomposition and the toral Brauer pair.
\subsubsection{The fusion comparison}
For a fusion system $\mathcal F$ on $P$, an element $z$ belongs to
$Z(\mathcal F)$ if $z\in Z(P)$ and every morphism $\varphi:A\to B$ of
$\mathcal F$ extends to a morphism $A\langle z\rangle\to B\langle z\rangle$
fixing $z$. This is the central extension condition of
Oliver, Definition~1.7~\cite{ref-8185e836}.
In particular every fusion automorphism of a subgroup containing $z$
fixes $z$.

An isomorphism of fusion systems carries centres onto
centres. For an abelian $p$-group $Z$ let $\mathcal C_Z=\mathcal F_Z(Z)$
denote its trivial fusion system.

\begin{theorem}\label{clt:central-cancel}
Suppose a defect-group isomorphism induces a fusion-system isomorphism
\[
  \alpha:\mathcal C_Z\times\mathcal F_0\ \longrightarrow\
             \mathcal C_{Z'}\times\prod_i\mathcal F_i,\; |Z|=|Z'|.
\]
For each positive-defect factor suppose its defect group is
$P_i=T_i\rtimes U_i$, where $T_i$ is abelian and $U_i$ acts
faithfully. Suppose the automorphism group of $T_i$ in $\mathcal F_i$
contains a subgroup having zero common fixed subgroup on $T_i[p]$.
Then $\alpha(Z\times1)=Z'\times1$, and $\alpha$ induces
$\mathcal F_0\simeq\prod_i\mathcal F_i$ on the quotients. This identifies
the scalar subgroup for every such $\alpha$.
\end{theorem}
\begin{proof}
Faithfulness gives $C_{P_i}(T_i)=T_i$, so $Z(\mathcal F_i)\le T_i$.
A nontrivial fusion centre would contain an element of order $p$
fixed by the specified toral automorphisms, a contradiction.
Defect-zero factors also have trivial centre.

The centre of a product of fusion systems is the product of their
centres. Indeed product morphisms restrict from maps on the products
of the coordinate projections. Extensions fixing the coordinate
centres therefore restrict to extensions fixing their product
elements. Conversely, test a central product element against a
morphism in one coordinate, taking the full defect group with
identity map in every other coordinate. Projection of the central
extension gives the required extension in that coordinate.

Thus the
target centre is $Z'\times1$. The source subgroup $Z\times1$
is fusion-central by the same extension test. Its image exhausts
the target centre by the order equality. The morphisms in the
quotient by this central factor are those induced between subgroups
containing it. On each side these are precisely the morphisms of the
remaining product, proving the assertion.
\end{proof}

For example, the fusion system of $C_p\rtimes C_2$ on $C_p$
with inversion has trivial centre although its whole defect group
is fusion-normal. Thus the theorem can retain this positive abelian
factor. At the other extreme, trivial fusion on $C_p\times C_p$
admits an automorphism exchanging its two coordinate lines; an
additional central line can prevent the centre from identifying
a chosen scalar line.

\subsubsection{The signed marks}
Let $p$ be odd, $Q$ a power of another prime and
$d=\operatorname{ord}_p(Q)$. Put $s=d/(d,2)$,
$e=2s=|\langle Q,-1\rangle\bmod p|$ and $m=(Q^d-1)_p$.
For positive weight $v$, the natural signed factor has
\[
 T=(C_m)^v,\;
 U\in\operatorname{Syl}_p(\mathfrak S_v),\; P=T\rtimes U
\]
with the indicated faithful permutation action. For $v<p$ this
means $P=T$. On $T[p]$ the full signed group $G(e,1,v)$
consists of monomial matrices with entries in the cyclic group of
order $e$ in $\mathbb F_p^\times$. Write $G(e,2,v)$ for its
subgroup in which the sum of the exponents of these entries is even.

\begin{lemma}\label{clt:central-marks}
Suppose $G(e,2,v)$ is contained in the image of
$\Aut_{\mathcal F}(T)$ on $T[p]$. For $v\ge2$, or for $v=1$ and
$e>2$, the fixed subgroup is zero. The same holds for $v=1,e=2$
if the full signed group occurs.
\end{lemma}
\begin{proof}
For $v\ge2$, negate any two distinct coordinates and fix all the
others. This has exponent sum $e$ and is even signed. For a fixed
vector each of the chosen coordinates equals its negative, hence is
zero. Taking pairs through every position proves the claim. For one
axis the even signed group has order $e/2$. If $e>2$, a square
of a generator already acts nontrivially on the line. In the full
one-axis case inversion suffices.
\end{proof}

\phantomsection Occurrence on the lower toral pair. In the connected natural unipotent Jordan factors the $v$ slots
are rational tori of orders $Q^s-1$ or $Q^s+1$, according to
the sign of the cycle. Their Sylow $p$-subgroups have order $m$.
The unipotent cuspidal datum on the Levi has trivial character on
these tori and a specified residual defect-zero label. The marked
pair on $T$ retains this label. Permutations of equal slots and
the field and reciprocal maps on the slots give the signed action
on $T[p]$.

On a split slot these rotations are generated by
$Q$-power and reciprocal exchange; on a nonsplit slot $Q$-power
through the cycle includes reciprocal exchange. A simultaneous
inversion of two slots has proper isometry sign, and a square of a
slot rotation also has proper isometry sign. Both can be taken to
fix the residual space pointwise. They preserve the lower mark also
when an improper residual map would interchange two degenerate
labels. These operations alone give all the diagonal elements
needed in \textup{Lemma~\ref{clt:central-marks}}.

Here a slot inversion acts by the
group inverse on the torus.

The full mark occurs on the natural symplectic and odd orthogonal
factors. In odd special orthogonal dimension an improper slot map
is corrected by the central negative identity on the odd-dimensional
residual space in odd characteristic. In even orthogonal dimension
the empty or degenerate residual core gives the even signed mark;
a nondegenerate residual core permits an improper correction and
gives the full mark. The even-word argument works for either Witt
form. The defect and lower-pair constructions are those of
Cabanes--Enguehard, Theorem~22.9, Proposition~22.16 and
Lemmas~22.17--22.18~\cite{ref-b90d1328} and
Brou\'e--Malle--Michel, proof of Theorem~3.2~\cite{ref-ca5435fa}. \textup{Proposition~\ref{clt:unipotent-upper}} describes its extension to the maximal pair.

\subsubsection{Application to a regular connected Jordan block}\label{clt:regular-jordan}
Consider a natural component of type $B,C,D,{}^2D$ over a field
of odd order $q$ prime to $p=3$. As in the proof of
\textup{Theorem~\ref{cll:comparison}}, let $\mathbf H$ be a connected-centre
regular embedding of the simply connected group, with dual $\mathbf H^*$.
Let $\widehat b$ be a primitive block of $\mathbf H^F$ whose
semisimple $p'$-parameter $t$ in $\mathbf H^{*F}$ maps to a
two-sign adjoint parameter.
For separately rational signs, in the group dual to the connected
centralizer the natural unipotent factors are two odd orthogonal
groups in type $B$, a symplectic and an even orthogonal group in
type $C$, and two even orthogonal groups in type $D$, with
their actual rational forms. Here the signed marks have $Q=q$.

We determine the ordinary counts and the marked action on the
toral base before and after removing the scalars. On the regular side
the rational scalar torus maps onto the $p$-part of the quotient
torus with isomorphic Sylow $p$-subgroup $Z$, since the isogeny
on these tori has $2$-primary kernel and cokernel on fixed points.
The inverse image of the $p'$-part of the quotient supplies a
direct complement. Thus $\widehat b=B_0(Z)\otimes c$ for a
primitive block $c$.

The connected Jordan group and the product of the scalar torus with
the natural factors have the common cover constructed in the proof
of \textup{Theorem~\ref{cll:comparison}}. Both central isogenies have
$2$-power degree. For each map inflate across the kernel on rational
points in its trivial character, then project onto the selected
unipotent block across the rational image. The image block is
invariant and nonidentity characters of the rational cokernel move
the unipotent lift to distinct central $p'$-series.

These two
comparisons preserve the interior $p$-actions. The rational
scalar groups on the two sides have equal $p$-parts: the quotient
and dual scalar tori have dual finite groups of rational points,
and each intervening isogeny has $2$-primary degree.

Let $\mathbf C$ be the centralizer of $t$ in the
dual regular group. For classical groups with connected centre,
Kessar--Malle, proof of Theorem~2.20, p.~57~\cite{km-bhz-quasi},
give a defect-preserving ordinary bijection with the corresponding
unipotent block of $\mathbf C^F$ at three.
Let $Z'$ be the Sylow $p$-subgroup of the rational scalar torus on
the Jordan side, and let the $b_i$ be the corresponding unipotent blocks
of the natural factors of the group dual to $\mathbf C$, with one
natural factor over $q^2$ for an exchanged pair.

Unipotent duality carries each unipotent $d$-cuspidal pair on a sign factor to
its dual pair and preserves its relative Weyl group
(Enguehard, the paragraph before Proposition~3.1.2~\cite{ref-96b07456}).
On a factor of type $B$ or $C$ over $Q=q$ or $q^2$,
this group has order $2^v v!$ at weight $v$, which determines
$v$. The corresponding blocks in types $B$ and $C$ therefore have the same ordinary count
by Malle, Proposition~5.4~\cite{ref-c80f2efd}. In even orthogonal
type the common central isogenies above preserve the selected
unipotent sector.

Consequently $|Z|k(c)=|Z'|\prod_i k(b_i)$.
Cabanes--Enguehard, Proposition~5.1 and \S5.2~\cite{ce-twisted},
give isomorphic defect groups on the regular side and on the
group dual to $\mathbf C$. If $P$ and $P_i$ are defect groups
of $c$ and $b_i$, respectively, this gives
$Z\times P\cong Z'\times\prod_i P_i$. Krull--Remak--Schmidt cancellation
of $Z\cong Z'$ gives the defect-group isomorphism after
removing the scalars, also for a one-axis factor with trivial
toral automizer.

\phantomsection The toral Brauer pair on the regular group. \label{clt:toral-actual}
The derived group of the regular embedding is simply
connected, the prime is good, and there is no rational triality
factor. Let $d_H=\operatorname{ord}_3(q)$. For the $d_H$-cuspidal datum
of $\widehat b$ take the local Levi $\mathbf M$, the subgroup
$A_0=Z(\mathbf M)^F_3$ and its local character $\lambda_M$
in the toral-pair construction of Cabanes--Enguehard,
Definition~4.6 and Lemmas~4.8, 4.13 and~4.16~\cite{ce-twisted}.
Under the present hypotheses at three, Kessar--Malle's proof of
Proposition~3.10~\cite{km-lusztig-blocks} gives
$C_{\mathbf H}(A_0)=\mathbf M$ and a maximal pair $(D,b_D)$ above
the toral subpair with $C_D(A_0)=A_0$.

Here $\lambda_M$ is the
$3'$-series character in the selected local block, and it is
trivial on $A_0$. It is the inflation of the unique character in
the dominated defect-zero block, so its stabilizer computes the
marked normalizer. On exchanged slots $d=\operatorname{ord}_3(q^2)=1$.
The normalized Frobenius exchanging a pair of split slots has polynomial
$(X-1)(X+1)$, and the rational three-part lies on the
$\Phi_{d_H}$-torus. For an exchanged pair of anisotropic
residual planes the polynomial is $X^2+1$, with no rational
three-part.

In particular the normalized Frobenius of $\mathbf H$ can
have order four. There is no additional $\Phi_{d_H3^j}$
constituent with $j>0$ on these cycles. The signed-cycle weight test in the proof of
\textup{Theorem~\ref{cll:comparison}} determines exactly the roots
vanishing on this torus. It gives the Levi in $\mathbf H$,
including the repeated-weight spaces. On the dual side, intersecting the corresponding Levi with the
centralizer of the parameter gives the Levi on the two sign
factors by projection onto their factor tori.

The scalar subgroup is given by the scalar
summand of the common cocharacter lattice with $2$ inverted.

Choose dual rational tori with the dual torus maximally split
in $C_{\mathbf M^*}(t)$. By Enguehard, (2.2.5.1), the rational
relative Weyl stabilizer of the series of $\lambda_M$ is
\[
 \bigl(N_{\mathbf H^{*F}}(\mathbf M^*)\cap C_{\mathbf H^*}(t)\bigr)
       /C_{\mathbf M^*}(t)^F .
\]
Write $\alpha$ for the unipotent Jordan label of $\lambda_M$.
Equivariance under dual isomorphisms in Proposition~1.3.2(iv)
of Enguehard~\cite{ref-96b07456} restricts this correspondence to
the stabilizers of $\lambda_M$ and $\alpha$. The signed-weight
calculation above recovers $\mathbf M^*$ by centralizing
the $\Phi_{d_H}$-part of the connected centre of
$C_{\mathbf M^*}(t)$.

Thus the rational normalizer of $C_{\mathbf M^*}(t)$ inside
$C_{\mathbf H^*}(t)$ preserves $\mathbf M^*$.
The dual representatives preceding (2.4.3.2) act
contragrediently on the paired tori. Signed permutation matrices
equal their inverse transposes, so they give the same action on
the toral coordinates. In particular only operations
preserving the chosen residual character occur. In even type an
improper residual operation fixing this character gives the
odd signed coset. For an empty or degenerate core the subgroup
is even signed.

For an exchanged pair Frobenius interchanges the two geometric
relative Weyl groups. The fixed elements have the form $(g,Fg)$
with $F^2g=g$. Since $C_{\mathbf M^*}(t)$ is connected, Lang's
theorem gives rational representatives in the normalizer.
Let $m=(q^2-1)_3$, and let $\epsilon\in\{1,-1\}$ satisfy
$\epsilon\equiv q\bmod m$. A coordinate of the factor over $q^2$ has geometric
entries $(x,x^\epsilon)$ on its two conjugate slots. They form
one cyclic subgroup of order $m$. In the original group equal
weights in this pair occur with multiplicity two.

Their common
centralizer can contain a $\mathrm{GL}_2(q)$ or a
$\mathrm{GU}_2(q)$. Conjugation inside this local Levi acts
trivially on $A_0$. The rotation torus $\mathrm{SO}_2^+(q^2)$ has a nontrivial
three-part and contributes one slot. The torus $\mathrm{SO}_2^-(q^2)$
has trivial three-part, and the improper isometry of its plane fixes
the unipotent residual character. The rational signed stabilizer on the
quotient by the scalar is therefore the signed group $W$ of the proof of
\textup{Theorem~\ref{cll:comparison}} for the one factor over $q^2$.

For separate signs it is the product of the
two stabilizers. This describes the image on the elements of
order three of the actual toral subpair.

Let $R$ be the direct complement of $Z$ obtained above as the inverse
image of the $3'$-part of the quotient torus. Since
$\widehat b=B_0(Z)\otimes c$, the group $P=D\cap R$ is a defect group
of $c$ and $D=Z\times P$. The group $A_0$ contains $Z$,
so $A_0=Z\times T$ with $T=A_0\cap P\cong A_0/Z$.
Conjugation fixes $Z$ pointwise and preserves $R$, so the signed
image computed on $A_0/Z$ is the image on $T$.
Write $U=P/T$. The abelian-subgroup order argument
in the proof of \textup{Theorem~\ref{cll:comparison}} makes $T$
characteristic in $P$ and fully normalized in block fusion.

It is self-centralizing. On $T$ the $3$-kernel of reduction to
$T[3]$ inside the fusion automizer is normal, hence lies in
its Sylow subgroup $\Aut_P(T)=U$. The permutation action of $U$
is faithful already on $T[3]$, so this kernel is trivial.
The extension axiom extends the elements
of $N_W(U)$ to $P$, where $U$ is the image of
conjugation by $P$. Conversely the kernel of restriction to
$T[3]$, modulo inner automorphisms, is a three-group because the
congruence kernel on $T$ and the group of derivations from
$U$ to $T$ are both three-groups.

Indeed an automorphism fixing $T$
pointwise acts trivially on $U$, whose conjugation action on $T$ is
faithful. By saturation the outer automizer of $P$ in the block
fusion system is a $3'$-group, so the marked outer automizer at $P$
is isomorphic to $N_W(U)/U$.
These calculations concern the specified lower blocks.
To count a primitive block above them one must still keep the
actual stabilizer of its lower block, its chosen central character
and the scalar correction at ordinary inertia.

An abstract fusion
isomorphism supplies no action on ordinary character labels. For
example, weights $4,2$ with $m=p=3$ give
$(C_3\wr C_3)\times C_3^3$. Automorphisms of the last three
slots can exchange the fixed slot of the weight-four factor with
a slot of the weight-two factor. Their assignment uses the lower
mark.

\phantomsection The remaining one-axis mark. If $v=1,e=2$ and only even signs occur, the toral automizer is
trivial. Here $s=1$. An empty or degenerate $1$-core or
$1$-cocore has zero residual rank in the degenerate case: its
equal symbol rows must be initial segments, since an entry with a
missing predecessor would give a removable hook or cohook. This
symbol shifts to the empty symbol. A residual unmatched plane would
permit an improper correction fixing its unipotent label and hence
give the full mark.

The active connected factor is therefore
$\mathrm{SO}_2^\pm(q)$. Its rotation torus is central in the connected
dual centralizer and noncentral in the ambient semisimple group.
Its centralizer is a proper rational Levi. By \textup{Theorem~\ref{lv:proper}},
\eqref{eq:descent} holds for the chosen upper block with its given central
character.
\subsubsection{Upper blocks at three and the residual orthogonal space}
\label{clt:unipotent}

Let $3\nmid q$, $m=(q^2-1)_3$, and let $B$ be a block
in a specified central $3'$-character of an almost simple
extension of $3'$-outer index. We first take its component
block $b$ to be a natural unipotent block in symplectic or
orthogonal type. At positive weight $w$ the group
\[
       P=A\rtimes U,\; A=C_m^w,\; U\in\mathrm{Syl}_3
       (\mathfrak S_w)
\]
has order $m^w(w!)_3$. For the split or minus even orthogonal
group of rank $n\ge4$, the $w$ moving planes have orthogonal
complement $V_0$ of dimension $2(n-w)$. The assertions about
the covering block refer to the ordinary natural sector, also
after adding external central $3'$-scalars.

Here the perfect
component and the external central kernel are as at the start of
Section~\ref{sec:classical}. By \textup{Lemma~\ref{soc:sector}} and its proof,
multiplication by the central idempotent of the central character
of $B$ on that kernel maps the block algebra of $b$
isomorphically onto the corresponding block algebra of the product
of the component with the kernel, and the two blocks have the same
ordinary count. Multiplication by this idempotent commutes with
conjugation by every element of the group of $B$, so the two
blocks have the same stabilizer.

The same elements of the stabilizer
therefore induce inner automorphisms of both block algebras, and
\textup{Proposition~\ref{lv:ramification}} gives the same ramification index
and the same conclusions.

\begin{proposition}\label{clt:unipotent-upper}
In types $B,C,D,{}^2D$, if $w\ge3$ then $k(B)<|P|$.
For even orthogonal unipotent blocks with $V_0\ne0$ the
individual counts satisfy $k(B)=k(b)$ at the stated outer index.
\end{proposition}

\begin{proof}
Put $K(x)=\prod_{j\ge1}(1-x^j)^{-1}$, and write
\[
 H_m(w)=[x^w]K(x)^{(m+3)/2}\prod_{i\ge1}
                              K(x^{3^i})^{m/3}.
\]
By Malle, Proposition~5.4~\cite{ref-c80f2efd}, $k(b)\le H_m(w)$ in
types $B,C$. In even orthogonal type $k(b)\le2H_m(w)$ by the
connected count in the proof of \textup{Proposition~\ref{clt:even-coefficient}}.
In natural rank at least four the same bound follows by restriction
from one block of the full isometry group with $H_m(w)$ characters.
We have $H_m(w)\le m^w$. Indeed the Euler exponent on degree
$j$ is $c_j=(m+3)/2+(m/3)v_3(j)$. For $j=1$ this is at
most $m$.

For $j\ge2$ there are at least
$\binom m2(j-1)$ primitive necklaces of length $j$ on $m$
letters, using one nonempty run of each of two different letters.
This dominates $c_j$ since $v_3(j)\le j-2$.
The Euler product for all primitive necklaces is $(1-mx)^{-1}$.

For split types $B,C$ of rank at least three there are field
and diagonal outer automorphisms. The nontrivial diagonal, when
present, acts by an inner automorphism on the integral unipotent
block algebra. In the adjoint group the unipotent block and its
quadratic twist have distinct semisimple $3'$-labels. Projection
from the invariant subalgebra of their sum onto either summand is
an algebra isomorphism from the lower block, by duality for the
cyclic quotient of order two.

Conjugation by the diagonal
representative on that summand is inner. For a tame field
generator write $q=q_0^h$ with $3\nmid h$. If the orders of
$q_0,q$ modulo three differ, $h$ is even, $q_0\equiv-1$
and $q\equiv1\bmod3$. Replace the generator by its square
in this case. The field subgroup obtained has index at most two
and satisfies the hypotheses of
Ruhstorfer--Schaeffer
Fry, Lemma~8.1~\cite{ref-f422f3b6} on the simply connected group. It acts internally
on the unipotent block, which descends to the simple group in the
trivial central character of the natural centre.

The index bound
persists on restriction to any mixed diagonal--field subgroup.

For the numerical bound apply \textup{Proposition~\ref{lv:ramification}} to
the inertia group $I$ of $b$, with $N$ the preimage of the socle and
with defect group $P$. Let $T=N_I(P)_\eta$, $C=T\cap PC_I(P)$,
$F=T/C$ and $C_0$ be as in the proof of that proposition, where
$\eta$ is the canonical character of a maximal pair. That proof gives
$I[b]=NC_0$. Let $W$ be the relative signed group of the lower toral
pair, the image on $A[3]$ of the automorphism group of $A$ in the
lower block fusion system.

Here $W=C_2\wr\mathfrak S_w$ by the toral-pair
construction following
\textup{Lemma~\ref{clt:central-marks}}, where the negative identity on the
residual space corrects the determinant in odd orthogonal dimension
over an odd field. A rotation on one moving plane also corrects the
spinor norm, since the spin cover squares its rotation torus.

The base $A$ is characteristic. An abelian subgroup with nontrivial
image $J$ in $U$ has order at most $|J|\,|A^J|<m^w$, since
each orbit image is regular and $r<m^{r-1}$ for every moving orbit
of length $r$. Use the symplectic model in even characteristic.
The nonzero weights of $A[3]$ on the natural module
are distinct reciprocal coordinate pairs, also for nonsplit planes
over the algebraic closure. Semilinear similitudes permute the pairs
and a field power acts on the cube roots by a common sign.

Central
quotients of order prime to three preserve the three-subgroups.
Restriction to $A[3]$ therefore maps $F$ to $N_W(U)/U$, where $U$
accounts for inner automorphisms. The kernel of $\Aut(A)\to\Aut(A[3])$
is a three-group. Automorphisms of $P$ fixing $A$ pointwise fix $P/A$
by faithfulness and form a group of derivations from $U$ to $A$.
Hence the map is injective on the $3'$-group $F$.

The unique abelian subgroup $A$ of its order is its only fusion
conjugate, so it is fully normalized and fully centralized. Thus
$\Aut_P(A)=U$ is a Sylow three-subgroup of the fusion automorphism
group of $A$. The kernel of restriction from this group to $A[3]$ is
a normal three-subgroup, hence lies in $U$, which acts faithfully on
$A[3]$. So the fusion automorphism group of $A$ maps isomorphically
onto $W$. The saturation extension axiom therefore extends every
element of $N_W(U)$ to $P$, and the inertial quotient $E$ maps onto
$N_W(U)/U$. As $E$ is a subgroup of $F$, this gives
$E=F\cong N_W(U)/U$.

The signs in this quotient are constant on $U$-orbits. Write
$w=\sum_j a_j3^j$ with base-three digits $a_j$. The permutation part
of the quotient is $\prod_j C_2^j\wr\mathfrak S_{a_j}$. Indeed on
$3^j$ positions the normalizer preserves the triples of the centre
of the transitive Sylow group, with a common inversion modulo their
rotations. Induction on the triples gives $C_2^j$, and equal orbits
can be permuted. Each factor $C_2^j\wr\mathfrak S_{a_j}$ is generated
by involutions, so the signs and the unsigned lifts of involutions
generate $E$.

Since $F=E$ and $I=NT$, we have $I=NC$. As
$C\cap N=PC_N(P)$ lies in $C_0$, the quotient $I/I[b]$ is isomorphic
to $C/C_0$. The pairing in the proof of
\textup{Proposition~\ref{lv:ramification}} embeds it in the character group of
$E/[E,E]$, which has exponent at most two. The quotient $I/I[b]$ is
also cyclic since the diagonals act internally and the field group is
cyclic. Hence $[I:I[b]]\le2$.
Over the subgroup acting internally each primitive covering
block has count $k(b)$, by the scalar twisted group algebra
description at tame index.

Ordinary Clifford theory at its
inertia gives
$k(B)\le2H_m(w)\le 2m^w<m^w(w!)_3$.
The exceptional graph--field action in symplectic rank two has
$w\le2$.

In the even orthogonal groups use the marked pair of
\textup{Lemma~\ref{clt:central-marks}} and the cuspidal-pair description below. We give the additional argument
for a mixed field and diagram stabilizer at three.
Write $K_0=\mathrm{SO}(V_0)$. In the natural special group
the canonical character on $P C(P)$ is pulled back from the
residual unipotent character $\lambda$ of $K_0$. Indeed
the nonzero weights of $A[3]$ are the distinct reciprocal
coordinate pairs. Centralizing $A$, then $U$, leaves the
product of $K_0$ with the $U$-fixed plane tori.

The toral
mark is trivial. This is the maximal-pair description of
Cabanes--Enguehard, Proposition~22.16 and Lemma~22.18~\cite{ref-b90d1328}.
The exclusion for a rational trialitarian group at three leaves
both Witt forms here. A tame diagram subgroup in split $D_4$
can be conjugated into the vector-node stabilizer, transporting
the entire specified extension.

A positive residual core cannot be degenerate. In an equal-row
symbol $(X,X)$ without a $1$-hook or respectively a
$1$-cohook, each positive $x\in X$ forces $x-1\in X$.
Its two equal initial segments represent the rank-zero symbol.
The relative signed group $W$ is therefore full when
$V_0\ne0$, and even signed for empty residue. Its image at
$P$ is $N_W(U)/U$. The signed permutations normalizing $U$
lift by equal plane inversions on its orbits and by permutations
of planes.

An improper residual isometry corrects the determinant
when the nondegenerate residual mark permits it. For a residual
plane its unipotent character is trivial. Conversely every
returning semilinear element acts on $A[3]$ by a signed
permutation normalizing $U$. The subgroup $A$ is characteristic:
an abelian subgroup projecting to $1\ne J\le U$ has order at
most $|J||A^J|<|A|$, by the sizes of the moving permutation
orbits. An automorphism in the kernel on the base modulo three,
after removing inner permutations, has $3$-power order in
the kernel: the congruence kernel on $A$ and the derivations
from $U$ to $A$ are $3$-groups.

Thus the local image for
the returning group equals the lower one for $V_0\ne0$ and
has relative index at most two otherwise.

It remains to control the canonical-character pairing. In the
ambient simple adjoint algebraic group $\mathrm{PSO}(V)$,
embed the connected reductive $\mathrm{SO}(V_0)$ by identity
on the moving space. The stabilizer of the marked pair preserves
this subgroup and $\lambda$.
Sp\"ath,
Theorem~3.3 and its proof~\cite{ref-92e97f68}, extends $\lambda$ over its
stabilizer in the field--diagram normalizer, with the centralizer
of the rational points of the residual adjoint group in the
kernel. The moving tori and $P$ centralize those rational
points.

Consequently the resulting restriction to $P C(P)$
is the specified canonical character. For an empty residual
space or a residual plane the trivial character provides the
extension. The canonical-character pairing of
Malle--Navarro--Sp\"ath, \S4~\cite{ref-915c839c}, is therefore trivial. The lower
block algebra is preserved under the natural central quotient
since the lower block lies over the trivial character of the
natural centre. In the adjoint group the characters of the abelian
diagonal quotient of $2$-power order send a unipotent covering
block to blocks with distinct central semisimple $3'$-labels.

The twist invariants in the sum of these block algebras form the
lower block algebra. Projection onto one summand is an isomorphism
commuting with conjugation by the adjoint group. Diagonal
representatives act by inner automorphisms on that summand and
therefore on the lower block algebra.
The effective index on that algebra is therefore one for
positive residue and at most two in general. At index one each
individual covering block has count $k(b)$. In all cases
$k(B)\le4H_m(w)$.

For $w\ge6$, $4<(w!)_3$. For $w=4,5$ the values at
$m=3$ are $4H_3(4)=216<243$ and $4H_3(5)=468<729$.
The quotient $H_m(w)/m^w$ is nonincreasing in $m$, since
each factor $(c_j+i)/m^j$ in a binomial coefficient in the
Euler product is nonincreasing for $i\ge0$. For $w=3$
and $m\ge9$, $4H_9(3)=404<2187$ gives the result in the
same way. For $w=m=3$, $n\ge4$ forces positive residue.
Hence $k(B)=k(b)\le2H_3(3)=46<81$.
\end{proof}

The empty residue allowance can matter. In the ordinary tables at
$q=2$ the principal three-blocks of $P\Omega_8^+(2)$ and
its vector graph extension have $42$ and $54$ characters
respectively, at defect order $243$. In minus type the lower
full-defect block and both full-defect covering blocks have $23$
characters, at defect order $81$.

\subsubsection{The full six-dimensional isometry factor}\label{clt:six}
For odd $q$, an even orthogonal Jordan factor of rank three falls outside the rank hypothesis of the full even orthogonal count used below. When its weight is three, its core is empty and its Witt sign is matched. The other rational form has abelian Sylow three-subgroups by the factors of degrees two and four in the order of the opposite $A_3$. Put $\epsilon q\equiv1\bmod3$. The isogeny $\mathrm{Spin}_6^{\epsilon}(q)=\mathrm{SL}_4^{\epsilon}(q)$ has rational kernel of order two onto its vector image.

In $\mathrm{GL}_4^\epsilon(q)$, the scalar three-group splits off by the fourth-power determinant. All other determinant twists of the principal matrix block move its central semisimple label, and the nontrivial spinor twist likewise moves the principal special orthogonal block. Projection from the sum of the freely permuted blocks identifies the lower algebra with one summand. Consequently the ordinary labels of the principal block of $\mathrm{SO}_6^\epsilon(q)$ are precisely the matrix principal labels normalized to determinant one.

Each three-power determinant twist orbit contains just one, since fourth powers are bijective on $\mu_m$. The description of the matrix labels is Fong--Srinivasan, Theorem (7A)~\cite{ref-7f75bdb7}. The graph sends each eigenvalue orbit to its inverse and retains the partitions, including for unitary Frobenius. The adjoint-inner difference between inverse transpose and an improper isometry is induced by a matrix similitude and fixes every restriction. For the graph automorphism see Cabanes--Sp\"ath,
\S3.

2~\cite{ref-d21d3351}. Denoncin, Definition~3.4 and
Proposition~3.5~\cite{ref-c23fbb6b}, gives its action on the
matrix labels.
Writing $p_m(4)=[x^4]\mathcal P(x)^m$, the number of lower labels is $v_4=p_m(4)/m+2m/3$. The extra spectra have one degree-three orbit of primitive $3m$-th roots and one uniquely determined rational singleton. A degree-three orbit and its inverse are distinct and cannot both occur at dimension four. Put $a=(m-1)/2$. The reciprocal rational spectra fixed by the graph have no nontrivial pair, a single pair of multiplicity one, a single pair of multiplicity two, or two different pairs.

They contribute $5,2a,2a,\binom a2$, respectively, including the partitions. Thus $f=5+4a+\binom a2$ labels are fixed. Clifford theory gives $(v_4+3f)/2$ characters above the lower block. A graph-moved character induces an irreducible fixed by the determinant twist. Since the twists are transitive on upper blocks there is only one. Finally
\[
 p_m(4)=\binom{m+3}4+(m+1)\binom{m+1}2+m^2+m,\;
 (v_4+3f)/2=H_m(3).
\]
This gives the count on the actual full group; it can be smaller than the count on the connected group.
\subsubsection{The plane calculation for a returning pure field}\label{clt:plane-field}
Here is a direct check of the base and maximal marks used for symplectic involution labels.

It also explains the trivial and quadratic colours which occur on separately rational sign planes. For $X=\mathrm{Sp}(V)$, put $A=C_m^{w+u}$, $U=U_w\times U_u$, $P=A\rtimes U$, with the $U_i$ permutation Sylow three-groups. Let $T$ be the product of the individual matched plane tori. On each plane the sign character is trivial or quadratic, and the residual summand $V_0$ carries a defect-zero character $\psi$. This is the base pair of Fong--Srinivasan, (11C)--(11E) and (11.10)--(11.13), pp.~169--176~\cite{ref-51b33548}. In passing from the conformal to the symplectic group the central scalar three-group splits off, because its multiplier map is squaring.

Choose the compatible special subpair, with its actual residual constituent. The permutation Sylow group is represented by unsigned interchanges of equal planes; these give the required order $m^{w+u}(w!u!)_3$.
The subgroup $A$ is characteristic. If an abelian subgroup has nontrivial permutation image $J$, its order is at most $|J||A^J|$. On each $J$-orbit of size $j$ the faithful permutation image is regular, and $j<m^{j-1}$ for $j\ge3$. Multiplication over the orbits gives a strict loss.

The reciprocal weights of $A[3]$ specify the separate planes. Thus $C_X(P)=T^U\times\mathrm{Sp}(V_0)$. Writing the torus idempotent as $|T_{3'}|^{-1}\sum_{x\in T_{3'}}\lambda(x^{-1})x$, the Brauer map retains exactly the $U$-fixed terms; their normalization agrees modulo three by the orbit congruence. The maximal mark is therefore $\lambda|_{T^U}\otimes\psi$. The restriction of a quadratic colour to an orbit diagonal is quadratic because every orbit has odd size. In particular, permutation of different orbit lengths cannot conceal the number of slots of each colour.

A symplectic inversion is represented by $J$ with $J^2=-I$; extend the toral character across $J$ using a square root of $\lambda(-I)$, with the same choice on equal-colour planes. Use ordinary permutation of these extensions on equal slots. Their tensor product times $\psi$ extends the canonical character to the lower marked normalizer, with $P$ in the kernel. For split planes one can choose the inversion matrices and the permutations over the prime field. A tame returning field acts as $+1$ or $-1$ on $\mu_m$; in the second case correct it by simultaneous inversion.

The corrected element centralizes $P$, commutes with the chosen representatives, and fixes the toral characters. For anisotropic planes $q=r^f\equiv-1\bmod3$, hence $f$ is odd. Take the norm plane over $\mathbb F_r$, extend scalars, and use $x\mapsto b\bar x$ with $N(b)=-1$ as the symplectic inversion. It is defined over $\mathbb F_r$. The scalar field power on the norm torus is the power $-r$, since it fixes the $\mathbb F_{r^2}$ factor. Its tame subgroup fixes $\mu_m$. Since $A$ is characteristic in $P$, every element of $N_X(P)$ preserves $V_0=C_V(A)$ and induces on $\mathrm{Sp}(V_0)$ the inner automorphism given by its restriction to $V_0$.

As the field returns the block, conjugacy of its maximal pairs consequently fixes $\psi$. The extension of the canonical character is invariant under the corrected element and extends over this cyclic quotient. Apply \textup{Proposition~\ref{lv:ramification}} with lower group $\mathrm{Sp}(V)$
and upper group generated by it and the corrected field element.
In the notation of its proof, this element lies in $C$ and
generates the upper group modulo the lower group, so $[F:E]=1$.
Since the canonical character extends to its stabilizer in the
normalizer of $P$ in the upper group, the pairing is trivial and
$[C:C_0]=1$.

Thus $t=1$, and the corrected element induces an
inner automorphism of the modular block algebra. To pass to the integral block order, lift a homogeneous centralizing unit using the conjugacy orbit sums on its field coset; cut by the integral block idempotent and apply Nakayama. This proves innerness on the selected block. Only the diagonal index two remains, also for a mixed diagonal--field subgroup.
\begin{proposition}\label{clt:symplectic}
Let $q$ be odd and prime to three, and let $m=(q^2-1)_3$.
Suppose that $B$ is a tame upper three-block of nonabelian defect
covering a block of a symplectic component over $\mathbb F_q$ in the
series of a nonidentity involution in the odd orthogonal dual.

In the
Jordan correspondent of this component block, let $v$ be the
weight of the block of the negative Jordan factor and $s$
the weight of the symplectic block. Then
$k(B)<m^{v+s}(v!)_3(s!)_3$.
\end{proposition}
\begin{proof}
The weights $v,s$ count the moving tori from the negative and
positive eigenspaces in the cuspidal Levi. Their torus characters
are dual to the eigenvalues $-1,1$, respectively, by Enguehard,
Proposition~2.1.4~\cite{ref-96b07456}. Hence the $v$ planes with quadratic
torus character and the $s$ with trivial torus character give the
two counts $w,u$ in
\S\ref{clt:plane-field}, so $\{v,s\}=\{w,u\}$ as multisets.

Since $q$ is odd, $q>2$, so Bonnaf\'e--Michel, Theorem~3.8(3)~\cite{ref-92238cf1},
gives the Mackey formula for
Lusztig induction in every connected reductive group over
$\mathbb F_q$. The block prime $3$ differs from the
characteristic, and the symplectic group and its dual have
classical type.
Let $d=\operatorname{ord}_3(q)$, let $s_0$ be the involution label and
let $\mathbf J=\mathbf G(s_0)$ be its Jordan group. For both rational signs
we verify the local conditions (A)--(C) of Enguehard,
Proposition~3.1.2~\cite{ref-96b07456}, in its notation.

Choose a defect group $D_0$ of the connected unipotent Jordan block in the plane decomposition above. On the negative space remove all its moving
planes, including a plane with rotation torus $\mathrm{SO}_2$ of order divisible by $3$, and denote the
orthogonal complement by $R_-$. The independent cyclic $3$-groups
on the planes belong to $D_0$, and its plane permutations fix
$R_-$ pointwise. Their reciprocal weights distinguish each moving
plane and its two geometric eigenlines.

Thus an isometry of the negative space
centralising $D_0$ is a rotation on each moving plane. In negative dimension at least $4$ the Jordan factor is the full orthogonal group
(Enguehard, \S3.2, type $C$, Case~2). An improper element centralising
$D_0$ exists exactly when $R_-\ne0$, by reflection in a rational
nonsingular vector of $R_-$. In negative dimension $2$ the nonidentity
component acts by inversion on the plane torus, with the same criterion.

On the dual side the moving plane tori are of type $\Phi_1$ when $3\mid(q-1)$ and $\Phi_2$ when $3\mid(q+1)$. On the negative
space these are the independent slots of
$Z^\circ(\mathbf L_{s_0}^*)_{\Phi_d}$ of the connected cuspidal
Levi (Enguehard, Proposition~2.1.4). Indeed the $h$ rotation axes of
$\mathrm{SO}_{2h}$ have dual lattice $\mathbb Z^h$ with the same
signed Frobenius action. Their common fixed space on the negative
side is the corresponding $R_-$, including any residual plane whose rotation torus has order prime to $3$.

A representative
of the nonidentity component centralising this torus must be improper
on the negative space. If $R_-\ne0$, pair a reflection in a nonsingular vector of $R_-$ with $-I$
on the odd positive space to obtain such an element. If $R_-=0$, the independent
reciprocal weights force every such isometry of the negative space to be
proper. Since
$\mathbf L^*=C_{\mathbf G^*}(Z^\circ(\mathbf L_{s_0}^*)_{\Phi_d})$,
the two component images
$\rho(C_{\mathbf J^F}(D_0))$ and $A_{\mathbf L^*}(s_0)^F$
coincide.

Here the rational components in the Levi have rational representatives by Lang's theorem on the identity component of the centraliser. This proves (A).

For (B), when the centraliser has trivial component image the two stabilisers of the canonical characters coincide. Otherwise, in negative dimension at least $4$ the negative factor of the full centraliser
is the product of the rotations constant on each plane orbit and $\mathrm O(R_-)$.
A normaliser of $D_0$ preserves its negative fixed space $R_-$
and acts on $\mathrm O(R_-)$ by inner conjugation. Hence a normaliser
fixing the connected canonical character fixes its rotation and positive
factors and every character above its residual factor.

In dimension $2$
a plane whose rotation torus has order prime to $3$ contributes its entire normaliser to the centraliser,
and its characters are again fixed under inner conjugation. This proves
(B) for each character above the connected mark. For (C), restriction to the normal subgroup with cyclic quotient is multiplicity free by Clifford theory.

For a connected-centre regular embedding of $\mathbf G$, a group of
classical type, Jordan decomposition of characters commutes with Lusztig
induction (Enguehard, Proposition~5.3~\cite{ref-96b07456}, and
Kessar--Malle, proof of Theorem~2.20~\cite{km-bhz-quasi}), so the
construction in Enguehard's proof of Proposition~3.4.2(A) pairs the
characters of the regular groups with the same unipotent label in each
rational series.
For every three-element $x\in C^\circ_{\mathbf G^*}(s_0)^F$, its
centralizer in $C^\circ_{\mathbf G^*}(s_0)$ is connected, since on
each orthogonal factor the fixed space contributes a special
orthogonal group and the other reciprocal eigenvalue pairs contribute
general linear groups.

Hence the connected constituent belonging to the label is unique
and, by equivariance of Jordan decomposition (Enguehard,
Proposition~1.3.2(iv)), has the same stabilizer in the component
group as the label.
Now (A)--(C), Corollary~3.1.3 and the cyclic Clifford restrictions
in the proofs of Propositions~3.4.1 and~3.4.2(B)~\cite{ref-96b07456}
give the component count $k(C)k(c_+)$, where the Jordan correspondent
is $C\otimes c_+$, with $C$ a block of the negative Jordan factor
covering a unipotent block and $c_+$ a unipotent block of the
symplectic factor.

In negative dimension $2$ the connected centraliser
$C^\circ_{\mathbf G^*}(s_0)$ is a maximal Levi subgroup (Enguehard, \S3.2,
type $C$, Case~1). Let $T$ be the rotation torus, of order $q-1$ or
$q+1$. Then Enguehard, Proposition~3.1.1(A.2), gives the group
$N_{\mathrm{Sp}_2(q)}(T)$ on the plane, acting independently of
the symplectic group on its orthogonal complement. Its inversion representative
squares to $-I$. On the norm plane it is $x\mapsto a\bar x$
with $N(a)=-1$, and on the split plane it is the usual signed
interchange.

Since the block covers the unipotent block of $T$, its characters have $T_{3'}$ in their kernels. In particular $-I$ acts trivially. On a plane whose rotation torus has order divisible by $3$ the quotient by $T_{3'}$ is
dihedral with normal cyclic Sylow subgroup of order $m$ and inertial index $2$, giving $k(C)=(m+3)/2$. On a plane whose rotation torus has order prime to $3$ the whole
normaliser has order prime to $3$, so $k(C)=1$.

For $s\ge3$ we have $k(c_+)=H_m(s)$ by Malle,
Proposition~5.4~\cite{ref-c80f2efd}. For $v\ge3$ we have
$k(C)=H_m(v)$ by the proof of \textup{Proposition~\ref{clt:even-coefficient}}
in natural rank at least four and by \S\ref{clt:six} in dimension
six. At weight $j\le2$ the defect is abelian of rank at most two,
also in the full isometry group since the special group has index
two. Its block has at most $m^j$ characters by Ardito--Sambale,
Theorem~17~\cite{ref-a9ab98e4}. Since $H_m(j)\le m^j$ by
\textup{Lemma~\ref{clt:spin-count}}, we obtain $k(C)k(c_+)\le m^{v+s}$.

Let $Q$ be the perfect component, $Z$ the external central subgroup
and $\nu$ the chosen compatible central character. The block in this
character on $QZ$ is the image of $b_Q\otimes e_\nu$ on $Q\times Z$,
where $b_Q$ is the chosen component block. The diagonal kernel acts
trivially and conjugation fixes $kZe_\nu$ pointwise. Thus the block
algebra on $QZ$ is equivariantly isomorphic to $kQb_Q$. The pure
field calculation above and \textup{Proposition~\ref{lv:ramification}} give
$k(B)\le2k(C)k(c_+)$ for each upper block in this character.
Its defect group has order $m^{v+s}(v!)_3(s!)_3$. Nonabelian defect
implies $(v!)_3(s!)_3\ge3$, giving the strict inequality.

The strict inequality also follows from connected counts in the
degenerate case. For $v\ge3$ let $c$ be a connected unipotent
block below $C$. At three a degenerate $1$-core or $1$-cocore
is empty, since equal rows with no removable hook or cohook
are initial segments. For nonzero residual space $V_0$ the residual
character has a nondegenerate symbol. The lower centraliser of the
defect group $P=C_m^v\rtimes U$, with $U$ a Sylow three-subgroup
of $\mathfrak S_v$, is $T^U\times\mathrm{SO}(V_0)$, where $T$
is the product of the rotation tori on the moving planes.

The
reciprocal weights of the toral base distinguish the planes, and
commuting with $U$ requires the rotations to be constant on its
orbits. The full centraliser is $T^U\times\mathrm O(V_0)$.
By Cabanes--Enguehard, Proposition~22.16 and
Lemma~22.18~\cite{ref-b90d1328}, the lower maximal pair has
principal toral block and residual character of defect zero.
The two extensions of this character to $\mathrm O(V_0)$ have
defect zero and belong to distinct blocks. Tensor each with
the principal block on $T^U$.

Their pairs on $P$ lie over the
lower pair and are maximal since the index is two. They cannot
be conjugate since every isometry normalising $P$ preserves
$V_0=V^P$ and acts on $\mathrm O(V_0)$ by an inner automorphism.
Thus the quotient character exchanges the two full blocks.
A lower character moved by the improper coset would induce an
irreducible fixed by that character. Each character of $c$
therefore extends once in each block and $k(C)=k(c)=H_m(v)$.

For zero residual space and natural dimension six use the count
in \S\ref{clt:six}.

If the residual space is zero and the natural rank is at least
four, then $v\ge4$. By Clifford theory $k(C)\le2k(c)$, so
\[
               k(B)\le4m^s\max\{H_m(v),J_m(v)\}.
\]
For $v=4,5$, the normalised estimate of
\textup{Proposition~\ref{clt:even-coefficient}} with $p=3$ gives
\[
 \frac{4\max\{H_m(v),J_m(v)\}}{m^v}
 \le\frac{4H_3(v)}{3^v}
 =\begin{cases}216/81&v=4,\\468/243&v=5.\end{cases}
\]
Both values are strictly less than three, and $(v!)_3\ge3$.
For $v\ge6$ the left hand side is at most eight since
$J_m(v)\le2H_m(v)\le2m^v$, while $(v!)_3\ge9$. With the
short weights above this proves the strict inequality in every case.
\end{proof}
\subsection{Two rational signs on an odd spin component}\label{clt:odd-spin}
Let $q=r^f$ be odd, $3\nmid q$, $n\ge3$,
$S=\Omega_{2n+1}(q)$, and $Y=\mathrm{SO}_{2n+1}(q)$.

A \emph{rational sign parameter} here means a semisimple $3'$-label
in the dual adjoint group with a rational lift $s\in\mathrm{Sp}_{2n}(q)$
having both eigenvalues $+1,-1$ and no others. Its sign spaces have
dimensions $2n_+,2n_-$. Fix a primitive block $d$ of $Y$ in
this series and write $w,u$ for the weights of its two unipotent
Jordan factors. These are nonnegative integers and may differ from
$n_+,n_-$. Put $m=(q^2-1)_3$, where $(a)_3$ denotes the
three-part of $a$, and write
\[
 \mathcal P(t)=\prod_{j\ge1}(1-t^j)^{-1},\;
 H_m(v)=[t^v]\,\mathcal P(t)^{(m+3)/2}
                    \prod_{j\ge1}\mathcal P(t^{3^j})^{m/3}.
\]
Interchanging the lift with $-s$ interchanges the weights.

\begin{theorem}\label{clt:spin-separate}
Let $S\le J\le\Aut(S)$, let $X\to J$ be a finite central
extension, and let $B$ be a three-block above the specified
rational sign parameter on the natural spin component or its
central quotient. Assume the kernel and outer quotient are of order prime to three.
Choose a component block covered by $B$. It factors through $S$
by the central-character calculation below. Take $d$ above this
block of $S$ to define the weights $w,u$. Then $k(B)\le |D_B|$.
More precisely,
\[
 |D_B|=m^{w+u}(w!)_3(u!)_3,\;
 \begin{cases}
  k(B)=H_m(w)H_m(u),& w\ne u,\\
  k(B)\le4H_m(w)^2,&w=u.
 \end{cases}
\]

\end{theorem}

\subsubsection{The block of the vector group}

Write $k=\overline{\mathbb F}_3$. We identify block idempotents over
$k$ and their lifts when specifying ordinary characters. Put
$\epsilon\in\{1,-1\}$ with $q\equiv\epsilon\bmod3$, and
let $T_i$ be the rotation group of a hyperbolic plane when
$\epsilon=1$, or of a norm plane when $\epsilon=-1$.
It is cyclic of order $q-\epsilon$. The following data apply on
the actual group $Y$. Its dual has simply connected symplectic
derived group and $C_{\mathrm{Sp}_{2n}}(s)=\mathrm{Sp}_{2n_+}\times\mathrm{Sp}_{2n_-}$
with both factors rational.

Since $Y$ has connected centre, the
defect-preserving bijection of Kessar--Malle, proof of
Theorem~2.20~\cite{km-bhz-quasi}, gives $k(d)$ as the product of the
character counts of the corresponding unipotent blocks of weights $w$
and $u$ on these two symplectic factors. Thus
$k(d)=H_m(w)H_m(u)$ by Malle, Proposition~5.4~\cite{ref-c80f2efd}.
The prime is good here and
$q>2$, so the Mackey formula holds by Bonnaf\'e--Michel, Theorem~3.8(3)~\cite{ref-92238cf1}.
A factor of weight zero
contributes one.

We recall the marked defect group explicitly. Put $a=w+u$,
$T=\prod_{i=1}^a T_i$, $A=T_3\cong C_m^a$,
and take a permutation Sylow three-subgroup
$U$ of $\mathfrak S_w\times\mathfrak S_u$.
There is an orthogonal decomposition of the vector space of $Y$
into these $a$ planes and an odd-dimensional space $V_0$ on which
$P=A\rtimes U$ acts trivially. Then $P$ is a defect group of $d$.
On $C_Y(A)=T\times\mathrm{SO}(V_0)$ the block in the chosen pair has
rotation character $\lambda=\prod_i\lambda_i$ and residual
defect-zero character $\psi$.

Each $\lambda_i$ is trivial on
one sign and the nontrivial quadratic character on the other.
These are the base and maximal pairs of Fong--Srinivasan, (10B), (10.4)--(10.5),
pp.~163--167~\cite{ref-51b33548}. Alternatively the two cuspidal data in the symplectic
centralizer have $w$ and $u$ independent split or norm torus
coordinates, respectively. Centralizing their full cyclotomic torus
in the ambient dual gives the torus factors and one residual
symplectic group. Torus duality gives the stated rotation characters
and the two residual cuspidal cores give central three-defect,
which is defect zero in odd orthogonal type, by
Enguehard, Propositions 2.1.4, 4.1.1 and 4.2.3~\cite{ref-96b07456}.

In particular $C_Y(P)=T^U\times\mathrm{SO}(V_0)$.
On $PC_Y(P)$ its canonical character $\eta$ is trivial on $P$
and is $\lambda|_{T^U}\otimes\psi$ on the centralizer. Indeed
the permutation group fixes the residual idempotent term by term
and the Brauer map retains the fixed rotation terms of the
toral $3'$-idempotent. The orders of the $3'$-torus and its
$U$-fixed part agree modulo three. The diagonal torus on an
orbit of size $h$ therefore has character $\lambda_i^h=\lambda_i$.
This calculation distinguishes the two marks on every orbit of
the permutation Sylow group.

\begin{lemma}\label{clt:spin-inner}
Every pure field automorphism of order prime to three stabilizing
$d$ induces an inner automorphism of $kYd$.
If $w\ne u$, no pure field automorphism takes $d$ to its twist
$d^\xi$ by the nontrivial character $\xi$ of $Y/S$.
\end{lemma}
\begin{proof}
The case $a=0$ in the first assertion follows because $kYd$ is
a full matrix algebra. Suppose $a>0$.
The subgroup $A$ is characteristic in $P$. For an abelian
subgroup with nontrivial image $V\le U$, its order is at most
$|C_A(V)|\,|V|$.

On each orbit of length $h$ the image of the
abelian permutation group $V$ is regular. Faithfulness on all
positions gives $|V|\le\prod h$, while $|C_A(V)|=m^{\#\text{orbits}}$.
On each moving orbit $h\ge3$ and $h<m^{h-1}$, so this order
is strictly smaller than $|A|$. Thus $A$ is the unique abelian
subgroup of order $|A|$.

Over an algebraic closure the nontrivial weights of $A[3]$
are the two distinct inverse coordinate characters on each plane,
each with multiplicity one. Every isometry normalizing $P$ permutes
these planes and the $U$-orbits on them and preserves $V_0$.
On the diagonal rotation torus of an orbit its conjugation preserves
the order of the marked character. The sum of orbit lengths having
quadratic mark is therefore invariant under a transporter of
marked pairs.

The spinor-norm character $\xi$ restricts
nontrivially on every $T_i$: the spin cover of this plane torus
induces squaring, with image of index two, in both rational forms.
Twisting exchanges the two total lengths. Standard field maps preserve
each order-one or order-two rotation character. Thus when $w\ne u$
no field can send the block to its twist, including the identity field.

Here are suitable coordinates for the field maps. Use standard
hyperbolic planes over the prime field in the split case.
In the nonsplit case $q\equiv-1\bmod3$ implies $f$ is odd.
A norm plane over the prime field with a fixed nonsquare extends
to a norm plane over $\mathbb F_q$. Choose the residual odd space
in a prime-field model, using similarity of odd-dimensional forms.
This choice represents the prescribed field outer group modulo
$Y$; conjugation by an odd-dimensional similitude acts by an
element of $Y$, since its multiplier is a square and $-I$ is
central.

In these coordinates standard plane permutations and plane
inversions have coefficients in the prime field. Let $\phi$ generate
a tame field subgroup stabilizing $d$. It fixes $U$ pointwise.
On the split $A$ it acts by one power of prime-to-three order in
$(\mathbb Z/m)^\times$, hence by $+1$ or $-1$. On the norm
torus entrywise $r$-Frobenius in the basis $1,\sqrt\Delta$
acts as the power $-r$; norm conjugation changes the sign of
$\sqrt\Delta$. Since $-r\equiv1\bmod3$ and
$(-r)^f=-q\equiv1\bmod m$, a tame field return is the identity on
$A$ in this case.

Since $\phi$ preserves $P$ and $d$, a correction in $N_Y(P)$
returns $\eta$. Its action on $\mathrm{SO}(V_0)$ is inner, as
$\mathrm O(V_0)=\mathrm{SO}(V_0)\times\langle-I\rangle$. Consequently
$\psi^\phi=\psi$. The cyclic field stabilizer admits an ordinary
extension of $\psi$; extend also to $\mathrm O(V_0)$ with the
central involution acting trivially. On the active planes extend
$\lambda$ to the signed permutation normalizer preserving its
colours, with the standard inversions and permutations acting
trivially.

Its extension is field invariant. Every transporter of the
maximal canonical pair in $Y\rtimes\langle\phi\rangle$ belongs to
the product of these plane and residual groups extended by the common
field: preservation of $\eta$ preserves the colour on each diagonal
orbit torus, hence on each plane in it. The two extensions give an
ordinary extension of $\eta$ to the canonical-pair stabilizer by
restriction and tensor product.

If $\phi$ inverts $A$, invert each of the $a$ planes and correct
the determinant by $(-I)^a$ on $V_0$. This proper isometry
commutes with $U$, preserves $\eta$ and inverts $A$.
After this correction the field generator centralizes $P$ and
fixes $\eta$. The commutator pairing of this generator with the
lower pair stabilizer is trivial by the foregoing common extension
of $\eta$. Indeed for two elements commuting modulo $PC_Y(P)$
their intertwiners in the extension have exactly the commutator
prescribed by the group representation.

The ramification formula
in Malle--Navarro--Sp\"ath, Theorem~4.2(a)~\cite{ref-915c839c} puts the corrected generator
in Dade's ramification group of $d$. By Murai, Lemma~2.1~\cite{ref-a45fdb0f},
this generator induces an inner automorphism of $\mathcal OYd$, hence of its
reduction $kYd$. Removing the correction in $Y$
proves innerness on $kYd$.
\end{proof}

\subsubsection{Restriction and the actual upper block}

The rational symplectic lift implies that the spin central involution
acts trivially throughout the component block. Indeed a commuting
rational three-element lifts uniquely as a three-element across the
central two-isogeny, and its lift cannot send $s$ to $-s$ since
it has odd order. The central-character criterion of Schaeffer Fry--Taylor,
Proposition 2.7~\cite{ref-270fde52}, now applies to the resulting rational series. Thus we work
on an $S$-block $b$ below $d$. For the preimage of $S$ in
a central $3'$-extension, fixing the compatible character of
the external centre identifies its block algebra with $kSb$;
the lower component is perfect, so a lift of conjugation cannot
introduce a linear-character twist on it.

Suppose first the outer index and central kernel are prime to three.
Pass to the inertia of $b$ by Fong--Reynolds. Its elements act on
$S$ through $Y\rtimes\langle F_r\rangle$, with prime-to-three
field image. Twisting by $\xi$ permutes the covering blocks of $Y$
transitively. For clarity, the sum of an orbit of their idempotents is
in $kS$, the fixed algebra of the twist involution on $kY$.
It is a sum of a single $Y$-orbit of primitive $S$-blocks, since
each such orbit sum already gives a central idempotent in $kY$.
The orbit sums on the two sides are thus in bijection.

When $d\ne d^\xi$, projection onto the first summand identifies
the fixed algebra of $kYd\oplus kYd^\xi$ with $kYd$.
It is $kSb$ since it is indecomposable. A returning element
preserving $d$ acts inner on this algebra by \textup{Lemma~\ref{clt:spin-inner}}
and inner conjugation in $Y$. Such elements have index at most two
in the inertia; for $w\ne u$ they have index one.

If $d=d^\xi$, put $R=kYd$. Its decomposition
$R=R_0\oplus R_1$ into twist eigenspaces is the group grading
by $Y/S$, with $R_0=kSd$ and a unit in degree one.
The algebra $R_0$ can have two block summands. Each returning
element fixing $b$ fixes the unique covering block $d$ and acts
on $R$ by an inner automorphism commuting with $\xi$.
If $v$ implements this action, then $z=\xi(v)v^{-1}$
is a central unit with $z\xi(z)=1$. In the residue field of the
local centre its image is $e=1$ or $-1$.

The element
$v+e\xi(v)=(1+ez)v$ is a unit since the parenthesis has residue
two. It implements the same action and is homogeneous of twist
eigenvalue $e$. Any two homogeneous implementing units of the same
degree differ by a unit of $R_0$. On the $b$-summand an
implementer of degree zero acts inner, and all degree-one implementers
stabilizing $b$ give a single class modulo inner automorphisms.
Thus the effective outer action on $kSb$ has order at most two.

Ordinary restriction across index two gives $k(b)\le 2k(d)$,
since every character of $b$ occurs under $d$ and each
restriction has at most two constituents.

In the full preimage of the inertia the subgroup acting inner on
the prescribed lower block algebra has prime-to-three quotient over
the lower group. Its graded extension there is a tensor product
with a scalar twisted group algebra of this quotient: divide each
homogeneous unit by an inner implementer, then remove the
principal-central-unit part of the cocycle. Its coefficients lie
in an abelian group of bounded three-power exponent, with trivial
action, so their second cohomology vanishes by transfer.

Each
primitive upper summand at this stage is a matrix algebra over
the lower block. Its centre has dimension $k(b)$. A remaining
index at most two costs at most two in the ordinary Clifford count,
also for a moving intermediate block by passage to its inertia.
At unequal weights there is no remaining index, proving
$k(B)=H_m(w)H_m(u)$. This argument applies to nonsplit central
extensions and to subgroups in which diagonal and field occur
only together.

\begin{lemma}\label{clt:spin-count}
For all $m=3^j$, $j\ge1$, and $v\ge0$, one has
$H_m(v)\le m^v$.
\end{lemma}
\begin{proof}
In the defining Euler product the exponent on
$(1-t^h)^{-1}$ is $c_h=(m+3)/2+(m/3)v_3(h)$.
Let $L_h(m)$ count the primitive necklaces of length $h$ on $m$
letters. Classifying words by their least period gives
$m^n=\sum_{h\mid n}h L_h(m)$. Formal logarithms therefore give
\[
             (1-mt)^{-1}=\prod_{h\ge1}(1-t^h)^{-L_h(m)}.
\]
Now $L_1=m\ge c_1$ and $L_2=m(m-1)/2\ge c_2$.
For $h\ge3$, necklaces containing a distinguished letter exactly
once give at least $(m-1)^{h-1}$ choices.

Dividing by $m$, this
lower bound increases with $m$, whereas $c_h/m$ decreases.
At $m=3$ it suffices that $2^{h-1}\ge3+v_3(h)$, which follows
from $v_3(h)\le h/3$ for multiples of three and
$2^{h-1}\ge 3+h/3$ for $h\ge3$. Coefficientwise comparison proves
the assertion.
\end{proof}

At unequal weights \textup{Lemma~\ref{clt:spin-count}} gives the bound with room
for both permutation three-parts in $|D_B|$. At equal weights
$w=u\ge3$ one has $(w!)_3^2\ge9>4$, so the estimate in the
theorem is strict. For $w=u\le2$ the defect is abelian of rank at
most four, and the ternary rank theorem of Ardito--Sambale,
Theorem 17~\cite{ref-a9ab98e4}, gives the inequality. In particular at $m=3,(w,u)=(3,2)$, the long coefficient
is $22+1$ and the short one is $9$, giving $207<729$.
At $(w,u)=(2,1)$ the same calculation gives equality $27=27$.

\subsubsection{A sign pair exchanged by Frobenius}

We record the change of groups when only the projective parameter
is rational. Retain the hypotheses on $S,J,X,q$, but suppose that
the symplectic lift $t$ has just the eigenvalues $1,-1$ and
$F(t)=-t$. Its two eigenspaces now have equal dimension $2a$,
so $n=2a$. The spin involution acts nontrivially on the component
block in this case. This includes only the compatible external
central characters.

\begin{theorem}\label{clt:spin-exchange}
For this parameter $k(B)\le |D_B|$, for a central $3'$-kernel and tame outer index. Let $w$ be
the weight of the single returned unipotent block of
$\mathrm{SO}_{2a+1}(q^2)$. Then $|D_B|=m^w(w!)_3$. For $w\ge3$
one has $k(B)\le4H_m(w)$.
\end{theorem}
\begin{proof}
Write $U=\mathrm{Spin}_{4a+1}(q)$ and take a block over the
component in the regular group $\widehat U=\mathrm{GSpin}_{4a+1}(q)$.
A regular dual lift $\tilde s$ in the symplectic similitude group
can be written $\alpha t$, with multiplier $\alpha^2$.

Here $\alpha^q=-\alpha$, so the multiplier is a nonsquare in
$\mathbb F_q^\times$. The dual of scalar inclusion is the
multiplier map; evaluating the associated character on the scalar
involution gives its quadratic sign, which is $-1$.
Multiplication of the parameter by a commuting three-element does
not change this sign. In particular this time the component block
requires the spin cover, by Schaeffer Fry--Taylor, Proposition 2.7~\cite{ref-270fde52}.

Let $Z_3$ and $Z'$ be the three-part and the $3'$-part of the
rational scalar torus in $\widehat U$. Similitude on scalars is
squaring. If $H$ is the preimage of the $3'$-part of its image,
then $\widehat U=Z_3\times H$ and $U'=UZ'$ has index two in
$H$. Write the chosen regular block as $B_0(Z_3)\otimes c$.
On $U'$, fixing the scalar character identifies a covered block
$b'$ with the specified block $b$ of $U$.

The algebraic centralizer of $\tilde s$ is the quotient of
$\mathbf G_m\times\mathrm{Sp}_{2a}\times\mathrm{Sp}_{2a}$ by
$\langle(-1,-I,-I)\rangle$, with the two symplectic factors
exchanged by $F$. Its connected dual has a central two-isogeny
onto $\mathbf G_m\times\mathrm{SO}_{2a+1}\times\mathrm{SO}_{2a+1}$.
To check the rational passage, the cocharacter lattice maps to
the sublattice of $\mathbb Z\oplus\mathbb Z^a\oplus\mathbb Z^a$
on which the sum of all entries is even. On the scalar line alone
the map is squaring. The kernel of degree two is already on this
connected central line, hence on rational points the image together
with the scalar torus fills
$\mathbb F_q^\times\times\mathrm{SO}_{2a+1}(q^2)$: a scalar nonsquare
represents the nonimage coset, by the connecting map for $\mu_2$.

An element of $3'$-order in that scalar coset suffices. Consequently
the central isogeny, followed by adjoining central $3'$-elements,
preserves the count and block fusion on the selected unipotent
sector. Indeed the unipotent block kills the central kernel, and
every conjugator can be taken in the rational image by a central
correction. In a prescribed central character adjoining these scalars
only extends their scalar action. The connected-centre ordinary
comparison in \S\ref{clt:regular-jordan} gives the count for this individual
block.

The noncentral factor is the single odd orthogonal block
over $q^2$, and $(q^4-1)_3=(q^2-1)_3=m$.
Cancelling the scalar counts gives $k(c)=h=H_m(w)$.
On defect groups the same finite direct-factor cancellation shows
that $c$ has a defect group $D=T\rtimes V$, with $T=C_m^w$ and
$V\in\mathrm{Syl}_3(\mathfrak S_w)$ permuting the factors.
The indices $[H:U']=2$ and $[U':U]$, the order of the central kernel
and the outer index for $B$ are all prime to three. Thus $b'$, $b$
and $B$ also have defect groups isomorphic to $D$, and
$|D_B|=m^w(w!)_3$.

For $w\le2$ the actual defect is abelian of rank at most two, so $k(B)\le|D_B|$ by Ardito--Sambale, Theorem~17~\cite{ref-a9ab98e4}.
Assume $w\ge3$. In the single unipotent factor the toral
automizer on $T[3]$ is $W=C_2\wr\mathfrak S_w$ and the
maximal-pair outer automizer is $M=N_W(V)/V$. These identifications
are simultaneous: rotations act on $w$ matched planes, all
inversions and permutations preserve their common toral mark, and
the maximal pair allows precisely those normalizing the permutation
Sylow, modulo $V$.

The residual defect-zero mark is preserved by
using $-I$ on the odd-dimensional residual space for any necessary
determinant correction. The calculation of the toral Brauer pair
in \S\ref{clt:regular-jordan} gives this action on $T[3]$ for the
scalar-cancelled block $c$. Saturation gives $M=N_W(V)/V$.

In any genuine cyclic tame group extension with these lower data
the effective order on the lower block algebra is at most two.
Indeed $T$ is characteristic by the abelian-subgroup order
argument in \textup{Lemma~\ref{clt:spin-inner}}. A maximal-pair return normalizes
$W$ on $T[3]$. In $W$ a single-axis inversion and a signed
transposition have respectively $2(w-1)$ and $4w-6$
noncommuting neighbours among the rank-one involutions. These
numbers differ for $w\ge3$, so the normalizer preserves the axes
and is $W$ itself over $\mathbb F_3$.

The return normalizes $V$.
The kernel of restriction on $\Out(D)$ to the toral action modulo
$V$ is a three-group. After removing an inner rotation the kernel
on the three-torsion of $T$ acts by congruence on $T$; the kernel
fixing $T$ pointwise fixes $D/T$ by faithfulness and acts by
derivations into $T$. Hence the upper and lower tame maximal-pair
automizers coincide. Writing $w=\sum v_j3^j$, the normalizer
of a transitive Sylow three-group on $3^j$ positions modulo that
Sylow has $j$ independent sign changes.

This follows by induction
on the nested triples: a normalizer permutes the bottom triples,
the involutions on them must agree modulo the rotations by
transitivity, and all uniform level inversions occur. The additional
constant coordinate sign gives one more $C_2$ on each orbit.
Permuting equal orbits therefore gives $M$ as a product of
$C_2^{j+1}\wr\mathfrak S_{v_j}$ with $v_j\in\{1,2\}$.
The abelianization has exponent two. Since the upper and lower
maximal-pair automizers coincide, the Dade--Isaacs pairing in the
proof of \textup{Proposition~\ref{lv:ramification}} embeds the effective
quotient in the group of linear characters of the inertial quotient,
which here is $M$.

As the effective quotient is cyclic, it has order
at most two.

It remains to pass from $c$ to $b$. We give the details since
the uncorrected field need not preserve the regular scalar character.
If $H$ moves $b'$, its inertia in $H$ is $U'$.
Fong--Reynolds gives $c$ and $b'$ the same count and fusion;
on a fixed maximal pair the extra conjugators must stabilize its
lower block. The stabilizer on $b$ has no pure outer diagonal,
and projects injectively to the cyclic field group. Representatives
of its generator in $\Aut(U)$ have $3'$-order modulo $U$;
one may take a cyclic $3'$-lift of that generator in its preimage,
and apply the preceding cyclic argument on the resulting semidirect
product with $U$.

In fact the field and diagonal representatives
are in an extension by inner automorphisms; a cyclic $3'$-element
mapping to a generator is obtained by taking the $3'$-part of
any preimage. Thus the effective order is at most two. If the
quadratic twist of $c$ is distinct from $c$, the projection
argument in the proof of \textup{Theorem~\ref{clt:spin-separate}} identifies $b'$ with $c$ as a block
algebra and preserves their block fusion (the projection
$x\mapsto xc$ commutes with conjugation by the common defect
group and sends the embedded group elements to their images).

The diagonal acts inner. Alternatively choose a corrected field
as in the next paragraph to stabilize one of the two lifts;
multiplying by the quadratic twist interchanges them if necessary.
Projection then directly transfers its bound on inner powers.
In these two cases $k(b)=h$.

In the remaining case $b'$ is invariant under $H$ and its
unique covering block is $c=b'$ as an idempotent. Adjoin the pure
diagonal to the tame stabilizer on $b$. Let $\sigma$ generate
the field group in this stabilizer. Its change to the character of
$Z'$ is trivial on $Z'\cap U$, so the compensating ratio extends
to a linear character $\omega$ of the cyclic $3'$-group $H/U$.
Combine $\sigma$ with the appropriate twist by $\omega$.
This is a genuine block-stabilizing group automorphism in the selected
central sector of $H\times C$ with $C$ cyclic of $3'$-order:
use $(x,z)\mapsto(\sigma x,z\,\omega_0(x))$ and a character of
$C$ affording the twist $\omega_0$.

Its order divides
$|\sigma||C|$, and on $U$ it induces the original field.
The cyclic estimate applies to this group automorphism. Its square
is inner on the selected regular block. Restriction of an inner power
to $kU'b'$ acts by an inner automorphism or by the diagonal modulo
inners, using the homogeneous implementer for the twist involution
constructed in the proof of \textup{Theorem~\ref{clt:spin-separate}}. Consequently the full effective tame
diagonal--field group $\Gamma$ on $b$ has order at most four.

The number of its orbits on $\Irr(b)$ is at most $h$, since
diagonal orbits of constituents occur on restriction from $c$.

For an arbitrary actual subgroup and scalar extension these estimates
give $k(B)\le4h$. We spell out the orbit estimate in the last
case. On the inner ramification subgroup each primitive matrix
factor has one ordinary label over each $\chi\in\Irr(b)$, by
restriction. This follows integrally from the crossed-product
argument in the proof of \textup{Theorem~\ref{clt:spin-separate}}: a centralizing homogeneous unit over $k$
lifts by lifting the lower conjugacy-orbit sums on its coset and
projecting by the block idempotent; the lift is a unit by reduction.

The units of the local integral centre reducing to one have unique
roots of every $3'$-order by Hensel lifting, so the cocycle can
be chosen scalar there as well. The restriction correspondence on a
selected matrix factor is equivariant under its inertia. Its remaining
effective quotient embeds in $\Gamma$. On each ordinary orbit
the projective Clifford count is bounded by the stabilizer order,
so the total is at most
$\sum_{\chi\in\Irr(b)}|\Gamma_\chi|
=|\Gamma|\,|\Irr(b)/\Gamma|\le4h$. In the two earlier cases the
effective order bound and $k(b)=h$ suffice directly.

For $w\ge6$, \textup{Lemma~\ref{clt:spin-count}} and $(w!)_3\ge9$ prove
the inequality. For $w=3,4,5$, expansion of the displayed Euler
product gives $23,54,117$ at $m=3$ and $101,333,999$ at
$m=9$. The normalized coefficients $H_m(w)/m^w$ decrease with
$m$, since in the binomial expansion of each factor its exponent
is affine in $m$ with nonnegative constant term. These counts
give $4H_m(w)<m^w(w!)_3$ except at $m=w=3$, where the
all-block theorem at defect order $81$ of Ardito--Sambale,
Theorem 19~\cite{ref-a9ab98e4}, applies.

\end{proof}
\subsubsection{A normalized bound for even orthogonal character counts}

\begin{proposition}\label{clt:even-coefficient}
Let $p$ be odd, $e=2d'\mid p-1$, $m$ a positive power of
$p$, and put $\mathcal P(x)=\prod_{k\ge1}(1-x^k)^{-1}$.
Define
\[
 \begin{gathered}
 Q_m(x)=\mathcal P(x)^{(m-1)/e}
              \prod_{j\ge1}\mathcal P(x^{p^j})^{(m-m/p)/e},
 \\
 H_m(x)=\mathcal P(x)^eQ_m(x),\;
 F_m(x)=\mathcal P(x^2)^{e/2}Q_m(x).
 \end{gathered}
\]
Write $H_m(w),F_m(w)$ for the coefficients and
$J_m(w)=(H_m(w)+3F_m(w))/2$. For $w\ge p$,
\[
 \frac{\max\{H_m(w),J_m(w)\}}{m^w}
                       \le \frac{H_p(w)}{p^w}.
\]
If $m\ge p^2$, one can put $2H_m(w)$ in the numerator.

The maximum in this formula bounds the ordinary count of a unipotent
block of the natural even special orthogonal group with parameters
$d'=\operatorname{ord}_p(q)/(2,\operatorname{ord}_p(q))$,
$m=(q^{\operatorname{ord}_p(q)}-1)_p$ and weight $w$.
Thus in a block of nonabelian defect the normalized count estimate
can be used with the full signed coefficient evaluated at $m=p$.
\end{proposition}

\begin{proof}
Fix a connected unipotent block $d_0$ and its $d$-cuspidal pair,
where $d=\operatorname{ord}_p(q)$. By Cabanes--Enguehard,
Definition~23.1 and Theorem~23.2~\cite{ref-b90d1328}, an ordinary
character in a rational $p$-element series belongs to $d_0$ precisely
when the $d$-cuspidal pair below its unipotent Jordan correspondent
has, up to rational conjugacy, the same derived Levi subgroup and
restriction of the cuspidal character as the chosen pair. Here $p$ is
odd, hence good, and no rational component has type ${}^3D_4$.

The
algebraic centralizer of a $p$-element in the special group is connected. Off the $1$-space its factors
are general linear over a field of size $q^{dp^j}$ for odd $d$,
and unitary with field parameter $q^{d'p^j}$ for even $d=2d'$.
These field parameters are $1$ and $-1$ modulo $p$, respectively.

For each such factor use the torus with a split coordinate in
each linear position or a norm coordinate in each unitary position.
Its $\Phi_d$-part separates the coordinates in each geometric
linear factor, so its connected centralizer is the torus itself.
The torus with trivial character is therefore a $d$-cuspidal pair,
and its series contains the trivial character. All unipotent
characters of such a factor belong to its principal block by the $1$-core rule
of Fong--Srinivasan, Theorem~(7A)~\cite{ref-7f75bdb7}.

By
Cabanes--Enguehard, Theorem~22.9(i)~\cite{ref-b90d1328}, they are
all in this toral series. These pairs have trivial derived subgroup
and trivial character. The condition on the derived pair in
Cabanes--Enguehard, Theorem~23.2~\cite{ref-b90d1328}, is thus exactly the condition on the residual
orthogonal pair. Every list of primary multiplicities of total weight $w-u\le w$
occurs, and its $1$-space is isometric to the orthogonal sum of the
residual space of $d_0$ and $u$ torus slots. A reciprocal pair of
degree $dp^j$ occupies $p^j$ split slots per copy, and a
unitary primary summand occupies the dimension and Witt sign of
$p^j$ norm slots per copy since $p^j$ is odd.

The nonidentity primary factors correspond to the orbits of the group
generated by $\zeta\mapsto\zeta^q$ and $\zeta\mapsto\zeta^{-1}$ on the
nonidentity $p$-power roots of unity. Its orbits have length $e$ on
the $m-1$ nonidentity roots of order dividing $m$ and length $ep^j$
on the $(m-m/p)p^j$ roots of order $mp^j$ with $j\ge1$. Thus there
are $(m-1)/e$ such factors with eigenvalues of degree $d$ over
$\mathbb F_q$, and $(m-m/p)/e$ with eigenvalues of degree $dp^j$ for
each such $j$, as in Malle, proof of Proposition~5.

4~\cite{ref-c80f2efd}.
For a reciprocal pair the primary summand is the sum of two totally
singular spaces in duality, and for a unitary factor it comes from a
Hermitian space over a finite field. In both cases the summand and
the action on it are determined up to isometry by the multiplicity,
and by Witt's theorem the $1$-space is then determined as well.
Consequently each list gives one rational class of $p$-elements in
the full isometry group.
The nonidentity primary factors with partitions contribute $Q_m$.

If their weight is $w-u$, the remaining $1$-space has dimension
$2(r+ud')$, where $r=n-wd'$ is the residual rank. An odd-order
element has no eigenvalue distinct from $1$ equal to its inverse.
As long as $r+ud'>0$,
the full-isometry centralizer meets the improper coset by an
isometry on the $1$-space. Thus a rational full-isometry class
gives one special-isometry class. Its possible residual cuspidal
labels are the orientations of the prescribed core or cocore.

A nondegenerate symbol has one, a nonempty degenerate symbol two,
exchanged by improper isometries.

If $u>0$, the residual pairs for the two orientations are conjugate
inside the special group of the $1$-space. Indeed combine an
improper isometry on the residual core with an improper normalizer
of a remaining torus slot, whose unipotent label is trivial. For odd
$d=\operatorname{ord}_p(q)$ interchange the paired dual $d'$-spaces
of a split slot, where $d'=d$ is odd. For even $d=2d'$ use
$z\mapsto z^q$ on the norm slot $\mathbb F_{q^{2d'}}$, with
quadratic form $\operatorname{Tr}_{q^{d'}/q}(z^{q^{d'}+1})$.

It permutes a normal basis in a cycle of even length. In odd
characteristic each of these isometries has determinant $-1$.
In even characteristic their ranks after subtracting the identity
are $d'$ and $2d'-1$, respectively, giving odd Dickson invariant.
These maps fix the nonidentity primary spaces pointwise.

The unipotent labels of the resulting single cuspidal-pair series
are indexed by $G(e,1,u)$ for a nondegenerate core and by
$G(e,2,u)$ for a degenerate core, including the empty core.
Indeed an odd slot parity requires an improper isometry on the
residual space and interchanges the two degenerate orientations;
with empty core only even parity is possible. See
Brou\'e--Malle--Michel, \emph{Generic blocks of finite reductive
groups}, proof of Theorem~3.2, p.~51~\cite{ref-ca5435fa} and
Malle--Robinson, proof of Theorem~6.7 and Lemma~6.

8~\cite{ref-32198776}.
At $u>0$ the two counts are respectively
\[
        [x^u]\mathcal P(x)^e,\;
        \tfrac12[x^u]\bigl(\mathcal P(x)^e+
                                        3\mathcal P(x^2)^{e/2}\bigr).
\]
For the second expression restrict the $e$-multipartitions across
the index-two sign character, which exchanges the two sets of
$e/2$ components. A fixed multipartition gives two constituents.
When $u=0$ and $r>0$, a single semisimple special class
contributes one residual label for a nondegenerate core and at
most two for a degenerate core. There is no remaining slot in
the $1$-space to interchange the two cuspidal labels by a
proper centralizing isometry.

When $u=r=0$, all nonidentity
primary centralizer factors act properly; a full-isometry class
can split into two special classes, each with one empty residual
label. The upper constant in either degenerate case is therefore
two, the constant of the half-sum above. Both labels occur for a
degenerate core and positive total weight. At $u=0<r$ the chosen
pair on the derived Levi subgroup is rationally conjugate to either
orientation. Combine an improper isometry on the residual space with an
improper isometry on the moving space.

At $u=r=0$ the full
centralizer consists of proper isometries, so the full class
splits into two. Multiplying by $Q_m$ gives $k(d_0)=H_m(w)$
for a nondegenerate core and $k(d_0)=J_m(w)$ for a degenerate
core of positive weight. At weight zero each individual connected
or full block has defect zero and count one. Since $\mathcal P(x^2)^{e/2}\le\mathcal P(x)^e$ coefficientwise,
we have $F_m(w)\le H_m(w)$ and $J_m(w)\le2H_m(w)$.

For an individual block $C$ of the full isometry group over $d_0$
in natural rank at least four, $k(C)=H_m(w)$. In even characteristic
the quotient of order two is given by the Dickson invariant.
First let the core be nondegenerate and $w>0$. Its residual space $V_0$ in the natural module
$V$ is nonzero. Let $P$ be the wreath-product defect group.
The canonical character on its lower maximal pair is the pullback
of the residual unipotent character $\lambda$ of defect zero, since
the character on the moving torus is trivial, by Cabanes--Enguehard,
Proposition~22.16 and Lemma~22.

18~\cite{ref-b90d1328}. The vector
graph fixes $\lambda$, as verified on the symbols below. Thus $\lambda$ extends to $\widehat\lambda$ on $\mathrm O(V_0)$, whose special
subgroup has cyclic quotient. For a residual plane use the trivial
unipotent character.

The toral base $T_0=C_m^w$ is characteristic in $P$. An abelian
subgroup with nontrivial permutation image $S$ has order at most
$|S||T_0^S|<|T_0|$. Indeed the image on each orbit of length $h>1$
is regular and $h<m^{h-1}$, and $S$ embeds in the product of the
orbit images. Thus every maximal-pair normalizer preserves $V_0=V^{T_0}$.
If $\rho$ denotes restriction of an isometry to $V_0$,
$\widehat\lambda\circ\rho$ extends the canonical character on the
upper pair normalizer.

An improper isometry supported on $V_0$
centralizes $P$ and fixes the lower pair. Hence the upper and lower
pair automizers agree, and the common extension makes the
canonical-character pairing trivial. By Malle--Navarro--Sp\"ath,
Theorem~4.2(a)~\cite{ref-915c839c}, the ramification index is one.
The scalar twisted group algebra of the cyclic quotient of order
two splits into its two linear summands as in
\textup{Proposition~\ref{lv:ramification}}. Thus the two covering blocks
are interchanged by the quotient character and each has
$k(C)=k(d_0)=H_m(w)$.

Let the core be degenerate and $w>0$. The lower
block is stable under the full group, because one improper slot
map preserves its toral label and its cuspidal pair. Fix a list
of nonidentity primary factors with partitions and let $u$ be
the moving weight left on the $1$-space. For $u>0$ write
\[
 \alpha_u=[x^u]\mathcal P(x)^e,\;
 \beta_u=[x^u]\mathcal P(x^2)^{e/2}.
\]
There are $(\alpha_u-\beta_u)/2$ nondegenerate residual symbols and
$\beta_u$ pairs of degenerate associates. To see this, separate
the entries in each row by their residues modulo $d'$.

Moving a bead to its predecessor on a runner removes a $d'$-hook.
Relative to a representative of the fixed core, the displacements
on the runners give one $d'$-tuple of partitions for each row.
For $d'$-cohooks first interchange between the rows the occupancy of
each position $y$ with $\lfloor y/d'\rfloor$ odd.
A cohook then becomes a hook on the same runner. This operation
commutes with exchanging the two rows and preserves their equality.
The two rows of the core coincide.

With a common shift chosen
large enough for weight $u$, the ordered row quotients are
therefore any two $d'$-tuples of total size $u$, and equal
tuples have generating function $\mathcal P(x^2)^{d'}$.
The unordered unequal pairs give the nondegenerate symbols and
each equal pair gives two associates.

Use the vector root datum for the special group and its dual.
On both sides the pinned vector graph is represented by changing
one coordinate sign and commutes with the Frobenius of either Witt
form. On the dual side, if the $1$-space is nonzero, choose a
rational improper isometry supported on it. It fixes the semisimple
parameter and the other primary factors. It represents the same
graph on rational characters, since two rational improper isometries
differ by a rational special isometry.

By Schaeffer
Fry--Taylor--Vinroot, Theorem~2.1(6)~\cite{ref-a34a387e}, the
Jordan bijection for the connected centralizer commutes with this
graph. By parts (3) and (4), its centralizer labels correspond
under twisted induction to the characters occurring in
Cabanes--Enguehard, Theorem~23.2~\cite{ref-b90d1328}.

The vector graph fixes nondegenerate unipotent symbols and interchanges
the two characters of each degenerate symbol, by Carter,
\S13.8~\cite{ref-4389097b} and Malle, Theorem~2.5(a)~\cite{ref-3e367abd}.
For passage from the simple group to the vector form, the unipotent
characters correspond under the central isogenies from the spin
form to the vector and adjoint forms, compatibly with twisted
induction, by Cabanes--Enguehard, Proposition~15.9~\cite{ref-b90d1328}.
The unipotent characters on the spin form have trivial central
character, and the isogenies commute with the vector graph.

A plane has only the trivial unipotent character. In split rank
two the graph interchanges the two $A_1$ factors. In nonsplit
rank two it fixes both unipotent labels, and in rank three it
fixes the type $A_3$ partitions.

At $u=0$ a nonzero residual space contributes the two associates of
the degenerate core, interchanged by the graph. If the residual space
is zero, the graph interchanges the two special classes. A list with $u=0$ exists,
since one may assign multiplicity $w$ to any
$\langle q,-1\rangle$-orbit of primitive $p$-th roots.
Thus $d_0$ contains an ordinary character moved by the graph.
Its induction is irreducible and fixed by
the quotient character. The covering blocks form one orbit under that
character, so this fixed irreducible forces a unique covering block
$C$.

At $u=0$ its contribution is one per list. At $u>0$
index-two Clifford theory gives two extensions for each fixed
character and one induction for each interchanged pair. The
contribution is $2(\alpha_u-\beta_u)/2+\beta_u=\alpha_u$. Summing over lists
now gives $k(C)=[x^w]\mathcal P(x)^e Q_m(x)=H_m(w)$.

For example, take $p=7$ and $\mathrm{SO}_{10}^+(67)$. The
weight-one pair with Levi $\mathrm{GL}_1(67^3)\times
\mathrm{SO}_4^+(67)$ has on the second factor the Steinberg
character on one $A_1$ and the trivial character on the other;
the two choices have the degenerate symbol $(\{1\},\{1\})$.
This factor has order prime to seven. The cyclic defect group
$C_{49}$ on the moving space has this Levi as centralizer,
by its two distinct reciprocal eigenvalue triples. Its toral
Brauer pair has principal torus block and the chosen residual
character (Cabanes--Enguehard, \emph{Representation theory of finite
reductive groups}, Theorem~22.9 and Lemma~22.

18). The Frobenius
powers on the two dual three-spaces act properly and give
inertial index three: inversion of the torus would interchange
these spaces and force an improper residual isometry interchanging
the two characters. The cyclic-defect formula gives
$k(b)=3+48/3=19=J_{49}(1)>H_{49}(1)=14$.
Thus the bound in Corollary~5.7 of Malle's arXiv version~\cite{ref-c80f2efd}
can fail for a connected unipotent block. The two residual characters
give one stable connected block, and its unique covering block in the
full isometry group has $6+48/6=14$ characters.

This is a further
case in the discussion of covering blocks immediately before
Proposition~5.5 of that version.

Now let $m\ge p^2$. Expand the Euler factors separately, so that
selecting $t$ parts of a fixed size and level with $c$ colors has
coefficient $\binom{c+t-1}{t}$. Set
\[
 a=\frac pm,\;
 r_m=\frac{1+(e^2-1)/m}{1+(e^2-1)/p},\;
 R=\max\left\{\frac{1+3/p^2}{1+3/p},\,p^{-1+1/p}\right\}.
\]
For a level-zero binomial factor the ratio of its coefficients
at $m,p$, after multiplication by $a^t$, is at most
$r_m^t$. Indeed $c_v=(e^2+v-1)/e$ at $v=p,m$, and
$a(c_m+i)/(c_p+i)\le a c_m/c_p=r_m$ for $i\ge0$.
One has $r_m\le R$ since $e^2-1\ge3$ and $m\ge p^2$.
For parts of size $k$ the full normalization contributes the
additional factor $a^{(k-1)t}$.

Thus the normalized contribution
of those parts is at most $R^{kt}$, since $a\le R$.
At higher levels the color counts grow linearly with $m$, giving
ratio at most one after multiplication by $a^t$. Each such part
has weight $k\ge p$. Its remaining factor satisfies
$a^{k-1}\le(p^{-1+1/p})^k\le R^k$.
Termwise multiplication and summation yield
\[
           \frac{H_m(w)}{m^w}
                   \le R^w\frac{H_p(w)}{p^w}.
\]
For the first term in $R$, Bernoulli gives
\[
 \left(\frac{1+3/p}{1+3/p^2}\right)^p
 =\left(1+\frac{3(p-1)}{p^2+3}\right)^p
 \ \ge\ 1+\frac{3p(p-1)}{p^2+3}>2
\]
for $p\ge3$. The $p$-th power of the second term is
$p^{1-p}<1/2$. This proves the claimed factor two.

It remains to prove $3F_p(w)\le H_p(w)$ for $w\ge p$.
Put $b=(p-1)/e$ and use the series
\[
 F=F_p=\mathcal P(x^2)^{e/2}\prod_{j\ge0}\mathcal P(x^{p^j})^b,
 \;
 L=H_p/F=\left(\prod_{k\ge1}\frac{1+x^k}{1-x^k}\right)^{e/2}.
\]
Set $\sigma(k)=\sum_{d\mid k}d$ for integral $k>0$ and zero
otherwise. The logarithmic derivative gives
\[
    wF_w=\sum_{k=1}^w A_k F_{w-k},\;
    A_k=b\sum_{j:p^j\mid k}p^j\sigma(k/p^j)+e\sigma(k/2).
\]
We verify $2A_k/w\le L_k$. Since $w\ge p$, $e\ge2$,
and $e\le p-1$,
\[
     2A_k/w\ \le\ \sum_{j:p^j\mid k}p^j\sigma(k/p^j)+2\sigma(k/2)
                   \ \le\ 2k^2 .
\]
The second inequality follows from $\sigma(n)\le n^2$ and
$\sum_{j\ge0}p^{-j}\le3/2$. The coefficients $L_k$ dominate
the overpartition numbers $\bar p(k)$, since $e/2\ge1$.
For $k=1,3,4,5,6,7,8,9$ the first upper bounds in the preceding
display are at most $1,7,13,11,29,15,29,34$, respectively,
and the corresponding overpartition numbers are
$2,8,14,24,40,64,100,154$.

At $k=2$ the exact upper bound
$2A_2/p=6(p-1)/(ep)+2e/p<4=\bar p(2)$ follows by convexity
on $2\le e\le p-1$, checking the endpoints.

For every $k\ge10$ one has $\bar p(k)\ge2k^2$.
Indeed adjoining an unmarked one shows monotonicity. Multiplying
the defining product gives
\[
 \begin{array}{c|rrrrr}
 k&10&11&14&23&30\\\hline
 \bar p(k)&232&344&1040&17728&116624 .
 \end{array}
\]
These values cover $10\le k<136$ by monotonicity. For $k\ge136$
choose $s$ maximal with $s(s+1)/2\le k$. A subset of
$\{1,\ldots,s\}$ gives marked parts, padded to weight $k$
with unmarked ones. Consequently $\bar p(k)\ge2^s$.
At $s=16$ one has $2^s\ge (s+1)^2(s+2)^2/2$; the latter
expression grows by a factor less than two at each subsequent
integer. Since $k<(s+1)(s+2)/2$, this proves the bound.

We have established $2F_w\le\sum_{k=1}^w L_kF_{w-k}$.
Adding the contribution $L_0F_w=F_w$ yields $3F_w\le H_p(w)$,
as required.
\end{proof}

\subsubsection{Field action on the rational orthogonal involution blocks}

\begin{lemma}\label{clt:vector-field}
Let $G=\mathrm{SO}_{2n}^{\delta}(q)$, $q=\ell^f$ odd,
$q\equiv1\pmod3$, $(q-1)_3=3$. Let $d$ be a block in the
series of a rational involution $t$ of the dual special orthogonal
group. In the split cuspidal Levi for $d$, let $a$ be the total
number of moving hyperbolic planes and $V_0$ their orthogonal
complement. If $V_0\ne0$, the pinned field and the determinant graph
act inner on the modular algebra of $d$. If $V_0=0$, the
effective isometry graph--field group has order at most two; for even
$a$ every pure field automorphism again acts inner.
\end{lemma}

\begin{proof}
Here $e_3(q)=1$, so the $e$-cuspidal pair is an ordinary
Harish-Chandra cuspidal pair. We use the English numbering of
Enguehard~\cite{ref-96b07456}, as in the proof of
\textup{Theorem~\ref{cll:comparison}}. The prime $3$ is odd and
$\mathrm{SO}_{2n}$ has only classical components, with no rational
component of type ${}^3D_4$. Thus the conditions in Enguehard,
Assumption~2.1.2~\cite{ref-96b07456}, hold. Since $q$ is odd, we
have $q>2$, which is condition~(3) in Bonnaf\'e--Michel,
Theorem~3.8~\cite{ref-92238cf1}. Hence the Mackey formula for
Lusztig induction holds in every connected reductive group over
$\mathbb F_q$.

Thus the conditions in Enguehard,
Assumption~2.2.3~\cite{ref-96b07456}, also hold. In the vector group use Enguehard,
Propositions~2.1.4--2.1.7 and the proof of
Propositions~4.1.1--4.1.2~\cite{ref-96b07456}.
The pair and its defect group can be chosen in the form
\[
 L^F=S\times G_0,\;
 S=(\mathbb F_q^\times)^a,\; G_0=\mathrm{SO}(V_0)^F,\;
 \lambda=\theta\otimes\psi,\; P=T\rtimes U,\; T=S_3.
\]
The $a$ split torus factors are the moving coordinates of the two
sign weights. The restriction of $\theta$ on each factor is trivial
or quadratic according to its sign. The residual cuspidal character
$\psi$ has defect zero. Indeed the cuspidal Levi block has central
defect at this good prime and its defect group is $T$, the full
three-part of its rational center.

A split residual plane would give
one more moving split central coordinate. The group $U$ is a
product of permutation Sylow three-subgroups on the two sets of
coordinates. Its lifts can be taken as the actual hyperbolic-plane
permutations, acting identically on $V_0$: these lie in the
normalizer of the Levi pair, have the prescribed orders and give the
full defect order $3^a|U|$.

In these coordinates $C_G(T)=L^F$ and $C_G(P)=S^U\times G_0$.
The block $d_L$ of $\lambda$ gives the $T$-subpair by
Enguehard's Proposition 2.1.6. Its Brauer image under $U$ on
the group algebra of $C_G(T)$ is the block with canonical
character
\[
                         \eta=\theta|_{S^U}\otimes\psi .
\]
Indeed the torus block idempotent is the linear character idempotent
on $S_{3'}$. On the fixed elements its coefficients are the
corresponding coefficients for $(S_{3'})^U$, as the two
normalizing group orders agree in characteristic three by orbit
counting. The residual idempotent is fixed term by term. This
identifies the maximal pair in $G$ and extends its canonical
character trivially across $P$.

We give the normalizer extension used to compute ramification.
Use the standard split matrix model with Frobenius $F_q$ or
$\gamma F_q$, where $\gamma$ is the last-plane interchange in
the twisted case. All the chosen moving planes are split. In the
twisted case the last plane belongs to $V_0$, so the ordinary
entry field map $\phi=F_\ell$ fixes all the chosen permutation and
plane-interchange matrices. We allow an external cyclic group
inducing this field action (of order dividing $2f$).

By Schaeffer Fry--Taylor,
Lemmas 11.2, 11.4 and the proof of Lemma 11.4~\cite{ref-270fde52}, $\lambda$ has a
$\phi$-invariant extension to
$N_{\mathrm O(V)^F}(\mathbf L)_\lambda$. In their notation
$\mathrm{GO}(V)$ is the full \emph{isometry} group. Explicitly
extend $\theta$ trivially over its group of signed permutations,
and take their field-invariant extension of $\psi$ to
$\mathrm O(V_0)^F$ (Theorems 10.6 and 10.8). In residual
dimension two the same assertion follows directly: a residual torus
character in this series has order at most two, and extends with
value one on the inversion.

A cyclic invariant character extends
over the field group. In particular this gives a representation
extending $\eta$ on $P C_G(P)$, since the chosen permutation
lifts in $U$ act trivially.

The extension contains the required local normalizers. Indeed $T$
is the unique abelian subgroup of maximal order in $P$ by the
orbit argument of \S\ref{clt:plane-field}.
Thus every normalizing isometry preserves $V_0$ and permutes the
signed weight axes of $T$ on its complement. A maximal-pair
normalizer permutes the $U$-orbits of those axes and preserves the
toral factor of $\eta$. On a $U$-orbit the original coordinate
characters of $\theta$ are constant, and restriction to the
diagonal of that orbit sends such a character to its odd power.

Hence the normalizer preserves the original assignment of trivial
and quadratic characters. Its residual part preserves $\psi$.
It therefore belongs to the displayed normalizer of $\lambda$,
also after adjoining the field. This includes centralizers of $P$
stabilizing the pair.

An outer representative stabilizing this pair and centralizing
$P$ acts inner on $d$.
Indeed in the cyclic extension generated by that representative the
upper and lower maximal-pair automizers coincide. The above
representation restricts to an extension of the canonical character
on the upper pair centralizer invariant under the lower pair
normalizer. Both indices in
Murai, Lemma 3.12 and Theorem 3.13~\cite{ref-a45fdb0f}, are therefore one. The cyclic
extensions in use are tame since $(q-1)_3=3$ and $q\equiv1
\pmod3$ imply $3\nmid f$.

Let $v$ interchange the two isotropic lines on every moving plane,
acting identically on $V_0$. It inverts $T$ and centralizes
$U$. When $\phi$ inverts cube roots, $v\phi$ thus centralizes
$P$; otherwise $\phi$ does. Both preserve the pair. If
$V_0\ne0$, take a rational improper isometry $r$ on $V_0$,
extended by the identity. It centralizes $P$ and fixes $\eta$,
so its graph class acts inner. The element $vr^{a\bmod2}$ is
proper. Correcting $\phi$ by this proper isometry when necessary
therefore proves that the whole field group also acts inner.

If
$V_0=0$, the class of $v$ modulo proper isometries is the
determinant graph to the power $a$. Consequently the graph--field
image has order at most two, with the field itself ineffective if
$a$ is even.
\end{proof}

\subsection{Two sign spaces on an even spin component}\label{clt:even-spin}
\begin{proposition}\label{clt:even-small}
Let $S$ have type $D_n^\delta(q)$, $\delta\in\{+,-\}$,
$n\ge4$, $q=\ell^f$ odd
and prime to three. Let $B$ be an individual block of a central
$3'$-extension of an almost simple group with socle $S$ and
$3'$-outer quotient, over the indicated component block $b$.
Suppose the nonidentity adjoint semisimple parameter has a geometric
vector lift $t$ with eigenvalues $1,-1$. If $F(t)=t$, suppose
the two connected weights are $0\le u\le2$ and $3\le w\le5$.
If $F(t)=-t$, suppose the single returned weight satisfies
$3\le w\le5$. Then $k(B)\le |P|$, for a defect group $P$.
\end{proposition}

\begin{proof}
Put $m=(q^2-1)_3$, and use $a=u+w$ in the rational case and
$a=w$ in the exchanged case. In both cases
\[
               P=C_m^a\rtimes U,\; U=\langle(123)\rangle,
               \; |P|=3m^a.
\]
Here the three-cycle has support in the weight-$w$ coordinates.
The groups to which we apply Jordan decomposition of blocks below
have only classical simple components and no rational component of
type ${}^3D_4$. Their field size $Q$ is $q$ or $q^2$.
Since $Q>2$, the Mackey formula for Lusztig induction holds in every
connected reductive group over $\mathbb F_Q$ by
Bonnaf\'e--Michel, Theorem~3.

8(3)~\cite{ref-92238cf1}. As $3\nmid Q$, the conditions
in Enguehard, Assumptions~2.1.2 and~2.2.3~\cite{ref-96b07456},
hold at the prime $3$.
For an exchanged pair the parameter of the return over $q^2$ is
$(q^4-1)_3=m$. Let $N$ be the natural perfect cover, and regard $b$ as a
block of $N$ by inflation if necessary. Choose a block $\widehat b$ of the
regular embedding over $b$. Write $b_i$ for the natural unipotent blocks of
its connected Jordan correspondent. Separately rational sign spaces give
factors over $q$.

If Frobenius exchanges the two geometric factors, their
fixed points are the pairs $(g,F(g))$ with $F^2(g)=g$. This gives one
factor over $q^2$ with the form induced by $F^2$.

On the regular side the central scalar torus maps to the determinant torus
by an isogeny of $2$-power degree. Their rational Sylow $3$-subgroups
correspond isomorphically. Let $Z$ be the central Sylow $3$-subgroup of
the rational scalar torus and $R$ the inverse image of the $3'$-part of
the determinant torus on rational points. The regular group is $Z\times R$,
and $\widehat b=B_0(Z)\otimes c$ for a primitive block $c$ of $R$.
Thus $c$ is the scalar-cancelled regular block.

On the Jordan side let $Z'$ be the Sylow $3$-subgroup of the rational
scalar torus in the product with the natural sign factors. A sign space
of dimension two contributes its rotation torus as a natural factor.
The connected Jordan group and this product have a common cover by
central isogenies whose kernels and rational cokernels have $2$-power
order. The construction in the proof of \textup{Theorem~\ref{cll:comparison}}
does not use the prime. Inflate across the
rational kernel in its trivial character.

Across the rational image,
the characters of the abelian cokernel take the chosen unipotent block
to distinct blocks in distinct semisimple series. If $e$ is its block
idempotent, projection $x\mapsto xe$ from the twist invariants in the
sum of these block algebras onto the summand $e$ is an isomorphism.
Its inverse sends an element of that summand to the sum of its twists.
The twists separate the cosets of the rational image, so the invariant
algebra is supported there.

The projection preserves the units of the
common defect group and hence is an isomorphism of its interior algebras.
It preserves both the character count and the block fusion system.
The fusion system of the Jordan correspondent is therefore
$\mathcal C_{Z'}\times\prod_i\mathcal F_{b_i}$. Rational torus duality
and the isogenies of $2$-power degree give $Z'\cong Z$.

The ordinary and defect-group comparison in \S\ref{clt:regular-jordan}
gives $\widehat b$ a defect group isomorphic to
$Z'\times\prod_i P_i$, where $P_i$ is the defect group of
$b_i$. On the regular side $\widehat b=B_0(Z)\otimes c$ has
defect group $Z\times P$ for a defect group $P$ of $c$. Since
$Z\cong Z'$, cancellation in the direct decompositions of these
finite groups gives the asserted isomorphism type of $P$,
including a one-axis factor with trivial toral automizer. The
quotient $R/N$ has order prime to three, so $b$ and $B$
also have defect groups isomorphic to $P$.

Set $h=\prod_i k(b_i)$. The connected-centre ordinary Jordan
comparison at three in \S\ref{clt:regular-jordan} gives
$|Z|k(c)=|Z'|h$, whence
$k(c)=h$. In the outer automorphism group of $N$ take the stabilizer of
$b$ with tame field projection, including every stabilizing pure diagonal.
Let $\Gamma$ be its image on $\mathcal O N b$ modulo inner automorphisms.
The characters of the abelian quotient $R/N$ are transitive on the blocks
over the $R$-orbit of $b$. Indeed the sum of a twist orbit of covering
idempotents is fixed by these characters, which separate the cosets of $N$.

It lies in $\mathcal O N$ and is a nonzero $R$-invariant central idempotent
below the sum of the conjugates of $b$. That sum is primitive among the
$R$-invariant central idempotents and hence equals the twist-orbit sum.
Each character of $b$ occurs under some upper character. Twisting moves
the latter into $c$ with the same restriction. Its constituents in $b$
form one orbit under the stabilizing diagonals, so
$|\operatorname{Irr}(b)/\Gamma|\le h$.

For the specified upper block $B$, take the inertia group of the covered
block and choose a primitive summand over the subgroup acting by inner
automorphisms. \textup{Lemma~\ref{typ:inertia}} bounds $k(B)$ by the sum of the
stabilizer class numbers for its remaining inertia group $K\le\Gamma$
on $\operatorname{Irr}(b)$. A $\Gamma$-orbit with stabilizer $L$ contains
at most $[\Gamma:L]$ orbits of $K$, each with stabilizer of order at most
$|L|$. Its contribution is at most $|\Gamma|$. Thus $k(B)\le|\Gamma|h$,
also for the prescribed central $3'$-extension.

We record the rank-four outer action. A positive sign weight
at least three requires a geometric sign rank at least three.
As both sign spaces are nonzero, in rank four the ranks must
then be $3,1$; the signs are rational. Their connected root
system is the coordinate $D_3=A_3$ on three coordinates, with
perpendicular line spanned by the remaining coordinate. In split
type $D_4$ there are three Weyl orbits of $A_3$ Levis, the
coordinate-line orbit and the two all-sign-line orbits.

The diagram
group permutes these as its three outer nodes (the perpendicular lines are the three minuscule weight orbits). Diagonal and field automorphisms
preserve the Weyl orbit. Hence the diagram projection of any
stabilizing automorphism fixes the coordinate-line orbit; its
stabilizer is exactly the order-two group generated by the vector
graph. In twisted minus type the rational graph group already
centralizes the defining transposition. All relevant rank-four
automorphisms thus admit the same vector semilinear representatives
as in higher rank.

The other geometric sign configurations at rank
four have only weights at most two.

The rational lift. The block sector is trivial on the kernel of $\operatorname{Spin}\to
\operatorname{SO}$. Identify $b$ with a block of $X=\Omega(V)$,
write $Y=\operatorname{SO}(V)$, and choose a block $d$ of $Y$
over $b$. Let $\xi$ be the nontrivial character of $Y/X$.
We first prove that $d\ne d^\xi$ and that no natural semilinear
similitude interchanges these blocks.

Write $A$ for the rotation group of a matched moving plane
($C_{q-1}$ for split planes, $C_{q+1}$ for anisotropic planes).
The vector-group toral pair has the form
\[
  L^F=A^a\times \operatorname{SO}(V_0),\;
  \lambda=\theta\otimes\psi,\; T=(A^a)_3 .
\]
The $a$ factors carry either the trivial or the quadratic character
according to their two sign weights. The residual unipotent cores have central three-defect by the remark
after Enguehard's Assumption~2.1.2. Each residual sign factor of
dimension at least four has centre of order at most two. A plane
whose rotation group has order divisible by three contributes one
to its sign weight and is among the moving factors.

Thus the
residual centres have order prime to three. The Jordan degree formula
in the proof of Proposition~2.1.11(c)~\cite{ref-96b07456} gives
$\psi(1)_3=|\operatorname{SO}(V_0)|_3$, so $\psi$ has defect zero. These are the good-prime central-defect Levi pair
and its natural-plane realization, as in Enguehard, Propositions
2.1.4--2.1.7 and 4.1.1--4.1.2~\cite{ref-96b07456}. The plane
permutation in $U$ is a proper isometry,
acts identically on $V_0$, and preserves $\lambda$. It realizes
the full defect order. Thus $C_Y(T)=L^F$,
$C_Y(P)=(A^a)^U\times\operatorname{SO}(V_0)$, and the maximal
pair has canonical character
$\eta=\theta|_{(A^a)^U}\otimes\psi$.

Indeed applying the Brauer
map of $U$ to the torus-character idempotent restricts it to the
fixed torus: the orders of the original and fixed $3'$-tori agree
in the residue field by orbit counting. The residual factor is fixed
term by term. This computation uses both types of matched planes.

The subgroup $T$ is characteristic: an abelian subgroup projecting
onto $U$ has order at most $3|C_T(U)|=3m^{a-2}<|T|$.
The distinct nonzero weights of $T$ on the natural module over
the algebraic closure are the pairs of opposite coordinate
characters. Semilinear normalizers of $P$ therefore preserve
$V_0$ and permute the individual moving planes, with the induced
permutation respecting the sizes of the $U$-orbits. On the
diagonal rotation group of any orbit the restriction of $\theta$
is still its individual trivial or quadratic label: all orbit
lengths are odd.

A transporter acts between the corresponding
rotation groups by an isomorphism, which preserves these two labels.
The number of quadratic coordinates, counting each detected orbit
with its length, is consequently invariant. The spinor-norm
character $\xi$ is quadratic on each rotation group, since
$\Omega_2^\pm(q)$ is the squares subgroup of
$\operatorname{SO}_2^\pm(q)$. It exchanges the two counts $u,w$.
If a similitude transported $d$ to $d^\xi$, conjugacy of maximal
pairs in $Y$ would allow one to correct it in $Y$ to transport
the two stated pairs with the same $P$, a contradiction since
$u\ne w$.

This proves the assertion, including for the identity
similitude. It follows by the index-two twist grading that $b$ is
$Y$-stable and projection identifies the algebra of $b$ with
that of $d$, equivariantly for every stabilizing semilinear
similitude. In particular $Y/X$ acts inner downstairs. Outer
automorphisms in the indicated ranks are represented by these
similitudes and fields.

Suppose $q\equiv1\bmod3$, so $m=(q-1)_3$. If $m=3$,
\textup{Lemma~\ref{clt:vector-field}} gives effective isometry--field order
one when $V_0\ne0$ and at most two when $V_0=0$.
For $m>3$ we prove the same bounds for the tame isometry--field group.
Take a generator of the tame field subgroup. Its exponent on $C_m$
has order prime to three in $(\mathbb Z/m\mathbb Z)^\times$, so it is
$1$ or $-1$. The
field-invariant extension of $\lambda=\theta\otimes\psi$ to the
full-isometry pair normalizer extends $\theta$ trivially on the
signed-permutation complement.

The field fixes its permutation
matrices and the trivial or quadratic character on each moving torus.
For $\dim V_0>2$ the residual character $\psi$ is $1$-cuspidal, hence
Harish-Chandra cuspidal, since $q\equiv1\bmod3$ in this branch.
Its parameter is central if only one sign occurs. With two signs
the only connected central tori of the connected centralizer come
from two-dimensional sign spaces. A product of one improper
isometry on each sign lies in the full centralizer and inverts
every such torus, so the parameter is quasi-isolated even in the
presence of a sign plane.

Therefore $\psi$ has a field-invariant
extension to $\operatorname O(V_0)$ by Schaeffer
Fry--Taylor, Theorems~10.6, 10.8 and Lemma~11.4~\cite{ref-270fde52}.
In the twisted case of \textup{Lemma~\ref{clt:vector-field}} the last plane
belongs to $V_0$. A split residual plane does not occur, since its
rotation group $C_{q-1}$ has order divisible by three, whereas
$\psi$ has defect zero. Thus if $V_0$ is a plane, then it is this
anisotropic plane. Its rotation character $\psi$ has order at most
two and extends with value one on the last-plane interchange, which
the entry field map fixes.

The
construction in Schaeffer Fry--Taylor,
Lemmas~11.2 and~11.4 and the proof of Lemma~11.4~\cite{ref-270fde52},
taken in the split matrix model of \textup{Lemma~\ref{clt:vector-field}},
extends $\eta$ on the pair normalizer. In this model the tame field
generator acts on matrix entries and fixes the permutation lifts of
$U$, so it centralizes $P$ for exponent $1$.
For exponent $-1$, compose it with the simultaneous interchange
of the two isotropic lines on all moving planes. This isometry
inverts $T$, centralizes $U$ and preserves $\lambda$.

When $V_0\ne0$, an improper involution on $V_0$ centralizes $P$
and corrects the determinant when needed. Take the interchange on
the last residual plane in the same matrix model. In twisted type
this is the defining last-plane interchange and is rational.
These involutions have prime-field entries and disjoint supports,
so they commute with one another and with the tame field generator.
The corrected representative has order prime to three. When
$V_0=0$, only the determinant class remains modulo proper
isometries, which act inner.

For a representative centralizing $P$
and stabilizing the pair, the lower and upper maximal-pair
automizers agree in its cyclic extension. The invariant extension
makes the canonical-character pairing trivial. Both factors in the
effective index are one by Murai, Lemma~3.12 and
Theorem~3.13~\cite{ref-a45fdb0f}. A similitude adds at
most a factor two, its multiplier modulo squares.

For $q\equiv-1\bmod 3$ the degree $f$ is odd. We show that the odd tame
field subgroup acts inner on $b$. Consider the toral subpair
on the characteristic subgroup $T$. By the marked relative Weyl
calculation in \S\ref{clt:regular-jordan}, the automizer of $c$ on $T[3]$
is, up to conjugacy, the product of the signed stabilizers of the
corresponding connected factors.

Let $Z_0$ be the $3'$-part of the rational scalar torus on the regular
side. Adjoining $Z_0$ to $N$ in the central character of $c$ preserves
the toral automizer. The cokernel of the scalar isogeny on rational
points is a $2$-group, so $R/(NZ_0)$ is an abelian $2$-group.
Choose a series from $NZ_0$ to $R$ with steps $M\lhd H$ of index two.
Start with the toral subpair of $c$ and at each step down choose a block
$e_T$ of $C_M(T)$ covered by the current block $\widehat e_T$ of $C_H(T)$.

Each such $(T,e_T)$ is a Brauer pair of a block of $M$ covered by the
current block of $H$. Indeed applying
$\operatorname{Br}_T$ to the sum of the conjugates of a covered $M$-block
gives its orbit sum of Brauer images. This sum acts as the identity on
$\widehat e_T$, so $e_T$ belongs to the image of one of those conjugates.
Each resulting defect group is isomorphic to $P$ and contains $T$ with
index three. An element outside the base $C_m^a$ centralizes only
$m^{a-2}$ elements of that base, so an abelian subgroup not contained in
the base has order at most $3m^{a-2}<m^a$.

Thus $T$ is the unique
abelian subgroup of this index at each step.

The centralizer index $[C_H(T):C_M(T)]$ is at most two. The blocks covered
by $\widehat e_T$ are conjugate in $C_H(T)$, and the characters of the
centralizer quotient act transitively on the blocks over the orbit of
$e_T$ by the twist argument above. Thus $\widehat e_T$ covers at most
two blocks and at most two blocks cover $e_T$. The stabilizer
$N_M(T,e_T,\widehat e_T)$ therefore has index at most two in $N_M(T,e_T)$.
The inclusions
$N_M(T,e_T,\widehat e_T)\le N_H(T,e_T,\widehat e_T)\le N_H(T,\widehat e_T)$
also have indices at most two.

The same index bounds hold in $\operatorname{Aut}(T[3])$. A subgroup
of index at most two contains every element of odd order. Thus the odd-order
elements in both toral automizer images lie in the common image of
$N_M(T,e_T,\widehat e_T)$, and the subgroups they generate agree. At the
bottom the block restricts
to an $R$-conjugate of $b$. Transporting its subpair to $b$ shows that
the odd-order elements for $b$ and $c$ generate conjugate subgroups on
$T[3]$.

In the connected product the toral automizer on the $w$ coordinates is
$W(B_w)$ or $W(D_w)$ by
the signed marks in \S\ref{clt:scope}. Permutation parity and the
product of the signs are both trivial on elements of odd order.
Conversely the $3$-cycles generate $\mathfrak A_w$. Conjugating a
$3$-cycle by a change of two signs on its support and multiplying by
the inverse cycle gives a change of two signs. Every pair of coordinates
occurs in this way, and these changes generate the even signs.

The small
factor has a toral automizer of
$2$-power order. Thus in product coordinates the elements of odd order
in the image on $T[3]$ of the toral automizer of $b$ generate
\[
  J=(C_2^{w-1}\rtimes\mathfrak A_w)\times1 .
\]
It acts irreducibly on the $w$ coordinates and trivially on the
$u$ remaining coordinates. These two summands are respectively
$[T[3],J]$ and $C_{T[3]}(J)$. For $w=3,5$ the $2$-core of
the nontrivial factor of $J$ is the even signs; their distinct
weights force a toral normalizer to permute the $w$ axes.

The
normalizer of $U$ in the signed permutation group modulo $U$
is a $2$-group at these weights. For $w=4$, on the big summand
the Jordan form of a generator of $U$ is $(3,1)$; its centralizer
modulo its normal $3$-subgroup is
$\operatorname{GL}_1(3)\times\operatorname{GL}_1(3)$, and its
normalizer adds at most an involution. On the other summand
$\operatorname{GL}_u(3)$ has no odd prime divisor except three
for $u\le2$. The kernel of the action of $\operatorname{Out}(P)$
on $T[3]$ modulo $U$ is a $3$-group (reduction on $T$ has
three-kernel and fixing $T$ leaves only derivations into $T$).

Consequently both the lower and upper maximal-pair outer
automizers for the odd tame cyclic extension are $2$-groups.
The translation in Murai's cyclic formula is a linear character
of the lower automizer. Thus both factors of the effective index
are powers of two; the odd tame field subgroup acts inner. The
remaining diagram--diagonal automorphisms are represented by
linear similitudes. Modulo proper isometries, which act inner on
$b$, and scalars, their order is at most four, by the multiplier
modulo squares and the determinant in the isometry group.

When $q\equiv-1\bmod3$ and $V_0\ne0$, the determinant graph
also acts inner. To see this without any field-equivariant extension
claim for a nonsplit Levi, write the ordinary Jordan parameter of
$\psi$ as $s_0$, with the residual eigenvalues among $1,-1$.
The connected factors of its centralizer are the special orthogonal
groups on the positive-dimensional sign spaces $V_{0,+},V_{0,-}$.
Every constituent of the Jordan character there is a tensor of
defect-zero unipotent characters: the Jordan degree formula preserves
three-defect, and the component index is at most two.

Each positive
rank label is invariant under the full isometry group. Indeed its
block has weight zero because its unipotent character has defect
zero. As $q$ has order two modulo three, its symbol equals its
$1$-cocore by Malle--Robinson, proof of
Theorem~6.7~\cite{ref-32198776}. Equal rows in a
$1$-cocore are initial segments, giving rank zero.
The vector graph interchanges only the
degenerate labels. In dimension two the unipotent character is
trivial. Each label thus extends across its own cyclic isometry
quotient.

Their tensor extends to the product of the full isometry
groups. On the determinant-one subgroup of that product every
Jordan character above this tensor is one such restriction times
a quotient linear character, and the latter also extends (use the
determinant on one factor). Hence the Jordan character is invariant
under an improper isometry centralizing $s_0$. The graph-equivariant
Jordan decomposition of
Schaeffer Fry--Taylor,
Theorem D(i)~\cite{ref-270fde52} implies that $\psi$ is invariant under the residual
vector graph.

To choose the dual graph one may use a symmetry in
a nonsingular vector of a sign space; both square classes of
norms are represented by every nonzero even-dimensional sign space.
All improper isometries give the same action on characters of the
rational special orthogonal group. Consequently $\psi$ extends to
$\operatorname O(V_0)$. For a two-dimensional residual space its
linear character has order at most two and extends directly.

Take an improper symmetry $r$ on $V_0$, acting identically
on the moving planes. It centralizes $P$. Extend $\theta$
trivially over the marked signed permutations, using the usual
order-two inverter on every $A$ (on an anisotropic plane this is
the quadratic field conjugation). Tensor this extension with the
extension of $\psi$. The resulting representation restricts
to the canonical character on $PC_Y(P)$, trivial on the
permutation lifts, and contains all maximal-pair normalizers in
$\langle Y,r\rangle$: preservation of $T$, followed by the orbit
mark test above, puts their moving part in the marked monomial
group and their residual part in $\operatorname O(V_0)$.

In the cyclic extension by $r$ the upper and lower maximal-pair
automizers agree, and this representation provides an invariant
extension on the upper pair centralizer. Both indices in
Murai, Lemma 3.12 and Theorem 3.13~\cite{ref-a45fdb0f} are one.
Thus $r$ acts inner on $d$ and on $b$. This is independent of
the preceding odd-field calculation. We have proved, for either
congruence of $q$,
\[
 |\Gamma|\le 2\;(V_0\ne0),\;
 |\Gamma|\le 4\;(V_0=0).
\]
In the first case the block of the big factor has at most $m^w$
characters. In natural rank at least four this follows from
\textup{Proposition~\ref{clt:even-coefficient}} and \textup{Lemma~\ref{clt:spin-count}}.

In natural rank three we have $w=3$ with empty core, and the
connected count in \S\ref{clt:six} is
$(m^3+18m^2+75m+42)/24<m^3$. The small factor has abelian defect
of rank at most two, so its block has at most $m^u$ characters by
Ardito--Sambale, Theorem~17~\cite{ref-a9ab98e4}. This gives
$k(B)\le2h\le2m^a<|P|$.
In the second case the big factor has empty core, with upper
coefficient $J_m(w)$ in the notation below.

The exchanged lift. Let $\Delta_b$ be the image modulo inner automorphisms of the
diagonal automorphisms stabilising $b$. We shall prove
$|\Gamma/\Delta_b|\le4$ using the characteristic toral base and
its maximal Brauer pair below. For weights $3,4,5$, that
calculation bounds the extra automorphisms of the maximal pair by
two and the exponent of the abelianised lower inertial quotient by
two. It applies for every $m$. The regular group splits off its
scalar Sylow three-subgroup.

The rational points of the exchanged
product on the Jordan side give one special orthogonal factor over
$\mathbb F_{q^2}$. On the actual toral pair the scalar subgroup
is the scalar cocharacter summand. The marked relative Weyl
calculation in \S\ref{clt:regular-jordan} determines the resulting automizer
on the quotient base, and saturation gives the maximal-pair automizer.
The direct-factor check is essential. In $C_{p^2}\times C_p$
the subgroup of order $p$ in the first factor and the entire
second factor are central of the same order.

Their quotients are
$C_p\times C_p$ and $C_{p^2}$, respectively.
For clarity, across a central two-isogeny the unipotent block lies
in the trivial sector of the rational kernel. On the rational image
the quotient is an abelian two-group. Its distinct linear twists of
the unipotent block lie in distinct semisimple $3'$-series.
On the direct sum of these blocks, projection to one component
identifies the algebra fixed by the twists with that block algebra.
This map is an isomorphism of interior algebras for the common
defect group: it sends $x$ in the fixed algebra to $xe$ for
the chosen block idempotent $e$, preserving the units coming from
the defect group.

Thus the source algebras and their fusion systems
agree at this step.
The ordinary character calculation below uses its own Jordan
correspondence on the specified series. In detail the
scalar-removed regular block has return toral
automizer $W=W(B_w)$ or $W(D_w)$, and maximal-pair outer
automizer $E=N_W(U)/U$. For $w=3,5$ the signed axes are
characteristic, using the characteristic even signs for $D_w$
and the full signs for $B_w$ (the quotient $\mathfrak S_w$
has trivial $2$-core).

Thus the upper maximal-pair group embeds
up to a three-kernel in $N_{W(B_w)}(U)/U$, of index at most two
over $E$. For $w=4$ the same index follows from the $(3,1)$
Jordan calculation above, with upper tame bound eight and
$|E|=4$ in the even signed case or eight in the full signed
case. The group $E$ is generated by involutions: use the signs
constant on the three-cycle and on the singleton orbits (even
total parity if required), a cycle inverter, and the possible
interchange of two singleton orbits.

Its abelianization has
exponent two. Murai bounds cyclic cost on the regular algebra
by $2\cdot2$. Let $b'$ be a block of $NZ_0$ covered by $c$ and
covering $b$, where $Z_0$ is the $3'$-part of the rational scalar
torus as above. The Fong--Reynolds correspondent of $c$ on the
inertia group $R_{b'}$ is $c'=b'c$, and
$c'\mathcal ORc'=\mathcal OR_{b'}c'$. Write $I=R_{b'}$.
Since $Z_0$ is central, conjugation preserves its chosen character
and $I=R_b$. Write $\Xi=\widehat{I/NZ_0}$, let $\Lambda$ be the
stabilizer of $c'$ in $\Xi$, and let
$I_0=\bigcap_{\mu\in\Lambda}\ker\mu$.

The sum of the distinct $\Xi$-twists of $c'$ is $b'$. Indeed it is
a nonzero central idempotent below $b'$ and lies in $\mathcal O[NZ_0]$
since $\Xi$ fixes it and separates the cosets of $NZ_0$. Projection
onto $c'$ gives
\begin{equation}\label{clt:twist-component}
 \mathcal O[NZ_0]b'=(\mathcal OI b')^\Xi
 \ \xrightarrow{\ x\mapsto xc'\ }\ (\mathcal OIc')^\Lambda
 =\mathcal OI_0c'.
\end{equation}
The inverse sums the translates over $\Xi/\Lambda$. The last equality
uses $c'\in\mathcal OI_0$ and the scalar action of $\Lambda$ on the
cosets of $I_0$. The other homogeneous components are
$yc'\mathcal OI_0c'$ for $yI_0\in I/I_0$. Each $yc'$ is a unit of
$\mathcal OIc'$.

Projection commutes with conjugation by $I$ and
with any automorphism preserving $\mathcal O[NZ_0]b'$ and $c'$.
Thus $y\in I_0$ acts internally on the lower block, since $yc'$ is
a unit in its image. The argument also holds over $k$.

The exchanged eigenspaces both have dimension $n$. The vector lift
has determinant one, so $n$ is even. In split type the half-spin
central character excludes the vector
graph and the field fixes the diagonal four-group pointwise. In
twisted type the diagonal group has order at most two and the
field--graph group is cyclic. Thus the stabilizer of $b$ in
$\operatorname{Out}(N)$ is abelian. Choose an automorphism of $R$
normalizing $N$ and fixing $b$ whose image modulo the diagonals
generates the cyclic projection defining $\Gamma$.

The scalar
character and its image agree on $Z_0\cap N$. Their quotient extends
from $NZ_0/N$ to the abelian group $R/N$. Composing with this twist
therefore fixes $b'$.
The blocks of $R$ over $b'$ form one orbit under the characters of
$R/NZ_0$. Indeed the sum of a twist orbit lies in $\mathcal O[NZ_0]$
and equals the sum of the $R$-conjugates of $b'$ by primitivity
among the $R$-invariant central idempotents. Compose with a second
twist to fix $c$.

The composite fixes $c'=b'c$, and its group
automorphism preserves $I=R_b$. Both twists are trivial on $N$.
The prime-to-three part $\alpha$ of the composite has the same tame
cyclic projection. Its complementary three-part has trivial
projection. Its outer class on $N$ has three-power order and lies
in the diagonal $2$-group. Hence that part acts internally on
$\mathcal ONb$.

Write $\alpha(g)=\omega(g)\sigma(g)$ for $g\in R$, with $\sigma$
a group automorphism and $\omega$ a linear character trivial on $N$.
Take the central $3'$-group $C=\omega(R)$ of scalars. The group
automorphism $(g,z)\mapsto(\sigma(g),\omega(g)z)$ of $R\times C$
has the same order as $\alpha$ by linear independence of the group
basis of $\mathcal OR$. Write $\varepsilon(z)=z$ and let $G$ be the extension
of $R\times C$ by the cyclic group generated by this lift. In the
$\varepsilon$-sector the lift acts on the block $c\otimes e_\varepsilon$
as $\alpha$ acts on $\mathcal ORc$.

Its defect group is $P\times1$,
and its lower toral and maximal-pair automizers are $W$ and $E$.
Conjugacy of maximal pairs for this invariant block gives $g_0\in R$
such that the lift followed by conjugation by $g_0$ fixes the chosen
pair. On $PC_R(P)\times C$ this representative sends $(g,z)$ to
$(g_0\sigma(g)g_0^{-1},\omega(g)z)$ and stabilizes the canonical
character of the chosen pair, the product of the canonical character
on $PC_R(P)$ and $\varepsilon$ on $C$.

Restriction of outer automorphisms of $P$ to $T[3]$, modulo $U$,
has three-group kernel for every $m$. Thus the toral normalizer
and weight-four calculations above bound the index of $E$ in the
upper maximal-pair automizer by two. By
\textup{Proposition~\ref{lv:ramification}} the second factor in the effective
index embeds in $\operatorname{Hom}(E/[E,E],k^\times)$, using
reduction of roots of unity of order prime to three. It is cyclic
as a subgroup of the effective image of $G/(R\times C)$. Since
$E/[E,E]$ has exponent two, this factor also has order at most two.

Hence $\alpha^4$ is inner on $\mathcal ORc$. Conjugation embeds
$I/NZ_0$ equivariantly in the diagonal part of the abelian
stabilizer of $b$. Thus $\alpha$ commutes with $\Lambda$. If a power
of $\alpha$ is implemented by a unit on $\mathcal ORc$, then that
unit commutes with $c'$ since the power fixes $c'$. Its product
with $c'$ implements the power on $c'\mathcal ORc'=\mathcal OIc'$.
For any power inner on this corner let $v$ be an implementing unit.
For $\mu\in\Lambda$ the unit $\mu(v)v^{-1}$ is central.

Its residue
in the local centre defines a character of $\Lambda$. Since
$3\nmid|\Lambda|$, that character lifts to a character $\nu$ over
$\mathcal O$. The eigenprojection
$|\Lambda|^{-1}\sum_{\mu\in\Lambda}\nu(\mu)^{-1}\mu(v)$
is $v$ times a central unit of residue one. It implements the same
power and is $yc'$ times a unit of $\mathcal OI_0c'$ for some $y\in I$.
Under \eqref{clt:twist-component} the power acts on
$\mathcal O[NZ_0]b'$ by conjugation by $y$ up to an inner
automorphism. The scalar-character isomorphism
$\mathcal ONb\to\mathcal O[NZ_0]b'$ commutes with $\alpha$ and $I$.

The image of $\alpha$ generates $\Gamma/\Delta_b$, and its fourth
power belongs to $\Delta_b$. Thus $|\Gamma/\Delta_b|\le4$ and
$|\Delta_b|\le|I/NZ_0|\le4$, giving $|\Gamma|\le16$.

Coefficients and completion. Write $\mathcal P(x)=\prod_{j\ge1}(1-x^j)^{-1}$ and define
\[
 H_m(x)=\mathcal P(x)^{(m+3)/2}
             \prod_{i\ge1}\mathcal P(x^{3^i})^{m/3},\;
 F_m(x)=H_m(x)\mathcal P(x^2)/\mathcal P(x)^2.
\]
For positive weights denote the respective coefficients by $H_m(w)$ and $F_m(w)$. Put
\[ J_m(w)=(H_m(w)+3F_m(w))/2,\; B_m(w)=\max\{H_m(w),J_m(w)\}. \] The small
factor costs at most $m^u$, also when $u=0$ (a single
defect-zero character). \textup{Proposition~\ref{clt:even-coefficient}} gives
the bound $B_m(w)$ and the empty-core bound $J_m(w)$ in natural rank
at least four. In the matched rank-three factor, the connected count
in \S\ref{clt:six} is $(m^3+18m^2+75m+42)/24=J_m(3)$.
Truncating the displayed products at degree five gives
\[
\begin{array}{c|rrr|rrr}
 m&H_m(3)&H_m(4)&H_m(5)& J_m(3)&J_m(4)&J_m(5)\\ \hline
 3&23&54&117&19&42&81\\
 9&101&333&999&121&366&1017\\
 27&929&5355&27108&1453&7926&38196
\end{array}
\]
For $m=9$, $16B_m(w)<3m^w$ for all three weights.

For
$m\ge27$, use $B_m(w)\le2H_m(w)$ and the coefficientwise decrease
of $H_m(w)/m^w$. The same strict inequalities follow by checking
$32H_{27}(w)<3\cdot27^w$. The decrease follows by writing each normalized
coefficient of a single Euler factor of $\mathcal P(x)^{(m+3)/2}$ or
$\mathcal P(x^{3^i})^{m/3}$ as a product of $(c(m)+j)/m$
divided by a factorial,
where $c(m)=(m+3)/2$ or $m/3$, and assigning unused powers of
$1/m$ from the part sizes. This settles all $m\ge9$.

For the rational empty-residual case at $m=3$, the three values
$4J_3(w)=76,168,324$ are strictly smaller than $3^{w+1}$.

For the exchanged case at $m=3,w=3$ the defect order is 81,
so the theorem of
Ardito--Sambale
on three-blocks of defect at most four~\cite{ref-a9ab98e4} applies directly to the
actual block. At $m=3,w=4,5$ with $f$ odd the odd tame
field acts inner by the same odd-generated toral calculation on
the single big summand. The half-spin central-character argument
in split type, or the diagonal bound two in twisted type, then
gives $|\Gamma|\le4$; $4H_3(w)=216,468<3^{w+1}$.
For $m=3,\ w=4,5$ and $f$ even, the block $B$ satisfies
the hypotheses of \textup{Proposition~\ref{clt:even-exchange}}.
That proposition gives $k(B)<3^{w+1}=|P|$.
This completes the proof.
\end{proof}

\subsubsection{Both rational orthogonal signs of weight at least three}
\label{clt:two-large}

Let the rational vector lift of the semisimple parameter have the
two eigenvalues $1,-1$. Suppose that their weights $w_+,w_-$
are both at least three, in type $D_n^\delta(q)$, with $q=\ell^f$
odd and prime to three. This forces $n\ge w_++w_-\ge6$, and covers
both orthogonal types without a rank-four diagram exception. For an
individual covering block in a central $3'$-extension with outer
index prime to three, we obtain
\[
 k(B)\le 8m^{w_++w_-}<m^{w_++w_-}(w_+!)_3(w_-!)_3=|P|,
 \; m=(q^2-1)_3.
\]
Neither equality of the two weights nor equality of the two sign-space
ranks requires a separate numerical estimate.

The rational vector lift annihilates the spin-to-vector kernel under
the central-character pairing. The block on the perfect cover thus
identifies, in its central sector, with a block $b$ of
$X=\Omega(V)$. Choose a covering block $d$ of $Y=\mathrm{SO}(V)$
and let $\xi$ be the nontrivial character of $Y/X$. Work over a
complete splitting valuation ring $\mathcal O$ of residue
characteristic three. Effective orders below are orders modulo inner
automorphisms of the indicated block order. The local ramification
description agrees with this definition by
Murai, Lemma~2.1 and Theorem~3.13~\cite{ref-a45fdb0f}.

\phantomsection The ordered marks on the vector block. In the good-prime vector toral construction the moving planes have
rotation group $A=C_{q-1}$ or $C_{q+1}$, according as
$q\equiv1$ or $-1\pmod3$. Write $a=w_++w_-$, take
$U_i\in\operatorname{Syl}_3(\mathfrak S_{w_i})$ on the coordinates
of sign $i$, and put
\[
 T=(A^a)_3,\; U=U_+\times U_-,\; P=T\rtimes U,
 \; C_Y(P)=(A^a)^U\times\mathrm{SO}(V_0).
\]
Here $V_0$ is the perpendicular to the moving planes. The toral
pair character is $\theta\otimes\psi$, with trivial or quadratic
coordinate labels on the two sets, and a defect-zero residual
character.

Its canonical character on $PC_Y(P)$ kills $P$ and
restricts to $\eta=\theta|_{(A^a)^U}\otimes\psi$ on the centralizer.
Indeed the Brauer map for $U$ restricts the torus idempotent on the
$3'$-part to its fixed torus, whose order agrees modulo three by
orbit counting. The residual idempotent is fixed term by term.
The identification of this toral pair and its defect also follows from
Enguehard,
Propositions~2.1.4--2.1.7 and 4.1.1--4.1.2~\cite{ref-96b07456}.

The base $T$ is characteristic. In fact, for an abelian subgroup
with nontrivial permutation image $J$, let $h_C$ be its orbit
lengths. On each orbit the induced transitive abelian group is regular.
Thus $|J|\le\prod_C h_C$, whereas
$[T:C_T(J)]=\prod_C m^{h_C-1}>\prod_C h_C$. This makes the
subgroup smaller than $T$. The distinct inverse-character pairs of
$T$ on the geometric vector module recover each moving rational
plane, and its fixed space recovers $V_0$.

A semilinear similitude
normalizing the maximal pair permutes the planes and normalizes their
induced permutation group $U$. On the subgroup of rotations
supported on one $U$-orbit and centralizing $P$, the scalar
character of $\eta$ is the coordinate label to the orbit length.
This length is odd, so it distinguishes the trivial and quadratic
labels. Such a transporter must preserve the two marked sets
separately, regardless of their sizes. This statement concerns the
chosen block $d$; twisting by $\xi$ reverses the labels.

We allow
the downstairs stabilizer to take $d$ to $d^\xi$.

\phantomsection Nonsplit matched planes. Assume $q\equiv-1\pmod3$, so $f$ is odd. Let $G$ extend $Y$
by any group of stabilizing semilinear similitudes whose outer image
has $3'$-order. One may use an external group of automorphisms to
discard ineffective scalar maps. The lower and upper pair automizers
$E,E'$ in $\operatorname{Out}(P)$ are $3'$-groups: the lower
one is inertial and $E'/E$ is a quotient of the outer group.
On $T[3]$ the geometric action is signed monomial. By the ordered
marks its permutation part belongs to
$N_{\mathfrak S_{w_+}}(U_+)\times N_{\mathfrak S_{w_-}}(U_-)$.

For every $w$, $N_{\mathfrak S_w}(U_w)/U_w$ is a $2$-group.
To see this first take the standard transitive Sylow group on $3^j$
points. Its triple blocks are the supports of its individual
three-cycles. An element of this Sylow three-group that moves a
triple moves at least nine points.
The normalizer preserves the triple blocks and induces a normalizing
permutation on $3^{j-1}$ blocks. In the kernel of the block action
the independent triple rotations belong to the Sylow group and the
remaining permutations lie in a product of groups of order two.

Induction proves the assertion. For arbitrary $w$, its ternary digits
give at most two orbits of each size $3^j$. Interchanges of equal
orbits only contribute powers of two.

The kernel on passing from $\operatorname{Out}(P)$ to its action on
$T[3]$ modulo $U$ is a $3$-group. After correction by an inner
automorphism, a kernel element is trivial on $T[3]$, so its action
on $T$ belongs to the congruence $3$-kernel. An automorphism
fixing $T$ pointwise fixes $P/T$ by the faithful permutation action;
the residual kernel embeds in the group of derivations into $T$.
Consequently $E,E'$ are $2$-groups. By
Malle--Navarro--Sp\"ath, Theorem~4.2(a)~\cite{ref-915c839c}, the effective quotient
maps onto $E'/E$ with kernel embedding in
$\operatorname{Hom}(E,\mathbb C^\times)$: the kernel is represented by
pair-centralizing elements, and their canonical-character commutator
pairing has precisely Dade's inner subgroup as its radical modulo
$Y$.

Thus the effective group is a $2$-group. Modulo scalars and
$Y$, the ambient vector semilinear group has $2$-part at most four.
Indeed its field quotient has odd order dividing $f$, its linear
multiplier modulo squares has order at most two, and an isometry
has only its determinant left. The effective image on $\mathcal OYd$
therefore has order at most four, including mixed outer subgroups.

\phantomsection Split matched planes. If $q\equiv1\pmod3$ the toral pair is an ordinary Harish--Chandra
cuspidal pair with squared semisimple parameter one. By
Schaeffer Fry--Taylor,
Lemmas~11.2, 11.4 and the proof of Lemma~11.4~\cite{ref-270fde52}, the toral label
extends trivially across its signed permutation stabilizer and the
residual cuspidal label has a pinned-field-invariant extension to the
full residual isometry group. For a residual torus of dimension one
use its character of order at most two and give inversion value one.

Their tensor extends the canonical character to the isometry pair
normalizers and then over the cyclic pinned field group. The toral
extension gives value one on $U$; the ordered marks above put the
local normalizers in its domain.

Use a generator $\phi$ of the $3'$-part of the pinned field group,
allowing its order to divide $(2f)_{3'}$ in twisted type. Its
exponent on each moving $C_m$ is $1$ or $-1$. Let $v$
simultaneously interchange the two isotropic lines on all moving planes
and fix $V_0$. It centralizes $U$, as does $\phi$. One of
$\phi,v\phi$ thus centralizes $P$ and preserves the pair. The
canonical-character extension just constructed makes its commutator
pairing trivial, so that this representative acts inner on the block.

It follows that the entire tame isometry--field group has effective
order at most two: proper isometries are inner and $v$ represents
at most the determinant class. Representatives fixing the chosen
standard pair can be used since conjugate pairs yield the same inner
class. Finally the multiplier square class of a semilinear similitude
defines a homomorphism, since field automorphisms fix square classes.
Its kernel modulo scalars is the semilinear isometry group.

Restriction
to the actual stabilizer gives effective order at most four on
$\mathcal OYd$, whether or not the field and similitude parts of a
stabilizing product separately stabilize $d$.

\phantomsection Index-two descent and the individual upper block. The stabilizer of $b$ with tame field projection has effective order
at most eight on $\mathcal OXb$. Indeed if $d\ne d^\xi$, then
$b$ is $Y$-stable, since a moved block has inertia $X$ and a
unique cover fixed by twisting. The nonzero twist-fixed central
idempotent $d+d^\xi$ below $b$ belongs to $\mathcal OX$, hence
equals $b$. Projection of the twist-fixed subalgebra identifies
$\mathcal OXb\simeq\mathcal OYd$ equivariantly for the stabilizer
of $d$. It has index at most two in the stabilizer of $b$.

If $d=d^\xi$ and $b$ is $Y$-stable, then $d\in\mathcal OX$
and $d=b$ by primitivity. For a semilinear stabilizer acting by
$\operatorname{Int}(x)$ on $\mathcal OYd$, its commutation with
$\xi$ makes $z=\xi(x)x^{-1}$ central. In the residue field of
the local center, $z$ has value $\varepsilon\in\{1,-1\}$ because
$\xi(z)z=1$. The homogeneous unit $x+\varepsilon\xi(x)$ implements
the same action, since its ratio to $x$ has nonzero residue two.
Its degree gives at most one additional class modulo inner
automorphisms of $\mathcal OXb$, represented by the other coset
of $Y/X$.

If $b$ is moved by $Y$, Fong--Reynolds yields a
unique cover and $b(\mathcal OYd)b=\mathcal OXb$; an inner
implementer upstairs fixing $b$ restricts to an implementer on this
corner. These three cases charge all possible interchange only once.

For clarity, take the full tame stabilizer of $b$ on the natural
perfect cover, including every stabilizing pure diagonal, and denote
its effective image by $\Gamma$. The scalar-removed regular embedding
in the rational-sign proposition gives
$ |\operatorname{Irr}(b)/\Gamma|\le k(c_+)k(c_-)$, where $c_i$
are the connected natural unipotent blocks. In fact the scalar Sylow
three-group is a direct factor of the regular group and cancels from
the connected Jordan count. To see the orbit coverage directly, the
remaining regular quotient is abelian of $3'$-order.

Its character
group twists transitively on blocks covering the orbit of $b$:
the sum of any orbit of covering idempotents is fixed by every twist,
so lies in the lower group algebra, where the sum of the conjugates
of $b$ is primitive among invariant central idempotents. Induction
puts each lower character below one covering block; twisting moves it
to the selected upper block with the same restriction. One upper
character contains only one orbit of lower constituents.

As in \S\ref{clt:regular-jordan}, the connected-centre ordinary Jordan
count follows from Kessar--Malle, proof of Theorem~2.20~\cite{km-bhz-quasi},
and the comparison of finite defect groups from Cabanes--Enguehard,
Proposition~5.1 and \S5.2~\cite{ce-twisted}.
\textup{Proposition~\ref{clt:even-coefficient}} and \textup{Lemma~\ref{clt:spin-count}}
give $k(c_i)\le m^{w_i}$ when the sign space of $c_i$ has rank at
least four. If it has rank three, then $w_i=3$ since the weight is at
most the rank. The connected count in \S\ref{clt:six} is
$v_4=(m^3+18m^2+75m+42)/24\le m^3$ for $m\ge3$. The actual central $3'$-extension may select
a smaller effective inertia group $K$.

After selection of its
inner-kernel block, the standard tame Clifford bound counts at most
$|K_\chi|$ projective characters per $K$-orbit of lower labels.
In a full $\Gamma$-orbit with point stabilizer $L$ there are at
most $[\Gamma:L]$ such orbits, and each stabilizer has order at most
$|L|$. Therefore each full orbit contributes at most $|\Gamma|\le8$,
including every projective central sector. Finally
$(w_+!)_3(w_-!)_3\ge9$, giving the strict inequality asserted above.

\phantomsection The single exchanged factor at every larger weight. Write $W=B_w$ or $D_w$ for the marked toral group and $U\in\operatorname{Syl}_3(\mathfrak S_w)$. When $w\ge6$ its monomial enclosure on $C_m^w[3]$ is intrinsic. In $D_w$ the even diagonal sign group is its characteristic $2$-core and its common character spaces are the individual coordinate lines. In $B_w$ use its full diagonal sign group, also its $2$-core. Over $\mathbb F_3$ all monomial matrices are signed. On the characteristic base, restriction of a maximal-pair automorphism has three-kernel after dividing by the inner action of $U$: the kernel on $C_m^w$ is a congruence three-group and the remaining derivations from $U$ to the base form a three-group.

Thus the maximal-pair index of a corrected cyclic tame return on the regular block is at most two. The lower automizer $E=N_W(U)/U$ has abelianization of exponent two. Indeed write $w=\sum a_j3^j$; the orbit-constant signs form an elementary abelian group (restricted by total parity in $D_w$), and the permutation normalizer quotient is $\prod_j C_2^j\wr\mathfrak S_{a_j}$, where $a_j\le2$. It has involutory generators lifted by unsigned permutations, so the same holds for the entire quotient.

The second ramification index for a cyclic action is a cyclic subgroup of the character group of $E$ (\textup{Proposition~\ref{lv:ramification}}). Its order is at most two. Descent from the regular block by homogeneous units, as in the proof at the small exchanged weights, contributes at most the stabilizing diagonal order four. Hence $k(B)\le16h$ for the individual upper block.
By \textup{Proposition~\ref{clt:even-coefficient}}, $h/m^w\le H_3(w)/3^w$.
Logarithmic differentiation of the Euler product
$H_3(x)=\prod_{j\ge1}(1-x^j)^{-(3+v_3(j))}$ gives
\[
 wH_3(w)=\sum_{i=1}^w H_3(w-i)\sum_{j\mid i}j(3+v_3(j)).
\]
By \textup{Lemma~\ref{clt:spin-count}}, $H_3(w-i)\le3^{w-i}$.

After dividing
by $3^w$, extend the resulting nonnegative sum to all $i\ge1$.
Summing the geometric series over the positive multiples of each $j$
gives
\[
 wH_3(w)/3^w\le \sum_{j\ge1} j(3+v_3(j))/(3^j-1)<3 .
\]
The first six terms sum to less than $2.957$; the tail is bounded by $(2187/2186)\sum_{j\ge7}j^2/3^j<0.040$. It follows that $16h<48m^w/w\le8m^w$, including all higher weights.
\phantomsection The two covers at a single large rational weight. If the other weight is zero, the dimension of the two nonzero eigenspaces does not change the maximal mark: all moving slots have one colour.

Twist by the spinor norm changes it on every orbit diagonal of $U$ (of odd length), so the block of the special isometry group and its twist are distinct. A field or a similitude preserves their colour multiset and cannot interchange them. Projection identifies the block algebra of the vector image with this one special-isometry block. At $q\equiv1\bmod3$, use the signed-plane normalizer in the preceding split matched-plane argument; in particular the isometry-field group has effective order at most two, and the multiplier adds at most two.

At $q\equiv-1\bmod3$, the field degree is odd. On the matched norm planes it preserves the single colour; the signed monomial analysis at the maximal pair gives a two-group normalizer quotient and a lower inertial quotient with two-primary abelianization. The odd tame field action is therefore inner. In both congruences the component admits at most the eight discrete diagonal and isometry grades before passage to their stabilizer. The scalar-removed ordinary count $h$ is at most $m^w$ by \textup{Proposition~\ref{clt:even-coefficient}} and \textup{Lemma~\ref{clt:spin-count}} (the other connected factor is defect zero).

Thus $k(B)\le8m^w$.

\begin{corollary}\label{clt:even-all}
In the ambient groups of \textup{Proposition~\ref{clt:even-small}},
every individual block with the indicated two geometric sign eigenspaces
satisfies $k(B)\le |P|$, for arbitrary weights.
\end{corollary}
\begin{proof}
\textup{Proposition~\ref{clt:even-small}} covers exchanged weights $3\le w\le5$
and rational weights $0\le u\le2$, $3\le w\le5$.
For exchanged weights $w\ge6$ use the single-factor bound above.
For rational returns with both weights at least three, or with
$u=0$ and $w\ge6$, use the preceding two rational calculations.
Exchanged weight at most two and rational weights both at most two
give abelian defect of rank at most two and four, respectively.
Ardito--Sambale, Theorem~17~\cite{ref-a9ab98e4}, gives
$k(B)\le |P|$ in both cases.

It remains to explain the mixed range $1\le u\le2,\ w\ge6$.
By \textup{Proposition~\ref{clt:even-coefficient}} and \textup{Lemma~\ref{clt:spin-count}},
the natural unipotent block of weight $w$ of the connected Jordan
correspondent has at most $m^w$ characters. The block of weight $u$
has abelian defect group $C_m^u$ of rank $u\le2$, and its ordinary
count is at most $m^u$ by Ardito--Sambale,
Theorem~17~\cite{ref-a9ab98e4}. The scalar-cancelled bound is
therefore $h\le m^{u+w}$. In the split-torus
congruence $q\equiv1\bmod3$, the tame field calculation for split matched planes
and the descent to the lower block in \S\ref{clt:two-large}
give $|\Gamma|\le8$ regardless of weights.

At $q\equiv-1\bmod3$
the odd-generated toral group of the preceding proof is still
$(C_2^{w-1}\rtimes\mathfrak A_w)\times1$. The nontrivial summand
is characterized by its commutator with this group, the small one
by its fixed points. As $w\ge6$, its characteristic $2$-core
is the even sign group and its weight spaces are the separate
coordinate lines; thus the big summand has signed monomial
normalizer. For $U_w\in\operatorname{Syl}_3(\mathfrak S_w)$,
writing $w=\sum a_j3^j$, the normalizer quotient in the full
signed permutation group is
\[
       N_{W(B_w)}(U_w)/U_w
       =\prod_{j:a_j>0} C_2^{\,j+1}\wr\mathfrak S_{a_j},
\]
a $2$-group.

The small linear summand $\operatorname{GL}_u(3)$
has $2$-power tame subgroups as before. The base remains
characteristic: the image of an abelian subgroup on any nontrivial
orbit acts regularly modulo its kernel, while the fixed-base index
$m^{r-1}$ on an orbit of length $r\ge3$ exceeds $r$.
Multiplying over the orbits gives strict loss as soon as the
permutation image is nontrivial. The rest of the odd-field
ramification argument is unchanged and gives $|\Gamma|\le8$
before accounting for any ineffective proper isometries.

Finally
$(w!)_3\ge9$ in the mixed range, so
$k(B)\le8m^{u+w}<m^{u+w}(w!)_3=|P|$.
\end{proof}

\subsubsection{Sign spaces interchanged by Frobenius}

\begin{proposition}\label{clt:even-exchange}
Let $S=\mathrm P\Omega_{2n}^{\delta}(q)$ be simple, where
$q=\ell^f$ is odd, $3\nmid q$, $f$ is even and
$(q^2-1)_3=3$. Let $S\le G\le\operatorname{Aut}(S)$ with
$3\nmid[G:S]$, and let $\widetilde G\to G$ be a central
extension with kernel of order coprime to three. Suppose that the
perfect component in $\widetilde G$ is a quotient of
$\operatorname{Spin}_{2n}^{\delta}(q)$. Let $B$ be a
three-block of $\widetilde G$ with defect group $D_B$, and let
$b$ be a block of the component covered by $B$.
Suppose that the rational adjoint semisimple parameter of $b$
has a lift $t$ to the algebraic special orthogonal group with
eigenvalues $1,-1$ and $F(t)=-t$, where $F$ defines $S$.

The two eigenspaces then have dimension $n=2a$.
Let $\epsilon$ be the type of the quadratic form over
$\mathbb F_{q^2}$ induced by $F^2$ on an eigenspace of $t$, and
let $w$ be the weight of the unipotent block of
$\mathrm{SO}_{2a}^{\epsilon}(q^2)$ corresponding to a regular
block over $b$.
If $4\le w\le8$, then
\[
             k(B)<|D_B|=3^w(w!)_3 .
\]
\end{proposition}

\begin{proof}
Since $F$ interchanges the two eigenspaces of $t$, they have
equal dimension. The multiplicity of $-1$ is even because
$\det(t)=1$. Thus their dimensions are $2a$, and $n=2a\ge8$
since $a\ge w$. Write $Q=q^2$. The condition
$(q^2-1)_3=3$ implies $3\nmid f$ by the lifting-the-exponent
formula.

Work in the central character of the chosen component block.
As in the proof of \textup{Theorem~\ref{forms:thm:udef-orthogonal}},
separate the external central scalar character and inflate the
component to $X=\operatorname{Spin}_{2n}^{\delta}(q)$ across
the kernel of its quotient. We continue to write $b$ for this
block. Inflation on the trivial kernel character and tensoring
with the compatible external scalar character preserve its
ordinary characters and intertwine the stabilising action.
The upper group may be a nonsplit extension.

In split type the
parameter has no rational vector lift, since $F(t)=-t$. Multiplication
by a commuting three-element does not change this, because across a
central kernel of order two it has a unique lift of odd order. By the
dual-torus central-character pairing in Schaeffer Fry--Taylor,
Proposition~2.7~\cite{ref-270fde52}, the vector involution of $X$
acts nontrivially. The vector graph interchanges the two half-spin
characters and fields fix the centre, so no stabilising coset
contains a vector graph component.

In the regular embedding of $X$, let $Z_3$ and $S'$ be the
Sylow three-subgroup and the subgroup of order coprime to three
in the rational scalar torus. Let $H$ be the inverse image of
the subgroup of order coprime to three in the determinant quotient
of the regular group by $X$. The regular group is $Z_3\times H$.
Write $X'=XS'$ and $\Delta=H/X'$, so $|\Delta|\le4$.
Choose a regular block $B_0(Z_3)\otimes c$ covering $b$, and
a block $b'$ of $X'$ under $c$ whose restriction to $X$
contains $b$.

These choices fix the compatible scalar character
on $S'$. By the product and ordinary Jordan correspondences
in the proof of \textup{Proposition~\ref{clt:even-small}}, which precede
its final appeal to the present proposition and do not use the bound
$w\le5$, only the two geometric factors interchanged by $F$
occur besides the scalar factor. Their rational points give the single orthogonal factor
over $Q$ with its induced sign $\epsilon$. If $c_0$ is its
chosen unipotent block of weight $w$, then $h=k(c)=k(c_0)$.

Cancelling the direct scalar factors in the finite defect groups as
in \S\ref{clt:regular-jordan} gives $c$ a defect group isomorphic to
$C_3^w\rtimes U$, with
$U\in\operatorname{Syl}_3(\mathfrak S_w)$. The central quotients
and tame indices preserve its order for $B$. Write
$D=|D_B|=3^w(w!)_3$
and $H_w=H_3(w)$. Let $\Delta_b$ denote the effective image
of all stabilising pure diagonals on the component block. For a group
$K$ acting on a finite set $\mathcal X$, write
$t(K,\mathcal X)=\mathcal T(K,\mathcal X)
=\sum_{x\in\mathcal X/K}k(K_x)$.

For $\mathcal X=\Irr(b)$
we also write $t(K)$. Projective Clifford theory bounds the
individual upper block count by $t(K)$ for its effective inertia group.

We first bound any corrected cyclic tame action on $c$ by $u=2$
in the full signed case and $u=4$ in the even signed case.
The characteristic base $T_0=C_3^w$ has automizer $W=B_w$
or $W=D_w$, and the maximal-pair outer automizer is
$E=N_W(U)/U$, $U\in\operatorname{Syl}_3(\mathfrak S_w)$,
by the marked plane and canonical-character construction. Here a
positive residual $1$-core is nondegenerate and gives the full
signed group, including a possible residual anisotropic plane.

The empty core gives $W=D_w$ and the principal split factor
$\operatorname{SO}_{2w}^+(Q)$. For $w\ge5$ the characteristic
even sign group of $D_w$ is its $2$-core, so its lines are
permuted by the toral normalizer. Since $O_2(\mathfrak S_w)=1$ for $w\ge5$, the full diagonal sign group of
$B_w$ is likewise its $2$-core, and the toral normalizer permutes the same lines. The upper outer automizer at the maximal pair
embeds into $M=N_{B_w}(U)/U$. At $w=4$ in both signed
cases, the $3'$-part of the linear normalizer of $U$ has order
at most eight.

On $T_0=C_3^4$ a generator of $U$ has Jordan blocks
of sizes $3$ and $1$. The centralizer of $U$ in
$\operatorname{GL}(T_0)\cong\operatorname{GL}_4(3)$ acts on the
one-dimensional multiplicity spaces of these two block sizes through
$\mathbb F_3^\times\times\mathbb F_3^\times$, with a three-group as
kernel. The normalizer acts on $U$ through a group of order at most two.
Here $M$ already has order eight, and $|E|=4$ if $W=D_4$, while $E=M$ if $W=B_4$. Thus in all
cases the additional maximal-pair index is at most $[B_w:W]$.

The abelianization of $E$ has exponent two for $4\le w\le8$.
Indeed write the Sylow action as triples and singletons, at most
two of each. The orbit-constant signs (of even total parity for
$D_w$), together with the independent automorphisms inverting
the three-cycles, give an elementary abelian kernel. Permuting
the triples and the singletons gives an elementary abelian
complement. These groups generate $E$ by involutions.
Murai's cyclic formula now gives the stated $u$.

As in the
spin argument, correcting a field map by linear twists is realized
by a genuine automorphism after adjoining a central $3'$-factor.

Write $T\le\widehat\Delta$ for the stabilizer of $c$ under
linear twists, and $Y=H_{b'}$. The Fong block $c'$ on $Y$
has the same count $h$ and fusion as $c$. Its quotient twist
stabilizer $T'$ satisfies $|T|=[H:Y]|T'|$: restriction of
linear characters is surjective, and induction commutes with
these twists. Thus $|T'|\le4$ and $|T'|\le2$ if $Y\ne H$.
Let $Y_0=\bigcap_{\mu\in T'}\ker\mu$. Apply
\eqref{clt:twist-component} over $k$ to $X'\lhd Y$ with block
$c'=b'c$. Multiplication by $c'$ maps $kX'b'$ isomorphically
onto $kY_0c'$ and commutes with conjugation by $Y$.

Each stabilizing pure
diagonal is induced by $Y$, since conjugation by $H$ fixes the character
on $S'$ and hence $H_b=H_{b'}$. For $g\in Y_0$ the unit $gc'$
implements its action on the image. Thus $\Delta_b$ is a quotient
of $Y/Y_0$, whose character group is $T'$. Let $A$ be the
effective coordinate outer group on $kX'b'$. For even rank
split type it is abelian. In the twisted case the diagonal quotient
is of order two and the field--graph group is cyclic of order $2f$,
so it is abelian there also.

A generator of the cyclic projection of
the stabilizer of $b$ can be composed with a diagonal representative to fix
$b$. A character of $H/X$ compensates its action on the scalar
character of $S'$. In split type the exponent of this character is computed in the
derivation of \hyperref[fmt:field-norm]{the norm identity} below. In general the required scalar quotient character exists
because the two scalar characters agree on $S'\cap X$, so their
quotient extends from $S'X/X$ to the finite abelian group $H/X$.

The resulting automorphism preserves $b'$ and therefore $Y$.
The covering blocks of $b'$ on $Y$ form one orbit under
$\widehat{Y/X'}$, so a further twist fixes $c'$. It extends
to a character of $H/X'$ because this quotient is abelian.
Twisting commutes with Fong induction, hence the composite fixes
$c$ as well. In split type the diagonal representative can be
taken in the Sylow two-subgroup of the split regular torus, which
the field automorphism normalizes.

In the cyclic tame argument one
may take the part of order coprime to three of a lift of the
generator. Indeed the cyclic projection has order dividing $2f$,
which is prime to three since $3\nmid f$. Each power of the lift
with trivial cyclic projection is a conjugation by an element of
$H$ composed with a twist by a character of $H/X$. Modulo
conjugation by elements of the component, these automorphisms lie in
a homomorphic image of $\Delta\times\widehat{H/X}$, whose order is
prime to three.

Thus the three-part of the lift acts by inner
automorphisms on the component algebra.
Write $\alpha$ for the composite fixing $b'$ and $c$. Its three-part
has trivial cyclic projection and acts on $kHc$ by conjugation
in $H$ followed by a twist fixing $c$. Its outer image has
three-power order and equals the outer image of a twist of order
prime to three. Hence the three-part acts internally on $kHc$.
Thus the effective order $u_\alpha$ of $\alpha$ on $kHc$ is that of its
part of order prime to three.

The cyclic bound gives $u_\alpha\le u$.
Conjugation embeds $Y/X'$ equivariantly in the diagonal outer
automorphisms of $X$, since $C_H(X)=S'\le X'$. The split field
fixes the diagonal four-group pointwise and no graph part occurs
there. In twisted type the diagonal group has order at most two.
The geometric part of $\alpha$ thus fixes $Y/X'$, and its linear
twists commute with $T'$. Hence $\alpha$ commutes with $T'$.
Since $\alpha$ fixes
$c'=b'c$, a unit implementing $\alpha^{u_\alpha}$ restricts to a unit in
$c'kHc'=kYc'$ by multiplication by $c'$.

The corner equality
follows from $b'\,{}^gb'=0$ for $g\in H\setminus Y$.
As $\alpha$ commutes with $T'$ and $3\nmid |T'|$, apply the
eigenprojection after \eqref{clt:twist-component} with $T'$ in place
of $\Lambda$ to this implementing unit of $kYc'$. The resulting
homogeneous unit implements the same power. It is $gc'$ times a unit
of $kY_0c'$ for some $g\in Y$. Thus $\alpha^{u_\alpha}$ acts on
$kX'b'$ by conjugation by $g$ up to an inner automorphism. The same
holds for every power inner on the corner.

The image of $\alpha$ generates $A/\Delta_b$ because the correcting
twists are trivial on $X$. We obtain
\[
          |A/\Delta_b|\le u,\; |\Delta_b|\le |T'|.
\]
We may include every stabilizing pure diagonal in $A$ and test each
subgroup of this enlarged abelian group.

Let $d=|Y/X'|$ and $e=|\Delta_b|$. Then $e\le|T'|$.
Tensoring with the chosen scalar character gives a bijection from
$\Irr(b)$ to $\Irr(b')$ which commutes with the diagonal action.
Restriction from the regular group to $X$ is multiplicity-free by a
theorem of Lusztig, recalled in Schaeffer Fry--Taylor--Vinroot,
\S3~\cite{ref-a34a387e}. Every irreducible character of a group
between $X'$ and $Y$ occurs in a restriction from the regular group.
Since $S'$ is central in the regular group, every irreducible
character of $X'$ restricts irreducibly to $X$.

A repeated
constituent on $X'$ would therefore give a repeated constituent
on $X$. Thus restriction to $X'$ from any group between $X'$ and
$Y$ is multiplicity-free.
Fix a $Y/X'$-orbit of lower characters with stabilizer of order $l$.
By Clifford theory the lower character extends to its inertia group,
since each irreducible character there above it has restriction
multiplicity one. Hence there are $l$ ordinary characters of $Y$
over this orbit. The quotient twists permute them transitively
because every character of the inertia quotient extends to $Y/X'$.

The quotient twists also permute the covering blocks of $b'$
transitively, as in \S\ref{clt:two-large}.
There are $d/|T'|$ such blocks, so the selected block $c'$ contains
$l|T'|/d$ of these $l$ characters. The kernel of the effective
diagonal action has order $d/e$ and fixes every lower character.
The stabilizer in $\Delta_b$ consequently has order
$le/d\le l|T'|/d$.
Since $\Delta_b$ is abelian and $k(c')=h$, summing over the lower
orbits gives $t(\Delta_b,\Irr(b))\le h$. In particular $\Delta_b$ has at most $h$ orbits.

For $\mathcal X=\Irr(b)$ and any $K\le A$, let $J=K\cap\Delta_b$.
We shall use both elementary orbit refinements
\begin{equation}\label{fmt:orbit-refinements}
 t(K,\mathcal X)\le[K:J]t(J,\mathcal X),\;
 t(J,\mathcal X)\le[\Delta_b:J]t(\Delta_b,\mathcal X).
\end{equation}
All groups in \hyperref[fmt:orbit-refinements]{the orbit comparison} are subgroups of the abelian group $A$.
For the first inequality compare each stabilizer in $K$ with its
intersection with $J$. For the second, each $\Delta_b$-orbit
has at most $[\Delta_b:J]$ orbits under $J$, and its stabilizer
in $J$ is a subgroup of its stabilizer in $\Delta_b$.
If $\theta\in\Irr(b)$, the $A$-orbit of $\theta$ contributes at most
$[A:A_\theta]|A_\theta|=|A|$ to $t(K)$.

There are at most $h$
such orbits, and $|A|\le u|T'|\le16$. For $w=6,7,8$ we have
$h\le H_w$ by \textup{Proposition~\ref{clt:even-coefficient}} with
$m=p=3$, and we obtain
\[
 t(K)\le16h\le16H_w=3920,\ 7776,\ 14976
\]
in the three cases, respectively. These values are less than
$D=6561,19683,59049$, respectively. We may therefore assume
$w=4,5$.

If $W=B_w$, $h=H_w$ and $u=2$. If $|T'|\le2$, we already
have $|A|\le4$ and $4h<D$. The only obstacle is
$T'=T=\widehat\Delta\cong C_2^2$, with $Y=H$. This forces the
split ambient group. If $W=D_w$, the following counts will also
be used for the cases $|T|\le2$ and $Y\ne H$.

The principal even signed counts. Put $\mathcal P(x)=\prod_{j\ge1}(1-x^j)^{-1}$ and
$R(x)=\prod_{i\ge0}\mathcal P(x^{3^i})$.
For $Q\equiv1\bmod3$ and $(Q-1)_3=3$, the connected count in the
proof of \textup{Proposition~\ref{clt:even-coefficient}} gives for the
principal split factor
\[
 h=[x^w]\tfrac12(\mathcal P(x)^2+3\mathcal P(x^2))R(x)
       =42,\ 81\; (w=4,5).
\]
Indeed with positive residual rank $j$ the number of principal-series
unipotents is $k(D_j)=(k(2,j)+3[x^j]\mathcal P(x^2))/2$,
by splitting invariant bipartitions; at $j=1$ this gives one.
The nonidentity three-primary orbits contribute $R(x)$, with a
single reciprocal orbit pair at degrees $1,3,9,\ldots$.

At
$j=0$ each full-orthogonal class splits into two special-orthogonal
classes (all primary factors are linear and the full centralizer
is proper), accounting for the constant term two in this formula.
For every class, including both special classes when the full class
splits, the connected principal block contains precisely the indicated
labels. Its cuspidal pair consists
of a split maximal torus with trivial character. At each nonidentity
primary factor, a general linear group over an extension of
$\mathbb F_Q$, every unipotent partition is in the split principal
series.

The fixed space of the three-element parameter contributes precisely its split principal
series by Cabanes--Enguehard, Theorem~23.2~\cite{ref-b90d1328}.
In particular the classes with $j=0$ contribute $2[x^w]R(x)$ labels,
where $[x^4]R(x)=6$ and $[x^5]R(x)=9$.

If $\Delta$ has order four and $T=\widehat\Delta$, there exists
a twist $\psi\in T$ which fixes at most $22$ of the $42$
ordinary characters at $w=4$. We detail the ordinary equivariance.
On the first sign space take an $F^2$-rational improper isometry
$r$, for example a symmetry in a nonsingular vector. On the second
take $F(r)$. Their product $y=(r,F(r))$ is rational, proper
on the total vector space, and centralizes the involution $t$, since $y$ preserves both sign spaces.

Its projective image has an $F$-rational lift $\widetilde y$
to the regular dual by Lang's theorem for the connected kernel.
Its commutator with the regular parameter is central in the derived
group and defines a quotient twist $\psi$ of the regular group
trivial on $XS'$ and on the scalar Sylow three-group. This
commutator is nontrivial: the connected regular centralizer projects
to the connected projective centralizer, whereas $y$ is improper
on each sign space. Its action on the returned connected orthogonal
factor is the vector graph represented by $r$, by restriction to
the first space.

The identifications through central two-isogenies
are equivariant: $r$ acts by conjugation on the preimages and on
the quotients, and unipotent pullback is natural.

More explicitly, in a regular group the ordinary Jordan maps satisfy
$J_{zv}(\widehat z\chi)=J_v(\chi)$ for a rational central $z$.
They are transported by rational conjugation of $v$. These are
Digne--Michel, Theorem~7.1(iii), as reproduced in
Srinivasan--Vinroot, Theorem~4.1(3)~\cite{ref-34cc7d02}, and ordinary invariance under
inner conjugation. More directly,
Sp\"ath,
\emph{Extensions of characters in type D and the inductive McKay
condition, II}, Proposition~3.16~\cite{ref-92e97f68} identifies the action of each
rational central commutator twist on the regular series with the
corresponding rational component action on the unipotent labels.

The paragraph defining $\pi^*$ after that proposition gives the
surjection from the rational points of the connected regular
centralizer onto those of the connected projective centralizer.
Write $\widetilde s$ for the regular parameter, the semisimple
$3'$-parameter of the chosen regular block in the regular dual, and let
$v$ be a rational three-element of $C(\widetilde s)$. For this block,
the connected-centre construction
in part~(A) of the proof of Enguehard's Proposition~3.4.2,
equation~(3.4.2.1)~\cite{ref-96b07456}, pairs the stratum at
$\widetilde s v$ with the stratum at $v$ of its unipotent
correspondent.

Paired characters have the same unipotent label in
$C(\widetilde s v)=C_{C(\widetilde s)}(v)$, since $\widetilde s$
and $v$ have coprime orders. The construction uses compatibility
of Jordan decomposition with Lusztig induction, which holds at
three for this classical regular group by Kessar--Malle, proof
of Theorem~2.20, p.~57~\cite{km-bhz-quasi}. On these ordinary labels the Jordan
maps commute with the vector graph by Schaeffer Fry--Taylor--Vinroot,
Theorem~2.1(6)~\cite{ref-a34a387e}.
After the central twist, conjugation by $\widetilde y$ back to the
fixed $3'$-parameter thus acts on its three-element classes by
the improper $r$.

At $v=1$ it acts on unipotent labels by that
same graph. The auxiliary direct scalar three-group is fixed by the
twist, so the same counts hold per scalar-character slice, in
particular on the trivial slice identifying $c$.
At $w=4$ this exchanges $2[x^4]R(x)=12$ characters in pairs
of semisimple strata with no fixed space. In the $v=1$ stratum
it also exchanges the pairs of degenerate principal-series characters
associated to the two bipartitions $(\lambda,\lambda)$ with
$\lambda\vdash2$.

For the latter assertion use the split principal
series correspondence with the type-$D_4$ Iwahori--Hecke algebra:
the vector graph preserves the split Borel and permutes the simple
generators by their diagram permutation. Tits deformation gives
the same permutation as on $\Irr(W(D_4))$; conjugation in $B_4$
interchanges the two restrictions of each invariant bipartition.
Four further labels move on the stratum
with two moving order-three planes and a split residual four-space.

One may represent the same improper component by a symmetry on
that residual space. It interchanges the two rational $A_1$ factors
and exchanges $1\otimes\mathrm{St}$ with $\mathrm{St}\otimes1$
for each of the two unipotent labels on the moving $\mathrm{GL}_2$.
These three strata are disjoint, by the dimension of the fixed
space of the three-element parameter. Thus at least $12+4+4=20$
upper labels move and $|\operatorname{Fix}_{\Irr(c)}(\psi)|\le22$.

The even field-degree relation. In split type write $L$ for the order of the field projection
of the enlarged stabiliser. If $L$ is odd, then
$|A/\Delta_b|$ divides $L$ and is at most four. Since
$3\nmid f$, we have $|A/\Delta_b|=1$, and $t(K)\le4h$.
Suppose $L$ is even. The following calculation takes place on
the simply connected regular cover used at the start of the proof,
before passage to the central quotient defining the component.
Let $N=(q-1)_{3'}$. In split type the scalar torus is the
product of two split one-dimensional tori.

For even rank the proof
of \textup{Lemma~\ref{forms:lem:udef-orthogonal-torus}} gives coordinatewise
squaring for the quotient isogeny, whose kernel is the full
two-torsion. Hence $S'$ and $H/X$ are both products of two cyclic
groups of order $N$, with the same squaring map between them.

Write $\kappa\in(\mathbb Z/N\mathbb Z)^2$ for the exponents of
the character of $S'$ on $b'$. Since the vector involution in $S'\cap X$
acts nontrivially, at least one entry of $\kappa$ is odd.

Choose a generator whose action on torus characters is the
$\ell^j$-power, with $j\mid f$, $L=f/j$, and write
$a_0=\ell^j$. A quotient twist with exponent $r_0$ fixes the
scalar character after composition with this generator precisely
when $2r_0=(1-a_0)\kappa\bmod N$. The solutions are
\[
 r_0=((1-a_0)/2)\kappa+(N/2)v\bmod N,\; v\in\mathbb Z^2 .
\]
Indeed $a_0$ is odd. The sum $1+a_0+\cdots+a_0^{L-1}$
is even, so the term involving $v$ disappears on taking the
$L$-th power. The remaining exponent is
$(1-q)\kappa/2=(N/2)\kappa\bmod N$, since $(q-1)/N$ is odd.

The norm of any diagonal correction lies in $X'$, as the field
fixes the quotient $\Delta$ of exponent two. Thus for the
composite $\alpha$ fixing $c$ we have
\begin{equation}\label{fmt:field-norm}
 \alpha^L=\tau\pmod{\text{inner}},\;
 \tau=(N/2)\kappa\in\widehat{\Delta},\; \tau\ne1 .
\end{equation}
The further twist on $Y/X'$ used to fix $c'$ extends to
$\Delta$ and contributes trivially to this even power. On
$kYc'$ the equation holds with $\tau|_Y$, which may be
trivial. Induction from $Y$ to $H$ commutes with twisting,
so $\tau$ fixes $c$ and belongs to $T$.

Whenever the restricted $\tau$ acts outer on $kYc'$, it fixes
the lower identity algebra pointwise and
\begin{equation}\label{fmt:outer-index}
                     |A/\Delta_b|\le u/2 .
\end{equation}
This follows by dividing the cyclic effective group of $\alpha$
on the upper algebra by its nontrivial element $\alpha^L=\tau$
before restriction modulo diagonals. By \textup{\hyperref[fmt:field-norm]{the norm identity}} the restricted
twist squares to the identity, so its nontrivial outer image has
order two. For $|T'|=2$, let $\mu$ be the nontrivial twist in $T'$.
Suppose $\mu$ is conjugation by a unit $\eta$ of $kYc'$.

Since $\mu$
has order two, $\eta^2$ is a central unit of $kYc'$. The centre of
$kYc'$ is local with algebraically closed residue field of
characteristic three. A square root of the residue of $\eta^2$ lifts
to a central square root, since two is invertible. Dividing $\eta$
by this root gives another unit implementing $\mu$, with $\eta^2=c'$.
Now $\mu$ fixes $\eta$, so $\eta$ belongs to $kY_0c'$. Conjugation
by $\eta$ fixes $kY_0c'$ pointwise, so $\eta$ is central there.
For $g\in Y\setminus Y_0$, $\mu(gc')=-gc'$.

Conjugation by $gc'$
therefore sends $\eta$ to $-\eta$ and exchanges its two central
eigenidempotents $(c'\pm\eta)/2$ in $kY_0c'$. They sum to $c'\ne0$,
so both are nonzero. Under \eqref{clt:twist-component} this would
split $b'$ into two nonzero central idempotents in $kX'$, contrary
to its primitivity in $Z(kX')$. Hence $\mu$ acts outer on $kYc'$.

If $Y=H,\ |T|=4$ and $\tau$ is inner, the same eigenidempotents
split $k(\ker\tau)c$, where $c=b'$ because all four twists
stabilize it. There are exactly two blocks there: the intermediate
group has index two over $X'$, and its quotient twists act
transitively on the blocks over $b'$. The two are conjugate under
$H$, since the other coset exchanges the two eigenidempotents.
Distinct-twist projection at the bottom and Fong--Reynolds at the
top give $k(b)=h$. Also $\ker\tau/X'$ acts inner on $kX'b'$,
hence $|\Delta_b|\le2$.

For $K$ disjoint from $\Delta_b$
we obtain $t(K)\le u h$, and if $K\cap\Delta_b\ne1$,
\hyperref[fmt:orbit-refinements]{the orbit comparison} gives $t(K)\le u h$. Both bounds are at most $4h$.
This settles the remaining full signed case: there $u=2$, so
when $L$ is even \hyperref[fmt:field-norm]{the norm identity} forces $\tau$ to be inner.

The remaining subgroups for $W=D_w$. In the twisted ambient case the returned orthogonal factor is of
minus type and therefore has full signed toral automizer: the
discriminant of the $4a$-dimensional trace form is the norm of
the discriminant of the $2a$-dimensional form over $Q$.
Indeed the determinant of the trace pairing on the two-dimensional
field extension enters to the even power $2a$, and
$N_{\mathbb F_Q/\mathbb F_q}((-1)^a)=1$. Norm preserves the
square-class sign in finite fields.

An empty split $1$-core
therefore cannot occur in twisted ambient type. With diagonal
order at most two and full signed $u=2$ that case was already
settled. We may use \hyperref[fmt:field-norm]{the norm identity} in all remaining cases.

If $T'=1$ the effective group has order at most four. If
$|T|=|T'|=2$, then $Y=H$ and the nontrivial element $\tau$
in \hyperref[fmt:field-norm]{the norm identity} acts outer; \hyperref[fmt:outer-index]{the outer-index bound} again bounds $|A|$ by four.
If $|T|=4,\ |T'|=2$, then $Y\ne H$.
When $\tau|_Y\ne1$, \hyperref[fmt:outer-index]{the outer-index bound} gives the same conclusion. When
$\tau|_Y=1$, first note that at $w=5$ the rough bound
$|A|\le8$ costs at most $8h=648<729$. At $w=4$, any
twist of $c$ trivial on $Y$ fixes every character of $c$
by Fong induction.

Hence the $\psi$ moving at least $20$
upper characters restricts nontrivially to $Y$, fixes $c'$,
and fixes at most $22$ of its ordinary characters. At this
index-two grading Clifford theory gives
$k(b)\le(42+3\cdot22)/2=54$.
For $K\cap\Delta_b=1$ its cost is at most $4k(b)\le216$.
For $K\cap\Delta_b\ne1$, \hyperref[fmt:orbit-refinements]{the orbit comparison} costs at most $4h=168$.

Finally suppose $|T'|=4$, $Y=H$, and $\tau$ is outer.
By \hyperref[fmt:outer-index]{the outer-index bound} we have $|A/\Delta_b|\le2$. If $J=K\cap\Delta_b$
is nontrivial, \hyperref[fmt:orbit-refinements]{the orbit comparison} costs at most $2[\Delta_b:J]h\le4h$.
For $J=1$ we have $|K|\le2$. At weight five the crude
$k(b)\le4h$ gives $t(K)\le648<729$. At weight four,
multiplicity-free restriction in the regular embedding gives
\[
 k(b)=\tfrac14\sum_{\chi\in\Irr(c)} |T_\chi|^2
       \ \le\ h+3|\operatorname{Fix}_{\Irr(c)}(\psi)|\ \le108 .
\]
Indeed a $T$-orbit of upper characters of length $4/|T_\chi|$
restricts to $|T_\chi|$ distinct lower constituents, by Clifford
theory and Frobenius reciprocity. A character moved by $\psi$
has $|T_\chi|\le2$. Thus $t(K)\le216<243=D$ here as well.

This proves $t(K,\Irr(b))<D$ for every subgroup $K$ of the
effective group in the two remaining weights. For the block $B$,
take a primitive summand over the subgroup acting by inner
automorphisms on the algebra of $b$ and then take its inertia.
After the matrix factor is removed, its effective action gives
one of these subgroups $K$. Each orbit of lower characters
contributes at most $k(K_\chi)$ to $k(B)$, since the number of
irreducible characters of a twisted stabiliser algebra is at most
the ordinary class number of $K_\chi$. Thus
$k(B)\le t(K,\Irr(b))<D=|D_B|$ in its given central character.
\end{proof}
\subsubsection{Heights in the exchanged orthogonal return of weights four and five}
\label{clt:exchange-heights}

Consider the exchanged-sign case of \textup{Proposition~\ref{clt:even-exchange}}. The simple component is even orthogonal, the two geometric
sign spaces form one rational orbit, and their single return is a special
orthogonal group over $Q=q^2$, with $(Q-1)_3=3$. Let $B$ be
an individual block on a central $3'$-extension of an almost simple
group of $3'$-outer index. Write $c_0$ for the connected unipotent
block on the return, of weight $w=4$ or $5$.

\phantomsection The height-zero bound depends only on the defect group. For every three-block $B$ of an arbitrary finite group whose defect is
\[
           D=(C_3\wr C_3)\times C_3^s,\; 0\le s\le2,
\]
one has $k_0(B)\le 9\cdot3^s$. In the wreath factor take a
three-cycle multiplied by a generator in one base coordinate. Its
cube is nontrivial diagonal, so it has order nine. Every element
of order nine in the wreath factor has nontrivial permutation part.
Its centralizer meets the three-dimensional base in the diagonal
line and maps onto the top three-group, hence is the cyclic group
of order nine generated by the element.

Thus all elements of order
nine in $D$ have centralizer of the same order $9\cdot3^s$
and are fully centralized in block fusion. For one with trivial
component in $C_3^s$, its subsection has centralizer defect
$C_9\times C_3^s$; the quotient by the displayed cyclic subgroup
has order at most nine. The bound follows directly from
H\'ethelyi--K\"ulshammer--Sambale, \emph{A note on Olsson's
Conjecture}, Proposition~2.5(ii)~\cite{ref-0670e7a4}.
This applies to the actual upper group and its prescribed sector.

For the two weights here the defect has this form with $s=w-3$.

\phantomsection Positive heights on the return. Let $h_+(d)=k(d)-k_0(d)$. Let $C$ be any block of the full isometry group of the return
above $c_0$.
Let $H(\lambda)$ be the product of the hook
lengths of a partition, with $H(\varnothing)=1$.

In a semisimple three-element label the roots of exact order $3^{i+1}$
form two mutually inverse $Q$-orbits of length $3^i$, since
$v_3(Q-1)=1$. Their common multiplicity $m_i$ gives a factor
$\mathrm{GL}_{m_i}(Q^{3^i})$ with unipotent partition $\gamma_i$.
The remaining factor $M$ is the special group on the fixed space.
Write $\alpha,\beta$ for the partitions of the two beta sets of its
unipotent symbol, both empty on the zero space. In the chosen block
\[
       |\gamma_i|=m_i,\; u=|\alpha|+|\beta|,
       \; u+\sum_{i\ge0}3^im_i=w .
\]
Indeed, by Cabanes--Enguehard, Definition~23.1 and
Theorem~23.2~\cite{ref-b90d1328}, the cuspidal pair in the primary
centralizer must have the same derived subgroup and restricted
cuspidal character as the chosen pair, up to rational conjugacy.

For a core of positive derived rank the natural residual summand is
absolutely irreducible with multiplicity one. A centralizing isometry
acts there by a scalar of order at most two, hence a three-element fixes
that summand pointwise. An unmatched anisotropic plane also remains on the fixed space
because all the nonidentity primary spaces are hyperbolic.
On $M$, removing $1$-hooks packs the two beta sets into initial
segments and gives the chosen core. Conversely every such symbol
and every choice of the $\gamma_i$ belong to the block.

All linear unipotent partitions have split toral Harish-Chandra
source, and the fixed-space source
has the same derived subgroup and restricted character as the chosen
pair. This is the reverse inclusion in Theorem~23.2, using the type
$A,D$ descriptions in the proof of Brou\'e--Malle--Michel,
Theorem~3.2~\cite{ref-ca5435fa}.

If $\rho$ has the indicated symbol on $M$, its character defect is
\[
              v_3(|M|/\rho(1))=u+v_3(H(\alpha)H(\beta)).
\]
In the symbol degree for either Witt sign, each same-row difference
$Q^x-Q^y$, $x>y$, has valuation $1+v_3(x-y)$, every cross-row
sum is a unit, and $v_3(Q^{2r}-1)=1+v_3(r)$.
For a beta set $X$ of size $b$ representing $\alpha$, use
\[
 |\alpha|=\sum_{x\in X}x-\binom b2,\;
 H(\alpha)=\frac{\prod_{x\in X}x!}{\prod_{x>y\ {\rm in}\ X}(x-y)} .
\]
The symbol degree in Vinroot, Section~5.1~\cite{ref-ad185ba9}, now
gives the assertion for both rows, including either degenerate
associate. The zero space contributes zero. Likewise the linear
hook formula gives $(1+i)m_i+v_3(H(\gamma_i))$ for the defect on
$\mathrm{GL}_{m_i}(Q^{3^i})$.

Jordan's degree formula cancels the
centralizer index, so the defect of the connected character is
\[
 w-\sum_{i>0}(3^i-1-i)m_i+
 v_3\!\left(H(\alpha)H(\beta)\prod_iH(\gamma_i)\right).
\]
The hook product divides $(u+\sum_i m_i)!$, which divides $w!$.
The block defect exponent is $w+v_3(w!)$. Thus height zero requires
$m_i=0$ for all $i>0$, and for the remaining triple the condition is
\[
         3\nmid \frac{w!}{H(\alpha)H(\beta)H(\gamma_0)}.
\]

By the symbol rank formula, two packed rows of equal length have
rank zero. Thus a nonempty core has unequal packed row lengths. They distinguish the two rows, giving
one connected label for each ordered triple. The
maximal-pair argument below gives two covering blocks and one extension
of each connected character in each block. For empty core the connected
block is principal. When $u=0$ the fixed space vanishes, the full
centralizer consists of proper isometries, and the full semisimple
class splits into two special classes exchanged by the improper coset.

In particular the trivial linear labels on the two special classes of order three with
$m_0=w$ give an irreducible induction fixed by the determinant twist.
This twist permutes the covering blocks transitively, so $C$ is unique.

When the core is empty and $u>0$, choose an improper isometry
supported on the fixed space. The algebraic centralizer of the
semisimple label is connected since there is no nonidentity self-inverse eigenvalue. With the vector form and its dual chosen as in the proof of
\textup{Proposition~\ref{clt:even-coefficient}}, Jordan decomposition commutes
with this isometry by Schaeffer Fry--Taylor--Vinroot,
Theorem~2.1(6)~\cite{ref-a34a387e}. On the fixed space the vector graph
fixes a nondegenerate symbol and interchanges the two degenerate
associates by Vinroot, Section~5.

2~\cite{ref-ad185ba9}. An unequal
row pair therefore contributes two extensions to $C$, an equal pair
one induction, and the two classes at $u=0$ one induction per
linear decoration. The covering blocks have the same defect groups as
$c_0$ since the index is two, and the Clifford degree factors are
powers of two. In both core cases $k_0(C)$ thus
counts the ordered triples satisfying the hook condition.

The numbers of partitions with prime-to-three degree in sizes zero
through five are $1,1,2,3,3,6$. For the three sizes the multinomial coefficient must be prime to
three. At weight four, the size patterns
$(4,0,0),(3,1,0)$ contribute $9+18=27$, with all orders included.
At weight five, $(5,0,0),(4,1,0),(3,2,0),(3,1,1)$ contribute
$18+18+36+9=81$. These are the digit products $k(3,1)k(9,1)$
and $k(3,2)k(9,1)$, respectively, where $k(t,r)$ counts
$t$-multipartitions of $r$, in agreement with Malle,
Theorem~5.16~\cite{ref-8643dc5c}.

For the ordinary counts used below let $\mathcal P(x)=\prod_{r\ge1}(1-x^r)^{-1}$.
Through degree five the nonidentity factors contribute
$\mathcal P(x)\mathcal P(x^3)$. For a nonempty core the fixed space contributes
$\mathcal P(x)^2$ to the connected count, giving $54,117$ in degrees four
and five. For empty core the connected fixed-space counts in positive
weights one through five are $1,4,5,13,18$, by counting unordered
unequal pairs once and equal pairs twice. At fixed-space weight
zero its coefficient is two for the two semisimple classes. Multiplying
by $\mathcal P(x)\mathcal P(x^3)$ gives $42,81$ for the connected block.

For an empty core $c_0$ is principal on $G_0=\mathrm{SO}_{2w}^+(Q)$.
Its full-defect unipotent block is unique: the cuspidal-pair
classification and the defect formula $3^j(j!)_3$ in weight $j$
force $j=w$, giving the split torus and its trivial cuspidal
character. The same argument applies in every lower split orthogonal
rank, using the torus convention in rank one. See
Malle, Section~5.6, description preceding Theorem~5.16~\cite{ref-8643dc5c}.

A height-zero character in the principal block has prime-to-three
degree. By Jordan decomposition its semisimple three-element label
centralizes a Sylow three-subgroup of the dual vector group. Conversely
every prime-to-three-degree character in a series of a three-element
has full defect and belongs to a unipotent block by
Brou\'e--Michel, hence to $c_0$.
In fact this height-zero calculation works in every rank $w\ge4$
when $(Q-1)_3=3$. The Sylow centre lies in the split torus and
has exponent three: in $C_3^w\rtimes U$, with $U$ a
permutation Sylow three-subgroup on $w$ letters, it consists of
rotations constant on each $U$-orbit.

Indeed the base is
self-centralizing.
Fix a nontrivial cube root $\zeta$. A torus element with $j$
moving hyperbolic planes has nontrivial eigenvalues
$\zeta,\zeta^{-1}$, each of multiplicity $j$. Its connected
rational centralizer is
$\mathrm{GL}_j(Q)\times\mathrm{SO}_{2(w-j)}^+(Q)$.
There is one special-isometry class for $j<w$, since an improper
isometry exists on the fixed space; at $j=w$ the full centralizer
is proper and the full-isometry class splits into two. The
three-part of the centralizer index is $\binom{w}{j}_3$.

Thus the Jordan degree formula counts the prime-to-three unipotents
of precisely those centralizers with $3\nmid\binom wj$.

Write $a_j=|\mathrm{Irr}_{3'}(\mathfrak S_j)|$ and
$d_k=|\mathrm{Irr}_{3'}(W(D_k))|$, taking $d_0=d_1=1$.
The split principal-series degree attached to a Weyl character
reduces modulo three to its degree up to sign: the generic degree
at $1$ is the Weyl degree up to sign, $Q\equiv1\pmod3$, and
the classical degrees have at most powers of two in their
denominators. This degree computation, including its validity
at three, is recorded in
Brunat--Malle, proof of Theorem~4.7~\cite{ref-34336a02}.
Every unipotent character of prime-to-three degree here is in the
split principal series: the only full-defect unipotent block is the
one specified above, and its unipotent part is the Harish--Chandra
series of the split torus by the good-prime unipotent-block theorem.

For the general linear group this is also the ordinary hook formula.
Consequently the connected principal block has the formula
\[
 k_0\bigl(B_0(\mathrm{SO}_{2w}^{+}(Q))\bigr)=
 \sum_{\substack{0\le j\le w\\3\nmid\binom wj}}
       (1+\mathbf 1_{j=w})a_jd_{w-j}.
\]
At the two ranks under consideration this gives
\[
\begin{array}{c|c|c|c}
 w& j\text{ with }3\nmid\binom{w}{j}
   &\text{contributions in this order}& k_0(c_0)\\ \hline
 4&0,1,3,4&6,3,3,6&18\\
 5&0,1,2,3,4,5&15,6,6,12,3,12&54 .
\end{array}
\]
Each entry is $a_jd_{w-j}$, doubled at $j=w$.
For reproduction, the lists in degrees zero to five are
$a_j=1,1,2,3,3,6$ and $d_j=1,1,4,3,6,15$.
For $j\ge2$ obtain $d_j$ from the ordered bipartitions
$(\lambda,\mu)$ of $j$: retain those for which
$\binom{j}{|\lambda|}f^\lambda f^\mu$ is prime to three,
where $f^\lambda$ is the ordinary hook degree.

A pair with
unequal entries contributes one half, and an equal pair contributes
two, by restriction from the full signed permutation group.

For a nonempty core the full signed group acts on the moving
planes. We verify which covering block receives each extension.
Let $P=T_0\rtimes U$ be a defect group of $c_0$, where
$T_0=C_3^w$ and $U$ is generated by a three-cycle of the moving
planes, and let $T=(C_{Q-1})^w$ be the product of the rotation
tori of these planes. The weights of $T_0$ there are distinct
opposite pairs. An isometry centralizing $P$ must act by a rotation
on each plane, constant on each $U$-orbit.

On the fixed space
$V_0$ of $P$ it may act by any isometry. Thus the special and full
centralizers of $P$ are
$T^U\times\mathrm{SO}(V_0)$ and $T^U\times\mathrm O(V_0)$.
By Cabanes--Enguehard, Proposition~22.16 and
Lemma~22.18~\cite{ref-b90d1328}, the lower maximal pair has the
principal toral block and the residual cuspidal character $\psi$
of defect zero. Its nondegenerate symbol is fixed by the vector
graph. The two extensions of $\psi$ to $\mathrm O(V_0)$ have
defect zero and belong to distinct blocks. For the unmatched
plane they are the trivial character and the quotient character.

Tensor each of these two block idempotents with the principal
idempotent on $T^U$. Both are summands of $\operatorname{Br}_P(c_0)$
for the stable lower block $c_0$, since their sum is the block
idempotent of the lower maximal pair. Their global blocks therefore
cover $c_0$ and have defect group $P$, since the index is two. The
two pairs on $P$ are maximal. Any isometry conjugating them would
normalize $P$, preserve $V_0$, and act on $\mathrm O(V_0)$ by
an inner automorphism.

It would then fix each of the two residual
blocks. The two pairs are therefore not conjugate, so their full
blocks are distinct. The quotient character permutes the covering
blocks transitively, and hence interchanges these two blocks.
A lower character moved by the improper coset would induce an
irreducible character fixed by the quotient character. Its block
would then be a covering block fixed by the quotient character,
which is impossible. Thus every lower character is stable, and its
two extensions differ by the quotient character.

They lie one in
each full block and have the same degree and height as the lower
character.
It follows that the full-signed special group has $27$ and
$81$ height-zero characters at weights four and five.

The scalar-removed regular block $c$ of
\textup{Proposition~\ref{clt:even-exchange}} has the height counts of $c_0$.
The regular group of its proof is classical with connected centre.
At three, the ordinary Jordan bijection from the regular block
$B_0(Z_3)\otimes c$ to its unipotent correspondent preserves
character defects, and the two block defect groups have the same
order, by Kessar--Malle, proof of Theorem~2.20,
p.~57~\cite{km-bhz-quasi}. The corresponding
characters therefore have equal heights. Removing the common
direct central Sylow three-factor preserves height on each
scalar-character slice.

The Fong block $c'$ over the component block $b'$ has the
same heights by induction. All restriction and inertia steps of
$3'$-index also preserve heights of constituents, by Clifford
theory. This holds for the twisted representations coming from a
prescribed central character: all their inertia degrees at these
steps are prime to three, by lifting to the central $3'$-extension.

Write $A$ for the enlarged effective outer group, including all
stabilizing pure diagonals $\Delta_b$, and $K\le A$ for the
actual effective inertia. The regular block covers all diagonal
orbits, and hence the positive-height set has at most $h_+(c_0)$
such orbits. On a full $A$-orbit with stabilizer $L$, there
are at most $[A:L]$ actual orbits, each with at most $|L|$
projective characters in the selected sector. Consequently
\[
           h_+(B)\le |A| h_+(c_0).
\]

\phantomsection The two endpoint calculations. At weight four the original component defect is
$(C_3\wr C_3)\times C_3$. Its upper maximal-pair automizer has
order at most eight.
Indeed the abelian base is characteristic, and on its three-torsion
the permutation generator has Jordan blocks of sizes three and one.
Its centralizer modulo the normal three-kernel is
$\mathrm{GL}_1(3)^2$, and normalizing its cyclic group costs
at most another two. Automorphisms acting trivially there modulo
the inner permutation have three-group kernel on the defect group
(congruence on the base followed by derivations from the quotient).

By the canonical-character pairing preceding \eqref{red:abelian},
the kernel of the map from $A$ to the quotient of the upper
maximal-pair automizer by the lower inertial quotient $E$ embeds
in $\operatorname{Hom}(E,\mathbb C^\times)$. Thus $|A|$ divides
the order of the upper maximal-pair automizer, and $|A|\le8$.
The full-signed and even-signed counts of $c_0$ are $54,42$,
respectively. Hence
\[
         k(B)\le27+8(54-27)=243,\;
         k(B)\le27+8(42-18)=219<243=|D|.
\]
At weight five the full-signed and even-signed alternatives have
$k(c_0)=117,81$, respectively, and the rough outer bounds from
the maximal pair and diagonal comparison of \textup{Proposition~\ref{clt:even-exchange}} are $|A|\le8,16$,
before its even-field power relation.

Namely the effective cyclic
projection on the regular block costs at most two or four, and
the stabilizing diagonal group costs at most four. We get
\[
  k(B)\le81+8(117-81)=369<729,\;
  k(B)\le81+16(81-54)=513<729 .
\]

\phantomsection The full signed mark at weight four. Here the quotient costs at most four. The base of $(C_3\wr C_3)\times C_3$ is characteristic. Its top has Jordan type $(3,1)$ over $\mathbb F_3$; modulo the normal three-kernel the normalizer has order eight, already attained by $N_{W(B_4)}(U)/U=C_2^3$. Hence a cyclic return on the regular block has unchanged automizer and its effective order divides two by the canonical-character pairing. Restriction of an inner power modulo pure diagonals preserves this bound: its implementing unit can be made homogeneous over the diagonal characters by the vanishing of $H^1$ on principal central units, as above.

If the effective pure diagonals have order four, the split diagonal quotient and its twist stabilizer both have order four, the regular block coincides with the lower idempotent, and the four diagonal grades act faithfully modulo inner. A nontrivial grade-character twist of this algebra cannot be inner: its implementer would centralize the neutral algebra; comparing its homogeneous components over the local central algebra, an invertible component in a nontrivial grade would imply that grade was inner on the neutral algebra, while an invertible neutral component implements only the trivial twist.

Equivalently the graded centralizer, modulo its radical, has support exactly the inner grades. In this case the vector graph moves the chosen half-spin central character. Let $L$ be the order of the field projection. The scalar calculation
in the proof of \textup{Proposition~\ref{clt:even-exchange}} takes place on the
simply connected regular cover before the central quotient. If $L$
is odd, the effective group modulo the diagonals is trivial. If $L$
is even, equation~\textup{(2)} in that proof gives the $L$-th power
of the composite field automorphism and quotient twist, modulo inner
automorphisms, as $\tau=(N/2)\kappa$, where $N=(q-1)_{3'}$.

At least one entry of the exponent vector $\kappa$ of the scalar
character is odd by its value on the vector involution. Thus
$\tau\ne1$. Here all four quotient twists fix the regular block
and the diagonal inertia is the whole regular group, so this
nontrivial character acts on that very block. Its action is outer
by the grading argument above. On the other hand, the effective
cyclic order on the regular block is at most two. Its $L$-th
power must therefore be inner, a contradiction.

Thus the full signed mark has $|A|\le4$. In its actual upper block $k(B)\le27+4(54-27)=135$; the even mark gives $219$. At weight five both marks give at most $513$.
\subsection{Fourth-root parameters and the three diagram orbits in rank four}\label{clt:fourth-root}
\begin{proposition}\label{clt:strict-labels}
Let the natural simply connected group have type $D_n^\delta(q)$,
where $n\ge4$, $\delta=1$ or $-1$, and $q$ is odd.
For a rational semisimple element $s\ne1$ in its adjoint dual
$\mathbf G^*$, choose a geometric lift $t$ to $\mathrm{SO}_{2n}$.
Following Ruhstorfer, Definition~5.1~\cite{ref-dbc95cd1}, $s$ is
strictly quasi-isolated if $C^\circ_{\mathbf G^*}(s)C_{\mathbf G^*}(s)^F$
lies in no proper Levi subgroup of $\mathbf G^*$.

Fix $i$ with
$i^2=-1$. The element $s$ is strictly quasi-isolated precisely in
the following cases.
\begin{enumerate}
\item The eigenvalues of $t$ are $1,-1$, both occurring.
\item The eigenvalues $i,-i$ occur, the only other permitted
eigenvalues are $1,-1$, and the latter two have equal
multiplicities, possibly zero. If both multiplicities are zero,
$n$ is even. The additional condition on the ambient group is
\[
   \begin{cases}
      \delta=1,&n\ \text{even},\\
      \delta q\equiv1\pmod4,&n\ \text{odd}.
   \end{cases}
\]
\end{enumerate}
\end{proposition}
\begin{proof}
Write $\mathbf C=C_{\mathbf G^*}(s)$,
$\mathbf S=Z^\circ(\mathbf C^\circ)$, and
$\mathbf C_{\rm rat}=\mathbf C^\circ\mathbf C^F$.

The connected fixed torus
$(\mathbf S^{\mathbf C_{\rm rat}})^\circ$ is $F$-stable.
It has positive dimension exactly when $\mathbf C_{\rm rat}$
lies in a proper Levi: its centralizer is such a Levi, while
the connected center of any proper containing Levi lies in
$\mathbf S$ and is centralized by $\mathbf C_{\rm rat}$.
Here $C_{\mathbf G^*}(\mathbf C^\circ)=Z(\mathbf C^\circ)$
since $\mathbf C^\circ$ contains a maximal torus.

In the vector group an element lifting a member of $\mathbf C$
conjugates $t$ to $t$ or to $-t$. The centralizer of $t$
preserves every eigenspace. The two sign spaces have even
dimensions since $\det(t)=1$ and the other eigenvalues occur
in reciprocal pairs. Thus the scalar kernel of the map to the
adjoint group has determinant one on each sign space.
On the spaces for a non-sign
reciprocal pair $P=\{\lambda,\lambda^{-1}\}$ the connected
centralizer has a general linear factor and an independent
one-dimensional central torus of reciprocal scalars.

Every element commuting with $t$ centralizes this torus.
An element negating $t$ takes its axis to the axis for $-P$.
Any two such elements act identically on these axes, and the
square of either fixes them pointwise. If $P\ne-P$, the two
axes therefore have a common one-dimensional fixed torus,
also after the finite central isogeny to the adjoint group.
If no negating component is rational, even a single non-sign
axis remains fixed. Thus strict quasi-isolation with a non-sign
eigenvalue requires $P=-P$, or $\lambda^2=-1$, for every
such pair, and it requires a rational negating component.

To characterize the last condition, lift commutators with $s$
to the simply connected group. This embeds
$\mathbf C/\mathbf C^\circ$ $F$-equivariantly in the
simply connected center, by connectedness of semisimple
centralizers there. A negating component maps outside the
order-two kernel of the vector representation since its
commutator projects to $-I$. In even rank the center is a
four-group. Frobenius fixes it pointwise for split type, while
in twisted type it interchanges the two elements outside the
vector kernel.

In odd rank the center is $\mu_4$ and Frobenius
acts by the power $\delta q$. These statements follow from
the action on the two half-spin weights modulo the root lattice.
Thus the displayed ambient condition is necessary and, when it
holds, every geometric component is $F$-fixed. Lang's theorem
then supplies a rational representative in that component.

Geometric negation interchanges the two sign eigenspaces, so
their dimensions must agree. Conversely, if they are nonzero
and equal, interchange them by an isometry, and interchange
the two reciprocal $i$-spaces by duality. If the resulting
isometry is improper, composition with a reflection on a sign
space corrects its determinant and still negates $t$.
Without sign spaces the two complementary isotropic spaces
have dimension $n$; exchanging them has determinant
$(-1)^n$ and their stabilizer in the ordered decomposition
has determinant one. This proves the stated geometric conditions.

To verify sufficiency, the connected center of the vector
centralizer consists of the reciprocal-scalar torus on the
$i$-spaces, when present, and one torus for each
two-dimensional sign space. A rational negating component
inverts the first torus. If a sign space has dimension two,
take an improper isometry on each of the two nonzero sign
spaces. Their product preserves $t$, lies in the special
orthogonal group, and inverts the torus on every
two-dimensional sign space.

This component is rational:
within the component group its image under the commutator
embedding is the nonidentity element of the vector kernel,
which Frobenius fixes in both forms. The nonidentity follows
also directly from the two determinants, since the
sign-preserving identity component has determinant one on
each sign space. A rational representative has the same action
on the connected center. These actions leave zero-dimensional
common fixed torus. This proves sufficiency for both cases,
including sign spaces of dimensions greater than two, whose
special orthogonal factors have finite center.

\end{proof}
\begin{corollary}\label{clt:fourth-root-bound}
Let $q$ be odd with $3\nmid q$. For a strict nonidentity fourth-root
label in split $D_4(q)$, every individual tame covering three-block
$B$ in the specified central sector satisfies $k(B)\le|D_B|$.
\end{corollary}
\begin{proof}
In a strict label the sole non-sign reciprocal pair is
$\{i,-i\}$, $i^2=-1$, and any two sign spaces have equal
dimension by \textup{Proposition~\ref{clt:strict-labels}}. If both are
present their dimensions must be two each, and the $i$-space
has dimension two. The connected centralizer then has derived
type $A_1$ from $\operatorname{GL}_2$, with a central torus
of dimension three.

Its rational Sylow three-subgroups are abelian:
the central product of that torus and the simply connected
$A_1$ factor has only two-primary isogeny indices, and
$\operatorname{SL}_2(q)$ has cyclic three-Sylow subgroups.
These abelian subgroups have rank at most four (the torus has
rank three). To compare the selected block, take a connected-centre
regular embedding of the simply connected group and a block of its
rational points above the component block. The semisimple $3'$-label
of that block maps to a conjugate of the strict label in the adjoint
dual group.

Its centralizer in the dual regular group is connected and has
this same derived root system $A_1$, with the extra central torus of
the embedding. The connected centre of this centralizer has codimension one in a
maximal torus, so the only roots trivial on it are the two roots of
the centralizer. Thus the centralizer is the rational Levi subgroup
centralizing its connected centre. The Bonnaf\'e--Rouquier correspondent of the block is
therefore a block of the dual Levi subgroup, which also has derived
type $A_1$.

The rational Sylow three-subgroups of this Levi subgroup
are still abelian because the central isogeny from its connected centre times
$\operatorname{SL}_2$ has kernel of two-power order and hence, by Lang's
theorem, cokernel of two-power order on rational points.
By Kessar--Malle, Theorem~7.12(a) and
Proposition~7.13(b)~\cite{ref-4d229e1d}, the block above the component
block therefore has abelian defect groups. A defect group of the
component block embeds in one of them. It has rank at
most four. Indeed an abelian three-subgroup of the spin group acts
faithfully through the eight-dimensional vector representation.

Its nontrivial weights occur in distinct reciprocal pairs, so at
most four weights generate its character group. The specified
central $3'$-quotient and the tame outer index preserve this defect
group up to isomorphism.
Apply Ardito--Sambale, Theorem~17~\cite{ref-a9ab98e4}, for abelian three-defect groups of rank at most five.

If there are no sign spaces, the projective parameter is an
involution, as $t^2=-I$; its connected centralizer is one of
the $A_3$ Levis with perpendicular all-sign line. An
$F$-rational diagram automorphism of the split group carries
its Weyl orbit to the coordinate-line $A_3$ orbit. There is
just one nonidentity geometric involution centralizing this
coordinate Levi: the center of a Levi in the adjoint group is a
connected torus (the simple roots of the Levi form part of a
basis of the adjoint character lattice), here of dimension one.

That involution has a vector lift with respective sign ranks three
and one, by negating the remaining coordinate plane. Any rational
conjugacy form of its projective class has rational vector lift:
Frobenius fixes or negates the lift, and negation would interchange
eigenspaces of dimensions six and two. Both sign spaces of the
rational lift are therefore $F$-stable. If the larger connected
weight is three, \textup{Proposition~\ref{clt:even-small}} applies in its
rational case. Otherwise both weights are at most two and
\textup{Corollary~\ref{clt:even-all}} applies.

In either case each covering
block $B$ of the transported label satisfies $k(B)\le|D_B|$.
Transport by the rational diagram automorphism
also transports the actual outer stabilizer, the central kernel
in the simply connected cover, its prescribed central character
and any outer projective cocycle. It preserves both counts and
defect orders.
\end{proof}
\begin{remark}
In minus type $D_4$ no fourth-root label is strict, whatever its other
eigenvalues, since \textup{Proposition~\ref{clt:strict-labels}} requires
$\delta=1$ for a strict fourth-root label in even rank.

In the proof of
that proposition the $F$-equivariant commutator embedding of the
component group into the simply connected centre sends a negating
component to one of the two central elements outside the vector kernel.
Twisted Frobenius interchanges these two elements, so no negating
component has a rational point. Since $q$ is odd and Frobenius fixes
or negates a geometric lift of the label, it preserves the unordered
pair of eigenspaces of that lift for $i,-i$.

The torus acting on them
by reciprocal scalars and trivially elsewhere is therefore $F$-stable.
Its adjoint image has dimension one and is centralized by the connected
centralizer and by every rational element of the full centralizer,
since such an element lies in no negating component and so preserves
both eigenspaces. The centralizer of this image is a proper rational
Levi, so \textup{Theorem~\ref{lv:proper}} gives descent for the specified
covering block.
\end{remark}

\subsubsection{Full-defect three-blocks of the triality groups}

\begin{proposition}\label{clt:triality}
Let $S={}^3D_4(q)$, where $q=\ell^f$ is prime to three.
Let $B$ be an individual three-block of a central $3'$-extension
of $S\le Y\le\operatorname{Aut}(S)$ with $3\nmid [Y:S]$.
Then $k(B)\le |D_B|$.
More precisely, put $m=(q^2-1)_3$. If $B$ covers a nonprincipal
component block $b$ with nonabelian defect, then
\[
        k(b)\le 2m^2+19,\; k(B)\le4m^2+38<9m^2=|D_B|.
\]
\end{proposition}

\phantomsection A correction at $q=19$. The uniqueness of the principal block among all full-defect
three-blocks stated in the proof of
Malle,
Proposition 6.2~\cite{ref-8643dc5c} does not hold for triality. The principal-block
count in Proposition 6.1(b) is a separate result. To exhibit the
issue let $P\in\operatorname{Syl}_3(S)$, and take
$\epsilon\in\{1,-1\}$ with $q\equiv\epsilon\bmod3$.
The ordinary local structure is
\[
        C_S(P)\simeq C_{q^2+\epsilon q+1},\;
        N_S(P)/P C_S(P)\simeq C_2^2 .
\]
This is the Sylow case of
Schulte, Proposition~5.19(ii)~\cite{ref-ac735dbe}, using the local
structure in An, (1A)(d)~\cite{ref-cc7b79cd}. The three-part
of the cyclic order is three by lifting the exponent.

In particular
$Z(P)=C_3$. At $q=19$ the centralizer is $C_{381}=C_3\times
C_{127}$. A nontrivial linear character of $C_{127}$ labels a
block $e$ of $C_S(P)$. The pair $(P,e)$ belongs to a unique
block of $S$, and is maximal since $P$ is Sylow. Equivalently,
full-defect blocks are indexed by the $N_S(P)$-orbits of these
centralizer blocks, by Brauer's first main theorem in Brauer-pair
form. The orbit of $e$ is disjoint from the trivial character,
whose pair belongs to the principal block.

Thus a nonprincipal
block of defect order $9\cdot9^2=729$ exists at $q=19$.
The defining semisimple centralizer gives a second check of the
Sylow placement. Schulte's $H_+$ (Definition 5.8, Remark 5.9)
has order $|\operatorname{SL}_3(q)|(q^2+q+1)$ and cyclic
center $C_{q^2+q+1}$; the central product identifies the two
central subgroups of order three and the rational group then
has index three over that product. See
Deriziotis--Michler, Table~2.1 for $s_4$ and Proposition~2.2,
Table~2.2b for its centralizer~\cite{ref-3440c9a0}, and
Burness--Thomas, proof of Lemma 8.4~\cite{ref-63dd92e8}, for the normalizer
$(\operatorname{SL}_3(q)\circ C_{q^2+q+1}).3.2$ at $q=19$.

In particular $|H_+|_3=243\cdot3=729$; its central $C_{127}$
centralizes a Sylow subgroup of $S$. Neither check assumes a
nonprincipal full-defect block to start with.

\begin{proof}[Proof of \textup{Proposition~\ref{clt:triality}}]
The simple triality group has trivial Schur multiplier by
Gorenstein--Lyons--Solomon, Theorems~6.1.2 and~6.1.4 and
Tables~6.1.2 and~6.1.3~\cite{ref-838a2072}.
Its outer group is cyclic of order $3f$ by Schulte,
Proposition~5.4 and the preceding paragraph~\cite{ref-ac735dbe}. A prescribed
linear character of a central $3'$-kernel gives an ordinary
untwisted sector on $Y$: restriction of its multiplier to $S$
is trivial, $H^1(S,\mu_{3'})=0$, and
$H^2(Y/S,\mu_{3'})=0$ since $Y/S$ is cyclic of $3'$-order
and the group of all $3'$-roots of unity $\mu_{3'}$ is divisible
by every $3'$-integer.

The inflation--restriction spectral
sequence gives the asserted triviality on $Y$; the coboundary
has unit values in a splitting valuation ring. Pass to the
inertia group of $b$ by Fong--Reynolds if necessary. Defect
groups are unchanged at the $3'$-index.

The rational signed torus $T$ has type
$C_{q-\epsilon}\times C_{q^3-\epsilon}$, and $N_S(T)/T$
is dihedral of order twelve. The group order formula gives
\[
       A=T_3=C_m\times C_{3m}\ \lhd\ P,\; [P:A]=3,\;
       |P|=9m^2
\]
after conjugacy: the Sylow group of the torus normalizer has the
full three-order. See
Schulte,
Table 4, Corollary 5.3 and Proposition 5.18~\cite{ref-ac735dbe}. Every abelian subgroup of
this Sylow group is generated by at most three elements, from its
intersection with $A$ and its image in $P/A$. Hence blocks
of abelian defect in $Y$ already satisfy the hypotheses of the
Ardito--Sambale theorem~\cite{ref-a9ab98e4} for $3$-blocks with abelian
defect groups of rank at most $5$.

When $m=3$ all defects have order at most $81$, and Theorem~19
of the same paper applies to the actual covering block. For a
nonprincipal block of nonabelian defect, $P$ itself is a defect
group, by
Deriziotis--Michler,
Proposition 5.4~\cite{ref-3440c9a0}; this follows independently from Schulte,
Proposition 5.23, since one of its displayed weight subgroups is
Sylow and each weight subgroup lies in a defect group. This uses
the classification of the local pairs, without any
equality between counts of weights and Brauer characters.

For $s=1$, the unipotent three-blocks other than the principal
block have defect zero. This is the unipotent classification of
Enguehard, Theorem A and its tables, as recorded in
Malle--Navarro, proof of Theorem 7.6 and Table 1~\cite{ref-71fc02a1}, which
explicitly includes the triality case at three. For the principal
block recall that all tame outer field automorphisms admit
simultaneous representatives centralizing $P$. Indeed put
$e=f_{3'}$, $q_0=\ell^{f/e}$, and choose $i$ with $ie\equiv
1\bmod3$.

In the realization $S=\mathbf G^{\tau F_q}$ let
$F_0=\tau^i F_{q_0}$, where $\tau$ is pinned triality. Then
$F_0^e=\tau F_q$, and $F_0$ induces an automorphism of order
$e$ on $S$. Its outer order is exactly $e$: in the cyclic
outer group generated by $F_\ell$ it is the power
$(f/e)(1-ie)$, and $\gcd(1-ie,3e)=3$.
The subfield group $\mathbf G^{F_0}$ has the same three-order
as $S$, by $(q_0^2-1)_3=m$. Choose $P$ there.
On a principal block the canonical local character extends
trivially across these automorphisms.

Murai's cyclic ramification
formula gives effective order one. Thus each actual covering
block has at most $k(B_0(S))$ ordinary characters, and
\[
       k(B_0(S))=7+3m+(m^2-1)/4<9m^2
\]
by Malle,
Proposition 6.1(b)~\cite{ref-8643dc5c}.

It remains to treat a nonprincipal nonabelian-defect block $b$
of nonidentity semisimple $3'$-label $s$. The dual finite
group can be identified with $S$: the map from simply connected
to adjoint groups has two-primary central kernel, and triality
has neither fixed points nor first cohomology on its geometric
points. In characteristic two the geometric kernel is trivial
on points. More generally, for any rational semisimple $x$ in the
adjoint algebraic group, its rational centralizer equals the
rational points of its identity component.

Indeed commutation with
a simply connected lift embeds the geometric component group in the
four-group center, equivariantly for the fixed-point endomorphism.
The kernel assertion follows from Steinberg's connected-centralizer
theorem upstairs. There are no nonidentity fixed central elements
under triality.

The connected centralizer $\mathbf H=C^\circ_{\mathbf G^*}(s)$
has derived root system $A_2$. Here are details which also
identify the strict series. A height-zero character in $b$ has
degree prime to three because the defect is full. Its ordinary
Jordan parameter is $sv$, with $v$ a three-element commuting
with $s$. The ordinary Jordan degree formula forces the
centralizer of $sv$, and hence that of $s$, to contain a
Sylow three-subgroup. Choose it to be $P$ in the dual group.
In particular $s\in C_S(P)$ has odd order, since
$q^2+\epsilon q+1$ is odd for both field parities.

In the roots $\{\pm e_i\pm e_j\}$ of $D_4$, any two adjacent
simple roots of the centralizer subsystem can be moved to
$e_1-e_2,e_2-e_3$ by an even signed permutation. No root is
perpendicular to both, so a subsystem containing this pair is
irreducible. The only possibilities of ranks two and three are
$A_2,A_3$. At rank four $A_4$ cannot occur since its determinant
ratio $5/4$ over $D_4$ is not a square index. Full $D_4$
would give $s=1$ in the adjoint group.

The three Weyl orbits of
$A_3$ are distinguished by their perpendicular lines: a
coordinate line, or an all-sign line with either of the two sign
parities. Triality cycles the three orbits, so none can be the
root system of a rational centralizer. Finally, if all root
components are $A_1$, the central torus times the product of the
simply connected $A_1$ factors maps onto $\mathbf H$ by a
central two-primary isogeny. The rational image has two-primary
index, and each Frobenius orbit of derived factors gives
$\operatorname{SL}_2(q^d)$ with cyclic three-Sylow subgroups.

The rational group then has abelian Sylow three-subgroups,
contrary to $P\le\mathbf H^F$. The case of a torus alone is
immediate. This proves the $A_2$ assertion. In particular the
nonidentity full-defect labels all have positive-dimensional
connected center and lie in a proper rational Levi
$C_{\mathbf G^*}(Z^\circ(\mathbf H))$, which contains their
entire rational centralizer. The sole possible nonidentity
full-rank subsystem is $A_1^4$, whose centralizer already has
abelian Sylow groups.

Thus no nonprincipal nonabelian-defect
block has a strictly quasi-isolated label. We next bound the
nonisolated full-defect blocks directly as well.

Write $H=\mathbf H^F=C_{S}(s)$. The rational series in
$\mathcal E_3(S,s)$ are parametrized by $H$-classes of
three-elements $v$. Their number is at most $k(P)$, as
$P$ is Sylow in $H$. The number of ordinary characters at
$sv$ is the number of unipotent characters of
$C^\circ_{\mathbf G^*}(sv)^F$, by ordinary Jordan decomposition
and rational connectedness above (use e.g.
Deriziotis--Michler, Theorems 4.3 and 5.9~\cite{ref-3440c9a0}).
Since $s,v$ have coprime orders this centralizer is contained
in that of $s$, so its derived root system lies in $A_2$.

It is a torus, of type $A_1$, or of type $A_2$, with respectively
one, two or three unipotent characters, by the type $A$ partition
parametrization for either rational form. The last case forces
the connected centralizer to equal $\mathbf H$: it contains a
common maximal torus and all the roots of $\mathbf H$. Thus
$v$ is central in $H$; after taking $v\in P$ there are at
most $|Z(P)|=3$ such classes. We deduce $k(b)\le2k(P)+3$.

On the normal abelian subgroup $A$ of index three, conjugation by
$P/A$ has fixed group $Z(P)=C_3$. Consequently its contribution
to $k(P)$ is $(|A|+2|Z(P)|)/3$. Each $x\notin A$ centralizes
exactly $3|Z(P)|$ elements: $C_A(x)=Z(P)$ and $x$ projects
onto $P/A$. Each nontrivial coset of $A$ thus contributes
$|Z(P)|$ classes. It follows that $k(P)=m^2+8$, proving the
stated bound for $k(b)$.

To pass to the actual covering block, let $E$ be the outer
automizer of a maximal $b$-pair. The local structure of the
nonprincipal full-defect blocks gives $E\simeq C_2$: in
Schulte,
Proposition 5.23(ii)~\cite{ref-ac735dbe} the stabilizer of the canonical linear
character has index two in $N_S(P)$ and quotient $C_2$ over
$PC_S(P)$. In the cyclic extension from the actual stabilizer
of $b$, the upper maximal-pair automizer embeds in
$N_S(P)/PC_S(P)=C_2^2$. Indeed choose the field subgroup
representatives centralizing $P$ as above.

An upper representative
normalizing $P$ differs from one of these by an element of
$N_S(P)$, so it cannot induce a new outer automorphism of $P$
outside this four-group. This argument allows the field to move
the local canonical character. The maximal-pair index is at most
two, and the second index in the cyclic ramification formula is
the order of a cyclic group of linear characters of $E$, again
at most two. By
Murai, Lemma 3.12 and Theorem 3.13~\cite{ref-a45fdb0f} the effective action on the
component block algebra has order at most four.

Cyclic
block ramification followed by ordinary Clifford theory therefore
bounds each individual covering block by $4k(b)$.

For the sharper estimate write $C=C_S(P)=Z(P)\times C_*$
and let $\theta$ be the canonical linear character on $C$,
trivial on $Z(P)$. The field stabilizer acts on the two
conjugates of $\theta$ under $N_S(P)$, because $P$ is
centralized and the block $b$ is preserved. Its subgroup
$A_0$ fixing $\theta$ has index at most two.
Schulte's Lemma~5.24 gives
\[
    N_S(P)_\theta=\langle P,x\rangle\times C_*,
    \; x^2\in P.
\]
For $a\in A_0$ write $a(x)=v x z$, $v\in P$, $z\in C_*$.
Since $a(x)^2\in P$ and $C_*$ has odd order, $z=1$.
Also $x$ and $a(x)$ induce the same automorphism of $P$,
whence $a(x)x^{-1}\in Z(P)$.

Extend $\theta$ across
$C\rtimes A_0$ with value one on $A_0$. This extension is
invariant under $N_S(P)_\theta$: the commutators for $x$
are killed by $\theta$, those for $C_*$ are killed by its
$A_0$-invariance, and $P$ centralizes $C\rtimes A_0$.
Inflation along $PC\to PC/P=C/Z(P)$ gives the same computation
for the canonical character on $PC$. The upper pair stabilizer
over $A_0$ is $N_S(P)_\theta A_0$, so the inertial image is
unchanged. Both factors in the cyclic ramification formula are
therefore one on $A_0$.

This yields effective order at most two
on the full stabilizing tame field group and hence
\[
         k(B)\le2k(b)\le4m^2+38<9m^2
         \;(m\ge3).
\]
The bound on $k(b)$ above used only the structure of $P$
and the $A_2$ series and applies also at $m=3$.
\end{proof}

\begin{proposition}\label{cl:three-count}
Criterion~\ref{cl:three} implies the individual terminal bound at
three for the indicated sign and unipotent labels.
\end{proposition}
\begin{proof}
For symplectic and odd orthogonal unipotent labels, a nonabelian
weight contributes $(w!)_3\ge3$ and absorbs the factor two,
since $H_m(w)\le m^w$. \textup{Proposition~\ref{clt:symplectic}} gives
the strict inequality for symplectic involution labels. In even
unipotent type the connected count is at most $2H_m(w)$ by the
proof of \textup{Proposition~\ref{clt:even-coefficient}}. Thus $4H_m(w)$
suffices for an upper block.

For $w\ge6$ the factorial contributes nine.
For $w=3,4,5$ use
\[
 \begin{array}{c|rrr|rrr}
 m&H_m(3)&H_m(4)&H_m(5)&J_m(3)&J_m(4)&J_m(5)\\ \hline
 3&23&54&117&19&42&81\\
 9&101&333&999&121&366&1017\\
 27&929&5355&27108&1453&7926&38196
 \end{array}
\]
from \eqref{cl:H} and the definition of $J_m$. For $m=w=3$
a single rational factor, including a pair of signs exchanged by
Frobenius, gives $\delta(B)=3^3(3!)_3=81$ by \eqref{cl:defect}.
Ardito--Sambale, Theorem~19~\cite{ref-a9ab98e4}, therefore gives
$k(B)\le81$ for the selected upper block. The other entries and
monotonicity of $H_m(w)/m^w$ suffice. Natural $D_3$ is of type
$A_3$; a nonabelian signed unipotent block in type $D_n$ here
has ambient rank at least four.

For odd spin the equal weights contribute at least nine in the
factorials; in the exchanged case use the same one-factor calculation.
For example $m=3,(w,u)=(3,2)$ on two rational signs gives
$23\cdot9=207$ under the individual comparison. For even spin
the large-factor estimate is immediate from $8<9$. At smaller
weights, $16\max(H_9(w),J_9(w))<3\cdot9^w$.
For $m\ge27$, $J_m(w)\le2H_m(w)$, since
$\mathcal P(x^2)/\mathcal P(x)^2$ in the expression for the fixed
count replaces two free partition colours by one of doubled degree.

Now $32H_{27}(w)<3\cdot27^w$ and the normalized coefficients
decrease. At $m=3$ the rational empty-residual bound uses
$4J_3(w)=76,168,324<3^{w+1}$; the other rational bound pays just
two. The exchanged upper caps $219,513$ compare with $243,729$.
The mixed weights really occur: in ${\rm Spin}_{10}^+(7)$ the
split six- and four-dimensional sign spaces give $w=3,u=2$.
The even signed large factor contributes $19$, and the short
factor at most nine, giving $4\cdot19\cdot9=684<729$.
\end{proof}

For split $D_4$ at three the image of a tame diagram subgroup in
$\mathfrak S_3$ is trivial or generated by a transposition. Triality
conjugates any such image into the vector graph subgroup. This change
transports the central kernel, central character and block together;
it need not act on a previously fixed half-spin quotient. For
${}^2D_4$, the defining diagram involution agrees on rational points
with a field power. In particular it cannot be counted a second time.

\begin{proposition}\label{cl:triality}
Every tame upper block above ${}^3D_4(q)$ at $p=3\nmid q$ satisfies
$k(B)\le\delta(B)$.
\end{proposition}
\begin{proof}
\textup{Proposition~\ref{clt:triality}} applies to this same central
extension and the specified upper block. It includes abelian
defect, the principal block and the nonprincipal blocks of full
defect.
\end{proof}

\subsection{The binary principal series}

Suppose $p=2,\ q$ odd. A nonidentity odd-order label lifts uniquely
with odd order through a central $2$-isogeny. It has a nontrivial
reciprocal eigenvalue pair, and so has the proper-Levi comparison
above. In the untwisted and minus classical groups the unique unipotent
two-block is principal, by
Cabanes--Enguehard, Theorem~13~\cite{ref-c6ad3313} and
Theorem~21.14~\cite{ref-b90d1328}. The natural Schur centre is a
two-group, so the perfect component of a central odd extension is $S$.

Put $a=\max((q-1)_2,(q+1)_2)$ and
$\Delta_n=(4a)^n/2^{s_2(n)}$, where $s_2(n)$ is the binary digit
sum. With $P=\mathcal P(x)$ define
\[
 U=P^2\sum_{j\ge0}x^{j(j+1)},\; O=P^2\sum_{j\in\mathbb Z}x^{j^2},
 \; F=\mathcal P(x^2),\;
 T=P^{a/2-1}\prod_{i\ge1}\mathcal P(x^{2^i})^{a/4}.
\]
Write $K_C,K_B,K_+,K_-$ for the degree $n$ coefficients of
$UOT,\ U^2T,\ (O^2+7F^2)T/4,\ (O^2-F^2)T/4$, respectively.
In the last two expressions the first sign denotes the Witt form
$\epsilon$ with $q^n\equiv\epsilon\bmod4$.
These ordinary series bound the principal count on the symplectic,
odd orthogonal and even special orthogonal groups in the indicated
order.

Here $U$ counts symplectic symbols, $O$ sums the even
orthogonal symbols of both signs, and their signed difference is $F$
by the Jacobi identity. Equal-row symbols, which are fixed by determinant
twist, also have series $F$. If the two spaces have symbol counts
$x_i$ and fixed counts $f_i$, determinant-one restriction has
$(x_1x_2+3f_1f_2)/2$ labels: a fixed label splits in two and a
nonfixed pair restricts once. At dimension zero set both counts to
one, retaining splitting of the semisimple class when neither sign
occurs.

Sorting by the total Witt sign gives the two displayed
expressions. Non-sign roots have $a/2-1$ inverse--Frobenius orbits
of weight one and $a/4$ of each weight $2^i,\ i\ge1$, giving $T$.
For the symbols and Jordan parametrization see
Vinroot, \S\S4--6 and 9~\cite{ref-ad185ba9}.

\begin{proposition}\label{cl:binary}
For $n\ge2$, $2K_C,4K_B\le\Delta_n$. For $n\ge4$,
$16K_+,4a(n)_2K_-\le\Delta_n$; in addition
$48K_+/\Delta_4\le447/1024$ at $n=4$.
Each tame upper block above the principal block satisfies
$k(B)\le\delta(B)$.
\end{proposition}
\begin{proof}
Evaluate at $x=1/a\le1/4$. The inequality
$\log\mathcal P(x)\le x/(1-x)^2$ yields
$\log T(1/a)\le8/9+(16/15)^2/15<1$; terms of
$a\log\mathcal P(a^{-j})$ decrease with $a$. Thus $T<3$,
$U,O<5,\ F<2$ at that point. The series $O^2-F^2$ has nonnegative
coefficients and zero constant term, so
$a(O^2-F^2)(1/a)\le4(O^2-F^2)(1/4)<96$.
The four left sides divided by $a^n$ are bounded respectively by
$150,300,636,288n$. Since
$\Delta_n/a^n\ge4^n/(n+1)$, these bounds suffice for $n\ge8$.

For smaller $n$, majorize the two even series by multiplying them
by $P$. This cancels the factor $P^{-1}$ in $T$. In $UOT$ and
$U^2T$ the factors $UO$ and $U^2$ each contribute $P^4$,
leaving $P^3$ after the same cancellation. The normalized
coefficients in all four estimates decrease with $a$ because
the remaining factors $\mathcal P(x^j)^{ca}$ have
nonnegative polynomial coefficients of degree at most the weight,
and the additional factor $a$ for $K_-$ is paid by the zero
constant term. At $a=4$ the results are
\[
\begin{array}{r|r|rr|rr}
n&\Delta_n&K_C&K_B&\text{enlarged }K_+&\text{enlarged }K_-\\ \hline
2&128&32&23&&\\
3&1024&119&80&&\\
4&32768&386&256&298&208\\
5&262144&1134&731&866&694\\
6&4194304&3089&1968&2492&2092\\
7&33554432&7918&4963&6632&5896
\end{array}
\]
Multiply modulo $x^8$ using $T=P\mathcal P(x^2)\mathcal P(x^4)$
at $a=4$. In particular $48\cdot298/32768=447/1024$.

The simple Sylow orders are $\Delta_n/2$ in types $B,C$ and
$\Delta_n/8,\ \Delta_n/(2a(n)_2)$ in the two even types.
Restriction from ${\rm SO}$ to $\Omega$ costs at most two.
The odd field part fixes a subfield group of the same Sylow order,
by odd-degree factorization. The principal canonical character extends
trivially and the corresponding field cosets have representatives
centralizing a Sylow group. \textup{Proposition~\ref{lv:ramification}} gives
cost one also on the chosen external central sector: on $SZ$ the
canonical character is the principal one times $\lambda$, and
a central factor in an implementing lift acts trivially by conjugation.

Equivalently one applies the principal comparison on the perfect copy
of $S$ first and then takes the prescribed central summand.
Outside split $D_4$, an odd outer subgroup can be conjugated into
the field subgroup (the remaining diagonal and diagram groups are
two-groups). In split $D_4$ its diagram image costs at most three
by Clifford theory after taking the actual field inertia. The good
rank-four bound with multiplier $48$ pays this cost.
\end{proof}

For $S={}^3D_4(q)$ at two, write $q=t^f$ with $t$ an odd prime,
let $u$ be the odd part of $f$ and let $q_0=t^{f/u}$.
The Schur multiplier of $S$ is trivial and the outer group is cyclic
of order $3f$, generated by the pinned $t$-power map
(Schulte, Proposition~5.4 with the preceding paragraph, and the proof
of Theorem~B~\cite{ref-ac735dbe}).
Its odd subgroup is generated by the $q_0$-power map, which fixes
$G_2(q_0)$ on the triality-fixed root groups. The group orders give
\[
 |G_2(q_0)|_2=((q_0^2-1)_2)^2=((q^2-1)_2)^2=|S|_2,
\]
where the middle equality uses the odd extension degree $u$.
Thus every element of the odd outer subgroup has a representative
centralizing one common Sylow two-subgroup of $S$.

The perfect component in a central odd extension is a copy of $S$.
The quotient of the whole group by $S$ is abelian, since it is a
central extension of a subgroup of the cyclic outer group. Every
character of the central kernel therefore extends to the whole group
with $S$ in its kernel.
Twisting by the inverse of this extension takes the block in the chosen
character to a block inflated from the almost simple quotient.
On the principal block the canonical character is trivial.

The centralizing representatives leave the maximal-pair automizer
unchanged, and the canonical character extends trivially, so its
commutator pairing is trivial. \textup{Proposition~\ref{lv:ramification}}
therefore gives $k(B)=k(B_0(S))$ for every covering block $B$.
With $a=\max((q-1)_2,(q+1)_2)\ge4$ as above, Malle, Proposition~6.1(a)~\cite{ref-8643dc5c}, gives
\[
 k(B_0(S))=9+2a+(a^2/4-1)/3<4a^2=|S|_2 .
\]

The principal block of $S$ is its unique block of maximal defect
by Deriziotis--Michler, Proposition~5.3(a)~\cite{ref-3440c9a0}.
For the other nonabelian defect groups, An, p.~274~\cite{ref-cc7b79cd},
lists the wreathed group $C_a\wr C_2$ and a semidihedral group.
Deriziotis--Michler, Proposition~5.3~\cite{ref-3440c9a0}, also describe
a central product of a semidihedral group with a cyclic group.
An abelian defect group has rank at most two, by
Kessar--Koshitani--Linckelmann, Proposition~15.3~\cite{ref-1a3bde49}.
The central odd kernel and the odd outer index preserve the defect
group of the selected block.

In the wreathed group the diagonal
copy of $C_a$ is central. Its quotient has cyclic base
$C_a$ with the top involution acting by inversion, and is
therefore dihedral. The semidihedral and abelian groups just
listed are themselves metacyclic. In the central product the image
of the cyclic factor is central, and its quotient is a quotient of
the semidihedral group, hence metacyclic. In every case the defect
group has a central cyclic subgroup with metacyclic quotient.

By Sambale, Theorem~2~\cite{ref-c999fb84}, we have
$k(B)\le\delta(B)$ for the selected covering block.

For a wreathed or semidihedral defect group $D$, let $b$ be a
component block below $B$ and pass to its inertia by Fong--Reynolds.
The space $D/\Phi(D)$ has dimension two. In the semidihedral group
the cyclic maximal subgroup is characteristic. In the wreathed group
an abelian subgroup meeting the coset outside the base meets the base
in a subgroup of the diagonal $C_a$. Its order is at most $2a<a^2$,
so the abelian base is characteristic. In either case $\Aut(D)$
preserves a line in $D/\Phi(D)$, so it is a two-group by the Burnside
basis theorem. The upper index is odd, and \textup{Proposition~\ref{lv:ramification}}
therefore gives $k(B)=k(b)$.

\begin{corollary}\label{cl:terminal}
For all nondefining primes the natural components
in this section give either the individual block inequality or an
equal-defect, equal-count comparison at smaller central index,
using \textup{Proposition~\ref{prop:abel}} for abelian defect at $p\ge5$. In particular the residual
abelian ternary cases and the triality group at two and three require
no weight equality.
\end{corollary}
\begin{proof}
Apply \textup{Theorem~\ref{lv:proper}} in the proper-Levi case.
At primes at least five \textup{Theorem~\ref{cll:comparison}} gives the
individual signed estimates. At three the separate and exchanged
spin cases use Theorems~\ref{clt:spin-separate} and~\ref{clt:spin-exchange},
\textup{Corollary~\ref{clt:even-all}} and \textup{Proposition~\ref{clt:even-exchange}}.

Fix $i$ with $i^2=-1$. For a fourth-root parameter $s$, the reciprocal
scalars on the $i$- and $-i$-eigenspaces of a geometric lift form a torus
whose image is positive-dimensional and lies in $Z(C^\circ(s))^\circ$.
The centralizer of this connected centre is a proper rational Levi
containing $C^\circ(s)$. Thus \textup{Theorem~\ref{lv:proper}} gives the
comparison at smaller central index in every rank. For a strictly
quasi-isolated fourth-root label in split $D_4(q)$ at three,
\textup{Corollary~\ref{clt:fourth-root-bound}} also gives the individual bound.

For a remaining block in types $B_n,C_n,D_n,{}^2D_n$ the
classification by signs and rational Frobenius orbits at the start of
Section~\ref{sec:classical} gives the identity, two separate factors,
or one exchanged factor. At $p=3$ the blocks of
nonabelian defect with the identity label, or with an involution label
on a symplectic component, are treated in
Propositions~\ref{clt:unipotent-upper} and~\ref{clt:symplectic},
respectively. At primes at least five
\textup{Proposition~\ref{cl:odd-count}} deduces the individual bound from the
signed estimates of \textup{Theorem~\ref{cll:comparison}}, with the proper-Levi
alternative at five.

At two use \textup{Proposition~\ref{cl:binary}}
for the blocks above the principal block of these types.
For ${}^3D_4(q)$ use the calculation before this corollary at $p=2$
and \textup{Proposition~\ref{cl:triality}} at $p=3$. For ${}^3D_4(q)$ at $p\ge5$ the relative
Weyl group of a Sylow cyclotomic torus is a subquotient of
$W(D_4)$. Since $|W(D_4)|=2^3\cdot4!=192$, its $p$-part is trivial,
so a Sylow $p$-subgroup lies in a rational torus by
Enguehard--Michel, Theorem~3.2(2)~\cite{ref-3678335d}.
At $p\ge5$ every tame upper block above ${}^3D_4(q)$ therefore
has abelian defect, and \textup{Proposition~\ref{prop:abel}} applies.

At three, after the proper-Levi cases have been removed, consider a
remaining signed parameter outside triality. Each of the at most two
Frobenius orbits of sign spaces contributes at most two of the slots
of \eqref{cl:defect} to an abelian defect group, since a three-cycle in
$U_v$ acts nontrivially on $C_m^{\,v}$. The rank is at most four.
In type $D_4$ this bound also follows directly for every rational
form. The preimage of an abelian $3$-subgroup under the central
$2$-isogeny from the simply connected group contains an isomorphic
subgroup, which acts faithfully in the geometric eight-dimensional
vector representation.

Its nontrivial weights occur
in distinct reciprocal pairs, so at most four weights generate the
character group. The central $3'$-kernel and the tame outer index
preserve the defect groups up to isomorphism. Ardito--Sambale,
Theorem~17~\cite{ref-a9ab98e4}, gives $k(B)\le\delta(B)$ in
these abelian ternary cases. At the other primes use Section~\ref{sec:abel}.
\end{proof}

\section{Blocks on exceptional groups of Lie type}\label{sec:exceptional}

Let $N$ be the preimage of the simple socle $S$ in the central
$p'$-extension $X$ of item~\ref{item:terminal}. Fix the central
character and a block $B$ of $X$ in that sector. We use
Fong--Reynolds to pass to the inertia of a covered block $b$ of
$N$. In particular $\delta(B)=\delta(b)$ at the stipulated
$p'$-index. Write $q$ for the size of the defining field.
Defining characteristic and exceptional Schur covers are considered
separately from the natural cross-characteristic sectors.

If the connected centralizer of the semisimple $p'$-parameter
lies in a proper Levi, \textup{Theorem~\ref{lv:proper}} gives
\eqref{eq:descent} under its stated hypotheses. In particular a
nonabelian defect group can have smaller order than a Sylow subgroup
before that descent. In $E_8(29)$, take an element of order three in
the nonsplit torus of the $A_1$ perpendicular to $E_7$.
The Jordan centralizer has type $E_7T_-$, with
$|T_-^F|=30$ up to a central isogeny of degree two. Its principal
seven-block has defect $7^8$, whereas $|E_8(29)|_7=7^9$.

\subsection{Rational classes and an individual field cover}

\begin{lemma}\label{exc:det}
Suppose $p\nmid q$ and the dual group has connected semisimple centralisers. Let
$\mathbf H=C_{\mathbf G^*}(s)$ for an $F$-fixed semisimple
$p'$-element. Write $Y$ for the cocharacter lattice of a
reference maximal torus of $\mathbf H$, $W$ for its Weyl group
and $q\phi$ for the action of ordinary Frobenius. The number of
rational $p$-classes in $\mathbf H^F$ equals
\[
  P(q)=\frac1{|W|}\sum_{w\in W}|\det(qw\phi-1\mid Y)|_p.
\]
If $U$ bounds the number of unipotent characters of
$C_{\mathbf H}(t)^F$ for all these classes $t$, each component
block belonging to $s$ has at most $UP(q)$ characters.

\end{lemma}
\begin{proof}
Geometric classes are $W$-orbits on
$Y\otimes(\mathbb Q_p/\mathbb Z_p)$. On a sufficiently large
finite torsion layer count pairs $(w,t)$ with $wF(t)=t$.
Each stable orbit contributes $|W|$. Each kernel has order
given by Smith normal form, and one layer contains all the kernels.
Since $s,t$ are powers of $st$, $C_{\mathbf H}(t)=C_{\mathbf
G^*}(st)$ is connected. Lang's theorem gives one rational class
in each stable geometric class. The last assertion follows from
the Brou\'e--Michel union of ordinary Lusztig series~\cite{ref-c23c4fb7} and ordinary
Jordan decomposition on each series.
\end{proof}

For odd $p$, set $e=\operatorname{ord}_p(q)$,
$m=(q^e-1)_p$, and denote the multiplicity of $\Phi_i$ in
the characteristic polynomial of $v$ by $\nu_i(v)$.
The summand in \textup{Lemma~\ref{exc:det}} is
$m^{\nu_e(v)}p^{\sum_{j\ge1}\nu_{ep^j}(v)}$, where
$v=w\phi$. At two use $q\equiv\epsilon\bmod4$,
$m=(q-\epsilon)_2$, and the summand
$m^{\nu_1(\epsilon v)}2^{\sum_{j\ge0}\nu_{2^{j+1}}(\epsilon v)}$.
These formulas have nonnegative coefficients in $m$. With
$b_0=p$ for odd $p$ and $b_0=4$ at two, writing $P$ as a
polynomial in $m$ gives
\begin{equation}
                   P(m)\le P(b_0)(m/b_0)^{\deg P}.
                   \label{exc:scale}
\end{equation}

\begin{proposition}\label{exc:eightprincipal}
Suppose $S=E_8(q)$, $p\nmid q$, and $B$ covers the principal
block of $S$ in the specified central sector. The last two columns
give an upper bound for $k(B)$ and the exact $\delta(B)$, both
divided by $(m/b_0)^t$.
\[
\begin{array}{ccrrrrr}
\toprule
p&e&P(b_0)&t&\text{field factor}& k(B)\text{ bound}&\delta(B)\\
\midrule
2&\text{signed}&39&8&1&9\,984&1\,073\,741\,824\\
3&1,2&9&8&2&4\,608&1\,594\,323\\
5&1,2&25&8&4&7\,960&9\,765\,625\\
5&4&3&4&1&318&3\,125\\
7&1,2&51&8&6&23\,796&40\,353\,607\\
7&3,6&3&4&2&636&2\,401\\ \bottomrule
\end{array}
\]
\end{proposition}
\begin{proof}
The multiplier of $S$ is trivial and its outer group is cyclic
field. The copy of $S$ in $X$ complementary to the central
kernel over the socle is characteristic there, and $X/S$ is
central-by-cyclic, hence abelian. Extend the prescribed central
character to $X/S$ and twist it off.

Write the field subgroup as
$\langle F_{q_0}\rangle$, $q=q_0^h$. At odd $p$ take
$c=\operatorname{ord}_p(q_0)/e$; it divides $h$ and
$(p-1)/e$. At two take $c=1$. The order formula for $E_8$
gives the same $p$-part at $q_1=q_0^c$ and $q$, by lifting
the exponent and $p\nmid h$. Thus a Sylow $p$-subgroup $D$ is
contained in $E_8(q_1)$. In $M=S\langle F_{q_1}\rangle$ one
has $M=SC_M(D)$, and the Alperin--Dade principal-block theorem~\cite{ref-0dad5176}
gives $k(B_0(M))=k(B_0(S))$. The linear twists of $B_0(M)$
exhaust the blocks over $B_0(S)$.

Indeed their orbit sum of
idempotents lies in the identity grade of the cyclic grading by
character orthogonality, and primitivity downstairs identifies that
sum with $B_0(S)$. The inertia of the particular summand under
$B$ therefore gives $k(B)\le c\,k(B_0(S))$ by Clifford theory.

For clarity the finite entries $P(b_0)$ can be reproduced without
choosing a field. Generate the simple reflections on the 240 roots
of $E_8$; for each conjugacy class reconstruct the integral matrix
from the images of the eight simple roots. Factor its characteristic
polynomial, evaluate the summand above at $b_0$, and sum with
the class-size weights, divided by $696\,729\,600$.
At $p=5,e=4$, for example, the coefficients in ascending order
before division are $648118800,167832000,19202400,907200,15120$.

The defect column follows from the fundamental degrees
$2,8,12,14,18,20,24,30$. There are at most $2^8$ unipotent
labels in any connected simply laced centralizer here, by the
partition bound in type $A$ and the unipotent tables in types
$D,E$. At $p=5,7$ the identity contributes at most $166$
unipotent labels. Represent a nonidentity element of order $p^a$
at either prime by a point in the closed fundamental alcove of $E_8$.
The linear parts of the affine simple roots vanishing there form a
basis of the centralizer root system by Bonnaf\'e,
Proposition~3.13(a)~\cite{ref-3c5f857f}.

Multiplying the affine simple root values by $p^a$ gives nonnegative
integers with sum $p^a$ when weighted by the affine marks. Thus the
marks on the nodes with positive values have gcd dividing $p^a$.
The character lattice is the root lattice. The single relation among
the linear parts gives this gcd as the torsion order of the character
lattice modulo the span of the zero-wall roots. If the gcd is $1$,
then the centralizer has connected centre. The element lies in this
central torus, whose centralizer is the original centralizer, a proper
Levi.

The marks are at most $6$, so a gcd greater than $1$ dividing
$p^a$ is possible only at $p=5$ and must equal $5$. The unique
node of mark $5$ is then the only one with positive value, and the
zero walls give $A_4^2$. By Malle, Lemma~6.3 and the proof of
Proposition~6.4~\cite{ref-8643dc5c}, each nonidentity class contributes
at most $76$ unipotent labels for a proper Levi centralizer and at
most $49$ for $A_4^2$.
At $p=5,e=1,2$ the lower coefficient is $166+24\cdot76=1990$.

The field factor gives $4\cdot1990=7960$.
The scaling follows from \eqref{exc:scale}. At two one can dispense
with the class enumeration for the inequality itself: each
determinant is at most $m^8$, whereas $\delta(B)=2^{14}m^8$.
\end{proof}

\begin{corollary}\label{exc:fullsmall}
For $p=2,3,5$ the estimates of \textup{Proposition~\ref{exc:eightprincipal}}
apply to every full-defect block in the indicated groups.
\end{corollary}
\begin{proof}
It suffices to prove $C_S(D)=Z(D)$ for a Sylow $D$: then
$DC_S(D)$ has a unique block and Brauer's first main theorem
gives a unique full-defect component block. In the signed residues
choose $D$ in the normalizer of the scalar signed torus $T$.
Its toral base contains the full geometric torsion of level
$n=p$ for odd $p$ and $n=4$ at two. The connected
centralizer of this torsion is the torus since no root is
divisible by $n$ in the lattice; its full centralizer is the
torus since the integral congruence kernel at level $n$ is
torsion-free.

Inside the Weyl image of $D$ take, up to conjugacy,
$-1,c^{10},c^6$ at $2,3,5$, respectively, with $c$ a
Coxeter element. Its characteristic polynomial is
$\Phi_p^{\,8/(p-1)}$, so its fixed torus points have order
$p^{8/(p-1)}$. Thus $C_S(D)$ is a $p$-group.

At order four modulo five choose quarter turns on four
coordinate planes in $W(D_8)$, with product $w$, $w^2=-1$.
The four-dimensional $i$-eigenspace contains a regular vector:
it is its own perpendicular and no root has norm zero.
Springer's regular-element theorem gives
$|C_W(w)|=8\cdot12\cdot20\cdot24$. Hence the torus
of type $w$ and its normalizer contain the full toral part
$C_m^4$ and a Sylow group of order $5m^4$, respectively.
Modulo five the two eigenspaces of $w$ are totally isotropic
and paired perfectly.

No root vanishes on the rational eigenspace,
since its norm is two. An element of $C_W(w)$ fixing that
eigenspace pointwise fixes both, so torsion-free congruence
again puts $C_S(D)$ in the torus. The order-five Weyl image
$v$ has $\Phi_5$ with multiplicity two. Indeed, a single
copy of the moving space would have commuting algebra
$\mathbb Q(\zeta_5)$, containing $w$ with $w^2=-1$;
its only quadratic subfield is real. Consequently the torus
fixed by $v$ has order $25$.

In all cases a $p$-group
centralizing a Sylow subgroup is contained in its centre.
\end{proof}

\subsection{Nonprincipal packets in \texorpdfstring{$E_8$}{E8}}

The root type of $C_{\mathbf G^*}(s)$ need not determine the
defect of a block belonging to $s$. We use the rows of
Kessar--Malle,
Tables~5--8~\cite{ref-4d229e1d}, together with the order-six correction in
Kessar--Malle, Theorem~6.5
and Tables~5--6~\cite{ref-ba9d4530}. A sign in the tables below is relative to
$q\equiv\epsilon=\pm1\bmod p$. It refers to Frobenius on the
factor after changing to the matched sign.

\begin{proposition}\label{exc:fiveproper}
At five in $E_8(q)$ the following are all the nonidentity
nonabelian isolated rows in the signed residues. Put $x=m/5$.
Every indicated block has $\delta(B)=5m^8=1\,953\,125x^8$;
the ambient Sylow order is $25m^8$.
\[
\begin{array}{lrrr}
\toprule
C_{\mathbf G^*}(s)&P(5)&U& k(B)/x^8\ \text{at most}\\\midrule
D_8&82&256&83\,968\\
E_7A_1&108&256&110\,592\\
D_5A_3&434&100&173\,600\\
A_7A_1&381&50&76\,200\\
A_8&199&35&27\,860\\
E_6A_2&266&192&204\,288\\
A_5A_2A_1&966&66&255\,024\\ \bottomrule
\end{array}
\]
At $e=4$ every nonidentity isolated row has abelian defect.
\end{proposition}
\begin{proof}
The classification gives the maximal toral Brauer subpair
$(A,\theta)$, $A=T_5=C_m^8$, of the indicated maximal
defect block in each packet; here $\theta$ describes the
$5'$-character of $T$.

Its order is $2,3,4$ or $6$.
The relative Weyl group has five-part five. The Tits kernel is
a two-group, so one obtains $D=A\rtimes\langle y\rangle$
for a lift of order five. On its saturated moving lattice
$1-y$ has rational rank $4j$ and determinant $5^j$;
the rank modulo five there, and hence on the ambient lattice,
is at least $3j$. Thus $[A:C_A(y)]\ge125$.
An abelian subgroup outside $A$ has order at most $5|C_A(y)|$,
so $A$ is characteristic. Since $C_S(A)=T$,
$C_S(D)=T^y$; applying the Brauer map to the idempotent of
$\theta$ on $T_{5'}$ gives the mark $\eta=\theta|_{T^y}$.

Write $q=q_0^h$ for the tame field inertia, set $c=(h,4)$,
$h_1=h/c$, $q_1=q_0^c$. In the signed model take
$\xi=\operatorname{Int}(n_\epsilon)F_{q_1}$, with $n_+=1$
and $n_-$ the longest Tits lift of $-1$. This lift centralizes
the simple Tits generators by the braid relations and its square
is central, hence trivial in $E_8$. For negative sign the
congruence $q_0^h\equiv-1\bmod5$ gives $v_2(h)\le1$, so
$h_1$ is odd. In either sign $\xi^{h_1}$ is the signed
Frobenius defining the rational group.

Lang conjugacy returns
this model to the given subgroup of field automorphisms.
The order of $q_0$ modulo $m$ divides four: it divides
$2h$, prime to five, in $(\mathbb Z/m)^\times$.
It follows from $q_0^h\equiv\epsilon\bmod m$ that
$\epsilon q_1\equiv1\bmod m$. The same holds modulo
$|\theta|$, whose unit group has exponent at most two.
Thus $\xi$ fixes $D$ pointwise and fixes $\theta$.
Every marked normalizer element belongs to $N_S(T)$ and can be
written $tn$ with $n$ a field-fixed Tits lift.

Its commutator
with $\xi$ lies in $T^y$, where its $\eta$-value is
$\theta(t\xi(t)^{-1})=1$. Thus the scalar pairing in
\textup{Proposition~\ref{lv:ramification}} vanishes on this field power.
It follows that $k(B)\le4k(b)$ at the actual inertia. The
central character is removed as in \textup{Proposition~\ref{exc:eightprincipal}}.

Apply \textup{Lemma~\ref{exc:det}} to the listed root systems. On
$A_{n-1}$ the cap per class is bounded by
$\max_{\sum n_i=n}\prod_i p(n_i)$, where $p(i)$ is the
partition number. For $2\le n\le9$ the maxima are
$2,3,5,7,11,15,25,35$. On $D_5$ the identity eigenspace
has type $D_j$; adjoining the remaining reciprocal eigenvalue
pairs gives a maximum of $20$. These bounds, and $2^r$ in
simply laced rank $r$, give the column $U$. The determinant
average uses the component root spaces; this works even if the
rational centralizer is a nontrivial central product.

Its entries
can be computed by the simple-reflection calculation in the
preceding proof with the indicated Weyl groups. The last column
is $4UP(5)$. The order-four assertion follows from the corrected
classification just cited. In particular the label $A_5A_2A_1$
in the signed residues cannot be deleted by using only the earlier
table.
\end{proof}

For comparison the ternary coefficients in the next table use
$x=m/3$. The factor $a$ is a bound on $k(B)/k(b)$ obtained
from the maximal Brauer pair. The listed defect is that of the
block to which the row applies.
\[
\begin{array}{clrrrrrr}
\toprule
\text{row}&C_{\mathbf G^*}(s)&P(3)&t&U&a&
 k(B)/x^t\ \text{at most}&\delta(B)/x^t\\\midrule
1&D_8&21&8&256&4&21\,504&59\,049\\
3&E_7A_1&24&8&256&4&24\,576&531\,441\\
6&D_5A_3&77&8&100&2&15\,400&59\,049\\
8&{}^-D_5\,{}^-A_3&21&6&100&1&2\,100&2\,187\\
9&A_7A_1&70&8&50&2&7\,000&59\,049\\
10&{}^-A_7 A_1&14&5&50&1&700&729\\
12&A_4^2&121&8&49&4&23\,716&59\,049\\ \bottomrule
\end{array}
\]
\textup{Lemma~\ref{exc:det}} proves the listed upper bounds given the column
$a$. For example the $A_4$ polynomial is
$(m^4+10m^3+75m^2+90m+24)/120$, since a permutation with $c$
cycles contributes $m^{c-1}\prod_C |C|_3$. The product gives
$121$ at the base in the last row.

Rows $2,4,7$, with the
same respective root systems as $1,3,6$, instead have
$\delta(B)=3m^4=243x^4$. Sufficient lower coefficients are
$54,114,57$ times $x^4$; with field factors $2,2,4$
they give $108,228,228$ times $x^4$.
Here the lower coefficient requires the distribution of the
non-toral cuspidal series in the particular block.
For example the $E_7A_1$ line must remove the two
$E_6[\theta^{\pm1}]$-series allocated to the larger block
(Kessar--Malle,
Proposition~6.9 and Table~8~\cite{ref-ba9d4530}).

We specify the omitted small-prime
calculations in Criterion~\ref{exc:small}.

\subsection{Nonabelian defect in \texorpdfstring{$E_7$}{E7} at seven}

\begin{theorem}\label{exc:seven}
Suppose $S=E_7(q)$, $7\nmid q$, $7\nmid[X:N]$.
If the defect of the selected seven-block $B$ is nonabelian,
then $q\equiv\epsilon=\pm1\bmod7$, $m=(q-\epsilon)_7$, and
\[
     k(B)\le1\,859\,760(m/7)^7 < 7m^7=\delta(B).
\]
This holds for nonisolated as well as isolated parameters.
\end{theorem}
\begin{proof}
Let $G$ denote the simply connected $E_7(q)$, whose multiplier
over the simple group has order $(2,q-1)$. The map
$G\times Z(X)\to N$ has central $7'$-kernel; on the sector
trivial on that kernel the associated block algebra is the
algebra downstairs. The block of $N$ thus has count $k(b)$
for one block $b$ of $G$. This construction does not require
extending the central character to $X$.

The fundamental degrees are $2,6,8,10,12,14,18$. At orders
three and six modulo seven the three relevant factors are supported
on a Sylow cyclotomic torus, with no factor $\Phi_{7e}$, so
the Sylow subgroups are abelian. In the signed residues the
order is $7m^7$. For odd $q$ embed $G$ regularly by
adjoining a scalar one-dimensional torus, identifying its
involution with the central involution of $G$. Choose the
external scalar Frobenius $z\mapsto z^{-\epsilon q}$.

The rational enlargement $R/G$ is cyclic of order $q+\epsilon$,
prime to seven, and $[R:GZ(R)]\le2$ because the scalar torus
maps to the quotient by squaring. For even $q$ the natural
group already has connected dual semisimple centralizers on
algebraic points. Use $R=G$ there. For one block $a$ of $R$
over $b$, every label of $b$ occurs in a restriction from $a$:
the twists of $a$ by the characters of $R/G$ exhaust the
covering blocks by the idempotent orbit-sum argument.

Each
restriction has at most two constituents by cyclic Clifford theory
and the index of $GZ(R)$. Thus $k(b)\le2k(a)$, and the
defect group is unchanged.

The connected-centralizer form of
Enguehard, Theorem~1.4(B.4)
and Proposition~4.1.2~\cite{ref-96b07456}, identifies the defect with that of the
unipotent Jordan block. Seven is good, the relevant fundamental
groups and original centre have order prime to seven, and $q>2$
since $q\equiv\epsilon\bmod7$. Hence the Mackey assumption holds by
Bonnaf\'e--Michel,
Theorem~3.8(3)~\cite{ref-92238cf1}. A centralizer with Weyl group of order prime
to seven has toral Sylow seven-subgroups. Among simply laced
systems of rank at most seven only $A_6,A_6A_1,A_7,D_7,E_7$
have Weyl group divisible by seven. In full rank the squared
index in the $E_7$ root lattice must equal the ratio of the
discriminants. For $D_7,A_6A_1$ these ratios are $2,7$,
which are impossible.

For $A_6$ the sign on the perpendicular line is important.
Over $\mathbb Z_7$ its root lattice $M$ is primitive because
its discriminant has valuation one. Put $L=M^\perp$ in the
unimodular $E_7$ lattice. The glue of $M\oplus L$ projects
injectively to both discriminant groups by primitivity; its
order $i$ satisfies $i\mid7$ and $i^2=7|L^\#/L|$.
It is therefore the graph of an isomorphism of groups of order
seven. Frobenius preserves the identification. The Weyl group
of $A_6$ acts trivially on its discriminant group, so the
scalar sign agrees on $M$ modulo its Weyl group and on $L$.
The added regular dimension has seven-part one and splits
integrally at seven.

In $A_6,A_7$ the opposite sign has a torus realizing the
entire order-part (use disjoint transpositions); the central
line in $A_6$ contributes its just-determined sign. In the
matched sign the relative symmetric group has order-seven
part seven, and the toral unipotent series contains all the
partitions of $7$ or $8$, hence every unipotent label.
It lies in the principal block by $e$-Harish--Chandra theory
(Brou\'e--Malle--Michel, Theorem~3.2~\cite{ref-ca5435fa}, and Enguehard,
Propositions~2.1.6 and~2.

1.7~\cite{ref-96b07456}). The Jordan defect is the full $7m^7$.
In type $E_7$ the parameter is central, and the nonprincipal
unipotent blocks have abelian defect by
Malle, proof of
Proposition~6.4~\cite{ref-8643dc5c}. These arguments determine the defect before
estimating any character count.

In the three surviving systems put
$H(m)=\prod_i(m+d_i-1)/d_i$, using the reflection degrees
and degree one for the perpendicular line. Solomon's identity
for invariant differential forms gives the average of
$m^{\nu_1(w)}$ as $H(m)$. Its specialization at a primitive
seventh root gives
$\mathop{\rm av}_w z^{\nu_7(w)}=(z+d_*-1)/d_*$,
where $d_*$ is the unique degree divisible by seven.
Thus $\Phi_7$ occurs in proportion $1/d_*$. When it occurs
there is at most one fixed dimension.

\textup{Lemma~\ref{exc:det}}
therefore gives $P(m)\le H(m)+6m/d_*$.
See Solomon's
invariant-form identity~\cite{ref-a29fe651}. The possible caps on unipotent labels
and the results at the base are
\[
\begin{array}{lrrrr}
\toprule
 & H(7)&d_*&U&U(H(7)+42/d_*)\\\midrule
A_6\text{ and a line}&1716&7&15&25\,830\\
A_7&429&7&25&10\,875\\
E_7&64&14&128&8\,576\\ \bottomrule
\end{array}
\]
The partition maxima give the first two caps; the last is $2^7$.
All terms scale by at most $(m/7)^7$. Hence the lower count
on $N$ is at most $51\,660(m/7)^7$.

For the upper count use a signed torus whose seven-part
$A=C_m^7$ is normal in a Sylow group $D$, with $D/A=C_7$.
Over $\mathbb Z_7$ the $A_7$ root lattice and the $E_7$
cocharacter lattice agree, their connecting indices being powers of
two. A seven-cycle of $S_8$ acts on the augmentation lattice.
Projection away from its fixed letter identifies $A$ with the
regular permutation module on the other seven letters. Every
element outside $A$ centralizes exactly $m$ elements in $A$.

An abelian subgroup outside $A$ has order at most $7m<m^7$,
so $A$ is characteristic. Its image in $D/\Phi(D)$ has
dimension at most one by coinvariants. The quotient by that image
has order seven. Noncommutativity forces dimension exactly two
and hence an invariant line. The Burnside basis theorem and the
unipotent kernel on this flag show that every $7'$-subgroup of
$\Out(D)$ has order at most $6^2=36$.
In the proof of \textup{Proposition~\ref{lv:ramification}}, the full group
$F$ induced by the marked normalizer is a $7'$-group and the
pairing kernel has index at most $|E|$.

The ramification index
is thus at most $|F|\le36$. This controls any actual
diagonal--field inertia, including its scalar multiplier. Finally
$36\cdot51\,660=1\,859\,760<7^8$.
\end{proof}

\begin{corollary}\label{exc:eightseven}
Let $S=E_8(q)$, with $7\nmid q$ and $7\nmid[X:N]$. Every
isolated seven-block of $N$ with nonabelian defect has full defect,
as does every seven-block of $X$ covering one. If $q\equiv\epsilon\bmod7$ with
$\epsilon\in\{1,-1\}$, put $m=(q-\epsilon)_7$. Every full-defect
upper block in these residues satisfies
\[
                 k(B)\le26\,036\,640(m/7)^8<7m^8.
\]
\end{corollary}
\begin{proof}
At orders three and six the four degrees $12,18,24,30$
account for the entire seven-part, realized by the
$\Phi_e^4$-torus (use the tenth power of a Coxeter element or
its negative).

In the signed residues the full-rank isolated
nonidentity systems with Weyl order divisible by seven are
$D_8,E_7A_1,A_8,A_7A_1$, by deletion from the affine diagram
(Bonnaf\'e,
Proposition~4.9, Theorem~5.1 and Table~I~\cite{ref-3c5f857f}). These centralizers are
connected. Enguehard, Theorem~1.4(B.4)~\cite{ref-96b07456}, applies at this good
prime. Since $q\equiv\pm1\bmod7$ forces $q>2$, its Mackey assumption
holds by Bonnaf\'e--Michel, Theorem~3.8(3)~\cite{ref-92238cf1}. The product
isogenies in this list have $7'$-degree.
Opposite type $A$ has at most four inverse pairs and toral
Sylow subgroups.

Matched type $A$ has one unipotent block,
and nonprincipal unipotent $E_7,E_8$ blocks have abelian defect
in this range. In the occurring split $D_8$, a nonprincipal
signed unipotent cuspidal source has Levi of derived rank at least
four: a positive-rank product of matched type $A$ has all its
unipotents in the toral series. The relative Weyl group acts
faithfully on the centre of dimension at most four; an order-seven
matrix over $\mathbb Q$ requires dimension at least six.

The unipotent defect formula therefore makes this defect abelian.
The remaining nonabelian Jordan blocks contain the full signed
torus and the Weyl factor seven, giving order $7m^8$.

In fact an arbitrary full-defect block has a height-zero label of
degree prime to seven. By the Jordan degree formula its semisimple
$7'$-parameter $s$ centralizes a Sylow group $D$, after
rational conjugation. In the signed torus $T$ one can choose
$A=T_7=C_m^8$ in $D$, with $D/A$ generated by a seven-cycle
in $W(D_8)$. No root is trivial on $T[7]$ and the congruence
kernel at seven is torsion-free; hence $C_S(A)=T$. Thus $s\in T$
and its Weyl stabilizer contains the seven-cycle.

The defect group
has a characteristic $A$, since any abelian subgroup outside
it has order at most $7m^2$. On $A/7A$ the action is regular
plus one trivial line. The fixed space maps to a line in the
two-dimensional space of coinvariants. As in
\textup{Theorem~\ref{exc:seven}}, an invariant full flag follows on
$D/\Phi(D)$. All $7'$-subgroups of $\Out(D)$ therefore
have exponent dividing six. Both the quotient of the marked
automizer by the lower automizer and the kernel detected by the
scalar pairing have exponent dividing six.

Each is cyclic since
the outer field group is cyclic. \textup{Proposition~\ref{lv:ramification}}
gives $k(B)\le36k(b)$.

For a centralizer with Weyl group $W_s$ containing a seven-cycle,
the estimate in \textup{Theorem~\ref{exc:seven}} now reads
$P(m)\le H(m)+6m^2/d_*$. In the following order the largest
values of $H(7)$, allowing all remaining dimensions to be
central, are
\[
\begin{array}{c|rrrrrrr}
\text{large component}&A_6&A_7&A_8&D_7&D_8&E_7&E_8\\ \hline
H(7)&12012&3003&715&1092&210&448&39 .
\end{array}
\]
These are evaluations of the degree product in \textup{Theorem~\ref{exc:seven}}.
The unipotent cap is at most $60$ for the first three columns by
the partition maxima, and at most $256$ elsewhere. Since
$6\cdot7^2/d_*\le42$, the lower coefficient is at most
$\max\{60(12012+42),256(1092+42)\}=723240$. Multiplication
by $36$ proves the inequality for the individual upper block.
\end{proof}

\subsection{Subsections and the remaining exceptional comparisons}

\begin{proposition}\label{exc:abelian}
At $p\ge11$ all cross-characteristic exceptional Sylow
$p$-subgroups are abelian. Consequently
\textup{Proposition~\ref{prop:abel}} suffices for every exceptional block
in this range. At five
the exceptional groups admitting nonabelian cross-characteristic
Sylow groups are $E_6^\epsilon(q)$ with
$q\equiv\epsilon\bmod5$, $E_7(q)$ with
$q\equiv\pm1\bmod5$, and $E_8(q)$. At seven they are
$E_7(q),E_8(q)$ with $q\equiv\pm1\bmod7$.
\end{proposition}
\begin{proof}
Let $P$ be a Sylow $p$-subgroup of $\mathbf G^F$. By Steinberg's theorem
(Carter, Theorem~3.4.1~\cite{ref-4389097b}), the number of $F$-stable
maximal tori of $\mathbf G$ is a power of the defining prime.

The
theorem holds for every Frobenius map, including those defining the
Suzuki and Ree groups (Carter, Sections~1.17 and~1.19~\cite{ref-4389097b},
see also Azad--Britnell--Gill, Proposition~2.5~\cite{ref-5047c21c}).
Since $p$ does not divide that number, $P$ normalizes one such torus
$\mathbf T$. Now $P/(P\cap\mathbf T^F)$ embeds in the absolute Weyl
group of $\mathbf G$. Here $\mathbf G$ has type $B_2$, $G_2$, $D_4$, $F_4$, $E_6$,
$E_7$ or $E_8$, and none of these Weyl groups has order divisible by a
prime above seven.
Thus $P\le\mathbf T^F$ if $p\ge11$.

Every Sylow $p$-subgroup of a
subgroup or a central quotient is then abelian.
For five and seven compare the fundamental degrees
with the orders of the Sylow cyclotomic tori; a Weyl prime outside
the relative group introduces no extra factor. The resulting
lists are those in Malle, proof of Proposition~6.4 and Table~3~\cite{ref-8643dc5c}. The specified
central $p'$-kernel and outer $p'$-index preserve the Sylow
type. Exceptional multipliers in defining characteristic and
small exceptional presentations are covered by
\textup{Theorem~\ref{soc:other}}.
\end{proof}

At $p=2$ the abelian case for the actual upper block follows from
Ruhstorfer's Alperin--McKay theorem~\cite{ref-df62c549} by the argument for
$2$-blocks in Section~\ref{sec:abel}.
At $p=3$ the result for abelian defect of rank at most $5$ holds for the upper block by Ardito--Sambale, Theorem~17~\cite{ref-a9ab98e4}. One must bound the rank of the
actual block to apply it. For instance in the proper nonidentity
abelian three-block rows $5,11,13,14,15,16,17$ of $E_8$ the
ranks are at most $1,2,2,1,4,3,2$, respectively.

There is also a weight-free test for abelian defect in
\textup{Theorem~\ref{exc:seven}}. We give details of its finite scope.
In the signed residues let $D$ be abelian of rank $r\ge4$.
In the simply connected $E_7$ the centralizer
$\mathbf L=C_{\mathbf G}(D)$ is connected and its centre has
component group of order at most two
(Enguehard,
Proposition~1.2.6(d),(e)~\cite{ref-96b07456}). Thus $D\subseteq Z^\circ(\mathbf L)$
and $\mathbf L$ is a Levi. The maximal local block has defect
$D$, which implies $D=(Z^\circ(\mathbf L)^F)_7$.
On a rational torus write $F=qw$.

If $7\mid|w|$, an
order-seven power of $w^2$ fixes $D[7]$. On the rational
seven-dimensional space it has a six-dimensional cyclotomic
summand. The saturated lattice therein is free of rank one over
$\mathbb Z_7[\zeta_7]$, with fixed dimension one modulo seven;
the remaining dimension contributes at most one. This contradicts
$r\ge4$. Hence $w$ has $7'$-order and acts on $D$ as
the Teichm\"uller sign $\epsilon$. A representative of
$\epsilon w^{-1}$ fixes $D$ pointwise and belongs to
$\mathbf L$, so Frobenius is scalar $\epsilon q$ on its
connected centre.

In particular $D=C_m^r$. For $m>7$, or
for abelian groups of rank at most three, use
Sambale,
Theorem~A~\cite{ref-cab53b01}. For $m=7$, any element inducing the upper inertia
normalizes $\mathbf L$. Return its maximal torus by conjugation
in $\mathbf L$; this correction fixes $D$. The action on
$D$ lies in the scalar extension of the Weyl normalizer of
the corresponding parabolic subsystem.

Here are the finite stabilizer tests at $m=7$. For ranks
$4,5,6$, take a subset $I$ of $7-r$ simple roots; there
are $35,21,7$ choices respectively. On its orthogonal
complement modulo seven enumerate lines, using the seven simple
reflection matrices of the $E_7$ Cartan matrix. In the normalizer
of the root subsystem take the stabilizer of the line, and
compute its induced group on the complement after multiplying
each matrix by the unique scalar fixing a chosen generator.

The minimum order is at most four in each face. At rank seven
$W(E_7)=\{\pm1\}\times\mathrm{Sp}_6(2)$; adding full field
scalars changes the vector-stabilizer test to a line-stabilizer
test in a $7'$-subgroup of $\mathrm{Sp}_6(2)$. The maximal
such subgroups up to conjugacy give the following complete list:
\[
\begin{array}{r|rrrr}
\text{marks-table row}&1357&1358&1365&1368\\
\text{order}&4320&4608&23040&51840\\
\text{smallest line stabilizer}&C_2&C_2&C_2^2&S_3\\
\text{orbits attaining its order}&13&13&3&1 .
\end{array}
\]
For this calculation use the table of marks of
$\mathrm{Sp}_6(2)$ from the
GAP Table of
Marks Library~\cite{ref-92f616c6}; discard orders divisible by seven, then use
nonzero marks to discard proper subconjugates.

Identify
$\mathrm{Sp}_6(2)$ with the group generated by the negatives
of the simple reflections on opposite root pairs. Map these
ordered generators to their matrices on the lattice modulo
seven and take their subgroup orbits on the
$(7^7-1)/6=137257$ lines. Every subgroup of a displayed
stabilizer has order at most four or is $S_3$.
Sambale, \emph{Blocks of finite groups and their invariants},
Lemma~14.5~\cite{ref-b81a7ab0}, applied to the corresponding subsection, proves
$k(B)\le|D|$ for $m=7$ and $r\ge4$, completing the signed residues.

If $q$ has order
$d=3$ or $6$ modulo seven, only $\Phi_d(q)$ contributes to
the seven-part, in the fundamental degrees $6,12,18$. The two
roots of $\Phi_d$ are distinct modulo seven, so the rational points
of a Sylow $\Phi_d$-torus have three cyclic seven-primary factors. These form
a Sylow seven-subgroup by Enguehard--Michel,
Theorem~3.2~\cite{ref-3678335d}. Every defect group is then abelian
of rank at most three, and Sambale, Theorem~A~\cite{ref-cab53b01},
gives the inequality. Together with Theorems~\ref{exc:seven}
and~\ref{soc:other}, this covers every seven-block of $E_7(q)$
at tame outer index.

For arbitrary outer index $J/S$ is abelian. Take the preimage
of its Hall $7'$-subgroup; passage through each subsequent
normal index-seven step preserves the inequality by the argument
following \textup{Theorem~\ref{soc:other}}.

\phantomsection Two low-rank ternary calculations. In $G_2(q)$ at $3\nmid q$ only the principal block has
nonabelian defect at the simple generic parameters
(Schulte, Proposition~4.28~\cite{ref-ac735dbe}).
For $m=(q^2-1)_3$ a tame field extension fixes a subfield
group with the same Sylow order $3m^2$. The proof of
\textup{Proposition~\ref{exc:eightprincipal}} gives the principal lower
count in every block above it. It is
$8+2m+(m-3)^2/12<3m^2$
(Malle, Section~6.1~\cite{ref-8643dc5c}).
The abelian cases have rank at most two. For
${}^2F_4(q)$, $q=2^f>2$, $f$ odd, put $m=(q+1)_3$.

The isolated nonidentity class with non-toral centralizer that
could cause nonabelian defect has order three, so cannot supply
the $3'$-label. The other nonidentity series have proper
centralizers with toral, Suzuki or rank-one derived part and
abelian Sylow three-groups. The unipotent nonprincipal blocks
have abelian defect and the principal Sylow group has $C_m^2$
of index three. These conclusions use
Himstedt, Sections~4--5~\cite{ref-829f6233}
and Malle, proof of Proposition~6.2~\cite{ref-8643dc5c}. A field group of order
$h\mid f$, $3\nmid h$, fixes a subfield group with the same
Sylow order.

Consequently an individual block above the principal
block has count $(m^2+36m+555)/48<3m^2$; the abelian cases
have rank at most three. For $G_2(q)$ and ${}^2F_4(q)$ the central
kernel and the outer index are prime to three by
item~\ref{item:reduction}, so a defect group of the covered block $b$
is also a defect group of the upper block $B$. In the abelian cases
the rank is at most three, and Ardito--Sambale,
Theorem~17~\cite{ref-a9ab98e4}, gives $k(B)\le\delta(B)$.
At the Tits parameter the three-part is
$27$.

The small presentations and the Suzuki and small Ree
groups are covered by \textup{Theorem~\ref{soc:other}}.

Triality requires a different test. Let $D$ be a Sylow
three-subgroup of ${}^3D_4(q)$ with $3\nmid q$. Write
$m=(q^2-1)_3$, so $|D|=9m^2$. At $q=4$ the centralizer
of $D$ is cyclic of order $21$ by Schulte,
Proposition~5.19(ii)~\cite{ref-ac735dbe}. A nontrivial character
of the subgroup of order $7$ in this centralizer labels a maximal
Brauer pair on $D$ for a nonprincipal block of full defect.
A tame field subgroup of order $h$ has a representative
$F_0=\tau^iF_{q^{1/h}}$
with $ih\equiv1\bmod3$ and $F_0^h=\tau F_q$, where
$\tau$ is triality.

Its fixed group contains a full Sylow
subgroup. For the principal block this gives the count
$7+3m+(m^2-1)/4$ by Malle, Proposition~6.1(b)~\cite{ref-8643dc5c}. In the nonprincipal nonabelian case
Schulte,
Proposition~5.23~\cite{ref-ac735dbe} gives a maximal pair with this Sylow defect,
lower automizer $C_2$ and a two-element orbit of canonical marks.
The field acting trivially on the Sylow group loses index at most
two to fix the mark and at most two through the scalar pairing.
Thus $k(B)\le4k(b)$. By Malle--Navarro, proof of Theorem~7.6
and Table~1~\cite{ref-71fc02a1}, nonprincipal unipotent three-blocks
of the triality group have defect zero.

As in the proof of
\textup{Proposition~\ref{clt:triality}}, the semisimple $3'$-label of $b$
therefore differs from the identity. Its dual
centralizer has derived type $A_2$
(Deriziotis--Michler, Table~2.1~\cite{ref-3440c9a0}). There are at most
$k(D)=m^2+8$ rational three-classes there by Sylow fusion,
at most three of which centralize the full root group since
$|Z(D)|=3$. Their unipotent caps are three and two, respectively.
This gives $k(B)\le8m^2+76<9m^2$ for $m\ge9$. At $m=3$
apply Ardito--Sambale, Theorem~19~\cite{ref-a9ab98e4}, to the defect of order $81$.

\phantomsection The exchanged binary $A_4^2$ packet. For row 8 of Kessar--Malle, Table~5 in $E_8$~\cite{ref-4d229e1d}, put $Q=q^2$,
$m=(Q-1)_2\ge8$. The rational form is ${}^2A_4(Q)$.
The packet is one block by Kessar--Malle, proof of Proposition~7.3~\cite{ref-ba9d4530}, with defect Sylow
in the rational Jordan group by
Ruhstorfer,
Proposition~6.1~\cite{ref-df62c549}. The connection kernel and rational cokernel
from the simply connected $A_4^2$ model have odd order.
On two hyperbolic unitary planes the Sylow group is
$D=T\wr C_2$, where $T=\langle u,v\mid
u^{2m}=v^2=1,\ vuv=u^{m-1}\rangle$.

Indeed $\mathrm{GU}_4(Q)$ embeds in $\mathrm{SU}_5(Q)$
with odd index via $g\mapsto\operatorname{diag}(g,\det(g)^{-1})$,
and the four unitary degree factors give $|D|=32m^2$.
The rotations $A=\langle u\rangle^2=C_D(D^4)$ are characteristic:
all fourth powers are rotations and they include $(u^4,1),(1,u^4)$.
On $A/2A$ the induced group is generated by the swap,
self-normalizing in $\mathrm{GL}_2(2)$. The kernel on $A/2A$
has two-power image on $A$; an automorphism fixing $A$
pointwise fixes $D/A$ because its action on $A$ is faithful.

The remaining derivations into $A$ form a two-group.
Thus $\Aut(D)$ is a two-group; \textup{Proposition~\ref{lv:ramification}}
gives $k(B)=k(b)$ for the actual odd field inertia.
For $x\mapsto x^{-Q}$ on two-power roots of unity, the
contributing cycles of lengths $1,2,4$ number $2,m-1,m/2$.
With $\mathcal P(u)=\prod_{j\ge1}(1-u^j)^{-1}$, the degree-five
coefficient in $\mathcal P(u)^2\mathcal P(u^2)^{m-1}
\mathcal P(u^4)^{m/2}$ is $m^2+12m+24$.
Multiplication of all eigenvalues by $-1$ interchanges the
two determinant choices, preserving the partitions.

Hence
\[
                 \frac{k(B)}{\delta(B)}
              =\frac{m^2+12m+24}{64m^2}\le\frac{23}{512}.
\]

\begin{criterion}[Sufficient comparisons at the small primes]\label{exc:small}
In the following assertions every occurrence of a field or diagonal
index refers to the ramification group of the selected component
block, in the prescribed central character. After the proper-Levi
exit, consider the following sufficient local comparisons.
The ordinary three-block conclusion is collected at the end of
Section~\ref{ext:three}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At two, assume the principal and nonprincipal nonabelian
comparisons for $G_2,{}^3D_4,F_4,E_6,{}^2E_6,E_7$. In the
first two types the nonprincipal case suffices if $D$ has a
cyclic central subgroup with metacyclic quotient
(Sambale, Theorem~2~\cite{ref-c999fb84}).

In $F_4$ the isolated $A_2$ times short $A_2$ row requires
an upper ratio at most $1/4$; in $E_7$ the isolated
$A_5A_2$ row requires at most $105/128$, and the two
nonprincipal unipotent rows require dihedral defect and
$k(B)=a/4+3$, $a=\max((q-1)_2,(q+1)_2)$.
In the
disconnected $E_6$ table the required upper ratios in rows
$1,7;\ 3,9;\ 5,11$ are $9/64,2457/4096,18/64$,
respectively. For the first pair it suffices to identify the
three-factor lower comparison and bound the ramification index
by three.

If a factor has count $K$ and defect order $d$, the
cyclic permutation contributes $(K^3+8K)/3$ by Clifford theory;
$K/d\le1/2$, $d\ge16$, give the stated ratio.
The rational three-cycle and transposition forms of $A_2^3$
(rows $2,8$ and $6,12$) each require their own return
and, for a split series, the assignment to its primitive summands.
In $E_8$ the two nonprincipal unipotent blocks of nonabelian
defect have order $4a^2$, $a=\max((q-1)_2,(q+1)_2)$;
a sufficient upper bound is $(a^2+12a+44)/3$.

In the nonidentity table the upper ratios for $A_8$, maximal
$E_6A_2$, and separate $A_4^2$ are at most
$519/262144,\allowbreak3/4,\allowbreak(11/128)^2$. The two smaller $E_6A_2$ blocks
in rows 4 and 6 require the cyclic-central-subgroup criterion
with metacyclic quotient on their own defect groups.
\item At three, assume for the nonidentity $F_4$ rows of
An--Hiss--L\"ubeck,
Tables~2, 3, 5, 6, 8, 10~\cite{ref-0f125a89} the upper coefficients
$126,228,156$ times $(m/3)^4$ in types $B_4,A_3A_1,C_3A_1$,
and $52,76$ times $(m/3)^3$ in types $B_3/C_3,A_3$;
the two defect orders are $3m^4,3m^3$.

Include the principal comparisons in $F_4,E_6^\pm,E_7$
(an exceptional graph--field coset can occur in $F_4$).
In $E_6^\pm$ the nonprincipal matched unipotent
$D_4$-cuspidal row on the simple quotient has defect order
$m^2$ and lower count $(m^2+9m+72)/18$;
the upper cost at most four suffices for $m\ge9$, and defect
nine is covered at $m=3$. The unmatched $A_5$-cuspidal
row has cyclic defect.
For $E_6^\pm$ at the isolated involution $A_5A_1$, rows
13 and 14 require $240x^6<2187x^6$ and
$144x^4<243x^4$, respectively, $x=m/3$; row 15 is cyclic.

For $E_7$, the required nonidentity upper coefficients in rows
$3,5,6,12,14$ are $11760,5712,114,10032,228$, with
powers of $x$ respectively $7,7,4,7,4$ and defect
coefficients $19683,19683,243,19683,243$.
The nonprincipal unipotent $D_4$-cuspidal row requires the
ordinary support and ramification bound $64x^3<3m^3$.
At $q=4$ the complementary triple
$(z,z^4,z^7)$ for a primitive ninth root $z$ is rational up
to a three-cycle and gives a triality centralizer.

It must be
included along with the split triples. For $E_8$ require
the ternary field factors and the three smaller-block coefficients
displayed after \textup{Proposition~\ref{exc:fiveproper}}, and
$536x^4<9m^4$ in the nonprincipal unipotent $D_4$-cuspidal
block. For the abelian three-blocks either verify rank at most
five or supply the individual toral estimate in the higher ranks.
\item At five, in the matched $E_6^\epsilon$ rows the identity
and $A_5A_1$ require the upper coefficients $930t_\epsilon$
and $1028t_\epsilon$ on $x^6$, $x=m/5$,
$t_+=32,t_-=16$, with defect $5m^6$.

In $E_7$ the
matched isolated types $E_7,D_6A_1,A_7,A_5A_2$ require
upper coefficients $12232,20384,25400,60720$ on $x^7$;
the defect is $5m^7$. The disconnected $A_7$ normalizer
and the order-three mark in the last row require their actual
diagonal--field comparison.
\end{enumerate}
\end{criterion}

\subsection{Individual two-blocks in exceptional type}\label{exb:exceptional}
Take $q$ odd. Let $U$ be the natural simply connected group and
$S$ its simple central quotient. We work in a fixed central
character of the group $X$ of Criterion~\ref{exc:small}(i).
After Fong--Reynolds write $N=QZ$, $Q=[N,N]$, for the
preimage of $S$, with $Q$ the pertinent central quotient of $U$.
In the sector of $\lambda\in\Irr(Z)$, replacing $uz$ by
$u\lambda(z)$ identifies the block algebra with the compatible
summand on $Q$. For odd central kernels, inflation recovers the
kernel-trivial summand of $U$. The two-part of the natural centre
has to be divided out before using the defect on $S$. This issue
arises in type $E_7$. The exceptional Schur cover of $G_2(3)$
is already covered by \textup{Theorem~\ref{soc:other}}.

\begin{lemma}\label{exb:local}
Let $b$ be the stable component block in its central sector,
$D$ its defect group, and $E\le A\le\Out(D)$ the lower and
upper marked automizers. The following bounds apply to each
covering block:
\[
 k(B)\le t\,k(b),\;
 t=[X:X[b]]\le |A|\le|\Out(D)|_{2'}.
\]
If $X/N$ is cyclic, $t$ is at most the order of a nilpotent
odd subgroup of $A$. Under the same cyclicity hypothesis, an
embedding $A\hookrightarrow\mathrm{GL}_4(2)$ bounds $t$
by fifteen.
\end{lemma}
\begin{proof}
In \textup{Proposition~\ref{lv:ramification}} the quotient contribution is
$[A:E]$ and the scalar contribution injects in
$\operatorname{Hom}(E,\mathbb C^\times)$.

Both $E$ and $A/E$
have odd order. When $X/N$ is cyclic the ramification quotient
$X/X[b]$ is cyclic, so the scalar contribution is fixed under
conjugation by the marked normalizer. Invariance of the pairing
under simultaneous conjugation shows that its characters kill
$[E,A]$. This gives $t\le|A/[E,A]|$. This last group is
nilpotent of class at most two: its subgroup $E/[E,A]$ is central
and its quotient $A/E$ is cyclic. Choose an inclusion-minimal
subgroup $Y\le A$ supplementing $[E,A]$.

Its intersection
with $[E,A]$ is contained in $\Phi(Y)$, since any maximal
subgroup missing an element of that intersection would still
surject. Hence $Y/\Phi(Y)$ is nilpotent and the finite group
$Y$ is nilpotent. We have $t\le|Y|$. In
$\mathrm{GL}_4(2)$ the only odd primes are $3,5,7$ with
three-part nine. An element of order five is irreducible and has
centralizer of order fifteen; one of order seven has constituents
of dimensions three and one and has centralizer of order seven.

The Sylow groups at five and seven are cyclic of prime order.
A nilpotent odd subgroup involving either prime centralizes such
an element, which proves the last assertion.
\end{proof}

\phantomsection Principal blocks. \begin{theorem}\label{exb:principal}
Let $S$ be a simple group $E_6^\epsilon(q),E_7(q),E_8(q)$
or $F_4(q)$, with $q$ odd. Let $X$ be a central odd extension
of $S\le J\le\operatorname{Aut}(S)$ with $[J:S]$ odd.
For any block $B$ over the principal $2$-block of the natural
component, in any compatible central character, one has
\[
 k(B)=k(B_0(S)),\;
 \frac{k(B)}{|D_B|}\le
 \begin{cases}
 1/2&E_6^\epsilon,E_7,\\
 1/64&E_8,\\
 37/128&F_4 .
 \end{cases}
\]
\end{theorem}
\begin{proof}
The principal block of the component kills its odd centre, so
we can quotient by that centre. The group $S$ is then embedded
as a normal subgroup and $[X:S]$ is odd.

Each odd field coset
contains a representative centralizing a Sylow $2$-subgroup:
a same-type subfield of odd degree has the full $2$-part by
the order formula. In twisted $E_6$, for odd degree $d$
and $q=q_0^d$, take the root $\tau F_{q_0}$ of
$\tau F_q$. For the diagonal cosets in $E_6$ one can avoid
any Weyl enumeration. A Sylow $2$-subgroup $P$ normalizes a
rational maximal torus in the adjoint group: the number of
rational maximal tori is a power of the odd defining prime,
by Steinberg's theorem, as used in
Bonnaf\'e--Dat--Rouquier, proof of Proposition~3.4(d)~\cite{ref-8af432a8}.

The torus surjects onto the adjoint quotient by $S$, by Lang
on its connected preimage in the simply connected group. The
product of the $P$-conjugates of a representative in this
abelian torus centralizes $P$ and realizes its $|P|$-th power
in the diagonal quotient. This gives every odd diagonal coset.
In $E_7$ odd outer groups have only field image; in $F_4,E_8$
there is no diagonal or graph part at odd $q$.
Centralizing representatives on the same $P$ can be multiplied,
so the assertion holds for every actual mixed subgroup as well.

The canonical character of a principal maximal pair is trivial. Such representatives therefore lie in the kernel of the scalar pairing, so \textup{Proposition~\ref{lv:ramification}} gives
$k(B)=k(B_0(S))$ in every prescribed upper sector.

Let $H$ be the adjoint finite group. In $E_6^\epsilon$ it is
itself an odd diagonal extension, so $k(B_0(H))=k(B_0(S))$.
In $E_7$ it has index two over $S$. The principal block
is the unique block above $B_0(S)$ and each restriction has at
most two constituents, giving $k(B_0(S))\le2k(B_0(H))$.
For $E_8,F_4$, $H=S$.

The dual of $H$ is simply connected. Its semisimple
centralizers are connected, so stable geometric $2$-element
classes give single rational classes by Lang's theorem. With
$v=\epsilon q$ in $E_6^\epsilon$, $v=q$ otherwise, the
number of such classes is
\[
 \frac1{|W|}\sum_{w\in W}|\det(vI-w)|_2 .
\]
Indeed stable orbits of the torus's $2$-power torsion under $W$
are counted by summing the fixed points of a Frobenius return
over $W$; each stable orbit contributes $|W|$ to that sum.
In unitary $E_6$ the diagram acts as $-w_0$, giving the
displayed signed convention.

Ordinary Jordan decomposition and the
principal block's inclusion in the $2$-series of one bound its
count by this average times a uniform bound for the number of
unipotent characters in a connected centralizer.

For simply laced subsystems of rank $s\le8$, that bound is
$2^s$. Type $A_j$ has $p(j+1)\le2^j$ unipotents in both
forms, where $p(n)$ is the partition number. The maxima over
the forms of $D_4,\ldots,D_8$ are $14,20,42,65,120$;
triality has eight. The $E_6,E_7,E_8$ counts are $30,76,166$.
Multiply over Frobenius orbits of factors; a central torus adds
no labels. In $F_4$ the ambient count is 37, and the maxima
for proper irreducible subsystems of ranks $1,2,3,4$ are bounded
by $2,6,12,25$. No $G_2$ subsystem can occur since its ratio
of squared root lengths is three. Thus reducible subsystems give
at most 36. See Malle, Section~6, Table~1~\cite{ref-c80f2efd}, and for triality
Deriziotis--Michler~\cite{ref-3440c9a0}.

Set $m=\max((q-1)_2,(q+1)_2)$. In the characteristic polynomial
of $w$, each cyclotomic degree contributes at most $m$ to the
determinant bound. Apart from the one linear factor at which
the larger of $(v-1)_2,(v+1)_2$ occurs, each degree contributes
at most two. This gives $m^s$ in rank $s$.
In $E_6^\epsilon$ with $(v+1)_2=m$, the $-1$ eigenspace
has dimension at most four. Indeed an element negating a subspace
of codimension at most one would be an involution; it is conjugate
into the index-27 parabolic $W(D_5)$.

In that subgroup it fixes
the complementary line and cannot be minus the identity on the
five-dimensional space of even signed permutations. Here the bound
is consequently $4m^4$. The simple Sylow orders are
$128m^6$ or $512m^4$ in the two $E_6$ cases,
$512m^7$ in $E_7$, $16384m^8$ in $E_8$, and
$128m^4$ in $F_4$, by their fundamental degrees.
The stated ratios follow for all $q$.
\end{proof}

For $E_7(q)$ the other two unipotent blocks have a shorter
individual comparison. The defect on the simply connected group
is dihedral of order $2m$, by
Kessar--Malle,
Table~10~\cite{ref-ba9d4530} and
Ruhstorfer,
case~(i) of Lemma~7.1 in the proof of Lemma~7.2(b)~\cite{ref-df62c549}. The quotient by its central involution
has dihedral defect of order $m$, including order four.
Every allowed odd upper extension preserves the defect group of
the covered block. Brauer's dihedral count (Sambale, Theorem~8.1~\cite{ref-b81a7ab0}) therefore gives
$k(B)=m/4+3$ on the specified upper block.

\phantomsection The small rank groups. For $S=G_2(q),{}^3D_4(q)$, write $m=\max((q-1)_2,(q+1)_2)$.
The Sylow order and the principal count are respectively
\[
                 4m^2,\;
                 9+2m+(m^2/4-1)/3 .
\]
See Malle,
Proposition~6.1(a) and proof of Proposition~6.2~\cite{ref-8643dc5c}. In either
type the count at odd index is unchanged. In $G_2$ a
same-type subfield of odd degree has the full two-part.
In characteristic three the exceptional graph--field generator
squares to the ordinary field map, so only the latter is needed
at odd index. In the triality group write $q=r^f$,
$f=2^a u$, $u$ odd.

The $r^{2^a}$-power Frobenius
generates the odd subgroup of the cyclic outer group of order
$3f$ and fixes $G_2(r^{2^a})$ pointwise. This group has the
same Sylow two-order as $S$. The principal mark is trivial, and
the maximal-pair argument in \textup{Theorem~\ref{exb:principal}}
applies.

For $G_2$ the only nonidentity isolated odd label centralizes a
signed $A_2$, and its defect group is a Sylow group of the signed
degree-three special group (Kessar--Malle, Lemma~6.13 and Table~9~\cite{ref-4d229e1d};
Ruhstorfer,
proof of Lemma~14.6~\cite{ref-df62c549}). The determinant embedding from general degree
two has odd index $q^2(q^2+\epsilon q+1)$. The Sylow group is
semidihedral or $C_m\wr C_2$; the latter modulo its diagonal
cyclic centre is dihedral. For a proper Levi of semisimple rank
one, the intersection of its defect with the rational one-dimensional
central torus is cyclic and the quotient embeds in a rank-one
rational group with dihedral or quaternion Sylow two-groups.

Toral defects here are abelian of rank at most two.
The defect-preserving equivalence of Bonnaf\'e--Dat--Rouquier, Theorem~7.7~\cite{ref-8af432a8} suffices for this
defect-type check. In ${}^3D_4(q)$ each nonabelian defect group of
less than Sylow order has a cyclic central subgroup with metacyclic
quotient, as shown above in the binary principal series for the
wreathed and semidihedral groups of An, p.~274~\cite{ref-cc7b79cd},
and the central product of Deriziotis--Michler,
Proposition~5.3(b)~\cite{ref-3440c9a0}.
The Sylow normalizer equals the Sylow group (Schulte,
Proposition~5.11(iii)~\cite{ref-ac735dbe}), so the principal block is the unique
one of full defect.

The abelian case follows from the argument for $2$-blocks
in Section~\ref{sec:abel}. In the remaining cases apply
Sambale, Theorem~2~\cite{ref-c999fb84}
to the upper block with its actual defect group. Suzuki,
small and large Ree, the Tits derived group and the small
exceptional presentations are covered by \textup{Theorem~\ref{soc:other}}.

\subsubsection{Isolated factors of type $A_2$}\label{exb:a2}

For an isolated odd semisimple parameter $s\ne1$ the connected
dual root systems in the three types are $A_2^2,A_2^3,A_5A_2$,
respectively.  In type $E_6$ the rational factor orbits have
lengths $1+1+1$, $3$, or $2+1$. The disconnected $D_4$ parameter
belongs to the computation in Subsection~\ref{exb:dis}.  Use the group $H=G(s)$
in Ruhstorfer,
Lemmas~2.2--2.4 and~2.6~\cite{ref-df62c549} and denote its finite rational connected part by
$H_0$.  Those lemmas give a bijection on the entire ordinary
two-series, and give its block counts.

The local two-series consists
of the characters above the principal block of $H_0$ twisted by
the linear character corresponding to the dual central element $s$.
This character is $H$-invariant by duality and extends if $H/H_0$
is cyclic. All the factors of $H_0$ here have type $A$, for which
the unipotent two-series is the principal block, also in the unitary
case. In the $F_4$ row
the proof of
Kessar--Malle, Proposition~7.3~\cite{ref-ba9d4530} gives the equality of full ordinary counts
and the Sylow defect isomorphism directly on the group with the
dual root datum to $C(s)$.

Here both ordinary two-series are single blocks, so the same
character count also follows from the proof of Malle,
Lemma~4.4~\cite{ref-c80f2efd}.
The two $A_2$ systems are of different root lengths and rationally
fixed separately.

We will use the ordinary principal-block restriction map across
an odd central isogeny. Write $M$ for the image of the rational
simply connected product in $H_0$. Its central kernel and the
diagonal quotient $H_0/M$ are odd in the present cases. Take
$P\in\operatorname{Syl}_2(M)$ in a torus normalizer of $H_0$.
The rational maximal torus maps onto $H_0/M$ by Lang's theorem,
and its odd part centralized by $P$ still surjects by coprime
averaging. Therefore $H_0=M C_{H_0}(P)$, and Alperin--Dade
gives a restriction bijection from the principal block of $H_0$
to that of $M$.

Inflation to the rational simply connected product
now gives exactly the tuples of principal-block characters of its
factors. These ordinary restriction and inflation maps commute
with automorphisms transporting the factors.

For a rational factor $\operatorname{SL}_3^\eta(v)$ write $D_3$
for its Sylow order and $K_3$ for its principal count. One has
$K_3/D_3\le1/2$ and $D_3\ge16$. In fact put $Q=\eta v$. If
$A=(Q-1)_2\ge4$ the ratio is $(A^2+12A+8)/(12A^2)\le3/8$.
Otherwise with $A=(Q+1)_2\ge4$ the ratio is $(2A+8)/(8A)$.
These follow from the degree-three Green partition count, since
the scalar two-group acts freely on degree-three labels. The Sylow
group is $C_A\wr C_2$ in the first case and semidihedral of order
$4A$ in the second. The determinant correction identifies it with
a Sylow subgroup on two coordinates by adjoining the inverse
determinant on the remaining coordinate.

In $F_4$ the whole isolated series is a single block, of ratio
at most $(1/2)^2$. A defect group is the indicated product of
two wreathed or semidihedral groups, by Ruhstorfer, Proposition~6.1.
For a product of $j\le3$ such groups the odd part of its automorphism
group is at most $(j!)_{2'}$. Indeed each factor has cyclic centre
inside its Frattini subgroup and nonabelian dihedral quotient by
that centre. It is directly indecomposable and its automorphism
group is a two-group, since the kernel of the actions on centre
and quotient embeds in a group of central homomorphisms.

By
Remak's theorem an automorphism of the product is a factor
permutation followed by factor and central automorphisms; central
automorphisms act trivially modulo Frattini. Thus $k(B)=k(b)$ in
the $F_4$ case independently of the order of the field stabilizer.

In the separate-factor $E_6$ row, $H/H_0=C_3$ permutes the three
rational factors. There is one block on each side. Write $K,D$
for their common counts $K_3,D_3$. The restriction bijection just
proved realizes its conjugation as three actual transports of the
three sets of size $K$. The third power is inner in $H_0$, hence
the product of the three transports is the identity on each
coordinate. Exactly $K$ tuples are fixed, and the other $K^3-K$
tuples have orbits of length three.

Cyclic Clifford theory and
the whole-series cardinality bijection give
\[
 k(b)=3K+(K^3-K)/3=(K^3+8K)/3.
\]
This step only uses ordinary restriction for the permutation
calculation. The actual external diagonal--field action costs
at most three, since $P$ is the product of the three rank-two
Sylow groups. Hence $k(B)\le K^3+8K\le D^3/8+4D<D^3=|P|$.
In the three-cycle row the rational connected part has one
factor over $q^3$, and the component $C_3$ acts by an odd field
automorphism up to inner action.

It centralizes a Sylow two-group
after inner correction by the subfield order formula. Therefore
the local total is $3K_3$. There are three equal-sized global
blocks permuted by diagonals by
Ruhstorfer,
proof of Lemma~8.1~\cite{ref-df62c549} and
Kessar--Malle,
Remark~6.8~\cite{ref-ba9d4530}. Each has count $K_3$, using equality of the two
whole-series counts. For the $2+1$ rational orbit the local group
is connected, the count is the product $K_{3,1}K_{3,2}$, and the
defect group is the corresponding product.

The defect realizations
are Ruhstorfer, Proposition~6.1 and Corollary~12.12~\cite{ref-df62c549}, the latter
being necessary in the three-cycle case. Both the three-cycle and the transposition cases have
effective odd cost one by the automorphism bound above.
For the separate factors the displayed estimate gives
$k(B)/D^3\le1/8+4/16^2=9/64$.
For two rational factors the parameters are $q^2,-\epsilon q$.
At $q^2\equiv1\bmod8$ the first degree-three ratio is at most
$7/32$, giving $7/64$ for their product; for one factor over
$q^3$ the ratio is at most $1/2$.

Thus the bounds distinguish
the three separate factors, the three-cycle and the transposition
of Kessar--Malle, Table~3~\cite{ref-4d229e1d},
respectively rows $1,7$, $2,8$ and $6,12$.

\subsubsection{The disconnected $D_4$ centralizer in $E_6^\epsilon$}
\label{exb:dis}
\begin{theorem}\label{exb:d4bound}
Let $q=r^f$ be odd, $\epsilon=\pm1$, $q\equiv\epsilon\bmod 3$, and
let $U=E_{6,\mathrm{sc}}^\epsilon(q)$ have simple quotient $S$.
Suppose $Z$ is a central odd-order subgroup of $X$,
$S\le X/Z\le\Aut(S)$, and $N=QZ$ is the inverse image of $S$,
where $Q$ is a perfect central quotient of $U$.
Assume $[X:N]$ odd. Let $B$ be a $2$-block of $X$ covering
a block of $N$ whose component block lies in one of the indicated
families of Kessar--Malle, Table~3, including the Ennola forms.
Put $m=\max((q-1)_2,(q+1)_2)\ge4$, $a=(q-\epsilon)_2$.
For a defect group $P$ of $B$ the following bounds hold.
\[
\begin{array}{c|c|c}
\text{numbered rows}& |P|& k(B)/|P|\\ \hline
3,\ 9 &64a^2m^4& \le 2457/4096\\[2pt]
5,\ 11&4m^2&\le \bigl(9+2m+(m^2/4-1)/3\bigr)/(4m^2)
                 \le 18/64 .
\end{array}
\]
\end{theorem}

\phantomsection The ordinary lower series. Fix a block $b$ of $N$ below $B$. Fong--Reynolds correspondence
replaces $X$ by $I=I_X(b)$, preserving the ordinary count and
defect. In an odd-index extension the defect of an upper block can be
chosen to be a defect group of its lower block. For the selected
$\lambda\in\Irr(Z)$, the $\lambda$-sector of $N$ is the
$\lambda|_{Q\cap Z}$-sector of $Q$. Indeed replace each central factor
$z$ in $q_0z$ by the scalar $\lambda(z)$. Inflation from $Q$
to $U$ then selects a block $\widetilde b$ of the same count and
defect, since the kernel is central of odd order.

Let $s$ be the order-three dual label, $\mathbf L$ the rational Levi
dual to $C^\circ_{\mathbf G^*}(s)$, $L=\mathbf L^F$, and $H$
the rational points of the disconnected subgroup $\mathbf G(s)$
of Ruhstorfer, \S2.2~\cite{ref-df62c549}. Here $H/L$ is cyclic of order three.
The ordinary character bijection of
Ruhstorfer, Lemma~2.3~\cite{ref-df62c549}, identifies the entire set $\mathcal E_2(U,s)$ with
the characters of $H$ above $\mathcal E_2(L,s)$. The central dual label
on $L$ twists $\mathcal E_2(L,1)$ by a linear character. Ordinary
Clifford theory therefore gives
\begin{equation}\label{exb:whole}
 |\mathcal E_2(U,s)|\le3\,|\mathcal E_2(L,1)|.
\end{equation}
In rows 3 and 9 the split series $\mathcal E_2(U,s)$ consists
of one block by Kessar--Malle, Table~3 and
Proposition~4.

3~\cite{ref-4d229e1d}. In rows 5 and 11 the
triality series consists of three blocks by the correction in
Kessar--Malle, Remark~6.8~\cite{ref-ba9d4530}. The diagonal
group of order three has trivial block stabilizer in these triality
series by Ruhstorfer, Lemma~2.5 and the proof of Lemma~8.2 in
the preprint version~\cite{ref-df62c549}. Thus the three blocks
are conjugate and have the same ordinary count.
This use of \eqref{exb:whole} requires only an
ordinary bijection for the component.

\phantomsection Split rows. The connected central torus of $\mathbf L$ has rational order
$(q-\epsilon)^2$. Its entire algebraic centre is connected.
Indeed the torsion of the character lattice modulo the Levi root lattice
has order dividing three, since the simple roots of a geometric Levi
span a direct summand of the $E_6$ root lattice. On the other hand
every component of the centre is represented in the centre of the
derived group of type $D_4$, of order four. Lang's theorem thus gives
$J=L/Z(\mathbf L)^F=D_{4,\mathrm{ad}}^+(q)$. The classical
two-series theorem of Cabanes--Enguehard, Theorem~21.14~\cite{ref-b90d1328},
gives $\mathcal E_2(L,1)=\Irr(B_0(L))$. Here $|P|=|L|_2=64a^2m^4$
by the numbered torus and relative Weyl group in Table~3.

For a central $2$-subgroup $D$ of a finite group $V$ we use
$k(B_0(V))\le |D|k(B_0(V/D))$. To see this, work over a splitting
complete discrete valuation ring and specialize the principal block at
each linear character of $D$. The algebra is an integral direct
summand of the specialized group algebra, free over the valuation
ring. Its special fibre in each case is the principal block algebra of
$V/D$, since all $2$-power roots of unity reduce to one.

The generic centre dimension is at most the special centre dimension
by the linear equations for commutation. The latter is $k(B_0(V/D))$,
by reduction of class sums and block idempotents. Sum over $\Irr(D)$.
The central odd part is trivial on principal-block characters. Applying
these facts to $Z(\mathbf L)^F$ gives
\[
 \frac{k(B_0(L))}{|L|_2}\le\frac{k(B_0(J))}{|J|_2}.
\]
The map $V=\mathrm{SO}_8^+(q)\to J$ has kernel and cokernel of
order two. Clifford theory above the index-two image and inflation to
$V$ give $k(B_0(J))\le2k(B_0(V))$, with $|J|_2=|V|_2=64m^4$.

For completeness, the positive-sign special orthogonal rank-four
two-series count has upper bound
\[
 K(m)=\frac{m^4+48m^3+512m^2+3456m+9600}{192}.
\]
The coefficient can be recovered from the rational orthogonal
parametrization of Vinroot, \S\S4--6~\cite{ref-ad185ba9}. Put
$T(t)=\prod_{j\ge1}(1-t^j)^{-1}$,
$O=T(t)^2\sum_{j\in\mathbb Z}t^{j^2}$, and $D=T(t^2)$.
The two sign eigenspaces contribute
\[
 (O^2+7D^2)/4\equiv 2+2t+12t^2+28t^3+90t^4\pmod{t^5}.
\]
This includes the two special-orthogonal classes when both sign
eigenspaces are absent and the splitting of degenerate symbols.
The remaining reciprocal orbits contribute
$T(t)^{m/2-1}T(t^2)^{m/4}T(t^4)^{m/4}$ through degree four.

For $q\equiv1\bmod m$ every remaining orbit has positive Witt sign,
and the fourth coefficient of the product is $K(m)$.
When the two sign eigenspaces together have negative Witt sign,
their factor is $(O^2-D^2)/4$. The positive factor exceeds it by $2D^2$,
which is supported in even degrees. When $q\equiv-1\bmod m$,
an orbit $\{\zeta,\zeta^{-1}\}$ with $\zeta^m=1\ne\zeta^2$ and
multiplicity $j$ has Witt sign $(-1)^j$ and degree $j$,
while the orbits of higher order have even degree and positive sign.

The two sign eigenspaces therefore together have negative Witt
sign only when the orbits $\{\zeta,\zeta^{-1}\}$ contribute odd
degree. At total degree four the sign eigenspaces then have odd
degree as well, where the positive and negative factors have equal
coefficients. This gives the same fourth coefficient $K(m)$ in both
congruences.
Since $K(m)/m^4$ decreases and $K(4)=182$, \eqref{exb:whole} yields
\begin{equation}\label{exb:split}
 \frac{k(b)}{|P|}\le\frac{6\cdot182}{64\cdot4^4}
 =\frac{273}{4096}.
\end{equation}

\phantomsection Triality rows. The central isogeny $[\mathbf L,\mathbf L]\times Z^\circ(\mathbf L)
\to\mathbf L$ has kernel in the centre of the simply connected
derived group of type $D_4$. Triality cycles the three nonidentity
elements of this centre. Thus on the kernel $F-1$ is bijective,
giving trivial rational kernel and cokernel. Consequently
$L={}^3D_4(q)\times Z^\circ(\mathbf L)^F$, with the second
factor of odd order $\Phi_3(q)$ or $\Phi_6(q)$.
The unipotent two-series is the principal block for the triality group,
by An, proof of (3G)~\cite{ref-cc7b79cd}.

Its size, in the notation here, is
\begin{equation}\label{exb:trial}
 K_{\mathrm{tr}}(m)=9+2m+(m^2/4-1)/3
 \;\text{Malle, Proposition~6.1(a)~\cite{ref-8643dc5c}.}
\end{equation}
Divide \eqref{exb:whole} by three, using the three equal lower blocks, to
obtain $k(b)\le K_{\mathrm{tr}}(m)$. The defect order is
$|C_{\mathbf G^*}(s)^F|_2=|{}^3D_4(q)|_2=4m^2$ by Kessar--Malle,
Table~3, Lemma~4.2, Proposition~2.7(c) and the proof of
Proposition~4.3~\cite{ref-4d229e1d}. See also Kessar--Malle,
Supplement, Lemma~4(b)~\cite{ref-4d229e1d}. In particular the
upper bound for $k(b)/(4m^2)$ decreases with $m$, starting
at $18/64$.

\phantomsection The marked torus in the split rows. For the numbered line of row 3 or 9 let $T$ be its rational maximal
torus, $A=T_2$, and $\theta\in\Irr(T)$ the character dual to $s$,
of order three. The $1$ in the Jordan-label column is the
unipotent label of this character. The torus $T$ in the numbered
line is distinct from the central torus of $\mathbf L$.
The input about Brauer pairs is
Kessar--Malle, Proposition~2.7, Lemma~4.2(a) and proof of Proposition~4.3~\cite{ref-4d229e1d}:
$C_U(A)=T$, and the pair $(A,b_T(\theta))$ is normal in a
maximal pair $(P,c_P)$ for the numbered block. In particular
$P\le N_U(T,\theta)$, $P\cap T=A$. We derive the restriction
of the canonical character explicitly.

Since $C_U(P)=C_T(P)$, the relative Brauer map for $P$ on $kT$,
where $k$ has characteristic two, sends
\[
 e_\theta=\frac1{|T_{2'}|}
   \sum_{t\in T_{2'}}\overline{\theta(t)}^{-1}\,t
 \;\text{to}\;
 \frac1{|C_{T_{2'}}(P)|}
   \sum_{t\in C_{T_{2'}}(P)}\overline{\theta(t)}^{-1}\,t .
\]
Here $\overline{\theta(t)}^{-1}$ denotes the image of
$\theta(t^{-1})$ in the residue field $k$. The Brauer map retains
the fixed terms, and both odd denominators equal one in $k$.
The result is the primitive block idempotent of the abelian group
$C_T(P)$ for the restricted character. Normality of the subpair
therefore identifies it with $c_P$. The canonical character on
$P C_U(P)$ kills $P$ and restricts to
$\theta|_{C_T(P)}$. It is linear of order dividing three.
This last conclusion concerns the particular maximal pair above the
numbered line.

For an odd central quotient of $U$, the preimage of the image of
$P$ is the direct product of $P$ with the kernel. Each element
of the quotient centralizing the image of $P$ centralizes $P$
on lifting, by uniqueness of the $2$-element in each such fibre.
The selected canonical character is trivial on the quotient kernel,
as its central block idempotent survives the Brauer map. In $N=QZ$
let $\eta$ be the canonical character on $M=P C_N(P)$.
It is the compatible product of the descended character and $\lambda$.
We have proved the precise bound
\begin{equation}\label{exb:mark}
 \eta(1)=1,\;
 \eta(P C_Q(P))\subseteq\mu_3,\;
 M\cap Q=P C_Q(P).
\end{equation}
The external scalar $\lambda$ can have arbitrary odd order.

\phantomsection An actual return for the field projection. Write $\mathcal A=I/N\le\Out(S)$, and $F_I$ for its image
modulo inner-diagonal automorphisms. The diagonal group has order
three. In split type the graph-field quotient is $C_f\times C_2$;
in twisted type the prime-field power generates $C_{2f}$, its
$f$-th power inducing the graph involution. Thus $F_I$ is cyclic
of odd order and a power of a prime-field generator induces a generator
of $F_I$. The inverse image $\Omega$ of $F_I$ in $\Out(S)$
is abelian: the odd group $F_I$ centralizes the diagonal group and
the quotient by that central subgroup is cyclic.

Choose the prime-field representative in rational coordinates for the
numbered torus. Namely, by Lang take its Frobenius on a pinned model to
be $\operatorname{Int}(n_w)\gamma^\delta\operatorname{Fr}_q$,
with $\gamma$ the diagram involution and $n_w$ a prime-field Tits
representative. Entrywise prime-field powers commute with this
Frobenius and act by scalar powers on $T$. Transport back changes
the field power only by an inner-diagonal automorphism: the transport
and its field conjugate differ by conjugation, rational in the
adjoint group since the two transported Frobenius maps agree.

Take a field power generating $F_I$. A further $2$-power fixes
$A$ pointwise and fixes $\theta$, since the unit group modulo
$\exp(A)$ and $\Aut(\mu_3)$ are $2$-groups; it still generates
the prescribed odd projection.

Call this automorphism $\alpha$. For $u\in P$ the elements
$\alpha(u)$ and $u$ induce the same automorphism of $A$.
Thus $\alpha(u)u^{-1}\in C_U(A)=T$. Both $P$ and $\alpha(P)$
are Sylow subgroups of $TP$, and a conjugator can be taken in $T$.
With this correction $\alpha$ normalizes $P$, fixes $A$
pointwise, preserves $\theta$ and induces the identity on $P/A$.
The automorphisms of $P$ fixing $A$ and $P/A$ pointwise
form a $2$-group: their discrepancies on a transversal form a
subgroup of a product of copies of the abelian $2$-group $A$.
A further $2$-power consequently centralizes $P$, still preserving
$\theta$ and generating $F_I$ modulo diagonals.

Let $C\le\Omega$ be the cyclic group generated by this corrected
outer class. It projects onto $F_I$, so $[\Omega:C]\le3$.
Define $Y\lhd I$ by $Y/N=\mathcal A\cap C$. Then $Y/N$
is cyclic, $[I:Y]\le3$, and every element of $Y/N$ has an
actual representative centralizing $P$ and stabilizing $\eta$.
Indeed take a lift in $Y$ and correct it by $Q$ so its action on
$S$ agrees with a power of the corrected automorphism. The latter
descends to $Q$, since the natural centre is cyclic of order
three.

Two automorphisms of the perfect group $Q$ agreeing on
$S$ coincide, as their difference is given by a central
homomorphism. The actual lift centralizes $Z$, proving the claim
also on the prescribed external character. Intersecting with $C$
allows a mixed return even if the chosen pure field representative
itself lies outside $\mathcal A$.

\phantomsection The individual covering block. Use \textup{Proposition~\ref{lv:ramification}} with
$T_0=N_G(P)_\eta,\ H_0=T_0\cap N,\ K=T_0\cap P C_G(P)$ and
$M=P C_N(P)$. Write $K_0$ for the left kernel of the canonical
pairing on $K\times H_0$. Then $G[b]=NK_0$, and
\begin{equation}\label{exb:ram}
  k(c)\le[G:G[b]]\,k(b),\; k(c)=k(b)\;\hbox{if }G=G[b]
\end{equation}
for every covering block $c$.

In the split rows apply the formula in $G=Y$.
The corrected field representatives give $Y=NK$.
For $x\in K,\ y\in H_0$, the linear character $\eta$ extends
linearly to $M\langle y\rangle$, since it is $y$-invariant and
the quotient is cyclic. The definition of the pairing on that extension
gives $\langle\!\langle x,y\rangle\!\rangle_\eta
=\eta([x,y])^{\pm1}$, the sign depending on convention.
Write $y=u z$, $u\in Q,\ z\in Z$. Then $[x,y]=[x,u]\in M\cap Q$,
since $Q=[N,N]$ and $Z$ is central. By \eqref{exb:mark} every pairing
value has cube one.

Hence $Y/Y[b]$, a quotient of $K/K_0$, has
exponent dividing three. It is cyclic, as $Y/N$ is cyclic, so its
order is at most three. Choose any block of $Y$ below the given
block of $I$; it covers the invariant block $b$. By \eqref{exb:ram}
it has at most $3k(b)$ characters. Its inertia and ordinary Clifford
theory cost at most $[I:Y]\le3$. Together with \eqref{exb:split}
this proves the first bound of \textup{Theorem~\ref{exb:d4bound}}.

In the triality rows the defect group has a characteristic subgroup
$A_1\simeq C_m^2$, the unique normal abelian subgroup of index four.
The quotient acts faithfully by a reflection and inversion; its
reduction on $A_1/2A_1$ is generated by a transvection
(Kessar--Malle, Supplement, proof of Lemma~4(b)~\cite{ref-4d229e1d}). Every automorphism of
$P$ induces an element in the normalizer of that transvection group
in $\mathrm{GL}_2(2)$, of order two. The congruence kernel on
$A_1$ is a $2$-group.

Automorphisms fixing $A_1$ pointwise
fix $P/A_1$ by faithfulness, and their errors on coset representatives
again form a $2$-group. Thus $\Aut(P)$ is a $2$-group.
For $G=I$, $H_0/M$ is the odd-order inertial quotient and
$T_0/K\le\Out(P)$ is an extension of it by a quotient of the odd
group $I/N$. Both are trivial. The pairing now gives $K_0=K$
and $I=I[b]$. \Eqref{exb:ram} proves $k(B)=k(b)$, finishing
the second bound by \eqref{exb:trial}.

\subsubsection{The $A_5A_2$ block in $E_7$}\label{exb:e7}
\begin{proposition}
Every block above the isolated nonidentity odd parameter in
$E_7(q)$ has $k(B)/\delta(B)\le105/128$.
\end{proposition}
\begin{proof}
The parameter has order three and occurs in characteristic different
from three. On the simply connected group its single block has the
ordinary count of the principal series of the dual-centralizer group
and Sylow defect there
(Kessar--Malle, Table~4 and
Proposition~5.3~\cite{ref-4d229e1d};
Ruhstorfer, Lemmas~2.2--2.4,~2.6
and Proposition~6.1~\cite{ref-df62c549}). The two factors have common rational sign
$\eta$. The index of their root lattice in the $E_7$ root lattice
is $\sqrt{6\cdot3/2}=3$; the preimage from simply connected
$A_5A_2$ has central kernel of order three.

The torus norm and
principal restriction argument of Subsection~\ref{exb:a2} therefore
gives the product $K_6K_3$ of the individual special-group counts.
Let $Q_i$ be the signed special Sylow subgroup in degree $i$.
The unique central involution lifts to $(-I_6,1)$. The lower
block on the simple group selects a subset of these ordinary
characters and has defect $P=(Q_6/\langle-I_6\rangle)\times Q_3$.
Both this group and its order refer to the quotient on which $B$
is actually defined.

Put $v=\eta q,\ a=(v-1)_2,\ h=(v+1)_2$ and
$T(z)=\prod_{i\ge1}(1-z^i)^{-1}$. With $D_i=|Q_i|$,
the order formula gives $D_6=2a^5h^3,\ D_3=a^2h$.
For $n=3,6$, the general-group two-series count is
\[
 L_n=[z^n]T(z)^aT(z^2)^{a(h-1)/2}T(z^4)^{ah/4}.
\]
Indeed, the exponents count orbits of two-power roots under the
map $t\mapsto t^v$. Each orbit carries a partition by Brou\'e,
Section~3.B.6 and the remark on the prime~$2$ at its end~\cite{ref-888ec0ce}.
The count also follows from Brenner's formula for the principal
two-block~\cite{ref-3cf70aeb}. Every special principal label occurs on
restriction.

Odd determinant twists change the semisimple odd part;
a stabilizing two-power twist must be trivial on central scalar
matrices. Its order divides $(a,n)$, at most two for $n=6$
and one for $n=3$. Write $F$ for the number of degree-six
labels fixed by the determinant involution. Each determinant-twist
orbit with stabilizer $t$ contributes at most $t$ constituents,
by cyclic Clifford theory, giving
\[
                K_6\le (L_6+3F)/a,\; K_3\le L_3/a .
\]
For $h=2$, $L_6/a^6$ decreases with $a$, by the positive
coefficients in the exponential expansion of the partition
series and degree at most six.

At $a=4$ one has $L_6=896$.
Even $F\le L_6$ gives $K_6/D_6\le4\cdot896/65536=7/128$.
For $a=2$ majorize $L_6$ by replacing $h-1$ with $h$
in the exponent of $T(z^2)$. On a fixed label the partitions
on $+1$ and $-1$ coincide. Allowing arbitrary partitions on
the other orbits gives $F\le[y^3]T(y)^h T(y^2)^{h/2}$.
Both majorants divided by $h^3$ decrease; at $h=4$ their
values before division are $273$ and $48$. This gives
$K_6/D_6\le417/8192<7/128$.

Since $K_3/D_3\le1/2$,
the component count divided by $|P|=D_6D_3/2$ is at most $7/128$.

It remains to bound the field return. Write $R=Q_3$.
As shown in Subsection~\ref{exb:a2}, $R$ is directly
indecomposable, its cyclic centre is in $\Phi(R)$, and
$\Aut(R)$ is a two-group. We claim $d(Q_6)\le4$.
In a general Sylow group on the $4+2$ coordinates the special
subgroup is the kernel of the product of the two determinants,
surjecting onto both factors. The degree-four general group needs
at most three generators (in the matched sign its base
$C_a^4$ is transitive under $D_8$; otherwise it is
a degree-two Sylow group wreathed with $C_2$).

The kernel of
projection onto this degree-four group is the special degree-two
Sylow group $Q_2$. Its image in the Frattini quotient of $Q_6$
has dimension at most one. In the matched sign $Q_2$ is generated
by the rotation $\operatorname{diag}(z,z^{-1})$, $z$ of
order $a$, and a determinant-corrected swap. Conjugating the
swap by $\operatorname{diag}(z,1)$ kills the rotation in
coinvariants. In the unmatched sign let $r,t$ be a semidihedral
rotation and involution with $r^t=r^v$.

The torus norm gives
$\det(r)=-1$, so $Q_2=\langle r^2,t'\rangle$ for $t'=t$
or $rt$ of determinant one. Conjugating $t'$ by $r$ kills
$r^{1-v}$, a generator of $\langle r^2\rangle$ since
$v\equiv3\bmod4$. All indicated conjugators are projected
from $Q_6$. This proves the claim and $d(P)\le6$.

Decompose $P$ into indecomposable direct factors and let $j$
be the number isomorphic to $R$, so $1\le j\le3$. Projection
onto their Frattini quotients is an invariant quotient of
$P/\Phi(P)$. Indeed the central form of Krull--Remak--Schmidt
permits only a permutation of isomorphic factors, their
automorphisms, and central corrections, invisible in these
coordinates (Marin--Michel, Theorem~12.1~\cite{ref-c94851ba}). The odd group induced on that
quotient has order dividing $(j!)_{2'}$. The local automizer
acts faithfully on $P/\Phi(P)$ by the Burnside basis theorem.

For $j=1,2$ it acts trivially on the indicated quotient and
faithfully on an invariant complement of dimension at most $6-2j$.
For $j=3$ the quotient is the whole space and the odd image has
order at most three. The odd outer subgroup of the simple $E_7$
consists of field automorphisms. The scalar central kernel is already
in $N$; hence the cyclic part of \textup{Lemma~\ref{exb:local}} bounds
the effective index by $15$. Multiplication gives $105/128$.
\end{proof}

\subsubsection{The two proper unipotent two-blocks of $E_8$}
\label{exb:e8unip}
Write $a=\max((q-1)_2,(q+1)_2)$.
For $s=1$, Kessar--Malle, Table~10~\cite{ref-ba9d4530},
gives two nonprincipal unipotent blocks $b$ of nonabelian defect. Their
sources are $E_6[\theta^{\pm1}]$ in the appropriate split or twisted form,
and $|P|=4a^2$. We prove
\begin{equation}\label{exb:unipot}
     k(B)=k(b)\le (a^2+12a+44)/3 <4a^2 .
\end{equation}
We count both cuspidal sources together, accommodating the union of two
blocks allowed by Kessar--Malle, Theorem~1 and Table~1~\cite{ref-ba9d4530}.

\phantomsection Semisimple support. The proof of Ruhstorfer,
Lemma~7.4~\cite{ref-df62c549}, lists the possible centralizers of a contributing two-element
$t$, suppressing central tori, as
${}^{(2)}E_6,{}^{(2)}E_6 A_1,E_7,E_7 A_1,E_8$.
The ordinary series contributions for one source are respectively
$1,2,2,4,6$. There is one $E_7 A_1$ involution class; this is the
class omitted in the proof of Malle, Theorem~6.2~\cite{ref-c80f2efd}. The $E_8$ entry is the identity.

Each listed centralizer contains a regular $E_6$ root subsystem. Its
rank-six span contains no further ambient roots: the subsystem of all
roots in the span is irreducible and simply laced, and $A_6,D_6$ have
only $42,60$ roots against the $72$ of $E_6$. Centralizing a
generic integral cocharacter perpendicular to this span therefore
gives a Levi with this derived group $M$. The $E_8$ diagram has
only one standard $E_6$ Levi, so conjugate $M$ geometrically to
the standard split one.

In the ambient maximal torus, $t$ is killed
by its six simple roots. Their common kernel is a connected torus of
rank two since they are part of a basis of the $E_8$ character lattice.
It lies in $C_{\mathbf G}(M)^\circ$, of type $A_2$. Indeed in the usual
eight-coordinate root model the $E_6$ roots have their last three
coordinates equal. The six perpendicular roots are the differences
on those coordinates; their root groups commute with $M$.
The simply connected cover of this split $A_2$ has geometric kernel
of order dividing three, hence every two-element has a unique
two-element lift.

Its geometric class is an unordered determinant-one
triple of eigenvalues of two-power order.

If $gF(t)g^{-1}=t$, both $M$ and $gMg^{-1}$ are regular $E_6$
subgroups in $C_{\mathbf G}(t)$. They are conjugate there. For centralizers
with an $E_6$ component it is the unique such component. Inside an
$E_7$ component the span argument again makes either subgroup a
derived Levi, and the $E_7$ diagram has just one standard $E_6$
Levi. A further $A_1$ component contributes no $E_6$ roots.
The identity case is immediate. Thus a return can be chosen to
normalize $M$ and its $A_2$ centralizer.

On semisimple classes of
$A_2$ an algebraic automorphism acts by identity or inversion, by
the inner and diagram automorphisms. The triple is therefore stable
under $q$-power or $(-q)$-power. Inverse triples give the same
ambient geometric class because $-1\in W(E_8)$. Every rationally
stable geometric semisimple class gives just one rational class by
connectedness of semisimple centralizers and Lang's theorem.

For $x=q,-q$ set $c=(x-1)_2$, $d=(x+1)_2$, using positive
parts. On the two-power roots the $x$-power map has $c$ fixed
points and $c(d-1)/2$ two-cycles. All orbit lengths are powers of
two. Thus the number of stable triples with arbitrary determinant is
$\binom{c+2}{3}+c^2(d-1)/2$. Multiplication by fixed scalars gives
equal determinant fibres, since cubing permutes the fixed scalars.
Dividing by $c$ gives the two signed counts
$(a^2+6a+2)/6$ and $a+1$.

Each Frobenius-stable orbit of inversion
on the triples contributes two to the sum of these counts: on a pair
Frobenius fixes both or exchanges them, and on a singleton both signed
maps fix its point. The number $n$ of possible rational classes in
$\mathbf G^F$ is consequently at most $(a^2+12a+8)/12$.
Across both sources each ordinary series contributes at most four,
except for eight at the involution and twelve at the identity. This
gives $k(b)\le4n+12\le(a^2+12a+44)/3<4a^2$, starting at $36<64$
for $a=4$.

\phantomsection Restriction from the specified field cover. Restore the actual preimage $N=S\times Z$ and fix its primitive
block $b_\lambda=b\otimes\lambda$; let $I=X_{b_\lambda}$ and
$h=[I:N]$, an odd integer. The normal-subgroup defect intersection
theorem identifies the defect of every covering block at inertia
with $P$ up to conjugacy. By Ruhstorfer, Lemmas~7.1(ii) and~7.2(b) and their proofs~\cite{ref-df62c549}, $P$
contains a characteristic $A=C_a^2$ on which $P/A=C_2^2$
acts faithfully by inversion and exchange.

The restriction of
$\Aut(P)$ to $A/2A$ normalizes a transvection group in
$\mathrm{GL}_2(2)$, whose normalizer has order two. The kernel of
$\Aut(A)\to\Aut(A/2A)$ is a two-group. An automorphism fixing
$A$ pointwise fixes $P/A$ by faithfulness. Recording all errors
$u^{-1}\alpha(u)$, $u\in P$, embeds this last kernel in the
two-group $\prod_{u\in P} A$. Hence $\Aut(P)$ is a two-group.
\textup{Lemma~\ref{exb:local}} now gives $k(B)=k(b)$ on the
actual odd field inertia, also for nontrivial external central
characters.

\subsubsection{Nonidentity isolated packets in $E_8$}\label{exb:e8isolated}
\phantomsection Degree nine and degree five. These isolated series each consist of a single block containing a
semisimple character. Its defect group $P$ is isomorphic to a Sylow
two-subgroup of the connected group dual to the odd centralizer.
Its ordinary label count is the principal two-series count there.
These are the explicit identifications in the proof of
Kessar--Malle,
Proposition~7.3~\cite{ref-ba9d4530}, which uses
Ruhstorfer, Proposition~E(a)~\cite{ref-df62c549}
for the group isomorphism. The full-rank root indices in $E_8$ are
three for $A_8$ and five for $A_4^2$, by their Cartan determinants.

Thus the map from the simply connected group has odd kernel and its
image on rational points has odd index. Its Sylow two-subgroups pass
isomorphically. For the ordinary counts an odd isogeny preserves
the algebraic two-torsion classes, by unique lifting of two-elements
in the preimages. Their centralizers are connected since the algebraic
fundamental groups have odd order, so Lang's theorem transfers that
correspondence to rational classes. The unipotent counts of their
isogenous connected centralizers agree.

The rational factors are
$\mathrm{SL}_9(\eta q)$, two copies of $\mathrm{SL}_5(\eta q)$,
or one $\mathrm{SU}_5(q^2)$ in the exchanged case, with signed
notation for the linear and unitary groups (see
Kessar--Malle, Table~5~\cite{ref-4d229e1d}).

For $n=5,9$, a Sylow two-subgroup of $\mathrm{SL}_n(\eta Q)$ is
isomorphic to one of $\mathrm{GL}_{n-1}(\eta Q)$. The map is
$g\mapsto\operatorname{diag}(g,\det(g)^{-1})$, and its index is odd,
by the order formula and the oddness of $n$. Write $n-1=2^j$. The
Sylow subgroup is an iterated wreath product, starting with a cyclic
group of order at least four when $\eta Q\equiv1\pmod4$, or the
semidihedral Sylow group in degree two when $\eta Q\equiv-1\pmod4$,
and wreathing with $C_2$ at each doubling. See the Sylow description
in Carter--Fong, Lemma~1 and the linear and unitary cases I and~III
after it~\cite{ref-carter-fong-1964}.

A semidihedral
group of order at least 16 has a unique cyclic subgroup of index two;
its automorphism group is a two-group by its presentation.
Here is a short verification of the automorphism step. If $T$
is a two-group of order at least four, the base $T^2$ in
$W=T\wr C_2$ is characteristic. A swapping element has
centralizer of order at most $2|T|$, since its base centralizer
injects into one coordinate. The elements $(t,1)$ and $(1,t)$
have larger centralizers, since $|C_T(t)|\ge4$, and generate the
base.

An automorphism of odd prime order fixes one of the $|T|$
involutions outside the base. Conjugate it to fix the standard
swap $v$. If $\Aut(T)$ is a two-group, the automorphism acts
trivially on the diagonal $C_{T^2}(v)$. If it sends $(t,1)$
to $(f(t),g(t))$, this implies $f(t)g(t)=t$. It therefore acts
trivially on $W/\Phi(W)\simeq T/\Phi(T)\times C_2$, where the
first map multiplies the coordinates modulo $\Phi(T)$. This
contradicts odd prime order by the Burnside basis theorem.

A cyclic two-group and the indicated semidihedral group both have
two-group automorphism groups, the latter by its unique rotation
subgroup and its presentation. Induction along the wreath factors
settles the degree-nine case. In degree five the Sylow group $R$
has cyclic centre contained in $\Phi(R)$: the centre after its
last wreath step is diagonal and maps trivially to the Frattini
quotient. Thus $R$ is directly indecomposable. By the central
Krull--Remak--Schmidt theorem
(Marin--Michel,
Theorem 12.1~\cite{ref-c94851ba}), every automorphism of $R^2$, up to a central
automorphism, preserves the two factors up to permutation.

Central automorphisms act trivially modulo $\Phi(R)^2$. The
Burnside basis theorem shows that $\Aut(R^2)$ too is a two-group.
The maximal-pair argument above therefore gives $k(B)=k(b)$
for each indicated block at odd outer index.
Here is a direct count with uniform constants. Set
$u=\eta Q$, $a=(u-1)_2$, $h=(u+1)_2$ and
$\mathcal P(x)=\prod_{d\ge1}(1-x^d)^{-1}$. The numbers of degree
$1,2,2^j$ ($j\ge2$) orbits of two-power eigenvalues under the
signed Frobenius are respectively $a,a(h-1)/2,ah/4$, by subtracting
successive fixed-set sizes.

Thus the full general linear or general
unitary two-series has cardinality
\[
 K_n=[x^n]\mathcal P(x)^a\mathcal P(x^2)^{a(h-1)/2}
                 \prod_{j\ge2}\mathcal P(x^{2^j})^{ah/4}.
\]
Indeed its Jordan labels choose one partition per eigenvalue orbit.
Multiplication by a rational central two-scalar changes the determinant
by its $n$-th power. As $n$ is odd, each scalar orbit has exactly one
determinant-one label. The connected type-$A$ centralizers supply
the same partition counts at that label. The special-group count
is therefore $K_n/a$, while its defect order is $\Delta_n/a$, where
\[
  \Delta_n=a^n(h/2)^{\lfloor n/2\rfloor}(n!)_2.
\]
For $a\ge4$ one has $h=2$.

The coefficient $K_n$ is a polynomial
with nonnegative coefficients of degree at most $n$ in $a$, by
expanding $\exp(c\log\mathcal P)$. Hence $K_n/\Delta_n$ is at most
its value at $a=4$. For $a=2$, $h\ge4$, enlarge the exponent
$h-1$ of $\mathcal P(x^2)$ to $h$. The resulting coefficient is a
polynomial with nonnegative coefficients of degree at most
$\lfloor n/2\rfloor$ in $h$, so the resulting ratio is at most
its value at $h=4$. The respective endpoint ratios are
\[
\begin{array}{c|c|c}
 n & (a,h)=(4,2) & (a,h)=(2,4)\text{ enlarged}\\\hline
 5 &360/8192 &108/1024\\
 9 &10132/33554432 &2076/1048576
\end{array}
\]
The maximum in degree nine is $2076/1048576=519/262144$.

In the two separate degree-five factors keep the true exponent
$a(h-1)/2$ instead of enlarging it. Write $K=K_5/a$ and
$\Delta=\Delta_5/a$ for a special factor. Expansion gives
\[
 (K,\Delta)=
 \begin{cases}
 ((a^4+40a^3+320a^2+680a+144)/120,\,8a^4),&h=2,\\
 ((h^2+12h+24)/2,\,32h^2),&a=2 .
 \end{cases}
\]
The ratios decrease in their respective variable, with maxima
$45/1024$ at $a=4$ and $11/128$ at $h=4$.
The two-factor ratio is therefore at most $(11/128)^2$.
In the exchanged case the ${}^2A_4(q^2)$ determinant count
already proved above gives $23/512$ at most.

\phantomsection The maximal $E_6A_2$ blocks. By Kessar--Malle, Table~5 and the proof of Proposition~6.4,
with the Ennola convention at the start of \S6.1~\cite{ref-4d229e1d},
the blocks in rows 3 and 5 have defect order equal to the two-part
of the rational centralizer order. We prove the stronger
$k(B)/|D_B|\le15/128$, uniformly in the odd field inertia.
Put $x=\eta q$, with the common rational sign of the factors,
and $m=\max((q-1)_2,(q+1)_2)$.
Write $P_1,P_2$ for Sylow two-subgroups of $E_6(x)_{\rm sc}$ and
$\mathrm{SL}_3(x)$ respectively.

Here negative arguments denote the
twisted groups. The full-rank covering kernel for $E_6A_2$ in $E_8$
has order three, by the root determinant. The kernel and cokernel on
rational points therefore have odd order. Hence
Ruhstorfer, Proposition~E(a)~\cite{ref-df62c549}
identifies the abstract defect group of $b$ with $P=P_1\times P_2$.
At odd index $D_B$ has the same order. For the ordinary count, the
Jordan bijections bound $k(b)$ by the product of the full two-series
counts in these two rational factors, as also used in
Kessar--Malle, Lemma~7.4
and the proof of Proposition~7.

5~\cite{ref-ba9d4530}. Indeed both fundamental groups
are odd, so the relevant two-element centralizers are connected.
Central odd isogenies identify their rational two-classes by the
unique algebraic two-element lift and Lang's theorem, and preserve
the unipotent counts.

We first establish $d(P_1)\le4$, where $d$ is the minimum number of
generators. Use the intrinsic torus realization $T\lhd P_1$ of a
Sylow subgroup of $E_6(x)_{\rm sc}$ in
Brough--Ruhstorfer,
Lemma~2.10 and Corollary~2.11~\cite{ref-06084c6d}. Here $T$ is the two-primary part of
the rational torus and $R=P_1/T$ is a Sylow subgroup of the rational
Weyl group. This Weyl group is $W(E_6)$ or the fixed group $W(F_4)$,
whose order has the same two-part. The odd-index subgroup $W(D_5)$
of $W(E_6)$ realizes $R=C_2^4\rtimes D_8$, where $D_8$ permutes the
first four signs transitively and the fifth sign is their product.
Thus $R$ is generated by one base element and two generators of $D_8$.

For this torus $T$ is self-dual as an $R$-module. To see the
integral point, take the coroot lattice $Y$ over $\mathbb Z_2$.
Its invariant symmetric form is perfect, since the Cartan determinant
is three. The finite part $\tau$ of the torus Frobenius is one of
$1,\sigma,w_0,w_0\sigma$, where $\sigma$ is the diagram involution;
this is the signed torus chosen in the cited construction. All are
orthogonal involutions or the identity, and they commute with $R$.
The map $C=q\tau-I$ is invertible over $\mathbb Q_2$ and self-adjoint.

The standard torus description gives $T\cong Y/CY$. The pairing
$(a,b)\mapsto (C^{-1}a,b)\bmod\mathbb Z_2$ on this quotient is
perfect and $R$-invariant. The dual of $T/(2T+[R,T])$ is therefore
isomorphic to $T[2]^R$. This latter subgroup lies in $Z(P_1)$, which
is cyclic in both signs by
Kessar--Malle, Table~9~\cite{ref-ba9d4530}.
This gives at most one extra Frattini generator beyond the three of
$R$, proving the asserted bound, without a splitting condition on
$P_1$ over $T$.

The Sylow group $P_2$ has cyclic centre contained in
$\Phi(P_2)$ and two-group automorphism group by
Subsection~\ref{exb:a2}. The two factors are directly indecomposable
(their centres are cyclic) and have different orders: $|P_1|$
is $128m^6$ or $512m^4$, according to $x\equiv1,-1\bmod4$;
$|P_2|$ is $2m^2$ or $4m$. Write $V_i=P_i/\Phi(P_i)$.
The central form of Krull--Remak--Schmidt shows that every
automorphism of $P$ preserves $V_1$ inside $V_1\oplus V_2$:
the $P_2$-coordinate of an image from $P_1$ is central and
hence zero on $V_2$.

Its induced action on the quotient $V_2$
comes from $\Aut(P_2)$, a two-group. A marked odd subgroup of
$\Out(P)$ acts faithfully on $V_1\oplus V_2$, by the Burnside
basis theorem. It thus acts faithfully on $V_1$, since elements
fixing both sections pointwise form a two-group. As $\dim V_1=d(P_1)\le4$, adjoining fixed coordinates embeds this subgroup in $\mathrm{GL}_4(2)$.
The field group of $E_8(q)$ is cyclic and the central odd
kernel lies in the socle preimage, so \textup{Lemma~\ref{exb:local}}
gives $k(B)\le15k(b)$.

For the first factor let $N_+(m)$ and $N_-(m)$ be the number of
rational two-element classes in the two signs $x\equiv1,-1\pmod4$.
The twisted orbit count on toral two-power points gives
$|W|N=\sum_{w\in W}|\det(xI-w)|_2$ with $W=W(E_6)$. The signed
parameter absorbs the diagram action $-w_0$. Connected centralizers
give one rational class for each stable geometric orbit. The
coefficients of $51840N$ in ascending degree are
\[
\begin{array}{c|rrrrrrr}
 &1&m&m^2&m^3&m^4&m^5&m^6\\\hline
 +&16640&73728&48864&13680&1320&72&1\\
 -&46080&103680&46080&6480&180&0&0
\end{array}
\]
For reproduction, enumerate the simple reflection matrices on the
six-node tree with arm lengths $2,2,1$.

For a Weyl characteristic
polynomial $\prod_i\Phi_i^{a_i}$ add
$m^{a_1}2^{a_2+a_4+a_8}$ to the first sum and
$m^{a_2}2^{a_1+a_4+a_8}$ to the second. These are all contributing
indices in degree six. This yields $N_+(4)=46$ and $N_-(4)=32$.

Every simply laced centralizer of rank at most six contributes
at most $2^6$ unipotent characters, with the rational factor
orbits counted once. The degree-three factor contributes a
ratio at most $1/2$ from Subsection~\ref{exb:a2}.
The polynomials $N_+,N_-$ have nonnegative coefficients and
respective degrees six and four. Thus
\[
 \frac{k(B)}{|D_B|}\le
 \max\left\{
 \frac{15\cdot64\cdot46}{2\cdot128\cdot4^6},
 \frac{15\cdot64\cdot32}{2\cdot512\cdot4^4}
 \right\}=\frac{15}{128}.
\]
This estimate allows the whole ordinary series in a maximal block's
numerator. Its defect denominator cannot be used for the other
blocks in the same series.

\phantomsection The smaller $E_6A_2$ blocks. For the nonmaximal cases put
$m=\max\{(q-1)_2,(q+1)_2\}\ge4$. Write the sources for
$q\equiv1\pmod4$, taking their Ennola duals when $q\equiv3\pmod4$.
In row~4 the source Levi has derived type $E_6$, cuspidal labels
$E_6[\theta^{\pm1}]$, and relative Weyl group $S_3$. The two
labels give distinct blocks. The proof of
Kessar--Malle,
Proposition~7.5 and Table~11~\cite{ref-ba9d4530} identifies their actual defect group
with a Sylow two-group of the signed $A_2$ factor, with matched
sign.

Thus $P\cong C_m\wr C_2$ has order $2m^2$, and the
quotient by its cyclic diagonal center is dihedral. In row~6 the
source Levi has derived type $E_7$, labels given by
${}^2E_6[\theta^{\pm1}]$, and relative Weyl group $C_2$.
Each source gives one block, also containing the Harish-Chandra
series from the corresponding ${}^2E_6[\theta^{\pm1}]\otimes\phi_{21}$
in the ambient Levi. The proof of Kessar--Malle, Proposition~6.4~\cite{ref-4d229e1d}
, identifies a unique cyclic subgroup $D\cong C_{2m}$ of
index two in $P$; elements outside $D$ invert $D^2\cong C_m$.

In particular the actual defect is metacyclic of order $4m$.
Thus Sambale,
Theorem~2~\cite{ref-c999fb84} settles both cases directly for $B$.

\begin{corollary}\label{exb:conclusion}
The binary comparisons of Criterion~\ref{exc:small}(i) hold in
every indicated natural sector. Thus a prescribed upper block in
these exceptional families either satisfies $k(B)\le\delta(B)$
or has the same-defect comparison \eqref{eq:descent}.
\end{corollary}
\begin{proof}
Use the principal estimate of \textup{Theorem~\ref{exb:principal}} and
the small-rank calculations; the remaining nonabelian unipotent
blocks have the $E_6$-cuspidal sources in $E_7,E_8$ listed
in Kessar--Malle,
Table~10~\cite{ref-ba9d4530}. In $F_4,E_6^\pm,E_7,E_8$ the nonidentity isolated
odd-parameter cases occur among the rational forms in
Subsections~\ref{exb:a2}--\ref{exb:e8isolated}, by
Kessar--Malle,
Tables~2--5~\cite{ref-4d229e1d}, with the corrected multiplicities of
Kessar--Malle,
Remark~6.

8~\cite{ref-ba9d4530}. For a proper Levi with the hypotheses of
\textup{Theorem~\ref{lv:proper}}, invoke its comparison on the primitive
upper block. In the $D_4$ rows with nontrivial rational component
quotient (rows 3, 5, 9 and 11 of Kessar--Malle,
Table~3~\cite{ref-4d229e1d}), \textup{Theorem~\ref{exb:d4bound}} gives
independent absolute bounds. Rows 4 and 10 have trivial rational
component quotient, and \textup{Theorem~\ref{lv:proper}} applies to them
as above. For exceptional
multipliers, defining characteristic and the relevant small
presentations use \textup{Theorem~\ref{soc:other}}; for abelian defect use
the two-primary Alperin--McKay and normal-defect argument in
Section~\ref{sec:abel}.

The proper-Levi step proves the alternative
\eqref{eq:descent}. An absolute numerical assertion on that
branch also requires the inequality for the smaller comparison block.
\end{proof}

\subsection{Individual exceptional blocks in characteristic three}
\label{ext:three}
We give the ordinary-character and ramification calculations for the exceptional
groups at $p=3$. Throughout this subsection $q$ is prime to $3$,
$\epsilon\in\{1,-1\}$ satisfies $3\mid q-\epsilon$, and
$m=(q-\epsilon)_3=3r$. The sign defining a group may differ from
$\epsilon$. Write $\mathcal P(x)=\prod_{i\ge1}(1-x^i)^{-1}$ and
$p_c(j)=[x^j]\mathcal P(x)^c$. We refer to the tables in
Kessar--Malle,
\emph{Quasi-isolated blocks and Brauer's height zero conjecture}~\cite{ref-4d229e1d} as KM1,
and to their corrections and the blockwise Jordan correspondence in
Kessar--Malle,
\emph{Jordan correspondence and block distribution of characters}~\cite{ref-ba9d4530} as KM2.

An ordinary Jordan series gives an upper bound on a block fibre by containment.
An equality for that fibre requires the allocation of its Harish-Chandra series
to the specified primitive idempotent.

Let $X$ be the prescribed central $3'$-extension of the almost simple
group, let $N$ be the inverse image of the socle, and choose a primitive
$N$-block covered by the given block. Fong--Reynolds allows us to use
its stabilizer. A fixed character of the central kernel selects the compatible
block of the perfect component: multiplication maps $lz$ to
$\lambda(z)l$ on that common sector of the central product.
For a tame quotient the defect order is unchanged.
By \textup{Proposition~\ref{lv:ramification}}, on the kernel of the action
modulo inner automorphisms the modular algebra is the tensor product
of the lower block with a tame scalar twisted group algebra.

Each
selected primitive summand is a matrix algebra over the lower block
and has exactly the lower ordinary count. Clifford theory at its
actual inertia costs at most the remaining index. This also covers
nonsplit scalar extensions. Below, calculations of
the action on a maximal pair use the cyclic pairing of Malle--Navarro--Späth
and Murai as in \textup{Proposition~\ref{lv:ramification}}. We count on the component
carrying the prescribed central character before applying this bound.

\phantomsection A rank-four class calculation. \label{ext:f4-orbits}
In the Weyl group of $F_4$, write $d$ for the multiplicity of the
eigenvalue $1$ and $b$ for the total number of cyclotomic factors
$\Phi_{3^j}$, $j>0$, counted with multiplicity. The following
enumeration uses the integral reflection representation.
\[
\begin{array}{c|rrrrrrrr}
(d,b)&(0,0)&(0,2)&(1,0)&(1,1)&(2,0)&(2,1)&(3,0)&(4,0)\\ \hline
\#&369&16&360&192&126&64&24&1
\end{array}
\]
For reproducibility, form the four simple reflections on the basis of
simple roots by $s_i(e_j)=e_j-a_{ij}e_i$, with adjacent Cartan entries
$(-1,-1),(-2,-1),(-1,-1)$ and diagonal entries $2$.

Begin with the identity, multiply on the right by each of the four
generators, and retain each new matrix once. For each resulting matrix
$w$, the valuations of $\det(4I-w)$ and $\det(10I-w)$ are $d+b$
and $2d+b$. The torus average, counting stable geometric classes of
semisimple $3$-elements, is consequently
\[
 L(m)=\frac{m^4+24m^3+318m^2+936m+513}{1152}\le6r^4 .
\]
Here $L(3)=6$, and every coefficient is positive. In simply connected
$F_4$ these are rational classes by connectedness of semisimple
centralizers. Both signs use the same sum since $-1$ belongs to the Weyl group.

\phantomsection The principal block of $F_4(q)$. There are 37 unipotent characters at the identity and at most 12 above
each nonidentity $3$-element (Malle, \emph{On a minimal counterexample
to Brauer's $k(B)$-conjecture}, proof of Proposition~6.1 and Table~1~\cite{ref-c80f2efd}).
The bound 12 is verified there only for elements of order $3$.
Represent a nonidentity $3$-element $t$ of arbitrary order by a
point in the closed fundamental alcove of $F_4$. In Bourbaki
numbering the extended diagram is the chain $0,1,2,3,4$, with a
double bond between nodes $2$ and $3$, and the marks are
$1,2,3,4,2$.

Multiplying the affine simple root values at this point
by the order of $t$ gives nonnegative integers with sum this odd
order when weighted by the marks. As nodes $1$, $3$ and $4$ have
even marks, node $0$ or node $2$ has a positive value. By
Bonnaf\'e, Proposition~3.13(a)~\cite{ref-3c5f857f}, the linear parts of
the affine simple roots vanishing at this point form a basis of the
root system of the centralizer of $t$. If node $2$ has a positive
value, the nodes with value zero lie in the chains $0,1$ and $3,4$,
both of type $A_2$.

If node $0$ has a positive value, they form a
proper subdiagram of the diagram $1,2,3,4$ of type $F_4$, since
$t\ne1$. This subdiagram then has type $B_3$, $C_3$ or $B_2$,
or all its components have type $A_1$ or $A_2$. In every rational
form these types have 12, 12, 6, 2 and 3 unipotent characters, by
Malle, Table~1~\cite{ref-c80f2efd}, and by counting partitions of $2$
and $3$ in type $A$. Two components of the same type have roots of
different lengths, and the Frobenius map preserves root lengths.

Hence
it stabilizes every component, and the number of unipotent characters
of the centralizer of $t$ is the product of the counts. No such
product exceeds 12.
The union of the ordinary series therefore has size at most
$25+12L(m)\le97r^4$. Pure tame fields centralize a Sylow subgroup:
take the subfield retaining the $3$-part of the absolute field degree
and apply the order formula, using $v_3(x^j-1)=v_3(x-1)+v_3(j)$
for $3\mid x-1$, with the signed version for $x+1$.

The canonical character of the principal maximal pair is trivial, so
these grades act inner. The exceptional graph automorphism in defining
characteristic two has square a field automorphism and costs at most two.
Thus $k(B)\le194r^4<9m^4$. Exceptional central covers at $q=2$
are also covered by Section~\ref{sec:other}.

The sole other positive-defect unipotent block in
An--Hiss--L\"ubeck, Table~1~\cite{ref-0f125a89}, has abelian defect $C_m^2$. The three-rank
of $F_4(q)$ is four: in the Sylow subgroup described in the
$D_4$-cuspidal $E_8$ case below an elementary abelian group
outside the torus has rank at most three. Thus Ardito--Sambale,
Theorem~17~\cite{ref-a9ab98e4} applies to all abelian defects here.

\phantomsection Nonidentity labels in $F_4$. Write $m=(q-\epsilon)_3$, where $q\equiv\epsilon\bmod3$, and
$h=(m+3)/2$. Refer to
An--Hiss--L\"ubeck, \emph{The inductive blockwise Alperin weight
condition for the Chevalley groups $F_4(q)$}~\cite{ref-0f125a89} as AHL. Label a
nonunipotent block $b$ by its nonidentity semisimple $3'$-element
$s$ and its defect group $P$, as in AHL, Section~6.16.
For the numerical comparison we retain the nonabelian rows. At a nonisolated label we may always use the proper-Levi descent. AHL, Proposition~6.18 and
Tables~2--19, give the following exhaustive reductions.

The
nonabelian-defect block, if present for a given $s$, has label $1$
in column~5. AHL, Proposition~5.13(a),(c), permits a returning
exceptional graph outside the field group for a nonidentity series only
on toral parameters or types $4,14,15$; none is on the nonabelian
list. Thus for a proper-Levi reduction of a nonabelian row only the
pure field inertia is needed. Among nonidentity parameters of nonabelian defect,
the isolated geometric types are $2,3,5$, and the nonisolated
types are $6,7,8,9,10,13,17$.

All other blocks are already
excluded by abelian defect. In particular the $A_3^{-\epsilon}A_1$
line in Table~3 has abelian defect. The geometric types in what
follows always refer to the linked rational and defect lines in AHL.

For nonisolated labels the rational Levi
$C_{\mathbf G^*}(Z^\circ C_{\mathbf G^*}(s))$ is proper. Its block transfer
gives the equal-defect, smaller-central-index alternative. The calculation
below also treats the three proper-Levi rows where the connected central
torus is of the opposite sign. In all other nonisolated rows of nonabelian
defect this torus has nontrivial rational $3$-part (AHL, Tables~6--10,
13 and 17).
Here are the surviving rows. The type in the second column is the
derived type of $C_{\mathbf G^*}(s)^F$.

Write $p_c(j)$ for the
number of $c$-multipartitions of $j$, and put
\[
 U_3=p_h(3)+p_h(1)+m/3,\;
 U_4=p_h(4)+p_h(2)+(m/3)h,\;
 V_4=\bigl(p_m(4)+2m^2/3\bigr)/m .
\]
The last column bounds the effective order on the block algebra
of any cyclic $3'$-subgroup of the coordinate outer stabilizer.
\[
\begin{array}{c|c|c|c|c|c}
 \text{AHL type}&\text{derived type}&|P|&
          |\mathcal E_3(G,s)|&\text{inertial quotient}&\text{outer cost}\\ \hline
 2&B_4&3m^4&U_4&C_2^3&2\\
 3&A_3^\epsilon A_1&3m^4&V_4h&C_2^2&4\\
 5&C_3A_1&3m^4&U_3h&C_2^3&2\\
 6,10&B_3,\ C_3&3m^3&U_3&C_2^2&2\\
 8&A_3^\epsilon&3m^3&V_4&C_2&4
\end{array}
\]
The orders and inertial quotients are AHL Tables~2,3,5,6,8,10
(column~10 at $R=P$). The rational $3'$-torus in the last
two rows contributes a factor of one. The fourth column counts all
ordinary characters in the union of Lusztig series over $s$;
in particular $k(b)\le|\mathcal E_3(G,s)|$.

By ordinary Jordan decomposition, sum the number of unipotent
characters of $C_{\mathbf G^*}(st)^F$ over rational
$C_{\mathbf G^*}(s)^F$-classes of $3$-elements $t$.
The central isogenies between
the displayed components and the corresponding classical derived
groups have $2$-power kernels. A $3$-element lifts uniquely as
a $3$-element. Its conjugacy classes can be counted geometrically
and then tested for Frobenius stability since the centralizer
$C_{\mathbf G^*}(st)$ is connected for every
$3$-element $t\in C_{\mathbf G^*}(s)^F$.

Unipotent character counts are unchanged by central isogenies.
The unipotent symbols of type $B_j,C_j$, $j\le4$, give
$p_2(j)+p_2(j-2)$ characters, with $p_2(i)=0$ for $i<0$.
Indeed the principal Harish-Chandra series has size $p_2(j)$;
the unique cuspidal support of positive rank in this range is of
rank two, with relative Weyl group of type $B_{j-2}$.
Split and unitary type $A$ factors have ordinary partition labels.
See Carter, \emph{Finite Groups of Lie Type}, Chapter~13~\cite{ref-4389097b}.

These counts
also apply in even characteristic.

In $B_n,C_n$ the parameters are multisets of $n$ reciprocal
pairs of $3$-power eigenvalues. Under $z\mapsto z^{\epsilon q}$
there are $(m-1)/2$ nontrivial fixed inverse pairs. Their
multiplicities carry partition labels. If $j$ coordinates have
eigenvalue $1$, they contribute the two terms $p_2(j)$ and
$p_2(j-2)$ above. Summing over all fixed-pair multiplicities
therefore gives $p_h(n)+p_h(n-2)$. The only other possible orbit,
for $n=3,4$, has
length three.

The primitive $3m$-th roots give exactly $m/3$
such orbits of inverse pairs. Indeed the signed power map has
odd order on these roots and cannot invert one; lifting the
exponent gives orbit length three. Each has multiplicity one
and leaves $p_h(n-3)$ labels since $n-3\le1$. Ordinary
Frobenius induces the same permutation as the signed power map on
inverse pairs. This proves the formulas for $U_3,U_4$ for either
sign; in rank one the count is $h$.

For $A_3^\epsilon$ first count in $\operatorname{GL}_4^\epsilon(q)$.
Without inverse-pair identification there are $m$ fixed colors
and $2m/3$ length-three orbits. This gives
$p_m(4)+(2m/3)m$ labels. Scalar $3$-elements of order dividing
$m$ translate these labelled classes and multiply their determinant
by fourth powers. Since $4$ is prime to $m$, the fibers over
the $m$ possible determinants are equinumerous. Determinant-one
parameters give the asserted $V_4$, also for central $2$-isogenous
forms. The independent $A_1$ factor in rows 3 and 5 accounts for
the multiplier $h$.

It remains to bound all field or graph-field actions, including
actions of proper stabilizers. The full outer group of a natural
$F_4(q)$ is cyclic, also in even characteristic. Set $n_P=4$
in the isolated rows and $n_P=3$ in the other two rows. In each
case
\[
 P\cong C_m^{n_P}\rtimes C_3
\]
with a three-cycle on three coordinates and the remaining coordinate
fixed when $n_P=4$. In types $B,C$ this is the signed monomial
Sylow subgroup. In $A_3^\epsilon$ the three-cycle permutes three
independent torus coordinates and the determinant determines the
fourth.

Central isogenies of $2$-power degree preserve these Sylow
subgroups. The defect-group identifications are also given in AHL,
Proposition~6.18 and Table~25 (or use the two dual representatives
there, of the same abstract Sylow type).
The base $Q=C_m^{n_P}$ is characteristic: $P'= (u-1)Q$ for
a generator $u$ of $P/Q$, and $C_P(P')=Q$, since
$(u-1)^2Q\ne0$.

Every $3'$-subgroup of $\operatorname{Out}(P)$ is elementary
abelian of order at most $2^{n_P-1}$.
Indeed restriction to $Q/3Q$, modulo $\langle u\rangle$,
has $3$-kernel: its kernel acts trivially on $Q/3Q$ after
adjustment by an inner automorphism, hence acts on $Q$ by a
$3$-group and on $P/Q$ trivially, since the reduction of $u$
has order three. The automorphisms trivial on both $Q$ and
$P/Q$ form a $3$-group as well.
On $Q/3Q$ the Jordan blocks of $u$ have sizes $3$, and
also $1$ when $n_P=4$.

The centralizer of $u$ acts on the
one-dimensional multiplicity spaces for its distinct block sizes,
with unipotent kernel. The full normalizer keeps both spaces
invariant, since $u^{-1}-1$ has the same kernels and images of
powers as $u-1$. Explicitly the multiplicity space at size $j$
is $\ker N^j/(\ker N^{j-1}+N\ker N^{j+1})$, $N=u-1$.
The characters on these spaces, together with the character of the
action on $\langle u\rangle$, thus map the normalizer to
$(\mathbb F_3^\times)^{n_P-1}$ with $3$-kernel.

Dividing by
$\langle u\rangle$ preserves this conclusion.

Take any cyclic $3'$-subgroup $U$ stabilizing $b$, form
the corresponding overgroup $Y$, and let $\eta$ be the
canonical character of a maximal pair $(P,b_P)$. For
$N=N_Y(P,b_P)$, put $C=C_Y(P)_\eta$ and $J=N/(PC)$.
Then $J\le\operatorname{Out}(P)$ is a $3'$-group containing
the displayed inertial quotient $E$ normally, and
$J/E\cong Y/(F_4(q)C)$ by conjugacy of maximal pairs.
The table gives $[J:E]\le1,2,1,1,2$ in succession.
On $F_4(q)C$ the canonical-character centralizer surjects
onto the cyclic outer quotient. Its block ramification index is the
order of a cyclic image of $E$, at most two, by
Murai, Theorem~3.13 and the proof of Lemma~3.12(i)~\cite{ref-a45fdb0f}.
This proves the last column.

At $m=3$ the five upper bounds on $k(b)$ are $63,57,78,26,19$.
The products with their outer costs are $126,228,156,52,76$,
strictly below $243,243,243,81,81$, respectively. For general
$m=3r$ with $r\ge1$, one has $h\le3r$, and $p_c(n)$
is a polynomial in $c$ with nonnegative coefficients and degree
at most $n$ (expand the colored partition generating function).
The displayed counts are consequently at most their values at
$m=3$ times $r^{n_P}$, precisely the scaling of the defect orders.

For example at $q=49$ the matched order-four $A_3A_1$ row
has $19\cdot3=57$ labels in one block. The five primary orbits on
the $A_3$ factor have sizes $1,1,1,3,3$, represented by the
exponent sets $\{0\},\{3\},\{6\},\{1,4,7\},\{2,5,8\}$ modulo nine.
Attach partitions, impose total size four and determinant exponent
zero. The field involution after the order-four return swaps the two
nontrivial singletons and the two triples; precisely nine of the
nineteen decorations are fixed.

In the connected dual centralizers
the partitions, and all three rank-one choices, return uniquely.
Thus 27 of the 57 characters are fixed. A moving pair forces a
single upper block at index two and its count is
$2\cdot27+(57-27)/2=69<243$. In particular transferring a Sylow
subgroup from the $7$-subfield with the same label would give an
incorrect justification since the $A_3$-factor there is unitary.

The remaining faithful block of $2.F_4(2)$ with nonabelian defect
has defect order $3^6$ and 17 irreducible Brauer characters by
AHL, Table~21~\cite{ref-0f125a89}. Its decomposition matrix in
Breuer--Hiss--L\"ubeck--Lux, Table~16~\cite{ref-bhll-f4}, has
46 rows, so the block has 46 ordinary characters.
Its outer group has order two.

\phantomsection The principal block in type $E_6$. Let $S=E_6^\delta(q)_{\rm simple}$ and $H=E_6^\delta(q)_{\rm ad}$.
First suppose that $\delta=\epsilon$. In the simply connected dual of
$H$, rational classes of $3$-elements are counted by the average
of $|\det(\delta q I-w)|_3$ over $W(E_6)$. Indeed twisted
Frobenius on the lattice is $-w_0$ times $q$, and multiplying
the Weyl variable by $w_0$ preserves the sum. For a cyclotomic
factor the $3$-part is $m$ at $X-1$, three at
$\Phi_{3^j}$, $j>0$, and one otherwise.

The average at $m=3$
is at most the average of $\det(2I+w)$: take $\delta q=-2$ in
the valuation. The latter average is $2^6$, since the positive exterior
powers of the reflection representation have no invariants
(reflection in each simple normal forces an invariant alternating
tensor onto the intersection of the reflecting hyperplanes).
Scaling each summand gives at most $64r^6$ classes. Each connected
centralizer has at most 48 unipotent characters: in rank at most five
use the largest simply laced count in each rank, bounded by $2^5$;
in rank six the only candidate products exceeding 48 are $A_1^6$
and $D_4A_1^2$.

Their root determinants $64,16$ are not three
times an integer square. The bound follows from Carter's unipotent
character lists, including the diagram twists. Every lower constituent
is below a character of the covering adjoint block and restriction
splits into at most three. Thus $k(b)\le3\cdot48\cdot64r^6$.
In the signed pinned realization the graph corrected by the
longest representative acts as inversion on the torus and fixes the
Tits representatives. In the simply connected group the three-part
$C_m^6$ of the torus and a Sylow three-subgroup of order $81$ of the
Tits group generate a Sylow subgroup of order $81m^6$.

Its image $P$ in $S$ is the quotient by the central subgroup
of order three in $C_m^6$, so $|P|=27m^6$.
Pure field and graph grades act on the first part by scalar powers,
with coprime image in $(\mathbb Z/m)^\times$ of order at most two,
and centralize the second. A tame subgroup is conjugate into the
field--graph complement of the diagonal $C_3$.
The principal local canonical character is trivial. Grades centralizing
the Sylow subgroup therefore act inner, and
$k(B)\le18432r^6<19683r^6=|P|$.

For $\delta=-\epsilon$, $F_4(q)$ contains a Sylow subgroup by
the order formula; take its subfield which retains the $3$-part of
the field degree. Graph and tame pure fields centralize this Sylow.
Every semisimple $3$-class meets $F_4(q)$, so the preceding
centralizer bound gives $k(B)\le48 L(m)\le288r^4<9m^4$.
The natural rational centre is trivial in this form. Small exceptional
multipliers are treated in Section~\ref{sec:other}.

\phantomsection The nonprincipal unipotent $E_6$ block. \begin{proposition}\label{ext:e6-projective-d4}
Let $S=E_6^\epsilon(q)_{\rm simple}$, where $3\mid q-\epsilon$,
and write $m=(q-\epsilon)_3$ and $e=\operatorname{ord}_3(q)$.
Let $b$ be the unipotent three-block above the $e$-cuspidal
unipotent character $\zeta_\epsilon$ of the matched
$D_4$ Levi. If $H$ is the rational adjoint group and $B$
is the block of $H$ covering $b$, then
\[
 |P_b|=m^2,\;
 k(B)=\frac{m^2+9m+24}{6},\;
 k(b)=\frac{m^2+9m+72}{18}.
\]
For $m=3$ the defect is abelian. For $m\ge9$ a tame
outer stabilizer costs at most four on an individual block, and
$4\max\{3,k(b)\}<|P_b|$.
\end{proposition}

\begin{proof}
Let $\mathbf L$ be the $e$-split Levi subgroup of type $D_4$ with
$\zeta_\epsilon\in\operatorname{Irr}(\mathbf L^F)$, and set
$A=Z(\mathbf L)^F_3$. For $\epsilon=1$, by Enguehard,
p.~353~\cite{ref-c3908ac7}, the corresponding unipotent block of the
simply connected group $G$ has a defect group that is an extension of
$A$ by a group of order $3$. Enguehard's proofs treat only the split
group, and the twisted case $\epsilon=-1$ is left to the reader, who is
to replace $q$ by $-q$ in them (Enguehard, p.~354~\cite{ref-c3908ac7}).
For either sign the relative Weyl group of $(\mathbf L,\zeta_\epsilon)$
is isomorphic to $S_3$ by Malle--Navarro, Table~1 and the paragraph
following it~\cite{ref-71fc02a1}.

By Kessar--Malle, Theorem~1.2(b),(d),
valid here by the opening paragraph of Section~8.2~\cite{ref-4d229e1d},
the block therefore has a defect group $\widehat P\le N_G(\mathbf L)$
with $C_{\widehat P}(A)=A$ and $|\widehat P:A|=3$.

By Enguehard, tables on pp.~351 and~354~\cite{ref-c3908ac7}, the group
$\mathbf L^F$ is $\Phi_e^2.D_4(q)$, so $Z^\circ(\mathbf L)$ is a
torus of rank $2$ on whose cocharacter lattice $Y$ the Frobenius
endomorphism acts as $\epsilon q$. Thus
$Z^\circ(\mathbf L)^F\cong Y/(q-\epsilon)Y$. Since
$Z(\mathbf L)=Z^\circ(\mathbf L)Z([\mathbf L,\mathbf L])$ and the centre of
the group $[\mathbf L,\mathbf L]$ of type $D_4$ has order dividing $4$,
the index of $Z^\circ(\mathbf L)^F$ in $Z(\mathbf L)^F$ is a power of $2$.
Hence $A\cong Y/mY\cong C_m^2$, compatibly with conjugation by
$N_G(\mathbf L)$.

Let $g\in\widehat P\setminus A$. Conjugation by $g$
induces an automorphism $w$ of $Y$ with $w^3=1$, as $g^3\in A$, and
$w\ne1$, as $g$ does not centralize $A$. An element of order $3$ of
$\mathrm{GL}_2(\mathbb Z)$ has characteristic polynomial $X^2+X+1$.
Therefore $\det(1-w)=3$, and $1-w$ has elementary divisors $1$ and $3$.
As $3\mid m$, the centralizer $C_A(g)$ has order $3$. Since
$C_{\widehat P}(A)=A$, the centre of $\widehat P$ lies in $A$ and equals
$C_A(g)$. It contains $Z=Z(G)$, of order $3$, and therefore
equals $Z$.

The quotient $\widehat P/Z=P$ is a defect group of $b$.
For $m=3$ its order is nine.

The adjoint group $H$ contains $S$ with index three. A
unipotent character in the indicated series restricts irreducibly
under the central isogeny from $G$ (the isogeny bijection on
unipotent characters). Thus $b$ is $H$-invariant and the
unipotent block $B$ is its unique covering block. The dual of
$H$ is simply connected, so rational semisimple classes are
the Frobenius-stable geometric classes. We need the following
local form of the block parametrization in Enguehard, Theorem~B and
Proposition~17~\cite{ref-c3908ac7}.

For the $D_4$
block only three-elements $x$ whose connected centralizer
contains a geometric Levi subsystem of type $D_4$ contribute.
Proposition~17 also allows a rational triality form. The alcove
calculation below excludes it. When the
centralizer has matched rational type $D_4,D_5,E_6$, the
numbers in its series are respectively $1,2,3$.
In the notation of KM2, Proposition~3.6(b)~\cite{ref-ba9d4530},
$\zeta_+=D_4[1]$ and $\zeta_-=\phi_{13,02}$.
The associated unipotent series over the $D_4$ label
in these three centralizers have relative Weyl groups
$1,C_2,S_3$.

These are exactly the unipotent labels of the
corresponding block in each case. For the block assignment see
Malle, proof of
Theorem~6.2~\cite{ref-c80f2efd}, and for its application with simply connected dual
see Kessar--Malle,
proof of Proposition~8.4~\cite{ref-4d229e1d} and
their Jordan correspondence,
Propositions~4.3 and~4.8 and Section~5~\cite{ref-ba9d4530}. We determine the rational
types and multiplicities here.

Use Bourbaki numbering of the extended $E_6$ diagram. Its central
node $4$ joins $2,3,5$, with tips $0,1,6$ respectively. The
closed fundamental alcove for the coroot lattice gives one point per
geometric class of semisimple elements of order prime to the defining
characteristic. The nodes on whose walls the point lies give simple
roots of its connected centralizer, interpreting node $0$ by the
negative highest root. A centralizer containing a Levi of type $D_4$
must have a branching component, since the centralizers of subtori in
a product of type $A$ have type $A$.

Thus its alcove point is
on all four walls $2,3,4,5$. The possible root types are
$D_4,D_5,E_6$, as zero, one or two additional tips vanish.

Put $u=\epsilon q$, a scalar congruent to one modulo three.
In the twisted group the diagram action is $-w_0$, so on
geometric classes Frobenius acts by this same scalar $u$.
We show that the contributing rational points are killed by $m$.
The four central walls put the representative $x$ on the
two-dimensional central torus of the standard $D_4$ Levi.
If $ux=wx$, the Weyl element $w$ carries this $D_4$
to another $D_4$ Levi subsystem of the centralizer of $x$.

Such Levi subsystems form one orbit there. Indeed in each of the
three diagrams $D_4,D_5,E_6$ there is a single standard
parabolic subdiagram of type $D_4$. Here the subsystem generated
by the four central nodes is itself parabolic in the centralizer,
and the centralizers of $x$ and $ux$ agree. We may therefore
adjust $w$ in the Weyl stabilizer of $x$ to preserve the
two-dimensional torus. The three-part of its finite-order integral
action on this plane is either trivial or has polynomial
$X^2+X+1$.

Its prime-to-three part fixes $x$, since the action
of $u$ on the cyclic group generated by $x$ has three-power
order. In the nontrivial case $(u^2+u+1)x=0$, so $3x=0$.
In the trivial case $(u-1)x=0$. Both imply $mx=0$.
Conversely, use the full standard maximal torus $\mathbf T$ containing the
two-dimensional centre above. In split type the Frobenius endomorphism
acts on $Y(\mathbf T)$ by $q$. In twisted type replace $F$ by its conjugate
$\operatorname{Int}(\dot w_0)F$.

The product of $w_0$ with the diagram
action $-w_0$ is $-I$.
Thus in either case the action is $\epsilon q$, and every $m$-torsion
point $x$ of the centre is rational. The scalar action gives the stated
rational form of its connected centralizer, including the Ennola form
in type $D_5$. The torus $\mathbf T$ is a Sylow $\Phi_e$-torus of this
centralizer and the Frobenius endomorphism fixes its Weyl group pointwise.
Every $e$-split Levi of this centralizer is rationally conjugate to the
centralizer of a subtorus of $\mathbf T$.

Indeed the connected centre of
this centralizer lies in $\mathbf T$, so the Frobenius endomorphism acts
on it by $\epsilon q$ and it lies in every Sylow $\Phi_e$-torus. The
Sylow $\Phi_e$-tori of the simple derived group are rationally conjugate
by Enguehard--Michel, Proposition~2.17(3)~\cite{ref-3678335d}. Lang's
theorem for $\mathbf T$ gives a rational representative of each Weyl
element. The single Weyl orbit of the $D_4$ Levi subsystems therefore
gives one rational class of $e$-cuspidal pairs consisting of a $D_4$
Levi and $\zeta_\epsilon$.

Since inversion belongs to $W(D_4)$, the
resulting $D_4$ has no triality twist.

Recall $m=3r$. The alcove points on this triangle are exactly
the nonnegative triples
\[
 (a_0,a_1,a_6),\; a_0+a_1+a_6=m,\;
                  a_0\equiv a_1\equiv a_6\pmod3 .
\]
Indeed the three tip marks are one, and an $m$-torsion point
must have $a_1\omega_1^\vee+a_6\omega_6^\vee$ in the coroot
lattice. The two minuscule coweights represent opposite generators
of the coweight lattice modulo the coroot lattice. Counting the
three common residues gives
\[
 N=\binom{r+2}{2}+\binom{r+1}{2}+\binom{r}{2}
     =\frac{m^2+3m+6}{6}.
\]
There are three vertices and $3(r-1)=m-3$ nonvertex boundary
points. Weighting each interior, boundary and vertex point by
$1,2,3$ respectively gives $k(B)=N+(m-3)+6$.

The nontrivial linear characters of $H/S$ act on Lusztig series
by multiplication by the nontrivial central elements of the dual.
On the alcove this is the action of the coweight lattice modulo
the coroot lattice: translate by a minuscule coweight and return
to the alcove by the affine Weyl group. This cyclic group of order
three permutes the three special vertices freely (they represent
the three central elements), and hence rotates their triangle.
The only fixed point is $(r,r,r)$.

Its series contains exactly
one character of $B$, fixed under twisting. For an orbit of
three characters of $B$, cyclic Clifford theory gives a common
irreducible restriction to $S$; the unique twist-fixed character
restricts to three distinct constituents. Hence
\[
                   k(b)=(k(B)-1)/3+3.
\]

For $m\ge9$ an abelian subgroup of $\widehat P$ outside $A$
has size at most $3|C_A(R)|=9$, where $R=\widehat P/A$;
thus $A$ is characteristic. On $A[3]$ the generator of $R$
has a single fixed line. After factoring the inner $R$-action,
the kernel of this representation of the normalizer on outer
automorphisms is a three-group: first use the congruence kernel on
$A$, then the derivations $R\to A$, since $R$ acts faithfully.
The normalizer of $R$ on $A[3]$ stabilizes its fixed line.

Its
triangular matrices have order twelve, so the tame maximal-pair
automizer has order at most four. The standard field--graph complement
is abelian. For a cyclic subgroup let $E\le J\le\Out(\widehat P)$
be the lower and upper maximal-pair automizers in the extension of
the simply connected group $G$, for its block dominating $b$.
The proof of \textup{Proposition~\ref{lv:ramification}} bounds the cost by
$[J:E]\exp(E/[E,E])\le |J|\le4$. For the full complement restrict
to the subgroup fixing the central $C_3$ on the simply connected
cover: its pointwise line stabilizer has order six and hence its
maximal-pair automizer has order at most two.

This subgroup is cyclic:
in the split form the central graph inverts $C_3$, and in the twisted
form the whole complement is cyclic. The possible further index two
cost gives $4k(b)<m^2$; innerness passes to a central quotient by the
image of an implementing unit. At $m=3$ the projective defect has
order nine. In the unmatched sign the nonprincipal $A_5$-cuspidal
unipotent block has cyclic defect by Enguehard, p.~354~\cite{ref-c3908ac7},
for ${}^2E_6$ again after the replacement of $q$ by $-q$.
\end{proof}

\phantomsection The matched isolated involution in $E_6$. \begin{proposition}\label{ext:e6-exact-projective}
Let $b$ be the block of the simple group $E_6^\delta(q)$
in row~13 of Table~3 of Kessar--Malle, where $\delta=+1,-1$,
$q$ is odd and $\delta q\equiv1\pmod3$. Write
$m=(q-\delta)_3=3r$, $h=(m+3)/2$, and
$\mathcal P(x)=\prod_{j\ge1}(1-x^j)^{-1}$. Set
\[
 A(r)=[x^6]\mathcal P(x)^{3r}\mathcal P(x^3)^{2r}.
\]
Then the defect order is $3m^6$, and
\[
 k(b)=\frac13\left\{\frac{h}{m}\bigl(A(r)+9r(r+1)\bigr)+8h^2\right\}
       \le120r^6 .
\]
\end{proposition}
\begin{proof}
Let $X$ be simply connected, $S=X/Z(X)$, and $H$ the adjoint
rational group; in this row $|Z(X)|=|H:S|=3$. Write $s$ for the
isolated involution on the dual side of $X$, and $\hat s$ for its
unique involution lift to the simply connected dual of $H$.

Kessar--Malle,
proof of Proposition~4.3~\cite{ref-4d229e1d} explicitly says that the whole union
$\mathcal E_3(X,s)$ is a single block; its twisted counterpart is
given at the end of the same section. Call the corresponding block
of the central quotient $b$. The constituents of the restrictions
to $S$ of $\mathcal E_3(H,\hat s)$ constitute precisely
$\operatorname{Irr}(b)$. Indeed the isotypy $X\to H$ has rational
image $S$, and
Schaeffer
Fry--Taylor--Vinroot, Proposition~4.6~\cite{ref-a34a387e} sends each pullback constituent
into the series of the image of its parameter.

This proves one
inclusion by the single-block assertion. For the converse, take any
character above a chosen character of $b$. The prime-to-three part of
its parameter maps into the class of $s$. It is the unique involution
in its fibre, since the kernel is central of order three. Geometric
conjugacy gives rational conjugacy as this involution has connected
centralizer in the simply connected dual. Hence the character above
belongs to the indicated union.

Let $z$ generate the rational central $C_3$ in the dual of $H$. Its
linear character $\hat z$ generates $\operatorname{Irr}(H/S)$: it is
trivial under pullback along the isotypy and distinct from the identity
since it lies in the series of $z$. Write a Jordan datum of $H$ as
$(\hat st,\nu)$ with $t$ a $3$-element in $C(\hat s)^F$. Its centralizer
is connected by Steinberg's theorem. The canonical correspondence gives
\[
 J_{\hat stz}(\chi\otimes\hat z)=J_{\hat st}(\chi).
\]
When using a rational conjugator to return the new semisimple datum to
its chosen representative, its unipotent label undergoes precisely
pullback by this conjugation; see
Schaeffer
Fry--Taylor--Vinroot, Theorem~2.1(3)~\cite{ref-a34a387e} and
Proposition~6.

3(2)~\cite{ref-a34a387e}.
Consequently fixed characters are exactly fixed decorated rational
classes. The kernel-two covering
$\mathrm{SL}_6^\delta\times\mathrm{SL}_2\to C(\hat s)$ induces a
bijection on rational $3$-classes and preserves unipotent characters
of their centralizers by pullback along their isotypies. The element
$z$ lifts as $(\omega I_6,1)$ for a primitive cube root $\omega$.
At a scalar-stable multiset of the first factor one may choose the
conjugator in its rational special group, since the semisimple
centralizer in algebraic $\mathrm{SL}_6$ is connected, taking the
identity in the second factor.

Thus the rank-one labels are unchanged.

Put $m=(q-\delta)_3$, $r=m/3$, $h=(m+3)/2$. The signed Frobenius
exponent $Q=\delta q$ is $1\bmod m$ and has order three modulo
$3m$. The $m$ fixed eigenvalues split into $r$ triples under scalar
translation by $\omega$. Each triple has product $c\in\mu_r$, each
such $c$ occurring once. Its three multiplicities and three unipotent
labels must agree. The remaining eigenvalues form $2r$ Frobenius
orbits of size three, each individually scalar-stable. Their products
are the distinct primitive elements $c\in\mu_m\setminus\mu_r$, since
$1+Q+Q^2\equiv3\pmod{3m}$ and each orbit is a cubing fibre.

On a scalar-stable class each multiplicity is at most two. Thus every
multiplicity factor contributing a choice has semisimple rank one,
with the two labels trivial and Steinberg. Rational conjugation and
the rational identifications among orbit factors preserve both,
which also follows from their distinct degrees. The isotypies just used
commute with that transport. Therefore a fixed decoration is exactly
a degree-two partition-valued multiset, with colours $c\in\mu_m$ and
determinant $\prod c^{|\lambda_c|}=1$.

Translation by $a\in\mu_m$
multiplies this determinant by $a^2$, so all $m$ determinants occur
equally. Its count is $m^{-1}[y^2]\prod_{j\ge1}(1-y^j)^{-m}=h$.
There are independently $h$ rank-one Jordan labels, so the exact
number of twist-fixed characters of $H$ in the union is $F=h^2$.

If the union count is $K$, cyclic Clifford theory now gives the
equality $k(b)=(K+8F)/3$: each free twist orbit contributes one
irreducible restriction, each fixed character contributes three,
and different orbits have disjoint sets of constituents. For $m=3$
this gives $k(b)=(288+8\cdot9)/3=120$.

To evaluate $K$, the $m$ single eigenvalues give colours with
determinants in $\mu_m$, and the $2r$ triple orbits give colours of
degree three with determinants in $\mu_m\setminus\mu_r$.
Thus $A(r)$ counts all decorations before the determinant constraint.
Twisting all eigenvalues by $a\in\mu_m$ changes their determinant
by $a^6$. These sixth powers fill $\mu_r$, so determinant one
occurs exactly $1/r$ as often as a determinant in $\mu_r$.
Project to that subgroup by summing the three characters of
$\mu_m/\mu_r$ and dividing by three.

The trivial character gives
$A(r)$. For each nontrivial character, put $\omega=e^{2\pi i/3}$.
Its degree-six coefficient is that of
\[
 \left(\prod_{i=0}^{2}\mathcal P(\omega^i x)
       \prod_{i=1}^{2}\mathcal P(\omega^i x^3)\right)^{r}.
\]
Indeed the single colours have $r$ representatives of each
residue, and the triple colours have $r$ of each nonidentity
residue. Through degree six this product equals
$(1-x^3)^{-3r}(1-x^6)^{-3r}$, with coefficient
$\binom{3r+1}{2}+3r=9r(r+1)/2$. Including the independent
rank-one labels gives $K=h(A(r)+9r(r+1))/m$.
For row~13 of KM1, Table~3, and its Ennola counterpart the Levi is a
torus with three-part $m^6$ and relative Weyl group
$W(A_5)\times W(A_1)$.

By KM1,
Theorem~1.2(b),(d)~\cite{ref-4d229e1d}, the simply connected defect
order is $m^6|S_6\times S_2|_3=9m^6$. The central quotient divides
this order by three. Finally $A(r)$ is a polynomial of degree at
most six with nonnegative coefficients
and zero constant term, by expansion of the partition factors. Hence
the displayed formula for $k(b)$ is also a polynomial in $r$
of degree at most six with nonnegative coefficients. Its value at
one bounds it by $120r^6$ for $r\ge1$.
\end{proof}

\begin{proposition}\label{ext:three-e6-projective-scalar-sign}
Let $q$ be odd, $\epsilon\in\{1,-1\}$, and $3\mid q-\epsilon$.
Let $S=E_6^\epsilon(q)_{\rm simple}$ and $b$ its block in row~13 of
Kessar--Malle's Table~3, with the Ennola convention when $\epsilon=-1$.
Each $3'$-subgroup of $\operatorname{Out}(S)$ stabilizing $b$ has
effective order at most two on the modular block algebra modulo
inner automorphisms. Write $m=(q-\epsilon)_3=3r$. For any block $B$
over $b$ on a central $3'$-extension of an almost simple group over
$S$ of $3'$-outer index, one has
\[
         k(B)\le 2k(b)\le240r^6<2187r^6=|D_B|.
\]
\end{proposition}
\begin{proof}
Put $X=E_6^\epsilon(q)_{\rm sc}$.

Its rational center $Z$ has order
three. The unique dominating block $\hat b$ of $X$ has a toral pair
with finite torus $T$, quadratic toral character $\lambda$, abelian
base $A=T_3=C_m^6$ and $C_X(A)=T$. The stabilizer in the Weyl group
is $W_\lambda=W(A_5)\times W(A_1)$. A Sylow three-group of
$N_X(T,\lambda)$ is a defect group of $\hat b$. These are the toral
pair and defect assertions in
Kessar--Malle,
Table~3, Proposition~2.7 and Proposition~4.3~\cite{ref-4d229e1d}. In particular
$|D_{\hat b}|=9m^6$, so $|D_b|=3m^6$ after factoring out $Z$.

Let $\gamma$ be the pinned graph involution, $w_0$ the longest Weyl
element and $n_0$ its Tits representative. The automorphism
$c=\operatorname{Int}(n_0)\gamma$ acts as $-1$ on the pinned torus
and fixes every pinned Tits generator $n_i$. Indeed $w_0\gamma=-1$,
and $w_0s_{\gamma(i)}=s_iw_0$ has length one less than $w_0$.
Using the reduced expressions for $w_0$ from either side gives the
braid relation $n_0n_{\gamma(i)}=n_i n_0$. Moreover $\gamma(n_0)=n_0$
and $n_0^2=(2\rho^\vee)(-1)$ is central. These last identities follow
from the integral Tits relations; see
Adams--Vogan,
Proposition~5.2 and Lemmas~5.3--5.4~\cite{ref-3c7bb559}. Thus $c$ has order two and
commutes with the pinned prime-field map $\phi$.

In split type take Frobenius $F_q$, and represent the graph by $c$.
In twisted type use $cF_q$ instead of $\gamma F_q$. These Frobenius
maps are conjugate by Lang's theorem. More explicitly choose $h$ with
$\gamma F_q(h)=h n_0$. Then conjugation by $h$ identifies their
rational groups, and $h\phi(h)^{-1}$ is fixed by $\gamma F_q$.
Consequently $\phi$ in the signed model induces the standard outer
prime-field class, which generates the twisted field--graph group.
In either form $T$ is the pinned rational torus, and the Tits
generators are rational.

Choose $V$ Sylow in the preimage of
$W_\lambda$ in the Tits group, at the prime three. The kernel of the
Tits map is a $2$-group, so $P=A\rtimes V$ is a defect group of
$\hat b$, with $V=C_3^2$ fixed pointwise by $\phi$ and $c$.

The base $A$ is characteristic in $P$. The $A_5A_1$ root sublattice
has index two in the $E_6$ root lattice by the determinants $12$ and
$3$. Hence at three one may write
\[
  A=\{(x_1,\ldots,x_6)\in C_m^6:\textstyle\sum_i x_i=0\}\times C_m,
\]
where $V$ permutes two disjoint triples and fixes the last factor.
A line moving just one triple fixes $m^4$ elements, and a line
moving both triples fixes $3m^2$ elements: the two common values
$x,y$ satisfy $3(x+y)=0$. The latter is also the size of $C_A(V)$.
An abelian subgroup outside $A$ therefore has order at most
$\max(3m^4,27m^2)<m^6$.

Thus $A$ is the unique largest abelian
subgroup. In particular every maximal-pair normalizer in $X$
normalizes $A$ and its algebraic centralizer's identity component,
the pinned algebraic torus. Indeed every $E_6$ root is primitive
in the weight lattice, so no root vanishes on its full $m$-torsion
$A$ in the scalar Frobenius model.

On $C_X(P)=T^V$ the maximal pair over the toral pair has canonical
character $\eta=\lambda|_{T^V}$. The Brauer map on the torus
idempotent restricts its support from $T_{3'}$ to $(T_{3'})^V$,
and the normalizing orders agree modulo three by orbit counting.
Let $H_0$ be the standard tame field--graph subgroup, represented
in split type by the tame field subgroup and $c$, and in twisted
type by the tame prime-field subgroup. The action of $H_0$ on $A$
is scalar of order at most two, since $(\mathbb Z/m\mathbb Z)^\times$
has $3'$-part two. All its elements preserve $\lambda$ since it is
quadratic, and fix $V$ and the rational Tits representatives.

Take $d\in H_0$ acting trivially on $A$. It centralizes $P$ and
fixes $\eta$. Any $g$ in the lower maximal-pair normalizer belongs
to $N_X(T)$ and can be written $g=t n$, $t\in T$, with $n$ a
rational Tits representative. Therefore
\[
    gd(g)^{-1}=t d(t)^{-1}\in T^V,\;
    \eta\big(gd(g)^{-1}\big)=\lambda(t)\lambda(d(t))^{-1}=1.
\]
The membership in $T^V$ follows also since $g$ normalizes $P$ and
$d$ centralizes it. In the cyclic extension by $d$ the maximal-pair
automizer is unchanged; on the extended pair centralizer extend
$\eta$ with value one on $d$.

The displayed calculation makes this
extension invariant under the lower normalizer. Both indices in
Murai,
Lemma~3.12 and Theorem~3.13~\cite{ref-a45fdb0f} are one, so $d$ acts inner on $kX\hat b$.
Its implementing unit maps to a unit of $kSb$ under the central
$3$-quotient. The complete scalar kernel on $A$ therefore acts
inner on $kSb$.

The diagonal subgroup of $\operatorname{Out}(S)$ is $C_3$, with
the standard field--graph complement, by
Steinberg's
automorphism theorem~\cite{ref-1d372176}. It preserves $b$: diagonal automorphisms
preserve the series of $s$, and Kessar--Malle give a unique block
in the matched row. Every actual $3'$-subgroup projects injectively
to the field--graph complement and is conjugate to its image by a
diagonal element, by Schur--Zassenhaus in the preimage of the image.
This also treats subgroups containing diagonal--field products. In
each case the effective order on $kSb$ is at most two.

In odd characteristic here the Schur multiplier has only its
three-part, so a perfect central $3'$-cover of $S$ is $S$ itself.
In any central $3'$-extension over the almost simple group the
extra center selects a scalar character. At the ramification group
a selected block has the same ordinary count as $b$, by
K\"ulshammer,
Theorem~7~\cite{ref-9602d088}. Ordinary Clifford theory over that block costs at most
the effective order two, also for arbitrary central projective
corrections. The outer index is prime to three, so the defect group
is the same as for $b$. \textup{Proposition~\ref{ext:e6-exact-projective}} gives the strict inequality.
\end{proof}

\phantomsection The opposite involution in $E_6$. KM1, Table~3 and its Ennola version, give the toral row~14 and a
cyclic row~15. For row~14 the signed $A_5$ factor has primary
orbits of lengths $1,2,6$ with multiplicities $1,(m-1)/2,r$.
Their determinants are one since the only fixed three-primary
root for the opposite signed action is one. The union of its
ordinary series has size
\[
 [x^6]\mathcal P(x)\mathcal P(x^2)^{(m-1)/2}\mathcal P(x^6)^r
 = (m^3+27m^2+183m+333)/48\le24r^3 .
\]
The $A_1$ factor contributes at most $(m+3)/2\le3r$.
The product bounds the whole union containing rows~14 and~15 and
therefore bounds row~14 individually.

The toral mark is quadratic, with signed group
$W(B_3)\times C_2$, torus $C_m^4$, and a three-cycle
of shape $J_3+J_1$ on its order-three part. The torus is
characteristic since any abelian subgroup outside it loses two
fixed coordinates and gains at most a factor three. The normalizer
of the cycle in the marked Weyl group induces $C_2^3$ modulo the
cycle. These automorphisms lift to the maximal pair by saturation.
The normalizer of $J_3+J_1$ has tame part of order at most eight:
the two distinct indecomposables have independent scalar heads and
$\operatorname{Aut}(C_3)$ adds a factor two.

The kernel on the
elementary layer modulo the cycle is a three-group by congruence
and derivations. Thus the lower group is the whole tame normalizer.
The field--graph group here is cyclic: for the untwisted opposite
form the field degree is odd, and in the twisted form the graph is
a field power. The local pairing has exponent at most two. We get
$k(B)\le144r^4<3m^4$. Nonisolated parameters use the proper-Levi
alternative. At the exceptional multiplier of ${}^2E_6(2)$ the actual scalar sector matters.

The full-defect ordinary counts on the perfect $2^2$-cover are
88 in the trivial sector and 58 in each faithful double-cover
sector. For a returning outer involution these counts are 134 and 98,
respectively. They can be reproduced from the ordinary
GAP
Character Table Library~\cite{ref-1fc4b375}: split $\operatorname{PrimeBlocks}(T,3)$
by central values $\chi(z)/\chi(1)$ on the ordinary tables of
${}^2E_6(2)$, $2.{}^2E_6(2)$ and their involution extensions.
The other occurring defect orders are $1,3,9$.

Only one nontrivial multiplier character is fixed by the involution.
Any extra prescribed scalar pullback gives the same answer: on
pushout to the divisible group of complex $3'$-roots, the restriction
of the multiplier class to the perfect subgroup determines it, since
$H^1(S,\mathbb C^\times)=0$ and a cyclic quotient has trivial
Schur multiplier. Section~\ref{sec:other} also gives a
degree-divisibility proof of the required estimates.

\phantomsection Rational parameters and central characters in $E_7$. Write $U=E_7(q)_{\rm sc}$, $S=U/Z(U)$ and $v=\epsilon q$.
For a natural central quotient $Q=U/K$, the group above $S$
is $QZ$ in its prescribed central sector. Inflation to $U$ gives
exactly the block with $K$ in its kernel, because $|K|$ divides
two. The central identification commutes with the given conjugation
action. If the diagonal involution exchanges two primitive blocks,
their individual stabilizer embeds in the cyclic field quotient;
its generator can be mixed diagonal--field.

If $C^\circ(s)$ is in a proper Levi, use the canonical Levi
$C_{\mathbf G^*}(Z^\circ C^\circ(s))$. Let $\mathbf L$ be the corresponding primal Levi. The stabiliser
of $e_s^{\mathbf L^F}$ in $N_U(\mathbf L)$ satisfies
\[
  [N_U(\mathbf L,e_s^{\mathbf L^F}):\mathbf L^F]
  \le |C_{\mathbf G^*}(s)/C^\circ_{\mathbf G^*}(s)|\le2 .
\]
Indeed, by (7.1) of Bonnaf\'e--Dat--Rouquier~\cite{ref-8af432a8}, recalled
in Ruhstorfer, \S2.10~\cite{ref-3b9d172f}, the quotient of this stabiliser
by $\mathbf L^F$ corresponds under the duality of relative Weyl groups to
$C_{\mathbf G^*}(s)^{F^*}\mathbf L^*/\mathbf L^*$, where $\mathbf L^*$ is
the canonical Levi. As $C^\circ_{\mathbf G^*}(s)\le\mathbf L^*$, this
quotient has order dividing
$|(C_{\mathbf G^*}(s)/C^\circ_{\mathbf G^*}(s))^{F^*}|$.

\textup{Theorem~\ref{lv:proper}} transports the
primitive right idempotent through its actual labelled transporter.
In type $E_7$, Ruhstorfer, Theorem~4.2~\cite{ref-dbc95cd1}, gives
a Frobenius endomorphism of the regular embedding that commutes with
$F$, stabilizes the primal Levi $\mathbf L$ and, with the diagonal
automorphisms, induces the stabilizer in $\operatorname{Out}(U)$ of
the modular series idempotent $e_s^U$. The proof of Ruhstorfer,
Theorem~4.2~\cite{ref-dbc95cd1}, composes a field endomorphism, a
power of which is $F$, with conjugation by an element of $U$ so that
the composite stabilizes $\mathbf L$ and fixes the Levi series
idempotent $e_s^{\mathbf L^F}$.

In the first case of that proof the
norm of this element for the field endomorphism lies in $\mathbf L^F$.
A further correction by an element of $\mathbf L^F$ then gives the
endomorphism of the theorem. It still fixes $e_s^{\mathbf L^F}$, and
a power of it equals $F$. It therefore normalizes the stabilizer in
$U$ of $\mathbf L$ and $e_s^{\mathbf L^F}$, and centralizes its
quotient by $\mathbf L^F$ since that quotient has order at most two.
Let $\mathbf V$ be the unipotent radical of a parabolic subgroup with
Levi complement $\mathbf L$.

By Ruhstorfer, Lemma~2.1~\cite{ref-dbc95cd1},
with trivial diagram automorphism, the
$(\mathcal OU,\mathcal O\mathbf L^F)$-bimodule
$H_c^{\dim Y_{\mathbf V}}(Y_{\mathbf V},\mathcal O)e_s^{\mathbf L^F}$
then admits an extension of its right action to this stabilizer that
is compatible with a diagonal action of the endomorphism and of the
rational points of the corresponding Levi of the regular embedding.
In the other case that proof extends the bimodule through a cyclic
quotient instead. \textup{Theorem~\ref{lv:proper}} does not use these results.

It requires only the connected centralizer to lie in a proper Levi. The
defining-characteristic part of the index of the proper Levi is
at least $q^{27}$, whereas $h=|Z(U)|_{3'}\le2$, with $h=1$ at even $q$.
Hence the bound $h^2/[U:L]$ of \textup{Theorem~\ref{lv:proper}} is less than $1$. The central index strictly decreases.

The table refers to the primitive blocks of $U$. A block on the
simple quotient belongs to the neutral sector. A nonisolated label
has the proper-Levi exit of Section~\ref{sec:descent}. For a
nonabelian isolated row the calculations below are on the appropriate
primitive lower block.

Here are the row assignments. We use KM1, Proposition 3.1, Tables 1 and 4, Lemma 5.2 and Proposition 5.3~\cite{ref-4d229e1d},
including the Ennola forms, and the corrections
KM2, Remark 6.8 and Proposition 6.9~\cite{ref-ba9d4530}. The nonidentity
quasi-isolated $3'$-labels have order two or four and require odd
$q$. In Table~\ref{ext:rows} a superscript $ * $ denotes a
row giving two primitive blocks exchanged by the diagonal.
An omitted sign condition allows both values of $v\bmod4$.
\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lllc@{}}
\toprule
Rows & Connected centralizer, up to isogeny & Exit & $v\bmod4$\\
\midrule
3, 4 & $D_6 A_1$ & isolated & both\\
5 & $A_7^\epsilon$ & isolated & both\\
$6^*,7^*$ & $A_7^{-\epsilon}$ & isolated & both\\
8, 9 & $E_6^\epsilon T_1$ & proper Levi & both\\
$10^*,11^*$ & $E_6^{-\epsilon}T_1$ & proper Levi & both\\
12 & $(A_3^\epsilon)^2A_1$ & isolated & $1$\\
13 & $(A_3^{-\epsilon})^2A_1$ & isolated & $-1$\\
$14^*$ & $A_3(q^2) A_1$ & isolated & both\\
15, 16 & $D_4 A_1^2T_1$ & proper Levi & $1$\\
17, 18 & $D_4 A_1^2T_1$ & proper Levi & $-1$\\
19 & ${}^2D_4 A_1(q^2)T_1$, matched torus & proper Levi & $-1$\\
$20^*$ & ${}^2D_4 A_1(q^2)T_1$, opposite torus & proper Levi & $1$\\
\bottomrule
\end{tabular}
\caption{Nonidentity quasi-isolated series at three. $T_1$ denotes
the connected central torus. Signs on $A,E$ specify the split or
unitary rational form.}\label{ext:rows}
\end{table}

Rows 1, 2 and the auxiliary line 2b are at two.
The auxiliary series 10b belongs to row 10.
The correction in KM2, Proposition 6.9~\cite{ref-ba9d4530} places the two
$E_6$-cuspidal series of the matched form in row 8.
An abelian exit is available independently for rows
$4,7,11,13,16,18$: the torus centres of their cuspidal Levis
in KM1, Table 4 and Proposition 5.3~\cite{ref-4d229e1d} give respective rank bounds
$3,1,1,5,3,2$. These are defect groups of the actual upper block
by the tame-index argument. Ardito--Sambale, Theorem 17~\cite{ref-a9ab98e4} proves $k(B)\le |D_B|$ for every
three-block of abelian defect rank at most five.

For clarity on the last two signs, take the standard $E_7$
subsystem of $E_8$ perpendicular to $e_7+e_8$. With
$a=e_7-e_8$, the order-four parameter is represented by
$x=(e_5+e_6)/2+a/4$ modulo the coweight lattice. Its integral
roots have type $D_4 A_1^2$, with central axis $a$. Let $u$
change signs on $e_1,e_6$, and $w=s_a$. Each sends $x$ to
$-x$ modulo the coweight lattice: $ux+x=e_5+a/2$ is a
coweight and $wx+x=e_5+e_6$ a root-lattice vector.

The rational Weyl choices are $1,uw$ when $v=1\bmod4$,
and $u,w$ when $v=-1\bmod4$; the component group has order two.
The representatives exchanging the two $A_1$ factors are $uw$ and $u$,
respectively. The first reverses the central axis and the second
fixes it. The rational class exchanging the factors therefore has
the opposite torus of row 20 when $v\equiv1\bmod4$, as at $q=25$,
and the matched torus of row 19 when $v\equiv-1\bmod4$.
For $q\equiv1\bmod3$, where $v=q$, the opening paragraph of
KM1, \S5, p.~345~\cite{ref-4d229e1d}, interchanges the congruences
for rows 19 and 20.

\phantomsection Which isolated blocks factor through the simple group. On the double cover, rows 3 and 4 always have trivial central
character. Row 5 has trivial central character exactly at
$v=1\bmod4$, and rows 6 and 7 exactly at $v=-1\bmod4$.
Each of rows 12 and 13 has trivial central character when it occurs.
Both blocks in row 14 have faithful central character. To check this,
the central character is trivial exactly when $s$ lifts rationally
through the dual simply connected cover: this is the annihilator
of $Z(U)$ in rational torus duality.

Multiplying $s$ by a
commuting $3$-element preserves its obstruction in $\mu_2$.
For $D_6A_1,A_7,A_3^2A_1$, the alcove representatives are
$\omega_1^\vee/2,\omega_2^\vee/2,\omega_4^\vee/4$, respectively,
in Bourbaki numbering, by Bonnaf\'e, \emph{Quasi-isolated elements in reductive groups}, Theorem 5.1 and Table III~\cite{ref-3c5f857f}. The
first and fourth fundamental coweights belong to the coroot lattice;
the second has order two modulo that lattice. Testing $(v-1)x$
in the coroot lattice gives the two involution assertions on the
matched torus.

For the quartic class use the scalar torus sign
congruent to one modulo four; this gives the nonexchanged rational
form and a rational lift. For a disconnected centralizer, passage
to the other rational form changes the obstruction by a central
commutator, which is nontrivial by Steinberg's connected-centralizer
theorem and Bonnaf\'e, Lemma~2.7 and Corollary~2.8(a)~\cite{ref-3c5f857f}.
This gives the claimed sectors without any choice of upper extension.

In the five remaining rows the following bounds use the defect
group and its toral pair. They apply to an individual covering
block even if its inertia contains a mixed diagonal--field element.
\begin{center}
\begin{tabular}{@{}crrr@{}}
\toprule
Row & Bound on $k(b)$ & Bound on $k(B)$ & $\delta(B)$\\
\midrule
3 & $1470r^7$& $11760r^7$&$9m^7$\\
5 & $714r^7$& $5712r^7$&$9m^7$\\
$6^*$ & $57r^4$& $114r^4$&$3m^4$\\
12 & $627r^7$& $10032r^7$&$9m^7$\\
$14^*$ & $57r^4$& $228r^4$&$3m^4$\\
\bottomrule
\end{tabular}
\end{center}
Every entry in the third column is strictly smaller than the last,
as $9m^7=19683r^7$ and $3m^4=243r^4$.

\phantomsection Ordinary counts. Let $\mathcal P(t)=\prod_{j\ge1}(1-t^j)^{-1}$. For row 3 the
$D_6 A_1$ whole-series estimate also includes row 4.
It uses the two-power central isogeny to the simply connected
$D_6,A_1$ factors. The $A_1$ count is $h=(m+3)/2$;
the six inverse pairs on the orthogonal space contribute
\[
 [t^6](2+t+4t^2+5t^3+14t^4+20t^5+42t^6)
 \mathcal P(t)^{(m-1)/2}\mathcal P(t^3)^r .
\]
At $m=3$ the result after multiplication by $h$ is 525 for
the two rows together. For a uniform bound replace
$(m-1)/2$ by $2r$, use $h\le3r$, and refine each part
in at most $r$ ways.

The coefficient at degree six with the two
exponents $2,1$ is 490, giving $k(b)\le1470r^7$.
Here the connected rational dual centralizer and
$3\nmid |Z(U)|$ give bijective restriction from the individual
regular block by KM2, Proposition 5.1(a)~\cite{ref-ba9d4530}.

In rows 5 and 12 take a regular embedding with central-torus order
$q+\epsilon$, prime to three. Lang's theorem gives a rational
$3'$-lift of $s$; the centralizer upstairs is connected.
The restrictions of its ordinary series supply all the required
diagonal orbits downstairs, by the regular-embedding rule of
KM2, Proposition 5.1 and proof of Proposition 6.1~\cite{ref-ba9d4530}.
The upper counts on the regular group bound those orbit numbers.
In the two cases the bounds are $V_8(m)$ and $hV_4(m)^2$,
where
\[
 V_i(m)=\frac1m[t^i]\mathcal P(t)^m\mathcal P(t^3)^{2r},\; i=4,8 .
\]
Each $3$-eigenvalue orbit has length one or three in these
degrees.

Imposing determinant one divides the count by $m$,
since $3\nmid i$; scalar translation gives equal determinant
fibres. There are $V_8(3)=357$, $V_4(3)=19$.
A partition of size at most $i$ has at most $i$ parts, so
refining each color $r$ ways gives $V_i(m)\le r^{i-1}V_i(3)$.
In row 5 each diagonal orbit has at most two members, giving
$k(b)\le714r^7$. Only the constituent assertion in
KM2, Proposition 5.1(a)~\cite{ref-ba9d4530} is needed for this disconnected
rational centralizer.

\phantomsection The diagonal twist in row 12. Write $H=E_7(q)_{\rm ad}$, so $H/S=C_2$. The rational
order-four lift $t\in\mathbf H^{*F}$ of the row-12 parameter was
identified above: the coroot coefficients of $\omega_4^\vee$
are $(4,6,8,12,9,6,3)$ and $v\equiv1\bmod4$.
Let $z$ be the central involution of $\mathbf H^*$.
The nonidentity component of the adjoint centralizer conjugates
the lift $t$ to $zt$, by the central commutator of Bonnaf\'e,
Lemma~2.7 and Corollary~2.8(a)~\cite{ref-3c5f857f}.
Steinberg's connected-centralizer theorem and Lang's theorem give
a rational conjugator $n$, with $n^2\in C_{\mathbf H^*}(t)^F$.
On the extended Dynkin diagram the component exchanges the two
$A_3$ arms left by deletion of node 4 and fixes the $A_1$.

There is one block $a$ in $\mathcal E_3(H,t)$. Indeed,
the adjoint group is the quotient of the regular group by its
connected central torus on rational points. This torus has
$3'$-order, and inflation identifies the entire rational series
at $tu$ for each commuting three-element $u$, by
Schaeffer Fry--Taylor--Vinroot, Lemma 4.9~\cite{ref-a34a387e} and connectedness of the dual centralizers.
Thus the one regular block in
KM2, Table 4, Proposition 6.3 and Remark 6.4~\cite{ref-ba9d4530} gives one block
in the trivial central sector.

The connected centralizer is a
central quotient of the simply connected $A_3^2 A_1$ of
two-power degree (the root-lattice index is four).
Its three-elements lift uniquely, their centralizers in the
cover are connected, and isotypy preserves their unipotent labels.
The resulting label set of $a$ is
$\Omega\times\Omega\times\Delta$, where
\[
 V=|\Omega|=V_4(m)=\frac{m^3+18m^2+75m+42}{24},
 \; |\Delta|=h.
\]
The polynomial results by expanding the coefficient above in degree
four. The generator of $\Irr(H/S)$ multiplies the dual parameter
by $z$ and preserves its unipotent Jordan label, by
Schaeffer Fry--Taylor--Vinroot, Theorem 2.

1(3)~\cite{ref-a34a387e}. Conjugating back by $n$ interchanges
the two copies of $\Omega$; the two induced bijections are inverse
since $n^2$ acts by rational inner conjugation. This also follows
from rational transport of the type-$A$ partition labels.
On $A_1$ it fixes each semisimple inverse-pair class and fixes
both $1$ and Steinberg at the identity. Thus precisely $hV$
of the $hV^2$ labels are fixed.

Each moving pair restricts to one irreducible of $S$; each fixed
label splits into two. Every constituent in this row belongs to
the unique block $b$, and all its characters occur by
KM2, Proposition 5.1(a)~\cite{ref-ba9d4530}, or cyclic Clifford theory. Since the
twist fixes $a$ and quotient twists are transitive on covering
blocks, $a$ is the unique $H$-block above $b$. In particular
\[
 k(a)=hV^2,\; k(b)=\frac{hV(V+3)}2\le627r^7 .
\]
For example $q=13$ gives $k(b)=627,\ k(a)=1083$.

For rows 6 and 14 the restriction argument is on each exchanged
pair. The counts of primitive regular blocks and of the lower
blocks in KM2, Propositions 6.1, 6.3 and Remark 6.8~\cite{ref-ba9d4530} force
orbits of size two; rows 6 and 7 are distinguished by defect.
A representative of each lower orbit has the same count as the
single regular block covering it KM2, Proposition 5.1(b)~\cite{ref-ba9d4530}.
The unmatched degree-eight factor in rows 6 and 7 has reciprocal
eigenvalue orbit lengths $2,6$ away from the trivial eigenvalue.
The two-core partition formula bounds row 6 by
\[
 ([t^4]+[t])\,\mathcal P(t)^{h}\mathcal P(t^3)^r \ \le\ 57r^4 .
\]
Indeed at $r=1$ the coefficients are $54$ and $3$, and
$h\le3r$.

This sum counts both regular blocks in rows 6 and 7.
In row 14 the modular series of the regular group is a union of
blocks, each meeting the ordinary series, by KM1,
Theorem~2.3(a),(b)~\cite{ref-4d229e1d}. The ordinary series lies
in one regular block by KM2, Proposition~6.3 and
Table~4~\cite{ref-ba9d4530}, so that block exhausts the modular
series. Its rational factors are
$\mathrm{SL}_4(q^2)$ and $\mathrm{SL}_2(q)$ up to a
two-power isogeny, with $(q^2-1)_3=m$. Therefore \emph{each}
of the two faithful blocks has $k(b)=hV\le57r^4$; for
$q=13$ each has 57 characters on $U$.

All the central isogenies used for these determinant-one and
exchanged-form counts have two-power degree, so they give bijections
on three-elements and on the unipotent characters of their connected
centralizers.

\phantomsection Intrinsic upper bounds from the defect group. In rows 3, 5 and 12 the maximal pair of
KM1, Proposition 2.7, Lemma 5.2 and Proposition 5.3~\cite{ref-4d229e1d}
has toral base $A=C_m^7$, and $R=P/A=C_3^2$ acts on two
disjoint triples, fixing a seventh line. For $D_6 A_1$ these
are the six orthogonal axes and the $A_1$-line. For $A_7$
use the sum-zero module on eight letters: the last two coordinates
compensate the sum of the first six, leaving their difference free.
For $A_3^2 A_1$ the fourth coordinate in each four-space is
determined by the first three.

All three subsystem lattice indices
are powers of two. An abelian subgroup projecting to a line in
$R$ has order at most $3m^5$, and one projecting onto $R$
has order at most $9m^3$. Thus $A$ is characteristic in $P$
and $C_P(A)=A$.

The reduction $A/3A$ has two regular three-dimensional modules
for distinct cyclic quotients of $R$, and a trivial line.
These three indecomposables have endomorphism residue field
$\mathbb F_3$. The linear centralizer modulo its normal
three-subgroup therefore acts by three signs. The linear normalizer
preserves the pair of kernel lines in $R$, inducing a subgroup
of the signed permutation group on two letters, of order eight.
Thus its prime-to-three part is at most $64$.

The map from
$\Out(P)$ to this normalizer modulo $R$ has three-group
kernel. Indeed reduction on $A$ has three-group kernel, and
automorphisms fixing $A$ pointwise act trivially on $P/A$
by faithfulness and embed in the derivations into $A$.
The assertion modulo $R$ follows on first removing an inner action.

Let $E\triangleleft J_0$ be the images in $\Out(P)$ of the
lower and upper stabilizers of the lower canonical character.
Both $E$ and $J_0/E$ have order prime to three.
Write $W$ for the relative Weyl group of the lower toral pair.
The centraliser $C_U(A)$ is the torus. Its block has a unique ordinary
character $\lambda$ of order prime to three, the inflation of its
character on the $3'$-part of the torus. The block and $\lambda$ have
the same stabiliser, so the fusion automorphism group of $A$ is $W$.

An element of $E$ restricts to
$N_W(R)/R$, faithfully by the three-kernel argument.
Conversely saturation extends any element of $N_W(R)$ to $P$:
$A$ is fully centralized because it is the unique abelian
subgroup of its order, and the element normalizes
$\operatorname{Aut}_P(A)=R$. Hence $E\cong N_W(R)/R$.
The calculation on the compatible central quotient or central
product has the same marked pair, as the central kernel is tame.

In row 3, $W=W(D_6)\times C_2$: the even coordinate signs
constant on the two triples must coincide. Independent inversions
of the two cycles and their interchange give $D_8$ modulo $R$,
where $D_8$ has order eight. Including the $A_1$-line gives
$E=D_8\times C_2^2$. In row 5,
$W=S_8\times\langle-1\rangle$, since the signed scalar $-1$
fixes the quadratic mark. The two fixed letters and the central
sign again give $E=D_8\times C_2^2$. In row 12,
$W=(S_4\wr C_2)\times C_2$ interchanges the two $A_3$-arms,
and $E=D_8\times C_2$. In particular all three abelianizations
have exponent two.

For $\Gamma=X/X[b]$ the canonical-character pairing of
Malle--Navarro--Sp\"ath, Theorem 4.2(a)~\cite{ref-915c839c} has quotient of order at most
$[J_0:E]$ and kernel embedding in $\operatorname{Hom}(E,\mathbb C^\times)$.
The central kernel and the component act internally, so $\Gamma$
is a quotient of a subgroup of the abelian diagonal--field group
$C_2\times C_f$, where $q$ has field degree $f$. Its elementary
abelian pairing kernel has order at most four. Since $|J_0|\le64$,
the costs in rows 3, 5 and 12 are at most $8,8,16$.

In rows 6 and 14, $A=C_m^4$ and $R=C_3$. The normal
four-group on the moved triple of signed coordinates (row 6),
or the normal four-group in $S_4$ (row 14), gives three
nontrivial character lines permuted cyclically. The fourth line
is fixed on reduction modulo three. An abelian subgroup outside
$A$ has order at most $3m^2<m^4$, so $A$ is characteristic.
On $V_0=A/3A$ a generator $x$ of $R$ has Jordan blocks
of lengths three and one. The linear normalizer acts on $R$ and
on the two lines
\[
 V_0/\ker(x-1)^2,\;
 \ker(x-1)\big/\big(\ker(x-1)\cap\operatorname{im}(x-1)\big).
\]
The kernel of these three signs is a three-group: after centralizing
$x$, the last two signs give the full unit group modulo the
radical of the module endomorphism algebra.

Reduction and
derivations as above show that every tame subgroup of $\Out(P)$
embeds in $C_2^3$. In row 6, $W=W(C_4)$; normalizing signs
are constant on the triple with an independent fourth sign, and
a transposition inverts $R$. Saturation therefore already puts
$N_W(R)/R=C_2^3$ in $E$, giving $J_0=E$.
In row 14 we need only that $J_0/E$ and the pairing kernel
both have exponent at most two. Because the diagonal exchanges
the primitive blocks, their outer stabilizers inject into the
cyclic field quotient.

The effective cyclic group has order at
most two in row 6 and four in row 14. \textup{Proposition~\ref{lv:ramification}} now
gives all five bounds in the table, for any upper scalar cocycle.

\phantomsection Unipotent blocks in $E_7$. For the principal block the tame pure fields centralize a Sylow
subgroup by the subfield order formula. The diagonal grade acts inner: the simply connected dual of
the adjoint group has a central involution, and twisting the covering
unipotent block by the corresponding linear character gives a
distinct block because the two Broué--Michel parameters differ.
Hence this diagonal grade acts inner, by the projection argument
given below. An outer field--diagonal product can be represented
by a product of these grades.

The number on the lower block is
at most $128\cdot128r^7$: the first 128 bounds the unipotents
of every connected centralizer using the simply laced character
tables (rank at most seven), and the second follows by the
determinant average at $-2$ as for $E_6$. The point count
can be made on the adjoint group, whose dual is simply connected;
its unipotent block restricts bijectively to the neutral
simple-group block. Thus $k(B)<81m^7$. By KM1, Proposition~8.3
and Table~10~\cite{ref-4d229e1d}, every unipotent block of $U$
or of a central quotient of $U$ with nontrivial abelian defect
at a bad prime appears in that table up to Ennola duality.

The only $E_7$ entry is at two, and its Ennola dual has the same
prime. An abelian unipotent defect at three is therefore trivial,
and the index prime to three preserves it upstairs.
\begin{proposition}\label{ext:three-e7-unipotent-d-four}
Let $3\nmid q$, choose $\epsilon=\pm1$ with
$q\equiv\epsilon\bmod3$, and put $m=(q-\epsilon)_3$.
In type $E_7(q)$, the unique nonprincipal unipotent $3$-block
$b$ with nonabelian defect is the $D_4,\zeta_\epsilon$ block.
On the simple group and its natural simply connected cover,
\[
 k(b)\le \frac{m^3+27m^2+247m+525}{48}
          \le32(m/3)^3,\; |P|=3m^3.
\]
The diagonal automorphisms act by inner automorphisms of the
modular block algebra, and the effective prime-to-three field
action has order at most two.

In particular this unipotent block
satisfies the bound on its prescribed covering block.
\end{proposition}
\begin{proof}
Write $G=E_7(q)_{\rm sc}$, $H=E_7(q)_{\rm ad}$, and let
$S=G/Z(G)$ be the image of $G$ in $H$.
By Enguehard, Theorem~A and the table for $E_7(q)$
on p.~354~\cite{ref-c3908ac7}, every nonprincipal unipotent $3$-block of
$G$ other than the $D_4,\zeta_\epsilon$ block is the block of a unipotent
character of $G$ of central $3$-defect. As $Z(G)$ is a $3'$-group, such a
block has defect zero. Let $\mathbf L$ be the $D_4$ Levi subgroup of the
$D_4,\zeta_\epsilon$ block.

In this table $\mathbf L^F$ is
$\Phi_1^3.D_4(q)$ for $\epsilon=1$ and $\Phi_2^3.D_4(q)$ for $\epsilon=-1$.
The relative Weyl group is
$W(B_3)$ for either sign by
Malle--Navarro, Table~1 and the paragraph following it~\cite{ref-71fc02a1}.
The torus $Z^\circ(\mathbf L)$ has rank $3$, and by the form of
$\mathbf L^F$ the Frobenius endomorphism acts on its cocharacter lattice
as $\epsilon q$. Consequently the Sylow $3$-subgroup of
$Z^\circ(\mathbf L)^F$ is isomorphic to $C_m^3$. As
$Z(\mathbf L)=Z^\circ(\mathbf L)Z([\mathbf L,\mathbf L])$ and the centre of
the group $[\mathbf L,\mathbf L]$ of type $D_4$ has order dividing $4$, it
follows that $Z(\mathbf L)^F_3\cong C_m^3$.

By Enguehard,
pp.~356--357~\cite{ref-c3908ac7}, a defect group $P$ of $b$ is a
nonabelian extension of $Z(\mathbf L)^F_3$ by a group of order $3$.
Thus $|P|=3m^3$.

The characteristic-three block algebra on $G$ factors through
$S$: the center is a $3'$-group and a unipotent character in the
block is trivial on it. In addition the simple-group block is covered
by a unipotent block $B$ of $H$. Indeed pullback by the central
isogeny bijects unipotent characters and their restrictions to $S$
are irreducible; see
Dudas--Malle, \emph{Rationality of extended unipotent characters},
Section~2.2~\cite{ref-8b49c6c9}. This restriction also proves that the block of $S$
is $H$-stable.

When $q$ is odd let $\nu$ be the nontrivial character of
$H/S$. Its dual is the central involution in the simply connected
dual group. Hence $\nu B\ne B$: the two blocks lie in the
disjoint Brou\'e--Michel series for the $3'$-parameters $1$
and that involution. These are exactly the two covers, by twist
transitivity for the cyclic $3'$-quotient. In characteristic
three the involution on $kH b$ given by the twist $\nu$ swaps
its two block summands. Its fixed algebra is $kS b$.

Projection
onto the $B$-summand is therefore an $H$-equivariant algebra
isomorphism $kS b\cong kH B$; conjugation by $h\in H$ on
the latter algebra is implemented by its unit $h e_B$.
In particular the diagonal action is inner and $k(b)=k(B)$
by taking dimensions of centers. For $q$ even, $G=S=H$.

We count $B$ so that the dual of the group being counted is
simply connected. For a rational $3$-element $x$ in this dual,
the toral $e$-series of the trivial local centralizer character,
where $e=\operatorname{ord}_3(q)$, corresponds to characters in
the principal block. This is
Kessar--Malle, \emph{Jordan correspondence and block distribution
of characters}, Propositions~4.3 and~4.8 and the opening of
Section~5~\cite{ref-ba9d4530}, which passes Theorem~1 to adjoint groups by central
quotient of a regular embedding.

There is no twin case here.
Thus only unipotent characters outside this local series can
contribute. Let $u=\epsilon q$ and let $t$ represent the class of $x$ in the
closed affine alcove. Its zero walls give a base of the centralizer root
system $\Psi$ by Bonnaf\'e, Proposition~3.13(a)~\cite{ref-3c5f857f}.
Rationality and $-1\in W(E_7)$ give a Weyl element carrying $t$ to $t^u$.
The roots vanishing on these two points agree. Multiply the Weyl element
on the left by an element of $W(\Psi)$, which fixes $t^u$, to obtain $w$
preserving the base.

If $n$ is the order of $u$ on $\langle t\rangle$,
then $w^n$ fixes $t$. Connectedness of its centralizer gives $w^n\in W(\Psi)$.
Since it preserves the base, $w^n=1$. As $u\equiv1\bmod3$, $n$ is a
power of three. The Weyl element $\epsilon w^{-1}$ carries $t^q$ to $t$.
Lang's theorem realizes its twist of the split Frobenius, fixing $t$
and acting on the torus as $uw^{-1}$. The twist represents the rational
class of $x$ because the centralizer is connected.

If every component of $\Psi$ has type $A$, each orbit of components under
$w$ has odd length $j$. Its return $w^j$ acts trivially on the component
diagram, whose automorphism group has order at most two. On that component
the returning torus action is $\epsilon q^j$. The resulting linear or
unitary factor has all its unipotent partition labels in the signed
toral $e$-series, so there is no contribution.

Otherwise the unique trivalent vertex of the affine diagram and its three
neighbors are zero walls. They span the standard $D_4$. Since $w$
preserves the base and its unique branched component, it preserves this
set of four vertices. The perpendicular root system has type $A_1^3$.
The lattice $Q(D_4)\perp Q(A_1)^3$ has index four in $Q(E_7)$.
Thus the point $t$ of three-power order annihilating the $D_4$ roots lies
on the torus of the three complementary coroots.

Their reflections give
all independent signs. The lattice $Q(E_7)$ glues the three nonzero
discriminant classes of $Q(D_4)$ to the three axial classes represented
by half the sum of two distinct $A_1$ roots. Each axis permutation
therefore extends to a lattice isometry by its matching $D_4$ triality.
It belongs to $W(E_7)$ since the $E_7$ diagram has no automorphisms.
Thus the marked normalizer induces all signed permutations. The orbit
of $t$ under this group is $u$-stable since $w$ preserves the marked
$D_4$.

Each contributing class gives such an orbit, and two points in
one orbit give the same rational class by connectedness of the centralizer.
The $u$-stable unordered triples of inverse pairs therefore bound the
number of contributing classes. Let $d=(m-1)/2$, and
write $a,b,c$ for distinct nontrivial singleton inverse pairs.
The contributing triples of fixed pairs give the following bounds
outside the local toral series.
\[
\begin{array}{c|rrrrrrr}
 \text{triple} &111&a11&aa1&ab1&aaa&aab&abc\\
 \text{root type} &E_7&D_6&D_5A_1&D_4A_1&E_6&D_5&D_4\\
 \text{bound} &16&5&4&2&5&2&1
\end{array}
\]
The other stable triples are the $m/3$ orbits of length three,
each with triality centralizer and surplus at most two.

Thus the total is bounded by
\[
 16+14d+3d(d-1)+\binom d3+2m/3
   =\frac{m^3+27m^2+247m+525}{48}.
\]
The polynomial has positive coefficients and value $32$ at
$m=3$, proving the second bound and $2k(b)<3m^3$.

For the field action we work back in $G$, where the derived
group is simply connected as required in
Kessar--Malle, Definition~7.10 and Theorem~7.12(d)~\cite{ref-4d229e1d}.
For the indicated $D_4$ good pair put $L=\mathbf L^F$,
$A=Z(L)_3=C_m^3$, and let $v$ be the block of
$\zeta_\epsilon$. The center of the derived $D_4$ has
$3'$-order, so the cuspidal character has central $3$-defect.
The good-pair properties and Kessar--Malle, Proposition~2.7(a),(b),(g)~\cite{ref-4d229e1d},
give $C_G(A)=L$, $N_G(A,v)/L=W(B_3)$, and
$C_P(A)=A$, with $R=\operatorname{Aut}_P(A)$ generated by
a three-cycle on the complementary axes.

The signed coordinate
description follows from the same index-four $D_4A_1^3$ root
lattice. The full $N_G(A)$ has the same signed permutation bound
on $A$. Indeed the algebraic centralizer of $A$ is the $D_4$
Levi: the vanishing tests on the complementary axes are $z_i=1$ and $z_i^{\pm1}z_j^{\pm1}=1$,
none identically true on $A$; the pointwise Weyl stabilizer
acts trivially on the three axes. Thus a normalizer preserves
the Levi and induces isometries of its orthogonal $A_1^3$.

An abelian subgroup of $P$ projecting nontrivially to $P/A$
has order at most $3|C_A(R)|=3m<m^3$, so $A$ is
characteristic. Let $V=A[3]$. A generator of $R$ acts on $V$
as one Jordan block of size three. Its centralizer in
$\mathrm{GL}(V)$ is the unit group of
$\mathbb F_3[x]/(x-1)^3$, of order $18$. A coordinate
transposition inverts the three-cycle, so
$N_{\mathrm{GL}(V)}(R)$ has order $36$, with prime-to-three
part four.

The uniqueness of $A$ among abelian subgroups of $P$ of order
$m^3$ makes it fully centralized. Saturation extends each element
of $N_{W(B_3)}(R)$ on the toral subpair to the maximal pair.
Restriction induces a homomorphism from $\Out(P)$ to
$N_{\mathrm{GL}(V)}(R)/R$ with three-group kernel. After an inner
adjustment, an automorphism in the kernel fixes $V$ pointwise.
It fixes $P/A$ by faithfulness of $R$ on $V$, and its action
on $A$ lies in a congruence three-group.

The automorphisms
fixing both $A$ and $P/A$ pointwise embed in the derivations
from $P/A$ to $A$. The lower automizer therefore induces every
element of $N_{W(B_3)}(R)/R=C_2^2$, since the normalizing signs are constant
on the three letters and the permutation part is $S_3$.
The stabilizer of the lower canonical character has prime-to-three
image in $\Out(P)$ containing the lower automizer. Both images embed
in $N_{\mathrm{GL}(V)}(R)/R$, whose prime-to-three subgroups have
order at most four, so the two images coincide.

The remaining pairing group embeds in the character group of
$C_2^2$ by the proof of \textup{Proposition~\ref{lv:ramification}},
so its exponent divides two.
The identification of $kGb$ with the
corresponding block algebra on $S$ respects field actions.
After the ineffective diagonal subgroup is removed the remaining
outer action is cyclic, so $2\max(3,k(b))<|P|$ gives the
assertion for the individual upper block.
\end{proof}

\phantomsection Reduction to isolated labels in $E_8$. The Schur multiplier is trivial and the outer group is cyclic. The
preimage of the socle is $S\times Z$; $X/S$ is abelian as a central
extension of a cyclic group. Extend the prescribed character of $Z$
to this abelian quotient and twist it off. At the inertia of the selected
lower block we may therefore work on $S\rtimes H$, with $H$ a cyclic
field group. Write $S=\mathbf G^F$, $\mathbf L$ for a Levi, and
$F_0^{|H|}=F$.
At a nonisolated label the dual geometric class of $s$ is $F_0^*$-stable.

Lang's theorem supplies an $F_0^*$-fixed representative. Its $F^*$-class is the required rational class because $C=C_{\mathbf G^*}(s)$ is connected. The Levi $\mathbf L^*=C_{\mathbf G^*}(Z^\circ(C))$ is the minimal Levi containing $C$, hence proper and $F_0^*$-stable. Choose the simultaneously dual $F_0$-stable Levi $\mathbf L$ using Ruhstorfer, Lemma~4.6 and Remark~4.7~\cite{ref-3b9d172f}. The labelled relative normalizer is $\mathbf L^F$, since the entire dual centralizer lies in $\mathbf L^*$.

Over a complete splitting $p$-modular system the top cohomology module $M$ for the two series is an integral Morita bimodule. The identity regular embedding of $E_8$, the trivial diagram automorphism and $F_0$ meet the hypotheses of Ruhstorfer, Theorem~2.28, Proposition~5.7 and Theorem~5.8~\cite{ref-3b9d172f}. These results give the diagonal field action on $M$, restricted to $H$ if a larger series stabilizer was used. There is a unique primitive block $c$ on the right with $bM=Mc$, and it is $H$-stable.

Marcus's lifting theorem in Ruhstorfer, Theorem~1.7(b), applied to $bMc$, gives an integral Morita equivalence on the covering algebras for $S\rtimes H$ and $\mathbf L^F\rtimes H$. It pairs the given upper primitive idempotent with one upper primitive idempotent. Extension to the fraction field gives equality of ordinary counts. Bonnaf\'e--Dat--Rouquier, Theorem~7.7~\cite{ref-8af432a8}, identifies lower defect groups, and both upper indices are $p'$.

The defining-characteristic part of the index of the proper
Levi is $q^{120-|\Phi^+(\mathbf L)|}>1$. Restoring the central
character preserves both the ordinary count and the strict decrease in
central index. This is an induction comparison for the selected
nonisolated block. For the full-defect principal block use
\textup{Proposition~\ref{exc:eightprincipal}}. For an isolated nonidentity label
the rational forms below are those of KM1, Table~6, Lemma~6.6 and
Propositions~6.7 and 6.11, with the Ennola and small-field restrictions
in those tables.

\phantomsection Abelian defect. The nonidentity rows $5,11,13,14,15,16,17$ have ranks bounded respectively by $1,2,2,1,4,3,2$. For an abelian unipotent defect group, KM1, Theorem~7.12(d) and Proposition~7.13(d), give $P=Z(\mathbf L)^F_3$ for the good $e$-cuspidal pair. The Levi centre is connected because a subset of the simple roots spans a primitive sublattice of the $E_8$ character lattice. A Sylow $\Phi_e$-torus is a full maximal torus with scalar Frobenius $\epsilon q$, and one can choose it to contain the torus defining $\mathbf L$.

If the derived Levi has only type-$A$ factors, the toral $e$-series contains all its unipotent labels. Its size is $k(W(\mathbf L))$ by Brou\'e--Malle--Michel, Theorem~3.2(2)~\cite{ref-ca5435fa}, the product of the partition counts for these matched factors. Positive derived rank therefore precludes an $e$-cuspidal source in this case. The torus alone labels the principal block. Every remaining Levi has derived rank at least four, giving $\operatorname{rank} P\le4$. In all these abelian cases Ardito--Sambale, Theorem~17~\cite{ref-a9ab98e4}, applies directly to $B$.

The unique nonprincipal unipotent row of nonabelian defect comes
from the $D_4$-cuspidal source. Every other nonprincipal unipotent
$3$-block of positive defect arises from the $E_7$ Levi subgroup and has
cyclic defect groups, for either sign, by Enguehard, Theorem~A, Table~I
and p.~364~\cite{ref-c3908ac7}. The remaining unipotent characters of
central $3$-defect lie in blocks of defect zero, since the centre of
$E_8(q)$ is trivial. Let $\mathbf L$ be the Levi subgroup of
type $D_4$ of the source.

By Enguehard, pp.~362--364~\cite{ref-c3908ac7},
the block of this source has a defect group $P$ that is an extension of
$A=Z(\mathbf L)^F_3$ by a Sylow $3$-subgroup of $W(F_4)$ and is isomorphic
to a Sylow $3$-subgroup of $F_4(q)$. As $Z(\mathbf L)$ is a torus of rank
$4$ contained in a maximal torus on whose cocharacter lattice the
Frobenius endomorphism acts as $\epsilon q$, we have $A\cong C_m^4$.
Since $|W(F_4)|=2^7\cdot3^2$, it follows that $|P|=9m^4$. The relative
Weyl group of the source is $W(F_4)$ by Malle--Navarro, Table~1 and the
paragraph following it~\cite{ref-71fc02a1}, so $P$ is nonabelian by
Kessar--Malle, Theorem~1.2(c), valid here by the opening paragraph of
Section~8.

2~\cite{ref-4d229e1d}. The order $9m^4$ is also
that of a Sylow $3$-subgroup of $F_4(q)$, as
$|F_4(q)|_3=\bigl((q^2-1)(q^6-1)(q^8-1)(q^{12}-1)\bigr)_3$ and
$(q^{2k}-1)_3=m\cdot k_3$ for $k\ge1$. The group $W(F_4)$ acts faithfully
on a rational space of dimension $4$, and $\Phi_9$ has degree $6$.
Therefore $W(F_4)$ has no element of order $9$, and $P/A\cong C_3^2$.
\phantomsection A uniform estimate on the individual cuspidal block. For the same nonprincipal unipotent block set $r=m/3$.
We give an independent bound, valid for every $m$, using only
the marked action on the lower defect group and the root system:
\[
       k(b)\le 38+16L(m),\; k(B)\le 4k(b)\le 536r^4<9m^4 .
\]
In particular one need not realize a returning field automorphism by
an isometry of a specified torus in order to prove the inequality.

Here are details of the support and the multiplicity. A semisimple
three-element is represented by an affine alcove point $x$ for the
$E_8$ lattice. The zero walls give a base for its centralizer.
If its class is rational, $ux$ is Weyl-conjugate to $x$, with
$u=\epsilon q$; the sign change belongs to the Weyl group.
The two points have the same vanishing roots. Correct the transporter
by their common root Weyl group so that it preserves the chosen base.
Its order is then a power of three: raising it to the order of $u$
on $x$ gives an element of the point stabilizer preserving its base.

The stabilizer is the root Weyl group by connectedness, so this
element is the identity. In the all-$A$ case a return can cycle
factors in threes, but acts trivially on the diagram on return to
each factor. The signed toral $e$-series exhausts its unipotents
and each such character has its Jordan correspondent in the principal
block of $E_8(q)$, by KM2, Theorem~1 and Proposition~4.3.
The principal toral pair has no twin in KM2, Table~1.
In every remaining case the zero diagram contains the branch
$2,3,4,5$ of the affine diagram.

The corrected transporter
preserves that $D_4$, given by the branching vertex and all its
neighbors.

The orthogonal complement of this $D_4$ in the $E_8$ lattice is
another $D_4$. The sum of the two lattices has index four, so
the three-primary point annihilating the marked roots lies on
the complementary torus. The full isometry group of that second
$D_4$ is induced by the marked normalizer. Indeed $E_8$
is obtained by identifying the two discriminant groups of order
four. Every isometry of the complement can be matched on the first
factor, since triality induces all permutations of the three
nonzero discriminant elements.

The resulting $E_8$-isometry
is a Weyl element. Thus every contributing rational class comes
from a $u$-stable orbit of $W(F_4)=\operatorname{Aut}(D_4)$
on the complementary three-torsion of all orders. This is an
upper count even if there is more than one possible mark on a class.
A twisted Burnside count gives the polynomial $L(m)$ above:
the fixed group of $u-w$ has order $|\det(u-w)|_3$.
One may apply finite Burnside on a common sufficiently large
torsion level, since the finitely many maps $u-w$ are isogenies.

The frequencies and the simple-root enumeration are given above
in the calculation of $L(m)$.

At the identity at most $166-112=54$ unipotents survive the
toral subtraction. At any other contributing class at most
\emph{sixteen} survive it. To see this, keep vertices $2,3,4,5$
and delete the nonzero walls from $0,1,6,7,8$.
The extended diagram is the chain $1,3,4,5,6,7,8,0$
with $2$ joined to $4$. There is just one branched component.
For each possible type the table gives an upper bound on its
nontoral labels and on the product of all the other factors'
unipotent counts:
\[
\begin{array}{c|rrrrrr}
 \text{branched component}& D_4&D_5&D_6&D_7&E_6&E_7\\
 \text{nontoral labels}&2&2&5&10&5&16\\
 \text{other labels}&3&3&1&1&3&1 .
\end{array}
\]
Indeed an $E_7 A_1$ or $D_8$ full-rank zero diagram would
leave just a vertex of mark two, hence an element of order two.

For the other diagrams delete all nonempty subsets of
$\{0,1,6,7,8\}$, whose respective marks are $1,2,4,3,2$.
Their gcd must divide a power of three, by the alcove level
equation. Omit the singleton $\{0\}$ giving the identity.
Multiplying the partition counts on the remaining type-$A$
chains gives the last row. 
On the branched components of rank greater
than four the signed base-preserving return has trivial diagram
action. The toral series has the class number of its relative Weyl
group by Brou\'e--Malle--Michel, Theorem~3.

2(2)~\cite{ref-ca5435fa}.
For $D_5,D_6,D_7,E_6,E_7$ these numbers are $18,37,55,25,60$.
The total counts are at most $20,42,65,30,76$, by Malle,
Table~1~\cite{ref-c80f2efd}. In $D_4$ the difference is $14-13$
in split type and $8-6$ under triality, as above. The remaining
type-$A$ counts include any possible cycles of isomorphic factors.
By KM2, Theorem~1 and Proposition~4.3, the unipotent characters in
the product of the local toral series have their Jordan correspondents
in the principal block, for both rational signs.

Thus
$k(b)\le54+16(L(m)-1)$.

Finally the tame ramification admits a bound from the abstract
group $P$. Write $V=A[3]$, $U=P/A$. In the lower torus
model $V=\mathbb F_3^2\otimes\mathbb F_3^2$, with $U$
generated by a nonidentity unipotent on each tensor factor.
For each nonidentity element of $U$ its fixed space on $V$
has dimension two, while the common fixed space has dimension one.
If an elementary abelian subgroup of $P$ has nontrivial image
in $U$, then its intersection with $A$ lies in the fixed space
of that image on $V$.

For an image of rank one or two the
intersection has rank at most two or one, respectively. In either
case the subgroup has rank at most three.
This makes $V$ and $A=C_P(V)$
characteristic. In the regular module
$\mathbb F_3[X,Y]/(X^2,Y^2)$ the generators are $1+X,1+Y$.
The square of $(1+X)^i(1+Y)^j-1$ is $2ijXY$; the abstract
normalizer therefore preserves the pair of axes in $U$, inducing
a subgroup of $D_8$ (dihedral of order eight). The centralizer
is the unit group of this local algebra.

The action on
$V/(X,Y)V$ gives one more sign, and the kernel of the two actions
is a three-group. After the congruence and derivation kernels
described above, every $3'$-subgroup of $\operatorname{Out}(P)$
therefore embeds in $C_2\times D_8$.

The lower maximal-pair automizer $E$ contains a $C_2^3$.
In the marked $W(F_4)$, identified on the reduced lattice
with $O^+_4(3)$ (the representation is faithful modulo three
and both groups have order 1152), three commuting involutions
normalizing $U$ are the scalar minus sign, tensor interchange,
and $\operatorname{diag}(1,-1)\otimes\operatorname{diag}(1,-1)$.
Their images modulo $U$ are independent. They extend by saturation
at the fully centralized characteristic toral subpair. Let $J$
denote the upper tame image at the \emph{lower} maximal pair.

The
cyclic field ramification has order at most
$[J:E]\exp(E/[E,E])$ by Malle--Navarro--Sp\"ath, Theorem~4.2(a),
by \textup{Proposition~\ref{lv:ramification}}. If $|E|=8$ then $E=C_2^3$
and $[J:E]\le2$; if $|E|=16$, then $J=E$ has exponent
at most four. This proves the factor four on the individual
block. All coefficients of $L$ are positive and $L(3)=6$;
normalizing by $r^4$ completes the bound for all $m$.

\phantomsection The seven maximal nonidentity rows of $E_8$. Let $Q(x)=\mathcal P(x)$, $u=\epsilon q$, and put
\[
 T_j=[x^j]Q(x)Q(x^2)^{(m-1)/2}Q(x^6)^r .
\]
The table gives upper bounds for the ordinary count of the lower block
$b$, the field cost $a$, and the upper count. The two character columns
and the defect order are divided by $r^j$. The column $a$ is the
same as in the table after \textup{Proposition~\ref{exc:fiveproper}}. Its
bounds are proved below for Criterion~\ref{exc:small}\textup{(ii)}.
That table divides by the same powers of $m/3=r$. Compared with it,
the bounds on $k(B)/r^j$ below are equal in row~1, larger in row~3
and smaller in the other five rows.

\[
\begin{array}{crrrrr}
\toprule
 \text{row}&j& k(b)/r^j\ \text{at most}&a&
 k(B)/r^j\ \text{at most}& |P|/r^j\\
\midrule
1&8&5\,376&4&21\,504&59\,049\\
3&8&82\,560&4&330\,240&531\,441\\
6&8&6\,688&2&13\,376&59\,049\\
8&6&2\,016&1&2\,016&2\,187\\
9&8&1\,071&2&2\,142&59\,049\\
10&5&171&1&171&729\\
12&8&1\,764&4&7\,056&59\,049\\
\bottomrule
\end{array}
\]
In each case the simply connected covering of the semisimple
centralizer of $s$ has kernel of order prime to three. Each
three-element has a unique lift of three-power order. Every lift
of a centralizing element centralizes this lift, by uniqueness.
Thus the connected centralizer upstairs maps onto the centralizer
downstairs. Lang's theorem identifies stable geometric classes
with rational classes here, and the unipotent labels correspond
under the central isogeny by \cite[Proposition~13.20]{ref-digne-michel-1991}.

We may multiply
the factor counts. Ordinary Jordan decomposition bounds the chosen
block by the sum for the whole packet.

For type $D_n$, stable Weyl orbits of three-elements are counted
by the twisted torus determinant average. An oriented positive cycle
of length $i$ contributes $m i_3$, by lifting the exponent,
and a negative cycle contributes one. Projecting the signed cycle
index onto even or odd total sign gives the two rational forms:
\[
 N_n^\pm(m)=[x^n]\left(
 \exp\sum_{i\ge1}\frac{(m i_3+1)x^i}{2i}
 \ \pm\
 \exp\sum_{i\ge1}\frac{(m i_3-1)x^i}{2i}
 \right).
\]
At $m=3$ the two exponentials have coefficients through degree eight
$(1,2,3,5,7,9,12,15,18)$ and $(1,1,1,2,2,2,3,3,3)$.
They follow by differentiating each series.

In the signed average
every summand is a positive multiple of a power of $m$; its degree
is at most $n$, or $n-1$ if the sign is odd.
The bounds on the number of classes are $21r^8$ in matched $D_8$,
$11r^5$ in matched $D_5$, and $7r^4$ in opposite $D_5$.
To count the unipotent characters of the connected centralizer of a
three-element, take one factor over the extension field for each
Frobenius orbit of simple factors. In type $A_n$ the split and
unitary counts equal the number of partitions of $n+1$, which is at
most $2^n$.

For the types $D_n$ and $E_n$ occurring here, the
counts in Malle, Table~1~\cite{ref-c80f2efd}, are at most $2^n$
for split forms and twists of order $2$. Carter,
\S13.9~\cite{ref-4389097b}, gives eight unipotent characters for
${}^3D_4$. These counts multiply, and an orbit of factors of rank
$n$ contributes $n$ times its length to the semisimple rank.
Thus each connected centralizer has at most $2^8$ unipotent
characters in $D_8$, $2^5$ in $D_5$ and $2^7$ in $E_7$
below.

In $E_7$, the scalar sign is a Weyl element. Write
$d=\dim\ker(w-I)$. In the determinant $\det(uI-w)$, a
cyclotomic factor other than $\Phi_1$ has three-part at most
three and, when that part is nontrivial, has degree at least two.
Thus the determinant has three-part at most $m^d2^{7-d}$.
Solomon's fixed-space formula, with exponents
$1,5,7,9,11,13,17$, bounds the mean at $m=3$ by
$\prod_i(3+2e_i)/(1+e_i)<215$, and at $m=3r$ by $215r^7$.
There are at most $128$ unipotent characters per class.

For matched type $A$ on $n=2,4,5,8$ coordinates, the count is
\[
 \frac1m[x^n]\,Q(x)^m Q(x^3)^{2m/3}.
\]
Indeed $u$-power has $m$ singleton orbits and $2m/3$ orbits
of length three on the three-primary roots; further lengths exceed
eight. Each eigenspace orbit contributes its partition series.
Multiplication of all eigenvalues by a rational three-primary scalar
permutes the $m$ determinant fibres transitively because $3\nmid n$.
At $m=3$ the four special-group counts are $3,19,42,357$.
Before division by $m$ the coefficient is a polynomial in $r$
of degree at most $n$ with nonnegative coefficients, by expanding
the exponential of $r$ times the logarithm of the series at $m=3$.
Hence the bounds scale by $r^{n-1}$.

In the opposite type $A$ case the determinant has no three-part.
Use the coefficients $T_4,T_8$ above. Positivity and scaling also
follow directly by writing their generating series as
\[
 \frac{Q(x)}{\sqrt{Q(x^2)}}\,
 \bigl(Q(x^2)^{3/2}Q(x^6)\bigr)^r .
\]
The first factor is a product of $\sqrt{(1+x^i)/(1-x^i)}$
with positive logarithmic coefficients. The logarithm in the
second factor starts in degree two, giving bounds $9r^2,57r^4$.
These factor bounds give every entry in the table. For example,
opposite $D_5 A_3$ gives $(7\cdot32)9r^6=2\,016r^6$,
and matched $A_4^2$ gives $42^2r^8$.

\phantomsection Field costs in the seven rows. In rows 1 and 3 a signed split torus $T$ carries a quadratic
mark $\lambda$. Choose the Frobenius $F_q$ in the plus
model and ${\rm Int}(\dot w_0)F_q$ in the minus model;
$\dot w_0$ centralizes the simple Tits representatives
by the braid relations and the identity $w_0=-1$.
The prime-field automorphism commutes with this Frobenius, fixes
the Tits group and represents the prescribed field class up to
inner conjugation by Lang's theorem.

Let $\alpha$ generate the tame
field return. On the toral three-part its action has order at most two.
Let $U_0$ be a Sylow $3$-subgroup of the inverse image of $N_S(T,\lambda)/T$
in the rational Tits group. Since the Tits group maps onto the Weyl group
$N_S(T)/T$ and meets $T$ in a $2$-group,
$U_0$ maps isomorphically onto a Sylow $3$-subgroup of $N_S(T,\lambda)/T$,
and $P=T_3U_0$ is a Sylow $3$-subgroup of $N_S(T,\lambda)$. By KM1,
Theorem~1.2(b),(d)~\cite{ref-4d229e1d}, for either sign the selected block
has a defect group that is a Sylow $3$-subgroup of $N_S(T,\lambda)$.

Thus $P$
is a defect group. The square $\gamma=\alpha^2$ centralizes both $T_3$ and
$U_0$. The canonical character of the maximal pair restricts to the quadratic
torus mark on $C_S(P)$. In its cyclic
pairing with a lower normalizer, the discrepancy at an element $g$
of this normalizer is the value of the quadratic mark at
$g^{-1}\gamma(g)$, so it has order at most two. Hence $\gamma^2$
lies in the ramification group. Thus the effective cyclic order is at most
four. More explicitly, $C_S(P)=T^{U_0}$, because $C_S(T_3)=T$.

The canonical block of this abelian centralizer has the
unique Brauer character $\lambda|_{T^{U_0}}$. For
$g\in N_S(P,e_P)$, the commutator $g^{-1}\gamma(g)$
belongs to $T^{U_0}$. Its mark is a sign, and $\gamma$ fixes
that mark, proving the square assertion.

For rows 6, 9 and 12 take a marked torus as above of rank eight,
with character of order $4,4,5$, respectively. The base $A=T_3$
is characteristic in $P$: a nonzero line in the permutation
$C_3^2=P/A$ loses at least two toral coordinates, and the whole
plane loses at least four. An abelian subgroup projecting nontrivially
cannot recover this loss from the projection. Consequently each lower
normalizer is $t\dot w$, $t\in T$, with $\dot w$ a rational
Tits representative.

The power $\gamma=\alpha^j$, $j=2,2,4$
respectively, centralizes $P$ and fixes $\lambda$ (the cyclic
unit groups on fourth and fifth roots have exponent two and four).
Its discrepancy on $t\dot w$ is, up to conjugacy, $t^{-1}\gamma(t)$.
The $\lambda$-value is one, so the maximal-pair pairing vanishes.
These field costs are respectively $2,2,4$. The argument uses the
canonical character of the chosen local block and is insensitive to
any rearrangement of ordinary Jordan labels.

Rows 8 and 10 have semisimple parameter of order four, so $q$ is odd.
For $q\equiv1\bmod3$ they require $q\equiv3\bmod4$. For $q\equiv-1\bmod3$
the residue modulo three already excludes a square. Thus the field degree
is odd in either case.

Let $(\mathbf L,\lambda)$ be the pair for the selected block. For the first
congruence, KM1, Table~6, Lemma~6.6 and Proposition~6.7~\cite{ref-4d229e1d},
give a Levi of derived type $A_1^c$, with $c=2,3$ in rows 8 and 10,
and marked relative Weyl groups $W(B_4)\times W(C_2)$ and $W(C_4)\times W(A_1)$.
For the other congruence, KM1, \S6.2, opening paragraph~\cite{ref-4d229e1d},
relates the cuspidal pairs by Ennola duality. On the torus lattice the
twist by the central Weyl element $-1$ replaces $q$ by $-q$.
It interchanges $\Phi_1$ and $\Phi_2$, leaves the geometric root
subsystem $A_1^c$ unchanged and commutes with its Weyl normalizer.

The Ennola duals of the two pairs have the same marked relative Weyl
groups. In particular their signed permutation
factor is $C_2^4\rtimes\mathfrak S_4$ for both signs.
By KM1, Theorem~1.2(b),(d)~\cite{ref-4d229e1d}, for either sign
$A=Z(\mathbf L)^F_3$ lies in a defect group $P$ with $R=P/A$ a Sylow
three-subgroup of this relative Weyl group, hence cyclic of order three.

Choose the signed maximal torus containing the split or Ennola centre,
with Frobenius $\epsilon q$ on its lattice. Let $h_1,\ldots,h_c$ be the
orthogonal simple roots of the derived Levi. Since $\epsilon q\equiv1\bmod3$,
$V=A[3]$ is the orthogonal complement of the $h_i$ in $Q(E_8)/3Q(E_8)$.
The form on $V$ is nondegenerate and $\dim V=8-c$, since the Gram
matrix of the $h_i$ is $2I_c$ and $Q(E_8)$ is unimodular. The relative
Weyl group acts faithfully on the connected centre since its centralizer
is $\mathbf L$. The kernel of reduction modulo three on the integral
lattice of that centre has no element of order two. Thus the elementary
abelian sign group acts faithfully on $V$.

A generator of $R$ permutes three of the four sign coordinates. It follows
that $R$
permutes three distinct weight spaces cyclically. A nonzero vector in one of
them
and its two translates span a regular $R$-module. In particular $C_V(R)$ has
codimension at least $2$. An elementary abelian subgroup projecting onto $R$ has
rank at most $1+\dim C_V(R)<\dim V$. Hence $V$ is the unique elementary abelian
subgroup of its rank in $P$, and $A=C_P(V)$ is characteristic as well.

A root of $E_8$ annihilating $V$ is congruent modulo $3Q(E_8)$ to
$\sum c_i h_i$ with $c_i\in\{-1,0,1\}$. The difference has length at most
$\sqrt{2}+\sqrt{2c}<3\sqrt{2}$, the minimum nonzero length in $3Q(E_8)$. Thus
the root equals the sum and is one of the $\pm h_i$. It follows that
$C^\circ_{\mathbf{G}}(V)=\mathbf{L}$. An upper maximal-pair normalizer
preserves $V$
and this Levi. Conjugate its image of the signed maximal torus back to that
torus by
an element of $\mathbf{L}$, which centralizes $V$. In the torus coordinates of
the
pinning, the resulting action on $V$ is a Weyl isometry times a field scalar
congruent to $\pm1$ modulo $3$. It lies in $N_{O(V)}(R)$.

An element of prime order $\ell\ge5$ in this normalizer would centralize $R$.
Its
nontrivial summand is nondegenerate and has dimension at least $4$, since
$O_j(3)$
for $j\le3$ has order divisible only by $2$ and $3$. Each nontrivial irreducible
summand has dimension at least $3$, since $\ell$ divides neither $3-1$ nor
$3^2-1$.
Its multiplicity is at most $2$, and the fixed summand also has dimension at
most
$2$. On each nontrivial isotypic component a commuting $3$-element acts
through the
multiplicity space over its endomorphism field. All its Jordan blocks there
and on
the fixed summand have length at most $2$, contrary to the regular $R$-module.

After factoring out the action of $R$ induced by inner automorphisms, the
kernel of restriction to $V$ is a
$3$-group. Indeed, after correction by an inner automorphism, an element of the
kernel fixes $V$ and induces the identity on $P/A$ by faithfulness on $V$. The
restrictions of these automorphisms to $A$ form a congruence $3$-group, and the
remaining kernel embeds in the derivations from $P/A$ to $A$. The lower and
upper
tame images on $P$ thus have $2$-power order.

In the pairing of
\textup{Proposition~\ref{lv:ramification}}, the ramification index
is the product of the index of the lower image in the upper image and the order
of a subgroup of the character group of the lower image. Both are powers of
two. The ramification index also divides the odd field degree, so the cost for the
specified upper block is one.

\phantomsection The three smaller nonabelian blocks. For rows $2,4,7$ the common defect order is $3m^4=243r^4$.
For $t$ a three-element of $C_{\mathbf G}(s)^F$, ordinary
Jordan decomposition uses $C_{\mathbf G}(st)$. By KM2, Theorem~1,
Corollary~2 and Proposition~4.3, the Jordan correspondents of the
characters in the local toral $e$-series lie in the semisimple
block of this packet. We may omit them when counting the smaller
blocks. Both twin entries for $E_7A_1$ at $e=2$ in KM2,
Table~1, have nontoral cuspidal source.

By KM2, Proposition~6.9(2)
and Table~8, the two $E_6[\theta^{\pm1}]$-series belong to row~3
at $e=1$, as do their Ennola duals at $e=2$.
\[
\begin{array}{clrrrr}
\toprule
\text{row}&\text{type}&k(b)/r^4\ \text{at most}& a&
 k(B)/r^4\ \text{at most}&|P|/r^4\\
\midrule
2&D_8&54&2&108&243\\
4&E_7A_1&114&2&228&243\\
7&D_5A_3&57&4&69&243\\
\bottomrule
\end{array}
\]
The coefficient $69$ in row~7 uses the cyclic Clifford count below.
The two preceding columns already give $4\cdot57=228<243$. In row~4
take $d=(m-1)/2$. On the $A_1$ factor there are two unipotent labels
at the identity and one at each of the $d$ nontrivial inverse pairs,
where the centralizer is a torus. These $2+d=(m+3)/2$ labels are all toral in
their respective centralizers, so the local toral subtraction affects
only the $E_7$ factor.

There the seven patterns in the proof of
\textup{Proposition~\ref{ext:three-e7-unipotent-d-four}} give the first four terms
in the parentheses of the bound
\[
 \frac{m+3}{2}\left(16+14d+3d(d-1)+\binom d3+8r\right).
\]
The term $8r$ retains every triality unipotent in at most $r$
length-three patterns, by the unipotent list for triality. Expansion gives $114r^4$ as an upper bound.

\phantomsection The individual ordinary fibres in rows 2 and 7. Write $p(n)$ and $p_2(n)$ for the partition and bipartition
numbers, both zero at negative integers, and let
$Q(x)=\prod_{i\ge1}(1-x^i)^{-1}$.
In row~2 the connected centralizer $C=C_{\mathbf G}(s)$ has type
$D_8(q)$. In row~7 it has type $D_5^\epsilon A_3^\epsilon$,
where $q\equiv\epsilon\pmod {12}$.
For a $3$-element $t\in C^F$ put $C_t=C_C(t)=C_{\mathbf G}(st)$;
it is connected by Steinberg's theorem since $s,t$ are powers of
$st$. We can use the natural orthogonal model and, in row~7,
the special linear or unitary model of degree four.

The central
isogenies from the simply connected cover have $2$-power kernels.
Each $3$-element has a unique $3$-element lift, and Lang's
theorem identifies the rational classes with the stable geometric
classes. The isogenies preserve unipotent parameters.

Let $j$ count the trivial reciprocal eigenvalue pairs in the
orthogonal factor. For each Frobenius orbit $O$ of nontrivial
reciprocal pairs let $v_O$ be its multiplicity. In row~7 let
$v'_A$ be the multiplicity of an orbit $A$ of individual
eigenvalues under $z\mapsto z^{\epsilon q}$ in the degree-four
factor. Their full multiset has determinant one. For the selected
block $b$ in either row one has
\begin{equation}\label{ext:ternary-dfour-fibre}
 |\Irr(b)\cap\mathcal E(S,st)|
    =p_2(j-4)\prod_O p(v_O)\prod_A p(v'_A),
\end{equation}
with the last product omitted in row~2.

To see this, orient each nontrivial pair orbit by $\epsilon q$,
whose order on $3$-power roots is odd. A rational torus through
$t$ in the orthogonal factor has Weyl twist $\epsilon I\pi$,
where $\pi$ permutes cyclically each copy of each orbit.
On a second $D$-orbit with the same full orthogonal data
conjugate the torus by a single sign change. The rational
$\Phi_e$-space has one coordinate per cycle. Within $C_t$
the orthogonal roots on the trivial slots are sums and differences
of distinct coordinates, and the other roots are differences of
distinct copies at one orbit position.

In the type-$A$ factor
the only restriction on the cycle coordinates is the
length-weighted determinant relation. No root difference
vanishes identically on it. The $\Phi_e$-space therefore has
torus centralizer in $C_t$. Its rational relative Weyl group is
$W(D_j)\times\prod_O\mathfrak S_{v_O}\times
\prod_A\mathfrak S_{v'_A}$, with the first factor trivial for
$j\le1$. The scalar sign commutes with the Weyl groups and the
cycle return identifies the copies of each symmetric group.
By Brou\'e--Malle--Michel, Theorem~3.2(2)~\cite{ref-ca5435fa}, the toral $e$-series
has the class number of this group.

KM2, Theorem~1 and
Proposition~4.3, put it in row~1 or~6 respectively; neither
centralizer occurs in their twin-block Table~1.

All the type-$A$ unipotents have already been counted by their
partition parameters. For either rational sign and $0\le j\le8$,
the orthogonal symbol parametrization gives at most
$k(W(D_j))+p_2(j-4)$ unipotent characters in total.
For $2\le j\le8$ the split count is precisely this expression, with
$k(W(D_j))=(p_2(j)+3p(j/2))/2$; the minus count is
$\sum_{a\ge0}p_2(j-(2a+1)^2)$. Here $p(j/2)=0$ for odd
$j$. In this parametrization, given by Carter,
\S13.8~\cite{ref-4389097b}, and also recalled by
Navarro--Rizo--Schaeffer Fry, proof of Proposition~3.7~\cite{ref-2e7218b4},
the defect of a symbol is the difference of its row lengths.

Subtracting $0,1,2,\ldots$ from the increasing entries of each row
gives a bijection from the symbols of rank $j$ and positive defect
$2i$ onto the bipartitions of $j-i^2$.
For split type the defect is divisible by $4$. The symbols of defect
$0$ give $k(W(D_j))$, with each degenerate symbol counted twice, and
$4$ is the only possible positive defect for $j\le8$. For minus type
the defects are $4a+2$ with $a\ge0$. At ranks zero and one the count
is one.

Subtracting the toral series proves the upper bound
in~\eqref{ext:ternary-dfour-fibre}.

For the reverse inequality suppose $j\ge4$. In the
orthogonal $\Phi_e$-space set four trivial coordinates equal
to zero and keep all remaining cycle coordinates free; retain
the type-$A$ space when present. The resulting subtorus has
centralizer $L_t$ in $C_t$ with derived subgroup $K$ of
type $D_4$ on precisely the four chosen slots. The rational
type of $K$ is split for both signs since $-I\in W(D_4)$.
On $L_t$ take the unipotent character whose restriction to
$K^F$ is the cuspidal $e$-character of KM1, row~2 or~7,
with its Ennola label at $e=2$.

Adjoining a central torus
preserves unipotent characters and their $e$-cuspidality
(Cabanes--Enguehard, \emph{On unipotent blocks and their ordinary
characters}, Proposition~3.1~\cite{ref-9cb424ec}, as used in KM2, Proposition~3.6).
The quasi-central $3$-defect of this cuspidal restriction
follows from KM1, Lemma~6.6 and \S6.2.

KM2, Proposition~3.6(b), shows that an $e$-split Levi in $C$
with this same derived $K$ exists: the only obstruction there
requires rational type ${}^3D_4$. Concretely in row~2 the
chosen eight-space and its complement both have positive type;
a torus of type $\epsilon I$ on the complement provides such a
Levi, even when $t$ itself has an orbit of length three.
In row~7 use the remaining signed orthogonal plane and a full
signed torus in the ambient $A_3$; this also allows a
length-three orbit in the actual type-$A$ spectrum.

By KM2, Definition~3.5 and Proposition~3.6(a), the ambient
pair has the same cuspidal restriction on $K^F$.
Propositions~2.2 and~4.1 and Theorem~1 of KM2 therefore put
its local series in the individual $D_4$-cuspidal block;
the only other block in each of these two packets has toral
cuspidal support by KM1, Proposition~6.7.

In the $D_j$ Weyl group the normalizer of this $D_4$
subsystem modulo $W(D_4)$ is $W(B_{j-4})$. It preserves
the support of $K$, and the sign parity of every signed
permutation on the complementary coordinates can be corrected
on $K$. The quotient fixes the unique nontoral unipotent
$e$-character of $K^F$ (one of its fourteen unipotents
lies outside the toral series of size thirteen). Frobenius
acts trivially on that quotient. The other relative factors
are the same symmetric groups as before, with rational
normalizer representatives by Lang for the connected Levi.
The resulting series has size
$p_2(j-4)\prod_O p(v_O)\prod_A p(v'_A)$ by the same
relative Weyl group theorem. This proves~\eqref{ext:ternary-dfour-fibre}.

For $j\ge4$ a sign change on a trivial slot prevents any
splitting of the full orthogonal class in type $D$. There are
$d=(m-1)/2$ nontrivial singleton reciprocal-pair orbits and
$r=m/3$ length-three orbits; longer orbits have length at
least nine by lifting the exponent. Removing four obligatory
trivial slots in row~2 gives
\[
   k(b_2)=[x^4]Q(x)^{(m+3)/2}Q(x^3)^r\le54r^4 .
\]
The length-three orbits account for exactly $r(m+3)/2$
characters. In particular $k(b_2)=51+3=54$ at $m=3$ and
$315+18=333$ at $m=9$. For the displayed bound, use
$(m+3)/2\le3r$ and
$\binom{cr+n-1}{n}\le r^n\binom{c+n-1}{n}$
in the positive partition series.

In row~7 the orthogonal factor contributes two labels for $j=5$
and one for each of the $d$ singleton inverse pairs at $j=4$.
The degree-four factor has $m$ individual singleton orbits
and $2m/3$ length-three orbits. Scalar multiplication by
$z\in\mu_m$ preserves the partition weights and multiplies
the determinant by $z^4$, so the $m$ determinant fibres
have equal size. Consequently the individual lower block has
\begin{align}
 k(b_7)&=\frac{m+3}{2m}[x^4]Q(x)^mQ(x^3)^{2m/3}\notag\\
       &=K(m):=\frac{(m+3)(m^3+18m^2+75m+42)}{48}
         \le57r^4 .\label{ext:ternary-dfive-count}
\end{align}
The polynomial has nonnegative coefficients, degree four,
and $K(3)=57$. Both exact formulas concern the block of $S$.

\phantomsection The individual upper block. Write $Y=S\rtimes H$ at the inertia of $b$, $M=Y[b]$ for Dade's ramification group, $E$ for the lower inertial quotient and $J_P$ for the tame outer image on $P$ of the stabilizer of a lower maximal pair. The marked canonical-character pairing gives
\[
  [Y:M]\ \le\ [J_P:E]\,\exp(E/E').
\]
The first quotient is $J_P/E$. Its cyclic kernel embeds in $\operatorname{Hom}(E,\mathbb C^\times)$ by Malle--Navarro--Sp\"ath, Theorem~4.2(a)~\cite{ref-915c839c}. On $M$ the block algebra action is inner by
Murai, Lemma~2.1(i),(iii)~\cite{ref-a45fdb0f}. Adjust a homogeneous implementing unit for a generator to centralize $kSb$.

Its $[M:S]$-th power has a root of that degree in the local centre since $[M:S]$ is prime to three. Thus $kMb\simeq kSb\otimes k[M/S]$ over a splitting algebraically closed residue field $k$. Each block over $b$ in $M$ has the same centre dimension $k(b)$, and Clifford theory at its inertia gives $k(B)\le[Y:M]k(b)$.

For rows $2,4,7$, $A=C_m^4$ and $U=P/A=C_3$ acts by $J_3+J_1$ on $A[3]$. Its fixed subgroup has index at least nine in $A$, so $A$ is the unique abelian subgroup of that order in $P$. Saturation extends its marked Weyl normalizer to $P$. The kernel on the order-three layer modulo $U$ is a 3-group, by the congruence kernel and derivations. The lower normalizer quotients in $W(B_4),W(B_3)\times C_2,S_4\times C_2$ are $C_2^3,C_2^3,C_2^2$. The linear normalizer of $U$ has tame part of order at most eight, including $\Aut(U)$.

These facts give $[J_P:E]\le1,1,2$. For the size-eight bound one may use the two one-dimensional multiplicity spaces for the indecomposable Jordan blocks, and the two automorphisms of the cyclic permutation subgroup. Thus the rough row-7 cost already gives $228r^4<243r^4$; the exact computation below improves it.

\phantomsection Heights and tame field returns in row 7. Let $a=v_3(m)$ and $\ell=(m+3)/2$.
Each of the $\ell$ orthogonal choices in
\eqref{ext:ternary-dfour-fibre} has local character defect order
at least $m$. For a nontrivial singleton inverse pair the
unipotent character is trivial on a central torus of three-part $m$.
At the identity use the
orthogonal symbol degree formula~\cite{ref-ad185ba9}. In split sign use the two
symbol rows as given. In the other sign transfer the odd entries
between the rows. Write $E=(a_1<\cdots<a_l)$ for either
resulting row.

The valuation of $q^{2j}-1$
is $a+v_3(j)$. The differences or sums with nonzero
valuation in the numerator of the degree are precisely pairs in the
same resulting row, contributing $a+v_3(a_j-a_i)$.
Thus the local character defect exponent is the sum over the two
rows of
\[
       a\left(\sum_j a_j-\binom l2\right)+
       v_3\!\left(\frac{\prod_j a_j!}
                         {\prod_{i<j}(a_j-a_i)}\right).
\]
Both terms are nonnegative: for each $j$ the differences are
distinct members of $\{1,\ldots,a_j\}$. The first terms can
vanish simultaneously only for two initial intervals of lengths
$l_1,l_2$.

The symbol rank would then be
$(l_1-l_2)^2/4$, whereas the rank is five. This proves the
claim for both identity slots.

On the type-$A$ side $3m$ labels have local character defect
order $3m^3$. At the identity these are $(4),(2,2),(1^4)$:
their generic degrees at $\epsilon q\equiv1\bmod3$ are
congruent up to sign to $1,2,1$. For every $1\ne z\in\mu_m$
take the spectrum $(z,z,z,z^{-3})$, where $z^{-3}\ne z$.
Its centralizer has three-part $3m^3$, and all three
unipotent degrees $1,q(q+\epsilon),q^3$ are prime to three.
Jordan degrees multiply the two local character defect orders.
All $3m\ell$ product characters belong to $b=b_7$ by
\eqref{ext:ternary-dfour-fibre}.

Their character defect order
is at least the block defect order $3m^4$, so equality holds
and each orthogonal choice has defect order exactly $m$.
Every other linear spectrum has all multiplicities at most
two, with centralizer of three-part at most $m^3$; a cubic
orbit plus a singleton has determinant-one centralizer of
three-part $3m$. The two other identity partitions have
degree divisible by three by the signed hook formula.
Consequently $k_0(b)=3m\ell$.

On $A=C_m^4$, the action of $P/A=C_3$ is a cyclic
permutation of three coordinates and one fixed coordinate.
Indeed in the determinant-one $A_3$ torus eliminate the
fourth coordinate; the orthogonal line is fixed, and all the
central identifications have $2$-power order. The norm on
the three permuted coordinates maps onto their diagonal
$C_m$. Varying a lift by $A$, we may make its cube primitive
in that coordinate, giving an element of order $3m$.
Every element $u$ of this order lies outside $A$;
$C_P(u)=\langle u\rangle A^u$ has order $3m^2$, and the
quotient by $\langle u\rangle$ is $A^u/\langle u^3\rangle
\cong C_m$, since $u^3$ has order $m$ in $C_m^2$.

All its fusion conjugates therefore have the same centralizer
order. The fully centralized subsection has defect $C_P(u)$, so
H\'ethelyi--K\"ulshammer--Sambale, Proposition~2.5~\cite{ref-0670e7a4}, gives
$k_0\le3m^2$ for every block with defect group $P$,
including all intermediate tame covers.

Work at the inertia of $b$ and remove the prescribed external
central character as at the start of the $E_8$ calculation. For a field power with exponent
$v$ on roots of unity, let $\kappa(v)$ be the product of its
signs modulo $3$ and $4$. This is well defined on the cyclic
field subgroup $H$ since $q\equiv\epsilon\pmod {12}$.
A field power takes the order-four parameter $s$ to $s^v$.
If it inverts $s$, return by $-I\in W(E_8)$; the same
correction inverts all torus coordinates.

An element of the field
group of order $n$ has $v^n$ a power of $q$, so
$v^{2n}\equiv1\pmod m$. Since $3\nmid n$ and the
kernel of reduction from the units modulo $m$ to the units
modulo three is a $3$-group, $v$ acts on $\mu_m$
by its sign modulo three. Its normalized action on $\mu_m$
is therefore $\kappa(v)$.
This can be computed on geometric semisimple classes: all relevant
centralizers are connected, so no further choice of rational
class occurs.

The subgroup $H_0=\ker\kappa$ fixes the $3m\ell$ height-zero
characters. Their type-$A$ spectra are supported on $\mu_m$,
so all primary positions in them return individually.
By Malle, Theorem~2.5~\cite{ref-3e367abd}, field and diagram
automorphisms fix the unipotent partitions in type $A$ and the two
$D_5$ labels at the identity, since odd rank has no degenerate
orthogonal symbols. At each nontrivial pair the count at $j=4$ in
the proof of~\eqref{ext:ternary-dfour-fibre} leaves exactly one
unipotent label of $D_4$ outside the toral $e$-series. These
automorphisms preserve this series and hence fix that label. By
Cabanes--Sp\"ath, Theorem~3.1~\cite{ref-4604fb23}, $E_8(q)$ has an
equivariant ordinary Jordan decomposition.

Put $h=|H_0|$. Every one of these $3m\ell$ characters has $h$
extensions to $S\rtimes H_0$ by cyclic Clifford theory, all of
height zero at this tame index. Twisting by $\Irr(H_0)$ acts
transitively on the blocks over $b$: the sum of the idempotents
in a twist orbit is supported in degree one by character
orthogonality, so it equals the primitive idempotent of $b$.
If there are $n_0$ such blocks then $n_0\mid h$ by
transitivity. Since $h\,3m\ell\le n_0\,3m^2$ and
$2\ell=m+3>m$, the integer $h/n_0$ is less than two.

There are exactly $h$ intermediate blocks.
In fact multiplication by any one of their idempotents $c$
identifies the integral block algebras
$\mathcal OSb\simeq\mathcal O[S\rtimes H_0]c$.
The $h$ twists permute the summands regularly and their fixed
algebra is the neutral component. The inverse on the displayed
summand is the sum of its $h$ distinct twists.
Each of these blocks meets every $H_0$-orbit on $\Irr(b)$,
by the same twisting action. An orbit represented by $\chi$
gives precisely $|(H_0)_\chi|$ ordinary characters above it.

Thus each intermediate block has one extension of every $\chi$,
and restriction identifies its labels equivariantly with
$\Irr(b)$ at its actual inertia.

If $\kappa$ is trivial this proves $k(B)=K(m)$
with $K(m)$ given by~\eqref{ext:ternary-dfive-count}.
Otherwise the remaining index is two. A character with both
semisimple spectra trivial, with a $D_5$-cuspidal-series
label and the trivial $A_3$ label, is fixed by all of $H$.
It extends to $S\rtimes H$. Its $h$ extensions to
$S\rtimes H_0$ are the restriction of one such extension and
its linear twists, all invariant under $H$. They distinguish
the $h$ intermediate blocks, so the selected intermediate
block is $H$-invariant.

A generator of the residual group
acts on its ordinary labels with $\kappa=-1$.
A length-three orbit consists of primitive $3m$-th roots;
$\epsilon q$ generates the kernel of reduction of units
modulo $3m$ to units modulo $m$. Inversion modulo this
kernel exchanges each cubic orbit with a distinct one.
Two such orbits cannot fit in degree four. Among the linear
spectra, a fixed decoration has an arbitrary partition at $1$
and equal partitions at each inverse pair. Its determinant
is automatically one.

Hence the number of fixed type-$A$
labels is
\[
  [x^4]Q(x)Q(x^2)^d=5+4d+\binom d2
      =\frac{m^2+12m+27}{8},\; d=(m-1)/2 .
\]
All $\ell$ orthogonal choices are fixed. Indeed each inverse
pair is preserved, its nontoral label is unique, and the two
$D_5$ labels are automorphism-invariant. At least one orbit
is moved, for instance the spectrum $(z,z,z,z^{-3})$ for
$1\ne z\in\mu_m$. This orbit yields just one ordinary
character upstairs, so twist transitivity forces a unique
covering block of the selected intermediate block.
Writing $c=\ell(m^2+12m+27)/8$, cyclic Clifford theory gives
\[
 k(B)=2c+(K(m)-c)/2
     =\frac{(m+3)(m^3+27m^2+183m+285)}{96}.
\]
The two polynomials have nonnegative coefficients and degree
four, so each divided by $r^4$ is largest at $m=3$.

There the two values are $57$ and $69$; $q=25$ and the
fifth-power field automorphism realize $69$. At $m=9$ they
are $726$ and $606$. This proves $k(B)\le69r^4$
for every individual tame cover in row~7.

\phantomsection Smaller exceptional types and scope. The cross-characteristic $G_2$, ${}^3D_4$, and
${}^2F_4$ reductions and their cyclic field costs are given above
in this section. The Suzuki group has order prime to three.
For the small Ree group three is defining characteristic, and the
principal and Steinberg alternatives of Section~\ref{sec:other} apply.
A faithful exceptional multiplier is always evaluated in its own
central character as in that section. A rank bound for abelian
defect applies directly to the prescribed upper block because the
outer index is prime to three.

For the principal blocks use the
principal-block calculations above and \textup{Proposition~\ref{exc:eightprincipal}}.
The nonidentity $F_4$ bounds are those for AHL types $2,3,5,6,8,10$.
In $E_6^\pm$, \textup{Proposition~\ref{ext:e6-projective-d4}} and its proof
treat the nonprincipal unipotent blocks. \textup{Proposition~\ref{ext:three-e6-projective-scalar-sign}}
treats row~13, and the calculation for the opposite involution in $E_6$ treats rows~14
and~15. In $E_7$ use the bounds displayed after Table~\ref{ext:rows} for
rows $3,5,6,12,14$, and \textup{Proposition~\ref{ext:three-e7-unipotent-d-four}}
for the nonprincipal unipotent block of nonabelian defect.

In $E_8$ use the individual cuspidal-block bound $536r^4$, the
seven maximal nonidentity rows $1,3,6,8,9,10,12$, and the smaller
rows $2,4,7$. The rank bounds for abelian defect cover $F_4$,
rows $4,7,11,13,16,18$ in $E_7$, and rows $5,11,13,14,15,16,17$
and the abelian unipotent blocks in $E_8$. At a residual nonisolated parameter \textup{Theorem~\ref{lv:proper}}
gives the same ordinary count and defect order at smaller central index.
Together these prove item~\ref{item:terminal} for the exceptional
three-blocks in cross characteristic.

In particular the estimates
assumed in Criterion~\ref{exc:small}\textup{(ii)} hold.

\subsection{The five-blocks in types \texorpdfstring{$E_6,E_7,E_8$}{E6, E7, E8}}\label{exf:five}
Write $Z=Z(X)$, $N$ for the preimage of the simple socle $S$,
and $b$ for a block of $N$ under the specified block $B$. We
first assume that $|Z|[X:N]$ is prime to five. Passage to
the inertia of $b$ preserves $k(B)$ and the defect group. If
$N=LZ$ with $L$ a central quotient of the simply connected group
$U$, the central product identifies the prescribed sector of
$\mathcal O N$ with that of $\mathcal O L$. Inflation to $U$
selects a single block in the kernel-trivial sector, with the same
ordinary count and defect. We denote this block also by $b$ when
counting its lower characters. This use of a central character
does not require an extension of that character to $X$.

\begin{theorem}\label{exf:isolated}
Assume $5\nmid |Z|[X:N]$. In nondefining characteristic the isolated component blocks of
nonabelian five-defect in types $E_6^\epsilon$ and $E_7$ occur
only in the rows below. Write $m=(q-\epsilon)_5$, $z=m/5$,
where in $E_6^\epsilon$ the sign is the group sign, and in
$E_7$ it is the residue $q\bmod5$. In type $E_6$ put
$t_+=32,\ t_-=16$. The upper coefficients multiply $z^r$,
where $r$ is the absolute rank. Each bound applies to an
individual upper block in its prescribed central character.
\[
\begin{array}{llrr}
\toprule S& C^\circ(s)_{\rm der}&k(B)/z^r\ \text{at most}&|D_B|\\
\midrule
 E_6^\epsilon&E_6&930t_\epsilon&5m^6\\
 E_6^\epsilon&A_5A_1&1028t_\epsilon&5m^6\\
 E_7&E_7&12\,232&5m^7\\
 E_7&D_6A_1&20\,384&5m^7\\
 E_7&A_7&25\,400&5m^7\\
 E_7&A_5A_2&60\,720&5m^7\\
\bottomrule
\end{array}
\]
In particular all six estimates in Criterion~\ref{exc:small}\textup{(iii)}
hold. Every displayed bound is strictly below the defect order.
\end{theorem}

\subsubsection{The two matched rows in type \texorpdfstring{$E_6$}{E6}}
Up to a five-unit the order is $\prod_d|v^d-1|$ with
$v=\epsilon q$ and $d=2,5,6,8,9,12$. If
$\operatorname{ord}_5(v)=2,4$, the relevant cyclotomic torus
contains a Sylow subgroup, since no $5\operatorname{ord}_5(v)$
divides a degree
(Enguehard--Michel,
Theorem~3.2~\cite{ref-3678335d}). At $q=2$ both forms have Sylow five-order $25$,
also on exceptional central $5'$-covers. Otherwise nonabelian
defect requires $v\equiv1\bmod5$, with $|U|_5=5m^6$.

\begin{lemma}\label{exf:e6-cost}
In the matched case a Sylow five-subgroup is
$P=(C_m\wr C_5)\times C_m$, with the regular wreath product.
If $D_b\cong P$, then
\[
          k(B)\le t_\epsilon k(b),\; t_+=32,\; t_-=16 .
\]
\end{lemma}
\begin{proof}
Use a rational maximal torus on which Frobenius acts as the scalar $v$.
For the twisted form its Weyl type is the longest element $w_0$,
with $w_0\gamma=-1$ for the diagram involution $\gamma$. The closed
full-rank $A_5A_1$ subsystem from the extended diagram is stable in
this model. Its simply connected cover has an $A_5$ factor split for
$\epsilon=1$ and unitary for $\epsilon=-1$, according as the
induced root action is identity or opposition.

The central isogeny
kernel divides $6\cdot2$. In the six-dimensional special linear or
unitary group take diagonal entries in $\mu_m$ with product one.
The sixth entry is determined by the first five. The permutation matrix
of $(12345)$ has determinant one, preserves the standard Hermitian
form in unitary type, and cycles five independent entries. The $A_1$
factor supplies $C_m$ in its torus of order $q-\epsilon$.
The resulting group injects in $U$ and has the required Sylow order.

Write $A=C_m^5\times C_m$ for the base including the fixed
coordinate and $y$ for the five-cycle. Then $P'=(y-1)A$ and
$C_P(P')=A$, since no nonidentity power of $y$ fixes $e_1-e_2$.
On $P/\Phi(P)$ the sum of the five moved entries, the fixed entry
and $y$ give three independent coordinates modulo five. The image
of $A$ has dimension two and that of $Z(P)$ has dimension one:
the diagonal on the five moving entries has zero sum modulo five.
These characteristic subspaces form a full flag.

The automorphisms
trivial on the Frattini quotient and the unipotent radical in its flag
stabilizer are five-groups. Inner automorphisms act trivially on the
quotient. Thus every $5'$-subgroup of $\Out(P)$ embeds in
$(\mathbb F_5^\times)^3$.

Here, take $I=I_X(b)$ and a maximal canonical pair
$(P,\eta)$ for $b$, where $\eta$ is the canonical character of
$P C_N(P)$. Let $E\unlhd F_0$ be the respective images of
$N_N(P)_\eta$ and $N_I(P)_\eta$ in $\Out(P)$.
Here $E$ is the lower inertial quotient and $F_0/E$ is a
quotient of $I/N$, by conjugacy of canonical pairs. Thus $F_0$
is a $5'$-group. For the inner ramification group $I[b]$, the
Dade--Isaacs pairing gives an exact sequence
\[
 1\longrightarrow K\longrightarrow \Gamma=I/I[b]
   \longrightarrow F_0/E\longrightarrow 1,\;
 K\hookrightarrow \operatorname{Hom}(E,\mathbb C^\times).
\]
This is Murai's formula for the chosen canonical pair
(Theorem~3.13~\cite{ref-a45fdb0f}), in the form of
Malle--Navarro--Sp\"ath, \S4, Theorem~4.2(a)~\cite{ref-915c839c}.

In particular $|\Gamma|\mid |F_0|$,
and the exponent of $\Gamma$ divides $16$: the quotient and kernel
both have exponent dividing four. The tame individual-block bound
of \textup{Proposition~\ref{lv:ramification}} gives $k(B)\le|\Gamma|k(b)$. Indeed each
primitive summand over $b$ on $I[b]$ is a matrix algebra over its
modular block algebra, so its centre has dimension $k(b)$. Clifford
theory on the inertia of that summand costs at most $[I:I[b]]$.
This uses the multiplication in the actual central extension.

The group $\Gamma$ is a two-group quotient of $I/N\le\Out(S)$.
The intersection with the diagonal group, of order dividing three,
dies in this quotient. Modulo diagonals the field and graph group
is $C_f\times C_2$ in split type and cyclic of order $2f$
in twisted type, where the $f$-th field power induces the graph
automorphism (Gorenstein--Lyons--Solomon, \S2.5~\cite{ref-838a2072}). Hence $\Gamma$ has a cyclic subgroup
of index at most two in split type and is cyclic in twisted type.
Its exponent bound gives the asserted orders.
\end{proof}

The table of isolated elements of adjoint $E_6$ in
Bonnaf\'e, Table~III~\cite{ref-3c5f857f}, leaves three types:
\[
 \begin{array}{c|ccc}
 |s| &1&2&3\\
 \hbox{connected root system}&E_6&A_5A_1&A_2^3\\
 |C(s)/C^\circ(s)|&1&1&3.
 \end{array}
\]
For $q>2$, five is good, prime to the fundamental group, and the
Mackey formula holds by Bonnaf\'e--Michel, Theorem~3.8(3)~\cite{ref-92238cf1}. Enguehard gives a bijection on individual
lower blocks from the unipotent blocks of the rational Jordan group,
preserving $k$ and the isomorphism type of the defect group
(Theorem~1.4(B.3--4)~\cite{ref-96b07456}). In type $A_2^3$ both the absolute
Weyl order and the component index are prime to five. The connected
group has toral Sylow five-subgroups, including rational forms which
permute factors, and the component group leaves their order unchanged.

\phantomsection The involution. Here $q$ is odd. The geometric class has a representative in the
two-torsion of the scalar torus of \textup{Lemma~\ref{exf:e6-cost}}. That two-torsion
is rational, and connectedness of the centralizer gives a single rational
class. The induced factors have the signed $A_5$ form and the $A_1$
form described in that lemma. In either matched type $A$ factor all
unipotent characters belong to the principal five-block. Indeed the
signed partition core parameter has length
$\operatorname{ord}_5(\epsilon q)=1$, giving one core; the $A_1$ factor has the
same conclusion in either torus model.

This is the unipotent block
classification of Fong--Srinivasan and its $d$-Harish--Chandra
form (Fong--Srinivasan~\cite{ref-7f75bdb7};
Cabanes--Enguehard~\cite{ref-9cb424ec}). More explicitly, all these unipotents occur in
Lusztig induction of the trivial character of the full torus of order
$(q-\epsilon)^6$. On a signed factor of degree $n$ the multiplicities
up to sign are the symmetric-group degrees indexed by partitions of $n$.
This torus and its induction of the trivial character correspond under
central isogeny.

Thus on the actual connected isogeny form the toral
$d$-cuspidal pair, with $d=\operatorname{ord}_5(q)$, accounts for every unipotent
character by Cabanes--Enguehard, \emph{On unipotent blocks and their ordinary characters}, Theorem~4.4(i),(ii)~\cite{ref-9cb424ec}. The Jordan group has just its
principal unipotent block. Its Sylow order is $5m^6$, so the selected
lower block, and hence the upper, has defect group $P$.

We count the entire unipotent five-series union on the Jordan group.
The isogeny comparison of Malle, Proposition~4.6~\cite{ref-c80f2efd}, identifies this
count with that on the simply connected product: the order of its
disconnected centre divides $12$ and the semisimple base label is one.
For signed type $A_5$ parametrize dual five-elements by determinant-one
multisets of six five-power roots with Frobenius $x\mapsto x^v$.
The determinant-one model maps bijectively to projective five-elements
under the central isogeny of degree six.

Jordan decomposition decorates
each Frobenius orbit by a partition of its multiplicity. In these six
positions only orbit lengths one and five occur. There are $m$ fixed
roots and $4m/5$ orbits of length five, by lifting the exponent.
Put $Q(x)=\prod_{j\ge1}(1-x^j)^{-1}$. The unrestricted count is
\[
 h_m(6)=[x^6]Q(x)^m Q(x^5)^{4m/5}.
\]
The determinant lies in $\mu_m$. Translating all eigenvalues by
$\alpha\in\mu_m$ multiplies it by $\alpha^6$ and transports the
decorations, so the determinant-one fibre has size $h_m(6)/m$.

At $m=5$ it equals $(1265+4\cdot5)/5=257$. Expansion of
$\exp(m(\log Q(x)+\tfrac45\log Q(x^5)))$ gives nonnegative polynomial
coefficients in $m$, of degree at most six at $x^6$ and with zero
constant term. Consequently $h_m(6)/m\le257z^5$. The $A_1$
contribution is $2+(m-1)/2=(m+3)/2\le4z$, from the identity
and the nontrivial inverse-pairs. We have proved
\[
             k(b)\le 1028z^6,\; k(B)\le t_\epsilon\,1028z^6 .
\]
In particular the split and twisted bounds are $32896z^6$ and
$16448z^6$, both strictly below $78125z^6$.

\phantomsection The identity. The nonprincipal unipotent five-blocks have abelian defect by the
unipotent $d$-series classification, as recorded in
Malle, proof of Proposition~6.4~\cite{ref-8643dc5c}. The principal block has defect
group $P$. To bound its ordinary count, let $N(m)$ denote the
number of rational conjugacy classes of five-elements in the adjoint
dual. Their algebraic centralizers are connected. In fact each such
element has a unique five-power lift across the simply connected
cover with kernel of order dividing three. A lift of a commuting
element centralizes that lift by uniqueness, and Steinberg's connected
centralizer theorem applies upstairs.

It follows by Lang's theorem that rational classes are Frobenius-stable
geometric Weyl orbits on toral five-elements. In the scalar torus model
every stable orbit contributes exactly $|W|$ pairs $(w,t)$ with
$wF(t)=t$. Smith normal form on the torus lattice therefore gives
\[
 N(m)=\frac1{|W|}\sum_{w\in W}|\det(v I-w)|_5,\; W=W(E_6).
\]
Here $|a|_5$ denotes the five-part of the integer $a$.
Only $\Phi_1(v)$ and $\Phi_5(v)$ can contribute: higher fifth-power
cyclotomics have degree at least $20$. Write $j(w)=\dim\ker(w-I)$.
A $\Phi_5$ factor has degree four, occurs at most once and contributes
five. Thus the excess over $m^{j(w)}$ is at most $4m^2$ and is
zero unless $5\mid |w|$.

Precisely one fifth of $W$ has order divisible by five. To see
this, a Sylow $V_5=C_5$ lies in $W(A_5)=S_6$, where the
full automorphism group of $V_5$ already acts. Hence
$[N_W(V_5):C_W(V_5)]=4$. Its centralizer splits as $V_5$ times
a five-complement and contains exactly $4|C_W(V_5)|/5$ elements
whose five-part generates $V_5$. Conjugate this calculation over
the $[W:N_W(V_5)]$ Sylow groups. By Solomon's fixed-space identity~\cite{ref-a29fe651}
and the basic degrees of $W$,
\[
 N(m)\le
 \prod_{d=2,5,6,8,9,12}\frac{m+d-1}{d}+\frac45m^2
 \le (26+20)z^6 .
\]
The product is $26$ at $m=5$; its polynomial has nonnegative
coefficients and degree six.

Every nonidentity five-element has
proper connected Levi centralizer in this group, by
Malle, proof of Proposition~6.4~\cite{ref-8643dc5c}. There are $30$ unipotent
characters at the identity and at most $20$ in each remaining
series by Malle, Lemma~6.3 and Table~2~\cite{ref-8643dc5c}. The principal block
lies in their union. It follows that
\[
 k(b)\le 30+20(N(m)-1)\le930z^6,\; k(B)\le t_\epsilon\,930z^6 .
\]

Here $5m^6=78\,125z^6$. This proves the two assertions in type $E_6$.

\subsubsection{The four matched rows in type \texorpdfstring{$E_7$}{E7}}
The degrees $2,6,8,10,12,14,18$ give a toral Sylow group of
rank two at order four modulo five, also at $q=2$. At either
signed residue $m=(q-\epsilon)_5$ the group order has
five-part $5m^7$. Write $G=E_{7,\mathrm{sc}}(q)$ for the
natural simply connected component.

\begin{proposition}\label{exf:e7-isol}
Assume that $q\equiv\epsilon=\pm1\bmod5$. An isolated block of
nonabelian defect has one of the four connected types in
\textup{Theorem~\ref{exf:isolated}}. The corresponding unipotent block on the
connected part of its Jordan group is principal. The rational
component index of the Jordan group is at most two in type $A_7$
and is one in the other three cases.
\end{proposition}
\begin{proof}
At label one the ordinary cuspidal series of $E_7$ have Levi
types $\varnothing,D_4,E_6,E_7$ by Carter, \S13.9,
p.~481~\cite{ref-4389097b}. Ennola duality gives the same geometric
types for $e=2$ by Brou\'e--Malle--Michel, Theorem~3.

3~\cite{ref-ca5435fa}.
Their Table~1, cases 14--16, gives the two proper nontoral types
$D_4(q)$ and ${}^2E_6(q)$.
The toral pair gives the principal block. In every other case the
connected centralizer of the derived cuspidal Levi has rank at most
three and its Sylow five-subgroup is toral. This gives the defect
description by Cabanes--Enguehard, Proposition~22.8 and
Theorem~22.9(ii)~\cite{ref-b90d1328}. See also the proof of Malle,
Proposition~6.4~\cite{ref-8643dc5c}. Indeed its signed maximal torus
has five-part $C_m^r$, $r=3,1,0$, and its Weyl group has
order prime to five.

For a nonidentity isolated label the rows of
Bonnaf\'e, Table~III~\cite{ref-3c5f857f} give the following possibilities. A type $A$
factor is matched if its signed field parameter is $1\bmod5$.
\[
\begin{array}{cclc}
|s|&\text{connected type}&\text{rational structure}&|C(s):C^\circ(s)|\\ \hline
2&D_6 A_1&D_6^+ A_1&1\\
2&A_7&A_7\text{ or }{}^2 A_7&2\\
3&A_5 A_2&A_5 A_2\text{ or }{}^2 A_5\,{}^2 A_2&1\\
4&A_3^2 A_1&\text{possibly permuted factors}&2
\end{array}
\]
Only rows of order prime to the defining characteristic occur.
The forms follow from Kessar--Malle, Table~4~\cite{ref-4d229e1d}. In the order-three row
the split form occurs at $q\equiv1\bmod3$; otherwise the Weyl
element $-I$ returns the point and induces simultaneous opposition.
Connectedness gives uniqueness of the rational class there.
For the involution with type $A_7$, opposition fixes the point
and yields the second rational structure.

Five is good for $E_7$ and prime to its fundamental group.
As $q\equiv\epsilon\bmod5$ forces $q>2$, the Mackey hypothesis holds by
Bonnaf\'e--Michel, Theorem~3.8(3)~\cite{ref-92238cf1}. The Jordan theorem of
Enguehard, Thm.~1.4(B.2)--(B.4)~\cite{ref-96b07456}, supplies equal ordinary counts
and isomorphic defects for the component block and its block of
the Jordan group. The latter covers a connected unipotent block.
Its rational component quotient has the order bounded in the
table. Across this $5'$-index the defect group is unchanged
and Clifford theory costs at most that index in counting
characters.

Central isogenies of the displayed root systems have
kernels and rational cokernels of $5'$-order. A unipotent
character pulls back to the corresponding irreducible unipotent
character on the simply connected product, by Cabanes--Enguehard, Prop.~17.4(i)~\cite{ref-b90d1328}.
Passing first to the rational image and then through the central
kernel preserves the defect of its covered unipotent block.
For counts we may bound by the entire unipotent five-series union;
its size is invariant under these isogenies
(Malle, Prop.~4.6~\cite{ref-c80f2efd}).

In a matched $A$ factor every unipotent partition has the same
$1$-core and is in the principal block. In an opposite factor
of natural dimension $n\le8$ the weight is at most
$\lfloor n/2\rfloor<5$, so Sylow five-subgroups of its weight
factors are toral. Type $A_3^2 A_1$ likewise has toral Sylow
subgroups, also when its two $A_3$'s form one rational factor.
In $D_6^+$ the orthogonal unipotent weight description
(Malle, \S5.3 and proof of Theorem~5.8~\cite{ref-c80f2efd}) requires $w\ge5$ for nonabelian
defect.

The remaining rank $6-w$ is zero or one. For $w=5$
the residual plane is split at $e=1$ and negative at $e=2$;
its unipotent character is the trivial character of the matching
one-dimensional torus. In either case the cuspidal pair is the
full signed torus with trivial character. Its block is principal.
The $A_1$ factor is principal on both signs. This leaves
exactly the matched cases stated. In each of the four cases the
signed torus has five-part $m^7$ and the relative Weyl group
has five-part $5$.

By the degree formula this is the full
five-part $5m^7$ also in $E_7(q)$.
\end{proof}

\begin{lemma}\label{exf:e7-aut}
Let $P$ be a Sylow five-subgroup in the signed case of
\textup{Proposition~\ref{exf:e7-isol}}. The $5'$-group of outer automorphisms
of $P$ induced by the stabilizer of a maximal block pair embeds in
\[
 \mathcal W=(\mathbb F_5^\times N_{W(E_7)}(U))/U
       \ \cong\ C_4\times C_4\times\mathfrak S_3,\; |\mathcal W|=96,
\]
where $U$ is a Weyl subgroup of order five. The product with
$\mathbb F_5^\times$ is taken on the five-torsion of the torus.
The displayed order is the order of the ambient group of allowed
scalar and Weyl operations. The marked stabilizer for a given
$q$ and block can be smaller.
\end{lemma}
\begin{proof}
Choose the torus of type $\epsilon I$; its five-part is
$A=C_m^7$.

Its rational Weyl group is $W=W(E_7)$ and a
five-cycle in $W(A_7)=\mathfrak S_8$ generates $U$.
It has a lift $y$ of order five in the Tits group, whose kernel
is a two-group. For the negative torus twist by a Tits lift of
the longest element: it centralizes the simple Tits generators
because opposition on the diagram is trivial. The signed Tits
group is therefore rational in this model. The degree formula
now gives $P=A\rtimes\langle y\rangle$. The $A_7$ sum-zero
lattice on eight letters and the $E_7$ lattice are equal over
$\mathbb Z_5$ (their determinants are $8,2$); the same holds
on passage to the weight lattice.

Eliminate a fixed coordinate
from the determinant relation. This leaves one cyclic permutation
module on five coordinates and two fixed lines. Any abelian
subgroup of $P$ meeting $P\setminus A$ has order at most
$5|C_A(y)|=5m^3<m^7$. Thus $A$ is characteristic.

In the ambient algebraic group the connected centralizer of
$A[5]=\mathbf T[5]$ is the torus $\mathbf T$: no root is five
times a character, by pairing with its coroot. Hence every
normalizer under consideration preserves $\mathbf T$. On its
five-torsion its action is a field scalar times a Weyl element.
Indeed an inner-diagonal automorphism is inner algebraically.
After moving the torus to a split pinned torus a field power differs
from its scalar power by an inner normalizer of that torus.

There is no diagram automorphism. A central $5'$-kernel preserves
this calculation: the preimage of $P$ in a central $5'$-cover
has a unique Sylow five-subgroup, so conjugation on it is detected
on its image. Normalization of $P$ forces normalization of the
cyclic torus action $U$. The reduction of $W$ modulo five is
faithful (the first congruence kernel in $\mathrm{GL}_7(\mathbb Z_5)$
is torsion-free), so the Weyl element actually normalizes $U$.

On passing to $\Out(P)$ divide the action on $A[5]$ by $U$.
The resulting map has five-group kernel. Correct an automorphism
in the kernel by an inner power of $y$ so that it fixes $A[5]$.
Its action on $P/A$ is then trivial, by faithfulness of $U$ on
$A[5]$. The kernel of restriction from $\Aut(A)$ to
$\Aut(A[5])$ is a five-group. On fixing $A$ pointwise, the only
possibilities send $y$ to $ay$ for $a\in A$; the allowable
derivations form a five-group. This proves injectivity on every
$5'$-subgroup under consideration.

For the exact ambient order use $W=\langle-I\rangle\times
\mathrm{Sp}_6(2)$ (Wilson~\cite{ref-cf55a139}). An element of order five on the
binary symplectic six-space is irreducible on a nondegenerate
four-space and fixes its complementary plane. On the four-space
identified with $\mathbb F_{16}$, the symplectic form can be
written $\operatorname{Tr}_{4/2}(xy^4+x^4y)$. The centralizer
is the norm-one subgroup $C_5$ of $\mathbb F_{16}^\times$.
Field squaring preserves the form and realizes an automorphism
of order four on $C_5$.

Thus the normalizer there is $5{:}4$;
the fixed plane contributes $\mathrm{Sp}_2(2)=\mathfrak S_3$.
The scalar intersection with $W$ on $A[5]$ consists precisely
of $\{\pm I\}$, by faithfulness of reduction and the centre of
$W$. It follows that
$|N_W(U)|=2\cdot20\cdot6=240$, and adjoining all four scalars
and dividing by $U$ gives $4\cdot240/(2\cdot5)=96$.
Here $P/\Phi(P)$ has dimension four: the coinvariants of
$A/5A$ contribute three dimensions and $P/A$ contributes one.

One can view this ambient group itself on $P/\Phi(P)$: lift the
four scalars by the four roots of unity in $\mathbb Z_5^\times$,
use the Weyl normalizer on $A$, and send $y$ to the power
specified on $U$. This gives outer automorphisms of $P$ with
kernel $U$ on the scalar--Weyl product. Their $5'$-quotient
acts faithfully on $P/\Phi(P)$ by the Burnside basis theorem.
\end{proof}

\begin{proposition}\label{exf:e7-ram}
For any selected upper block with full defect in \textup{Proposition~\ref{exf:e7-isol}}
one has $k(B)\le48 k(b)$, in every compatible central character.
\end{proposition}
\begin{proof}
Pass to the inertia $I$ of the block of $N$. Put $M=P C_N(P)$,
choose the canonical character $\eta$ there afforded by a maximal
pair with $P$ in its kernel, and put
\[
 T=N_I(P)_\eta,\; H=T\cap N,\; K=T\cap P C_I(P),\;
 F=T/K,\; E=H/M .
\]
Maximal pairs are $N$-conjugate, so $I=NT$; $H\cap K=M$.
The lower inertial quotient $E$ is normal in $F\le\Out(P)$;
both are $5'$-groups by the tame index. The Dade--Isaacs pairing
of the canonical character has kernel $K_0/M$ on the
$K$-side.

More precisely, the formula in
Murai, Thm.~3.13~\cite{ref-a45fdb0f} and Malle--Navarro--Sp\"ath, Thm.~4.2(a)~\cite{ref-915c839c}, gives
$I[b]=NK_0$ and an injection
\[
 K/K_0\longrightarrow\operatorname{Hom}(E,\mathbb C^\times).
\]
Here $K_0$ is the subgroup pairing trivially with every member
of $H$. The injection is equivariant for $T$: simultaneous
conjugation preserves $\eta$ and its scalar commutator pairing.
The kernel of $\Gamma=I/I[b]\to F/E$ is $K/K_0$. As $\Gamma$
is a quotient of a subgroup of $\Out(S)=C_{(2,q-1)}\times C_f$
for $q$ a prime power of degree $f$, it is abelian.

Consequently
$F'\le E$ and the image of the injection is trivial on $[F,E]$.
Thus
\[
 |\Gamma|\ \le\ |F:E|\,|E:[F,E]|=|F:[F,E]|.
\]
By \textup{Lemma~\ref{exf:e7-aut}}, $F\le C_4^2\times\mathfrak S_3$.
If its projection to $\mathfrak S_3$ is proper, $|F|\le48$.
Otherwise $F'=\{1\}\times\{1\}\times C_3$ and
$[F,F']=F'$, whence $|F:[F,E]|\le96/3=32$.

To pass from the index to a single covering block, the algebra of
$I[b]$ over the lower block, in a splitting field of characteristic
five, is $kNb\otimes k_\alpha[I[b]/N]$. Indeed the homogeneous
units can be chosen centralizing $kNb$, and their central
factor set can be made scalar: the radical units of the local block
centre are an abelian five-group of bounded exponent, so coprime
cohomology vanishes. The twisted group algebra on the right is
split semisimple. Each primitive summand above $b$ is therefore
a matrix algebra over $kNb$, with centre dimension $k(b)$.

For a modular block that dimension is its ordinary character
count, by reduction of the integral class-sum basis and the block
idempotent. Choose one such summand under $B$ and pass to its
inertia. Ordinary Clifford theory has at most $|\Gamma|$
characters above each orbit of its irreducibles, since these are
parametrized by simple modules of a twisted stabilizer algebra.
This proves the assertion with a factor of $48$, including for
nonsplit extensions and arbitrary projective factors.
\end{proof}

\begin{proposition}\label{exf:e7-mark}
For the four nonabelian rows of \textup{Theorem~\ref{exf:isolated}}, put
$d=|s|=1,2,2,3$, respectively. At the inertia of $b$ let the
pure field subgroup have order $h$, and write $q=q_0^h$.
Let $c$ be the order of $q_0$ modulo
$\operatorname{lcm}(m,d)$, up to a common sign. Then $c\mid h$
and $k(B)\le 2c\,k(b)$. In the first three rows $c\le2$;
in the last $c\le4$.
\end{proposition}
\begin{proof}
Use the signed torus $T$, its five-part $A$, and
$P=A\rtimes\langle y\rangle$ of \textup{Lemma~\ref{exf:e7-aut}}, on the simply
connected group. We have $C_G(A)=T$: its connected algebraic
centralizer is the torus, and its full centralizer acts trivially
on $A[5]$, on which the Weyl group acts faithfully.

Hence
$C_G(P)=T^y$. Fix a maximal $b$-pair at $P$. Its subpair
at $A$ has a torus mark $\theta\in\Irr(T_{5'})$, inflated to $T$.
Its dual parameter is rationally conjugate to $s$, by
Bonnaf\'e--Dat--Rouquier, Cor.~4.9, Prop.~4.11 and Thm.~4.14~\cite{ref-8af432a8}: the Brauer
image of the semisimple series idempotent is the sum over its
preimages in the centralizer. Along a cyclic series in $A$ the
pair $(T,\theta)$ maps to itself at each inclusion of centralizers,
since each generator lies in $T$. In particular $|\theta|=d$
even when the dual centralizer is disconnected, and $d\mid q-\epsilon$.

The element $y$ preserves this unique subpair. The Brauer image
at $y$ of its torus idempotent is the idempotent of
$\eta=\theta|_{(T_{5'})^y}$: precisely the fixed group elements
survive, and the two denominators are equal modulo five by orbit
counting. This is the mark at $P$. It still has order $d$,
since the product of the five $y$-conjugates of $t\in T_{5'}$
has $\theta$-value $\theta(t)^5$.

Set $L=\operatorname{lcm}(m,d)$. We have $q_0^h\equiv\epsilon\bmod L$.
The order of $q_0$ modulo $m$ divides $2h$ and is prime to five,
so divides four. Modulo $d$ the unit group has exponent at most two.
This gives $c\mid4$, and $c\mid2$ for $d=1,2$. Choose
$\delta=\pm1$ with $\delta q_0^c\equiv1\bmod L$.
Then $\delta^{h/c}=\epsilon$, as one sees modulo $m\ge5$.
Put $n_+=1$ and take $n_-$ to be the longest Tits lift;
it centralizes the simple Tits generators and its square is central.
Thus $F_1=\operatorname{Int}(n_\delta)F_{q_0^c}$ has power
$F_1^{h/c}=\operatorname{Int}(n_\epsilon)F_q$, the defining
Frobenius in the signed model.

Lang conjugation for $F_{q_0^c}$
takes $\langle F_1\rangle$ on the finite group to the subgroup
of order $h/c$ of the original pure field subgroup. On $T$ the
exponent of $F_1$ is $\delta q_0^c$, and $F_1(y)=y$.
It centralizes $P$ and fixes $\theta$.

In $Y=G\rtimes\langle F_1\rangle$ the centralizer of $P$ is
$T^y\rtimes\langle F_1\rangle$. Its Sylow five-subgroup is a
central direct factor. The $h/c$ linear extensions of $\eta$,
trivial on this five-subgroup, therefore give distinct blocks of
the centralizer. They remain distinct in the normalizer. In fact
a possible conjugating $g\in N_G(P)$ preserves $A,T$.
Write $g=t n_w$ with field-fixed rational Tits representative
$n_w$. Then $gF_1(g)^{-1}=t F_1(t)^{-1}$ centralizes $P$ and
has $\eta$-value one by invariance of $\theta$.

The same holds
for powers of $F_1$, so every returning $g$ fixes each extension.
The resulting maximal pairs give different $Y$-blocks above $b$;
the outer index is prime to five. The $h/c$ quotient characters
permute these blocks regularly. They exhaust the covers, since any
twist-orbit sum is supported on $G$ by character orthogonality and
restricts to a nonzero central idempotent underneath the primitive
$b$. Ordinary Clifford theory bounds the total count by
$(h/c)k(b)$, giving at most $k(b)$ in each of these blocks.

In the actual central extension the quotient of the block inertia by
its pure field preimage has order at most two, since the diagonal
group has order at most two. A lift $x$ of the standard field
generator acts on the perfect component by its unique natural lift
(the difference is a homomorphism into the centre), fixes the
external centre, and has $x^h$ in that centre. In the prescribed
sector rescale its homogeneous unit by an $h$-th root of
$\lambda(x^h)^{-1}$.

This identifies the field-sector order
with the corresponding summand of the ordinary split field
extension. The central quotients from $G$ to the component
have $5'$-order and the chosen compatible characters identify
the integral sectors fixed at the start of this subsection. Applying Fong--Reynolds and
Clifford theory at each covering inertia now costs at most $c$
and then at most two. This proves the asserted bound also for
mixed diagonal--field lifts.
\end{proof}

\phantomsection A field index of four. Take $S=E_7(16)$, $X=S\rtimes\langle F_2\rangle$, and a split
order-three label $s$ of type $A_5A_2$. A torus mark $\theta$
over this label has Weyl stabilizer $W(A_5A_2)$, with five-part
five. Choose its Weyl five-cycle $y$ in this stabilizer.
Then $(A,e_\theta)$ extends to $(P,e_\eta)$ by the Brauer
map just calculated. Since $P$ is Sylow, this is a maximal pair.
The resulting component block is field-stable: $F_2$ inverts
the mark, the rational longest element returns it, and all Sylow
five-subgroups of the marked torus normalizer are conjugate there.

The mark upstairs at $P$ is determined by this subpair.
If $gF_4$ centralizes $P$, it normalizes $A,T$; its Weyl
part is $-I$, since $4=-1\bmod5$ and the Weyl action is faithful
modulo five. Thus $gF_4$ inverts the order-three $\eta$.
No representative of the square field coset centralizing $P$
preserves its maximal-pair mark. The formula of
Murai, Thm.~3.13~\cite{ref-a45fdb0f}, excludes this coset from $X[b]$.
Every nontrivial subgroup of $X/S=C_4$ contains its involution,
so $X[b]=S$.

The field index four in \textup{Proposition~\ref{exf:e7-mark}}
is attained.

\phantomsection Rational five-classes. For a Weyl group $W_0$ of rank $r$ with invariant degrees
$d_1,\ldots,d_r$, write
\[
 H_{W_0}(x)=\prod_i\frac{x+d_i-1}{d_i}.
\]
\begin{lemma}\label{exf:e7-count}
For a matched rational factor of each type in the table, the number
of rational five-classes is at most the last entry times $z^r$.
\[
\begin{array}{lrrrrr}
& E_7&D_6^+&A_7&A_5&A_2\\ \hline
H_{W_0}(5)&22&35&99&42&7\\
\text{rational five-class bound at }m=5&72&45&127&46&7
\end{array}
\]
\end{lemma}
\begin{proof}
In each connected model the geometric centralizer of a five-element
is connected, since the fundamental group has order prime to five.
Geometric classes are Weyl orbits of torsion points on a maximal
torus and each rationally stable class then gives one rational class.

In the signed model Frobenius acts on Weyl orbits by $\epsilon q$,
using opposition for the unitary factors. For $D_6,E_7$, $-I$
itself belongs to the Weyl group. Counting transporter pairs on each
stable orbit gives
\[
 N(m)=|W_0|^{-1}\sum_{w\in W_0}|\det(\epsilon q I-w)|_5 .
\]
Smith normal form on the torus gives the summand. On the rational
reflection representation let $a(w)=\dim\ker(w-I)$.
The only cyclotomic factors contributing at five are $\Phi_1,\Phi_5$:
$5\mid\Phi_j(\epsilon q)$ forces $j$ a power of five, and
$\deg\Phi_{25}=20>7$. Each $\Phi_5$ contributes exactly five
and consumes four dimensions.

There is at most one. The average of
$m^{a(w)}$ is $H_{W_0}(m)$ by Solomon's fixed-space identity~\cite{ref-a29fe651}. The remaining term is four times the average of
$m^{a(w)}$ over all $w$ having a $\Phi_5$, with denominator
$|W_0|$.

In $E_7,D_6$, a Sylow five-subgroup $U$ is generated by a five-cycle
in a Weyl subgroup $\mathfrak S_5$. Label its letters by $\mathbb F_5$
so that the cycle is translation by one. Multiplication by two normalises
$U$ and induces a generator of its automorphism group. Exactly $1/5$
of the Weyl elements have order divisible by five. For each conjugate of $U$ count the elements
with nontrivial five-part in that subgroup, giving
$4|C_{W_0}(U)|/5$ choices. The centralizer is the direct product
of its central Sylow five-group and its $5'$-complement.

In rank at most seven only $\Phi_5,\Phi_{10}$ can record such an
order, since all other cyclotomic polynomials indexed by a multiple
of five have degree at least eight. The two occurrences are disjoint,
and multiplication by $-I$ exchanges them. Thus
$N(m)\le H_{W_0}(m)+(4/10)m^{r-4}$.
For $A_7$ the Weyl permutation must contain a five-cycle, with
frequency $1/5$. Its fixed dimension on the sum-zero representation
is the number of cycles of the remaining permutation of three letters.

Their mean weight is $m(m+1)(m+2)/6$. The extra term is therefore
$(4/5)\binom{m+2}{3}$. In $A_5$ the remaining permutation fixes
one letter, giving the extra term $4m/5$; in $A_2$ it is zero.
Substitution gives the table. All majorants have nonnegative
coefficients and degree at most $r$, so at $m=5z$ their values
are bounded by $z^r$ times their initial values.
\end{proof}

\begin{proof}[Completion of the proof of \textup{Theorem~\ref{exf:isolated}}]

In the connected Jordan factors, bound the entire unipotent five-series
union by summing the unipotent characters of the rational centralizers
of five-elements, by ordinary Jordan decomposition. This bounds the
selected connected block. For $E_7,D_6^+$ every nontrivial
five-element has proper Levi centralizer: five is good and the centre
has order prime to five. The bounds at the identity and at a proper
Levi are respectively $76,42$ in $E_7$ and $42,28$ in $D_6^+$, by
Malle, Lem.

~6.3, Table~2 and proof of Prop.~6.4~\cite{ref-8643dc5c}. In $A_1$
there are $(m-1)/2$ nonidentity root pairs, each with one label;
the identity has two. This gives $(m+3)/2\le4z$.
In $A_2$ the identity has three labels and a nonidentity centralizer
has at most two, giving $3+2(7z^2-1)\le15z^2$.
For $A_7,A_5$ a centralizer has at most $25,11$ unipotents.
Indeed for $n$ eigenvalue slots the bound satisfies
\[
 u(0)=1,\; u(n)=\max_{1\le i\le n}p(i)u(n-i),
\]
where $p(i)$ counts partitions. For $n=1,\ldots,8$ the values
are $1,2,3,5,7,11,15,25$.

A rational factor formed by permuting
geometric factors has only one partition label per factor orbit.
This proves the same bounds for the unitary forms.

Combining \textup{Proposition~\ref{exf:e7-mark}} with \textup{Lemma~\ref{exf:e7-count}}, the four
coefficients of $z^7$ are bounded respectively by
\[
\begin{aligned}
4\,[76+71\cdot42]&=12\,232,&
4\,[42+44\cdot28]\cdot4&=20\,384,\\
4\cdot2\cdot127\cdot25&=25\,400,&
8\cdot46\cdot11[3+6\cdot2]&=60\,720.
\end{aligned}
\]
In $E_7$ and $D_6^+$, \textup{Lemma~\ref{exf:e7-count}} bounds the number of
rational five-classes of the factor by $72z^7$ and $45z^6$. The
factor has at most $76$ and $42$ unipotent characters, and the
rational centralizer of a nonidentity five-element at most $42$ and
$28$, respectively. Thus the sums of the unipotent counts of the
centralizers over the rational five-classes are at most
\[
 76+42(72z^7-1)\le(76+71\cdot42)z^7,\;
 42+28(45z^6-1)\le(42+44\cdot28)z^6,
\]
since $z\ge1$.

In $A_2$ the bound $15z^2$ above is
$(3+6\cdot2)z^2$. The $A_1$ bound $4z$ and the $A_5$ bound
$46\cdot11z^5$ account for the remaining powers of $z$ in the
second and fourth rows.
The factor two on the third row allows the disconnected Jordan
group and is independent of the outer cost in \textup{Proposition~\ref{exf:e7-mark}}.
All four coefficients are less than $390\,625$.

This proves the remaining four assertions.\end{proof}

\subsubsection{Abelian component defects in the two forms of \texorpdfstring{$E_6$}{E6}}
Let $\eta$ now denote the sign of the group and $\epsilon$ the
residue $q\bmod5$ when it is a sign.

\begin{theorem}\label{exf:e6-ab}
Let $S=E_6^\eta(q)_{\rm sc}/Z(E_6^\eta(q)_{\rm sc})$ be simple,
$S\le J\le\Aut(S)$, and let $X\to J$ be a central extension with
kernel of order prime to five. If a five-block $B$ of $X$ covers a
block of the preimage of $S$ with abelian defect, then
$k(B)\le |D_B|$. This includes every semisimple parameter, every
central character and every outer index.
\end{theorem}

\begin{proof}
We first assume $5\nmid[J:S]$. Write $U=\mathbf G^F$ for the
natural simply connected group and $N$ for the preimage of $S$ in
$X$. Pass to the inertia of the chosen block of $N$ by
Fong--Reynolds. For $q>2$ the central-product and inflation
identifications at the start of this subsection realize its defect
group $D$ as a defect group of an actual block $b$ of $U$.
The tame index gives $D=D_B$ up to this identification. Its image
in $S$ has a unique five-subgroup lift through the natural central
isogeny.

Thus conjugation in the upper group acts on $D$ through
the usual automorphisms of $S$; an external central character may
still affect the upper block. At $q=2$ the Sylow five-order is
$25$ in either form, including at tame index in the exceptional
central covers. In defining characteristic the only possible
abelian component defect is defect zero, by Humphreys, \S8.5~\cite{ref-3982b635}.
These cases satisfy the assertion. We now take $q=r^f$ with
$r\ne5$. Put $V=\Omega_1(D)$; the inertial quotient $I(B)$
acts faithfully on $V$, by the coprime automorphism criterion
applied to the dual of $D$.

We use two results of Sambale:
Theorem A~\cite{ref-cab53b01}
gives the bound unless $D$ has an elementary direct summand of
rank at least four, and
Lemma 14.5~\cite{ref-b81a7ab0} gives it if some $v\in V$ has stabilizer in $I(B)$
of order at most four or isomorphic to $\mathfrak S_3$.

\phantomsection Realizing the defect in the torus. The degrees in the order formula are $2,5,6,8,9,12$, evaluated
at $\eta q$. If $q$ has order four modulo five, the Sylow
five-subgroup is toral of rank two by Enguehard--Michel, Theorem 3.2~\cite{ref-3678335d}:
only the factors of degrees eight and twelve contribute. Otherwise
write $q\equiv\epsilon\bmod5$ for $\epsilon=\pm1$, and put
$m=(q-\epsilon)_5$. Let $W=W(E_6)$, $\gamma$ be the based
diagram involution and $w_0=-\gamma$ be the longest Weyl element.

If $\epsilon=\eta$, take the rational maximal torus $\mathbf T$
with $F=\epsilon q$ on its cocharacters, using the $w_0$-twist
for $\eta=-1$. Its rational normalizer induces all of $W$ by
Lang's theorem. The order formula gives $|U|_5=5m^6$: the
additional factor $\Phi_5(\eta q)$ has five-part exactly five.
Hence a Sylow subgroup of the torus normalizer is Sylow in $U$,
with base $C_m^6$ and quotient of order five. Every nonidentity
Weyl element of order five has fixed space of dimension two on the
cocharacter lattice modulo five.

Indeed $|W|_5=5$, and for
$s_1s_3s_4s_5-1$, using Bourbaki numbering, only rows $1,3,4,5$
are nonzero. On columns $3,4,5,6$ their minor is
\[
 \det\begin{pmatrix}0&0&-1&1\\-1&0&-1&1\\1&-1&-1&1\\0&1&-2&1\end{pmatrix}=1 .
\]
An abelian subgroup projecting nontrivially to the Weyl quotient
has intersection with the base of rank at most two, and thus has
rank at most three. We may put our $D$ inside $\mathbf T^F$.

Take a maximal $b$-pair $(D,c)$. Here $D\le\mathbf T^F$, five is good
for $\mathbf G$ and the dual of the simply connected group is adjoint.
Hence $\mathbf L=C_{\mathbf G}(D)$ is a connected Levi by
Cabanes--Enguehard, Proposition~13.16(i),(ii)~\cite{ref-b90d1328}.
It contains $\mathbf T$. In the character lattice $X(\mathbf T)$, the
root lattice $Q$ of $\mathbf G$ has index three, and the root lattice
$Q_{\mathbf L}$ of $\mathbf L$ is spanned by a subset of a basis of $Q$.
The torsion in $X(\mathbf T)/Q_{\mathbf L}$ thus embeds in
$X(\mathbf T)/Q$.

The character group of
$Z(\mathbf L)/Z^\circ(\mathbf L)$ is isomorphic to the prime-to-$r$
part of this torsion, as recalled in the proof of Cabanes--Enguehard,
Proposition~13.12~\cite{ref-b90d1328}. Consequently
$|Z(\mathbf L)/Z^\circ(\mathbf L)|$ divides three.
The block $c$ of $\mathbf L^F$ has defect $Z(D)=D$, so
\[
       D\le Z(\mathbf L)^F_5\le Z(\mathbf L^F)_5\le D.
\]
It follows that $D=Z^\circ(\mathbf L)^F_5$. The scalar Frobenius
gives $D=C_m^a$, with $a=\dim Z^\circ(\mathbf L)$, and $V$
is the reduction of the cocharacter lattice of this connected
centre. Up to Weyl conjugacy it is cut out by the simple roots of
a parabolic subsystem $R_I$.

The determinant of the $E_6$
Cartan matrix is three, so the simple-root evaluations give the
same face after reduction. Every upper normalizer respects
$\mathbf L$. Align its image of $\mathbf T$ with $\mathbf T$
by an element of $\mathbf L$, which centralizes $D$. The
field part now acts by a scalar on $V$ and the root isometry
preserves $R_I$. Since $\gamma=-w_0$, the upper inertial
action lies in the restrictions to $V$ of
\[
             \mathbb F_5^\times N_W(R_I).
\]
The Weyl group $W_I$ acts trivially. This argument includes
nonunipotent blocks of full rank.

\phantomsection The four matched representations. For $a=4,5,6$ the possibilities and the finite checks are as
follows. Within each row the orders in the last two columns are
paired in the displayed order. The third column is the projective
image of $N_W(R_I)$; the fourth ranges over its maximal subgroups
of order prime to five, up to conjugacy.
\[
\begin{array}{c|c|r|l|l}
 a&R_I&|\text{projective image}|&|\text{maximal subgroup}|&
                 \text{minimum line-stabilizer order}\\ \hline
 4&A_1^2&48&48&2\\
 4&A_2&72&72&2\\
 5&A_1&720&48,48,72&1,1,1\\
 6&\varnothing&51840&192,1152,1296,1296&1,4,2,2
\end{array}
\]
To reproduce the table, generate the six simple reflections from
the Cartan matrix with edges $13,24,34,45,56$. Close one
unoriented root line under them to get 36 lines.

The subsystems
$A_1,A_1^2,A_2$ have orbit lengths $36,270,120$ under the
simultaneous action on their root-line sets. Form the action of
each stabilizer on the projective points of the common nullspace
of the defining root evaluations. In ranks four and five this
gives $156$ and $781$ points, respectively. Enumerate the
subgroup conjugacy classes of the projective image, retain the
maximal classes of order prime to five, and divide the subgroup
order by its largest orbit length.

In rank six use the faithful
36-root-line action of $W$, identified by its generators with
the lattice action. With GAP~4.16.0 and TomLib~1.2.11~\cite{ref-92f616c6},
use the table of marks $\texttt{U4(2).2}$ of $W(E_6)$. Select the
320 rows whose $\texttt{OrdersTom}$ entries are prime to five.
Keep a selected row if no other selected row lists it in its
$\texttt{SubsTom}$ entry. This gives rows $310,344,345,346$.
Transfer their representatives to the 36-root-line action by an
isomorphism from the underlying group of the table to $W(E_6)$.

Every automorphism of $W(E_6)$ is inner, so the images are
determined up to conjugacy. Their respective
numbers of orbits on the 3906 projective points are
$103,35,15,25$. The numbers of orbits attaining the last-column
minimum are $1,6,2,1$. The vector stabilizer after adjoining
all four scalars has the order of the corresponding projective
line stabilizer: each projective element preserving the line has
a unique scalar correction fixing the vector. Subgroups inherit
the order bound.

Sambale's lemma proves the matched case.

\phantomsection The folded four-space. For $\epsilon=-\eta$ take $F/q=\epsilon\gamma$ on the maximal
torus $\mathbf T$, using the rational Borel torus or its $w_0$
twist. The toral $C_m^4$ is Sylow by the order formula. At
rank four $V$ is its whole $\gamma$-fixed four-space.
No root vanishes there: in fundamental-coweight coordinates the
coefficients of a positive root are summed over
$\{1,6\},\{3,5\},\{2\},\{4\}$. The highest root has
coefficients $(1,2,2,3,2,1)$, so some folded coefficient is
between one and four. Connectedness gives
$C_{\mathbf G}(D)=\mathbf T$, and the centralizer block in the
maximal pair forces $D=(\mathbf T^F)_5$. If $m>5$, this
homocyclic group has no elementary direct summand. Thus $m=5$
and $|D|=625$.

The lower torus block has a unique character of order prime to five, with
dual mark $t\in(\mathbf T^*)^F$. For each element of the upper
maximal-pair normalizer, multiply by an element of $C_X(D)$
to preserve this lower centralizer block: the lower blocks
covered by the upper centralizer block form one $C_X(D)$-orbit.
The adjustment preserves its action on $D$. The specified
external character and the lower mark agree on their common central
subgroup. The corrected transporter preserves $\mathbf T$ and
is represented on the lattice by a field power times a root
isometry commuting with $\gamma$.

Write $W_f=W^\gamma=W(F_4)$.
The Weyl part belongs to $K=\operatorname{Stab}_{W_f}(\langle
t\rangle)$: on the dual mark field powers and inversion act by
powers, and so does $\gamma$ since $F/q=\epsilon\gamma$
there. It follows that $I(B)$ acts inside $\mathbb F_5^\times K$
on the four-space.

If the projective image of $K$ is proper, the following six
maximal subgroups of $W_f$ containing its central involution
suffice. Their orders are $72,384,384,576,576,576$.
For the first three, the projective action has a line with
stabilizer $C_2^2$; for the last three it has a line with
stabilizer $\mathfrak S_3$. This is obtained by generating the
four-space action with the adjacent coordinate interchanges, one
sign change and $I-\tfrac12{\bf1}{\bf1}^{\,t}$. Compute maximal
subgroups on the 24 short roots, quotient by the common central
sign on projective points, and enumerate the 156 lines as above.

Every proper subgroup of $\mathfrak S_3$ has order at most
three, so both conclusions persist for the actual vector
stabilizer. Sambale's lemma again applies.

Suppose the projective image is full. Then
$W_f=K Z(W_f)$, hence $W_f'=K'$ fixes $t$ since
$\Aut(\langle t\rangle)$ is abelian. The dual torus of the
simply connected component has character lattice $Q(E_6)$.
Its coinvariants under $W_f'$ have Smith diagonal
$1,1,1,1,1,3$. In particular the only possible marks are the
identity and the two inverse order-three marks with simple-root
evaluations
\[
                   \pm(1,0,1,0,-1,-1)/3
                   \;\text{in }\mathbb Q/\mathbb Z .
\]
To compute the coinvariants, generate $W_f$ on the root
lattice by $s_1s_6$, $s_3s_5$, $s_2$ and $s_4$.

Its order is 1152 and its derived group has order 288. For a
generating set $g$ of the derived group, stack the rows of
$g-I$ in the right-action root basis and take Smith normal form.
Solving these equations modulo three gives the two displayed
vectors in addition to zero. Evaluation on the 72 roots shows
that the vanishing roots for each nonzero mark are exactly the
24 diagram-fixed roots, of type $D_4$. The two choices are
interchanged by $s_1s_6$. In defining characteristic three
the two nonidentity marks do not occur.

For $t=1$ the component block is principal by Brauer's third
main theorem. Its count and the upper cost can be determined on the
opposite-sign torus directly.

Write $b$ for this component block, including its prescribed
external scalar extension on $N=LZ$. Set $V_m=C_m^4$ and recall $W_f=W(E_6)^\gamma=W(F_4)$.
The signed torus has relative Weyl group $W_f$ acting in its
four-dimensional reflection lattice. Both connection indices of
$E_6$ divide three, and five is excellent here.
Brou\'e--Michel, Theorem 3.1(2)~\cite{ref-14f1f037}, gives
\[
 K(m)=k(b)=k(V_m\rtimes W_f)
     =\frac{m^4+72m^3+1390m^2+9144m+18193}{1152}.
\]
For the polynomial, sum $m^{\dim\operatorname{Fix}(x,y)}$ over
commuting ordered pairs in $W_f$ and divide by $|W_f|$, by Clifford
theory and the orbit formula.

Since $5\nmid|W_f|$, averaging over
$\langle x,y\rangle$ splits its fixed lattice over $\mathbb Z_5$.
The common dimension can therefore be computed modulo five.
For a reproducible enumeration use the three adjacent coordinate
interchanges, one coordinate sign change, and the reflection
$I-\tfrac12{\bf1}{\bf1}^{\,t}$. For each class representative $x$
and each $y\in C_{W_f}(x)$, add $|x^{W_f}|$ to column
$4-\operatorname{rank}((x-I)^t\ (y-I)^t)$.
The five column totals in increasing dimension are
$18193,9144,1390,72,1$.

In particular at $m=5$ the count
is $94$.

In this principal case the effective cost on passing to
the upper group is at most two. A maximal pair has toral centralizer:
on the folded lattice the restricted roots are nonzero modulo five
(their possible doubling and the connection index are prime to five).
The lower normalizer induces $W_f$. A rational torus transporter for
an upper field, diagram or diagonal action induces on $D[5]$ a
scalar times $W_f$. Indeed its lattice isometry preserves the folded
space and its restricted roots, with their lengths.

Their isometry
group is $W(F_4)$, and the defining-field power supplies the scalar.
The tame group of automorphisms of $D$ injects on $D[5]$, and
$w_0=-\gamma\in W_f$ acts as $-1$ on $D[5]$. The quotient of upper and lower images has order at
most two. Every element in the kernel can be corrected by the lower
normalizer to centralize $D$. The canonical toral character on
$C_N(D)$ extends to $N_N(D)$ by taking the trivial character on
$N_L(D)$ and the prescribed character on $Z$.

These agree on
$L\cap Z$, since the lower component block is principal. This
extension is invariant under the corrected element and extends over
its cyclic quotient. Thus the pairing of Malle--Navarro--Sp\"ath, Theorem 4.2(a)~\cite{ref-915c839c}
is trivial for this element. The argument of \textup{Lemma~\ref{exf:e6-cost}}
now gives $k(B)\le2K(m)$ on the specified upper block.
The positive coefficients give $2K(m)/m^4\le188/625$.

\phantomsection The two nonidentity marks. For either displayed mark, the derived $D_4$ spans the full
active four-space. Frobenius acts by $\epsilon q$ on that
span and by $-\epsilon q$ on its perpendicular plane. Thus
the derived $D_4$ has split rational form (both Weyl signs are
central in $W(D_4)$), with a central rational torus of order
$(q-\eta)^2$ prime to five. Rationality of the mark requires
$3\mid q-\eta$, since $\gamma(t)=t^{-1}$. Put
$W_0=W(D_4)$. The rational torus stabilizer of the mark has
order $1152/2=576$, as just computed, and is
$W_3=W_0\rtimes C_3$ with its diagram triality.

In particular
the rational component group of the dual centralizer has order
three: it contains $W_3/W_0$, and the algebraic component group
embeds in the order-three fundamental kernel. The local mark
gives the ambient rational series of $b$, by the rational-series
Brauer map of
Bonnaf\'e--Dat--Rouquier,
Theorems 4.12 and 4.14~\cite{ref-8af432a8}, applied along a cyclic filtration of
$D$: each generator lies in the same maximal torus, and the
restriction of its character along the five-isogenies of the tori
retains the same $5'$-parameter.

Take the Levi dual to this connected centralizer.
Ruhstorfer,
Theorem 2~\cite{ref-669e1a1f}, on the component $U$, matches $b$ to an
individual block in the normalizer extension of this rational
Levi by $C_3$. Its cyclic quotient satisfies the integral
Morita-equivalence hypothesis. The central semisimple mark on
the Levi translates its connected packet by a normalizer-invariant
linear character. The five-elements are counted on the full
derived four-space. Their dual centralizers in this Levi are
connected: their component groups have order dividing the
two-primary connection index, and a five-element has a unique
five-power lift through the central isogeny.

Its geometric
centralizer is the image of the connected centralizer of that lift.
At a nonzero vector all factors have type $A$, so their
unipotent counts are the class numbers of their Weyl groups;
this holds for both Weyl signs. At zero the split $D_4$ has
14 unipotent characters. The following columns are, for each
$W_3$-orbit, its length, the number of $W_0$-orbits in it,
the connected count on each such orbit, and the number of
triality-fixed characters across that row:
\[
\begin{array}{c|rrrrrrrrrr}
 \text{length}&1&24&24&24&144&24&96&96&96&96\\
 \#W_0\text{-orbits}&1&3&3&1&3&1&3&1&1&3\\
 \text{connected count}&14&5&5&8&4&8&3&2&2&3\\
 \text{fixed}&8&0&0&2&0&2&0&2&2&0
\end{array}
\]
For verification take $W_0$ as the even signed permutation group;
adjoin triality, the product of a coordinate sign change with
$I-\frac12{\bf1}{\bf1}^{\,t}$.

On the two stable $A_1^3$
rows the order-three diagram cycle fixes two of the eight labels.
Equivalently the eight orthogonal Deligne--Lusztig torus characters
form a basis of this series and triality permutes their labels
in the same way. At zero the 13 orthogonal uniform torus
characters correspond to the 13 classes of $W_0$; seven are
fixed by this triality matrix. The one-dimensional rational
quotient of the span of the 14 unipotents is fixed by $C_3$.
The trace is therefore eight.

Here orthogonality is
Deligne--Lusztig,
Theorem 6.8~\cite{ref-45300459}. Thus 16 of the 94 connected labels are fixed.
Cyclic Clifford theory gives $3\cdot16+(94-16)/3=74$ ordinary
characters in the normalizer packet. In particular $k(b)\le74$.

For the cost in the actual upper group, write $E_0=W_3$ for
the lower marked torus inertia and $A_0$ for the automorphisms
of $D$ induced by the upper normalizer of that lower mark.
Then $A_0/E_0\le(\mathbb F_5^\times W_f)/W_3=C_2^2$. On the
ramification quotient $X/X[b]$ (writing $b$ here for the
component block with its specified central character),
Murai's Theorem~3.13 and the map in the proof of
Lemma~3.12(i)~\cite{ref-a45fdb0f} embed the kernel over $A_0/E_0$
in $\operatorname{Hom}(E_0,\mathbb C^\times)$.

Its values lie in $\mu_3$: for $x$ centralizing $D$
and stabilizing the torus character, choose a lower normalizer
representative $n$ in the perfect component. Its pairing value
is the canonical linear character on $[x,n]$, up to inversion.
This commutator lies in the component torus, where the character
has order three. External central scalars have trivial commutator.
Since $W_0$ is generated by involutions, the kernel embeds
in $\operatorname{Hom}(E_0/W_0,\mu_3)=C_3$.

If the quotient has order
twelve, its diagram involution inverts that kernel by equivariance,
and Schur--Zassenhaus gives $C_2\times\mathfrak S_3$. Otherwise
it has order at most six. Thus every subgroup of the effective
quotient has at most six ordinary classes. At tame index each
selected ramification block has the lower ordinary count by the
matrix-algebra comparison in \textup{Proposition~\ref{lv:ramification}}; pass to its inertia
if necessary. Ordinary projective Clifford theory costs at most
six per orbit there.

Consequently
\[
                          k(B)\le6\cdot74=444<625.
\]
This proves the assertion at tame index. For arbitrary $[J:S]$,
the diagonal subgroup of $\Out(S)$ has order dividing three and
its field--diagram quotient is abelian. Thus $X/N$ has a normal
Hall $5'$-subgroup with five-group quotient. Choose a covered block
$a$ on its preimage and pass to the inertia of $a$. If the remaining
index is $t$, ordinary Clifford theory gives $k(B)\le t k(a)$;
the unique cover of an invariant block at five-power index has defect
order $t|D_a|$.

The component blocks under $a$ are conjugate
to the specified lower block, so the tame inequality finishes the proof.
\end{proof}

\subsubsection{Abelian component defects in type \texorpdfstring{$E_7$}{E7}}

\begin{theorem}\label{exf:e7-ab}
Let $S=E_7(q)$ be simple, $S\le J\le\Aut(S)$, and let $X\to J$
be a central extension with kernel of order prime to five. Suppose that
a five-block $B$ of $X$ covers a block of the preimage of $S$
with abelian defect. Then $k(B)\le |D_B|$, for every central character,
component label and outer index.
\end{theorem}

\begin{proof}
First assume $5\nmid[J:S]$. Pass to the inertia of the covered block.
The central-product identification at the start of this subsection realizes
the component block as a block $b$ of $U=\mathbf G^F=E_{7,\mathrm{sc}}(q)$
with the specified central restriction. Write $D$ for its abelian
defect group, also a defect group of $B$. Across a central
$5'$-kernel the preimage of a five-group has a unique Sylow
five-subgroup mapping isomorphically onto it. Thus the actions on $D$
agree across the central identifications.

In defining characteristic
the only abelian component defect is trivial, by Humphreys~\cite{ref-3982b635}.
Sambale's Theorem~A~\cite{ref-cab53b01} applies when $D$ has no elementary
abelian direct summand of rank four. We may suppose $5\nmid q$
and $r=\dim_{\mathbb F_5}D[5]\ge4$.

\phantomsection The defect fills a signed face. Let $(D,f)$ be a component maximal Brauer pair. Centralize
generators of the abelian group $D$ successively in $\mathbf G$.
Each generator is semisimple and lies in a maximal torus of the
preceding $F$-stable Levi. Its centralizer there is connected
since the derived subgroup is simply connected, and it is again
a Levi since five is good for each Levi subsystem. This uses
Cabanes--Enguehard, Theorem~13.14 and
Proposition~13.16(ii)~\cite{ref-b90d1328}. Thus
$\mathbf L=C_{\mathbf G}(D)$ is a connected Levi.

Its root
lattice is spanned by a subset of a basis of the $E_7$ root
lattice, so the torsion in the character lattice modulo the Levi
root lattice embeds in the weight lattice modulo the root lattice,
of order two. The character group of $Z(\mathbf L)/Z^\circ(\mathbf L)$
is isomorphic to the part of this torsion of order prime to the
defining characteristic, as recalled in the proof of
Cabanes--Enguehard, Proposition~13.12~\cite{ref-b90d1328}. Hence
$|Z(\mathbf L)/Z^\circ(\mathbf L)|$ divides
two. The five-group $D$ lies in $Z(\mathbf L)$, so
$D\le\mathbf Z_0=Z^\circ(\mathbf L)$ and $C_{\mathbf G}(\mathbf Z_0)=\mathbf L$.

The block $f$ of $\mathbf L^F$ has defect $D=Z(D)$,
and every central five-subgroup lies in every defect group. Consequently
\[
                         D=(\mathbf Z_0^F)_5 .
\]
Choose a rational maximal torus of $\mathbf L$, which is also maximal
in $\mathbf G$. In root coordinates $F/q=w\in W(E_7)$ on its
cocharacter lattice. On $D[5]$ the Weyl element $w$ is the scalar
$q^{-1}\bmod5$. No order-five Weyl element fixes a four-space
pointwise modulo five. Indeed the full-rank $A_7$ root lattice has
index two in $Q(E_7)$, and $W(A_7)=\mathfrak S_8$ contains a
Sylow five-subgroup of $W(E_7)$.

A five-cycle has four cycles on
eight letters. On the deleted permutation module its fixed dimension
is three, since a fixed singleton lets the coordinate sum run through
$\mathbb F_5$. Thus $5\nmid |w|$. Prime-to-five roots of unity
reduce injectively. If $q\bmod5$ had order four, the rational
cyclotomic factor of degree two would limit its eigenvalue multiplicity
to three. Hence $q\equiv\epsilon=\pm1\bmod5$.

On all of $D$ the scalar $q^{-1}\bmod\exp(D)$ has prime-to-five
order, and must equal $\epsilon$. As $-1\in W(E_7)$, a representative
of $\epsilon w^{-1}$ centralizes $D$, hence belongs to $\mathbf L$
and acts trivially on $\mathbf Z_0$. It follows that
\[
 F|_{\mathbf Z_0}=[\epsilon q],\;
 m=(q-\epsilon)_5,\; D=\mathbf Z_0[m]\cong(C_m)^r .
\]
If $m>5$, this homocyclic group has no elementary direct summand,
so Sambale~\cite{ref-cab53b01} applies. We henceforth take $m=5$.

Conjugate the torus and Levi geometrically to a standard pair. Its
parabolic root subsystem is $\Phi_I$, $|I|=7-r$. The entire space
$V=D[5]$ identifies with the reduction modulo five of the saturated
face lattice $Q(E_7)\cap(\mathbb Q\Phi_I)^\perp$. Every upper
automorphism returning $D$ preserves $\mathbf L$; an inner correction
from $\mathbf L$ returns its maximal torus and acts trivially on $D$.
The diagonal action is algebraically inner, a field power acts by one
scalar on the standard torus, and $E_7$ has no diagram automorphism.

In these coordinates the actual inertial quotient therefore lies in
$\mathbb F_5^\times\, N_W(\Phi_I)|_V$. To impose the \emph{lower}
mark as well, fix an upper maximal pair and a lower pair under it.
Their local centralizer blocks satisfy ordinary block covering; the
lower blocks covered by the upper one form one $C_X(D)$-orbit.
Correcting an upper return by this pointwise centralizer preserves
its matrix on $D$ and returns the chosen lower mark. This argument
uses conjugation on the perfect component and also works for nonsplit
upper extensions.

\phantomsection The finite stabilizer test. The face form is nondegenerate modulo five: the determinant of $E_7$
is two, and that of a simply laced parabolic of rank at most three is
prime to five. A Weyl isometry scalar on the reduced face acts there
by $\pm1$. After absorbing that sign, the torsion-free integral
level-five congruence kernel gives the identity on the rational face.
Its pointwise Weyl stabilizer is $W_I$, by choosing a point in the
relative interior of the corresponding chamber face.

The projective
face group is therefore $K_I=N_W(\Phi_I)/(W_I\langle-1\rangle)$.
For any subgroup of $K_I$, its full scalar preimage has stabilizer
of a vector isomorphic to the stabilizer of its line, by the unique
scalar taking a returned vector to itself. A line stabilizer of order
at most four or isomorphic to $\mathfrak S_3$ thus suffices for every
actual subgroup of that preimage, by Sambale, Lem.~14.5~\cite{ref-b81a7ab0}.

Here are the proper-face computations. The subsystem orbit size counts
Weyl conjugates; the last column gives every projective $5'$-subgroup
for which this test fails. We use Bourbaki numbering, with node $2$
joined to node $4$.
\begin{center}\small
\begin{tabular}{rllrrl}
\toprule
$r$&$I$&$\Phi_I$&Orbit size&$|K_I|$&Failure\\
\midrule
6&$1$&$A_1$&63&11520&none\\
5&$1,2$&$A_1^2$&945&384&none\\
5&$1,3$&$A_2$&336&720&none\\
4&$1,2,3$&$A_2A_1$&5040&24&none\\
4&$1,2,5$&$A_1^3$&3780&48&none\\
4&$1,3,4$&$A_3$&1260&48&none\\
4&$2,5,7$&$A_1^3$&315&576&$K_I$ only\\
\bottomrule
\end{tabular}
\end{center}

For the computation, generate the simple reflections over the
root lattice, enumerate the Weyl orbits of the indicated systems
of root lines and restrict the system stabilizers to the projective
points of the common nullspace of the root evaluations. For each
resulting permutation group recursively visit the conjugacy classes
of maximal subgroups when the order is divisible by five or every
line fails the stabilizer test. Otherwise all its subgroups
inherit the same line. Record a failure at every visited
$5'$-group for which every projective line fails. This checks both
conjugacy classes of $A_1^3$ faces in the table. In rank seven
the analogous calculation on the full lattice tests the

seven maximal $5'$-subgroup classes of $W(E_7)/\langle-1\rangle
\cong\mathrm{Sp}_6(2)$ on its $19531$ projective lines in the
seven-dimensional reflection representation modulo five. With
GAP~4.16.0 and TomLib~1.2.11~\cite{ref-92f616c6}, use the table of
marks $\texttt{S6(2)}$ of $W(E_7)/\langle-1\rangle$. Select the rows
whose $\texttt{OrdersTom}$ entries are prime to five. Keep a selected
row if no other selected row lists it in its $\texttt{SubsTom}$ entry.
This gives rows $1332,1333,1339,1353,1358,1361,1363$. Transfer their
representatives to the action on the $19531$ lines by an isomorphism
from the underlying group of the table to $W(E_7)/\langle-1\rangle$.

Every automorphism of $\mathrm{Sp}_6(2)$ is inner, so the images are
determined up to conjugacy. Their respective orders are
$1296,1296,1512,2304,4608,10752,12096$; the minimum line stabilizer
orders are $1,2,1,2,4,4,2$. This settles every full-rank label.

\phantomsection Recovering the ambient label on the exceptional face. Suppose the projective upper inertial action on the last face is full.
The roots perpendicular to its three $A_1$ roots form a $D_4$
(24 roots of rank four). The real action on the face is the full
$W_f=\Aut(D_4)=W(F_4)$, since its projective order is $576$.
Write $h_1,h_2,h_3$ for the three orthogonal roots of square two.
The inclusion
\[
 Q(D_4)\ \perp\ \bigoplus_{i=1}^3\mathbb Zh_i\ \subset\ Q(E_7)
\]
has index four by determinants. Its gluing subgroup projects injectively
to both discriminant factors: a nonzero $D_4$ discriminant class
has norm $1\bmod 2$, and an axial word of weight $j$, $1\le j\le3$,
has norm $j/2\bmod2$.

The three nonzero gluings thus identify the
three nonzero $D_4$ classes with the three weight-two axial words.
It follows that $Y(\mathbf Z_0)=Q(D_4)$; triality permutes the three
axes exactly as it permutes these words. The semisimple quotient
$\mathbf L/\mathbf Z_0$ has the three $A_1$ coroots enlarged
in its cocharacter lattice by the even axial words. Annihilating that
subgroup in the dual discriminant group gives
\[
        (\mathbf L/\mathbf Z_0)^*=
          \mathrm{SL}_2^3/\langle(-1,-1,-1)\rangle .
\]
This root-datum calculation also applies in defining characteristic two.

Let $\psi$ be the canonical ordinary character at the lower maximal
pair, inflated from the defect-zero block of $\mathbf L^F/D$.
On $\mathbf Z_0^F$ it has a single central character $\xi$.
Each corrected marked return acts on this torus by a $D_4$
isometry times a prime-field power, so its Weyl isometry preserves
$\langle\xi\rangle$. In this assertion the isometry on the integral
torus is determined up to sign by its projective face matrix, by the
kernel calculation above. Since $-1$ inverts the torus, the full
projection gives $\operatorname{Stab}_{W_f}(\langle\xi\rangle)=W_f$;
hence $W_f'$ fixes $\xi$.

Already $W(D_4)'$ is transitive on
the $D_4$ roots: in even signed-permutation coordinates it contains
the even sign changes and $\mathfrak A_4$. Thus for each
$t\in\mu_{q-\epsilon}$ all $\xi(\alpha^\vee(t))$ have one value.
Applying this to roots $\alpha,\beta,\alpha+\beta$ gives the value
equal to its square. The coroots generate $Y(\mathbf Z_0)$
integrally and $F$ is signed scalar there, so $\xi=1$, including
on the two-part of the torus.

By Lang's theorem $\psi$ descends to a defect-zero irreducible of
$(\mathbf L/\mathbf Z_0)^F$. The quotient of the marked transporter
by its intersection with the component and external centre embeds in
the abelian outer group of $E_7(q)$. Consequently the component
marked action contains the derived group of the full projective
image. Its permutation action on the three axes contains
$\mathfrak A_3$. In particular an actual component element preserving
$\psi$ cycles the axes, with no accompanying field power.

Lift its semisimple parameter geometrically to $\mathrm{SL}_2^3$;
write $[a_i]=\{a_i,a_i^{-1}\}$ for the three eigenvalue pairs.
The lift is determined up to their simultaneous negative. The cycle
therefore identifies the pairs up to one common sign. If the sign is
negative, cycling three times gives $[a_i]=[-a_i]$ for each $i$.
After inverting individual representatives we may take
$a_1=a_2=a_3=a$.

Frobenius fixes the three axial factors individually, since its
isometry on the $D_4$ space is scalar and acts trivially on the three
nonzero discriminant classes. Thus the local semisimple group's
five-part is $m^3$. If $a^2=1$, the parameter is central and the
five-parts of all corresponding degrees are one: the three rank-one
unipotent degrees are $1,q$, and the central isogenies have
two-power degree. This contradicts defect zero. For $a^2\ne1$
the connected local dual centralizer is a torus, of component index
at most two.

The Jordan degree formula and defect zero force its
rational order to be prime to five. In particular the local parameter
has $5'$-order and its three axes have torus sign $-\epsilon$;
the other sign contributes a factor $q-\epsilon$ divisible by five.
Inflation through the connected central torus sends the descended
character to the rational series of the dual image of its parameter
in $\mathbf L^*$ by Schaeffer Fry--Taylor--Vinroot,
Proposition~4.6~\cite{ref-a34a387e}. The idempotent Brauer formula of
Bonnaf\'e--Dat--Rouquier, Prop.~4.11 and Thm.~4.14~\cite{ref-8af432a8}, identifies the $5'$-label of
$b$ with the image in $\mathbf G^*$: a torus for the local
parameter is already maximal in $\mathbf G$, contains $D$, and
the successive quotient tori in the construction of $i_D$ change
their finite points only by five-group kernels and cokernels.

Thus
the same $5'$-character specifies the ambient torus pair.

For this parameter all $24$ perpendicular $D_4$ roots and none
of the six axial roots centralize it. Each nonzero gluing class
contributes eight minimal $D_4$ weights times the four sign choices
on two axial half-weights. These exhaust the other $96$ roots.
In each class exactly the two opposite sign choices give value one,
since $a^2\ne1$. The resulting $72$ roots, orthogonal to
$h=h_1+h_2+h_3$, form $E_6$. The connected centralizer is
the Levi $E_6T_1$.

For its rational structure
$Q(E_6)\perp\mathbb Zh$ has determinant $3\cdot6$ and index
three in $Q(E_7)$. Both summands are saturated: $Q(E_6)$ has
determinant three and a proper divisor of $h$ cannot have positive
even integral norm. Hence the gluing identifies the $E_6$
discriminant with the order-three subgroup of the line discriminant.
The sign $-\epsilon$ of $F/q$ on that line is also its sign on
the $E_6$ discriminant. The Weyl group acts trivially on this
discriminant and the nonidentity diagram automorphism inverts it.

The primal Levi therefore has derived type $E_6^\eta(q)$ for
$\eta=-\epsilon$, and its one-dimensional torus quotient has order
$q+\epsilon$, prime to five.

\phantomsection The individual block on the comparison group. Apply \textup{Theorem~\ref{lv:proper}}. Its hypotheses concern the
\emph{connected} centralizer

of the rational $5'$-label; a second component of the adjoint
centraliser is allowed. The perfect component is a natural central quotient of
$U$. Since $|Z(U)|=\gcd(2,q-1)$, the integer $h$ of
\textup{Theorem~\ref{lv:proper}} is at most $2$. At this stage $5\nmid |Z(X)|[X:N]$.
The theorem returns one block $c$ of $Y$ with the prescribed
central character, $k(c)=k(B)$ and $|D_c|=|D|$, at strictly
smaller central index. We verify the hypotheses for an absolute
bound on this specific $c$.

Write $\mathbf M$ for the primal $E_6T_1$ Levi and
$P=\mathbf M_{\mathrm{der}}^F$. It is simply connected of
opposite type $E_6^\eta(q)$, and $[\mathbf M^F:P]=q+\epsilon$
by Lang's theorem on $\mathbf M_{\mathrm{der}}$. In the proof of
\textup{Theorem~\ref{lv:proper}}, $L_0$ contains $\mathbf M^F$ with
determinant quotient of order prime to five, $T_L=(L_0/K)Z$, and
the marked stabilizer $J$ has normal subgroup $L^\sharp=\mu\times T_L$.
The Levi $\mathbf H_L$ has derived group $\mathbf M_{\mathrm{der}}$.
Since $P=\mathbf M_{\mathrm{der}}^F\le L_0\le\mathbf H_L^F$,
one has $L_0\cap\mathbf M_{\mathrm{der}}=P$.

Thus $L_0/P$ embeds in the rational points of the torus
$\mathbf H_L/\mathbf M_{\mathrm{der}}$. Since $P$ is perfect,
$[L_0,L_0]=P$. Its image is the derived group of $L^\sharp$,
hence normal in $J$. This image has index prime to five. Indeed
$[\mathbf M^F:P]=q+\epsilon$, $|L_0/\mathbf M^F|$, $|\mu|$,
$|Z|$ and $[J:L^\sharp]$ are all prime to five.
The inverse scalar extension has kernel of order prime to five.
Its cocycle is inflated from $J/L^\sharp$, so the extension
splits over $L^\sharp$ and preserves the copy of the image of $P$.

The final scalar quotient meets that copy centrally. If the
construction restores $Z$ by a direct product, that factor also
has order prime to five. Thus $Y$ has a normal quasisimple
subgroup $P_1$, a central quotient of $P$, of index prime to five.

Now $C_Y(P_1)/Z(P_1)$ embeds in $Y/P_1$. Since $|Z(P_1)|$ divides
three, $C_Y(P_1)$ has order prime to five. Choose a covered block on this
centralizer and pass to its inertia, which contains $P_1$. The
quotient of that inertia by the centralizer is almost simple on
$P_1/Z(P_1)$, since $P_1$ is perfect. Fong's defect-zero
normal-subgroup reduction in
Kessar--Koshitani--Linckelmann, Proposition~2.1~\cite{ref-1a3bde49}
gives one Morita equivalent block of a central $5'$-extension of
this quotient.

Centres and Cartan elementary divisors preserve the
ordinary count and defect order. Opposite $E_6^\eta(q)$ has abelian
Sylow five-subgroup $(C_m)^4$, by its generic degrees and folded
torus. \textup{Theorem~\ref{exf:e6-ab}} therefore applies to the resulting
individual block in the prescribed central character. This gives
$k(B)\le|D|=625$ on the last face.

\phantomsection Arbitrary outer index. The outer group of $S$ is abelian, with diagonal factor of order
at most two and cyclic field factor. Let $X_0$ be the preimage of
the Hall $5'$-subgroup of $J/S$. Choose a block $b_0$ of $X_0$
on a chain from the specified component block to $B$, and pass to
its inertia in $X$ by Fong--Reynolds. The remaining quotient has
five-power order $t$. The unique block above the invariant $b_0$
has defect order $t|D_{b_0}|$, by the normal-block defect theorem
for a five-group quotient. Ordinary Clifford theory gives
$k(B)\le t\,k(b_0)$. Applying the tame result to $b_0$ proves the
assertion even when $D_B$ itself is nonabelian.
\end{proof}

\subsubsection{The opposite order-three mark in \texorpdfstring{$E_8$}{E8}}
The principal block and the seven proper nonabelian isolated rows
were treated in Propositions~\ref{exc:eightprincipal}
and~\ref{exc:fiveproper}. We use $\mathrm K i$ for line $i$
of Tables~7--8 of
Kessar--Malle,
\emph{Quasi-isolated blocks}~\cite{ref-4d229e1d}, and $\mathrm C i$ for the order-six
supplement in
Kessar--Malle,
\emph{Jordan correspondence and block distribution}, Tables~5--6~\cite{ref-ba9d4530}.

\begin{theorem}\label{exf:e8-opposite}
Let $S=E_8(q)$, with $q\equiv\epsilon\pmod 5$, $\epsilon=\pm1$,
and $m=(q-\epsilon)_5$. Let $b$ be the block in line~20 of
Kessar--Malle, Table~7~\cite{ref-4d229e1d},
including its Ennola dual. Put $V_m=(\mathbb Z/m)^4$ with the Weyl
action of $W=W(F_4)$. Then
\[
       k(b)=k(V_m\rtimes W),\;
       k(B)\le 2k(b)\le \frac{188}{625}m^4
\]
for each covering block $B$ in a prescribed central $5'$-sector
of an almost simple extension of $5'$-index as above. In particular
$k(b)=94$ when $m=5$.
\end{theorem}
\begin{proof}
The parameter has order three. Its centralizer has split factors
$E_6,A_2$ when $q\equiv1\pmod3$ and twisted factors when
$q\equiv-1\pmod3$.

Indeed the signed transporter $-1\in W(E_8)$
induces opposition on both factors, and the algebraic centralizer is
connected. Line~20 has the rational signs opposite to $\epsilon$,
so $q\equiv-\epsilon\pmod3$. For $\epsilon=1$ its Levi has derived
type $D_4$ and the local character has Jordan label $\phi_{21}$
on the ${}^2A_2$ factor of its dual centralizer. For $\epsilon=-1$
use the Ennola-dual pair, as in the opening paragraph of Kessar--Malle,
Section~6.3~\cite{ref-4d229e1d}. Its relative group is $W(F_4)$.
By Kessar--Malle, Lemma~6.9 and Propositions~6.10 and~2.7~\cite{ref-4d229e1d},
there is a maximal pair $(D,b_D)$ with
\[
 D=Z(\mathbf L)^F_5\simeq V_m,\; C_S(D)=\mathbf L^F,\;
 N_S(D,b_D)/C_S(D)=W(F_4).
\]
The canonical character of $b_D$ is the character in the pair:
its central defect and its triviality on $D$ identify its deflation
as the defect-zero character of $C_S(D)/D$.

\phantomsection Possible ordinary defects on the two factors. Write $J_6,J_2$ for the simply connected groups of the indicated
opposite forms. The order formulas give abelian Sylow groups
$V_m,C_m$, respectively: the signed torus accounts for the complete
five-part in each. The order-three central isogeny to the centralizer
does not alter the ordinary label count or its five-defect. More
precisely, in the unipotent five-series of the centralizer apply
Malle, Proposition~4.6~\cite{ref-c80f2efd}
at the identity parameter.

It identifies rational five-element classes
and the ordinary series over them. Unipotent degrees are invariant
under central isogeny, and the Jordan degree formula makes the
five-defect in the $E_8$ series the product of the individual
ordinary defects on $J_6,J_2$. Here ordinary defect means
$|J|_5/\chi(1)_5$ in the group $J$ under consideration.

The prime five is excellent for $J_6$: it is good, and the
connection indices on the group and its dual divide three.
By Brou\'e--Michel, Theorem~2.1~\cite{ref-14f1f037}, each unipotent five-block has a
canonical unipotent character $\lambda$ on a Levi $\mathbf M^F$,
with defect group $Z^\circ(\mathbf M)^F_5$ and
$\lambda(1)_5=|[\mathbf M,\mathbf M]^F|_5$.
Every character of that block has height zero by
Kessar--Malle's abelian-defect direction of height zero~\cite{ref-4d229e1d}.
Only $\Phi_e$, with $e=\operatorname{ord}_5(q)\in\{1,2\}$, has
five-divisible value among the cyclotomic factors of the order of
$J_6$: the four relevant degrees are $2,6,8,12$, and the factors
of degrees $5,9$ have the opposite sign.

Thus $\mathbf M$ is
$e$-split for a positive defect, and its defect order is $m^j$,
where $j$ is the dimension of the signed subtorus of its centre.

In a Sylow $\Phi_e$-torus model the Frobenius on the containing
maximal torus is $\epsilon q\gamma$, where $\gamma$ is the
based $E_6$ diagram involution. For the split form at $\epsilon=-1$
this uses the longest element $-\gamma$. The signed space is the
four-dimensional fixed space of $\gamma$. Every $e$-split Levi
is the centralizer of a subtorus of such a torus, up to rational
conjugacy. Move a generic vector of that subtorus into the closed
dominant chamber by the folded Weyl group $W(E_6)^\gamma=W(F_4)$.

The simple roots vanishing there form a union of $\gamma$-orbits.
Their restrictions, one per orbit, are independent and the signed
centre is the span of the resulting face. Thus $j=3$ leaves precisely
one orbit. Each such orbit is a single $A_1$ or a pair of orthogonal
$A_1$'s exchanged by $\gamma$. The derived group is consequently
of type $A_1(q)$ or $A_1(q^2)$, up to central isogeny. The sign
$-1$ on each $A_1$ is a Weyl element. In both cases its order
is divisible by five, whereas its unipotent degrees are $1,q$ or
$1,q^2$.

This contradicts the displayed degree condition. A defect
of order $m^3$ is therefore impossible. For $j=4$ the Levi is
the torus and its unique unipotent mark labels the principal block.
The remaining ordinary defects are at most $m^2$.

On $J_2$ the unipotent five-series has ordinary defects $m$ or
one. Its sole defect-zero character is the unipotent $\phi_{21}$
of degree $q(q-\epsilon)$. Indeed the other two unipotents have
degrees $1,q^3$; each nonidentity five-element in the dual group
has eigenvalues $1,z,z^{-1}$, up to a central lift of order prime
to five, and is regular with torus centralizer of five-part $m$.
Its series therefore also has ordinary defect $m$.

Consequently the pairs of ordinary defect $m^4$ are exactly
$\Irr(B_0(J_6))\times\{\phi_{21}\}$. Lines~19--24 of Table~7
are all the blocks over this order-three class. They all have abelian
defect, of orders $m^5,m^4,m^2,m,m,1$, respectively, including
the separate cuspidal choices. Hence precisely the indicated pairs
belong to line~20. The subsequent correction concerns the distinct
order-six class; see Kessar--Malle, Theorem~6.5~\cite{ref-ba9d4530}.

\phantomsection The exact lower count. The signed toral Levi with trivial character on $J_6$ has relative
group $W$. Its lattice on the five-part is the folded reflection
lattice; the root and coroot realizations identify over $\mathbb Z_5$
by an invariant inner product, since the length ratio is two and the
$E_6$ connection index is three.
Brou\'e--Michel, Theorem~3.1(2)~\cite{ref-14f1f037}, gives
$k(B_0(J_6))=k(V_m\rtimes W)$. This use of excellent primes concerns
the $E_6$ factor. At $m=5$ the little-groups formula sums the
class numbers of the stabilizers in the following table.

\[
\begin{array}{c|rrrr}
\text{orbit size on }V_5^\vee&1&24&96&144\\
\text{number of orbits}&1&4&4&1\\
k(\text{stabilizer})&25&10&6&5
\end{array}
\]
One reproducible calculation is to generate the signed coordinate
permutations and $I-\frac12{\bf1}{\bf1}^{\,t}$ over $\mathbb F_5$,
where $\bf1$ is the column of four ones. These are the reflections
in the coordinate roots, the differences of coordinates and the
half-sum root. They generate $W$, of order $1152$. Delete each
successive orbit from the $625$ vectors and, in the stabilizer
$K$ of its representative, count the commuting ordered pairs
and divide by $|K|$.

This gives $25+4\cdot10+4\cdot6+5=94$.
More generally
\[
 \frac{k(V_m\rtimes W)}{m^4}
   =\frac1{|W|}\sum_{\substack{x,y\in W\\xy=yx}}
                 m^{\,j(x,y)-4},
\]
where $j(x,y)$ is the rank of the common fixed lattice. Indeed
averaging over $\langle x,y\rangle$, of order prime to five,
splits that lattice over $\mathbb Z_5$. Thus the normalized count
is at most $94/625$ at every $m$.

\phantomsection The specified covering block. The multiplier of $S$ is trivial and the field quotient is cyclic.
The preimage of $S$ splits as $S\times Z$; the quotient by $S$
is abelian. Extend the prescribed character of $Z$ there, twist
it off, and pass to the inertia $Y=S\rtimes H$ of $b$.
Conjugacy of maximal pairs gives field representatives in
$N_Y(D,b_D)$. Its image $J$ on $D[5]$ lies in
$\mathbb F_5^\times W(F_4)$. Indeed any such representative preserves
the algebraic centralizer of $D$, the $D_4$ Levi.

An element of
this connected centralizer returns a chosen containing maximal torus
without changing the action on $D$. On its lattice the field map
is a common defining-prime power times an $E_8$ Weyl element.
The Weyl element stabilizes the Levi $D_4$ roots and hence their
perpendicular $D_4$ root system. Its action there lies in the
crystallographic $\Aut(D_4)=W(F_4)$. The two root lattices glue
in the $E_8$ lattice with index four, so this is the actual action
on the complementary five-torus.

The lower mark acts faithfully and
has order $1152$, hence its image is all $W(F_4)$. Reduction on
$D[5]$ loses no part of these $5'$-groups. Since $-1\in W$,
$[J:W]\le2$.

For $M=Y[b]$, the marked canonical-character pairing of
Malle--Navarro--Sp\"ath, Theorem~4.2(a)~\cite{ref-915c839c}, bounds the cyclic kernel
of $Y/M\to J/W$ by $\exp(W/[W,W])=2$. Thus $[Y:M]$
divides four. Write $q=r^f$. Here $r\ne3,5$; if $4\mid f$,
then $q\equiv1$ modulo both three and five, contradicting the
opposite sign condition. As $[Y:M]\mid |H|\mid f$, in this row
$[Y:M]\le2$.
By Murai, Lemma~2.1(i),(iii)~\cite{ref-a45fdb0f}, the grades in $M/S$ act inner on the lower
block algebra. For this cyclic $5'$-quotient a centralizing
homogeneous unit can be rescaled to have the required order,
since taking that power is surjective on the units of the local
centre over an algebraically closed residue field.

Each covering
block of $M$ therefore has centre dimension $k(b)$. Clifford
theory at its inertia gives $k(B)\le[Y:M]k(b)$ for the specified
block. This proves $188$ at $m=5$; using only the uniform cost
four would give $376$.
\end{proof}

\subsubsection{The unipotent \texorpdfstring{$D_4$}{D4} source in type \texorpdfstring{$E_8$}{E8}}

\begin{theorem}\label{exf:e8-source}
Let $b$ be the nonprincipal unipotent block of $E_8(q)$ with
$D_4$-cuspidal source at $q\equiv\epsilon\pmod5$, $\epsilon=\pm1$.
Every prescribed covering block $B$ in the tame central and outer
extensions above satisfies $k(B)\le |D_B|$. If $(q-\epsilon)_5=5$,
then $k(B)\le572<625$.
\end{theorem}
\begin{proof}
Put $e=\operatorname{ord}_5(q)$ and $m=(q-\epsilon)_5$.
Malle--Navarro,
Table~1 and proof of Theorem~7.6~\cite{ref-71fc02a1}, using
Enguehard, Theorem~A and Table~I, rows~22 and~27~\cite{ref-c3908ac7},
give the source $\zeta_\epsilon$ on the $\Phi_e^4.D_4$ Levi and its
relative group $W(F_4)$.

By Kessar--Malle,
Definition~7.10, Theorem~7.12(d) and Proposition~2.7~\cite{ref-4d229e1d}, the actual
maximal pair has $D=Z(\mathbf L)^F_5=C_m^4$,
$C_S(D)=\mathbf L^F$, and local block $\operatorname{bl}(\zeta_\epsilon)$.
The unipotent source kills the central torus; its central defect
identifies it as the marked canonical character. Hence the lower
marked group on $D$ is all $W(F_4)$. The central twist and the
marked normalizer computation in \textup{Theorem~\ref{exf:e8-opposite}}
apply unchanged, giving $k(B)\le4k(b)$. Its order-three parameter
congruence was specific to line~20.

For $m>5$,
Sambale, Theorem~A~\cite{ref-cab53b01},
applies to $B$, since $D_B\simeq C_m^4$ has no elementary abelian
direct summand of order $5^4$.

Suppose $m=5$. For a rational five-element $t$ in the dual
group put $R=\Phi(C_{\mathbf G^*}(t))$. Under ordinary Jordan
labelling, the unipotent characters in the principal block of
$C_{\mathbf G^*}(t)^F$ have their Jordan correspondents in the
principal block of $E_8(q)$, by Kessar--Malle, Theorem~1 and
Proposition~4.3~\cite{ref-ba9d4530}. The principal toral pair has
no twin in their Table~1. We may therefore omit the Jordan
correspondents of its $e$-series when counting $b$.

To determine the rational type, choose a Weyl element taking $t$
to $t^{\epsilon q}$, possible by rationality and $-1\in W(E_8)$.
The power on $\langle t\rangle$ has five-power order, so the
five-part of this Weyl element has the same action. In its coset
modulo $W(R)$ use the representative $\sigma$ fixing the
chosen chamber of $R$. The chamber stabilizer maps isomorphically
to the normalizer quotient, so $\sigma$ also has five-power order.
Frobenius on the torus may be taken to have finite part
$\epsilon\sigma^{-1}$.

Averaging a regular dominant vector over
$\sigma$ gives a regular fixed vector for $R$. The signed torus
thus has toral centralizer, and the toral $e$-series has
$k(W(R)^\sigma)$ labels by
Brou\'e--Malle--Michel, Theorem~3.2(2)~\cite{ref-ca5435fa}. When $R$ has only
$A$-components, this accounts for all its unipotent labels:
component cycles have odd length, each returning diagram action
of five-power order is trivial, and the matched linear or unitary
series consists of the partition labels.

For the remaining $R$, take $t$ in the closed affine $E_8$
alcove. The branching node and its three neighbors belong to the
zero diagram. They span a $D_4$ fixed setwise by $\sigma$. Indeed the affine $E_8$
diagram has just one trivalent node; the zero subdiagram has a
branched component only if this node and its three neighbours
survive. Its star is characteristic in that component. Thus the
chamber-preserving transporter fixes this root subsystem in every
branched case.

The perpendicular
torus contains $t$: the two complementary $D_4$ lattices have
index four in the $E_8$ lattice, so no component obstruction
occurs at five. The normalizer acts on this torus through
$\Aut(D_4)=W(F_4)$, of order $1152$. Its five-element
$\sigma$ acts trivially, so $t^{\epsilon q-1}=1$ and $t^5=1$.
The scalar signed Frobenius now suffices; connectedness of the
semisimple centralizers gives one rational class per geometric class.

In Bourbaki numbering the nonnegative affine coordinates satisfy
$a_0+2a_1+4a_6+3a_7+2a_8=5$, with the four branching
coordinates zero. Delete the positive nodes to obtain the first two
rows below. The last gives the total number of unipotent labels minus
the size of the signed toral series, using
Carter, Sections~13.8--13.9~\cite{ref-4389097b}.
\[
\begin{array}{c|rrrrrr}
 R&E_8&E_7&D_7&E_6A_1&D_5A_2&D_6\\ \hline
 \text{number of classes}&1&2&2&2&2&1\\
 \text{labels remaining, at most}&54&16&10&10&6&5
\end{array}
\]
At the identity this only uses $166-k(W(E_8))=166-112$.
The sum is $143$, so the specified upper block has at most
$4\cdot143=572$ ordinary characters.
\end{proof}

\subsubsection{The subgroup fixing the matched order-three mark}\label{exf:e8-matched}

Let $s$ be the isolated order-three parameter in $E_8$ with connected
centralizer of type $E_6A_2$. Consider the $D_4[1]$ cuspidal source
on the split $D_4$ Levi, with $s$ central in its dual Levi, or its
simultaneous Ennola dual. The relative group of the marked pair is
\[
 E=W(A_2)\times W(A_2),\; |E|=36.
\]
This corrects the $G_2\times A_2$ printed on the $D_4[1]$ subline
of Table~5 and on line~17 of Table~7 in
Kessar--Malle,
\emph{Quasi-isolated blocks}, Sections~6.1 and~6.3~\cite{ref-4d229e1d}.

\phantomsection The two normalizers. Realize the $E_8$ root lattice using two orthogonal four-coordinate
$D_4$ lattices $U,V$. The glue in $U^*/U\oplus V^*/V$ is the
diagonal subgroup of the two discriminant four-groups, after identifying
their vector and spinor classes. Consequently every lattice automorphism
of $V$ extends by the same automorphism of $U$. It gives a Weyl
element since the $E_8$ diagram has trivial automorphism group.
The kernel on $V$ is $W(U)$, by the pointwise stabilizer theorem
applied to a generic vector in the span of $V$. Thus the unmarked
relative normalizer of the first $D_4$ is $W=\operatorname{Aut}(V)
=W(F_4)$, of order $1152$.

At five the signed row of this source has $q\equiv\epsilon\pmod3$ and
$q\equiv\epsilon\pmod5$ for a common sign $\epsilon$, where $\epsilon=1$ in the split
case and $\epsilon=-1$ in its simultaneous Ennola dual.
An order-three mark in the central torus of this Levi is represented
by a vector of $V/3V$. Since $V$ has index two in $\mathbb Z^4$,
reduction modulo three gives $V/3V=\mathbb F_3^4$. Signed coordinate permutations belong to $W$ and
are transitive on vectors with a given number of nonzero entries.

For support sizes one through four, the numbers of vanishing $E_8$
roots are $84$, $126$, $78$ and $84$, respectively. For each support,
pair the roots $\pm e_i\pm e_j$ and the half-integral roots with an
even number of minus signs with the vector having entry one on that
support and zero elsewhere. Read the pairings in $\mathbb F_3$, where
$1/2=2$. Only support size three gives the $72+6$ roots of $E_6A_2$.
We may therefore take $s=y(\zeta_3)$, where $y=(1,1,-2,0)\in V$ and
$\zeta_3$ is a primitive cube root.

The reduction of $y$ is $\bar y=(1,1,1,0)$.
Among the ambient roots, the six differences of the three distinguished
coordinates form $A_2$. The other roots vanishing on $s=y(\zeta_3)$
are the forty integral $D_5$ roots on the five zero positions modulo
three and the thirty-two half-roots with the three distinguished signs
equal. These form the perpendicular $E_6$. The signed permutations send $\bar y$ onto
all $32=\binom43 2^3$ nonzero isotropic vectors over $\mathbb F_3$;
the entire group preserves the quadratic form.

Its point stabilizer
therefore has order $36$. The long roots $e_i-e_j$ for
$1\le i\ne j\le3$ give one $A_2$. The six short roots
\[
 \{\pm e_4\}\ \cup\
 \{(u,u,u,v)/2:\ u,v\in\{1,-1\}\}
\]
give another $A_2$, perpendicular to the first. All their reflections
fix $\bar y$. Their product has order $36$ and is the entire
point stabilizer $E$.

The rational series of the Levi containing the cuspidal character
has a singleton semisimple Levi-class, since $s$ is central there.
Returning this series requires fixing $s$. Every element of the
point stabilizer returns the character: removing the central linear
twist associated to $s$ leaves the unique cuspidal unipotent $D_4$
character, and the twist itself is fixed by the dual torus pairing.
For the split model the Weyl representatives are rational by Lang's
theorem on the torus.

In the simultaneous Ennola model the torus
Frobenius has Weyl part $-1$, central in $W(E_8)$; all these Weyl
representatives again have rational lifts. The signed exponent fixes
$\bar y$, and the unique corresponding Ennola-dual cuspidal character
is preserved. This proves the assertion about the marked relative group.
The fixed space of $E$ on $V/3V$ is precisely $\langle\bar y\rangle$:
the long-root transpositions force the first three coordinates equal
and reflection in $e_4$ forces the last one zero.

It follows that
\[
 N_W(E)=\operatorname{Stab}_W(\langle\bar y\rangle)
       =E\times\langle-1\rangle,\; |N_W(E)|=72.
\]

\phantomsection Every tame upper block on line 17 at five. Let $m=(q-\epsilon)_5$ in the matched signed row and $b$ be its
block of $S=E_8(q)$. Its defect group is
$D=Z(\mathbf L)^F_5\cong C_m^4$, and $C_S(D)=\mathbf L^F$ by
Kessar--Malle,
Lemma~6.9 and Proposition~6.10~\cite{ref-4d229e1d} for $\epsilon=1$.
For $\epsilon=-1$ the opening paragraph of their \S6.3 gives the
Ennola-dual row. Its marked relative group has order $36$, prime
to five, so Theorem~1.2(b),(d)~\cite{ref-4d229e1d} gives the same
defect group. For either sign the root calculation below gives
$C_{\mathbf G}^{\circ}(D[5])=\mathbf L$, and the relative Weyl
group acts faithfully on $D[5]$, so $C_S(D)=\mathbf L^F$.

In a maximal $b$-pair
$(D,b_D)$, the local cuspidal character has central defect and lies
over the trivial character of $D$. It is the unique such character
of $b_D$, by passage to the defect-zero quotient. Therefore
$N_S(D,b_D)/C_S(D)=E$ on $D$. The complementary torus affords
the lattice $V$ at five since the ambient glue has order four.

Let $B$ be an individual block above $b$ in any central
$5'$-extension of a $5'$-outer-index almost simple group with
socle $S$. The preimage of $S$ is $S\times Z$ since $S$ is
perfect and has trivial multiplier. Select the prescribed character
of $Z$, pass to the inertia of the lower block, and choose compatible
lower and upper maximal pairs. Their defect groups agree up to conjugacy
by the prime-to-five index. For an upper stabilizer of the upper pair,
its translate of the chosen lower centralizer block and the original
lower centralizer block are covered by the same upper centralizer block.

They are conjugate under the upper centralizer of $D$. Correcting
there preserves the action on $D$ and gives a representative
normalizing the lower marked stabilizer. The induced action consequently
normalizes $E$; the central scalar sector has no effect on this action.

Every such upper representative acts on $D[5]$ through
$\mathbb F_5^\times W$. Indeed in pinned torus coordinates it
is an algebraic inner automorphism times a field power, since all
outer automorphisms of $E_8(q)$ are fields. A change of torus
coordinates merely changes the algebraic inner factor. The field power
is scalar on the complementary torus torsion. The inner factor thus
preserves $D[5]$, whose algebraic connected centralizer is $\mathbf L$:
the projected ambient roots outside the first $D_4$ have a nonzero
coordinate $\pm1$ or $\pm1/2$ in $V/5V$.

Correcting its maximal torus inside $\mathbf L$ leaves $D[5]$
pointwise fixed, and the resulting Weyl element preserves the first
$D_4$. The reduction of $W$ on $V/5V$ is faithful. Indeed its
kernel is a 5-group and $5\nmid1152$. Thus normalizing $E$
after reduction is equivalent to normalizing $E$ in $W$.
The actual upper inertial quotient embeds on $D[5]$, since it is
a $5'$-group and the kernel of $\operatorname{Aut}(C_m^4)$ on
its elements killed by five is a 5-group.

Its image lies in
$\mathbb F_5^\times N_W(E)=\mathbb F_5^\times E$.

The two root planes above are perpendicular and complementary
modulo five (each $A_2$ Gram determinant is a unit there).
On each plane its $S_3$ acts simply transitively on the six
distinct roots. For $v=(e_1-e_2)+e_4$ a compensating scalar
must be $1$ or $-1$, by the nonzero norm of each root;
for each of these scalars there is exactly one compensating Weyl
action on each plane. Thus $v$ has stabilizer of order two in
$\mathbb F_5^\times E$, and at most two in the actual upper
inertial quotient. As $D$ is abelian,
Sambale, \emph{Blocks of finite groups and their invariants},
Lemma~14.5~\cite{ref-b81a7ab0} gives $k(B)\le |D|=m^4$. This proof works for every
field degree and every positive five-adic valuation in the row.

\subsubsection{The other abelian isolated marks in type \texorpdfstring{$E_8$}{E8}}

Write $\mathrm K i$ for line $i$ of
Kessar--Malle,
Tables~7--8, Lemma~6.9 and Propositions~6.10--6.11~\cite{ref-4d229e1d}, and
$\mathrm C i$ for line $i$ of their Tables~5--6 for the
previously omitted isolated parameter of order six
(Theorem~6.5~\cite{ref-ba9d4530}).
At tame index the defect group of each
covering block is a defect group of its covered component block.
For abelian defect,
Sambale, Theorem~A~\cite{ref-cab53b01},
therefore applies directly when the rank is at most three, or when
the group is homocyclic of exponent at least $25$.

\phantomsection Signed congruences. Let $q\equiv\epsilon\pmod5$, $\epsilon=\pm1$, and
$m=(q-\epsilon)_5$. Take the simultaneous Ennola dual when
$\epsilon=-1$. Every isolated abelian defect in these tables is
$C_m^a$. At $m=5$ the following list completes the seven
nonabelian rows treated above. Bounds in a list follow its row order.
\[
\begin{array}{@{}l l@{}}
\toprule
\text{Abelian rows}&\text{Comparison for the individual covering block}\\
\midrule
\mathrm K9,11,14,19;\ \mathrm C2
   &k(B)\le3724,872,290,1010,1640\\
\mathrm K2,4,8;\ \mathrm C3
   &\text{point stabilizer at most }4,2,2,2\\
\mathrm K17&\text{point stabilizer at most }2\\
\mathrm K20& k(B)\le188\;\text{(\textup{Theorem~\ref{exf:e8-opposite}})}\\
\mathrm K5,6,12,15,18,21\text{--}24;\ \mathrm C4,5&a\le3\\
s=1,\ D_4\text{-cuspidal}
   &k(B)\le572\;\text{(\textup{Theorem~\ref{exf:e8-source}})}\\
s=1,\ \text{other proper defect}&a\le3\\
\bottomrule
\end{array}
\]

\phantomsection The five opposite maximal rows. Take $m=5$. The orders $d$ of $s$ are $4,4,3,3,6$, in
the order in the table. In these opposite rational forms
$q\equiv-\epsilon\bmod d$. Indeed the form with $q=1\bmod d$
has $s$ on the split torus and split centralizer, and inversion
interchanges the two Frobenius actions. The centralizer of $s$ is
connected and the rational class is unique within its geometric class.
After twisting off the central character as in
\textup{Proposition~\ref{exc:eightprincipal}}, let $Y=S\rtimes H$ be the
inertia of $b$. Writing $q=\ell^f$, if $4\mid f$ then $q=1\bmod5$ and
$q=1\bmod d$, a contradiction. Thus $|H|_2\le2$.

Use the pinned model with rational torus of scalar type
$\epsilon$. Every standard Levi is stable under the prime-field
map, and all the $e$-split Levis here are conjugate to ones of
this form: a Sylow $e$-torus has full dimension eight, its
Frobenius is scalar, and the roots of a subtorus centralizer can be
moved to a standard Levi subsystem by the Weyl group. The pinning
realizes the odd part $H_0$ of $H$ by a group of odd order,
since the kernel of the pinned lift in the inner group has
two-power order.

This group centralizes $D$, acting on the
signed torus by scalars of order dividing four. In the dual local
Levi the centralizer of $s$ is a connected torus in each of the
five rows. Its rational series is a singleton. A field lift sends
its geometric torus parameter to a power of $s$; there are at most
two such classes, since $(\mathbb Z/d)^\times$ has order at most
two. An odd-order group fixes the parameter and thus the unique
rational label. The relative groups, in order, have types
\[
  B_4 C_2,\; C_4 A_1,\; B_4,\; F_4 A_1,\; C_3 A_1^2
\]
in Weyl notation.

They coincide with $E$ by uniqueness of the
local canonical character and $L=C_S(D)$. Their abelianizations
have exponent two. The odd-order lift of $H_0$ centralizes $D$ and
fixes the canonical character, so its image under the pairing in the proof of
\textup{Proposition~\ref{lv:ramification}} lies in
$\operatorname{Hom}(E/[E,E],\mathbb C^\times)$. This image has odd
order and is therefore trivial. Thus $SH_0\le Y[b]$, and
$[Y:Y[b]]\le[H:H_0]\le2$. The same proposition gives
$k(B)\le [Y:Y[b]]\,k(b)\le2k(b)$.

For the component, count the full Jordan union at $s$. The
central isogenies of its factors have $5'$-degree. Malle's
Proposition~4.6~\cite{ref-c80f2efd}
gives the corresponding series bijection on the simply connected
factors, applied at unipotent label one: their connection indices
are prime to five. Rational centralizer orders have the same five-part
under the $5'$-isogeny, by its rational kernel and cokernel.
Together with the Jordan degree formula this preserves individual
character defects.

Write
$Q(x)=\prod_{j\ge1}(1-x^j)^{-1}$.
For an opposite type $A$ factor of natural dimension $n\le9$
the coefficient $[x^n]Q(x)Q(x^2)^2$ counts the union.
There is one identity eigenvalue and two pairs of order-five
eigenvalues under the signed Frobenius; order-25 eigenvalues
first occur in degree ten. The determinant has trivial five-part.
For $n=3,4,6,8,9$ the coefficients are $5,14,41,109,145$.
A matched $A_1$ contributes $4$.
In the opposite $D_5$, a nontrivial inverse pair of eigenvalues
always has positive sign on its Frobenius return after extracting
the common sign $\epsilon$: that power map on five-roots has
five-power order.

A torus of the prescribed opposite orthogonal
sign therefore requires at least one identity coordinate.
For $j=1,\ldots,5$ such coordinates the orthogonal unipotent
counts are at most $1,4,5,14,20$, by
Carter, Section~13.8~\cite{ref-4389097b}. For the other $5-j$ coordinates the two
unrestricted inverse pairs supply coefficients of $Q(x)^2$.
The resulting bound is $20+4\cdot10+5\cdot5+14\cdot2+20=133$.
The opposite $E_6$ contributes at most $101$, as proved immediately
below. We obtain
\[
\begin{array}{c|c|r|r}
 \text{row}& C(s)_{\rm der}\text{ up to isogeny}
    & k(B)\text{ at most}&|D|\\\hline
 \mathrm{K}9&D_5^{\rm opp}A_3^{\rm opp}&2\cdot133\cdot14=3724&15625\\
 \mathrm{K}11&A_7^{\rm opp}A_1&2\cdot109\cdot4=872&3125\\
 \mathrm{K}14&A_8^{\rm opp}&2\cdot145=290&625\\
 \mathrm{K}19&E_6^{\rm opp}A_2^{\rm opp}&2\cdot101\cdot5=1010&3125\\
 \mathrm{C}2&A_5^{\rm opp}A_2^{\rm opp}A_1&
                                  2\cdot41\cdot5\cdot4=1640&3125 .
\end{array}
\]

For the coefficient $101$ in the opposite $E_6$ factor one
can enumerate its rational order-five classes as follows.

Let $H_6$ be simply connected of type $E_6^{\rm opp}$, with the
rational sign opposite to $\epsilon$, and keep $m=5$. Its Sylow
five-group is $C_5^4$: the signed fixed lattice of the diagram
involution $\sigma$ has rank four, and the generic order degrees
give $|H_6|_5=5^4$. Thus all its five-elements have order at most
five. In its affine $E_6$ alcove the three arms have length two,
with marks $1,2$ from endpoint to middle and central mark $3$.
The involution exchanges two arms.

Frobenius on fifth roots induces
$\sigma$ up to the Weyl group, since inversion equals
the diagram involution times the longest Weyl element. Consequently
the rational geometric classes have affine coordinates constant on
the two exchanged arms. Write these as $(a,b)$, the third arm
as $(c,d)$, and the central coordinate as $e$. Then
\[
                  2a+4b+c+2d+3e=5 .
\]
Every solution gives a point of the simply connected group: its
integral coweight numerator is fixed by $\sigma$. On the quotient
of the coweight lattice by the coroot lattice, of order three,
$\sigma$ acts by inversion.

Connectedness
of semisimple centralizers gives one rational class per solution.
The affine alcove and deletion rule are those of
Bonnaf\'e, Sections~3--4~\cite{ref-3c5f857f}.

Delete the nodes with positive coordinates. The result and the
counts are as follows. Interchanged equal components are denoted
by parentheses. The last two columns bound all unipotents above
and count the toral $e$-series below in each centralizer, where
$e=\operatorname{ord}_5(q)$.
\[
\begin{array}{c|r|c|r|r}
 \text{root system}&\#&\text{folded Weyl type}&
       \text{all at most}&\text{toral}\\\hline
 E_6&1&F_4&30&25\\
 A_5&2&C_3&11&10\\
 (A_2,A_2)A_1&2&A_2 A_1&6&6\\
 D_4&2&B_3&10&10\\
 A_2(A_1,A_1)&2&A_2 A_1&6&6\\
 A_3&1&C_2&5&5\\\hline
 \text{total}&&&101&94
\end{array}
\]

For the deletion test one can loop $a,d=0,1,2$, $b,e=0,1$,
and retain the cases $c=5-2a-4b-2d-3e\ge0$. The extended
diagram has edges from each endpoint to its midpoint and from each
midpoint to the central node. The component automorphism on the
displayed base is $\sigma$ after extracting the scalar sign;
restoring the negative sign replaces the rational series by its
Ennola dual. It does not change the orbits of components. The
upper counts use partition numbers in type $A$ and $30$ in type
$E_6$.

In each $D_4$ the two arms from the exchanged arms
of the affine diagram are interchanged. Both signs therefore give
${}^2D_4$, since $-I\in W(D_4)$. Its rank-four unipotent
symbols have positive defect $2\bmod4$: only symbol defect two
occurs, leaving bipartitions of $4-2^2/4=3$, of which there
are ten. See
Carter, Section~13.8~\cite{ref-4389097b}.

\phantomsection The four further $D_4$-Levi rows. In $\mathrm K2,4,8$ and $\mathrm C3$ the lower relative groups
are respectively $W(B_4),\allowbreak W(C_3A_1),\allowbreak W(A_1A_3),\allowbreak W(C_3A_1)$.
The canonical ordinary character of the local block is unique over
the trivial character of $D$, since its quotient has defect zero.
Thus these are the lower marked automizers $E$. Aligning a returning
lower pair by a centralizer element as above gives an upper inertial
action in $\mathbb F_5^\times N_{W(F_4)}(E)$. The following
table tests all embeddings of each indicated order. At order 96 the
group has type $\mathfrak S_4\times C_2^2$.

\[
\begin{array}{c|r|c}
 |E|&\#\text{ classes tested}&
     \text{smallest stabilizer order (number of classes)}\\\hline
 384&2&4\ (2)\\
 96&2&2\ (2)\\
 48&19&1\ (3),\ 2\ (16)\\
\end{array}
\]
For verification generate $W$ on its $24$ long roots
$\pm e_i\pm e_j$ using signed permutations and
$I-\tfrac12{\bf1}{\bf1}^{t}$. For each conjugacy class of
subgroups $E$ with the indicated order and type, pull back
generators of $N_W(E)$ to the matrices on $\mathbb F_5^4$, adjoin
$2I$, and divide the group order by its largest orbit length on
the $625$ vectors. This gives the last column, so Sambale's vector
criterion applies to the actual inertial quotient in each row.

\phantomsection Order four modulo five. Now $m=(q^2+1)_5$. In original Table~8 the sole isolated
nonidentity row of rank four is $\mathrm K25$, the $D_8$
involution in odd defining characteristic. The three $\Phi_4$
factors in $\mathrm K31$, of type $D_5A_3$, give rank three.
Each additional row in corrected Table~6 has rank at most one.
At $q=2$ only the order-three rows of original Table~8 can occur,
as in Proposition~6.11. In the nonprincipal unipotent case the only
positive fourth-order entries have Levi $\Phi_4^2.D_4$ and rank
two, by Malle--Navarro,
Table~1 and proof of Theorem~7.6~\cite{ref-71fc02a1}. This leaves
$\mathrm K25$ with $D=C_5^4$.

Here the cyclic tame field inertia $H$ has odd order $h$, since
$\operatorname{ord}_5(q)=4$ forces the defining field degree odd.
Write $q=q_0^h$. For the $\Phi_4^4$-torus of type $w$, choose
the subfield torus of type $w^c$, $ch\equiv1\pmod4$. Its field
generator acts on $D$ by a scalar of order dividing both four and
$h$, hence trivially. It fixes the local torus character $\theta$:
its dual involution $s$ is fixed by $w$ and by the odd power
$q_0$. The marked lower automizer is $E=G(4,2,4)$, whose
abelianization is a two-group since its diagonal kernel is a
two-group and its permutation quotient is $\mathfrak S_4$.

In the upper centralizer each of the $h$ extensions of $\theta$
gives a separate block over the lower local block. Conjugation by
the lower marked normalizer acts on these extensions by a
homomorphism from $E$ to $\Irr(H)$, hence trivially. The field
centralizes $D$ and fixes $\theta$, so these are $h$
inequivalent maximal pairs above $b$. Twisting permutes their
blocks transitively, and ordinary Clifford theory bounds the sum
of their counts by $h k(b)$. Consequently $k(B)\le k(b)$.

The Jordan union for this involution has at most
\[
                120+42+2\cdot14+3\cdot4+2\cdot5=212<625
\]
characters. In $D_8$ the two nontrivial inverse pairs of
fifth roots make one rational orbit. An order-25 inverse pair
would require ten coordinates. Multiplicity $j=0,\ldots,4$
leaves orthogonal rank $8-2j$ and partition factor $p(j)$;
at $j=4$ there are at most two even-signed orbits.
The orthogonal factors of positive rank contribute at most
$120,42,14,4$, respectively, by Carter's symbols.

\subsubsection{Nonisolated nonabelian five-defect in type \texorpdfstring{$E_6$}{E6}}
\begin{corollary}\label{exf:e6-proper}
In nondefining characteristic the natural $E_6^\eta(q)$ comparison
at five gives an absolute bound for the individual upper block,
including at nonisolated parameters. In the three linear-Levi
cases this conclusion uses \textup{Theorem~\ref{typ:terminal}} for degrees
five and six and Lemmas~\ref{red:chief} and~\ref{red:stationary}.
For the remaining nonabelian proper Levi, when the central kernel
and outer index are prime to five, the direct estimate is
$k(B)\le32\cdot466u(m/5)^5<5m^5u$, where $u=1$ or $m$.
\end{corollary}
\begin{proof}
First take tame central kernel and tame outer index. By
Theorems~\ref{exf:isolated} and~\ref{exf:e6-ab} we need only
consider $q\equiv\eta\bmod5$, $m=(q-\eta)_5=5z$, at a
nonisolated parameter $s$ of a block of nonabelian defect.

\phantomsection The possible Levis. The component group of $C_{\mathbf G^*}(s)$ embeds in the
centre of the simply connected cover, of order dividing three, by
the commutator with a lift of $s$. By Enguehard, Theorem~1.4~\cite{ref-96b07456},
nonabelian defect requires a component of the connected root
system $R$ whose Weyl order is divisible by five. Otherwise the
Sylow five-subgroups of the connected Jordan group are toral, and
adjoining a component group of order dividing three cannot enlarge
them. A proper Levi has semisimple rank at most five. The
simply laced root systems that remain are
\[
                    A_4,\; A_4+A_1,\; A_5,\; D_5 .
\]
Their large factor is unique and hence stable under Frobenius.
In particular no rational triality or disconnected $D_4$ contributes.

A nontrivial component would admit a representative of order three
in the Weyl stabilizer of $s$ preserving a chamber of $R$.
It fixes the roots of the large factor, whose diagram group has
order at most two. For a large factor of rank five, only one
perpendicular dimension remains. For $A_4$, take the ambient
$E_6$ root lattice over $\mathbb Z_5$, which is unimodular.
The $A_4$ lattice is primitive since its Gram determinant has
valuation one. Its rank-two orthogonal complement has discriminant
group $C_5$, identified by unimodular gluing with that of $A_4$.

The representative must fix this discriminant group. But a
nonidentity order-three action on a rational plane has
$\det(1-w)=3$, so $1-w$ acts invertibly on its five-adic lattice,
dual and discriminant quotient. This rules out the component.
Thus $H^*=C_{\mathbf G^*}(s)$ is connected.

In each case $H^*=C_{\mathbf G^*}(Z^\circ(H^*))$ is itself
the canonical rational Levi. Indeed the root-lattice determinants
for $A_4,A_4+A_1,A_5$ are $5,10,6$, all squarefree.
Their root lattices are saturated in the ambient root lattice on
their rational spans. For $D_5$, determinant four would allow only
an index-two saturation of determinant one, impossible for an even
lattice of odd rank by reduction of its Gram matrix modulo two.
The norm-two vectors in each saturated lattice are exactly its roots.
These are therefore all the ambient roots trivial on the connected
central torus.

\phantomsection The linear and unitary factors. Apply \textup{Theorem~\ref{lv:proper}} to this actual Levi and the specified
upper block. Its comparison group $Y$ has a block $b_Y$ with
$k(b_Y)=k(B)$ and $|D_{b_Y}|=|D_B|$.
In the regular-envelope construction of that theorem the normal
Levi subgroup before the last central extension is
$L'=\mu\times T_L$. Here $T_L$ is obtained from the regular
Levi by removing the auxiliary central Sylow five-factor of the
envelope and taking the prescribed central quotients and products.

The rational derived factors of the natural Levi embed there up to
central quotients. Its quotient by their product is abelian:
the rational derived group is the kernel of the map to the
algebraic quotient torus, and its simple factors are individually
rational and simply connected before the central quotient. They lie
in the kernel of the envelope's determinant map. Restricting to
the indicated determinant subgroup and taking the indicated
central products and quotients preserve this abelian quotient.

The Fourier stabilizer above $L'$ has $5'$-quotient. Its final
central factor set is inflated from that quotient, so the
extension splits on $L'$. The perfect derived factors thus have
commuting lifts in $Y$. They are individually normal: geometric
returns preserve their distinct root types, and the Fourier
characters and last central scalars are trivial on perfect groups.
The quotient of $Y$ by their product is therefore five-solvable.
This argument retains any five-part of the Levi torus or of the
factor centres, also for $A_4$.

The derived factors in the three linear-Levi cases have natural
dimensions five or six and possibly a second factor of dimension
two. These special groups are perfect here ($q\ge4$). \textup{Theorem~\ref{typ:terminal}}
applies to every central $5'$-extension over their almost simple
quotients of tame index. In dimension two the same conclusion follows
immediately from cyclic Sylow five-subgroups.

We detail the use of that result after passing to $Y$.
Let $N_1,\ldots,N_s$ be these commuting normal quasisimple
subgroups of $Y$, $s\le2$, and $N_*=N_1\cdots N_s$.
Choose a block of $N_*$ covered by $b_Y$.
\textup{Lemma~\ref{red:chief}} gives $N_*\le Y_0\le Y$ with
$[Y_0:N_*]$ prime to five and a block $a$ of $Y_0$
over that block such that $k(b_Y)/\delta(b_Y)\le k(a)/\delta(a)$.
Let $P=Z(N_*)_5$ and $M=C_{Y_0}(P)$. Choose a block $e$ of
$M$ below $a$, let $I$ be its inertia in $Y_0$, and write
$a_I$ for the Fong--Reynolds correspondent of $a$ over $e$.

The group $\Gamma=I/M$ acts faithfully and coprimely on $P$.
Since $P$ is central in $M$, $e$ dominates a unique block
$\bar e$ of $M/P$. The index $[I:M]$ is prime to five, so
\[
       \delta(a)=\delta(a_I)=\delta(e)=|P|\delta(\bar e).
\]
For $\lambda\in\Irr(P)$ the set $\Irr(e\mid\lambda)$ has at
most $k(\bar e)$ elements. Indeed, the integral block order
specialized at $\lambda$ has generic fibre with centre of
dimension $|\Irr(e\mid\lambda)|$. Its modular fibre is
$k[M/P]\bar e$, since the values of $\lambda$ reduce to one.
The integral centre is saturated and injects after reduction into
the modular centre, whose dimension is $k(\bar e)$.

For $\psi\in\Irr(e\mid\lambda)$, let $T=I_\psi/M$.
Clifford theory bounds the number of characters over its orbit
by $k(T)$, the upper bound on the number of irreducibles for a
fixed projective factor set. Since $T\le \Gamma_\lambda$, splitting
conjugacy classes gives $k(T)\le[\Gamma_\lambda:T]k(\Gamma_\lambda)$.
The index is the size of the $\Gamma_\lambda$-orbit of $\psi$.
Summing over those orbits and then over the $\Gamma$-orbits gives
\[
 k(a)=k(a_I)\le k(\bar e)\sum_{\lambda\in\Irr(P)/\Gamma} k(\Gamma_\lambda)
   =k(\bar e)k(P\rtimes \Gamma)\le |P|k(\bar e).
\]
Indeed $\Gamma$ acts faithfully on $P/5P$ by coprimality. Apply
the coprime $k(GV)$ theorem there and the normal-subgroup class
bound on $5P$. When $P=1$ we have $M=I=Y_0$ and $\bar e=a$.

It remains to bound $k(\bar e)$. The images $\bar N_i=N_iP/P$
are commuting normal quasisimple subgroups of $M/P$. Their
product has index prime to five and centre $Z(N_*)/P$, since
$N_*/Z(N_*)$ is a direct product of nonabelian simple groups.
In particular their centres and pairwise intersections have order
prime to five.

Let $b_K$ be a block of a group $K$ containing one such factor
$\bar N_i$ as a normal subgroup of index prime to five. Its
centralizer $C=C_K(\bar N_i)$ is a normal $5'$-group since
$C\cap\bar N_i=Z(\bar N_i)$. Choose $\chi\in\Irr(C)$ under
$b_K$. Its inertia $K_\chi$ contains $\bar N_i C$.
Conjugation embeds $K_\chi/C$ in $\Aut(S_i)$, where
$S_i=\bar N_i/Z(\bar N_i)$. Indeed, an automorphism of a perfect
group acting trivially modulo its centre is trivial. The image
contains $S_i$ with index $[K_\chi:\bar N_i C]$ dividing
$[K:\bar N_i]$.

Fong--Reynolds and the defect-zero normal-subgroup
reduction in Kessar--Koshitani--Linckelmann,
Proposition~2.1~\cite{ref-1a3bde49}, give a block of a central
$5'$-extension of $K_\chi/C$ with the same count and defect
order as $b_K$. \textup{Theorem~\ref{typ:terminal}}, or the cyclic Sylow
case in dimension two, gives $k(b_K)\le\delta(b_K)$.
For one factor take $K=M/P$, $i=1$ and $b_K=\bar e$.

With two factors choose a block of $\bar N_1\bar N_2$ below
$\bar e$ and write $d_i$ for the defect order of its block
on $\bar N_i$. \textup{Lemma~\ref{red:stationary}} gives
$\delta(\bar e)=d_1d_2$, a block $c_2$ of defect order
$d_2$ on a tame extension of $\bar N_2$, and one block
$f_\theta$ of defect order $d_1$ on a tame extension of
$\bar N_1$ for each of certain orbit representatives
$\theta$ in $\Irr(c_2)$, such that
$k(\bar e)\le\sum_\theta k(f_\theta)$. Take $K$ to be the
tame extension of $\bar N_2$ carrying $c_2$, with $i=2$
and $b_K=c_2$.

For each $\theta$ take $K$ to be the tame
extension of $\bar N_1$ carrying $f_\theta$, with $i=1$
and $b_K=f_\theta$. The one-factor inequality gives
$k(f_\theta)\le d_1$ and $k(c_2)\le d_2$. There are at most
$k(c_2)$ representatives $\theta$, so
\[
     k(\bar e)\le\sum_\theta k(f_\theta)
             \le d_1 k(c_2)\le d_1d_2=\delta(\bar e).
\]
Thus $k(a)\le |P|\delta(\bar e)=\delta(a)$, and the ratio
comparison gives $k(B)=k(b_Y)\le\delta(b_Y)=\delta(B)$
in all three linear-Levi cases.

\phantomsection The orthogonal factor. In the last row, Enguehard, Theorem~1.4(B.3),(B.4)~\cite{ref-96b07456} preserves
the ordinary count and defect group on passage to a specified
unipotent block of the connected Jordan group, dual to $H^*$.
As $q\equiv\eta\bmod5$ forces $q>2$, the Mackey hypothesis holds by Bonnaf\'e--Michel, Theorem~3.8(3)~\cite{ref-92238cf1}.
The derived $D_5$ factor has connection index four, so the
derived factor and the one-dimensional central torus separate on
five-power torsion in both dual lattices. The central isogeny
from their product has degree prime to five.

A rational
five-element has connected centralizer since the fundamental group
of the derived group has $5'$-order. Thus rational five-element
classes and unipotent decorations may be counted on the two factors:
the central isogeny identifies their five-torsion Weyl and
Frobenius actions, and unipotent labels depend only on the
centralizer's root system and Frobenius action. The central line
contributes $u=1$ or $m$, according to its sign, to both the
ordinary count and the defect order.

Write $\nu$ for the sign of $D_5^\nu(q)$.
Nonabelian defect requires $\nu=\eta$, since otherwise
$q^5-\nu$ is prime to five and the four matched toral slots
already contain a Sylow subgroup. In the matched sign a nonabelian
unipotent defect requires weight five: the defect at weight $w$
is Sylow on the $w$ matched orthogonal slots, and for $w<5$
their permutation group is prime to five. See
Malle, \emph{On a minimal counterexample to Brauer's
$k(B)$-conjecture}, \S5.3~\cite{ref-c80f2efd}.
At weight five the defect on this factor is $P_0=C_m\wr C_5$.

Its torus has five independent coordinates and a rational order-five
cycle permutes them: permute five isometric split hyperbolic planes
at positive sign or five isometric anisotropic planes at negative
sign. In even characteristic the odd-order cycle belongs to the
connected orthogonal group. The central isogeny to the orthogonal
group from the spin form has $5'$-kernel and $5'$-cokernel.
The full defect order is $5m^5u$.

We bound the whole unipotent five-series union of the $D_5$
factor. Put $Q(x)=\prod_{i\ge1}(1-x^i)^{-1}$. In five
coordinates, nonidentity reciprocal pairs of five-power roots
form $(m-1)/2\le3z$ linear colours under signed Frobenius and
$2z$ colours of orbit length five: the latter come from
$4m$ roots of order $5m$, paired with inverses and grouped
in fives. Longer orbits cannot occur. Each colour of multiplicity
$i$ admits the partitions of $i$ from its linear or unitary
centralizer.

The total decoration counts on $i=0,\ldots,5$
occupied slots are bounded by $z^i$ times the coefficients
of $Q(x)^3Q(x^5)^2$, respectively
\[
                         1,\ 3,\ 9,\ 22,\ 51,\ 110 .
\]
Indeed $[x^i]Q(x)^{3z}Q(x^5)^{2z}$ is a polynomial in $z$
of degree at most $i$ with nonnegative coefficients.
A residual identity space of orthogonal rank $j=1,\ldots,5$
has at most $1,4,5,14,20$ unipotent labels in either sign.
Here $D_2=A_1^2$, $D_3=A_3$; the $D_4,D_5$ bounds are the
ordinary unipotent counts in Malle, Lemma~6.3 and Table~2~\cite{ref-8643dc5c}.

If no identity coordinate remains, passage from arbitrary signs to
even signs can split a class in two. With an identity coordinate,
changing its sign corrects the parity. We obtain
\[
 k(b)\le uz^5\{2\cdot110+51+4\cdot22+5\cdot9+14\cdot3+20\}
       =466uz^5 .
\]
When $u=m$ the defect is $P_0\times C_m$, so
\textup{Lemma~\ref{exf:e6-cost}} bounds the individual upper cost by $32$.
When $u=1$, the base of $P_0$ is $C_{P_0}(P_0')$ and its
image is a line in the two-dimensional Frattini quotient. The tame
automizer therefore embeds in $C_4^2$. The ramification-index
argument of that lemma, using Malle--Navarro--Sp\"ath, Theorem~4.2(a)~\cite{ref-915c839c}, then
bounds the cost by $16$.

Thus in either case
\[
                 k(B)\le32\cdot466uz^5
                      <15625uz^5=5m^5u=|D_B| .
\]

\phantomsection The outer index and central kernel. The diagonal outer subgroup has order dividing three and the
field--diagram quotient is abelian. The inverse image in $J/S$
of the Hall $5'$-subgroup of its field--diagram image is
therefore normal of $5'$-order and of five-power index.
Let $X_0$ be its preimage in $X$ and let $c$ be a block of
$X_0$ covered by $B$. After Fong--Reynolds passage to the
inertia of $c$, the remaining five-group quotient of order $t$
has a unique covering block of defect order $t|D_c|$;
ordinary Clifford theory gives $k(B)\le t k(c)$. This also
covers a nonabelian upper defect above an abelian $D_c$.

Finally let $A$ be the Sylow five-subgroup of an arbitrary
central kernel. The dominated block $\bar B$ on $X/A$ has
defect $D_B/A$. For each linear character of $A$, specializing
the integral block order gives a direct summand of a free twisted
group algebra on $X/A$. Its reduction is the block algebra of
$\bar B$, since every five-power scalar reduces to one. The
centre of the specialized order is saturated, being the kernel
of commutators into a torsion-free module.

Its generic dimension,
the number of ordinary characters of $B$ above the specified
linear character, is therefore at most the dimension $k(\bar B)$
of the modular block centre. Summing over $\Irr(A)$ gives
$k(B)\le |A|k(\bar B)\le |A||D_B/A|$.

\end{proof}

\phantomsection Scope of the five-primary comparison. The six estimates of \textup{Theorem~\ref{exf:isolated}}, and the individual
isolated $E_8$ comparisons above, require no numerical weight
equality. Theorems~\ref{exf:e6-ab} and~\ref{exf:e7-ab} apply also
when the underlying component parameter is nonisolated.
\textup{Corollary~\ref{exf:e6-proper}} gives the absolute conclusion in type
$E_6$, with the indicated degree-five and degree-six inputs.
For arbitrary nonisolated parameters of nonabelian defect in $E_7$
or $E_8$ the conclusion used here is the strict individual
comparison of \textup{Theorem~\ref{lv:proper}}, under its natural-component
and automorphism hypotheses.

\begin{corollary}\label{exf:e8-isolated}
Let $S=E_8(q)$, $5\nmid q$, and let $B$ be a five-block of a
finite central extension of $S\le J\le\Aut(S)$. If its component
parameter is isolated, then $k(B)\le\delta(B)$ for every field
index and every compatible central character.
\end{corollary}
\begin{proof}
First remove the central five-part by the integral specialization
inequality at the end of \textup{Corollary~\ref{exf:e6-proper}}. The field
quotient $J/S$ is cyclic. Take the preimage of its Hall
$5'$-subgroup, choose a block there on a chain between the specified
component block and $B$, and pass to its inertia.

The remaining
five-power index multiplies the defect order by the index and the
count by at most the index. At tame index \textup{Proposition~\ref{exc:eightprincipal}}
treats the principal block and \textup{Proposition~\ref{exc:fiveproper}}
treats the seven proper nonabelian rows. All other isolated blocks
have abelian defect. Their individual comparisons are those above,
including the fourth-order involution row and the corrected
order-six rows.
\end{proof}

\begin{corollary}\label{exc:terminal}
For the natural components and tame upper groups in this section,
the exceptional cross-characteristic cases of
item~\ref{item:terminal} follow at two and three, and in nonabelian
defect at five and seven. For $p\ge5$, \textup{Proposition~\ref{prop:abel}} also gives the
abelian-defect cases at every exceptional socle.
\end{corollary}
\begin{proof}
Apply \textup{Theorem~\ref{soc:other}} in rank one, in defining characteristic
and to the exceptional covers listed there. If $p\ge11$, then the
Sylow $p$-subgroups in cross characteristic are abelian by
\textup{Proposition~\ref{exc:abelian}}. Since the central kernel and outer
index have order prime to $p$, the upper defect group is abelian,
and \textup{Proposition~\ref{prop:abel}} gives the bound.

For each remaining
block take the inertia group of a component block under it and apply
\textup{Theorem~\ref{lv:proper}} or \textup{Corollary~\ref{lv:special}}
at a proper Levi and use the isolated classification and the
preceding estimates at full inertia. At two these are assembled in
\textup{Corollary~\ref{exb:conclusion}}. At three Section~\ref{ext:three}
treats the individual exceptional blocks, including the rational forms
and the cuspidal marks sharing one semisimple series. At five apply
\textup{Theorem~\ref{exf:isolated}} to $E_6$ and $E_7$, together with the
$E_8$ comparisons of Section~\ref{exf:five}.

At seven, \textup{Proposition~\ref{exc:abelian}}
leaves only the two nonabelian families of \textup{Theorem~\ref{exc:seven}}
and \textup{Corollary~\ref{exc:eightseven}}. At five the seven nonprincipal
nonabelian proper $E_8$ cases follow from \textup{Proposition~\ref{exc:fiveproper}}.
\end{proof}

At $p\ge5$ some blocks with abelian defect group can also be
treated without weights. When the rank and subsection criteria of
Section~\ref{sec:abel} apply to the upper inertial quotient, they give
a direct proof for the specified block. Direct counts give other such proofs. At five, when $m=5$, the
calculations of Section~\ref{exf:five} bound the opposite $E_6A_2$
row in $E_8$ by a stabilizer sum and the unipotent $D_4$-cuspidal
row by a count of Jordan labels. These bounds are $188$ and $572$,
against defect order $625$.

The subgroup preserving the matched order-three mark is calculated in
Section~\ref{exf:e8-matched}. For an abelian defect group outside the
direct cases, \textup{Proposition~\ref{prop:abel}} uses the numerical weight
equality for its subsection blocks.

\section{Proof of the main theorem}\label{sec:last}
We return to the ordering \eqref{eq:minimum}. There are two reasons to
keep the central index as an entry distinct from the group order. A
scalar extension in the comparison of block algebras may increase the
order. Also, at equal defect a large decrease in the order of a normal
subgroup need not give a decrease in central index unless one controls
the image of the original centre.

\begin{proof}[Proof of \textup{Theorem~\ref{thm:global}}]
Suppose that $k(B)>\delta(B)$, and choose a violation minimal for
\eqref{eq:minimum} at the chosen prime. In the affine alternative of
\textup{Proposition~\ref{prop:two}}, the faithful action of $H$ on $V$ has
$k(V\rtimes H)>|V||H|_p$. \textup{Theorem~\ref{thm:unified-affine}} proves \textup{(\ref{item:affine})},
excluding this alternative.

In the other alternative let $a$ be the violating block of the
extension $X$. We have $\delta(a)=\delta(B)$ and
$[X:Z(X)]\le [G:Z(G)]$. Strict inequality would contradict the
choice of $(G,B)$, so the central indices are equal. Every block of
this defect order on a group of smaller central index therefore
satisfies the desired bound. This conclusion holds regardless of the
orders of those groups.

At three we prove \textup{(\ref{item:terminal})} below for $a$ with
either abelian or nonabelian defect. If $p\ge5$ and a defect group
of $a$ is abelian,
\textup{Proposition~\ref{prop:abel}} gives $k(a)\le\delta(a)$. At $p=2$ the
same conclusion for abelian defect follows from the argument for $2$-blocks in
Section~\ref{sec:abel}. By the classification of finite simple groups,
the socle is alternating, sporadic or of Lie type. Apply
\textup{Theorem~\ref{soc:other}} to alternating and sporadic socles, to defining
characteristic, to the exceptional covers listed there and to the
cross-characteristic cases of \textup{Corollary~\ref{soc:rank-one}}.

For a remaining natural linear or unitary component in cross
characteristic, \textup{Theorem~\ref{typ:terminal}} gives the individual
inequality in the given central character for every parameter.
Alternatively, at a nonidentity projective semisimple parameter of the
dominating simply connected block, \textup{Corollary~\ref{lv:scope}} gives
\eqref{eq:descent}, which also suffices for this deduction.

For any other remaining natural component choose a component block under
$a$ and let $I$ be its inertia group in $X$. If $I<X$, Fong--Reynolds
gives a block of $I$ with the same ordinary count and defect order.
Since $Z(X)\le Z(I)$, its central index is strictly smaller. At full
inertia let $s$ be the rational semisimple $p'$-label of the dominating
block of the simply connected group. If $C^\circ(s)$ lies in a proper
algebraic Levi of the dual group, \textup{Theorem~\ref{lv:proper}} gives descent
for the split groups and for ${}^2D_n(q)$, ${}^3D_4(q)$ and ${}^2E_6(q)$
under the standard inner-diagonal, field and diagram actions.

\textup{Corollary~\ref{lv:special}} gives the same descent
for exceptional graph returns in $B_2(2^f)$, $G_2(3^f)$ and $F_4(2^f)$
and for the simple Suzuki and Ree groups under its hypotheses.
For the remaining parameters use \textup{Corollary~\ref{cl:terminal}} in the
classical families. In exceptional type use \textup{Corollary~\ref{exc:terminal}}
at two and three and for nonabelian defect at five and seven. At
$p\ge11$ \textup{Proposition~\ref{exc:abelian}} gives an abelian Sylow group
in cross characteristic. The central $p'$-kernel and tame outer index
then give abelian defect upstairs, already treated above.

This proves
\textup{(\ref{item:terminal})} for $a$ in its prescribed central
character. The numerical alternative again
gives $k(a)\le\delta(a)$. In the descent alternative take $c$ as
in \eqref{eq:descent}. Minimality gives
\[
                 k(a)\le k(c)\le\delta(c)=\delta(a).
\]
Each alternative contradicts the defining inequality for $a$.
\end{proof}

\begin{corollary}\label{cor:equivalence}
Fix a prime at which \textup{(\ref{item:reduction})},
\textup{(\ref{item:affine})} and the individual-block alternative
\textup{(\ref{item:terminal})} for nonabelian defect hold. Then the
inequality for all $p$-blocks is equivalent to its restriction to
the blocks with abelian defect on the cyclic central $p'$-extensions
in \textup{(\ref{item:reduction})}.
\end{corollary}
\begin{proof}
Restriction gives one direction. For the other, choose a violation $(G,B)$ minimal for
\eqref{eq:minimum}, use statement~\textup{(\ref{item:affine})} to eliminate the
affine alternative of statement~\textup{(\ref{item:reduction})}, and let
$a$ be the resulting violating block of $X$. By
statement~\textup{(\ref{item:reduction})}, $\delta(a)=\delta(B)$ and
$[X:Z(X)]\le[G:Z(G)]$.

Hence the bound assumed in
statement~\textup{(\ref{item:terminal})} follows from the choice of $(G,B)$.
The restricted assertion
holds for $a$ if $a$ has an abelian defect group. If the
defect group of $a$ is nonabelian, then by
statement~\textup{(\ref{item:terminal})} either $k(a)\le\delta(a)$ or there
is a block $c$ as in \eqref{eq:descent}. In the second case
$\delta(c)=\delta(B)$ and $[Y:Z(Y)]<[G:Z(G)]$ by \eqref{eq:descent} and
statement~\textup{(\ref{item:reduction})}. Hence minimality gives
$k(a)\le k(c)\le\delta(c)=\delta(a)$. Each case
contradicts $k(a)>\delta(a)$. The minimality in this proof and in
statements~\textup{(\ref{item:reduction})} and~\textup{(\ref{item:terminal})}
applies to blocks with abelian and with nonabelian defect groups.

\end{proof}
Statements~\textup{(\ref{item:reduction})} and~\textup{(\ref{item:affine})},
statement~\textup{(\ref{item:terminal})} for nonabelian defect and
\textup{Corollary~\ref{cor:equivalence}} are proved without
\textup{Proposition~\ref{prop:abel}}. Thus the proof of the inequality uses the
numerical blockwise Alperin weight theorem of
OpenAI~\cite{ref-44c46a1f} only for the restricted assertion.

The part of the argument that depends on the prime can now be read
at the level of one covering block. The alternating and sporadic
groups, the nonnatural covers in the exceptional Schur multiplier
presentations, groups in defining characteristic and the
cross-characteristic cases of \textup{Corollary~\ref{soc:rank-one}} are treated
in Section~\ref{sec:other}. In nondefining characteristic,
Section~\ref{sec:type-a} gives the determinant comparison for a
natural linear or unitary component. In the other Lie types the
descent of Section~\ref{sec:descent} applies at the specified
proper-Levi parameters.

At three the abelian cases in
Sections~\ref{sec:classical} and~\ref{sec:exceptional} must be
treated on the covering block as well. At five and seven the
nonabelian exceptional cases require the indicated individual counts.
At $p\ge11$ the orders of the exceptional Weyl groups are prime
to $p$. In nondefining characteristic the Sylow $p$-subgroups of
the exceptional groups are then toral and hence abelian. At these
primes nonabelian defect still occurs in the families treated in
Sections~\ref{sec:other}, \ref{sec:type-a} and~\ref{sec:classical}. \textup{Proposition~\ref{prop:abel}} uses the blockwise Alperin weight theorem
to count the irreducible Brauer characters in each subsection block.


\begin{thebibliography}{99}

\bibitem{ref-3c7bb559} J. Adams and D. A. Vogan, Jr.,
\href{https://doi.org/10.1353/ajm.2016.0024}{\emph{Contragredient representations and characterizing the local Langlands correspondence}}, \emph{Amer. J. Math.} \textbf{138} (2016), 657--682.

\bibitem{ref-c03626b0} J. L. Alperin, M. Linckelmann and R. Rouquier,
\href{https://www.math.ucla.edu/~rouquier/papers/source.pdf}{\emph{Source algebras and source modules}}, \emph{J. Algebra} \textbf{239} (2001), 262--271.

\bibitem{ref-0f125a89} J. An, G. Hiss and F. Lübeck,
\href{https://arxiv.org/abs/2103.04597}{\emph{The inductive blockwise Alperin weight condition for the Chevalley groups $F_4(q)$}}, \emph{arXiv:2103.04597} (2021).

\bibitem{ref-cc7b79cd} J. An,
\href{https://doi.org/10.1007/BF02571904}{\emph{Weights for the Steinberg triality groups \({}^3D_4(q)\)}}, \emph{Math. Z.} \textbf{218} (1995), 273--290.

\bibitem{ref-a9ab98e4} C. G. Ardito and B. Sambale,
\href{https://doi.org/10.1016/j.jalgebra.2022.04.035}{\emph{Cartan matrices and Brauer's \(k(B)\)-conjecture V}}, \emph{J. Algebra} \textbf{606} (2022).

\bibitem{ref-440c108c} M. Aschbacher,
\href{https://doi.org/10.1017/CBO9781139175319}{\emph{Finite group theory}}, 2nd ed., Cambridge Stud. Adv. Math. 10, Cambridge University Press, Cambridge, 2000.

\bibitem{ref-5047c21c} A. Azad, J. R. Britnell and N. Gill,
\href{https://arxiv.org/abs/1305.3748}{\emph{Nilpotent covers and non-nilpotent subsets of finite groups of Lie type}}, \emph{Forum Math.} \textbf{27} (2015), 3745--3782.

\bibitem{ref-3601d4f0} A. Beauville,
\href{https://arxiv.org/abs/0909.3942}{\emph{Finite subgroups of PGL(2,K)}}, \emph{arXiv:0909.3942} (2009).

\bibitem{ref-fc328b77} H. I. Blau and G. O. Michler,
\href{https://doi.org/10.1090/S0002-9947-1990-0957081-4}{\emph{Modular representation theory of finite groups with T.I. Sylow \(p\)-subgroups}}, \emph{Trans. Amer. Math. Soc.} \textbf{319} (1990), 417--468.

\bibitem{ref-d0b1d022} C. Bonnafé and R. Rouquier,
\href{https://doi.org/10.1007/s10240-003-0013-3}{\emph{Catégories dérivées et variétés de Deligne--Lusztig}}, \emph{Publ. Math. Inst. Hautes Études Sci.} \textbf{97} (2003), 1--59.

\bibitem{ref-92238cf1} C. Bonnafé and J. Michel,
\href{https://arxiv.org/abs/1003.4922}{\emph{Computational proof of the Mackey formula for q > 2}}, \emph{arXiv:1003.4922} (2010).

\bibitem{ref-8af432a8} C. Bonnafé, J.F. Dat and R. Rouquier,
\href{https://doi.org/10.4007/annals.2017.185.2.5}{\emph{Derived categories and Deligne-Lusztig varieties II}}, \emph{Annals of Mathematics} \textbf{185} (2017), 609--670.

\bibitem{ref-3c5f857f} C. Bonnafé,
\href{https://arxiv.org/abs/math/0402276}{\emph{Quasi-isolated elements in reductive groups}}, \emph{arXiv:math/0402276} (2004).

\bibitem{ref-3e044182} R. Brauer,
\href{https://doi.org/10.1112/jlms/s2-13.1.162}{\emph{Notes on representations of finite groups, I}}, \emph{J. London Math. Soc. (2)} \textbf{13} (1976), 162--166.

\bibitem{ref-e745226b} R. Brauer,
\href{https://www.jstor.org/stable/2373490}
{\emph{On blocks and sections in finite groups, II}},
\emph{Amer. J. Math.} \textbf{90} (1968), 895--925.

\bibitem{ref-e6783441} R. Brauer and W. Feit,
\href{https://doi.org/10.1073/pnas.45.3.361}{\emph{On the number of irreducible characters of finite groups in a given block}}, \emph{Proc. Nat. Acad. Sci. USA} \textbf{45} (1959), 361--365.

\bibitem{ref-3cf70aeb} S. Brenner,
\href{https://doi.org/10.1080/00927872.2020.1801707}{\emph{On the Malle--Navarro conjecture for \(2\)- and \(3\)-blocks of general linear and unitary groups}}, \emph{Comm. Algebra} \textbf{49} (2021), 427--441.

\bibitem{ref-1fc4b375} T. Breuer,
\href{https://www.math.rwth-aachen.de/~Thomas.Breuer/ctbllib/ctbltoc}{\emph{The GAP Character Table Library}}, GAP package CTblLib, ordinary and modular character tables.

\bibitem{ref-bhll-f4} T. Breuer, G. Hiss, F. L\"ubeck and K. Lux,
\href{https://doi.org/10.1090/mcom/3435}{\emph{The completion of the
$3$-modular character table of the Chevalley group $F_4(2)$ and its
covering group}}, \emph{Math. Comp.} \textbf{88} (2019), 3023--3040.

\bibitem{ref-b846b46d} C. Broto, J. M. Møller and B. Oliver,
\href{https://arxiv.org/abs/1601.04566}{\emph{Automorphisms of fusion systems of finite simple groups of Lie type}}, \emph{arXiv:1601.04566} (2016).

\bibitem{ref-c23c4fb7} M. Brou\'e and J. Michel,
\href{https://doi.org/10.1515/crll.1989.395.56}{\emph{Blocs et s\'eries de Lusztig dans un groupe r\'eductif fini}}, \emph{J. Reine Angew. Math.} \textbf{395} (1989), 56--67.

\bibitem{ref-14f1f037} M. Broué and J. Michel,
\href{https://www.numdam.org/item/AST_1993__212__93_0}{\emph{Blocs à groupes de défaut abéliens des groupes réductifs finis}}, \emph{Astérisque} \textbf{212} (1993), 93--117.

\bibitem{ref-ca5435fa} M. Broué, G. Malle and J. Michel,
\href{https://www.numdam.org/item/AST_1993__212__7_0}{\emph{Generic blocks of finite reductive groups}}, \emph{Astérisque} \textbf{212} (1993), 7--92.

\bibitem{ref-888ec0ce} M. Broué,
\href{https://www.numdam.org/item/SB_1984-1985__27__159_0}{\emph{Les \(\ell\)-blocs des groupes \(\mathrm{GL}(n,q)\) et \(\mathrm U(n,q^2)\) et leurs structures locales}}, Séminaire Bourbaki, Exp. 640, \emph{Astérisque} \textbf{133--134} (1986), 159--188.

\bibitem{ref-06084c6d} J. Brough and L. Ruhstorfer,
\href{https://doi.org/10.1112/jlms.12606}{\emph{On the Alperin--McKay conjecture for \(2\)-blocks of maximal defect}}, \emph{J. Lond. Math. Soc. (2)} \textbf{106} (2022), 1580--1602.

\bibitem{ref-34336a02} O. Brunat and G. Malle,
\href{https://doi.org/10.1093/imrn/rnu171}{\emph{Characters of positive height in blocks of finite quasi-simple groups}}, \emph{Int. Math. Res. Not. IMRN} \textbf{2015} (2015), 7763--7786.

\bibitem{ref-0a0fd6db} T. C. Burness and R. M. Guralnick,
\href{https://arxiv.org/abs/2112.03967}{\emph{Fixed point ratios for finite primitive groups and applications}}, \emph{arXiv:2112.03967} (2021).

\bibitem{ref-63dd92e8} T. C. Burness and A. R. Thomas,
\href{https://doi.org/10.1093/imrn/rnaa369}{\emph{The classification of extremely primitive groups}}, \emph{Int. Math. Res. Not. IMRN} \textbf{2022} (2022), 10148--10248. The numbering is that of
\href{https://arxiv.org/abs/2005.11553v2}{arXiv:2005.11553v2}.

\bibitem{ref-cf6ad6da} T. C. Burness, R. M. Guralnick and S. Harper,
\href{https://arxiv.org/abs/2006.01421}{\emph{The spread of a finite group}}, \emph{arXiv:2006.01421} (2020).

\bibitem{ref-4604fb23} M. Cabanes and B. Späth,
\href{https://doi.org/10.1007/s00209-013-1156-7}{\emph{Equivariance and extendibility in finite reductive groups with connected center}}, \emph{Math. Z.} \textbf{275} (2013), 689--713.

\bibitem{ref-d21d3351} M. Cabanes and B. Späth,
\href{https://doi.org/10.1515/crelle-2014-0104}{\emph{Equivariant character correspondences and inductive McKay condition for type \(A\)}}, \emph{J. Reine Angew. Math.} \textbf{728} (2017), 153--194.

\bibitem{ce-twisted} M. Cabanes and M. Enguehard,
\href{https://doi.org/10.1006/aima.1998.1814}{\emph{On blocks of finite reductive groups and twisted induction}}, \emph{Adv. Math.} \textbf{145} (1999), 189--229.

\bibitem{ref-9cb424ec} M. Cabanes and M. Enguehard,
\href{https://doi.org/10.1007/BF01232237}{\emph{On unipotent blocks and their ordinary characters}}, \emph{Invent. Math.} \textbf{117} (1994), 149--164.

\bibitem{ref-b90d1328} M. Cabanes and M. Enguehard,
\href{https://doi.org/10.1017/CBO9780511542763}{\emph{Representation theory of finite reductive groups}}, New Mathematical Monographs 1, Cambridge University Press, Cambridge, 2004.

\bibitem{ref-c6ad3313} M. Cabanes and M. Enguehard,
\href{https://doi.org/10.1007/BF03025733}{\emph{Unipotent blocks of finite reductive groups of a given type}}, \emph{Math. Z.} \textbf{213} (1993), 479--490.

\bibitem{ref-4389097b} R. W. Carter,
\href{https://www.math.utah.edu/~ptrapa/math-library/carter/carter-tables.pdf}{\emph{Finite groups of Lie type: conjugacy classes and complex characters}}, Wiley, Chichester and New York, 1985.

\bibitem{ref-carter-fong-1964} R. W. Carter and P. Fong,
\href{https://doi.org/10.1016/0021-8693(64)90030-4}{\emph{The Sylow $2$-subgroups of the finite classical groups}}, \emph{J. Algebra} \textbf{1} (1964), 139--151.

\bibitem{ref-bc7ddda0} J. H. Conway, R. T. Curtis, S. P. Norton, R. A. Parker and R. A. Wilson,
\href{https://webspace.maths.qmul.ac.uk/r.a.wilson/Atlas.html}{\emph{Atlas of finite groups: maximal subgroups and ordinary characters for simple groups}}, Clarendon Press, Oxford, 1985.

\bibitem{ref-b0dc833e} B. Çınarcı and T. M. Keller,
\href{https://doi.org/10.1016/j.jalgebra.2024.05.012}{\emph{The largest orbit sizes of linear group actions and abelian quotients}}, \emph{J. Algebra} \textbf{654} (2024), 1--24.

\bibitem{ref-dade-cyclic-1966} E. C. Dade,
\href{https://doi.org/10.2307/1970529}{\emph{Blocks with cyclic defect groups}}, \emph{Ann. of Math. (2)} \textbf{84} (1966), 20--48.

\bibitem{ref-0dad5176} E. C. Dade,
\href{https://doi.org/10.1016/0021-8693(77)90371-4}{\emph{Remarks on isomorphic blocks}}, \emph{J. Algebra} \textbf{45} (1977), 254--258.

\bibitem{ref-45300459} P. Deligne and G. Lusztig,
\href{https://doi.org/10.2307/1971021}{\emph{Representations of reductive groups over finite fields}}, \emph{Ann. of Math. (2)} \textbf{103} (1976), 103--161.

\bibitem{ref-c23fbb6b} D. Denoncin,
\href{https://doi.org/10.1016/j.aim.2016.11.015}
{\emph{Stable basic sets for finite special linear and unitary groups}},
\emph{Adv. Math.} \textbf{307} (2017), 344--368.

\bibitem{ref-3440c9a0} D. I. Deriziotis and G. O. Michler,
\href{https://doi.org/10.1090/S0002-9947-1987-0896007-9}{\emph{Character table and blocks of finite simple triality groups \({}^3D_4(q)\)}}, \emph{Trans. Amer. Math. Soc.} \textbf{303} (1987), 39--70.

\bibitem{ref-digne-michel-1991} F. Digne and J. Michel,
\href{https://doi.org/10.1017/CBO9781139172417}{\emph{Representations
of finite groups of Lie type}}, London Mathematical Society Student
Texts 21, Cambridge University Press, Cambridge, 1991.

\bibitem{ref-8b49c6c9} O. Dudas and G. Malle,
\href{https://doi.org/10.1007/s00013-024-02045-2}{\emph{Rationality of extended unipotent characters}}, \emph{Arch. Math. (Basel)} \textbf{123} (2024), 455--466.

\bibitem{ref-3b3bfbd0} C. W. Eaton, R. Kessar, B. Külshammer and B. Sambale,
\href{https://doi.org/10.1016/j.aim.2013.12.024}{\emph{\(2\)-blocks with abelian defect groups}}, \emph{Adv. Math.} \textbf{254} (2014), 706--735.

\bibitem{ref-c3908ac7} M. Enguehard,
\href{https://doi.org/10.1006/jabr.2000.8318}{\emph{Sur les \(\ell\)-blocs unipotents des groupes réductifs finis quand \(\ell\) est mauvais}}, \emph{J. Algebra} \textbf{230} (2000), 334--377.

\bibitem{ref-3678335d} M. Enguehard and J. Michel,
\href{https://doi.org/10.21915/BIMAS.2018203}{\emph{The Sylow subgroups of a finite reductive group}}, \emph{Bull. Inst. Math. Acad. Sin. (N.S.)} \textbf{13} (2018), 227--247.

\bibitem{ref-96b07456} M. Enguehard,
\href{https://arxiv.org/abs/1312.0106}{\emph{Towards a Jordan decomposition of blocks of finite reductive groups}}, arXiv:1312.0106 (2013).

\bibitem{ref-85a24d30} M. Enguehard,
\href{https://doi.org/10.1016/j.jalgebra.2007.06.036}{\emph{Vers une décomposition de Jordan des blocs des groupes réductifs finis}}, \emph{J. Algebra} \textbf{319} (2008), 1035--1115.

\bibitem{ref-bb7571c0} X. Faber,
\href{https://doi.org/10.1007/s44007-023-00051-4}
{\emph{Finite $p$-Irregular Subgroups of $\mathrm{PGL}_2(k)$}},
\emph{La Matematica} \textbf{2} (2023), 479--522. Theorems~B and~C in
\href{https://arxiv.org/abs/1112.1999v4}{arXiv:1112.1999v4}.

\bibitem{ref-51b33548} P. Fong and B. Srinivasan,
\href{https://doi.org/10.1515/crll.1989.396.122}{\emph{The blocks of finite classical groups}}, \emph{J. Reine Angew. Math.} \textbf{396} (1989), 122--191.

\bibitem{ref-7f75bdb7} P. Fong and B. Srinivasan,
\href{https://doi.org/10.1007/BF01389188}{\emph{The blocks of finite general linear and unitary groups}}, \emph{Invent. Math.} \textbf{69} (1982), 109--153.

\bibitem{ref-bc39ae29} J. Fulman and R. Guralnick,
\href{https://arxiv.org/abs/0902.2238}{\emph{Bounds on the number and sizes of conjugacy classes in finite Chevalley groups with applications to derangements}}, \emph{Trans. Amer. Math. Soc.} \textbf{364} (2012), 3023--3070.

\bibitem{ref-1f419581} M. Garonzi and A. Maróti,
\href{https://doi.org/10.1016/j.jcta.2015.02.007}{\emph{On the number of conjugacy classes of a permutation group}}, \emph{Journal of Combinatorial Theory, Series A} \textbf{133} (2015), 251--260.

\bibitem{ref-7f11f0ae} D. Gluck, K. Magaard, U. Riese and P. Schmid,
\href{https://doi.org/10.1016/j.jalgebra.2004.02.027}{\emph{The solution of the k(GV)-problem}}, \emph{Journal of Algebra} \textbf{279} (2004), 694--719.

\bibitem{ref-937a685a} D. Gorenstein,
\href{https://doi.org/10.2140/pjm.1966.19.77}{\emph{On a theorem of Philip Hall}}, \emph{Pacific J. Math.} \textbf{19} (1966), 77--80.

\bibitem{ref-838a2072} D. Gorenstein, R. Lyons and R. Solomon,
\href{https://doi.org/10.1090/surv/040.3}{\emph{The classification of the finite simple groups, Number 3. Part I, Chapter A: Almost simple \(\mathcal K\)-groups}}, Mathematical Surveys and Monographs 40.3, American Mathematical Society, Providence, RI, 1998.

\bibitem{ref-8d4281bf} R. M. Guralnick, A. Maróti and L. Pyber,
\href{https://doi.org/10.1016/j.aim.2017.02.012}
{\emph{Normalizers of primitive permutation groups}}, \emph{Adv. Math.}
\textbf{310} (2017), 1017--1063. Lemma~7.8 in
\href{https://arxiv.org/abs/1603.00187v2}{arXiv:1603.00187v2}.

\bibitem{ref-6883e402} R. M. Guralnick and P. H. Tiep,
\href{https://doi.org/10.1016/j.jalgebra.2005.02.001}{\emph{The non-coprime k(GV) problem}}, \emph{Journal of Algebra} \textbf{293} (2005), 185--242.

\bibitem{ref-d21d867e} Z. Halasi and K. Podoski,
\href{https://arxiv.org/abs/1212.0199}{\emph{Every coprime linear group admits a base of size two}}, \emph{arXiv:1212.0199} (2012).

\bibitem{ref-34791b51} S. Harper,
\href{https://doi.org/10.1112/jlms.12935}{\emph{Totally deranged elements of almost simple groups and invariable generating sets}}, \emph{J. Lond. Math. Soc. (2)} \textbf{109} (2024), e12935.

\bibitem{ref-0670e7a4} L. Héthelyi, B. Külshammer and B. Sambale,
\href{https://doi.org/10.1016/j.jalgebra.2012.08.010}{\emph{A note on Olsson's Conjecture}}, \emph{Journal of Algebra} \textbf{398} (2014), 364--385.

\bibitem{ref-829f6233} F. Himstedt,
\href{https://arxiv.org/abs/0910.1991}{\emph{On the decomposition numbers of the Ree groups \({}^2F_4(q^2)\) in non-defining characteristic}}, arXiv:0910.1991 (2009).

\bibitem{ref-3982b635} J. E. Humphreys,
\href{https://doi.org/10.1017/CBO9780511525940}{\emph{Modular representations of finite groups of Lie type}}, London Math. Soc. Lecture Note Ser. 326, Cambridge University Press, Cambridge, 2005.

\bibitem{ref-4bc7acad} T. M. Keller,
\href{https://arxiv.org/abs/2610.08690}{\emph{Abelian quotients and the largest orbit sizes of linear groups of odd order}}, \emph{arXiv:2610.08690} (2026).

\bibitem{ref-c209b9cb} T. Keller and Y. Yang,
\href{https://arxiv.org/abs/1710.01860}{\emph{Class 2 quotients of solvable linear groups}}, \emph{arXiv:1710.01860} (2017).

\bibitem{ref-cad97840} R. Kessar and R. Stancu,
\href{https://doi.org/10.1016/j.jalgebra.2006.05.039}{\emph{A reduction theorem for fusion systems of blocks}}, \emph{J. Algebra} \textbf{319} (2008), 806--823.

\bibitem{ref-1a3bde49} R. Kessar, S. Koshitani and M. Linckelmann,
\href{https://arxiv.org/abs/1012.3553}{\emph{Conjectures of Alperin and Broue for 2-blocks with elementary abelian defect groups of order 8}}, \emph{arXiv:1012.3553} (2010).

\bibitem{ref-ba9d4530} R. Kessar and G. Malle,
\href{https://doi.org/10.1112/jlms.70076}{\emph{Jordan correspondence and block distribution of characters}}, \emph{J. London Math. Soc.} \textbf{111} (2025), e70076.

\bibitem{ref-4d229e1d} R. Kessar and G. Malle,
\href{https://doi.org/10.4007/annals.2013.178.1.6}{\emph{Quasi-isolated blocks and Brauer's height zero conjecture}}, \emph{Ann. of Math.} \textbf{178} (2013), 321--384. The arXiv version \href{https://arxiv.org/abs/1112.2642v2}{1112.2642v2} adds a supplement that treats an omitted configuration for the $5$-blocks of $E_8(q)$ and corrects the meaning of some entries in Tables~3 and~4.

\bibitem{km-lusztig-blocks} R. Kessar and G. Malle,
\href{https://doi.org/10.2140/pjm.2015.279.269}{\emph{Lusztig induction and $\ell$-blocks of finite reductive groups}}, \emph{Pacific J. Math.} \textbf{279} (2015), 269--298.

\bibitem{km-bhz-quasi} R. Kessar and G. Malle,
\href{https://doi.org/10.1016/j.jalgebra.2016.05.010}{\emph{Brauer's height zero conjecture for quasi-simple groups}}, \emph{J. Algebra} \textbf{475} (2017), 43--60.

\bibitem{ref-8ef215ae} R. Kessar, M. Linckelmann, J. Lynd and J. Semeraro,
\href{https://doi.org/10.1016/j.aim.2019.106825}{\emph{Weight conjectures for fusion systems}}, \emph{Advances in Mathematics} \textbf{357} (2019), 106825.

\bibitem{ref-9602d088} B. Külshammer,
\href{https://www.numdam.org/item/AST_1990__181-182__209_0.pdf}{\emph{Morita equivalent blocks in Clifford theory of finite groups}}, \emph{Astérisque} \textbf{181--182} (1990), 209--215.

\bibitem{ref-8a3c756f} M. W. Liebeck, N. Nikolov and A. Shalev,
\href{https://www.ma.imperial.ac.uk/~mwl/SL2PROD.PDF}{\emph{Groups of Lie type as products of \(\mathrm{SL}_2\) subgroups}}, \emph{J. Algebra} \textbf{326} (2011), 201--207.

\bibitem{ref-eb76b425} A. Lucchini, C. Marion and G. Tracey,
\href{https://doi.org/10.1017/fms.2019.43}{\emph{Generating maximal subgroups of finite almost simple groups}}, \emph{Forum of Mathematics, Sigma} \textbf{8} (2020), e32.

\bibitem{ref-c427ce89} R. Lyons,
\href{https://arxiv.org/abs/1106.3760}{\emph{Automorphism groups of sporadic groups}}, arXiv:1106.3760 (2011).

\bibitem{ref-71fc02a1} G. Malle and G. Navarro,
\href{https://agag-malle.math.rptu.de/~malle/download/nilblocks.pdf}{\emph{Blocks with equal height zero degrees}}, \emph{Trans. Amer. Math. Soc.} \textbf{363} (2011).

\bibitem{ref-3e367abd} G. Malle,
\href{https://doi.org/10.1016/j.jalgebra.2008.06.033}{\emph{Extensions of unipotent characters and the inductive McKay condition}}, \emph{J. Algebra} \textbf{320} (2008), 2963--2980.

\bibitem{ref-915c839c} G. Malle, G. Navarro and B. Späth,
\href{https://ems.press/content/serial-article-files/26275}{\emph{Invariant blocks under coprime actions}}, \emph{Doc. Math.} \textbf{20} (2015), 491--506.

\bibitem{ref-c80f2efd} G. Malle,
\href{https://arxiv.org/abs/1709.05068}{\emph{On a minimal counterexample to Brauer's \(k(B)\)-conjecture}}, \emph{Israel J. Math.} \textbf{228} (2018), 527--556.

\bibitem{ref-8643dc5c} G. Malle,
\href{https://arxiv.org/abs/1804.00715}{\emph{On the number of characters in blocks of quasi-simple groups}}, \emph{Algebr. Represent. Theory} \textbf{23} (2020), 513--539.

\bibitem{ref-32198776} G. Malle and G. R. Robinson,
\href{https://doi.org/10.1016/j.jalgebra.2016.10.022}{\emph{On the number of simple modules in a block of a finite group}}, \emph{J. Algebra} \textbf{475} (2017), 423--438.

\bibitem{ref-c94851ba} I. Marin and J. Michel,
\href{https://doi.org/10.1090/S1088-4165-2010-00380-5}{\emph{Automorphisms of complex reflection groups}}, \emph{Represent. Theory} \textbf{14} (2010), 747--788.

\bibitem{ref-da52700c} E. McKernon,
\href{https://arxiv.org/abs/1912.03222}{\emph{$2$-Blocks whose defect group is homocyclic and whose inertial quotient contains a Singer cycle}}, \emph{arXiv:1912.03222} (2019).

\bibitem{ref-92f616c6} T. Merkwitz, L. Naughton and G. Pfeiffer,
\href{https://gap-packages.github.io/tomlib}{\emph{TomLib, the GAP library of tables of marks}}, computer algebra package.

\bibitem{ref-a45fdb0f} M. Murai,
\href{https://doi.org/10.18910/26820}{\emph{On blocks of normal subgroups of finite groups}}, \emph{Osaka J. Math.} \textbf{50} (2013), 1007--1020.

\bibitem{ref-nagao-1962} H. Nagao,
\href{https://ocu-omu.repo.nii.ac.jp/records/2007889}{\emph{On a conjecture of Brauer for \(p\)-solvable groups}},
\emph{J. Math. Osaka City Univ.} \textbf{13} (1962), 35--38.

\bibitem{ref-d269d4db} G. Navarro,
\href{https://doi.org/10.1017/CBO9780511526015}{\emph{Characters and blocks of finite groups}}, London Math. Soc. Lecture Note Ser. 250, Cambridge University Press, Cambridge, 1998.

\bibitem{ref-2e7218b4} G. Navarro, N. Rizo and A. A. Schaeffer Fry,
\href{https://doi.org/10.1016/j.jalgebra.2022.06.025}{\emph{Principal blocks for different primes, I}}, \emph{J. Algebra} \textbf{610} (2022), 632--654.

\bibitem{ref-bf7b2a3a} A. Offer, K. Thas and H. Van Maldeghem,
\href{https://cage.ugent.be/~hvm/artikels/139.pdf}{\emph{Generalized quadrangles with an ovoid that is translation with respect to opposite flags}}, \emph{Arch. Math.} \textbf{84} (2005), 375--384.

\bibitem{ref-8185e836} B. Oliver,
\href{https://doi.org/10.4064/fm160-5-2022}{\emph{A Krull--Remak--Schmidt theorem for fusion systems}}, \emph{Fund. Math.} \textbf{259} (2022), 287--312.

\bibitem{ref-dfa7fd36} J. B. Olsson,
\href{https://doi.org/10.1016/0021-8693(90)90049-T}{\emph{On the \(p\)-blocks of symmetric and alternating groups and their covering groups}}, \emph{J. Algebra} \textbf{128} (1990), 188--213.

\bibitem{ref-44c46a1f} OpenAI,
\href{https://github.com/openai/math/blob/adc7f1241b42e322a6451854ab7e4b4c146bf78a/preprints/The-Blockwise-Alperin-Weight-Conjecture-September-23-2026/paper.pdf}{\emph{The Blockwise Alperin Weight Conjecture}}, preprint, September 23, 2026.

\bibitem{ref-7ed84143} W. F. Reynolds,
\href{https://doi.org/10.1017/S0027763000011004}{\emph{Blocks and normal subgroups of finite groups}}, \emph{Nagoya Math. J.} \textbf{22} (1963), 15--32.

\bibitem{ref-3b9d172f} L. Ruhstorfer,
\href{https://arxiv.org/abs/2010.04468}{\emph{Derived equivalences and equivariant Jordan decomposition}}, \emph{arXiv:2010.04468} (2020).

\bibitem{ref-f422f3b6} L. Ruhstorfer and A. A. Schaeffer Fry,
\href{https://arxiv.org/abs/2602.14902}{\emph{Galois automorphisms and blocks covering unipotent blocks}}, arXiv:2602.14902 (2026).

\bibitem{ref-669e1a1f} L. Ruhstorfer,
\href{https://doi.org/10.1016/j.jalgebra.2019.10.005}{\emph{On the Bonnafé--Dat--Rouquier Morita equivalence}}, \emph{J. Algebra} \textbf{558} (2020), 660--676.

\bibitem{ref-dbc95cd1} L. Ruhstorfer,
\href{https://doi.org/10.1017/fms.2022.36}{\emph{Quasi-isolated blocks and the Alperin--McKay conjecture}}, \emph{Forum Math. Sigma} \textbf{10} (2022), e48.

\bibitem{ref-df62c549} L. Ruhstorfer,
\href{https://doi.org/10.4007/annals.2025.201.2.2}{\emph{The Alperin--McKay and Brauer's height zero conjecture for the prime 2}}, \emph{Ann. of Math.} \textbf{201} (2025), 379--457. \href{https://arxiv.org/abs/2204.06373}{Preprint version}.

\bibitem{ref-b81a7ab0} B. Sambale,
\href{https://www.iazd.uni-hannover.de/fileadmin/iazd/sambale/pdfs/lnm.pdf}{\emph{Blocks of finite groups and their invariants}}, Lecture Notes in Mathematics 2127, Springer, Cham, 2014.

\bibitem{ref-2bf25a1a} B. Sambale,
\href{https://doi.org/10.1016/j.aim.2019.106861}{\emph{Bounding the number of characters in a block of a finite group}}, \emph{Adv. Math.} \textbf{358} (2019), 106861.

\bibitem{ref-c999fb84} B. Sambale,
\href{https://arxiv.org/abs/1012.4444}{\emph{Cartan matrices and Brauer's \(k(B)\)-conjecture}}, \emph{J. Algebra} \textbf{331} (2011), 416--427. \href{https://benjaminsambale.github.io/pdfs/cartan.pdf}{Author's version}.

\bibitem{ref-75cfc6ec} B. Sambale,
\href{https://doi.org/10.1007/s00229-014-0702-x}{\emph{Cartan matrices and Brauer's \(k(B)\)-conjecture III}}, \emph{Manuscripta Math.} \textbf{146} (2015), 505--518.

\bibitem{ref-351fefa3} B. Sambale,
\href{https://doi.org/10.2969/jmsj/06920735}{\emph{Cartan matrices and
Brauer's $k(B)$-Conjecture IV}}, \emph{J. Math. Soc. Japan} \textbf{69}
(2017), 735--754. The numbering is that of
\href{https://arxiv.org/abs/1412.7020v2}{arXiv:1412.7020v2}.

\bibitem{ref-bb0e8ec6} B. Sambale,
\href{https://doi.org/10.2140/ant.2013.7.2241}{\emph{Further evidence for conjectures in block theory}}, \emph{Algebra \& Number Theory} \textbf{7} (2013), 2241--2273.

\bibitem{ref-cab53b01} B. Sambale,
\href{https://doi.org/10.1007/s00025-016-0557-4}{\emph{On blocks with abelian defect groups of small rank}}, \emph{Results Math.} \textbf{71} (2017), 411--422.

\bibitem{ref-a34a387e} A. A. Schaeffer Fry, J. Taylor and C. R. Vinroot,
\href{https://doi.org/10.1016/j.jalgebra.2024.10.017}{\emph{Galois automorphisms and a unique Jordan decomposition in the case of connected centralizer}}, \emph{J. Algebra} \textbf{664} (2025), 123--149.

\bibitem{ref-270fde52} A. A. Schaeffer Fry and J. Taylor,
\href{https://doi.org/10.1007/s00031-022-09754-4}{\emph{Galois automorphisms and classical groups}}, \emph{Transform. Groups} \textbf{28} (2023), 439--486.

\bibitem{ref-ac735dbe} E. Schulte,
\href{https://doi.org/10.1016/j.jalgebra.2016.08.006}{\emph{The inductive
blockwise Alperin weight condition for $G_2(q)$ and $^3D_4(q)$}},
\emph{J. Algebra} \textbf{466} (2016), 314--369.

\bibitem{ref-c6df957c} I. Schur,
\href{https://doi.org/10.1515/crll.1911.139.155}{\emph{\"Uber die Darstellung der symmetrischen und der alternierenden Gruppe durch gebrochene lineare Substitutionen}}, \emph{J. Reine Angew. Math.} \textbf{139} (1911), 155--250.

\bibitem{ref-shinoda-1975} K. Shinoda,
\emph{The conjugacy classes of the finite Ree groups of type \((F_4)\)},
\emph{J. Fac. Sci. Univ. Tokyo Sect. IA Math.} \textbf{22} (1975), 1--15.

\bibitem{ref-b565b523} W. A. Simpson and J. S. Frame,
\href{https://doi.org/10.4153/CJM-1973-049-7}{\emph{The character tables for \(\mathrm{SL}(3,q)\), \(\mathrm{SU}(3,q^2)\), \(\mathrm{PSL}(3,q)\), \(\mathrm{PSU}(3,q^2)\)}}, \emph{Canad. J. Math.} \textbf{25} (1973), 486--494.

\bibitem{ref-a29fe651} L. Solomon,
\href{https://doi.org/10.1017/S0027763000011028}{\emph{Invariants of Finite Reflection Groups}}, \emph{Nagoya Mathematical Journal} \textbf{22} (1963), 57--64.

\bibitem{ref-f16d50cc} B. Späth,
\href{https://doi.org/10.1017/nmj.2023.14}{\emph{Extensions of characters in type \(D\) and the inductive McKay condition, I}}, \emph{Nagoya Math. J.} \textbf{252} (2023), 906--958.

\bibitem{ref-92e97f68} B. Späth,
\href{https://doi.org/10.1007/s00222-025-01354-9}{\emph{Extensions of characters in type \(D\) and the inductive McKay condition, II}}, \emph{Invent. Math.} \textbf{242} (2025), 45--122.

\bibitem{ref-34cc7d02} B. Srinivasan and C. R. Vinroot,
\href{https://doi.org/10.1016/j.jalgebra.2019.04.025}{\emph{Galois group action and Jordan decomposition of characters of finite reductive groups with connected center}}, \emph{J. Algebra} \textbf{558} (2020), 708--727.

\bibitem{ref-1d372176} R. Steinberg,
\href{https://doi.org/10.4153/CJM-1960-054-6}{\emph{Automorphisms of finite linear groups}}, \emph{Canad. J. Math.} \textbf{12} (1960), 606--615.

\bibitem{ref-34ba27ac} R. Steinberg,
\href{https://doi.org/10.1016/0021-8693(81)90193-9}{\emph{Generators, relations and coverings of algebraic groups, II}}, \emph{J. Algebra} \textbf{71} (1981), 527--543.

\bibitem{ref-1a7d6b25} I. A. I. Suleiman and R. A. Wilson,
\href{https://doi.org/10.1017/S0305004198002722}{\emph{Construction of exceptional covers of generic groups}}, \emph{Math. Proc. Cambridge Philos. Soc.} \textbf{125} (1999), 31--38.

\bibitem{ref-8413fa14} J. Taylor,
\href{https://doi.org/10.1016/j.jalgebra.2018.03.008}{\emph{Action of automorphisms on irreducible characters of symplectic groups}}, \emph{J. Algebra} \textbf{505} (2018), 211--246.

\bibitem{ref-66b9292e} G. Tracey,
\href{https://arxiv.org/abs/2105.10998}{\emph{On the proportion of $p$-elements in a finite group, and a modular Jordan type theorem}}, \emph{arXiv:2105.10998} (2021).

\bibitem{ref-ad185ba9} C. R. Vinroot,
\href{https://arxiv.org/abs/1811.05343}{\emph{Totally orthogonal finite simple groups}}, arXiv:1811.05343 (2018).

\bibitem{ref-cf55a139} R. A. Wilson,
\href{https://doi.org/10.1090/S0002-9939-2013-11838-1}{\emph{A quaternionic construction of \(E_7\)}}, \emph{Proc. Amer. Math. Soc.} \textbf{142} (2014), 867--880.
\end{thebibliography}
\end{document}